\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage[final,expansion=false]{microtype}
\usepackage{xcolor,enumitem,array}
\usepackage[bookmarksdepth=2,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\makeatletter
\renewcommand*\l@part{\needspace{3.5\baselineskip}\@tocline{-1}{6pt plus 1pt}{0pt}{}{\bfseries}}
\makeatother
\hypersetup{pdftitle={Totally wild representations of prime-power degree},pdfauthor={Fukuhiro Ueda},bookmarksnumbered=true}
\setlist{itemsep=3pt,topsep=5pt,parsep=1pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.25em}
\setlist[itemize]{leftmargin=1.65em,label=\textendash}
\makeatletter
\renewcommand*\l@section{\needspace{2.3\baselineskip}\@tocline{1}{2.25pt plus .5pt}{0pt}{}{\bfseries}}
\renewcommand*\l@subsection{\@tocline{2}{0pt}{1.7em}{2.8em}{}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{maintarget}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\G}{\mathcal G}
\newcommand{\A}{\mathcal A}

\providecommand{\mathscr}{\mathcal}
\newcommand{\C}{\mathbb C}
\newcommand{\LL}{\mathcal L}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\Nr}{\operatorname{N}}

\newcommand{\Gtw}{\mathcal G^{\mathrm{tw}}}
\newcommand{\Atw}{\mathcal A^{\mathrm{tw}}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Res}{\operatorname{Res}}
\title[Totally wild representations]{Local constructions for the local Langlands correspondence for $\GL_n$, II\\
Totally wild representations of prime-power degree}
\author{Fukuhiro Ueda}
\address{Research Institute for Mathematical Sciences, Kyoto University, Kyoto, Japan}
\email{fueda@kurims.kyoto-u.ac.jp}
\date{Working draft, 2 January 2027}
\begin{document}
\begin{abstract}
Let $F$ be a nonarchimedean local field of residue characteristic
$p\ge 11$. We construct, by local methods, the correspondence for
irreducible Weil representations that remain irreducible on wild
inertia. We prove compatibility with the local factors of every
pair, including pairs of equal degree. In equal characteristic the
construction uses local Fourier transformation and a change of
parameter for simple characters. The comparison at a common
fractional slope rests on a residue identity for a tensor product
of fields, possibly nonreduced. In mixed characteristic we first
use tests of smaller degree over tame extensions. For equal degrees
we then induct on ramification and compare the inducing characters
on successive fields. The bounded reduction gives the local
Langlands correspondence for $\GL_n(F)$ for every $n$.
\end{abstract}
\pdfbookmark[0]{Totally wild representations of prime-power degree}{title}
\maketitle
\begingroup
\raggedbottom
\linespread{1.03}\selectfont
\pdfbookmark[0]{Contents}{toc}
\tableofcontents
\clearpage
\endgroup
\bookmarksetup{startatroot}
\section{Introduction}\label{sec:intro}

Let $F$ be a nonarchimedean local field. Write $k_F$ for its
residue field, $q_F$ for the cardinality of $k_F$ and $p$ for its
characteristic. Let $W_F$ be the Weil group of $F$, with inertia
$I_F$ and wild inertia $P_F$. Write $\G_d(F)$ for the isomorphism
classes of smooth irreducible complex representations of $W_F$ of
dimension $d$, and $\A_d(F)$ for the isomorphism classes of
irreducible supercuspidal representations of $\GL_d(F)$.

\begin{definition}[Totally wild representations]
Let $e_{\vartheta(\pi)}$ be the ramification index of the endo-class
of $\pi$. Following \cite[\S1]{Red}, put
\[
\begin{aligned}
 \Gtw_d(F)&=\{X\in\G_d(F): X|_{P_F}\text{ is irreducible}\},\\
 \Atw_d(F)&=\{\pi\in\A_d(F):e_{\vartheta(\pi)}=d\}.
\end{aligned}
\]
We call the members of these two sets totally wild.
\end{definition}

If $X\in\Gtw_d(F)$, then $d$ is a power of $p$, since
$X|_{P_F}$ factors through a finite $p$-group. In degree one
both sets consist of all characters. We identify them by local
reciprocity, sending a uniformizer $\varpi_F$ to geometric
Frobenius modulo inertia. We take $v_F(\varpi_F)=1$ and
$|x|_F=q_F^{-v_F(x)}$. On $\GL_d(F)$ a character twist is
always taken through the determinant.

\subsection{The comparison problem}
For $d=p^a$ with $a\ge0$, we seek a bijection
\begin{equation}\label{intro:map}
 C_{F,a}\colon \Gtw_d(F)\longrightarrow\Atw_d(F).
\end{equation}
We write $C_F$ when the degree is understood. We require
$\omega_{C_F(X)}=\det X$, compatibility with field isomorphisms,
contragredients and twists, and for every finite tame extension
$K/F$ the identity
\begin{equation}\label{intro:lift}
 C_K(X|_{W_K})=\mathbf l_{K/F}(C_F(X)).
\end{equation}
Here $\mathbf l_{K/F}$ denotes lifting of the extended type with
its scalar at a uniformizer. The restriction is totally wild
since $P_K=P_F$, including when $p\mid [k_K:k_F]$.
Let $X,Y$ be totally wild of degrees $d,b$, respectively, and
let $\psi$ be any nontrivial additive character of $F$. We require
\begin{align}
 L_F(s,C_F(X)\times C_F(Y)^\vee)
     &=L_F(s,X\otimes Y^\vee),\label{intro:L}\\
 \varepsilon_F(s,C_F(X)\times C_F(Y)^\vee,\psi)
     &=\varepsilon_F(s,X\otimes Y^\vee,\psi).\label{intro:eps}
\end{align}
The functional equation then gives the identity for $\gamma$.

\begin{maintarget}[Totally wild correspondence]\label{main:tw}
Fix $p\ge11$. Over all local fields of residue characteristic
$p$ there is a unique family of bijections \eqref{intro:map}
extending local reciprocity, taking determinants to central
characters, commuting with field isomorphisms, twists,
contragredients and tame lifting \eqref{intro:lift},
and preserving the $L$- and $\varepsilon$-factors of every pair
as in \eqref{intro:L} and \eqref{intro:eps}.
\end{maintarget}

The two degrees in a pair may be equal. There
is no bound on the conductors of the entries or
on the conductor of the pair. By the bounded
reduction of \cite[Th.~A]{Red}, the theorem gives
the local Langlands correspondence for every
$\GL_n(F)$ in this residue characteristic
(Corollary~\ref{consequence:all}). We make no
initial comparison between the two sides for
a representation of degree $p^a$ whose restriction
to wild inertia is reducible.

\subsection{Tests of smaller degree}
Suppose $d>1$ and that the correspondence is known through degree
$d/p$ over $F$ and its finite extensions. Given $X\in\Gtw_d(F)$,
we first seek a single extended type for which \eqref{intro:eps}
holds against every $Y$ of degree dividing $d/p$, also after
tame extension. Even the scalar at a uniformizer matters here.
An unramified twist of order dividing $d$ preserves the central
character. Its effect on the local constant can be detected by
a single test $T$ of smaller degree for which
\begin{equation}\label{intro:witness}
                     p\nmid\Sw_F(X\otimes T^\vee).
\end{equation}
Theorem~\ref{cop:all} supplies such a test. A character need
not suffice.

Once these tests exist and separate the Weil representations,
the count in \S\ref{inv:sec} gives the bijection. For a pair
in the same wild class the sign computation of \S\ref{diag:sec}
and a relation on adjoint tame characters suffice. The remaining
problem is to compare two distinct wild classes of degree $d$.

\subsection{Equal characteristic}
At an integral slope we remove a character giving the last
scalar. At a fractional slope the local Fourier transform is
induced from a smaller representation over a tame extension of
the transformed field. We realize both operations on simple
characters and determine the scalar of the extension by the
individual functional equation. For a pair of the same fractional
slope the residue calculation in \S\ref{fp:sec} reduces the
comparison to smaller degrees. It uses every component of the
tensor product of the inducing fields, including components of
residue degree divisible by $p$. This gives Theorem~\ref{et:table}.

\subsection{Mixed characteristic}
If the common action above the last disagreement with $T$ is
scalar, successive tests, read in order of increasing degree,
have decreasing disagreements. The construction depends on
whether the preceding test is a line. The nonscalar case is
treated in \S\ref{ns:sec}. Proposition~\ref{mix:row} assembles
these constructions.

For equal degrees we induct again, this time on ramification.
After a minimizing twist let $t$ be the slope of one member.
In the range of Proposition~\ref{ram:decrease}, a cyclic
restriction increases $v_F(p)/t$ by a uniform factor. The
degree of a test induced back to $F$ must still be within the
induction range. Section~\ref{ram:sec} gives the requisite
bounds. Below half a preceding depth, Theorem~\ref{bc:half}
uses the equal characteristic comparison for bounded Weil
representations and smaller tests.

In the remaining range we compare the characters on their
inducing fields. Corollary~\ref{ct:loss} bounds the total change
of depths since the last index at which all preceding contacts
are attained. This bound is independent of the length of the
sequence. Comparisons for separated pairs then determine the
remaining values by using two consecutive integral orders.
Section~\ref{mix:sec} gives the order of the argument and the
hypotheses used over each auxiliary field.

\subsection{Ramification notation}
We use $\tr$ for matrix trace, $\Tr_{K/F}$ for field trace
and $\Nr_{K/F}$ for the norm. For a finite algebra the norm
is the determinant of multiplication, with all multiplicities.
Write $G_F$ for the absolute Galois group, $G_F^v$ for its
upper ramification groups and $G_F^{v+}$ for the closure of
$\bigcup_{w>v}G_F^w$.

\begin{definition}[Order at a reference]
For totally wild $X,T$
write $d_X,d_T$ for their dimensions. In
\S\ref{ram:orders} we use
\[
 \begin{aligned}
 S_F(X,T)&=\Sw_F(X\otimes T^\vee),&
 A_T&=S_F(T,T),\\
 d(X,T)&=\frac{S_F(X,T)}{d_Xd_T},&
 a_T(X)&=d_T^2d(X,T)-A_T .
 \end{aligned}
\]
The last disagreement $s(X,T)$ is the last upper
index at which the restrictions have no common
constituent, with value zero for isomorphic wild
restrictions. Put
\[
 J_T(u)=\int_0^u\dim\End_{G_F^v}T\,dv,\qquad
 F_T(u)=J_T(u)/d_T.
\]
\end{definition}

By Lemma~\ref{ram:metric}, $a_T(X)=J_T(s(X,T))$. In particular the
order $a_T(X)$ vanishes on the wild class of $T$,
although $d(T,T)$ can be positive. The least
order attained by a smaller test is $B_T$ in
\S\ref{rk:sec}. A test satisfying
\eqref{intro:witness} attains this minimum with
$X$ as the reference. For an entry $U$ of
slope $s$ and Swan conductor prime to $p$,
the reflection in \S\ref{rf:sec} is
$H_U(u)=s-F_U(u)$. It relates the actions of two
ramification groups on the same space. Along a sequence
of tests $T_i$ at successive disagreements $s_i$, we write
$H_i=F_{T_i}(s_i)/t$ for the height, where $t$ is the initial
slope. Thus $H_U$ is a function and $H_i$ is a number.

\subsection{Conventions on local constants}
Set $\Delta_F(V,\psi)=\varepsilon_F(1/2,V,\psi)$, and similarly
for a pair on general linear groups. We take additive measures
self-dual for $\psi$. If $\psi$ is trivial on $\mathfrak p_F$
and nontrivial on $\mathcal O_F$, then
\[
 \varepsilon_F(s,V,\psi)=
 \Delta_F(V,\psi)q_F^{-(\Sw_F V-\dim V^{I_F})(s-1/2)}.
\]
Over a finite separable extension $K/F$ take
$\psi_K=\psi\circ\Tr_{K/F}$ unless otherwise specified.
For a tame extension this character again has conductor one
in the above convention, by the different formula.

\begin{proposition}[Induction of local constants]
For a finite separable extension $K/F$ and a Weil representation
$V$ of $W_K$ one has
\begin{equation}\label{intro:lambda}
 \Delta_F(\Ind_{W_K}^{W_F}V,\psi)
   =\lambda_{K/F}(\psi)^{\dim V}\Delta_K(V,\psi_K),
 \qquad
 \lambda_{K/F}(\psi)=\Delta_F(\Ind_{W_K}^{W_F}\mathbf1,\psi).
\end{equation}
\end{proposition}
\begin{proof}
This is induction in dimension zero applied to
$V-(\dim V)\mathbf1$. We use the construction of
\cite[Th.~A]{LanglandsEps} with \cite[Th.~1.1]{UedaFirst} for
a cyclic extension of prime degree and \cite[Th.~1.1]{UedaSecond}
for a primitive compatible family. In the latter case the field
group is $C_\ell\times C_\ell$ with $\ell$ prime, the norm
pullbacks to the top field coincide and their common value does
not descend by norm to the ground field. These conditions concern
characters of the multiplicative groups. No correspondence for
representations of higher degree enters \eqref{intro:lambda}.

We specify the algebraic reduction in this use of
Langlands's construction. Use the relative form of
\cite[Th.~3.1 and \S4]{KZ} for a finite Galois extension
$K/F$, taking multiplicative groups of the intermediate
fields by local reciprocity. The finite quotients are
solvable by the ramification filtration. The proof
is by induction on the order of the finite quotient,
with all proper subquotients allowed. Its first relation
is precisely the cyclic prime relation above. In the
second, invariance gives the intermediate characters
by cyclic Hilbert 90 and extension of characters.
Nontriviality on the norm kernel for the full extension
is equivalent to primitivity, since a character of the
norm group extends to the whole multiplicative group.
Thus the cited second lemma has the required scope.

For the remaining relation let $E/F$ be minimal
non-Galois with normal closure $K$, and write
$G=\Gal(K/F)=C\rtimes H$, $H=\Gal(K/E)$, with
$C$ the elementary abelian minimal normal subgroup.
For a character $\mu$ of $C$ let $H_\mu$ be its
stabilizer in $H$, $F_\mu=K^{C\rtimes H_\mu}$ and
$\mu'$ its extension trivial on $H_\mu$. Decomposition
of the permutation representation on $G/H$ by the
characters of $C$ gives the third relation in the form
\[
 \frac{\Delta_E(\chi_E)}{\Delta_E(1)}
   =\prod_{\mu\in H\backslash\widehat C}
       \frac{\Delta_{F_\mu}(\mu'\chi_{F_\mu})}
            {\Delta_{F_\mu}(\mu')}.
\]
Here $\chi$ is any character of $F^\times$ and subscripts
indicate norm pullbacks, with trace on the additive
characters. Use \cite[Lemmas~13.3 and 14.1]{LanglandsEps}
in the tame and wild cases respectively. In the latter
the smaller normal extensions used in Lemmas~14.4
and 14.5 are covered by the preceding induction on
subquotients. The intertwining identity of Lemma~15.1
used there is the permutation calculation just given,
also for the orbits of a subgroup on the characters
trivial on its intersection with $C$. These are the
three required relations. In particular the induction
law in \eqref{intro:lambda} uses the local character
identities in both characteristics.
\end{proof}

In the Fourier calculations we use the geometry of
the affine line and of the torus over finite residue
fields, in particular the extension of a local system
in \S\ref{fourier:sec}. The determinant of a local
transform is identified with the local constant by
\cite[\S12]{UedaLFT}. We do not use a product formula
over the places of a global field.

\needspace{11\baselineskip}
\part{Wild inertia, local Fourier transformation and simple types}
\section{The number of invariant representations of wild inertia}\label{count:sec}

Put $q=q_F=p^f$, $P=P_F$, $\Gamma=W_F/P$, and use upper numbering
on the absolute Galois group $G_F$. For an irreducible smooth
representation of $P$, its slope is the largest positive break,
with slope zero assigned to the trivial representation. Write
$N_F(d,t)$ for the number of $W_F$-invariant isomorphism classes of
such representations of dimension dividing $d$ and slope $t$.

\begin{theorem}[Invariant wild representations]\label{count:main}
Suppose that $p$ is odd. If $d=p^a$, $a\ge0$, then $N_F(d,0)=1$ and
\begin{equation}\label{count:exact}
 N_F(d,t)=
 \begin{cases}
 (q-1)q^{dt-1}&dt\in\mathbb Z_{>0},\\
 0&dt\notin\mathbb Z
 \end{cases}
 \qquad(t>0).
\end{equation}
In particular, for $d>1$ the number of classes of dimension exactly
$d$ and slope at most $L$, $L\ge0$, is
$q^{\lfloor dL\rfloor}-q^{\lfloor dL/p\rfloor}$.
\end{theorem}

We give the proof independently of any correspondence with
representations of general linear groups. In equal characteristic
we use the Fourier argument of Henniart. In characteristic zero
the proof at large breaks uses two sums over the same lattice
of submodules. The first sum vanishes by the mass formula for
totally ramified fields. In the second sum Clifford theory leaves
representations whose projective image is elementary abelian.
Their contribution is evaluated below by finite Fourier inversion.

\subsection{Integral slopes and the change of characteristic}\label{count:low}

\begin{lemma}[Extension to the Weil group]
An invariant irreducible representation of $P$ extends to $W_F$.
The extensions form a torsor under the tame characters of $W_F$.
\end{lemma}
\begin{proof}
Its finite image is a $p$-group, and the finite tame cyclic
inertia action modulo the action of $P$ permits extension to inertia
by scaling one intertwiner. More explicitly, one can take a finite
Galois quotient on which the given representation of $P$ factors,
and choose the intertwiner for a generator of the cyclic inertia
quotient with the prescribed power. There is a unique isomorphism
class of extensions to inertia with determinant of $p$-power order.
Indeed twisting changes the prime-to-$p$ part of the determinant
by the power given by the dimension, an automorphism on the tame
inertia characters. This extension is Frobenius invariant and
hence extends to the Weil group. The extensions to $W_F$ of the
original representation form a torsor under the tame characters,
by Schur's lemma. In particular, Swan integrality gives the
vanishing in \eqref{count:exact}. The rank one count is the
order of the dual of the corresponding principal unit quotient,
by local reciprocity.
\end{proof}

\begin{lemma}[Integral slopes]
For an integer $j>0$, each invariant class of slope below $j$
gives exactly $q-1$ classes of slope $j$ by twisting with a fixed
set of lifts of the nontrivial characters of the $j$-th unit grade.
This parametrization is bijective and preserves dimensions.
\end{lemma}
\begin{proof}
At an integral slope $j>0$, $G_F^j/G_F^{j+}$ acts by an invariant
scalar since wild inertia centralizes this quotient. There are
exactly $q$ possible invariant characters, including the trivial
one. To see the upper bound put any finite list in a common finite
Galois quotient. At the corresponding positive lower grade the map of \cite[Ch.~IV, \S2]{SerreLF}
$g\mapsto (g(\varpi)/\varpi-1)/\varpi^i$ on residues injects that
grade in the additive residue field, where $i$ is the lower index
and $\varpi$ a uniformizer of the Galois field. An arithmetic
Frobenius lift acts there by $x\mapsto c x^q$, $c\ne0$. Its
coinvariants have the same size as its invariants and hence order
at most $q$. The $q$ characters of
$(1+\mathfrak p_F^j)/(1+\mathfrak p_F^{j+1})$ attain this bound
by reciprocity. Twisting off each nontrivial scalar gives a
bijection with the classes below $j$, preserving dimensions.
Thus it suffices at each $d$ to treat all nonintegral slopes
before treating the integers in increasing order.
\end{proof}

We induct on $a$ simultaneously over all local fields.

\begin{lemma}[Equal characteristic]
If $\operatorname{char} F=p$, formula~\eqref{count:exact} holds
at every nonintegral slope.
\end{lemma}
\begin{proof}
By Swan integrality we may suppose $n=dt>0$ integral and $d\nmid n$. Put
$h=(d,n)$ and $l=(d+n)/h$. By \cite[Theorem~2.4.3(i),
\S2.5]{Lau87}, in the form of \cite[\S\S4.2--4.3]{Hen88}, local
Fourier transformation identifies the inertia-irreducible
parameters of dimension $d$ and Swan $n$, modulo unramified twist,
with those of dimension $d+n$ and the same Swan, modulo the same
twists. Indeed the image condition on the slope holds since
$n/(d+n)<1$, and the functor commutes with unramified twists.
Irreducibility on inertia is equivalent to triviality of the
unramified stabilizer by the cyclic quotient description.
The passage to $\ell$-adic coefficients is made after an unramified
twist giving finite image.

On the first side each invariant wild class of exact dimension $d$
contributes $q-1$ times. On the second, inertia permutes transitively
$l$ different wild constituents of dimension $h$. In fact the
multiplicity is one by cyclicity of tame inertia and $l$ is the
prime-to-$p$ part of $d+n$. The stabilizer field of a constituent is
totally tamely ramified of degree $l$. Over this field the
constituent has Swan $n$ by tame scaling. Conversely a class
of dimension $h$ and Swan $n$ over such a field has this exact
stabilizer since a larger one would give a nontrivial common
divisor of $l$ and $n$. Its $q-1$ extensions modulo unramified twist
give by induction inertia-irreducible parameters. Each induced
parameter occurs $l$ times when a constituent is distinguished.
There are $l$ embedded fields, since a complement to tame inertia
modulo $l$ is specified by the choice of one Frobenius lift there.
Consequently the exact dimension $d$ count at Swan $n$ is the
average of the exact dimension $h$ counts at Swan $n$ over these
fields. By induction this is $(q-1)q^{n-1}$ less
$(q-1)q^{n/p-1}$ if $p\mid n$, with no subtraction otherwise.
Adding the count for dimension dividing $d/p$ at slope $t$ proves
\eqref{count:exact}.
\end{proof}

In characteristic zero write $e=v_F(p)$ and $T=pe/(p-1)$.

\begin{lemma}[Change of characteristic]
For $0<t<T$ the count $N_F(d,t)$ is the same as over $k_F((z))$.
\end{lemma}
\begin{proof}
Take $K=F(\varpi_F^{1/p})$. The action on its embeddings
has a single positive break $T$. Indeed after adjoining $\mu_p$
tamely, each nonidentity translation multiplies the radical by
a primitive $p$-th root. A uniformizer is a product of a power of
the radical of exponent prime to $p$ and a power of a uniformizer
of the cyclotomic field. The lower break is thus the valuation
of $\zeta_p-1$ in the composite, giving $T$ on division by the
tame index. By transitivity of $G_F^{t+}$ and the subgroup rule
for upper numbering \cite[Ch.~IV, \S3]{SerreLF}, inclusion induces
\[
 W_K/G_K^{t+}\ \simeq\ W_F/G_F^{t+}.
\]
The change of numbering is the identity through $t$, since the
ramification groups act transitively there. This isomorphism
identifies the wild inertia images. We can repeat this step, since
the threshold is multiplied by $p$ at each step. Retain the
letter $K$ for a field thus obtained with $m=v_K(p)>2(1+t)$.

Here is a direct verification of the change of characteristic
at this precision. Put $K'=k_F((z))$. The truncated integer
rings at depth $m$ are identified by the uniformizers and
residue digits. In fact $p=0$ in these rings and the Teichm\"uller
representatives form the coefficient field. The same holds
compatibly on the unramified extensions, including their
Frobenius actions. We show that every finite Galois quotient of
$G_K$ with last break at most $t$ occurs over $K'$ with the same
ramification filtration, and conversely.

Let $L/K$ give such a quotient, $K_0/K$ its maximal unramified
subfield and $r=[L:K_0]$. For $r=1$ there is nothing to prove.
Write $L=K_0(\alpha)$ with $\alpha$ a uniformizer and $g$ its
Eisenstein polynomial. Normalize the valuations here to give the
ground uniformizer value one. By the different formula
\[
 \delta=v(g'(\alpha))\le (1-1/r)(1+t).
\]
Indeed the different exponent in integral units equals $r-1$
plus the integral of the codimension of invariants in the
regular inertia representation over positive upper indices.
Transport the polynomial modulo depth $m$ and lift it to an
Eisenstein polynomial $g_1$ over $K'_0$, the corresponding
unramified extension. Set $L'=K'_0(\alpha_1)$ for a root.
The integral power bases identify the two integer rings of
$L,L'$ modulo ground depth $m$ and preserve valuations below
$m$. In particular $v(g_1'(\alpha_1))=\delta$, so $L'$ is
separable.

For each $\sigma\in\Gal(L/K)$ transport
$\sigma(\alpha)$ modulo depth $m$ to an approximate root of
$\sigma_0(g_1)$, where $\sigma_0$ is the corresponding
unramified automorphism. The derivative has value $\delta$ and
the error has value at least $m>2\delta$. Hensel's lemma gives a
root in $L'$ congruent to the approximation through precision
$m-\delta$. It determines a $K'$-automorphism of $L'$ lifting
$\sigma_0$. On both sides the actions below depth $m-\delta$
correspond on the entire integer rings by the power bases.
Distinct conjugates over the unramified field have difference
of valuation at most $\delta$, by the product for the derivative.
Thus the actions at this precision are faithful, the constructed
automorphisms respect composition, and $L'/K'$ is Galois by
the degree count. For inertia the numbers
$v(\sigma(\alpha)-\alpha)$ are unchanged, so the lower and
then the upper filtrations agree. The argument is symmetric.

Any finite list of invariant wild classes of slope at most $t$
factors on wild inertia through a common quotient of this kind.
Indeed their kernels contain $G_K^{t+}$ and are open in $P_K$.
In $G_K/G_K^{t+}$ choose an open normal subgroup whose intersection
with the wild inertia image is contained in all these kernels.
Transporting the list preserves dimensions, slopes, invariance
and distinctness. Applying this in both directions proves equality
of the counts, since the equal characteristic count is finite.
This elementary version of the bounded comparison in
\cite[\S5.1]{Hen88} proves \eqref{count:exact} through $t$.
\end{proof}

Equality $t=T$ with $dt$ integral
forces $t$ integral. It remains to consider the case
\begin{equation}\label{count:range}
 t>T,\qquad n=dt\in\mathbb Z,\qquad t\notin\mathbb Z,\qquad a>0.
\end{equation}

\subsection{The sum over totally ramified fields}
Fix an identification of $\mu_p(\C)$ with the additive
group of $\mathbb F_p$. Write $\mathcal X$ for the group of
smooth characters of $P$, and let $X$ be the sum of its simple
$\mathbb F_p[\Gamma]$-submodules of dimension at most $2a$ in
$\mathcal X[p]$.

\begin{lemma}[The character space]
The space $X$ is finite and its characters have breaks at most $T$.
\end{lemma}
\begin{proof}
The tame quotient has two
topological generators, so there are only finitely many actions
of bounded dimension. Over a common finite tame extension the
fixed characters of exponent $p$ are dual to the principal units
modulo $p$-th powers, by the extension argument above and
reciprocity. They all have breaks at most $T$ in the original
numbering, since the $p$-th power map takes units of depth
$i>v(p)/(p-1)$ onto those of depth $i+v(p)$ in the extension.
\end{proof}

For a $\Gamma$-submodule $U$ of $X$ put $N_U=\operatorname{ann}_P U$
and $h=|U|$. Then $P/N_U=U^*$. Consider all embedded fields $D$
corresponding to complements to $U^*$ in $W_F/N_U$. Write $c_U=|(U^*)^\Gamma|$.

\begin{lemma}[Complement fields]
There are $h$ such fields, with $h/c_U$ embedded copies of each
isomorphism class. They are
totally ramified of degree $h$, with $P_D=N_U$.
\end{lemma}
\begin{proof}
The extension by
$U^*$ splits since lifts of tame inertia exist and are conjugate
by averaging, and a Frobenius lift can then be adjusted to
normalize a chosen lift. Up to conjugacy the complements are
parametrized by the cokernel of Frobenius minus one on the tame
inertia invariants of $U^*$. Its size is $c_U=|(U^*)^\Gamma|$,
also the order of the normalizer modulo the complement. Thus
there are $h/c_U$ embedded copies of each field type and $h$
embedded fields altogether. The finite index subgroups here give
actual fields since the finite permutation actions extend to the
absolute Galois group.
\end{proof}

For a totally ramified field $D/F$ put
$w_{D/F}=v_F(\operatorname{disc}(D/F))-[D:F]+1$.
For our complement fields the numbering change above $T$ is
$t\mapsto ht-w_{D/F}$, by the different formula. Set
\[
 A_U=\frac1h\sum_D N_D(d/h,ht-w_{D/F})\quad(h\le d),\qquad
 A_U=0\quad(h>d).
\]
Denote by $A_U^0$ the values obtained by inserting
\eqref{count:exact}. The new slope is positive and the assigned
Swan is $n-(d/h)w_{D/F}$.

\begin{lemma}[Mass formula]
If $\mu$ is the M\"obius function of
the submodule lattice, then
\begin{equation}\label{count:mass}
 \sum_{U\le X}\mu(0,U)A_U^0=0.
\end{equation}
\end{lemma}

\begin{proof}
Over a characteristic zero local field $D$ of residue
cardinality $q$ one has, for any $r\ge1$,
\[
 \sum_{[E:D]=r\ \mathrm{totally\ ramified}}
 \frac{q^{-w_{E/D}}}{|\operatorname{Aut}_D E|}=1,
\]
summing over isomorphism classes. For a direct proof normalize
the additive volumes of the valuation rings to one. The map
from uniformizers in $E$ to the coefficients of their monic
polynomials has absolute Jacobian $q^{-v_D(\operatorname{disc}(E/D))}$.
Indeed the determinant of the embeddings of an integral basis
and the Vandermonde determinant of the conjugates of a uniformizer
each have square equal to the discriminant up to units, since the
uniformizer generates the integer ring. The fibres have size
$|\operatorname{Aut}_D E|$. Compare the volume
$q^{-1}(1-q^{-1})$ of the uniformizers with the volume
$q^{-r}(1-q^{-1})$ of the Eisenstein polynomials.

Divide \eqref{count:mass} by $(q-1)q^{n-1}$ and insert this formula
over each $D$ with $r=d/h$. The different in a tower gives
$r w_{D/F}+w_{E/D}=w_{E/F}$. For fixed $E/F$, grouping embeddings
of $D$ in $E$ under $\operatorname{Aut}_F E$ leaves their number
divided by $|\operatorname{Aut}_F E|$. Since $E$ is totally
ramified of $p$-power degree, $W_E$ maps onto $\Gamma$. The
subfield for $U$ exists exactly if $P_E\subset N_U$, and is then
unique in $E$, corresponding to $N_U W_E$. It has $c_U$
automorphisms, and the $h/c_U$ copies cancel the divisor $h$
after the embeddings are counted. Thus for each $E$ we sum
$\mu(0,U)$ over all submodules of the part of $X$ trivial on
$P_E$.

This part is nonzero. Choose a minimal nontrivial subfield of
$E/F$. In the resulting primitive permutation group the image of
$P$ is a transitive $p$-group. Its centre is normal and nontrivial,
hence transitive and regular. A regular abelian subgroup is its
own centralizer, so the image equals this centre. Primitivity
makes it elementary abelian and simple for the tame action.
Its dual lies in $X$ since its dimension is at most $a$. The
M\"obius sum vanishes, proving \eqref{count:mass}.
\end{proof}

\subsection{The sum over representations}
Write $N=N_X$ and $V=P/N=X^*$. In $A_U$ keep both the field $D$
and the representation $\rho$ of $N_U$. The constituents on $N$
belong to a single $P$-orbit stable under $W_F=P W_D$. Fix this
orbit. The stabilizer in $V$ of any member is the annihilator of
one submodule $Z$ of $X$, since $V$ is abelian. Put $J=U+Z$.

\begin{lemma}[Cancellation of nonscalar orbits]
Orbits with $Z\ne0$ contribute zero to the M\"obius sum of the $A_U$.
If $Z=0$, the common $N$-type is a character.
\end{lemma}
\begin{proof}
Distinguishing an $N$-isotypic component gives $|J|/|U|$ choices.
Its space is irreducible under $N_J$ by Clifford theory. Its
stabilizer in $W_D$ maps onto $\Gamma$, since $N_U$ is transitive
on the components. This stabilizer meets $P$ in $N_J$ and thus
defines an embedded $J$-field $D'$. Conversely recover
$W_D=N_U W_{D'}$ and induce the distinguished representation
from $N_J$ to $N_U$. The $N$-types are distinct on the translates,
and the two operations are inverse. The dimension changes by
$|J|/|U|$, and the groups testing the slope at $t$ and immediately
above it lie in $N$. The slope test therefore coincides on the
two sides. The contribution to $A_U$ from this orbit equals
that to $A_J$, including the divisors. For $Z\ne0$ these
contributions are finite by induction, even when summed over all
orbits with this $Z$. They cancel in the signed sum since the
sum of $\mu(0,U)$ over each fibre of $U\mapsto U+Z$ is zero.
Indeed its cumulative sum through any $J\supset Z$ is zero.

For $Z=0$ the invariant $N$-type must be a character. To see this,
let $R$ be an irreducible constituent of
$\Ind_{N_U}^P\rho$. Then $\dim R\le d$ and $R|_N$
is isotypic. All irreducibles over the same $N$-type differ by
twists in $X$. Indeed the intertwining space over $N$ between any
two is a nonzero representation of $V$ and contains a character.
Thus the projective kernel of $R$ is $W_F$-stable. If the
projective image of $N$ is nontrivial, its intersection with the
centre of the projective image of $P$ contains a nontrivial
subgroup killed by $p$. Take the full such subgroup there.
Commutators of matrix lifts with $R(P)$ embed it equivariantly
in $\mathcal X[p]$ by Schur's lemma. Its order is at most
$(\dim R)^2$ since the lifts for different characters are linearly
independent in $\End(R)$. A nonzero simple
submodule therefore occurs in $X$. Its lifting matrices belong
to $R(N)$ and centralize $R(N)$, hence act by scalars by isotypy.
This is a contradiction.
\end{proof}

An invariant scalar on $N$ determines by commutators a form
$u\in(\bigwedge^2 X)^\Gamma$ on $V$. Put $I=U^\perp\subset V$,
$B=\operatorname{rad}(u|_I)$ and $Z_B=B^\perp\subset X$.

\begin{lemma}[Irreducibles with a given commutator]
Consider first all irreducibles of $N_U$ with $P$-invariant scalar
on $N$ inducing the prescribed $u$, without the $W_D$-invariance
condition. Their set, if nonempty, is a torsor under
$\mathcal X/Z_B$, and each has dimension
$p^{\operatorname{rk}(u|_I)/2}$.
\end{lemma}
\begin{proof}
Two such scalars differ by
a character trivial on the closed commutator group of $P$,
which extends on the abelianization by passage to a finite
quotient. For a fixed scalar the twisted group algebra on $I$
has centre spanned by the basis elements indexed by $B$.
After a central character is fixed one obtains a matrix algebra
of dimension $|I/B|$, since the remaining pairing is
nondegenerate. Twisting by $X$ acts transitively on these central
characters with stabilizer $Z_B$.
\end{proof}

\begin{lemma}[Invariant lifts]\label{count:torsor}
For $t$ as in \eqref{count:range} the number of $W_D$-invariant
members of this torsor trivial on $G_F^{t+}$ is $q^{\lfloor t\rfloor}$
or zero according as $u$ admits an invariant irreducible lift on
$P$ trivial on $G_F^{t+}$ or does not. The same assertion holds
with $G_F^t$ in place of $G_F^{t+}$.
\end{lemma}

\begin{proof}
Every form occurs on $P$. After tame extension make its support
pointwise fixed, and decompose it into exterior products of pairs
of independent order $p$ characters. Extend these characters to
characters of order $p$ of the field $H$ so obtained, by
reciprocity and the decomposition of $H^\times$ into the powers of
a uniformizer, the residue units and the principal units. For a
pair $\xi,\eta$ let $M/H$ be cyclic cut out by $\xi$, with
generator $\sigma$ satisfying $\xi(\sigma)=1$ in additive notation.
There is a character $\chi$ of $M^\times$ with
\[
 \chi(\sigma(x)/x)=\eta(N_{M/H}x).
\]
The right side is trivial on $H^\times$ as a function of $x$,
and hence defines a smooth character on the image of $\sigma-1$
by compactness of $M^\times/H^\times$. Extend this character
from the closed subgroup of the units through a finite quotient.
Inducing $\chi$ gives commutator $\xi\wedge\eta$, as follows by
conjugating the diagonal characters by a cyclic shift.
Take a constituent on $P$ of the tensor product over the pairs.

Let $\mathcal X_0$ be the characters trivial on the given testing
group. We also allow the trivial testing group. The torsor with
the bound, whenever nonempty, has translation group
$\mathcal X_0/Z_B$, since the testing group lies in $N$. On these
groups the conjugation action of $W_D/N_U$ is the ordinary action
of $\Gamma$, independent of the complement. We have
$H^1(\Gamma,\mathcal X_0)=0$. Indeed invariants of tame inertia
are exact by averaging on the discrete $p$-primary modules.
Every character fixed by tame inertia comes from principal units
over some finite unramified extension $H/F$. Its orbit is finite
by continuity and compactness of $P$, and the extension to $W_H$
was proved above. Pull it back by norm to a further unramified
extension $L/H$ of sufficiently large $p$-power degree to make it
trivial on the units of $F$. On the principal units of $L$
truncated at the conductor, the fixed elements of the arithmetic
Frobenius of $F$ are exactly the images of the principal units of
$F$, by uniformizer expansions. Dualizing Frobenius minus one
therefore solves the Frobenius equation at the same bound.
Surjectivity passes to $\mathcal X_0/Z_B$ by exactness for tame
inertia. Thus its first cohomology vanishes as well. For finite
$Z_B$, the kernel and cokernel of Frobenius minus one on its
tame inertia invariants have equal orders. The invariants sequence
now gives
\[
 |(\mathcal X_0/Z_B)^\Gamma|=|\mathcal X_0^\Gamma|
 =q^{\lfloor t\rfloor}
\]
for either of the two stated bounds by reciprocity.

In particular a nonempty bounded torsor has a fixed point.
A bounded lift on $P$ supplies members on $N_U$ by restriction.
Conversely twist any lift on $P$ so that a constituent on $N_U$
equals the given member. The testing group acts by scalars, so
this lift has the bound. Apply the same descent on $P$.
\end{proof}

\begin{definition}[Slope filtration]
Write $D_{\le t}$ and $D_{<t}$ for the subspaces of invariant
forms admitting the respective lifts in Lemma~\ref{count:torsor}.
\end{definition}

They are subspaces since tensor product followed by passage to
a constituent adds the forms, and bounded descent gives invariance.
The same descent works at any bound above $T$, since only the fixed
point count used nonintegrality. Put
$\epsilon_t=\mathbf1_{D_{\le t}}-\mathbf1_{D_{<t}}$.

\begin{proposition}[The sum over alternating forms]
We have
\begin{equation}\label{count:actual}
 \sum_{U\le X}\mu(0,U)A_U
 =q^{\lfloor t\rfloor}[Z^a]\frac{1}{1-Z}
 \sum_{u\in(\wedge^2 X)^\Gamma}\epsilon_t(u)
 \sum_{U\le X}\mu(0,U)Z^{\dim U+\operatorname{rk}(u\bmod U)/2}.
\end{equation}
\end{proposition}
\begin{proof}
Apply Lemma~\ref{count:torsor} to the scalar orbits remaining
after cancellation, and subtract the counts for the two bounds.
Here $u\bmod U$ means the image in $\bigwedge^2(X/U)$.
The power of $Z$ imposes the dimension bound. In particular only
forms of rank at most $2a$ matter, since deleting $\dim U$ rows
and columns decreases rank by at most $2\dim U$. The proof uses
one torsor for each embedded field. It requires no choice of a
constituent fixed for several fields simultaneously.
\end{proof}

\subsection{The leading scalar of an alternating form}\label{count:scalar}

\begin{lemma}[Uniqueness of the scalar]
Let $s$ have denominator divisible by $p$. For irreducibles on $P$
of slope at most $s$ with support characters of breaks below $s$,
the commutator form determines the scalar on the grade $s$.
\end{lemma}
\begin{proof}
A character of $P$,
without an invariance assumption, has break of denominator prime
to $p$ since it becomes invariant over a finite tame extension and
then extends by the argument at the start of the proof.
Consequently, if two irreducibles on $P$ have the same scalar
commutator form and both have slope at most $s$, with $s$ of
denominator divisible by $p$, their scalar actions at $s$ agree
provided the support characters have breaks $<s$. Indeed their
quotient up to equivalence is a character, by the twisted algebra
calculation. This observation applies after changing the base.
\end{proof}

We record some conventions for reading a scalar. Choose an
additive character $\psi_F$ trivial on $\mathfrak p_F$ and
nontrivial on $\mathcal O_F$. After a finite tame Galois extension
$H/F$ of ramification index $e_0$, choose $\varpi_H^{e_0}=\varpi_F$,
enlarging the residue field if necessary. Write $a_H\ne0$ for the
absolute trace coefficient on residues of
$\psi_H=\psi_F\circ\Tr_{H/F}$, so $a_H=e_0a_F$.

\begin{definition}[Leading coefficient]
For any finite extension $L/F$ put
$w_L=v_L(\mathfrak D_{L/F})-e(L/F)+1$, using the different ideal.
Above the last break of its normal closure the index $s$ becomes
$j=e(L/F)s-w_L$. When a scalar of slope at most $s$ has become
a character there, its last value, for integral $j$, is written
\[
 1+x\longmapsto\psi_F(\Tr_{L/F}(C x)),
 \qquad v_L(x)\ge j,\qquad v_L(C)\ge-e(L/F)s .
\]
The class of $C$ modulo elements of strictly greater valuation
than $-e(L/F)s$ is unique by the trace ideal. If $j$ is nonintegral
the character has smaller break and we take zero.
\end{definition}

\begin{lemma}[Stability under extension]
Further tame extension or passage to a compositum of elementary
abelian extensions with breaks below the grade in question preserves
the leading coefficient.
\end{lemma}
\begin{proof}
Here and below we may use a common splitting field obtained by
adjoining to $H$ elementary abelian extensions with breaks
strictly below $e_0s$. The coefficient is unchanged on further
such extension. For an unramified step this is trace on residues.
For a cyclic ramified step of degree $p$ at break $b<j$ the new
depth is $j'=pj-(p-1)b>j$. At that depth the norm on units is
given by trace through grade $j$. Indeed in the elementary
symmetric sums on $x$ all intermediate terms of degree $r$,
$1<r<p$, are sums of traces with valuations at least
$\lfloor(rj'+(p-1)(b+1))/p\rfloor>j$, and the final norm has
valuation at least $j'$. The same trace argument in a tame step
at positive depth follows directly from the valuations of the
terms of degree at least two. This proves the assertion also
over composita by using the subgroup rule at each step.
\end{proof}

\begin{definition}[The map $b_s$]
For a form $u\in D_{\le s}$ with $s>T$, $s=\ell/p^i$ in lowest
terms, $i>0$, take an invariant lift on $P$. Choose $H$ splitting
the action on $X$, and over $H$ kill all its characters by
adjoining the fields of their extensions of order $p$. Include
all conjugates, so the resulting $L/F$ is Galois. Then $P_L$
acts by a scalar which is invariant under $W_L$, hence comes from
a character on principal units. With $M=p^i$ put
\begin{equation}\label{count:digit}
 b_s(u)=\overline{\varpi_F^\ell C^M}\in k_F.
\end{equation}
\end{definition}

\begin{lemma}[Descent of the leading coefficient]
The map $b_s:D_{\le s}\to k_F$ is well defined and
$\mathbb F_p$-linear, with kernel $D_{<s}$.
\end{lemma}
\begin{proof}
The scalar on $P_L$ is invariant under $W_F$ and the
coefficient is measured with the trace from $F$, so its indicated
residue is Galois fixed. This proof of descent works also when
$p\mid f(L/F)$. The definition is independent of all choices
by uniqueness and stability of the scalar. It is $\mathbb F_p$-linear on
$D_{\le s}$ by tensoring, passage to a constituent and Frobenius
on residues. Its kernel is $D_{<s}$.
\end{proof}

\begin{lemma}[The contribution of a plane]\label{count:plane}
Let two order $p$ characters over a local field $H$ have positive
breaks $K\ge j$. Their exterior product has a lift on $P_H$ of
slope at most $K+j/p$. At $s=K+j/p$ with $p\nmid j$ its leading
coefficient, measured with a conductor one character of residue
coefficient $a_H$, satisfies
\begin{equation}\label{count:planeformula}
 \overline{\varpi_H^{pK+j} C^p}
   =-\frac{X_1^p X_2-\mathbf1_{K=j}X_1 X_2^p}{j a_H^p},
\end{equation}
where $X_1,X_2$ are the absolute residue trace coefficients of
the characters at $K,j$.
\end{lemma}

\begin{proof}
The dependent case is immediate. In the independent case induce
from the cyclic field of the first character as in
Lemma~\ref{count:torsor}, and remove integral slopes by character
twists. This process terminates by Swan integrality. The resulting
slope $x$ is nonintegral and greater than $K$, since each of the
two characters occurs in the endomorphism representation.
The inducing character $\chi$ then has Swan $m=px-(p-1)K$.
Write $w$ for a uniformizer of the cyclic field normalized by
$\overline{w^p/\varpi_H}=1$, and
$\sigma(w)/w\equiv1+cw^K\bmod\mathfrak p^{K+1}$. At grade $m-K$
the map $v\mapsto\sigma(v)/v$ induces multiplication by $(m-K)c$
to grade $m$. Since $p\nmid m-K$, the conjugation quotient of
$\chi$ has break $m-K$. It equals the pullback of the second
character and thus has break at most $j$. This proves the bound.
If $K=j$ and the leading characters are proportional over
$\mathbb F_p$, subtract a multiple of the first from the second.
The bound is then strict and the expression on the right vanishes.

On grade $j<K$ the cyclic norm acts by $z\mapsto z^p$, and on
grade $K$ by $z\mapsto z^p-c^{p-1}z$. Indeed the trace ideal
estimate above leaves only the last term below $K$, and at $K$
the linear term as well. The norm of $\sigma(w)/w$ gives the
root $c$. Thus $X_1$ is an $\mathbb F_p^\times$-multiple of
$c^{-p}$. To fix the sign take the unramified extension $H'/H$
of degree $p$, with arithmetic Frobenius $\phi$ acting trivially
on the cyclic field. Extend $\sigma$ trivially on $H'$. Write
$Q=|k_H|$ and choose $z\in k_{H'}$ with $z^Q-z=-c$. In the fixed
field of $\sigma\phi$ there is a uniformizer agreeing with
$w(1+[z]w^K)$ through relative grade $K$, by unramified descent
on that truncated ring. Its norm to $H$ divided by the norm of
$w$ has digit $z^p-c^{p-1}z$, since both norms use the powers of
$\sigma$. Dividing this digit by $c^p$ and taking absolute trace
from $k_H$ gives $(z/c)^Q-z/c=-1$. Its geometric Artin symbol on
the cyclic field is $\sigma^{-1}$ by projection of the geometric
Frobenius in $\langle\sigma\phi\rangle$. Thus $X_1=c^{-p}$.

Except in the vanishing case the norm calculation gives break
$j$ for the pullback, so $m=K+j$. Write
$C\equiv[\gamma]w^{-pK-j}$ to leading order. The last absolute
coefficient of $\chi$ is $-a_H\gamma c^{p-1}$, since for the
minimal polynomial $g$ of $w$ the leading term of $g'(w)$ is
$-c^{p-1}w^{(p-1)(K+1)}$ and
$\Tr(w^{p-1}/g'(w))=1$. Comparing on grade $j$
in the conjugation equation yields
\[
 -a_H\gamma j c^p=X_2^{1/p}-\mathbf1_{K=j}X_2 c^{p-1}.
\]
Taking the $p$-th power gives \eqref{count:planeformula}.
\end{proof}

\begin{lemma}[Possible least slopes]
Let $u$ have rank $2b\le 2a$. If the least slope of an invariant
lift exceeds $T$, it has the form $s=\ell/p^i$ with
$1\le i\le b$, $p\nmid\ell$ and
\begin{equation}\label{count:confine}
 p^iT<\ell<(p^i+1)T.
\end{equation}
\end{lemma}
\begin{proof}
Invariant lifts exist by the proof of Lemma~\ref{count:torsor}
without a bound. Their dimension is $p^b$, so Swan integrality gives
a least slope with denominator dividing $p^b$. Above $T$ it cannot
be integral, by removal of the leading scalar.
Choose a rational $A<T$ arbitrarily close to $T$ with numerator
and denominator prime to $p$. Over a tame splitting $H$ with
$e_0 A$ integral and after residue enlargement take a totally
ramified elementary abelian extension of degree $h=p^{i-1}$
at the single break $e_0 A$ (take $H$ for $h=1$).
Indeed the characters of order $p$ give every residue coefficient
at this grade, as follows from the $p$-th power map on units
below $e_0T$. Choose $i-1$ independent coefficients.
In units divided by $e_0$ the new slope is $A+h(s-A)$, of
denominator divisible by $p$ even in actual units. The support
characters have breaks at most $A+h(T-A)$. Decompose the
restricted form into planes on them. By Lemma~\ref{count:plane}
their product has slope at most $(1+1/p)(A+h(T-A))$. A larger
slope of the restriction would be that of a character on wild
inertia, which is impossible by its denominator. Let $A$ tend
to $T$ to obtain $\ell\le(p^i+1)T$. Equality contradicts
$p\nmid\ell$.
\end{proof}

\begin{lemma}[The boundary pairing]\label{count:boundary}
Let $s=\ell/M$ satisfy \eqref{count:confine}, $M=p^i$, $p\nmid\ell$.
There is an extension of $b_s$ to an $\mathbb F_p$-linear map on
$(\bigwedge^2 X)^\Gamma$ with the following prescription. On the
invariants of the sum
\[
 \sum_{K\ge j>0,\ MK+j\le\ell} X_{\le K}\wedge X_{\le j},
\]
where $K,j$ run through the positive breaks of $X$ and the filtration is by breaks, take zero on
strict inequalities and
\[
 -\frac{X_1^M X_2-\mathbf1_{K=j}X_1 X_2^M}{e_0j\,a_H^M}
\]
on the boundary, with $X_1,X_2$ the coefficients on grades
$e_0K,e_0j$ over the tame splitting $H$.
\end{lemma}

\begin{proof}
Put $A=\ell/(M+1)$. We may take $e_0 A$ integral and prime to
$p$. The expression is well defined on the indicated sum by
choosing a filtered basis, since lowering either grade gives zero
and the equal-grade expression is alternating. The boundary
denominator is a unit since $p\nmid\ell$. With compatible roots of the uniformizer, a
further tame extension of index $r$ multiplies both coefficients
and $a_H$ by $r$, and $e_0$ changes by the same factor. The
expression is equivariant since the total exponent on the
uniformizer at the boundary is $e_0\ell$. Thus on invariants it
takes values in $k_F$. We need only prove agreement on the
intersection with $D_{\le s}$.

In the rest of the proof scale $A,K,j,s,\ell$ by $e_0$. For each
$l=1,\ldots,i$ choose a totally ramified elementary abelian field
$J/H$ of degree $h=p^{l-1}$ at the single break $A$ as above.
Let $\overline{\varpi_J^h/\varpi_H}=1$. Write $S(z)$ for the
norm polynomial on grade $A$. It is a monic additive polynomial
of degree $h$ with $S_1\ne0$, by iteration of the cyclic
calculation, using compatible leading uniformizers. For $h=1$
use $S(z)=z$. Below $A$ the graded norm is $z\mapsto z^h$.
Above $A$ on grade $K'=A+h(K-A)$ going to grade $K$ it is
$z\mapsto S_1z$ by the trace computation, since the same linear
coefficient is obtained at $A$ and above $A$ in each step.
The conductor one character
$\psi_J=\psi_H\circ\Tr_{J/H}(\varpi_J^{-(h-1)A}\cdot)$
has residue coefficient $a_H S_1$ by the same calculation.
Thus on characters the transformations below, at and above
$A$ are respectively
\[
 x\longmapsto x^{1/h},\qquad
 x\longmapsto S^*(x)=\sum_{\nu=0}^{l-1}
          (S_{p^\nu}x)^{p^{-\nu}},\qquad x\longmapsto S_1x.
\]

Use the detecting slope $s_*=A+A/p$ over $J$. Each plane of the
given decomposition after restriction has a lift through $s_*$
by Lemma~\ref{count:plane}. For $K>A$ one has $j<A$ and
\[
 pK'+j=pA+p^l(K-A)+j\le(p+1)A
\]
with strict inequality for $l<i$. For $K\le A$ equality requires
$K=j=A$. The original lift restricts with slope at most
$A+h(s-A)$, strictly less than $s_*$ for $l<i$ and bounded by
$s_*$ for $l=i$. Since $p\nmid A$, its scalar at $s_*$ agrees
with that of the plane product by the character observation at
the beginning of this subsection.

Put $M_l=\sum_{K=j=A}(X_1^{p^l}X_2-X_1X_2^{p^l})$. For $l<i$
the plane product has zero leading coefficient. In
\eqref{count:planeformula} substitute $S^*(X_1),S^*(X_2)$ and
raise to $h$. The indices of the Frobenius powers in the two
factors now range from $1$ to $l$ and from $0$ to $l-1$.
The unique pair at distance $l$ contributes $S_1^{ph}M_l$
to the numerator, and every other term is a multiple of a
Frobenius power of a previous $M_{l'}$ or zero. Hence $M_l=0$
successively for $l<i$. For $l=i$ the equal grades contribute
$-M_i/(A a_H^M)$, and the distinct boundary grades contribute
\[
 -\frac{(S_1 X_1)^{ph}(X_2^{1/h})^h}{j(a_HS_1)^{ph}}
   =-\frac{X_1^M X_2}{j a_H^M}.
\]
For comparison with \eqref{count:digit} the coefficient relative
to $\psi_J$ is $\varpi_J^{(h-1)A}C$ on a common splitting.
Since $s_*+(h-1)A=hs$ at $l=i$, the residue on the left of
\eqref{count:planeformula} raised to $h$ is
$\overline{\varpi_H^\ell C^M}$ in the scaled notation.
The required common field may be taken elementary over $H$ since
the plane entries over $J$ are restrictions of characters from
$H$, and changing extensions of the wild characters requires
at most additional unramified fields. This proves agreement and
linear extension completes the proof.
\end{proof}

\begin{definition}[The extended maps]
Take all $s\ge t$ on the finite list \eqref{count:confine} with
$1\le i\le a$ and extend the maps by Lemma~\ref{count:boundary}.
For a product $\omega$ of additive characters applied to these maps put
\begin{equation}\label{count:series}
 D_X(\omega;Z)=
 \sum_{u\in(\wedge^2 X)^\Gamma}\omega(u)
 \sum_{U\le X}\mu(0,U) Z^{\dim U+\operatorname{rk}(u\bmod U)/2}.
\end{equation}
\end{definition}

\begin{lemma}[Reduction to finite Fourier inversion]
The sum in \eqref{count:actual} vanishes if
$[Z^a]\bigl(D_X(\omega;Z)/(1-Z)\bigr)=0$ for each such $\omega$.
\end{lemma}
\begin{proof}
For forms of rank at most $2a$ the equations $b_s=0$ for $s>t$
cut out $D_{\le t}$. Indeed a larger minimum fails the equation
at that minimum. Adding $s=t$ if present cuts out $D_{<t}$.
Additive Fourier inversion expresses $\epsilon_t$, on these ranks,
as a linear combination of the characters $\omega$. Substitution in
\eqref{count:actual} proves the assertion.
\end{proof}

\subsection{The tame modules and their forms}\label{count:modules}
We describe the modules needed to compute \eqref{count:series}.
All dimensions without a subscript are over $\mathbb F_p$.

\begin{lemma}[Simple tame modules]
An absolutely simple tame module is determined by its inertia orbit
and the eigenvalue of the returning Frobenius. Duality negates the
inertia weights and inverts this eigenvalue.
\end{lemma}
\begin{proof}
Over $\overline{\mathbb F}_p$ an absolutely simple tame module
is specified by an orbit of $x\mapsto qx$ on the fractions
$(\mathbb Q/\mathbb Z)_{p'}$ of order prime to $p$, and a
nonzero scalar $\lambda$. The inertia lines run once through
the orbit and the returning Frobenius acts by $\lambda$.
Indeed on a chosen weight space take an eigenvector of the
returning operator and use simplicity. Let $s$ denote the length
of this orbit in the calculations below. A simple module over
$\mathbb F_p$ corresponds to an orbit of length $r$ under
$(x,\lambda)\mapsto(px,\lambda^p)$ on these data. Its dimension
is $rs$, its endomorphism field has size $p^r$, and duality sends
the data to $(-x,\lambda^{-1})$. These assertions follow by
scalar extension and finite field descent, since finite division
rings are fields. An absolutely self-dual module is orthogonal
if $s=1$. For $s>1$ it requires $-x=q^{s/2}x$ and $\lambda=\pm1$.
Pairing opposite lines shows that the sign $-1$ gives the
symplectic case.
\end{proof}

\noindent
Call a grade $0<K<T$ \emph{ordinary} if $K$ has denominator and
numerator prime to $p$ in lowest terms. The grade $T$ is terminal.

\begin{lemma}[Multiplicity of a tame type]
Let $b$ be the length of the $p$-orbit of a weight, $c=(b,f)$ and
$s=b/c$. Each ordinary grade on this orbit contributes $f/c$
copies of every retained simple type on it, for a total of $efs$.
The terminal grade contributes a single line.
\end{lemma}
\begin{proof}
Over a tame splitting of index $e_0$ containing $\mu_p$, the
order $p$ characters at grades $0<K<T$ give the full residue
space for $e_0K$ integral and prime to $p$, and zero for
$p\mid e_0K$. This follows by
duality from the $p$-th power map below $e_0 T$, where the initial
term of a power is the Frobenius of the first digit in the depth
divided by $p$. At $T$ there is one line, since the power map from
depth $e_0T/p$ induces $z\mapsto z^p+c z$ with kernel of size
$p$ supplied by $\mu_p$. We call this the terminal line.
On an ordinary grade, inertia acts by the inverse of its character
on $\varpi_H^{e_0K}$, and a lift of arithmetic Frobenius fixing
$\varpi_H$ acts by $q$-th power on the coefficient.

The following detail is necessary when the residue degree of
the tame splitting is divisible by $p$. Group the simple types
by the $p$-part $d_0$ of $s$. Over the unramified field $E/F$
of degree $d_0$, each absolute type in this group splits into
$d_0$ mutually distinct types with disjoint inertia supports,
of dimension $s/d_0$, permuted cyclically. The returning scalar
is unchanged. No other absolute type supplies any of them.
The entire isotypic space of a restricted type in the order $p$
character group, together with its translates, is induced from
that space and is semisimple for the original action. Indeed
each simple summand induces to a simple module by the disjoint
supports. This argument applies at every break. Over $E$ the
finite actions in question have order prime to $p$. We may
therefore use a common splitting of degree prime to $p$ over
$E$ for this group of types, and project the full graded spaces
to the required types by averaging. This also computes the
grades of $X$, since taking the given isotypic socle commutes
with extending scalars, being a kernel of linear equations.

For clarity, if $b$ is the length of the $p$-orbit of the
fraction of a grade, put $c=(b,f)$, so $s=b/c$. Each ordinary
grade on that orbit contributes $f/c$ copies to the multiplicity
of every retained simple of this orbit. In fact on tensoring
the residue field with $\overline{\mathbb F}_p$ the embeddings
are indexed by successive $p$-powers, and Frobenius advances by
$f$ positions. The $f$ cycles run $f/c$ times through the
$c$ different $q$-orbits. On each cycle the returning shift has
each required eigenvalue once, since the splitting residue degree
can be taken to be a multiple of $s$ with quotient prime to $p$
and divisible by all required eigenvalue orders. There are $be$
ordinary grades on that orbit. Indeed from $0<K<T$ delete the
$p$-multiples of the grades $0<K<T/p$ with denominators prime
to $p$. Multiplication by $p$ permutes the fractions and
$T-T/p=e$. The multiplicity in all ordinary grades is thus $efs$.
\end{proof}

\begin{lemma}[Trace pairing]
For semisimple $Y$ built from the types of $X$, the additive
characters of $(\bigwedge^2 Y)^\Gamma$ are represented by invariant
alternating forms on $Y$. On distinct boundary grades the pairing
is a residue trace, and on an equal grade one takes its alternating part.
\end{lemma}
\begin{proof}
For a semisimple module $Y$ of the types in $X$, an additive
character of $(\bigwedge^2Y)^\Gamma$ is described by an invariant
alternating form on $Y$, with the following precise evaluation.
Work in each group indexed by $d_0$ separately, since duality
preserves $d_0$. The sum of the $d_0$ Frobenius translates maps
the $\Gamma_E$-invariant bivectors onto the $\Gamma$-invariant
ones, with kernel the differences by Frobenius. Indeed over
$\overline{\mathbb F}_p$ the unordered dual pairs of restricted
absolute types have cycles of length $d_0$, as $d_0$ is odd, and
one can choose one preimage component per cycle. Pull back the
character by this sum. By averaging for the prime-to-$p$ action
it is given by a unique $\Gamma_E$-invariant alternating form,
necessarily $\Gamma$-invariant by uniqueness. Conversely such
a form evaluates the character on a preimage. In particular
the pairing on a mixed block is a multiplicity matrix trace
followed by the field trace to $\mathbb F_p$, with multiplier
$s/d_0$ up to the sign of the pairing. This is seen by taking
one restricted absolute component in each cycle. The multiplier
is a unit and the field trace pairing is perfect.

On the blocks prescribed in Lemma~\ref{count:boundary} this
description gives the full residue trace pairing on the auxiliary
splitting restricted to the selected dual types. Indeed summing
the $d_0$ translates of the formula on a preimage takes the
residue trace from $E$ to $F$. Averaging over the splitting
over $E$ divides its trace by a degree prime to $p$. Hence a
nonzero frequency at a distinct boundary pair has the form
\[
 (x,y)\longmapsto \Tr_{k_H/\mathbb F_p}
                         (\alpha x^{p^i}y),\qquad
 \alpha\in k_F^\times,
\]
and on an equal grade take its alternating part. Here the
exponent of the additive character is written in $\mathbb F_p$.
The formula on the terminal line is obtained by restriction.
For several frequencies on one pair use the same splitting for
all of them. This computation uses trace on the preimage even
if $p\mid d_0$.
\end{proof}

\subsection{Products on the multiplicity spaces}\label{count:products}
Use $D_Y$ as in \eqref{count:series}, with the frequency specified
by a form as above. It factors over the duality orbits of simple
modules, since the submodule lattice and the invariant bivectors
both separate over these orbits.

\begin{lemma}[Hyperbolic summands]
First, a hyperbolic summand $M^*\oplus M$ of the form may be
replaced by the zero form on $M$, keeping the rest $R$ unchanged.
\end{lemma}
\begin{proof}
A submodule $U$ with nonzero projection to the hyperbolic
summand contributes zero because the frequency is nontrivial on invariant
bivectors killed by passage modulo $U$. Pair a simple summand of
$U$ having nonzero projection with a dual partner and use the
nonzero trace weights above. For $U\le R$ put $Y=M\oplus R$
and write a bivector in blocks
$A\in\bigwedge^2 M^*$, $L:M\to Y$, $C\in\bigwedge^2Y$,
all equivariant. If $A\ne0$, split off its nonsingular part
and eliminate the corresponding mixed columns by translating
$C$. This translation in the $R,R$ block depends only on the
columns into $R$. Summation of the trace character on the
eliminated columns into $M$ therefore gives zero. If $A=0$ the
exponent is $\dim J+\operatorname{rk}(C\bmod J)/2$ with
$J=U+\operatorname{im} L$. For fixed $C,J$, inversion on the
image gives the coefficient
\[
 \sum_{U\le W\le J\cap R}\mu(0,U)\mu(W,J)
                    |\Hom_\Gamma(M,W)|=\mu(0,J).
\]
Indeed summing the character over all maps into $W$ gives zero
unless $W\subset R$, by projection to a simple summand. This
proves the replacement rule.
\end{proof}

\begin{lemma}[Distinct duals]
For distinct simple duals of dimension $d'$ with endomorphism
field of order $Q$, multiplicities $L_1,L_2$, and pairing rank
$v$ on multiplicities, the product is
\begin{equation}\label{count:rect}
 \prod_{0\le j<L_1+L_2-v}(1-Q^jZ^{d'}).
\end{equation}
\end{lemma}
\begin{proof}
By the replacement rule it suffices to take $v=0$. For a
subspace $U_1$ of the first multiplicity space let $I$ be the
image in the second of the rectangular tensor after projection
modulo $U_1$. The exponent divided by $d'$ is then
$\dim U_1+\dim(U_2+I)$, using dimensions over the endomorphism
field. Summation against $\mu(0,U_2)$ kills $I\ne0$. There
remain $Q^{L_2\dim U_1}$ tensors. The two Gaussian binomial
products give \eqref{count:rect}.
\end{proof}

For a self-dual simple of dimension $d'$, the matrices on the
multiplicities are alternating, symmetric or Hermitian as the
simple has orthogonal, symplectic or unitary type. Indeed tensor
the duality of the simple with the complementary symmetry on
multiplicities. In the unitary case one can change skew-Hermitian
to Hermitian by multiplying by a scalar negated by the involution.
Set $x=Z^{d'/2}$ using a formal square root if necessary,
let $Q$ be the order of the endomorphism field and put
$B=0,1,1/2$, respectively. The matrix space in size $h$ has
order $Q^{g(h)}$, where $g(h)=h(h-1)/2+Bh$.

\begin{lemma}[Self-dual types]
For multiplicity
$L$ and frequency with radical dimension $R$ and nonsingular
part $H$, we claim the product is
\begin{equation}\label{count:rad}
 P_R(x) D_H(Q^Rx),\qquad
 P_R(x)=\prod_{j=0}^{R-1}(1-Q^j x)(1+Q^{j+B}x).
\end{equation}
Here $D_H$ uses the ordinary matrix rank as exponent of $x$
and adds twice the dimension of the subspace in the inner sum.
\end{lemma}

\begin{proof}
Evaluate at $x=Q^{-n}$ for arbitrarily large $n$.
With a subspace $U$ of dimension $u$, count maps from a space
of dimension $n$ into the kernel of the matrix modulo $U$,
so the outside factor is $x^{L+u}$. If the annihilator of their
image is $J\supset U$ of dimension $z$, the number of maps
with this image is $\prod_{j=0}^{L-z-1}(Q^n-Q^j)$. The sum
over matrices is zero unless $U$ is in the radical and $J$
is totally isotropic, since the allowable matrices are precisely
those whose projection modulo $U$ is supported in $J/U$.
In the remaining case their number is
$Q^{g(L)-g(L-u)+g(z-u)}=Q^{g(z)+u(L-z)}$. Summing over $U$
by the Gaussian binomial formula gives
\[
 \sum_{J\ {\rm isotropic}} Q^{g(z)}x^z
    \prod_{j=0}^{L-z+\dim(J\cap\operatorname{rad})-1}(1-Q^jx).
\]
This is now a polynomial identity. If the projection to $H$
has dimension $i$ and the intersection with the radical has
dimension $j$, the number for each isotropic projection is
$\genfrac{[}{]}{0pt}{}{R}{j}_Q Q^{i(R-j)}$, by counting graphs.
Using $g(i+j)=g(i)+g(j)+ij$ and summing over $j$ proves
\eqref{count:rad}.

Thus the zero form gives $P_L$. At rank $2v$ use $P_{L-v}$
by removing hyperbolic planes. In the nonsplit symmetric case
replace the last plus sign by a minus, since the anisotropic
plane contributes $(1-x)(1-Qx)$ by the isotropic sum. At rank
$2v+1$ use $P_{L-v-1}(1-Q^{L-v-1}x)$ by the same calculation
for a line. Here we used the elementary classification of forms
over finite fields of odd characteristic.
\end{proof}

\begin{corollary}[Restriction of a form]
If $Y'\subset Y$ and the form is restricted,
then
\begin{equation}\label{count:divide}
 D_Y/D_{Y'}\ \text{is a polynomial of degree at most }
                                      \dim Y-\dim Y'.
\end{equation}
\end{corollary}
\begin{proof}
Add one simple at a time. In the self-dual case rank
increase two splits off a hyperbolic plane, and for increase
zero the nonsingular part is unchanged. For increase one use
the two parities in the displayed products. An old terminal
minus sign in the nonsplit symmetric case gives the same factor
as the next ordinary minus factor. These verifications give a
quotient of degree at most two in $x$.
\end{proof}

\subsection{Ordinary products on inertia orbits}\label{count:orbits}
In multiplying the factors we can include all simple types,
working coefficientwise through degree $a$. A type of dimension
$>2a$ affects none of these coefficients by the products just
proved, and only finitely many simple types occur in each
bounded dimension. For a $p$-orbit of fractions of length $b$
keep $c=(b,f)$ and $s=b/c$. Suppose first that the frequency
is zero and the multiplicity is $L$ throughout the orbit.

\begin{lemma}[Distinct inertia orbits]
If the negative orbit is different, of multiplicity $L'$, the
joint product is
\begin{equation}\label{count:nondual}
 \frac{1-p^{c(L+L')} Z^b}{1-Z^b}.
\end{equation}
\end{lemma}
\begin{proof}
Choose one $q$-orbit. The returning parameters $\lambda$
are taken modulo $p^c$-power. An orbit of length $h$ gives
dimension $bh$ and endomorphism field size $p^{ch}$. Apply
\eqref{count:rect} and the identity
$\prod_h(1-y^h)^{n_h}=(1-p^c y)/(1-y)$ for the numbers $n_h$
of these orbits, by counting $p^{cn}-1$ fixed points of the
$n$-th iterate. The product telescopes.
\end{proof}

\begin{lemma}[Self-negative inertia orbits]
For a self-negative orbit the product is
\begin{equation}\label{count:selfdual}
 1\quad(b=1),\qquad
 \frac{1+p^{cL} Z^{d_1}}{1+Z^{d_1}}\quad(b=2d_1>1).
\end{equation}
\end{lemma}
\begin{proof}
We give details also for the change made below at one grade.
If $b=2d_1$ and $s$ is odd, $c$ is even. Write $Q=p^{c/2}$ and
$y=Z^{d_1}$. The returning parameter modulo rational conjugacy and
duality is acted on by $\lambda\mapsto\lambda^{-Q}$, since
negation takes a $q$-orbit to its $p^{c/2}$-translate. An orbit
of even length $h$ gives distinct duals of dimension $d_1h$ and
one of odd length a unitary type of dimension $2d_1h$. The
endomorphism field in the first case and its fixed field in
the second have order $Q^h$. The factors, for $0\le j<2L$,
are $1-((-1)^jQ^jy)^h$ by \eqref{count:rect} and
\eqref{count:rad}. The fixed point counts $Q^n-(-1)^n$
give product $(1-(-1)^jQ^{j+1}y)/(1+(-1)^jQ^jy)$ at index
$j$. More generally the product through $0\le j<D$ is
$(1+(-1)^D Q^D y)/(1+y)$, proving the assertion for $D=2L$.

For $b=1$ or $s$ even put $Q=p^c$, $w=Z^b$. In the latter
case $c\mid d_1$. The parameters are taken modulo $Q$-power
and inversion. Away from $\lambda=\pm1$ they correspond to
orbits of $\lambda+\lambda^{-1}$ of length $h$, giving distinct
duals of dimension $bh$ or a unitary simple of dimension $2bh$,
with field and fixed field size $Q^h$, respectively. At index
$j<2L$ the factors are $1-(Q^jw)^h$ for distinct duals and
$1-(-1)^j(Q^jw)^h$ in the unitary case. Writing $z=Q^jw$, their
product over these orbits is
\[
 (1-Qz)/(1-z)^2\quad(j\ \text{even}),\qquad
 (1-z)^{-1}\quad(j\ \text{odd}).
\]
Indeed the two fixed counts over $\mathbb F_{Q^n}$ are
$(Q^n-3)/2$ and $(Q^n-1)/2$, from the multiplicative group and
the kernel of the quadratic norm, with the two endpoints removed.
Take their sum or difference in the logarithm of the product.
At $b=1$ both endpoints contribute $1-Q^{2j}w$ for
$0\le j<L$, cancelling the preceding products. At $s$ even
the first endpoint contributes the same factors and the second
contributes $(1-Q^j Z^{d_1})(1+Q^{j+1}Z^{d_1})$ for $0\le j<L$.
This gives \eqref{count:selfdual}.
\end{proof}

\subsection{Summation over ordinary grades}
Put $X_0=q^{2e}$ and $z=q^{-1}$. For $0<B\le T$ let
$D_{\le B}^{\,0}(Z)$ denote the product at zero frequency on
the ordinary grades through $B$, omitting the terminal line.
On $\mathbb R/\mathbb Z$ put
\[
 \begin{gathered} c_B(x)=\#\{y:B<y\le B/p+e,\ y\bmod1=x\},\\
 W(x)=z^{c_B(x)+c_B(-x)},\qquad
 W_N(x)=\prod_{j=0}^{N-1}W(p^jx).\end{gathered}
\]
For $N\ge1$ write
\[
 S_N=\sum_{p^Nx=x}W_N(x)-\sum_{p^Nx=-x}W_N(x).
\]

\begin{lemma}[Logarithm of the ordinary product]
For every $N\ge1$,
\begin{equation}\label{count:gridlog}
 N[Z^N]\log D_{\le B}^{\,0}=-X_0^N S_N/2-1 .
\end{equation}
\end{lemma}
\begin{proof}
On a $p$-orbit $O$ of length $b$ the number of ordinary
grades strictly above $B$ is $H(O)=\sum_{x\in O}c_B(x)$.
To count them subtract from $(B,T)$ the $p$-multiples of the
grades in $(B/p,T/p)$ with denominators prime to $p$.
Translation by $e$ gives the asserted endpoint convention.
The multiplicity left is $L=(f/c)(be-H(O))$.
For distinct negative orbits \eqref{count:nondual} contributes
to the logarithm times $N$ precisely when $b\mid N$, giving
$-b(X_0^N W_N(x)-1)$. For a self-negative orbit of length $2d_1$
use \eqref{count:selfdual}: its contribution when $d_1\mid N$
is $d_1(-1)^{N/d_1+1}(X_0^N W_N(x)-1)$. Reflection gives the
same weight on the two half-orbits. The two fixed point sets
have orders $p^N-1$ and $p^N+1$, giving \eqref{count:gridlog}.

In particular for $B=T$ we get $(1-Z)/(1-X_0Z)$.
Adding the terminal line multiplies by $1-X_0Z$ by
\eqref{count:rect} or \eqref{count:rad}, since the multiplicity
of each one-dimensional type is $ef$ before adding it.
This proves $D_X(1;Z)=1-Z$ through degree $a$.
\end{proof}

Now let $B<T$ be ordinary with $\beta=B\bmod1$ satisfying
$p^I\beta=-\beta$ for some $I>0$. Its orbit $O$ has length
$b=1$ or $b=2d_1$, and in the latter case $d_1\mid I$.
Write $H=H(O)$ and put
$u_0=z^{2H/b}$, $v_0=z^{(2H+1)/b}$. Cut the circle at the
points of $O$ and on functions constant on the open arcs set
\[
 (Ag)(y)=\sum_{px=y}W(x)g(x)
\]
for interior $y$. This gives an operator on these functions,
since each discontinuity maps to a cut. It commutes with
reflection. Its restriction $A_-$ to the odd functions acts
on a space of dimension $d_1-1$ if $b=2d_1$, as just two arcs
are reflection invariant. The odd space is zero if $b=1$.

\begin{lemma}[The ordinary product at a cut]
With $B$ as above,
\begin{equation}\label{count:grid}
 \frac{D_{\le B}^{\,0}}{1-Z}=
 \begin{cases}
 (1-X_0v_0 Z)^{-1},& b=1,\\[2pt]
 \det(1-X_0ZA_-)\dfrac{1+(X_0u_0 Z)^{d_1}}
                            {1-(X_0v_0 Z)^b},& b=2d_1 ,
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
We claim that for $b=2d_1$
\[
 S_N/2=\tr(A_-^N)+
 d_1\mathbf1_{d_1\mid N}(-1)^{N/d_1}u_0^N-
 b\mathbf1_{b\mid N}v_0^N,
\]
and for $b=1$ that $S_N/2=-v_0^N$. Indeed take the traces
of $A^N$ and of its composite with reflection. A contributing
inverse branch on an arc is a contraction of the closed interval
into itself, increasing in the first case and decreasing in
the second. Its constant weight is the product at its unique
fixed point, taken on the indicated side at an endpoint.
Thus interior fixed points occur once. Fixed cuts occur on both
sides in the first trace, and a decreasing contraction cannot fix
an endpoint. As points of the two grids the cuts for $b=2d_1$
occur for $b\mid N$ and $N\equiv d_1\bmod b$, respectively,
each with weight $u_0^N$. Each one-sided weight in the first
trace is $v_0^N$, since one additional factor $z$ occurs per
orbit at one of the opposite lower endpoints. The upper
endpoints are off the orbit since $B/p+e$ has denominator
divisible by $p$. For $b=1$ the point contributions cancel
and the two sides of the single arc again have weight $v_0^N$.
Taking half the trace difference proves the claim. Substitution
in \eqref{count:gridlog} and exponentiation give the stated product.
\end{proof}

\subsection{The nonzero frequencies}\label{count:nonzero}
In a product of characters of the maps $b_s$ combine repetitions.
For each denominator $p^i$ with a nonzero frequency retain
the least corresponding numerator $\ell_i$. Write $J$ for the
nonempty set of such $i$, $k=\max J\le a$ and
\[
 B=\min_{i\in J}\frac{\ell_i}{p^i+1},\quad
 r(K)=\min_{i\in J}(\ell_i-p^iK),\quad
 J_K=\{i\in J:\ell_i-p^iK=r(K)\},\quad I=\max J_B .
\]

\begin{lemma}[Removal of higher grades]
The grade $B$ is ordinary. After removal of the grades above $B$,
the product for the remaining grades with the restricted frequency
agrees with the original product up to multiplication by a
polynomial of degree at most $k-I$.
\end{lemma}
\begin{proof}
Then $B$ is ordinary, $r(B)=B$, and $0<r(K)<B$ for $B<K\le T$.
For each ordinary $K>B$, and also at $T$, the partner $r(K)$
is ordinary since each $\ell_i$ is prime to $p$. Every type of
the corresponding dual orbit needed for the product occurs
there. Choose an equivariant splitting by grades of $X$.
Lemma~\ref{count:boundary} and \S\ref{count:modules} show that
the frequency form is zero between grades $K\ge j$ if $j<r(K)$.
At $j=r(K)<K$ it pairs the residue space by trace with
\begin{equation}\label{count:additive}
 x\longmapsto \sum_{i\in J_K}\alpha_i x^{p^i},
                  \qquad \alpha_i\ne0,
\end{equation}
restricted on the terminal line at $K=T$. At $K=j=B$ it uses
the alternating part. Larger numerators of the same denominator
are strictly zero on these blocks.

For increasing $K>B$ the partners decrease strictly. At each
such $K$ retain complementary spaces to the two kernels of the
boundary pairing. The retained high spaces and their retained
partners pair by a triangular matrix with nonsingular diagonal.
All partners pair trivially with all grades $\le B$. Hence the
selected spaces split off as a hyperbolic space, by adding
partner coordinates to eliminate the alternating form on
the high spaces. Orthogonal projection off this summand changes
the remaining low vectors only by partner coordinates. The
replacement rule in \S\ref{count:products} now leaves all grades
$\le B$ with their original form, enlarged by the sum of the
left kernel dimensions from the high grades, with unspecified
pairings. At grade $K>B$ the left kernel dimension is at most
$\max J_K-\min J_K$, by taking inverse Frobenius of order
$\min J_K$ in \eqref{count:additive} and counting roots.
Indeed on a common prime-to-$p$ splitting over the field $E$
of \S\ref{count:modules}, the partner contains the full dual
isotypic spaces, so restriction loses no other dimension.
This applies at $T$ by restriction to a line. The minimizing
indices increase weakly as $K$ increases, and hence the total
loss is at most $k-I$. By \eqref{count:divide} this costs at
most $k-I$ in degree.
\end{proof}

\begin{proposition}[Nonzero frequencies]
For each nonzero frequency $\omega$, the series $D_X(\omega;Z)/(1-Z)$
agrees through degree $a$ with a polynomial of degree at most $k-1$.
\end{proposition}
\begin{proof}
It remains to insert the form on grade $B$. On the full space
of this grade in $X$ let the dimension of its radical be $R$.
Then
\[
 0<R\le2I.
\]
In fact the residue equation
$\sum_{i\in J_B}(\alpha_i x^{p^i}-(\alpha_i x)^{p^{-i}})=0$
becomes a separable additive polynomial of degree $p^{2I}$
after taking the $p^I$-th power. Its nonzero solution space
over the algebraic closure is stable by inertia and Frobenius.
It has a nonzero fixed subspace for the $p$-part of the finite
cyclic action of residue Frobenius over $E$. Thus a nonzero
solution is present over a sufficiently large prime-to-$p$
residue extension of $E$. Enlarging this splitting multiplies
all trace weights by a common prime-field unit, leaving the
equation unchanged. A simple submodule of the kernel occurs
among the selected types since $2I\le2a$. The upper bound follows
by the same restriction to complete dual isotypic spaces as above.

Use the notation of \eqref{count:grid} and set
\[
 m=f/c,\qquad L=m(be-H),\qquad D=2L-m.
\]
On this orbit the ordinary multiplicities through $B$ are $L$,
and those at $B$ are $m$. Write $j$ for the radical multiplicity
on a simple, so the rank on its multiplicities is $m-j$.
Both sides of a distinct dual pair have the same $j$.
We compute the factor for this orbit in place of
\eqref{count:selfdual}. For distinct duals and unitary types
the old range of indices $0,\ldots,2L-1$ becomes
$0,\ldots,D+j-1$ by \eqref{count:rect} and \eqref{count:rad}.
For alternating multiplicity matrices use the even indices in
this range, with $D+j$ even.

If $b=1$, $X_0v_0=p^D$. For $D$ even start with the product
at multiplicity $D/2$, equal to one. The additional factors
have total degree $R/2$ and contain $1-p^D Z$ since every nonempty
addition starts at the even index $D$. If $D$ is odd both
endpoint radical multiplicities are odd. Start at multiplicity
$(D-1)/2$. The first additional index at every orbit gives the
product $1-p^D Z$, using the even-index formula in
\S\ref{count:orbits} with the two endpoints included.
The remaining factors have degree $R/2-1$, since the endpoints
use $(j-1)/2$ additional indices. Hence the denominator of
\eqref{count:grid} cancels with remaining degree at most $R/2-1$.

Suppose $b=2d_1$ and write $y=Z^{d_1}$. If $s=b/c$ is odd
take $Q=p^{c/2}$. Before adding the $j$ extra indices the
product is $(1+(-1)^D Q^D y)/(1+y)$ by \S\ref{count:orbits}.
The extra indices have total degree $R/2$ in $Z$ and include
a factor divisible by $1-(-1)^D Q^D y$ since $R>0$.
Their product with the preceding one is thus
\begin{equation}\label{count:tie}
 \frac{1-(X_0v_0Z)^b}{1+Z^{d_1}}\,P(Z),
 \qquad \deg P\le R/2-d_1,
\end{equation}
using $(X_0v_0Z)^b=Q^{2D}y^2$.

If $s$ is even then $m$ is odd, since $s$ and $m$ are coprime.
Take $Q=p^c$ and $M_0=(D-1)/2$. Start at multiplicity $M_0$,
with product $(1+Q^{M_0}y)/(1+y)$. At $\lambda=1$ the radical
multiplicity $j_+$ is odd by alternation. Its first additional
factor is $1-Q^{2M_0}y^2$. At $\lambda=-1$ retain the first
factor $1-Q^{M_0}y$ corresponding to rank $m$ on the symmetric
multiplicities. This factor persists at rank $m-j_-$. At even
rank there is a full additional position, with a possible sign
change only in its plus factor. At odd rank it follows from
the odd rank formula of \S\ref{count:products}. The remaining
orbits at the first additional index contribute
$(1-Qw)/(1-w)^2$ with $w=Q^{2M_0}y^2$. Multiplying gives
$(1-Q^D y^2)/(1+y)$. The remaining factors at the endpoints
have degrees $d_1(j_+-1)$ and at most $d_1j_-$ by
\eqref{count:rad}. The others contribute half their radical
dimension. This gives \eqref{count:tie} again, since here
$(X_0v_0Z)^b=Q^D y^2$.

For $b=2d_1$ divide out the ordinary orbit factor
$(1+(X_0u_0 Z)^{d_1})/(1+Z^{d_1})$ from \eqref{count:grid} and
insert \eqref{count:tie}. The resulting degree is at most
$d_1-1+R/2-d_1=R/2-1$, as for $b=1$. All the products are
understood through degree $a$. Restoring the discarded high
dimensions by \eqref{count:divide} shows that
$D_X(\omega;Z)/(1-Z)$ agrees through degree $a$ with a polynomial
of degree at most $I-1+k-I=k-1<a$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{count:main}]
The zero frequency and every nonzero frequency give zero at
degree $a$ after division by $1-Z$. Thus \eqref{count:actual}
is zero. For $U\ne0$ we have $A_U=A_U^0$ by induction on
the assigned degree, uniformly over the complement fields.
Subtract \eqref{count:mass} to obtain $A_0=A_0^0$.
This treats \eqref{count:range}. The integral slope argument
completes the induction. Summing and subtracting the result for
$d/p$ gives the assertion in exact dimension.
\end{proof}

\section{Pairs under local Fourier transformation}\label{fourier:sec}

Let $k=\mathbb F_q$, $F=k((t))$ and $J=k((z))$. Fix a nontrivial
additive character $\psi_0$ of $k$. In this section write
$\Delta_F(V)$ for the central factor with additive character
$x\mapsto\psi_0(\Res(x\,d\log t))$, and likewise
over $J$ with $d\log z$. A differential in the second argument
of $\Delta$ indicates the corresponding residue character.
Write $S_F(V,X)=\Sw_F(V\otimes X^\vee)$, and similarly over $J$.
A representation will be called positive if it has no wild
inertia invariants. Two representations are disjoint on wild
inertia if their restrictions have no common irreducible constituent.

\begin{definition}[Local Fourier transforms]
Use the local Fourier functor $\mathfrak F_+^{(0,\infty)}$
with kernel $t/z$ and character $\psi_0$. Put
\[
 W_0(V)=\mathfrak F_+^{(0,\infty)}V,\qquad W(V)=W_0(V)(1/2),
\]
where geometric Frobenius on the half Tate twist acts by
$q^{-1/2}$. The subscript $-$ will indicate the negative kernel.
For a representation at infinity with local coordinate $u$ the
functor $\mathfrak F_\pm^{(\infty,0)}$ has kernel $\pm s/u$
with parameter $s$ at zero.
\end{definition}

\begin{lemma}[Inversion and conductors]
The functor $W_0$ is an equivalence onto the
representations of slopes less than one, and
\begin{equation}\label{fourier:inverse}
 \mathfrak F_-^{(\infty,0)} W_0(V)=V(-1).
\end{equation}
The analogous composition in the other order, on slopes less
than one, has the same Tate twist. For $d=\dim V$, $n=\Sw_F V$,
the rank of $W_0(V)$ is $a=d+n$ and its Swan conductor is $n$.
\end{lemma}
\begin{proof}
These are the local inversion, rank and Swan formulas of
\cite[Theorem~2.4.3(i)--(ii), \S2.5]{Lau87}.
\end{proof}

\begin{lemma}[Passage to Weil representations]
The equivalence preserves irreducibility and finite inertia
on irreducibles. A positive slope $s$ becomes $s/(1+s)$.
\end{lemma}
\begin{proof}
We may work with $\ell$-adic coefficients, $\ell\ne p$, and fix an
identification of algebraically closed coefficient fields with
$\C$. All assertions on classes, determinants and conductors
are additive or multiplicative in exact sequences as appropriate.
An irreducible smooth Weil representation has finite image after
an unramified twist, since some Frobenius power centralizes inertia
and acts by a scalar. Constant twists commute with the geometric
functors \cite[\S2.4, lemma on Weil coefficients]{UedaLFT}.
One may thus perform the calculation for Galois coefficients and
restore the twists. Irreducibles correspond to irreducibles and
have finite inertia on both sides. For the latter assertion, wild
inertia has finite image. A power of a tame generator centralizes
this image and is central in the inertia image. A further power
is conjugated to its $q$-th power by arithmetic Frobenius, since
the discrepancy belongs to the finite wild image. Its eigenvalues
are therefore roots of unity, and the fixed space of a unipotent
power is nonzero and Weil stable. Irreducibility makes this
unipotent power trivial. In particular a single positive slope
$s$ becomes $s/(1+s)$, by the rank and Swan formulas on each
irreducible constituent.
\end{proof}

\subsection{Compact transforms and their special stalks}
Let $\mathcal A$ be a lisse Weil sheaf on $\mathbb G_{m,t}$ with
positive local representation $V$ at zero and tame representation
$D$ at infinity, in the coordinate $1/t$. Such an extension of
$V$ exists by \cite[Theorems~1.4.1 and 1.5.6]{Katz86}, using
the reciprocal coordinate in that result and treating constant
twists separately. Let $p_1,p_2$ be the two projections from
$\mathbb G_{m,t}\times\mathbb A^1_s$. Set
\[
 \mathcal K_\pm(\mathcal A)
  =R p_{2!}\bigl(p_1^*\mathcal A\otimes
                 \mathcal L_{\psi_0}(\pm ts)\bigr)[1].
\]
Here $\mathcal L_{\psi_0}$ is the Artin--Schreier sheaf with
the indicated trace character. Put
$H_{\mathcal A}=H_c^1(\mathbb G_{m,\bar k},\mathcal A)$ and
$T_{\mathcal A}=\det(\operatorname{Fr}_q\mid H_{\mathcal A})$
for geometric Frobenius.

\begin{lemma}[The special stalk]\label{fourier:stalk}
The complex $\mathcal K_\pm(\mathcal A)$ is a sheaf, lisse on
$\mathbb G_{m,s}$, with stalk $H_{\mathcal A}$ of dimension $n$
at zero. In the Grothendieck group its local representations
at $s=0$ and $z=1/s=0$ are respectively
\[
 H_{\mathcal A}+\mathfrak F_\pm^{(\infty,0)}D,\qquad
 \mathfrak F_\pm^{(0,\infty)}V .
\]
In the first expression $H_{\mathcal A}$ is inflated from the
residue field.
\end{lemma}

\begin{proof}
At each parameter the compact cohomology in degree zero vanishes
by lissity on the connected affine curve, and that in degree two
by duality since the positive representation at zero has no
invariant quotient. At $s=0$ the dimension now follows from
Grothendieck--Ogg--Shafarevich \cite[Theorem~2.2.1.2]{Lau87}.
Apply \cite[Corollary~2.3.1.3(i), Propositions~2.3.2.1(iii)
and 2.3.3.1(iii), Lemma~2.4.2.1]{Lau87} to the extension by
zero of $\mathcal A[1]$. The source representation at infinity
is tame, so the transform is lisse away from zero. At zero the
specialization sequence adds the special stalk to the vanishing
cycles from infinity. At infinity there is only the contribution
from the point $t=0$ since the source has no part of slope
greater than one at infinity. This proves both expressions,
including the indicated shift.
\end{proof}

\begin{corollary}[Frobenius orbits]
For a Frobenius orbit of length $l$ on the irreducible constituents
on inertia one may equally construct the extension over $k_l$
of degree $l$ over $k$ and use direct image to $k$.
\end{corollary}
\begin{proof}
For
an irreducible Weil representation the inertia constituents have
multiplicity one by the cyclic quotient, and the representation
is induced from the stabilizer of one constituent. Direct image
under this finite constant extension commutes with both compact
transforms by base change and the projection formula. The local
representations, the tame representation at the opposite end
and the special stalk are induced with their cyclic Frobenius
action. In particular the lemma uses total ranks and Swan
conductors over $k$ for an arbitrary orbit, even if $p\mid l$.
\end{proof}

\subsection{The diagonal calculation}

\begin{proposition}[Swan conductors of pairs]\label{fourier:swan}
Let $V,X$ be positive Weil representations over $F$ with finite
inertia. Put $d=\dim V$, $e=\dim X$, $n=\Sw_F V$, $m=\Sw_F X$,
$a=d+n$, $b=e+m$. Then
\begin{equation}\label{fourier:S}
 S_J(W(V),W(X))=S_F(V,X)+nm .
\end{equation}
In particular this holds for endomorphism representations.
Moreover $V,X$ are disjoint on wild inertia if and only if
$W(V),W(X)$ are.
\end{proposition}

\begin{proof}
Take extensions $\mathcal A,\mathcal B$ as above of $V,X^\vee$,
respectively, and denote their opposite tame representations
by $D,E$. Put
\[
 \mathcal Q=\mathcal K_+(\mathcal A)\otimes
                         \mathcal K_-(\mathcal B),\qquad
 \mathcal P=\mathcal Q|_{\mathbb G_{m,s}}.
\]
At a nonzero parameter, compact and ordinary cohomology of the
twisted integrands agree. Indeed at zero the wild invariants
vanish by positivity, and at infinity they vanish because the
linear Artin--Schreier character has break one and the remaining
representation is tame. All inertia cohomology then vanishes
by exactness of wild invariants. Poincar\'e duality on the curve
therefore identifies the local representation of $\mathcal P$
in the coordinate $z$ with
\begin{equation}\label{fourier:rawpair}
 \bigl(W(V)\otimes W(X)^\vee\bigr)(-1).
\end{equation}
Here duality pairs the positive transform of an extension of $X$
with the negative transform of its dual into the Tate line $(-1)$.
We use $\mathcal B^\vee$ as that extension.

On the whole affine parameter line we have
\begin{equation}\label{fourier:diagonal}
 R\Gamma_c(\mathbb A^1_{\bar k},\mathcal Q)
   \simeq R\Gamma_c(\mathbb G_{m,\bar k},
                              \mathcal A\otimes\mathcal B)(-1).
\end{equation}
In fact by the relative K\"unneth formula the product kernel is
$\mathcal L_{\psi_0}((t-t')s)$ with shift $[2]$. Integration
in $s$ gives zero off the diagonal since a nontrivial linear character
on the affine line has no compact cohomology, by duality and
Grothendieck--Ogg--Shafarevich. On the diagonal integration gives
the constant complex $(-1)[-2]$ by base change, cancelling the
shift. This proves \eqref{fourier:diagonal} with Frobenius action.

Write $N=S_F(V,X)$ and $M=S_J(W(V),W(X))$. The right hand
side has Euler characteristic $-N$. On the left the stalk
removed on passage to $\mathbb G_{m,s}$ has dimension $nm$
by Lemma~\ref{fourier:stalk}. The local representation of
$\mathcal P$ at $s=0$ is tame by the same lemma, so its compact
Euler characteristic is $-M$. Thus $-N=nm-M$. In this calculation
no vanishing of the second cohomology of a tensor product has
been assumed.

For disjointness we can treat irreducible constituents separately.
Different slopes remain different. For a common slope $h$, consider
\[
 \frac{2N}{de}-\frac{S_F(V,V)}{d^2}-\frac{S_F(X,X)}{e^2}.
\]
In a common finite inertia quotient this is the integral over
positive upper indices of the squared norm of the difference
of the two characters divided by their respective dimensions,
with the normalized character inner product on each group.
It vanishes precisely when the two normalized characters agree
on $P_F$, since the first interval has group the full wild
image. By Clifford theory each restriction is supported on one
Weil orbit with constant multiplicity, so equality of the
normalized characters is equivalent to overlap. By
\eqref{fourier:S} the expression for the transformed pair is
$(1+h)^{-2}$ times the original expression. This proves the
last assertion.
\end{proof}

\subsection{Determinants at the two ends}

\begin{lemma}[The determinant at a prime]
For positive $V$ we have
\begin{equation}\label{fourier:single}
 \det W(V)(z)=(-1)^a\det V(t)\Delta_F(V).
\end{equation}
\end{lemma}
\begin{proof}
Use Propositions~12.1 and~12.3 of \cite{UedaLFT}.
Here and below the argument of a determinant character is evaluated
by geometric reciprocity. Indeed with the trace character of a fixed
nontrivial character of $\mathbb F_p$ the signed determinant of
$W_0(V)$ at $z$ is $\varepsilon_0(V,dt)$. The inertia invariants
vanish and the Artin conductor is $a$, so the latter is
$q^{a/2}\Delta_F(V,dt)$. The twist $(1/2)$ cancels this power
of $q$. Changing $d\log t$ to $dt$ gives $\det V(t)$.
For a residue character multiplied by $c\in k^\times$ use $ct$
as the source coordinate in the formula with trace character.
The extra factor $\det V(c)$ is exactly the change of
$\Delta_F(V)$ in \eqref{fourier:single}. We use the local
derivation of the signed determinant in
\cite[\S12, Lemmas~12.4--12.8]{UedaLFT}. It compares induced
differences of lines by the different of the local map. It
requires no product formula for epsilon factors.
\end{proof}

\begin{lemma}[Local characters at zero and infinity]\label{fourier:line}
For a lisse Weil line on $\mathbb G_{m,x}$ its two local
characters in the coordinates $x$ and $u=1/x$ have equal values
on $x$ and $u$, respectively. Their restrictions to $k^\times$
are inverse.
\end{lemma}
\begin{proof}
At either end extend the character on the principal units
trivially on the uniformizer and residue units. It has finite
$p$-power order. By the construction of
\cite[Lemma~12.5]{UedaLFT} the resulting local character is
realized by a Witt sheaf whose coordinates are polar polynomials
without constant term in the local parameter. Thus at the other
end the sheaf is unramified with Frobenius value one. Its
uniformizer values and residue characters at both ends are
trivial. Removing these two sheaves leaves a line tame at both
ends. Its geometric character factors through tame Kummer
inertia and Frobenius invariance forces its order to divide
$q-1$. Consequently it is a constant twist of a Kummer line
in $-x$. For this line the uniformizer values are one by the
norm calculation for $Y^{q-1}=-x$ at zero and
$(1/Y)^{q-1}=-u$ at infinity. The residue characters are inverse
by the tame symbol. Constant twists have the same value at the
two uniformizers.
\end{proof}

For a tame representation $D$ in a coordinate $u$ put
\[
 B_\pm(D)=\mathfrak F_\pm^{(\infty,0)}D,\qquad
 A_\pm(D)=\mathfrak F_\pm^{(0,\infty)}D,\qquad
 R(D)=\frac{\det D(u)}{\det B_+(D)(s)},
\]
using $s$ for the output coordinate of $B_+$. We use the same
notation in other coordinates. These expressions and the
following calculations with tame representations depend only
on their semisimplifications.

\begin{lemma}[The tame Fourier transforms]\label{fourier:tame}
On tame irreducibles $A_\pm$ and $B_\pm$ preserve the inertia
orbit, with the local coordinates just specified. Hence $R$
is unchanged by these functors and by independent unramified
twists of the irreducible summands. One has $R(\mathbf1)=q^{-1}$.
\end{lemma}
\begin{proof}
Extend constants to split the inertia characters. For a nontrivial
character at zero use a Kummer line on $\mathbb G_m$ with this
character. In its compact transform at nonzero parameter $s$,
the substitution $v=xs$ extracts the Kummer character at $1/s$,
the target coordinate at infinity. The remaining degree one
cohomology is a constant line by the rank formula and duality.
Stationary phase at infinity gives the assertion for $A_\pm$.
For the trivial line the compact cohomology at nonzero parameter
is the constant line of Frobenius value one in degree one, by
localization at the origin in the affine line. Thus
$A_\pm(\mathbf1)=\mathbf1$ and inversion gives
$B_\pm(\mathbf1)=\mathbf1(-1)$. Inversion gives the assertion
for $B_\pm$ on every tame character as well. The calculations
commute with extension of constants and Frobenius, so over $k$
one obtains the same inertia orbit. Two tame irreducibles with
that orbit differ by an unramified twist since the returning scalar
on one line can be adjusted by taking a root of their ratio.
The rank is unchanged, so such twists cancel in $R$. This also
shows that $R$ agrees on semisimple tame representations having
the same inertia restriction, including after tensoring by
another tame representation.
\end{proof}

\begin{lemma}[Determinants and residue characters]
The normalized Fourier transform preserves the restriction of
the determinant to $k^\times$.
\end{lemma}
\begin{proof}
Applying Lemma~\ref{fourier:line} to $\det\mathcal A$ and to
the determinant of its positive compact transform on the torus,
Lemma~\ref{fourier:stalk} gives
\[
 \det D(1/t)=\det V(t),\qquad
 T_{\mathcal A}\det B_+(D)(s)=\det W_0(V)(z).
\]
By \eqref{fourier:single} this yields
\begin{equation}\label{fourier:compactdet}
             T_{\mathcal A}=(-1)^a q^{a/2}R(D)\Delta_F(V).
\end{equation}
Applying the assertion on residue characters twice and using
Lemma~\ref{fourier:tame} also gives
\begin{equation}\label{fourier:residue}
              \det W(V)|_{k^\times}=\det V|_{k^\times}.
\end{equation}
\end{proof}

\begin{proposition}[The individual local constant]\label{fourier:individual}
For $V$ positive one has
\[
                       \Delta_J(W(V))=(-1)^n\Delta_F(V).
\]
\end{proposition}
\begin{proof}
Take a torus extension of $W_0(V)$ in coordinate $z$, tame
at the other end with representation $U$ in $y=1/z$. Denote
its first compact cohomology determinant by $T_0$. Write
\[
 D_0=\det W_0(V)(z)=\det U(y),\qquad
 E_+=\det B_+(U)(s),\qquad E_-=\det A_-(U)(1/t).
\]
Since $W_0(V)$ has rank $a$ and Swan $n$, the transform in $z$
with kernel $sz$ gives
\[
 T_0 E_+=(-1)^{a+n} q^{(a+n)/2}D_0\Delta_J(W_0(V)).
\]
Now take the compact transform of the same sheaf in $y$ with
kernel $-ty$. At parameter zero the special stalk is unchanged.
The source at infinity has positive slopes less than one.
The specialization sequence adds $V(-1)$ there by
\eqref{fourier:inverse}. At parameter infinity only the tame
source at $y=0$ contributes, giving $A_-(U)$. These are the
same stationary phase statements as in Lemma~\ref{fourier:stalk},
with the degree two vanishing at the zero parameter now supplied
by positivity at $y=\infty$. At nonzero parameters the linear
twist has slope one there. Lemma~\ref{fourier:line} gives
\[
                     T_0 q^d\det V(t)=E_- .
\]
Further, $E_+E_-=q^a D_0^2$. Indeed the ratio of the output
determinant at the uniformizer to the input determinant at the
uniformizer for $A_-$ is the same on $U$ and $B_+(U)$ by the
unramified twist calculation. The latter input gives $U(-1)$
by inversion. Eliminating $T_0$ now gives
\[
 \Delta_J(W_0(V))=(-1)^{a+n}q^{-d/2}D_0/\det V(t).
\]
At $d\log z$ the twist $(1/2)$ multiplies the central factor
by $q^{-n/2}$ since the representation is positive. Substitute
\eqref{fourier:single} to finish.
\end{proof}

\subsection{The central factor of a pair}

\begin{proposition}[The central factor of a pair]\label{fourier:pair}
With the hypotheses and notation of Proposition~\ref{fourier:swan},
suppose $V,X$ are disjoint on wild inertia. Then
\begin{equation}\label{fourier:central}
 \Delta_J(W(V)\otimes W(X)^\vee)
  =\Delta_F(V\otimes X^\vee)\Delta_F(V)^m\Delta_F(X^\vee)^n .
\end{equation}
\end{proposition}

\begin{proof}
Keep $\mathcal A,\mathcal B,\mathcal P,\mathcal Q,D,E,N,M$
from the proof of Proposition~\ref{fourier:swan}. The
representations $V\otimes X^\vee$ and $W(V)\otimes W(X)^\vee$
are positive by the disjointness assertion. Hence the compact
cohomology of $\mathcal A\otimes\mathcal B$ and that of
$\mathcal P$ on their tori are concentrated in degree one.
By localization of \eqref{fourier:diagonal} at $s=0$ we have
an exact sequence
\[
 0\longrightarrow H_{\mathcal A}\otimes H_{\mathcal B}
   \longrightarrow H_{\mathcal P}
   \longrightarrow H_{\mathcal A\otimes\mathcal B}(-1)
   \longrightarrow0 .
\]
In the notation of \eqref{fourier:compactdet}, regarding
$\mathcal P$ in coordinate $z$, this gives
\begin{equation}\label{fourier:T}
 T_{\mathcal P}=q^N T_{\mathcal A}^{\,m}T_{\mathcal B}^{\,n}
                       T_{\mathcal A\otimes\mathcal B}.
\end{equation}
At $s=0$ the tame representation of $\mathcal P$ has class
\[
 (H_{\mathcal A}+B_+(D))\otimes(H_{\mathcal B}+B_-(E)).
\]
By Lemma~\ref{fourier:tame} its $R$-factor is therefore
$q^{-nm}R(D)^m R(E)^n R(D\otimes E)$. At $z=0$ the twist
in \eqref{fourier:rawpair} contributes $q^M$ to the central
factor. Substitute \eqref{fourier:compactdet} for the four
determinants in \eqref{fourier:T}. All signs and half powers
cancel since
\[
              ab+M=ma+nb+de+N,\qquad M-nm=N.
\]
The remaining identity is \eqref{fourier:central}. All the
determinants here are evaluated on the original residue field.
In particular for induced Frobenius orbits the localization
sequence retains the cyclic permutation of summands, so no
extraction of a root of a determinant equality after a constant
extension occurs.
\end{proof}

The Swan formula \eqref{fourier:S} holds also on a common wild
class. In that case the second cohomology terms in localization
need not vanish, and we make no use of \eqref{fourier:central}.

\section{Totally wild simple characters and tame extension}\label{split:sec}

We work over a nonarchimedean local field $F$ with residue field
$k_F$ of cardinality $q$. Put $U_F^i=1+\mathfrak p_F^i$ for $i>0$.
A tame character is a smooth character of $F^\times$ trivial on
$U_F^1$. It need not have finite order. We use $d=p^a$, $a\ge0$.
We call a supercuspidal representation of $\GL_d(F)$
totally wild if the ramification index of its endo-class is $d$.
The term \emph{class} in this section refers to an orbit of such
representations under tame twists. We first give the count of these
classes. We then construct a lift of the actual representations
when $p$ is odd, keeping track of an operator at a uniformizer.
Both arguments apply in either characteristic.

\subsection{The extensions of a simple character}

\begin{definition}[Groups attached to a simple character]
Suppose $d>1$. Realize a totally ramified endo-class of degree
$d$ by a maximal simple character $\theta$ in
$\End_F(V)$, $\dim_F V=d$. Write $E=F[\beta]$
for the parameter field. Identify $V$ with one copy of $E$, with
its chain of fractional ideals. Put
\[
 H=H^1(\beta,\mathfrak A),\qquad J=J^1(\beta,\mathfrak A),
 \qquad N=E^\times J,
\]
where $\mathfrak A$ preserves the chain. Write $\eta$ for the
irreducible representation of $J$ containing $\theta$.
\end{definition}

We use the simple-character intertwining theorem, the Heisenberg
representation and the classification by maximal simple types
\cite[\S\S3.3--3.5, 5.1, 6.2, 8.4]{BK}. In particular, $N$ is both
the intertwining and the normalizing group of $\theta$, $J$ is
intrinsic to $\theta$, $\eta|_H$ is a multiple of $\theta$, and
the commutator followed by $\theta$ is nondegenerate on $J/H$.
For conjugacy and the normalizer in this setting see also
\cite[\S\S3.1--3.2, 5.1]{SplitTameII}.

\begin{lemma}[Extensions and tame twists]\label{split:torsor}
The totally wild representations with this endo-class are the
compact inductions of the extensions of $\eta$ to $N$. The
extensions, and hence the representations, form a principal
homogeneous space under tame twists. A character $\omega$ of
$F^\times$ occurs as their central character exactly when
$\omega|_{U_F^1}=\theta|_{U_F^1}$. There are exactly $d$ such
representations with any one of these central characters.
\end{lemma}
\begin{proof}
We have $E^\times\cap J=U_E^1\subset H$. The roots of unity of
order prime to $p$ in $E$ are already in $F$. They act by arbitrary
scalars forming a character. A uniformizer of $E$ normalizes
$\eta$ by uniqueness, and an intertwining operator for it is
unique up to scalar. These choices give an extension, since the
valuation quotient is infinite cyclic. The ratio of any two
extensions is a character of $E^\times/U_E^1$. The map
\[
       E^\times/U_E^1\longrightarrow F^\times/U_F^1,\qquad
       x\longmapsto N_{E/F}(x)
\]
is an isomorphism. Indeed it preserves normalized valuations and
induces the $d$-th power on the common residue field. The norm here
is the determinant of multiplication, also in the inseparable case.
Thus the characters in question are exactly the determinant twists
by tame characters of $F^\times$.

By the maximal simple type theorem these compact inductions are
irreducible and exhaust the indicated representations, using
conjugacy of realizations on the full ideal chain. The
$\theta$-isotypic subspace of the induction is its inducing
space, since any coset contributing to it intertwines $\theta$.
Consequently distinct extensions give distinct representations.
A twist by $\chi$ changes the center by $\chi^d$. On residue
characters this power map is bijective, and on unramified
characters it is surjective with kernel of order $d$.
\end{proof}

For $d=1$ the assertions hold with $\theta$ the restriction to
$U_F^1$. Thus the classes in every degree $d$ correspond to the
totally ramified endo-classes of degree $d$, including the zero
endo-class in degree one.

\subsection{Counting the classes}

Write $\ell(\Theta)$ for the normalized level of an endo-class.
For a simple stratum of level $n$ on a chain of period $r$ it
is $n/r$, and $\ell(0)=0$. For a totally wild representation of
degree $d>1$ the Swan exponent of its standard local constant is
$d\ell(\Theta)$ at conductor one. This is the individual
calculation of \cite[\S6.1, Lemma~2]{SplitTameII}. We will
also deduce it directly from Theorem~\ref{pair:theorem}.
The count uses only the stratum level. In degree one we use the
last positive unit level, or zero for a tame character.

\begin{proposition}[Counting classes of bounded level]\label{split:count}
For any real $L\ge0$ the number of classes of degrees dividing
$d$ and level at most $L$ is $q^{\lfloor dL\rfloor}$. For $d>1$
the number of degree exactly $d$ is
\[
             q^{\lfloor dL\rfloor}-q^{\lfloor dL/p\rfloor}.
\]
\end{proposition}
\begin{proof}
Use the central division algebra $D$ of degree $d$ over $F$
in its cyclic presentation, with a uniformizer $\Pi$ inducing
$q$-Frobenius on $k_D$ and $\Pi^d$ a uniformizer of $F$.
Put $n=\lfloor dL\rfloor$,
$I=\mathcal O_D^\times/U_D^{n+1}$ and $\sigma=\Ad\Pi$.
The number of $\sigma$-fixed irreducible representations of $I$
equals the number of $I$-conjugacy classes in $I\Pi$. Indeed the
invariants in the group algebra for $g\cdot x=gx\sigma(g)^{-1}$
count the latter orbits. In the matrix block of an irreducible
representation they are its intertwiners with the $\sigma$-twist,
of dimension one or zero.

Let $y$ represent any element of $I\Pi$. Expand a unit modulo
$\mathfrak p_D^{n+1}$ uniquely as
$\sum_{i=0}^n [a_i]y^i$, using Teichm\"uller representatives from
the unramified field and $a_0\ne0$. Conjugation by $y$ induces
$q$-Frobenius on the residue field. For a commuting class this
forces $a_0\in k_F$. Subtract the corresponding central lift
and divide on the right by $y$. Repetition forces $a_i\in k_F$
at every step, and these conditions suffice. Thus every
centralizer has order $(q-1)q^n$. Since the coset has cardinality
$|I|$, this is also the number of orbits.

An irreducible representation of $\mathcal O_D^\times$ invariant
under $\Pi$ extends to $D^\times$ uniquely up to unramified twist.
More generally an orbit of length $b$ gives induction from the
subgroup of valuation $b\mathbb Z$. Indeed the action of $\Pi^b$
on an isotypic space is an intertwiner times an operator on the
multiplicity space. Irreducibility forces the latter space to
have dimension one by the classification of simple modules over
$\C[T,T^{-1}]$. Hence the group of unramified self twists
has order $b$. We have counted the inertial classes of torsion
number one trivial on $U_D^{n+1}$.

Use now the parametrization by maximal simple types in
\cite[Ths.~2.10 and~3.20, Rems.~3.21 and~3.23]{SplitDotto}.
Only the supercuspidal part is needed. In the division group
every irreducible representation is supercuspidal and every
finite quotient label in this parametrization is allowed.
The argument uses containment and conjugacy of maximal types
and the action of their normalizers within this group. It
requires no identification of characters between inner forms.
For a parameter field $R$ of degree $r\mid d$ and residue degree
$f$, its centralizer is a division algebra of degree $d/r$ over
$R$. The second label is an orbit of characters of
$k_{R,d/r}^\times$, where $k_{R,d/r}$ is the extension of $k_R$
of degree $d/r$. If this orbit has length $c$, the torsion
number is $fc$. Indeed the stabilizer has order $d/(rc)$ and its
product with the torsion number is $d/e(R/F)=df/r$.
Equivalently a centralizer uniformizer has $D$-valuation $f$ and
its first power stabilizing the residue label is the $c$-th.
Thus $f=c=1$. There are $q-1$ invariant characters for each
such endo-class, by the finite field norm.

The last nontrivial positive unit index on $D^\times$ is
$d\ell(\Theta)$ in positive level. On the defining stratum this
is the last nontrivial trace character. Indeed, write
$b=d\ell(\Theta)>0$ and let $\beta$ be the defining element,
of $D$-valuation $-b$. On $U_D^b$ the character is
$1+X\mapsto\psi_F(\operatorname{Trd}_{D/F}(\beta X))$.
The products $\beta X$ run over $\mathcal O_D$, and over
$\mathfrak p_D$ for $1+X\in U_D^{b+1}$. Modulo
$\mathfrak p_F$ the reduced trace on $\mathcal O_D$ is the
residue field trace from $k_D$, as is seen in the cyclic
basis by keeping the coefficient of $1$. This trace is onto
also when $p\mid d$. The next unit group therefore fixes a
nonzero vector and acts trivially on the whole representation
by normality. At level zero the
first principal group already acts trivially. The level condition
is therefore $\ell(\Theta)\le L$. Dividing the count by $q-1$
and applying Lemma~\ref{split:torsor} proves the first assertion.
Subtract the result for $d/p$ to obtain the second.
\end{proof}

\subsection{Lifting an endo-class}

Let $M/F$ be finite tame, of ramification index $e$, residue
degree $f$ and degree $a_M=ef$. We use the simple-character
lifting results \cite[(7.1), (7.7), (7.10), (9.13), (11.2)]{TameI},
in the form \cite[(2.3.1)--(2.3.5)]{Effective}.
In particular there is a map $i_{M/F}$ from endo-classes over
$M$ to endo-classes over $F$. The fiber over a class of parameter
field $R$ is indexed by the field factors of $M\otimes_F R$,
which are parameter fields for the lifts. In a Galois extension
the fibers are Galois orbits.

\begin{lemma}[Uniqueness of the tame lift]\label{split:fixed}
A totally ramified endo-class of degree $d$ has a unique lift to
$M$, again totally ramified of degree $d$. This defines an injection.
For $M/F$ Galois its image is the set of fixed totally ramified
endo-classes of degree $d$.
\end{lemma}
\begin{proof}
For a totally ramified field $R$ of degree $d$, the powers of a
uniformizer with exponents $0,\dots,d-1$ have distinct valuations
modulo the value group of $M$, since $(d,e)=1$. Thus $M\otimes_F R$
is a field totally ramified over $M$ of degree $d$.
The map $i_{M/F}$ recovers the original class.

Conversely let $\Psi$ be fixed and let $R$ be a parameter field
for $i_{M/F}\Psi$. The fiber is a singleton, so $M\otimes_F R$
is a field totally ramified of degree $d$ over $M$. Thus
$[R:F]=d$. The maximal unramified subextension $R_0/F$ of $R/F$
has $M\otimes_F R_0$ a field, unramified over $M$, inside that
totally ramified field. Hence $R_0=F$.
\end{proof}

Neither assertion on classes uses coprimality of $f$ and $p$.
We next determine the additional scalar required by
Lemma~\ref{split:torsor}.

\subsection{A normalization at a uniformizer}

Assume henceforth that $p$ is odd. Fix a nontrivial additive
character $\psi_0$ of $\mathbb F_p$. Write $W=J/H$ additively.
The form on $W$ is defined by
\[
 \psi_0(\langle \bar x,\bar y\rangle)
           =\theta(xyx^{-1}y^{-1}).
\]
A Weyl system on $\eta$ is a family $D(v)$ of nonzero scalar
multiples of $\eta(x)$ for $xH=v$, satisfying
\begin{equation}\label{split:weyl}
       D(v)D(w)=
       \psi_0(\langle v,w\rangle/2)D(v+w).
\end{equation}
Such systems exist. Choose a symplectic basis, normalize operators
for its elements to have $p$-th power one, and take ordered products
with the inverse of the accumulated factors in
\eqref{split:weyl}. The commutation rules give the identity for
arbitrary sums. Two systems differ by an additive character of
$W$, hence by conjugation by $\eta(j)$ for some $j\in J$.

\begin{lemma}[Normalization of the Weil operator]\label{split:weil}
Let $g$ be a symplectic automorphism of $W$ of $p$-power order.
There is a unique operator $T_D(g)$ of $p$-power order such that
\[
 T_D(g)D(v)T_D(g)^{-1}=D(gv),\qquad
 \tr T_D(g)\in\mathbb R_{>0}\,\mu_4 .
\]
Its trace is nonzero, and $T_D(g^b)=T_D(g)^b$ for every integer
$b$. The normalization is preserved by transport of the system.
For $p\ge5$ it is the restriction of any linear Weil implementation
of the full symplectic group.
\end{lemma}
\begin{proof}
The cyclic group generated by $g$ stabilizes a Lagrangian.
For $W\ne0$ it fixes a nonzero vector by unipotence. Apply
induction to the perpendicular of its span modulo that span.
Write $W=P\oplus P^*$ with $P^*$ the invariant Lagrangian and
pairing $t(v)-l(w)$ on $(v,l),(w,t)$. In the function model on
$P$ we have
\[
        D(v,l)u(x)=\psi_0(l(x+v/2))u(x+v).
\]
This realizes the given system up to equivalence, by the
uniqueness of the irreducible Heisenberg representation.
The stabilizer of $P^*$ is generated by the maps
$(v,l)\mapsto(Av,lA^{-1})$ and $(v,l)\mapsto(v,l+Bv)$ with
$B$ symmetric. The operators
\[
       u(x)\longmapsto u(A^{-1}x),\qquad
       u(x)\longmapsto\psi_0(-B(x,x)/2)u(x)
\]
implement these maps and satisfy the semidirect product law.
For an element in this stabilizer the trace is a quadratic sum
on $\ker(A-1)$. It belongs to $\mathbb R_{>0}\,\mu_4$ by
diagonalizing the form, since a nonzero one-dimensional Gauss
sum has square $\pm p$ and a zero coefficient contributes $p$.
The assertions about powers follow. Any two implementations
of the same automorphism differ by a scalar by irreducibility.
The two normalizations force that scalar to be both of $p$-power
order and in $\mu_4$, so it is one.

A linear Weil implementation on restriction to this stabilizer
differs by a character. If $p\ge5$, conjugating by a scalar
$A$ with $A^2\ne1$ shows that every such character is trivial on
the symmetric additive group. On $\GL(P)$ it is trivial
on elementary unipotents by diagonal conjugation, hence on all
elements of $p$-power order. This proves the last assertion,
including the cases $\dim P\le1$.
\end{proof}

\begin{definition}[Equivariant elements]
Write $\Lambda$ for the extension of $\eta$ occurring in the
given representation $\pi$, and $\omega$ for its center.
Call $y\in N$ equivariant for $D$ if
\[
          \Lambda(y)D(v)\Lambda(y)^{-1}=D(g_yv),
\]
where $g_y$ denotes the action of $y$ on $W$.
\end{definition}

\begin{lemma}[An equivariant choice of uniformizer]
There is an equivariant $y$ of determinant valuation one.
For any equivariant $y$, the scalar in the Weil implementation
is independent of the chosen system for which $y$ is equivariant.
\end{lemma}
\begin{proof}
The map $y\mapsto
g_y$ factors through $N/(F^\times J)$, cyclic of order $d$ via
$v_F\circ\det$ modulo $d$. The two sides of this equality always
differ by an additive character of $W$. Thus we can multiply a
uniformizer of $E$ on the left by an element of $J$ to obtain an
equivariant $y$ of determinant valuation one. For any equivariant
$y$ write
\begin{equation}\label{split:prime}
        \Lambda(y)=l_\Lambda(y)T_D(g_y).
\end{equation}
Its $d$-th power belongs to the scalar operators. In fact
$y^d\in F^\times J$ and its action on all $D(v)$ is trivial.
Nondegeneracy therefore gives
\begin{equation}\label{split:relation}
       y^d=z h,\qquad z\in F^\times,\quad h\in H,\qquad
       l_\Lambda(y)^d=\omega(z)\theta(h).
\end{equation}
For a fixed $y$ equivariant for two systems the operator
$T_D(g_y)$ is the same in both. Indeed the two operators are
proportional to the same $\Lambda(y)$, so the trace and order
conditions force equality. This observation also applies to any
power of $y$.
\end{proof}

\subsection{Transfer to a sum of field lines}

We give the details which permit a change of parameter field.
For a finite tame $M/F$ put $E_M=E\otimes_F M$. On $V\otimes_F M$
take the fractional ideal chain of $E_M$ and regard it first as
an $F$-chain. It has period $ed$. A basis of $M$ over $F$ given
by the first $e$ powers of a uniformizer times lifts of a residue
basis is also a splitting basis of $E_M$ over $E$. The shifts,
in $E_M$-units, are
\[
                   0,d,\ldots,(e-1)d
\]
each repeated $f$ times. Indeed they are distinct modulo $e$,
and the residue basis remains independent over $k_E=k_F$.
We denote transfer to this repeated realization by a tilde.

\begin{lemma}[Repeated presentations]\label{split:repeat}
Suppose two presentations of a maximal simple character have been
identified on the same ideal chain with the same $\theta$. The
repeated groups $\widetilde H,\widetilde J$ and character
$\widetilde\theta$ on the indicated $F$-chain are identical in
these coordinates.
\end{lemma}
\begin{proof}
Use the direct-sum and restriction rules for $H^1,J^1$ and
simple characters \cite[\S2, Th.~2.17]{SplitSS}. First take one
copy at each of the $e$ shifts. This is a strict chain with
one-dimensional successive quotients. Both parameter fields
normalize this chain. Their embedding types coincide since
their maximal unramified subfields are $F$, and the stratum
indices are equal, the common normalized level times $ed$.
The two transfers are endo-equivalent at character index zero,
hence conjugate by a chain unit $u$ by
\cite[(3.5.11)]{BK} and \cite[\S8]{TameI}. Both are invariant
under the group $C$ of independent signs on the $e$ summands.
For $s\in C$, the product $sus^{-1}u^{-1}$ normalizes the
receiving character and acts trivially on every graded quotient,
since $s$ acts by a scalar there. Thus it is in the receiving
$\widetilde J$. Indeed simple intertwining puts it in
$\widetilde J\,\operatorname{Aut}_{E'}(V')\,\widetilde J$,
where $V'$ is this sum and $E'$ the receiving parameter field.
The centralizer factor then acts trivially on the grades, so
lies in the positive centralizer subgroup of $\widetilde H$.
As $\widetilde J-1$ is an additive lattice, the average
\[
       |C|^{-1}\sum_{s\in C}sus^{-1}u^{-1}
\]
is also in $\widetilde J$. Multiplying $u$ on the left by this
element makes it block diagonal and preserves the conjugacy.
Each diagonal unit now normalizes $\theta$. It is a product
of a receiving field unit and an element of $J$. Both extend
by identity on the other summands to normalizers of the receiving
transfer, by centralizer invariance and the diagonal restriction
rule. Thus the transfers coincide. The same intertwining formula
identifies $\widetilde J$ with the intersection of the
intertwining set with the first principal subgroup of the
chain order, so the two weak groups also coincide.

Now repeat this whole chain $f$ times with equal shifts. The
positive order lattices are matrices over the preceding positive
order lattices. This follows entry by entry from the recursion
for $\mathfrak H,\mathfrak J$ in \cite[\S3.1]{BK}. The diagonal
restrictions and triviality on the two unipotent radicals
determine the character by the direct-sum rule. This proves the
assertion without passing to a chain obtained by omitting
intermediate grades.
\end{proof}

\begin{lemma}[Interior lifting]
Write $H_M,J_M,\theta_M$ for the intersections and restriction
to the $M$-linear maps. By the interior lifting theorem
\cite[(7.1), (7.7), (11.2)]{TameI} these are the groups and
simple character for the lift of Lemma~\ref{split:fixed}.
The coefficient commutes with $M$, and $E_M^\times$ translates
the chain. Take the additive character composed with
$\Tr_{M/F}$. On principal field units and on
ground strict elements we have respectively
\begin{equation}\label{split:strict}
 \theta_M(u)=\theta(N_{E_M/E}u)\quad(u\in U_{E_M}^1),
 \qquad
 \theta_M(h)=\theta(h)^{a_M}\quad(h\in H).
\end{equation}
\end{lemma}
\begin{proof}
For the first formula use the determinant over $E$ on the
positive centralizer of the repeated space. Its character is
determined by the restriction to one diagonal copy, and the
determinant of multiplication by $u$ is the norm. The second
formula follows from the diagonal restrictions on all copies.
\end{proof}

\begin{lemma}[Restriction of the extended action]\label{split:restrict}
If $y\in N$ is equivariant for some Weyl system on $\eta$, its
extension by $M$-linearity is equivariant for a Weyl system on
$\eta_M$, the Heisenberg representation of $J_M$ above
$\theta_M$.
\end{lemma}
\begin{proof}
On the repeated symplectic quotient take the given Weyl system
on each diagonal copy. On each off-diagonal entry take the
operators of the actual shears $1+X$ in the repeated Heisenberg
representation. They are well-defined on symbols since the
strict shears have trivial character. Here the decomposition of
the quotient by entries follows from the order recursion.
More explicitly, products of two increments in $\widetilde J-1$
lie in $\widetilde H-1$. To see this for two composable entries,
repeat the entire chain three times and take the commutator of
the corresponding shears in positions $(1,2),(2,3)$. It is
the shear of their product in position $(1,3)$ and belongs to
the strict group by abelianity of the symplectic quotient.
The equal-copy lattice identity in Lemma~\ref{split:repeat}
gives the assertion. Each single off-diagonal entry is isotropic
by additivity of its shears. The diagonal systems are defined
on the repeated representation by isotypy on each diagonal $J$.
Taking ordered products and dividing by the half pairings in
\eqref{split:weyl} now defines the repeated system.

The simultaneous action of $y$ normalizes the repeated character.
Indeed write $y$ as a field multiplier times an element of $J$,
and use the diagonal copies of $J$ and the centralizer translation.
It carries the diagonal systems equivariantly into themselves
and sends shears to shears. Hence it preserves the Weyl law
with the chosen operators. It also belongs to $E_M^\times J_M$.

The map $J_M/H_M\to\widetilde J/\widetilde H$ is injective and
preserves the form by restriction. The repeated Heisenberg
representation restricted to $J_M$ is isotypic for $\eta_M$,
since its restriction to $H_M$ is a multiple of $\theta_M$.
For each symbol from $J_M$ the repeated operator is a scalar
times the action of a representative in $J_M$. It therefore
defines an operator on $\eta_M$, independent of the representative.
The Weyl law and equivariance restrict to these operators.
\end{proof}

\subsection{The norm on the actual extension}

\begin{theorem}[Tame lifting]\label{split:lift}
For finite tame $M/F$ there is a well-defined lift
$\pi\mapsto\pi^M=\mathbf l_{M/F}(\pi)$ on totally wild representations. It has the
lifted endo-class and central character $\omega\circ N_{M/F}$.
In degree one it is norm pullback. In higher degrees it is
characterized on the lifted simple character by
\begin{equation}\label{split:norm}
                  l_{\Lambda_M}(y)=l_\Lambda(y)^{a_M}
\end{equation}
for a uniformizer modified as in \eqref{split:prime}.
The identity holds for every equivariant $y\in N$.
The lift is transitive in towers and commutes with transport of
structure, contragredients and twisting by characters, the latter
lifted by the norm.
\end{theorem}
\begin{proof}
Assume $d>1$. Construct the extension $\Lambda_M$ on
$N_M=E_M^\times J_M$. Use $\eta_M$ on $J_M$ and
$\omega_M=\omega\circ N_{M/F}$ on $M^\times$. They agree on
$U_M^1$ by \eqref{split:strict} and base change of determinants.
Choose $y$ equivariant with $v_F(\det y)=1$. Its determinant
valuation over $M$ is $e$, prime to $d$, so its image generates
$N_M/(M^\times J_M)$. By Lemma~\ref{split:restrict} we may use
the normalized operator on the new symplectic space, multiplied
by the right side of \eqref{split:norm}. It implements conjugation
on $\eta_M$, including on strict elements. Its $d$-th power must
give the action of $y^d=zh$. Indeed \eqref{split:relation} and
\eqref{split:strict} give
\[
          l_\Lambda(y)^{d a_M}
                =\omega_M(z)\theta_M(h).
\]
The new normalized operator has $d$-th power one. This verifies
the only power relation, giving a unique extension. Compactly
induce this extension.

To check independence, first hold the one-copy Weyl system fixed.
All equivariant elements form a subgroup whose intersection with
$F^\times J$ is $F^\times H$, by nondegeneracy.
Thus every equivariant element is of the form $y^b z_0 h_0$,
$z_0\in F^\times$, $h_0\in H$. Lemma~\ref{split:weil} on powers
and \eqref{split:strict} prove \eqref{split:norm} for all of
them. The normalized operator for a fixed equivariant element
is independent of which new system makes it equivariant, by the
observation following \eqref{split:relation}.

For two one-copy systems choose $j\in J$ conjugating one to the
other. Its simultaneous copy belongs to $J_M$. An equivariant
element for the first system is carried by $j$ to one for the
second, with the same scalar, since conjugation transports the
normalized operator. Conjugation by the same $j$ in $\Lambda_M$
does likewise. Thus \eqref{split:norm} holds for the second
system, with exactly the extension already constructed.
For two presentations of $\pi$ first use maximal conjugacy to
identify their simple characters on the same chain. The two
extensions now coincide up to equivalence on $N$ by the
isotypic assertion of Lemma~\ref{split:torsor}. Their lifted
simple characters agree by Lemma~\ref{split:repeat} and interior
restriction. A common one-copy system and a common $y$ give the
same defining relation on $N_M$. This also proves independence
of the splitting basis, since transfer to the repeated chain
is canonical for a fixed coefficient and the scalar condition
involves no basis. Changing the ground additive character of
conductor one rescales the coefficient inversely by a unit,
leaving the groups and transfer unchanged by the defining
recursion.

For a tower $F\subset M\subset L$ of finite tame extensions the
actual simple characters on the final chain agree. To see this,
take products of splitting bases. They form a splitting basis
over $E$ by the two successive valuation and residue tests.
Regroup the ground copies into blocks indexed by the basis of
$L/M$. On taking the $M$-linear interior, the diagonal blocks
give $\theta_M$ and the two strict radicals are trivial.
The resulting character is the transfer of $\theta_M$ to these
blocks. Indeed the interior theorem identifies its groups, and
the direct-sum rule determines it by those diagonal restrictions.
Restriction to $L$-linear maps therefore gives $\theta_L$ in
both constructions. Now the original $y$ is equivariant at
the intermediate stage by Lemma~\ref{split:restrict}.
Equation~\eqref{split:norm} applies there even though its
determinant valuation may exceed one. Its final scalar is
$l_\Lambda(y)^{[M:F][L:M]}$ and its final determinant valuation
is prime to $d$. Norm transitivity on the center proves equality
on the entire final normalizer.

All the constructions commute with transport of the field.
Taking the dual system and inverting the commutator character
transports the normalized operator to its contragredient, by
the order and trace conditions. This proves the duality assertion.

For the twist assertion, first let $\chi$ have last positive
unit level $t$ strictly greater than $\ell(\vartheta(\pi))$.
Choose $c$ of valuation $-t$ such that
$\chi(1+x)=\psi_F(cx)$ for $v_F(x)>t/2$, with $\psi_F$ of
conductor one. Then the character
$\theta(\chi\circ\det)$ on $H$ is simple for $\beta+c$.
Here is the verification. Translation by $c$ preserves the
centralizers, commutators and critical exponents. Translate
the defining sequence, inserting $c$ as scalar approximation
at the old initial level. On a scalar term use the old scalar
character times $\chi$ on the determinant, with the trivial
character at the zero term. On increments $X$ of degree $>t/2$
in ground units the determinant equals $1+\tr X$
modulo $\mathfrak p_F^{t+1}$ by expansion in a splitting basis.
This verifies the top trace condition. At every subsequent step
the correction is unchanged, and on the centralizer the new
character factors through the determinant over the parameter
field, by transitivity of determinants. This proves the claim
by the simple-character recursion \cite[\S\S3.1--3.3]{BK},
also on the repeated chain. In particular $H,J$ have not
changed. The repeated twist restricts on $M$-linear maps to
$(\chi\circ N_{M/F})\circ\det_M$. The Weyl operators may be
kept unchanged since a determinant twist multiplies each
representative by a scalar. The scalar at $y$ is multiplied by
$\chi(\det y)$, and over $M$ by $\chi(\det y)^{a_M}$,
as required.

For arbitrary $\chi$, the twist $\chi\pi$ is totally wild by
the unramified self twist criterion
\cite[\S1.1]{SplitTameII}. Choose $\chi_0$ of level greater than
the levels of $\pi$, $\chi\pi$ and $\chi$. Apply the result
just proved to $\chi_0(\chi\pi)=(\chi_0\chi)\pi$ and cancel the
common norm twist. This completes the proof.
\end{proof}

\begin{corollary}[The field action and the norm]\label{split:fieldnorm}
Suppose that $E^\times$ acts equivariantly on a Weyl system.
The scalar $l_\Lambda$ of \eqref{split:prime} on $E^\times$ is
a character extending $\theta|_{U_E^1}$. In the restricted system
of Lemma~\ref{split:restrict} the field scalar of the lifted
extension is
\[
                 l_{\Lambda_M}=l_\Lambda\circ N_{E_M/E}
                     \qquad\text{on }E_M^\times .
\]
\end{corollary}
\begin{proof}
The symplectic image is cyclic of $p$-power order, and
Lemma~\ref{split:weil} gives multiplicativity. On principal
units the normalized operator is the identity. The lifted
field group is generated by $E^\times$, $M^\times$ and
$U_{E_M}^1$, since the residue field is $k_M$ and the valuations
of the two uniformizers are $e,d$. All three act equivariantly
on the restricted system. On the first group apply
\eqref{split:norm}, on the second use the norm center, and on
the third apply \eqref{split:strict}.
\end{proof}

The injectivity in Lemma~\ref{split:fixed} concerns classes.
For example if $p\mid f(M/F)$ then an unramified twist of
order $p$ becomes trivial after lifting. In degree $d>1$ such
twists already preserve the ground center and give distinct
representations by Lemma~\ref{split:torsor}.

\begin{corollary}[Descent from a tame extension]\label{split:return}
Let $M/F$ be finite tame with $p\nmid f(M/F)$. Let $\pi_M$
be totally wild of degree $d$ over $M$ with central character
$\omega\circ N_{M/F}$. Suppose its endo-class lifted to a tame
Galois closure $L/F$ is Galois-fixed. There is a unique totally
wild $\pi$ over $F$ with center $\omega$ and lift $\pi_M$.
\end{corollary}
\begin{proof}
By Lemma~\ref{split:fixed} descend the class over $L$ to $F$.
Its lift to $M$ is the given class by injectivity from $M$ to
$L$. Take any representation in the descended class. Its central
character agrees with $\omega$ on $U_F^1$, since the quotient on
this pro-$p$ group has order dividing $[M:F]$ by comparison of
the centers over $M$. Modify by a tame twist using
Lemma~\ref{split:torsor}. With center now fixed, the discrepancy
over $M$ is an unramified twist of order dividing $d$. Norm
pullback on such characters is the $f(M/F)$-th power on the value
at a uniformizer and hence bijective. This proves existence and
uniqueness without any coprimality hypothesis on $[L:F]$.
\end{proof}

\section{Prescribing successive simple characters}\label{split:prescribed}

We keep $p$ odd. We give a construction in which one may fix
in advance the polynomial and character at each of a succession
of decreasing positive depths. The construction will also give
representatives for every other class in the same degree and
level bounds. No formula for a local constant of two distinct
classes enters the proof.

\subsection{A polynomial and a character at one step}

We use the split recursion and the polynomial calculations of
\cite[\S\S6.1--6.5]{Red}. We specify the facts needed from them.

\begin{definition}[Filtration and critical depth]
The valuation $\nu$ on each field extends $v_F$ without
renormalization, and on linear maps denotes the least shift
of the filtration. Write $\mathfrak a_s$ for maps of degree
at least $s$, and use $s+$ for a strict inequality. For a
coefficient $B$ put $E=F[B]$, $h=[E:F]$ and
$\mathfrak b_s=\End_E(V)\cap\mathfrak a_s$.
We work on a field line or a sum of field lines with shifted
norms. We write $H_B(s)$ and $J_B(s)$ for the intersections
of $H^1$ and $J^1$ with $1+\mathfrak a_s$ for $s>0$.
The negative critical exponent divided by the period is
$Q_B$, with $Q_B=\infty$ for a scalar. In the scalar case use
the full positive groups and the character of the determinant.
\end{definition}

For a simple approximation $G$ at $Q_B<\infty$, the recursion
gives
\begin{equation}\label{split:rec}
 \begin{aligned}
 H_B^1&=(1+\mathfrak b_{0+})H_G((Q_B/2)+),\\
 J_B^1&=(1+\mathfrak b_{0+})J_G(Q_B/2).
 \end{aligned}
\end{equation}
These are the strict and weak recursions of
\cite[\S3.1]{BK}. Intersection with a deeper filtration retains
the corresponding bounds on the factors. We use the critical
estimate of \cite[(6.1)]{Red}
\begin{equation}\label{split:crit}
 \nu([B,X])\ge t\quad\Longrightarrow\quad
 X\in\End_E(V)+\mathfrak a_{t+Q_B}
 \qquad(Q_B<\infty).
\end{equation}

\begin{lemma}[A commutator test]
If $\nu(X)\ge s>0$ and $\nu([B,X])\ge-s$ then
$1+X\in J_B(s)$. With the strict commutator inequality it belongs
to $H_B(s)$.
\end{lemma}
\begin{proof}
For $2s\ge Q_B$ in the weak case or
$2s>Q_B$ in the strict case, replace $B$ by $G$ and apply
induction. Otherwise subtract a centralizer increment by
\eqref{split:crit}. The remainder has degree at least $Q_B-s$
in the weak case and greater than $Q_B-s$ in the strict case.
Its commutator with $G$ has degree at least $-s$, respectively
greater than $-s$. This suffices by induction and
\eqref{split:rec}. The scalar case starts the argument.
\end{proof}

\begin{definition}[Weight of a polynomial]
Write $Z=P_B$ for the minimal monic polynomial of $B$ and
$\ell_B$ for the coefficient of $T^{h-1}$ on the reduced
representatives. Set $b_B=-\nu(\ell_B)$. Given a rational $0<u<Q_B$ of $p$-power denominator put
$w=b_B-u$, and give a polynomial the weight
\[
 \nu_w\Big(\sum_i f_i Z^i\Big)=
       \min_i\{\nu(f_i(B))+iw\},\qquad \deg f_i<h.
\]
The graded algebra is $(\operatorname{gr}E)[Z]$ with $Z$
homogeneous of degree $w$, by \cite[Lemma~6.5]{Red}.
\end{definition}

Suppose $E/F$ totally ramified of $p$-power degree. Let $n$
be the denominator of $hu$ in lowest terms. Choose a nonzero
homogeneous $c\in\operatorname{gr} E$ of degree $nw$ and a monic
polynomial
\[
     P=Z^n+\sum_{i<n} f_iZ^i,\qquad
     \nu_w(P)=nw,\qquad \operatorname{in}_{nw}P=Z^n-c.
\]

\begin{lemma}[The new field]
The polynomial $P$ defines a totally ramified field of degree $hn$.
Multiplication by $T$ on this field has critical depth $u$ if $n>1$
and $Q_B$ if $n=1$.
\end{lemma}
\begin{proof}
Such a polynomial exists by lifting $c$ in degree below $h$.
Because $b_B\in h^{-1}\mathbb Z$, the order of $w$ modulo
$h^{-1}\mathbb Z$ is $n$. Thus the graded quotient is a graded
field. Each nonzero homogeneous element is a monomial times an
invertible homogeneous coefficient. By
\cite[Prop.~6.8 and the last-column formula (6.8)]{Red},
$K=F[T]/P$ is a totally ramified field of degree $hn$.
In the basis of $n$ copies of $E$ shifted by $0,w,\ldots,(n-1)w$,
multiplication $A$ by $T$ satisfies
\[
       \nu(A-B)\ge-u,\qquad
       Q_A=\begin{cases}u&n>1,\\ Q_B&n=1.\end{cases}
\]
Here $B$ acts on the separate copies. In particular the use
of $E$ on this space requires no embedding of $E$ in $K$.
The initial matrix of the relative last columns is the graded
companion of $Z^n-c$. We also allow the identity step, with
$A=B$ and zero relative symbol.
\end{proof}

We choose the additive character $\psi_F$ of conductor one.
At a scalar start take $B=0$, or use a scalar already obtained
at a strictly greater depth. In particular when a new scalar is
added to a nonzero scalar its smaller depth leaves the level
unchanged.

\begin{definition}[The strict character]
In expressions below, $\tr$ is the matrix trace
over $F$. Put $D=A-B$, $s=u/2$. On the common strict group
$H_A(s+)=H_B(s+)$ take
\begin{equation}\label{split:strictchange}
 \theta_A(1+X)=\theta_B(1+X)
                  \psi_F(\tr(DX)).
\end{equation}
\end{definition}

\begin{lemma}[Extension of the strict character]
After transfer to the sum, each compatible extension to the positive
field units gives a simple character. On repetitions one uses the
determinant over $K$.
\end{lemma}
\begin{proof}
The character of the preceding step is first transferred to
the sum. By \cite[Lemma~6.9 and its proof]{Red} this gives a
simple character after prescribing on the positive field units
any extension of the indicated restriction. In fact at a proper
change the preceding coefficient is the defining approximation.
At equal degree the same earlier approximation works for both
coefficients at $Q_B$ and \eqref{split:strictchange} already
gives the required restriction there. In both cases invariance
under the new field translations follows from
\cite[Prop.~6.3]{Red}, since their commutators with $B$ have
degree at least their shift minus $u$. On repetitions take
the determinant over $K$ for the field character. The assertion
on the intersection follows by triangular decomposition, since
the preceding character and the trace correction are trivial
on each elementary off-diagonal factor. All of these arguments
use ordinary matrix traces and hold in equal characteristic,
even for inseparable parameter fields.
\end{proof}

\begin{lemma}[Prescription at the half index]\label{split:half}
On the one field line the extension may be prescribed by
\begin{equation}\label{split:square}
 C_{A,B}(X)=\theta_B(1+X)
       \psi_F\big(\tr(D(X-X^2/2))\big)
\end{equation}
for $X\in K$ of degree at least $s$. More generally one may
prescribe this value for $\nu(X)>\delta$ if $0<\delta<s$,
$3\delta>u$ and $2\delta+Q_B>2u$.
\end{lemma}
\begin{proof}
For $i=\nu(X)$ we have $\nu([B,X])\ge i-u$. For nonscalar $B$,
subtract a $B$-linear term by \eqref{split:crit}. The remainder
has degree at least $i+Q_B-u>Q_B/2$ and commutator with $B$
of degree at least $i-u>-(i+Q_B-u)$. Thus $1+X\in H_B^1$
by the strict test and additivity of the order lattice. For
a scalar this is automatic. The displayed prescription is a
character on the indicated field units. Indeed their increments
commute and all terms of degree at least three in the expansion
of the divided square have trivial trace character after
multiplication by $D$. The prescription agrees with
\eqref{split:strictchange} above $s$, and extension from an
open subgroup of the abelian group $U_K^1$ is possible.
\end{proof}

\begin{lemma}[Transfer of the prescription]
The prescription in Lemma~\ref{split:half} holds on sums of shifted
$K$-lines. Under tame extension one uses the trace additive
character and pulls the field character back by the norm.
\end{lemma}
\begin{proof}
Suppose it holds on the stated interval on one line, and repeat the
step on any sum of shifted $K$-lines. For a $K$-linear matrix
$X$ in that interval the same proof of membership gives
$1+X\in H_B^1$, and it is in $H_A^1$ by the centralizer
condition. The right hand side of \eqref{split:square} is
still multiplicative. Indeed, for two such matrices $X,Y$
the only possible extra term is
$\tr(D[X,Y])/2$. For a $K$-linear matrix $W$
the value of $\tr(DW)$ is the ordinary trace
on one copy of $K$ of the product of $D$ with multiplication
by $\tr_K W$, since $D$ acts identically on
every copy. This vanishes for $W=[X,Y]$. The character
therefore agrees with $\theta_A$ by the diagonal restrictions
and triviality on elementary off-diagonal shears. These
generate with the diagonal the indicated group by elimination,
since products of two allowed increments are strictly deeper.

In particular repeat on $K\otimes_F M$ with the shifts of
\S\ref{split:sec} for a tame extension $M/F$. Restrict to
multiplications by elements of this field. The old strict
character restricts to its interior lift and the matrix trace
on the repeated space is the trace from $M$ of the $M$-linear
matrix trace. Thus the same prescription holds with the
trace additive character and the norm pullback on positive
field units. The argument includes a half grade first attained
after enlarging the value group. No division by the residue
degree occurs.
\end{proof}

\subsection{The operators at the half index}

Consider any sequence of the preceding steps with strictly
decreasing $u$, starting at $B=0$ with the trivial character.
Use the choices of Lemma~\ref{split:half} at each step.
The last coefficient is denoted by $A_*$ and all preceding
operators are repeated on its ideal chain. We also allow
repetitions of this final line. Each earlier character identity
then holds on its full repeated group, by diagonal restriction
and the two unipotent radicals. At the step $B\mapsto A$ write
$D_*=A_*-B$. Thus $\nu(D_*-D)>-2s$. We have
\[
 H_{A_*}(s+)=H_B(s+),\qquad
 \theta_{A_*}(1+Y)=
       \theta_B(1+Y)\psi_F(\tr(D_*Y))
             \quad(1+Y\in H_B(s+))
\]
by successive restriction. The analogous identity at degree
$s$ holds between $A_*$ and $A$ with difference $A_*-A$.

\begin{proposition}[The centered operators]\label{split:centered}
Let $\eta_*$ denote the final Heisenberg action. For
$X\in\mathfrak b_s$ put
\begin{equation}\label{split:op}
 \mathcal D_s(X)=
 \eta_*(1+X)\left\{\theta_B(1+X)
       \psi_F\big(\tr(D_*(X-X^2/2))\big)\right\}^{-1}.
\end{equation}
These operators give a Weyl system on the summand at $s$ of the
final symplectic quotient. The summands at the different steps
are orthogonal and exhaust the quotient. On the field line the
system is equivariant under $F[A_*]^\times$. On repetitions it
agrees with the diagonal systems and the actual operators on
individual off-diagonal shears.
\end{proposition}
\begin{proof}
The groups at depths $s$ and greater for $A_*$ and $A$ agree,
since later steps have strictly smaller half index. For the weak
groups this follows from \eqref{split:rec} at a proper change.
For a same-degree change at $v<2s$ use a common predecessor at
the common critical depth and the weak test on each centralizer
increment of degree $i\ge s$, whose commutator with the other
coefficient has degree at least $i-v>-i$. This also shows
$J_{A_*}(s+)=J_B(s+)$, using the centralizer inclusion from the
weak test with $i>s$. In particular $1+X$ belongs to $J_{A_*}$.

An error of degree greater than $s$ in $X$ has no effect in
\eqref{split:op}, by the strict identity above. Applying that
identity to $(1+X)(1+Y)(1+X+Y)^{-1}$ gives
\[
 \mathcal D_s(X)\mathcal D_s(Y)
   =\psi_F\big(\tr(D_*[X,Y]/2)\big)
                       \mathcal D_s(X+Y).
\]
Indeed the increment in this product of three group elements
equals $XY$ modulo degrees $>2s$. The factors involving
$\theta_B$ cancel by multiplicativity.

We describe the radical on the homogeneous increments of degree
$s$ linear over $\operatorname{gr} E$. The pairing just obtained
is computed by applying the last coefficient on $E$ to the
matrix trace over $E$ of the relative companion times the
bracket. To see this, on each pair of copies the last column
is a map $z\otimes\ell_B$. Its trace against multiplication by
$x\in E$ is $\ell_B(zx)$. The same calculation in the presence
of shifts uses the opposite matrix entry. The resulting graded
duality is perfect. For an entry of degree $b_B-s$ in the
commutator with the relative companion choose the opposite
entry of degree $s$ by dividing an element of degree $b_B$
with unit last coefficient by the given entry, and vary its
residue scalar. Hence the radical is exactly the centralizer
of the relative companion on these symbols. It is the space of
$\operatorname{gr} K$-linear symbols, also for $n=1$.

Each radical symbol lifts to a $K$-linear increment $X'$ of
degree at least $s$. Its initial is the prescribed one since
the polynomial coordinates identify the two graded actions.
By the proof of Lemma~\ref{split:half}, $1+X'$ belongs to
$H_B^1$ also for a matrix increment commuting with $A$. It
belongs to $H_A^1$ and $(1+X)(1+X')^{-1}\in H_B(s+)$.
Thus the ratio in \eqref{split:op} can equally be evaluated on
$X'$ and with $A$ in place of $A_*$, by the two strict identities.
On a single line it is one by Lemma~\ref{split:half}.
On a sum of lines this ratio on $K$-linear initial increments
is an additive character by the bracket computation. It is
invariant under the independent signs of the summands, which
commute with both $B$ and $A$. Hence its off-diagonal terms are
trivial since $p$ is odd. Its diagonal restrictions are one by
the one-line calculation. This proves the assertion on the
radical, including a half index occurring only on a pair of
different shifts.

The contribution at $s$ commutes with the deeper weak group.
Indeed $1+X$ belongs to $H_B^1$ and $J_B(s+)$ normalizes
$\theta_B$. The commutator belongs to $H_B(s+)$ with increment
of degree $>2s$, so the further trace correction is trivial.
To see exhaustion, at a proper step \eqref{split:rec} reduces
the new quotient to $J_B(s)$ modulo its intersection with
$H_A^1$. The symbols at $s$ in $J_B(s)$ are precisely those of
$\mathfrak b_s$, since $Q_B>2s$. The deeper quotient equals
$J_B(s+)/H_B(s+)$, which is the entire previous quotient by
\eqref{split:rec}. At an equal-degree step the old and new
quotients are already both represented above $s$ and the whole
new symbol space is radical. The scalar beginning has zero
quotient. This proves exhaustion and orthogonality by induction.
On a diagonal entry \eqref{split:op} restricts to the one-line
formula. For an individual off-diagonal shear the square and
trace vanish and its preceding character is trivial.

Finally let $g\in F[A_*]^\times$ have degree $a$. Then
$\nu([B,g])\ge a-2s$. If $B$ is nonscalar, write $g=Um$ with
$m$ a $B$-linear translation of the same initial,
$\nu(U-1)\ge Q_B-2s$ by \eqref{split:crit}. For scalar $B$ take
$m=g$. Put $Y=gXg^{-1}$ and $Z_0=mXm^{-1}$. The commutator
$(1+Y)(1+Z_0)^{-1}$ lies in $H_B(s+)$, and its character under
$\theta_B$ is $\psi_F(\tr(B(Y-Z_0)))$. Indeed
apply \cite[Lemma~6.2]{Red} with parameter $Q_B$ and degrees
$Q_B-2s,s$. The extra term at equality vanishes since
$[B,Z_0]=0$. For scalar $B$ the quotient is the identity.
Replacing $\theta_B$ by $\theta_{A_*}$ replaces $B$ by $A_*$
in this trace. The resulting value is the ratio of the
denominators in \eqref{split:op} for $X,Z_0$. The preceding
determinants are equal. The linear terms agree by cyclicity,
using $[g,A_*]=[m,B]=0$. For the squares,
\[
 \tr\big(D_*(X^2-Z_0^2)\big)
 =\tr\big(D_*(Y^2-Z_0^2)\big)
   +\tr\big(U^{-1}[B,U]Z_0^2\big).
\]
The first term has positive degree. In the second one may
replace $U^{-1}$ by $1$ modulo $\mathfrak p_F$, after which
the trace vanishes by $[B,Z_0]=0$. Thus $g$ transports the
operator for $X$ to that for $Z_0$, as asserted.
\end{proof}

By Lemma~\ref{split:torsor} and Corollary~\ref{split:fieldnorm}
any character of $F[A_*]^\times$ agreeing with the final simple
character on principal units can be used as its field scalar.
On extending the base tamely, the field scalar is pulled back
by the norm. Indeed the system in \eqref{split:op} on the new
space is the restricted system of Lemma~\ref{split:restrict}.
The repeated formula agrees on diagonal and shear generators,
and restriction of the preceding determinant and the trace
in \eqref{split:op} gives the norm and the composed additive
character. This applies as well when the extended chain has
a half index absent on the original single line.

\subsection{Conjugation at a truncated level}

In this subsection use a full chain of period $r$ with constant
graded dimensions over $k_F$. We measure degrees, critical
depths and shifts in integer units of this chain, multiplying
the preceding degrees by $r$. Write $\mathfrak P^i$ for the
corresponding lattices, $U^i=1+\mathfrak P^i$ for $i>0$.
For a nonscalar coefficient $B$ let $b$ denote its critical
depth in these units. Put
\[
                 J_{B,*}=J_B^1\cap U^{\lceil b/2\rceil}.
\]

\begin{lemma}[Truncation]\label{split:trunc}
Let $0\le j<b$. Suppose a chain isometry $g$ normalizes
$H_B(j+1)$ and fixes its character. After left multiplication
by an element of $J_{B,*}$ it satisfies
\[
            \nu(gBg^{-1}-B)\ge-j .
\]
If $j\le\lfloor b/2\rfloor$ the resulting isometry can be
taken $F[B]$-linear.
\end{lemma}
\begin{proof}
Use induction on the number of proper changes of degree. Let
$G$ be the preceding coefficient at the last proper change,
including all changes of degree ratio one preceding that change.
Thus $\nu(B-G)\ge-b$ and the critical depth of $G$ is greater
than $b$. At depth $b+1$ the character is precisely the one
of $G$. If $G$ is nonscalar apply the lemma to $G$ with index
$b$. The multipliers used there belong to $J_{B,*}$ by
\eqref{split:rec}. If $G$ is scalar no adjustment is required.
We have obtained
\[
             T=gBg^{-1}-B,\qquad \nu(T)\ge-b.
\]
All the multipliers used below are in $J_{B,*}$, so they
normalize the receiving character at every depth.

Put $l=\max(j+1,\lfloor b/2\rfloor+1)$. Since
$\nu(gGg^{-1}-G)\ge-b$, the change of coordinates formula
\cite[Prop.~6.3]{Red} for $G$ at $b$ and the character recursion
for $B$ give
\begin{equation}\label{split:test}
          \psi_F(\tr(TY))=1
                       \qquad(1+Y\in H_G(l)).
\end{equation}
In fact the change of the $G$-character under $g^{-1}$ contributes
$gGg^{-1}-G$, and the linear correction contributes
$g(B-G)g^{-1}-(B-G)$. With scalar $G$ the first term is zero.
This test remains valid after every improvement of $T$.

Suppose now $\nu(T)\ge-v$ with $l\le v\le b$. Among the
approximations of $G$ choose the most recent $C$ of critical
depth $a\ge2v$, using the scalar approximation if necessary.
Then $\nu(B-C)>-2v$ since the proper changes following $C$ have
smaller critical depth, and $b<2v$. All $C$-linear increments
of degree at least $v$ belong to $H_G(l)-1$ by
\eqref{split:rec}. Equation~\eqref{split:test} therefore kills
the component of degree $-v$ of $T$ against the opposite
graded centralizer.

For scalar $C$ this already gives $\nu(T)>-v$ by full matrix
duality. Otherwise use the projection modulo commutators
\cite[(6.6)]{Red}. On one entry it sends
$x\otimes\ell_C(z\,\cdot)$ to $\kappa xz$, where
$\nu(\kappa)=-b_C$ in the current units. Its kernel is the
image of $[C,\,\cdot\,]$. It has the degree-preserving section
$t\mapsto\kappa^{-1}t\otimes\ell_C$. Thus the graded vanishing
just proved says its value on $T$ has degree greater than $-v$,
by the opposite-entry test in Proposition~\ref{split:centered}.
Subtract the section and apply \eqref{split:crit} to a preimage
under the commutator to obtain $X$ with
\[
              [C,X]\equiv T\pmod{\mathfrak P^{1-v}},
                 \qquad \nu(X)\ge a-v\ge v .
\]
We may replace $C$ by $B$ in this congruence. By the weak
membership test, $1+X\in J_{B,*}$. Replacing $g$ by $(1+X)g$
raises the bound on $\nu(T)$ to $1-v$, since the initial change
is $[X,B]$. This works at $a=2v$ as well.

Descending in $v$ gives $\nu(T)\ge1-l$. For
$j>\lfloor b/2\rfloor$ this suffices. Otherwise
\eqref{split:crit} gives a $B$-linear isometry $g_0$ with
$\nu(g-g_0)\ge\lceil b/2\rceil$. The commutator of
$gg_0^{-1}$ with $B$ has degree at least $-\lfloor b/2\rfloor$,
so $gg_0^{-1}\in J_{B,*}$ by the weak test. This proves the
stronger assertion.
\end{proof}

\subsection{Exhaustion with one prescribed sequence}

Fix a power $R$ of $p$ and a nonnegative integer $L$. Begin with
the trivial character on a line. At each of the depths
\[
                 u=L,\ L-1/R,\ \ldots,\ 1/R
\]
take the identity step or one of the $q-1$ nonzero choices of
$c$ above. At a class of degree $h$ the new degree $hn$ divides
$R$, since $n$ is the denominator of $hu$. Make one polynomial
and character choice per nonzero symbol after each given
sequence of choices. The identity step retains the preceding
coefficient and character. The normalized levels stay at most
$L$ since the first nonzero choice has this bound and later
changes have strictly smaller depth.

\begin{proposition}[Enumeration by successive choices]\label{split:list}
These choices give every totally wild class of degree dividing
$R$ and level at most $L$ exactly once. One may prescribe one
entire sequence of compatible polynomial and character choices.
For every other class the corresponding presentation agrees
through all the preceding steps up to the first different
symbol, where the two homogeneous minimal polynomials are
relatively prime.
\end{proposition}
\begin{proof}
Take two sequences with the same final degree $r$ and let
$u$ be the first depth with different choices. At least one
nonzero choice was made there, so $j=ru$ is integral. Use the
integer units of the preceding lemma on the final chain of
period $r$. The preceding coefficient $B$ can be identified
on the two spaces by a $B$-linear isometry, since there is
one line at every shift modulo the value group of $F[B]$.
The preceding characters are the same after transfer.
Write $C_i$ for the final coefficients and $\theta_i$ for
their characters. We have $\nu(C_i-B)\ge-j$ and
\[
  \theta_i(1+Y)=\theta_B(1+Y)
    \psi_F(\tr((C_i-B)Y))\qquad(1+Y\in H_B(j)).
\]
This follows by telescoping \eqref{split:strictchange}. The
groups and characters thus coincide at depth $j+1$.

Suppose that the final classes agree. By maximal conjugacy a
chain unit $g$ transports the first character to the second.
For nonscalar $B$, Lemma~\ref{split:trunc} applies at $j<b$.
The multipliers in $J_{B,*}$ belong to the receiving weak group
since every subsequent change occurs at a smaller depth than
$b$, by the weak recursion and the equal-degree group comparison
in Proposition~\ref{split:centered}. Thus we may assume
$\nu(gBg^{-1}-B)\ge-j$. Write $g=V(1+X)$ with $V$ a $B$-linear
isometry and $\nu(X)>0$ by \eqref{split:crit}. In the scalar
case take $V=g$ and $X=0$.

For a $B$-linear increment $Y$ of degree $j$, the change of
the preceding character is trivial. Indeed by the change of
coordinates formula its exponent is the trace against
$gBg^{-1}-B$. In the expression
$V[X,B](1+X)^{-1}V^{-1}$ we may drop $(1+X)^{-1}$ at this
precision, since $\nu([X,B])\ge-j$. The trace against $Y$
then vanishes by cyclicity. In the two remaining trace terms
only the initial of $V$ matters. The relative companions on
the two graded spaces are therefore conjugate by this initial,
by perfect last-coefficient duality. Subsequent changes have
degree greater than $-j$, so those companions have minimal
polynomials $Z^n-c_i$ or $Z$ for the identity. Distinct nonzero
choices give polynomials differing by an invertible constant,
and the identity polynomial is relatively prime to every
nonzero choice. This is a contradiction.

There are exactly $q^{RL}$ sequences, so Proposition~\ref{split:count}
gives exhaustion. At each step of a prescribed sequence use
its own compatible polynomial and character for the indicated
symbol. No other selection entered the separation argument.
Finally recover the actual extension in each class by
Lemma~\ref{split:torsor}.
\end{proof}

\subsection{Changing a fixed realization}

The last proper critical depth can be read from the groups
without comparing conductors of pairs. On a single field line
of degree $r>1$, write $b$ for this depth in ordinary chain
units. For $U=H_B^1,J_B^1$ put
\[
     i(U)=\min\{j\ge1:\dim_{k_F}
        (U\cap U^j)/(U\cap U^{j+1})>1\}.
\]

\begin{lemma}[Recovery of the last critical depth]
We have
\begin{equation}\label{split:detect}
  i(H_B^1)=\lfloor b/2\rfloor+1,\qquad
  i(J_B^1)=\lceil b/2\rceil,\qquad
  b=i(H_B^1)+i(J_B^1)-1 .
\end{equation}
\end{lemma}
\begin{proof}
Below each indicated index only the field units
contribute, by \eqref{split:rec}. At that index the centralizer
of the preceding proper approximation already contributes.
If the preceding degree is $h$, its graded dimension at every
index is $r/h>1$. There are $r/h$ shifted field lines with
distinct shifts modulo the value group of that field. For
each source line precisely one target line admits a nonzero
entry at the required shift, and the entry has one residue
coordinate. The same calculation includes the scalar
approximation. In particular conjugate maximal simple
characters have the same $b$.
\end{proof}

\begin{lemma}[Changes of the last column]
Suppose the last column of $B$ is changed without changing
degree, to a coefficient $A$ as above with
$\nu(A-B)\ge-b/2$ in ordinary chain units. The original full
character can then be retained.
\end{lemma}
\begin{proof}
Take a new field
increment $X$ of degree $i>0$. Since $\nu([B,X])\ge i-b/2$,
we can subtract a $B$-linear increment leaving $R$ of degree
at least $i+b/2$. For the preceding coefficient $G$ at $b$
we have $\nu([G,R])\ge i-b/2>-\nu(R)$ when $R\ne0$. Hence
$1+R\in H_G((b/2)+)$. Additivity of the order lattices and
the reverse argument show that the full strict and weak groups
coincide in the two realizations. The restriction of the old
character above $b/2$ already has the recursion for $A$,
since the linear change there is trivial. Taking its restriction
on the new field units therefore gives the identical simple
character by the extension argument at $b$. At $b/2$ itself
the centering in \eqref{split:square} can change by the linear
term. The scalar at a new uniformizer must be taken in the
original extended representation.
\end{proof}

\begin{lemma}[Variation of the field scalar]\label{split:variations}
Let two realizations of one totally wild representation on the
same chain have finite final critical depths $b,b'$ in ordinary
chain units. Fix $t\ge0$ with $2t<\min(b,b')$.
A change of the field scalar by a character trivial on units of
degree greater than $t$ transports to a change of the same kind
in the second realization, with preservation of its last positive
unit level.
\end{lemma}
\begin{proof}
Identify both simple characters and their normalizer by maximal
conjugacy. In the first presentation \eqref{split:rec} gives
\[
            N=E^\times J_{B,*},\qquad
            E^\times\cap J_{B,*}=U_E^{\lceil b/2\rceil}.
\]
Thus the specified character extends to $N$ by one on
$J_{B,*}$, which is normalized by $E^\times$. It is trivial
on $N\cap U^i$ for every integer $i>t$. Below the weak cut
the field factor must lie in $U_E^i$, and at or beyond that
cut the whole intersection is contained in $J_{B,*}$.
For the latter assertion write a member as a field multiplier
times an element of $J_{B,*}$ and use the same valuation test.
The last positive level on $N$ is the one on field units.
In the second presentation this character is trivial on
$J_{B',*}$, so the other factorization reads it as a field
character of precisely that level. The transport acts on the
entire character of $N$, including its values on elements of
nonzero valuation.
\end{proof}

\subsection{Evaluation at the first distinct symbol}

Return to ground valuation units. Write
$f_0=T,f_1,\ldots,f_l$ for the monics along a prescribed
sequence, omitting identity steps. Let $B_i$ be the successive
depths, $n_i=\deg f_i/\deg f_{i-1}$, and $b_i$ the negative
valuation of the last coefficient functional for $f_i$.
Then $b_0=0$ and
\[
           b_i=n_i(b_{i-1}-B_i)+B_i .
\]
Indeed only the last block in the reduced expansion contributes
to the last coefficient. A reduced polynomial of degree below
$\deg f_l$ has a unique expansion in monomials
$\prod_{i=1}^l f_{i-1}^{a_i}$ with $0\le a_i<n_i$. Its valuation
on the prescribed line is the minimum of the coefficient
valuations plus $\sum_i a_i(b_{i-1}-B_i)$, by the successive
powers norms.

\begin{lemma}[Evaluation on a different sequence]\label{split:external}
Let $Y$ be a field generator from a different sequence in
Proposition~\ref{split:list}. Suppose that the first differing
symbol has depth $m$ and $B_j$ is the first prescribed depth
at most $m$. Put
\[
 L_{j-1}=m,\qquad L_i=B_i+n_i(L_{i-1}-B_i)\quad (j\le i\le l).
\]
If there is no such $j$, set $j=l+1$ and $L_l=m$.
Then
\[
          \nu(f_l(Y))=b_l-L_l.
\]
For a reduced polynomial $P$ with valuation at least $b_l-v$
on the prescribed line,
\begin{equation}\label{split:loss}
             \nu(P(Y)/f_l(Y))\ge m-v .
\end{equation}
More generally, if $P$ has valuation at least $k(b_l-v)$ there
and $k\ge1$, then
\[
             \nu(P(Y)/f_l(Y)^k)\ge
                       m-v+(k-1)(L_l-v).
\]
\end{lemma}
\begin{proof}
The evaluations of reduced coefficients of degree below
$\deg f_{j-1}$ retain their valuations by the common powers
norm. At the first difference, $f_{j-1}(Y)$ has valuation
at least $b_{j-1}-m$, with equality if the other symbol is
nonzero. If $j=l+1$ the other symbol is nonzero, giving the
assertion directly. If $m>B_j$, that symbol is nonzero and the
leading power in $f_j$ strictly dominates. If $m=B_j$, the
initial relation for $f_j$ does not vanish on the other symbol,
by coprimality. In each case $\nu(f_j(Y))=b_j-L_j$.

Suppose the evaluation has been obtained through $i-1$ with
$i>j$. In a block of degree below $\deg f_{i-1}$ the possible
decrease in valuation is at most
\[
      \sum_{a=j}^{i-1}(n_a-1)(L_{a-1}-B_a)=L_{i-1}-m ,
\]
by the monomial expansion. In $f_i$ a lower term of exponent
$n_i-r$, $r\ge1$, therefore has valuation exceeding that of
the leading power by at least
\[
          r(L_{i-1}-B_i)-(L_{i-1}-m)\ \ge\ m-B_i>0.
\]
The leading power gives $b_i-L_i$, proving induction. The
total possible decrease on the reduced polynomial $P$ is at
most $L_l-m$. Subtracting $k(b_l-L_l)$ from the lower bound
$k(b_l-v)-(L_l-m)$ gives the last assertion, including
\eqref{split:loss}.
\end{proof}

\section{The split integral for two different classes}\label{pair:sec}

\begin{definition}[The quadratic factor]
Let $p\ge11$, let $\psi=\psi_F$ have conductor one and put $k=k_F$,
$q=|k|$. Write $\bar\psi$ for its character on $k$. For
$P\in F^\times$ put
\[
 \mathcal G_{F,0}(P)=
 \begin{cases}
 1& v_F(P)\text{ odd},\\
 q^{-1/2}\displaystyle\sum_{t\in k}
 \bar\psi(\overline{P\varpi_F^{-v_F(P)}}t^2/2)& v_F(P)\text{ even}.
 \end{cases}
\]
In the second case the choice of uniformizer changes the
coefficient by a square.
\end{definition}

Take two totally wild supercuspidals $\pi_A,\pi_B$ in different
tame twist classes, of degrees $m,n$ powers of $p$, allowing $1$.
Use the two presentations of Proposition~\ref{split:list}. We
denote the final coefficients by $A,B$, the fields by $K_i$,
their monics by $f_i$ and the field characters of
\eqref{split:prime} in the systems of Proposition~\ref{split:centered}
by $l_i$, $i=A,B$. A line uses its given character. Put
\begin{equation}\label{pair:args}
 G=f_B(A),\qquad R=f_A(B),\qquad Q=(-1)^mR,\qquad
 P=N_{K_A/F}G=N_{K_B/F}Q .
\end{equation}
The norm identity is the symmetry of the resultant with its sign,
valid with multiplicities. Matrix traces over $F$ will be written
$\tr$.

\begin{theorem}[The split integral]\label{pair:theorem}
In either characteristic the two Euler factors are one. Put
$S=-v_F(P)$. Then
\begin{align}
 \Delta_F(\pi_A\times\pi_B^\vee,\psi)
  &=\mathcal G_{F,0}(P)^{mn}l_A(G)^{-1}l_B(Q)
       \psi(n\tr A-m\tr B),\label{pair:central}\\
 \varepsilon_F(z,\pi_A\times\pi_B^\vee,\psi)
  &=q^{-S(z-1/2)}\Delta_F(\pi_A\times\pi_B^\vee,\psi).
       \label{pair:parameter}
\end{align}
In particular a tame twist by $\xi$ of the first representation
changes the factor by $\xi(P)^{-1}$.
\end{theorem}

We give the proof in several steps. All simultaneous characters
used below are constructed on the given two spaces. The
interchange of the two compact sections will follow from a
sequence of projections. We then calculate the resulting finite
Weil factors, retaining the scalars at both uniformizers.

\subsection{Two compact groups at each translate}

Choose a period $r$ divisible by $4mn$. Through the finite
calculation multiply all filtration degrees by $r$, including
the $Q_\delta,b_\delta$ of \S\ref{split:prescribed}. We need
only depths of nonidentity steps, which are multiples of $4$
in these units. Translate the valuation on $K_A$ by $j\in\mathbb Z$,
and leave that on $K_B$ unchanged. Use the minimum on their sum,
and denote degree by $\nu$. Write $\alpha=A\oplus B$.

\begin{definition}[The separating step]
At the first distinct choice, of depth $2h>0$, let $\delta$ be the
preceding coefficient on both spaces. Put
\[
 E=F[\delta],\quad d=[E:F],\quad U=\operatorname{gr}E,\quad
 w=b_\delta-2h,\quad Z=P_\delta .
\]
Then $Q_\delta>2h$ and $\nu(\alpha-\delta)\ge-2h$. The scalar
start $\delta=0$ is permitted. In the graded fields of the
two sides let $c_i$ be the degree-$w$ initial of $Z(i)$, using
zero for a higher valuation. Put
\[
 C_i=U[c_i],\quad p_i=\min_U(c_i),\quad e_i=\deg p_i,\qquad
 t_A=m/(de_A),\quad t_B=n/(de_B).
\]
\end{definition}

\begin{lemma}[Coprimality at separation]
The two relative symbols act by multiplication by $c_A,c_B$.
Their minimal polynomials over $U$ are coprime.
\end{lemma}
\begin{proof}
Here and below the graded fields of successive approximations
are regarded as nested by the powers norms. In fact a reduced
polynomial on a preceding field has the same valuation on the
next, with its initial acting by multiplication in the graded
algebra of that step. Refinement gives the assertion on the
final line. No inclusion of the ungraded fields is needed.
If $l$ is the order of $w$ modulo the shifts $(r/d)\mathbb Z$
of $U$, then $p_i=Y^l-c_i^l$ when $c_i\ne0$, and $p_i=Y$
otherwise. In particular $l$ is a power of $p$, and the two
polynomials are coprime. The relative symbol at this depth
is multiplication by $c_i$ by the last-column calculation in
Proposition~\ref{split:centered}.
\end{proof}

Write $H_i,J_i$ for the individual strict and weak groups.
To avoid confusing a side with an integer, denote the groups
on the sum by $\mathcal H_j,\mathcal J_j$. Use the individual
groups on the diagonal. In each rectangle use the increment
lattices of $H_\delta(h+1),J_\delta(h)$ respectively.

\begin{lemma}[Restriction to the strict group]
The character on $H_\delta(h+1)$ obtained by trace correction
restricts to the prescribed diagonal characters and is trivial
on both shears.
\end{lemma}
\begin{proof}
Repeated
groups here can be taken by restriction from a full chain by
adding shifted copies to fill the missing grades with constant
multiplicity. The lattice recursion is entrywise, and the
determinants and trace corrections on a corner agree with those
on the sum on extending an element by the identity. In particular
on the full $H_\delta(h+1)$ the diagonal prescription is given
by restriction of
\begin{equation}\label{pair:strict}
 \theta_\delta(1+Y)
       \psi\big(\tr((\alpha-\delta)Y)\big).
\end{equation}
This follows by applying \eqref{split:strictchange} at all
subsequent steps on the diagonal. The expression is a character
on this group since the product of two increments has degree
$>2h$. It is trivial on either shear, by the determinant
recursion or conjugation by a diagonal sign. These statements
include scalar steps with their determinant characters.
\end{proof}

\begin{lemma}[The two compact groups]\label{pair:compact}
The indicated lattices, with $1$ added, give groups.
On $\mathcal H_j$ the two diagonal characters and value one on
both radicals specify a $\mathcal J_j$-invariant character
$\theta_j$. Its commutator form on
$\mathcal J_j/\mathcal H_j$ is nondegenerate. Write $X_j,Z_j$
for the lower and upper weak rectangles in additive coordinates.
The strict rectangles are $X_{j+1},Z_{j-1}$, respectively.
\end{lemma}
\begin{proof}
In each slot the weak lattice is the sum of the tests
\[
         \nu(Y)\ge u,\qquad \nu([\alpha,Y])\ge-u
\]
over integers $u\ge1$ on the diagonal and $u\ge h$ on the
rectangles. For the strict lattice replace the second bound
by $1-u$ and the rectangular cutoff by $h+1$. Indeed the tests
for an individual coefficient follow from \eqref{split:rec}
and \eqref{split:crit}. Sufficiency was shown after
\eqref{split:crit}. Conversely, in the recursion each
centralizer term passes its test, and a summand of a preceding
approximation above the cut still passes the test on changing
the coefficient, since $u-Q\ge-u$ for $2u\ge Q$, strictly
for $2u>Q$. This proves necessity by induction, also with a
deeper lower bound on $u$ by intersection in the recursion.
On the rectangles one can replace $\delta$ by $\alpha$ in both
directions by the same inequalities at $2h$.

Two weak summands at $u,v$ have product of degree at least $u+v$
with commutator of degree at least
$\min(v-u,u-v)\ge1-u-v$. A rectangular product has $u+v\ge h+1$.
Thus products lie in the strict lattice. This proves closure,
normality, additivity of the quotient and block triangular
decomposition in either order by elimination. The quotient has
exponent dividing $p$, by multiplying each test by $p$.
For a lower rectangle the change $j\mapsto j+1$ decreases both
actual degrees by one. A weak test at the new translate implies
the old strict test at $u+1$. Conversely in the old strict test
at $v$ at least one bound is strict. Indeed the two actual
degrees, when finite, have the same parity since the individual
field steps are even, whereas $v,1-v$ have opposite parity.
Take $u=v$ if the first bound is strict and $u=v-1$ otherwise.
The upper calculation reverses the translate.

The diagonal groups normalize the appropriate rectangular
lattices by the product calculation. Reordering opposite strict
shears takes place in $H_\delta(h+1)$, where \eqref{pair:strict}
gives the required character. This proves multiplicativity.
A weak shear against a strict diagonal element gives a strict
shear as commutator. Against an opposite strict shear its
commutator is in $H_\delta(h+1)$ at depth at least $2h+1$.
Its $\theta_\delta$-value is one by weak normalization, and
the correction is trivial by depth. Together with individual
normalization these verify invariance.

The diagonal spaces are orthogonal to the rectangles by
triangularity. On the rectangles above $h$ the pairing is that
of the common coefficient, since opposing products have degree
$>2h$. This is the full rectangular part of its symplectic
space. Indeed below and at $h$ the weak terms of $\delta$
are strict modulo deeper weak terms by $Q_\delta>2h$ and
\eqref{split:rec}. Opposing slots pair only with one another,
so this remains a perfect pairing on the selected corners.
At $h$ the weak initials are exactly the $U$-linear maps,
by \eqref{split:crit}. Take $E$-linear lifts. They belong to
$H_\delta^1$ and hence pair trivially with deeper weak terms
by normalization and depth. With one another they pair by the
bracket against $\alpha-\delta$ in \eqref{pair:strict}.
By the last-coefficient duality of Proposition~\ref{split:centered}
the kernel on either rectangle consists of intertwiners of
$c_A,c_B$. It is zero by coprimality.
\end{proof}

\subsection{Interchange of the two sections}

In a smooth representation of $\GL_{m+n}(F)$ let $D_j$ be the
space of $\theta_j$-vectors fixed by $X_j$, denoting a shear
also by its coordinate.

\begin{lemma}[Projection between successive spaces]
Averaging over $Z_j$ identifies $D_j$ with $D_{j+1}$. Each
$D_j$ injects into both Jacquet modules.
\end{lemma}
\begin{proof}
Inside the $\theta_j$-space, $D_{j+1}$
is exactly the space fixed by $Z_j$. Indeed both descriptions
impose the same diagonal character, with trivial action on
$X_{j+1}$ and $Z_j$, by the strict rectangle identities.
Let $P_X,P_Z$ be the
averages of mass one over $X_j,Z_j$. Then
\[
 P_XP_Z|_{D_j}=[Z_j:Z_{j-1}]^{-1},\qquad
 P_ZP_X|_{D_{j+1}}=[X_j:X_{j+1}]^{-1}.
\]
Indeed a nonzero coset in either average gives a nontrivial
character of the opposite group by Lemma~\ref{pair:compact}.
The two indices are equal and the projections induce isomorphisms
between the two spaces. Iteration toward increasing $j$ gives
a single average over an increasing upper rectangle, and in
the other direction over an increasing lower rectangle. These
unions are the full radicals by the tests. A vector zero in
the corresponding space of coinvariants is a finite sum of
translation differences and is killed by a sufficiently large
average. Thus each $D_j$ injects into both Jacquet modules.
\end{proof}

Let $P_\pm$ be the upper and lower parabolics in the order
$m,n$, and let $I_\pm(z)$ be normalized induction with data
$\pi_A|\det|^{z/2}\boxtimes\pi_B|\det|^{-z/2}$. Denote by
$f_j^+(v)$ the section supported on $P_+X_j$, constant with
value $v$ on $X_j$, where $v$ runs over the inducing type tensor.
Let $f_j^-(v)$ use $P_-Z_{j-1}$ in the same way.

\begin{lemma}[Interchange of sections]\label{pair:interchange}
These sections exhaust $D_j$ in the respective inductions.
For the ordinary intertwiners, using additive entry measures,
\[
 J_{+|-}(z)f_j^-(v)=\operatorname{vol}(Z_{j-1})f_j^+(v),
 \qquad
 J_{-|+}(z)f_j^+(v)=\operatorname{vol}(X_j)f_j^-(v).
\]
\end{lemma}
\begin{proof}
The character extends to $\mathcal H_j X_j$ by one on $X_j$,
by invariance and the strict lower restriction. Triangular
decomposition now gives the asserted transformation of both
sections. The geometric lemma \cite[Lem.~2.12]{PairBZ} for
coinvariants in the inducing direction gives an upper bound for
the dimension. Every proper splitting of an inducing block
vanishes by supercuspidality. The full exchange for $m=n$
cannot contribute to the specified diagonal character space,
since it would give the opposite maximal simple character in
a supercuspidal of a different endo-class. On lines one uses
the distinct principal characters. The identity term contributes
the product of the dimensions of the two types by
Lemma~\ref{split:torsor}. Taking the specified compact character
space is exact and the modulus characters are trivial there.
This proves the bound, attained by the sections. Evaluation at
$1$ now gives the two integrals, first in their convergence
regions and then by continuation.
\end{proof}

\begin{lemma}[The Heisenberg model]
The translates of $f_{j+1}^+(v)$ by $X_j$ span, as $v$ varies,
the functions on $X_j/X_{j+1}$ with values in the type tensor,
in the positive open cell. They form the Heisenberg space for
$\mathcal J_j/\mathcal H_j$ with character $\theta_j$.
\end{lemma}
\begin{proof}
The upper shear acts trivially on the point mass by the
description of $D_{j+1}$, hence by the commutator character on
its translates. The diagonal weak groups act on the values,
since they act trivially on the additive quotient. The dimension
is the square root of the order of the symplectic space. In this
model $f_j^+(v)$ is constant and $f_{j+1}^+(v)$ is the point
mass. The same description applies in the exchanged order.
\end{proof}

\subsection{The graded flags}\label{pair:flags}

Use ordered powers on $1$ on each side and on $(1,1)$ for
$\alpha$. We first describe all three flags, grading each of
their initial spans. We retain the generator of a graded line
modulo the preceding lines. Put
\[
                    a=p_B(c_A),\qquad b=p_A(c_B).
\]
Both are nonzero.

\begin{lemma}[The individual flags]
For $0\le u\le t_i$ there is a monic
$Q_{i,u}$ of degree $de_i u$, with $Q_{i,0}=1$ and
$Q_{i,t_i}=f_i$, satisfying the following conditions.
\begin{enumerate}
\item For $u<t_i$ put
\[
  w_{i,u}=\operatorname{in}Q_{i,u}(i),\qquad
  d_{i,u}=\nu_i(Q_{i,u}(i))-u e_i w,
\]
where $\nu_i$ omits the translation $j$. The $d_{i,u}$ increase
strictly, and $w_{i,u}$ form a $C_i$-basis of
$\operatorname{gr}K_i$. On this side the graded powers flag
consists of the successive $U$-lines generated by
$c_i^v w_{i,u}$, $0\le v<e_i$, ordered first by $u$, each
refined by the graded powers flag on $E$.
\item On the opposite side the initial has degree $ue_iw$ and
equals $b^u$ for $Q_{A,u}(B)$ and $a^u$ for $Q_{B,u}(A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
In particular
\begin{equation}\label{pair:in}
       \operatorname{in}G=a^{t_B},\qquad
       \operatorname{in}R=b^{t_A},\qquad
       S=-m e_B t_Bw/r .
\end{equation}

Include the separating step also on a side where it is
the identity, with monic $Z$. After that step let $F_0,F_1,\ldots$
be the monics starting with the one just obtained. Write $v_k$
for the depth of the change $F_{k-1}\mapsto F_k$, $n_k$ for
the degree ratio, and $N_k=n_1\cdots n_k$, $N_0=1$. The
polynomial for $u=\sum_k u_k N_{k-1}<t_i$, $0\le u_k<n_k$,
is $\prod_k F_{k-1}^{u_k}$. This gives the asserted basis and
flag by the reduced expansions before Lemma~\ref{split:external}.
Indeed the polynomials, multiplied by $Z^v$ and the reduced
monics of the prefix, are monic of all successive degrees, and
their leading vectors are adapted to the filtration. In $d_{i,u}$
the weight of digit $k$ is
\[
 c'_k=b_{F_{k-1}}-v_k-e_i N_{k-1}w,
\]
using the last-coefficient notation for a monic. Thus
$c'_1=2h-v_1>0$ when present, and
$c'_{k+1}=n_k c'_k+v_k-v_{k+1}$, which proves strict increase
even on carrying. For the opposite evaluation $F_0$ has precisely
the value of its homogeneous polynomial on the opposite symbol,
in degree $e_iw$. Each further step raises the preceding initial
to the degree ratio, by the strict dominance estimate in the
proof of Lemma~\ref{split:external}. If $F_0=Z$ the opposite
symbol is nonzero and the first such dominance follows already
from $v_1<2h$. This proves both assertions. In particular the
joint powers are independent.
\end{proof}

\begin{lemma}[The joint flag]
For the joint flag merge the two lists $d_{A,u}+j,d_{B,v}$ in
increasing order, taking both entries on equality. With $u,v$
entries already taken on the respective sides, the next group
has generator
\begin{equation}\label{pair:merge}
 a^v w_{A,u},\qquad b^u w_{B,v},\qquad
             (a^v w_{A,u},b^u w_{B,v}),
\end{equation}
respectively for a first-side entry, a second-side entry, or
an equality. Take successive powers of the symbol $c_A\oplus c_B$
on that generator, of lengths $e_A,e_B,e_A+e_B$ respectively,
and refine each $U$-line as before.
\end{lemma}
\begin{proof}
Use the monics
$Q_{A,u}Q_{B,v}Z^t$ followed within each line by the prefix
monics. Before applying $Z^t$ the two degrees are
$(u e_A+v e_B)w$ plus the two list entries, an exhausted entry
being infinite. On equality the two cyclic vectors together
generate the product by coprimality. In particular their first
$e_A+e_B$ powers are independent over $U$, also when one symbol
is zero. Applying the prefix monics gives adapted vectors by
the powers norms. This proves the rule for all $j$.
\end{proof}

\subsection{Centered operators and the upper unipotent}

\begin{lemma}[The joint symplectic space]
At a depth $s\ge h$ use the common coefficient $D$ after the
steps of depth $>2s$, and put $U_s=\operatorname{gr}F[D]$.
Then $Q_D>2s$. The orthogonal summand of degree $s$ of the
joint space is
\begin{equation}\label{pair:layer}
 \End_{U_s}(\operatorname{gr}(K_A\oplus K_B))_s
       \big/ \{Y:[c_s,Y]=0\},
\end{equation}
where $c_s$ is the relative symbol at $2s$, taken zero for an
absent step. The denominator denotes the centralizer in this
degree. The form is given by
\[
 \psi\big(\tr((\alpha-D)[X,Y])\big)
\]
on $F[D]$-linear lifts. Equivalently use the induced
last-coefficient form on the relative trace of $c_s[X,Y]$.
\end{lemma}
\begin{proof}
For $s=h$ this is the pairing in Lemma~\ref{pair:compact}.
For $s>h$ the symbol is common, acting as an element of $U$.
Indeed above $h$ the groups are those for $\delta$ and the
character differs by the trace in \eqref{pair:strict}. Thus
\eqref{pair:layer} and the orthogonal splitting follow from
Proposition~\ref{split:centered} on the repeated prefix and
Lemma~\ref{pair:compact}. The summands below $h$ are individual.
\end{proof}

\begin{lemma}[The centered action]
On $F[D]$-linear lifts $X$ of degree at least $s$ the centered
operator of this summand is the action of $1+X$ divided by
\begin{equation}\label{pair:center}
   \theta_D(1+X)
    \psi\big(\tr((\alpha-D)(X-X^2/2))\big).
\end{equation}
\end{lemma}
\begin{proof}
To check this for mixed increments, the analogue of
\eqref{pair:strict} holds with $D,s$ at depth $s+1$ by successive
restriction. Applying it to $(1+X)(1+Y)(1+X+Y)^{-1}$ gives
the Weyl law with half the displayed bracket, as in
\eqref{split:op}. On diagonal increments this is the prescribed
system, and on either individual shear the divisor is one.
These generators determine the operators on the sum. In
particular the shears on the two rectangular spaces are actual
translations and modulations.
\end{proof}

\begin{lemma}[Transport of the powers flag]
Suppose $\nu(\alpha-D)\ge-z$, $z<Q_D$, and use a filtration
basis of $F[D]$-lines with generators $u_i$ on the sum. There is
a map $T$ such that for $\deg f<[F[D]:F]$,
\begin{equation}\label{pair:transport}
 T(f(D)u_i)=f(\alpha)u_i,\qquad
 \nu(T-1)\ge Q_D-z,\qquad \nu([D,T])\ge-z .
\end{equation}
\end{lemma}
\begin{proof}
Take $T=1$ in the scalar case. For the other cases write $L_i$
for the first formula on one line with generator $u_i$, and
give its domain the corresponding shift. Then
$\alpha L_i-L_iD=P_D(\alpha)u_i\otimes\ell_D$. Under the
projection modulo commutators of \cite[(6.6)]{Red} only
$(\alpha-D)L_i$ contributes on the left, and the projection
preserves the exact degree on the right by the last-coordinate
section. Thus $\nu([D,L_i])\ge\nu(L_i)-z$. By
\eqref{split:crit} its initial is linear over $U_s$, with
$U_s$ here denoting the graded field of $D$, and
$L_i(1)=u_i$ implies $\nu(L_i)=0$. The approximating
$F[D]$-linear map agrees with the map $x\mapsto xu_i$ up
to degree $Q_D-z$, by evaluating at $1$. This gives
\eqref{pair:transport}.

The generators may be taken to be the actual monic columns of
the initial $F[D]$-lines in the flags just constructed. For
$s>h$ refine the prefix monics by their own reduced expansions
up to $D$. The resulting consecutive $F[D]$-blocks are adapted
by their initial vectors, and the transported blocks are the
actual consecutive powers blocks by monicity. The same argument
works on a single side at every step, including those below $h$.
\end{proof}

In the ordered powers on one side write $N_i^+$
for the upper unitriangular group. Its generic character is
$\psi(\tr(iY))$ on $1+Y$, by the subdiagonal
ones of the column companion.

\begin{lemma}[Whittaker functionals on the types]
The generic character agrees with $\theta_i$ on $N_i^+\cap H_i$.
A nonzero generic row on the type extends to a Whittaker
functional by compact induction.
\end{lemma}
\begin{proof}
At degree $s>0$ now take $D$
after all steps of depth $\ge2s$ on that side, so $Q_D\ge2s$,
and let $z<2s$ bound the remaining depths. Then $H_i(s)=H_D(s)$
with the trace correction by $i-D$. Its degree-$s$ initials
are $F[D]$-linear on grades by the strict recursion. An upper
increment has strictly block upper initial in the graded
$F[D]$-lines, since the first vector of each line generates it.
Lift one elementary upper block to $X$ linear over $F[D]$ and
put $Y=TXT^{-1}$ using \eqref{pair:transport} on this side.
It is strictly upper in the actual powers flag. We have
\[
 (1+Y)(1+X)^{-1}\in H_D(s+1),\qquad
 \theta_D((1+Y)(1+X)^{-1})
       =\psi(\tr(D(Y-X))).
\]
For nonscalar $D$ this is \cite[Lemma~6.2]{Red} with parameter
$Q_D$ and lower bounds $Q_D-z,s$ for the increments $T-1,X$.
For scalar $D$ the quotient is one. Since the determinant
of $1+X$ over $F[D]$ is one and $\tr(DX)=0$,
we obtain $\theta_i(1+Y)=\psi(\tr(iY))$.
Removing the initial by these elementary factors and increasing
the degree proves the claim, by continuity at $1$.

The intersection $N_i^+\cap K_i^\times J_i$ is contained in $J_i$
by the first vector and determinant. In fact the field factor
has valuation zero and fixes the initial of $1$, hence is
principal. Projection onto the generic character of this
intersection has positive trace on the type. The strict
restriction just proved makes the projection an average on an
isotropic image in $J_i/H_i$, and every nonidentity displacement
has trace zero by conjugation. The resulting row extends by
compact induction to a Whittaker row, integrating against the
inverse generic character over
$(N_i^+\cap J_i)\backslash N_i^+$. This is compact on each
vector by support modulo the center and the determinant condition.
It recovers the chosen row on vectors supported on the inducing
group, with the identity coset of mass one.
\end{proof}

Use a unit vector
$v_i$ giving this row there by the inner product, linear in the
first argument, and write $\ell_i'$ for the extended functional.

\begin{lemma}[The Lagrangian of the powers flag]\label{pair:lag}
For each $s\ge h$, the image in \eqref{pair:layer} of the
strictly upper maps for the graded joint powers flag is a
Lagrangian. An evaluation row transforming by the generic
character in this flag is fixed by the corresponding centered
operators. The same assertions hold for the individual flags
on all their layers.
\end{lemma}
\begin{proof}
Use $D$ before the step of depth $2s$ and
\eqref{pair:transport} with $z=2s$. For an elementary strictly
upper block $X$ and $Y=TXT^{-1}$ the preceding commutator formula
again holds. Here the boundary term in \cite[Lemma~6.2]{Red}
is $\tr((T-1)X[D,X])=0$. In the correction by
$\alpha-D$ one may omit the right inverse of $1+X$ because
$\nu(Y-X)>s$. Thus
\[
 \theta_j((1+Y)(1+X)^{-1})
              =\psi(\tr(\alpha(Y-X))).
\]
Since $X^2=0$, the divisor \eqref{pair:center} equals
$\psi(\tr(\alpha X))$. The action of $1+Y$ on
the row is given by the generic character. This proves the
fixed-row assertion on the elementary blocks. Their images
span, since a strictly upper graded map linear over $U_s$
has zero diagonal blocks by the first generators.

For isotropy one may compute the relative trace. Within each
cyclic group of consecutive $U_s$-lines the symbol sends each
line at most one place forward and preserves the group. A
bracket of two strict upper maps drops at least two places.
At $h$ use the groups in \eqref{pair:merge}, and above $h$
use the consecutive lines over the next graded field in the
common prefix expansion. Thus the relative trace vanishes.
Between distinct groups the upper rectangle gives half the
quotient by opposite pairing. Within one group the strict
upper space meets the centralizer in zero, since a commuting
map killing the cyclic generator kills the group. Let $l'$
be the order of $2s$ modulo the shifts of $U_s$. If $s$ is
outside the subgroup generated by $2s$ modulo these shifts,
there is no slot in this group. Otherwise a permitted column
minus row is $(l'+1)/2\bmod l'$, since successive powers have
degree difference $-2s$ modulo prefix shifts. Write the length
$Ml'+\epsilon$, where the extra line $\epsilon=1$ is allowed
for a zero symbol if $l'>1$. For $l'=1$ take $\epsilon=0$.
The strict upper, full and centralizer dimensions over $k$ are
\[
 M(Ml'-1)/2+M\epsilon,\qquad M^2l'+2M\epsilon,\qquad M.
\]
Indeed sum the positive allowed differences for the first count,
count all slots for the second and use one multiplication per
active field for the third. The extra zero line has no self
slot. This proves the dimension and hence the lemma.
\end{proof}

\subsection{Evaluation at the two ends}\label{pair:ends}

\begin{definition}[The two local integrals]
Assume first that the representations are unitary. Put
$\ell=\ell_A'\otimes\ell_B'$. Take additive measure self-dual
for $\psi$ in every entry, so $\mathcal O_F$ has volume
$q^{1/2}$. The rectangles are dual by trace. For upper shears
$u(Z),u'(Y)$ with block sizes $m,n$ and $n,m$ respectively and
the unsigned exchange
$w_0=\left(\begin{smallmatrix}0&1_m\\1_n&0\end{smallmatrix}\right)$,
put
\[
 \begin{aligned}
 \lambda_-(f)&=\int\ell f(u(Z))\,\psi(-Z_{m1})\,dZ,\\
 \lambda_+(f)&=\int\ell f(w_0u'(Y))\,\psi(-Y_{n1})\,dY .
 \end{aligned}
\]
\end{definition}

\begin{lemma}[Normalization of the intertwiner]
For the sections of Lemma~\ref{pair:interchange},
\begin{equation}\label{pair:raw}
 \lambda_+J_{+|-}(z)=\omega_{\pi_B}(-1)^m
       \gamma_F(1+z,\pi_A\times\pi_B^\vee,\psi)\lambda_- .
\end{equation}
The operators are regular on the unitary axis.
\end{lemma}
\begin{proof}
Apply \cite[Th.~A.1]{Red} to the two distinct inertial lines.
The formula
uses the raw integral over the upper rectangle in normalized
induction. Its proof uses the local equation of
\cite[Th.~(2.7)(iii)]{JPSS}, including the equal-rank case.
The Euler factors are one by \cite[\S8]{JPSS}, also treated in
\cite[Lemma~15.1]{Red}.
At $z=0$ the phase of the gamma factor in \eqref{pair:raw} is
therefore $\Delta_F(\pi_A\times\pi_B^\vee,\psi)$ by the
monomial formula and unitarity.
\end{proof}

Fix $z=0$. Let $g$ have as columns the joint powers in the
two individual bases. Write $R_{\rm rt}$ for right translation
and set
\[
 L_j^\pm=\lambda_\pm\big(R_{\rm rt}(g^{-1}) f_j^\pm(v_A\otimes v_B)\big).
\]
The resulting evaluation row transforms by the generic character
in the joint powers flag, since $g^{-1}\alpha g$ has subdiagonal
ones.

\begin{lemma}[Evaluation at the endpoints]
For sufficiently large positive $j$ the row $L_j^+$ is given by an
individual matrix coefficient of $G^{-1}$, and for sufficiently
large negative $j$ the row $L_j^-$ by one of $R^{-1}$.
\end{lemma}
\begin{proof}
For sufficiently large positive $j$ we have
\begin{equation}\label{pair:end}
 L_j^+=\psi(-m\tr B)\,|\det G|^{n/2}
    \operatorname{vol}(X_j)\,(\Lambda_A(G^{-1})v_A,v_A).
\end{equation}
Indeed replace the columns after the first $n$ by successive
powers times $f_B$. This upper unitriangular operation has first
superdiagonal sum $-m\tr B$. The new matrix is
$g_+=\left(\begin{smallmatrix}C&G\\1&0\end{smallmatrix}\right)$,
giving the asserted character since $g^{-1}=(g^{-1}g_+)g_+^{-1}$.
We have
\[
 w_0 u'(Y)g_+^{-1}=
 \begin{pmatrix}
 G^{-1}&-G^{-1}C\\ YG^{-1}&1-YG^{-1}C
 \end{pmatrix}.
\]
The lower coordinate is $x=(1-YG^{-1}C)^{-1}YG^{-1}$ when
the lower right block is invertible, as required on support.
Conversely $Y=(1+xC)^{-1}xG$ for every $x\in X_j$ once this
rectangle is sufficiently small. The differential sends
$H$ to $(1+xC)^{-1}H(1+Cx)^{-1}G$. Both first determinants
$\det(1+xC),\det(1+Cx)$ are units on this rectangle, so the
absolute Jacobian is $|\det G|^n$. The remaining integrand
is constant there by smoothness, with Levi entries at zero
$G^{-1},1$ and modulus factor $|\det G|^{-n/2}$. This proves
\eqref{pair:end} without assuming nonvanishing.

The positive section in order $B,A$ at translate $1-j$ is
$x\mapsto\operatorname{flip} f_j^-(w_0x)$ with the tensor
factors exchanged. The joint frame in that order is $w_0^{-1}g$.
Substitution in the positive integral there gives exactly
$L_j^-$. Hence for sufficiently large negative $j$
\begin{equation}\label{pair:endminus}
 L_j^-=\psi(-n\tr A)\,|\det R|^{m/2}
   \operatorname{vol}(Z_{j-1})\,(\Lambda_B(R^{-1})v_B,v_B).
\end{equation}
\end{proof}

\begin{lemma}[Overlap of fixed lines]
For a Lagrangian $I$ let $P_I$ be the average of its centered
operators. In a Heisenberg space $\mathscr V$ this is a
rank-one projection, and
\begin{equation}\label{pair:overlap}
 \tr(P_I P_{I'})=
     \frac{\dim\mathscr V\cdot |I\cap I'|}{|I|\,|I'|}>0 .
\end{equation}
\end{lemma}
\begin{proof}
Only opposite displacements contribute to the trace, with
multiplier one. By Lemma~\ref{pair:lag} the individual vectors
are fixed on such lines. By Proposition~\ref{split:centered}
and \eqref{split:prime} a field multiplier acts by its scalar
times the linear Weil implementation. Both endpoint coefficients
are therefore nonzero. Below $h$ the symplectic actions of
$G,R$ are trivial by \eqref{pair:in}, since the later prefix
fields on grades contain $C_A,C_B$ respectively. Equivariance
of the centered system excludes a further displacement.
\end{proof}

Put $\operatorname{ph}(y)=y/|y|$ for $y\ne0$. At translate $j$
let $L$ be the Lagrangian of Lemma~\ref{pair:lag} on the summands
of degrees $\ge h$, and $I$ the sum of the two individual ones
there. Write $X=X_j/X_{j+1}$ and $Z'=Z_j/Z_{j-1}$.

\begin{lemma}[The change of phase]
The phase of $L_j^+/L_{j+1}^+$ is
\begin{equation}\label{pair:step}
 T_j=\operatorname{ph}\!
 \sum_{\substack{x\in X\cap(L+I+Z')\\ x=y+z,\ y\in L,\ z\in I+Z'}}
                      \psi_0(-\langle y,z\rangle/2),
\end{equation}
counting each $x$ once.
\end{lemma}
\begin{proof}
If $L_{j+1}^+\ne0$, the row
is nonzero on the point mass. By Lemma~\ref{pair:lag} it
factors on the upper summands through the fixed row of $L$.
The lower factors of the two section vectors coincide and
the upper factors are fixed by $I+X$ and $I+Z'$ respectively.
Equation~\eqref{pair:overlap} gives nonvanishing on both.
Subdivide the constant into translates of the point mass by
$X$. Outside $L+I+Z'$ a displacement in $L\cap(I+Z')$ forces
the term to vanish. Inside this sum the Weyl law gives the
displayed character for the ratio to the point mass, independent
of the decomposition. This proves the formula back to $j=0$.
In particular there is no linear character in the sum. In
the reverse order the same argument works back to translate
one. Reversal interchanges the two rectangular fixed lines
at the opposite translate $-j$ and preserves their positive
mutual inner product. Thus the inverse reversed phase at
translate $-j$ is $T_j$.
\end{proof}

Write $W_i$ for the Weil implementation on the individual
space and put
\[
 w_A^*=\operatorname{ph}(W_A(\Ad G^{-1})v_A,v_A),
 \qquad
 w_B^*=\operatorname{ph}(W_B(\Ad R^{-1})v_B,v_B).
\]

\begin{proposition}[Product of the phases]
For unitary data,
\begin{equation}\label{pair:omega}
 \begin{aligned}
 \Delta_F(\pi_A\times\pi_B^\vee,\psi)
    &=\Omega\,l_A(G)^{-1}l_B(Q)
                \psi(n\tr A-m\tr B),\\
 \Omega&=\frac{w_A^*}{w_B^*}\prod_{j\in\mathbb Z} T_j .
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{pair:raw} on $f_0^-$ and
Lemma~\ref{pair:interchange}, the central value is
$\omega_{\pi_B}(-1)^m\operatorname{ph}(L_0^+/L_0^-)$.
All measures and modulus factors are positive. Substituting
the two ends gives \eqref{pair:omega}.
The product can be taken between any sufficiently distant ends
by \eqref{pair:end} and \eqref{pair:endminus}. The external
sign in \eqref{pair:raw} changes $R$ to $Q$, since a base
scalar acts trivially on the symplectic space.
\end{proof}

\subsection{Finite Weil operators}

All spaces in \eqref{pair:layer} carry alternating forms over
$k$ by the relative trace and the induced last coefficient,
composed with $\bar\psi$ for the Weyl law. Put
\[
  \chi=\text{quadratic character of }k^\times,\qquad
  \gamma=q^{-1/2}\sum_{t\in k}\bar\psi(t^2/2),\qquad
  \gamma^2=\chi(-1).
\]

\begin{lemma}[Normalization of the Weil operators]
Normalizing the quotient of the even and odd determinants to one
gives a Weil action compatible with orthogonal sums. It agrees
with Lemma~\ref{split:weil} on $p$-elements.
\end{lemma}
\begin{proof}
In the function model of Lemma~\ref{split:weil} over $k$ an
implementing operator is unique up to scalar by the Heisenberg
theorem. It commutes with reflection $f(t)\mapsto f(-t)$,
since reflection implements the central $-1$ and has trace
one. Normalize the quotient of the determinants on the even
and odd functions to be one. Their dimension difference is
one, so this gives a linear action $W$, compatible with
orthogonal sums by tensoring the reflections and evaluating the
two determinants. It agrees on $p$-elements with
Lemma~\ref{split:weil}. Indeed a $p$-element stabilizes a
$k$-Lagrangian, and in its function model the normalized shears
and $p$-power permutations are those of that proof.

On a Lagrangian fixed line its stabilizer acts by $\chi$ of
the determinant on the Lagrangian. In fact a symmetric shear
acts by an even quadratic phase equal to one at zero, already
normalized. For a linear permutation the determinant quotient
is its sign on all vectors by pairing nonzero opposites.
This is $\chi$ of the determinant, as seen on elementary matrices
and scaling one coordinate by a generator of $k^\times$. On a
plane with $\langle x,z\rangle_k=1$ in the order translation,
modulation, the rotation $x\mapsto z,\ z\mapsto-x$ has operator
\begin{equation}\label{pair:fourier}
            f\longmapsto \gamma^{-1}q^{-1/2}
                        \sum_{u\in k}\bar\psi(-tu)f(u).
\end{equation}
Indeed let $\mathcal F$ be this transform without $\gamma^{-1}$
and let $M$ be multiplication by $\bar\psi(t^2/2)$. Completing
the square gives $(\mathcal F M)^3=\gamma\mathcal F^2$.
The corresponding matrices satisfy the relation without
$\gamma$, since $M$ implements $(v,l)\mapsto(v,l-v)$.
This forces the indicated scalar.
\end{proof}

\subsection{Reduction to a single equality of grades}

\begin{definition}[The two lines]
In \eqref{pair:layer} for every $s\ge h$ keep one $C_A$-line
and one $C_B$-line with generators of the same degree zero.
The resulting spaces together have the form
\[
                V_A\oplus V_B\oplus X\oplus Z',
\]
with $X,Z'$ the lower and upper rectangles. This is an
orthogonal summand with $X,Z'$ paired. Indeed every common
symbol above $h$ acts by multiplication in $U$, and the symbol
at $h$ preserves the two lines. Let $I_i^*$ be the individual
Lagrangians in $V_i$ from the powers on $1$ of $c_i$, and
$L^*$ the joint Lagrangian from the powers on $(1,1)$ of
$c_A\oplus c_B$, with each $U$-line refined by the prefix
flag.
\end{definition}

Write
\[
       U_A=W(\Ad a),\qquad
       U_B=W(\Ad b)
\]
on the two individual systems. These actions are symplectic
by the relative trace description and have $p$-power order,
since $a,b$ have a $p$-power in $\operatorname{gr}F$.

\begin{definition}[The coefficient for a pair of lines]
Choose unit fixed vectors $v_i^*$ for $I_i^*$ and unit fixed
vectors $d_X,d_Z$ for $X,Z'$ with positive mutual inner product.
Let $\ell^*$ be a nonzero fixed row for $L^*$. Put
\begin{equation}\label{pair:kappa}
 \kappa=\operatorname{ph}
 \frac{\ell^*(v_A^*\otimes U_Bv_B^*\otimes d_X)}
      {\ell^*(U_Av_A^*\otimes v_B^*\otimes d_Z)} .
\end{equation}
\end{definition}

\begin{lemma}[Reduction to one pair of lines]\label{pair:reduction}
One has $\Omega=\kappa^{t_At_B}$.
\end{lemma}
\begin{proof}
On inserting $d_X,d_Z$ in $\ell^*$ the Riesz lines of the
resulting rows are respectively those of
\[
            v_A^*\otimes U_Bv_B^*,\qquad
            U_Av_A^*\otimes v_B^* .
\]
Indeed for the first cut project the cyclic flag onto the
first component and intersect it with the second. The first
$e_A$ powers give a section over $U$, and subtraction of earlier
columns gives $p_A(Y)Y^j$, $0\le j<e_B$, for the remaining
columns. Thus the second flag is multiplied by $b$. Strict
upper maps on the two resulting flags lift using this section
and the inclusion of the second component, with zero upper
rectangle. This is valid on each layer since the section is
$U$-linear. Their diagonal images fix the restricted row since
the remaining lower displacement fixes $d_X$. Interchanging
the components gives the second assertion. Nonvanishing follows
from \eqref{pair:overlap}.

Split the endomorphisms at translate $j$ by the groups of
\eqref{pair:merge}, keeping the two lines at an equality
together. The forms and their radicals split into the internal
spaces and the opposite slots between groups. On the latter
the joint flag takes the entire upper half. The individual
flags use the same order within each side, even after scaling
the generators, since intermediate lines are already completed.
Thus on slots between groups the row takes one of the two
polarizations in each cross rectangle. The resulting factor
in \eqref{pair:step} is one by positive mutual inner product.
Inside an unpaired group there is no rectangle. At equality
of the entries $u,v$ the generators of \eqref{pair:merge}
have the same shifted degree. In those coordinates the two
individual lines are represented by $U_A^{-v}v_A^*$ and
$U_B^{-u}v_B^*$, up to scalars cancelling in the quotient.

Write $H_i(t)=\operatorname{ph}(U_i^t v_i^*,v_i^*)$, which
is defined by \eqref{pair:overlap}. With the inner product
linear in the first argument the two restricted rows give
for this equality the factor
\[
 \kappa\,\frac{H_A(-v)H_B(-u-1)}{H_A(-v-1)H_B(-u)}.
\]
Each pair occurs once, at $j=d_{B,v}-d_{A,u}$. Multiplication
gives
\[
      \prod_j T_j
       =\kappa^{t_At_B}\,
         \frac{H_B(-t_A)^{t_B}}{H_A(-t_B)^{t_A}} .
\]
By \eqref{pair:in} the terminal coefficients on the individual
lines give the inverse of the last fraction in their ratio.
On pairs of distinct lines in the same component the action
preserves the upper polarization and has $p$-power order, hence
has determinant one on it. Its fixed-line scalar is therefore
one. This proves the assertion by \eqref{pair:omega}.
\end{proof}

\subsection{A determinant for the remaining coefficient}

\begin{definition}[The two ordered bases]
We compute \eqref{pair:kappa} separately in each summand of
degree $s\ge h$, using the same letters for the restrictions.
In this calculation $\langle\, ,\,\rangle_k$ is the $k$-form
in the indicated normalization. Write $r_*=\dim_k X$.
Choose ordered bases of $I_A^*,I_B^*$, and bases $x_i,z_i$
of $X,Z'$ dual in that order for the form. Form two ordered
bases of $L^*$ as follows.
\begin{enumerate}
\item For $\mathcal B_X$, lift the chosen bases of
$I_A^*,(\Ad b)I_B^*$ in this order with zero
$Z'$-component, using the transported basis on the second.
Append lifts of the $z_i$ by projection onto $Z'$.
\item For $\mathcal B_Z$, lift the bases of
$(\Ad a)I_A^*,I_B^*$ in this order with zero
$X$-component and append lifts of the $x_i$.
\end{enumerate}
\end{definition}

\begin{lemma}[The determinant of the change of basis]\label{pair:det}
The indicated bases exist. With
$D_*=[\mathcal B_Z]_{\mathcal B_X}$ the factor of $\kappa$
in this summand is
\begin{equation}\label{pair:detformula}
                  \kappa_s=\gamma^{r_*}\chi(\det D_*).
\end{equation}
\end{lemma}
\begin{proof}
We verify $L^*\cap X=L^*\cap Z'=0$. At $s=h$ a representative
of an element in the first intersection is a lower rectangle
plus diagonal radical multiplications. It is strictly upper in
the joint flag. Its projection on the first component and
restriction on the second are strictly upper in the two flags
of the first cut in Lemma~\ref{pair:reduction}. Hence the
multiplications vanish, since those flags start with generators.
The lower map must then vanish on the first $e_A$ lines, since
their span projects isomorphically to the first component.
At $s>h$ the graph shear of the section in that cut commutes
with the common symbol in $U$, so preserves the form and its
radical. It fixes the lower rectangle pointwise by conjugation
and carries the separate concatenated flag, with second flag
multiplied by $b$, to the joint flag. The separate strict
upper image has zero intersection with the lower rectangle.
The opposite argument gives the second vanishing. By duality
both projections are onto, and their kernels project injectively
to the diagonal. The lifts in Lemma~\ref{pair:reduction} attain
the kernel dimensions. This proves the basis assertions.

Put
\[
 \begin{aligned}
 M_X&=I_A^*\oplus(\Ad b)I_B^*\oplus X,\\
 M_Z&=(\Ad a)I_A^*\oplus I_B^*\oplus Z' .
 \end{aligned}
\]
Let $T$ act on the diagonal spaces by $\Ad a$,
$(\Ad b)^{-1}$, and by $x_i\mapsto z_i$,
$z_i\mapsto-x_i$ on the rectangles. On $L^*+X$ send the
first ordered basis to the second with a minus on the last
$r_*$ vectors, and send $x_i$ to $z_i$. This is an isometry
onto $L^*+Z'$ since the two lists of pairings agree. Extend
it to a symplectic $S_*$ by completing the hyperbolic pairs,
choosing duals to the remaining isotropic bases and making
the duals isotropic by subtracting half their pairing matrix.
It sends $M_X$ to $M_Z$, since each is the sum of the first
basis lifts for its cut and the corresponding rectangle.
Moreover $S_*^{-1}T$ has determinant one on $M_X$ by the
rectangle and diagonal quotient. Thus $W(S_*)$ and $W(T)$
agree on the numerator vector in \eqref{pair:kappa}.
The latter operator sends it to $\gamma^{-r_*}$ times the
denominator vector by \eqref{pair:fourier}. On the other hand
$\ell^*W(S_*)=\chi((-1)^{r_*}\det D_*)\ell^*$.
Taking the ratio and using $\gamma^2=\chi(-1)$ gives
\eqref{pair:detformula}.
\end{proof}

\subsection{The summands above the separating half}

\begin{lemma}[Summands above the separating depth]
If $s>h$, then $\kappa_s=1$.
\end{lemma}
\begin{proof}
We may assume there is a proper
change of degree at $2s$, with graded fields $D_0\subset D_1$
immediately before and after it. Put $u_0=r/d$ and
$w_s=[U:D_0]-[U:D_1]$, which is even. Since $2s$ is a shift
of $D_1$, it is a shift of $U$. The shifts of the $U$-lines
in the two cyclic lists differ by multiples of $w$, of odd
order $l$ modulo $u_0$. Thus unless $s\in u_0\mathbb Z$ there
are no slots. Otherwise a slot between two $U$-lines occurs
when their shifts agree modulo $u_0$. At relative degree $t$
its space is
\[
      V(t)=\End_{D_0}(U)_t/
                           \End_{D_1}(U)_t .
\]
Here the endomorphisms have the indicated homogeneous degree.
There is one residue coordinate per source class modulo the
shifts of the smaller field, so $\dim_k V(t)=w_s$.

Fix a homogeneous prime $\nu_0$ of $U$ and use
$V(t)=V(s)m_{\nu_0^{(t-s)/u_0}}$, with $m$ denoting
multiplication. The pairing on opposite slots in these bases
has square determinant. Indeed at $t=s$ it is alternating
nondegenerate on $V(s)$ by \eqref{pair:layer}. Cycling the
relative trace in the general case modifies one entry by
conjugation by the indicated power of $\nu_0$, since the symbol
is in $U$. This conjugation has $p$-power order and determinant
one. There are $c=e_Ae_B/l$ paired slots, so $r_*=cw_s$.

For precision about determinant signs use the ordered basis
of the strict upper image in the cyclic list consisting of
the individual upper images inside each $U$-line and the full
allowed slots to earlier lines. Choose the same bases inside
each copy, using its generator. Either cut in
Lemma~\ref{pair:reduction} replaces the list by one obtained
by monic triangular operations over $U$. Its homogeneous
unipotent change preserves the common symbol, hence acts on
the strict upper image with determinant one. In the cut
starting with $A$ the first lines form a lower graph over
$A$ and the remaining lines are the $B$-lines multiplied by
$b$. Conjugation by the graph shear leaves the upper
rectangle projection unchanged, and leaves the diagonal
projections unchanged if that rectangle is zero. Thus the
internal bases give exactly the indicated kernel bases, and
the projected rectangular basis is obtained by right
multiplication by $b^{-1}$. In the reverse cut the corresponding
multiplier is $a^{-1}$. In the coordinates $V(t)$ these
right multiplications amount to the specialization $\nu_0=1$
on each group of allowed columns, tensored with the identity
on $V(s)$. Indeed the right power of $\nu_0$ combines with
the homogeneous coefficient of a matrix entry to give the
right power required at its new degree. Their determinants
are squares since $w_s$ is even.

Consequently the use of dual rectangular bases in
Lemma~\ref{pair:det} has square determinant cost. Every
off-diagonal slot has even dimension. The only remaining
permutation sign comes from exchanging the two internal
groups with $w_s/2$ diagonal basis vectors on each $U$-line.
It is $(-1)^{e_A e_B w_s/2}$. The Fourier factor equals
$\chi(-1)^{c w_s/2}$, and $e_Ae_B$ and $c$ have the same
parity. This proves the assertion.
\end{proof}

\subsection{The separating summand}

\begin{lemma}[The separating summand]
At the separating depth,
\[
  \kappa_h=\mathcal G_{F,0}(P)^{e_Ae_B}.
\]
\end{lemma}
\begin{proof}
Choose the homogeneous prime $\nu_0$ of $U$ with
$\nu_0^d=\operatorname{in}\varpi_F$. This is possible since
the $d$-power on $k^\times$ is bijective. Make compatible
choices in all the larger graded fields. Denote specialization
of a homogeneous element at these primes equal to one by a
subscript $0$. Put $j_0=-b_\delta/u_0$ and
$c_0'=\bar\ell_\delta(\nu_0^{-j_0})$, where the bar denotes
the induced last coefficient into the residue field. Then
\begin{equation}\label{pair:last}
                     2\mid j_0,\qquad c_0'\in k^{\times2}.
\end{equation}
Indeed the determinant of $(x,y)\mapsto\ell_\delta(xy)$ in
the powers of $\delta$ is $(-1)^{(d-1)/2}$, by the
anti-diagonal of ones. Now use the powers of a lift of
$\nu_0$. In row $i$, column $j$, starting at zero, the
valuation in ground units is at least $(i+j+j_0)/d$, with
equality precisely for $j\equiv-i-j_0\bmod d$, and then
the leading unit is $c_0'$. The unique permutation attaining
the summed bound has one fixed point and sign $(-1)^{(d-1)/2}$.
Thus the determinant has valuation $d-1+j_0$ and leading unit
$(-1)^{(d-1)/2}(c_0')^d$. A change of basis modifies the
determinant by a square. This proves \eqref{pair:last}.

Write $-lw=t_0u_0$. By \eqref{pair:in},
\[
          S=e_Ae_B t_A t_B t_0/l,\qquad
          \operatorname{in}P=a^{m t_B}.
\]
For the second equality take the determinant of multiplication
in a homogeneous basis. It gives the degree power of the initial,
since the graded extension is purely inseparable, as is also
seen over the fraction fields of the graded rings. Thus the
unit of $P$ has square class that of $a_0$. The parity of $S$
is that of $t_0$, since one of $e_A,e_B$ equals $l$. By
\eqref{pair:last}, $h$ belongs to the subgroup generated by
$w$ modulo $u_0$ exactly when $t_0$ is even. In the odd
case there are no slots at $h$ and $\kappa_h=1$.

Assume $t_0$ even. The additive character of the specialized
relative trace at $h$ is $\bar\psi(c_0'\,\cdot\,)$, since the
total degree in that trace is $2h+w=b_\delta$.
By \eqref{pair:last} the rescaling has square determinant cost.
Put $m'=e_A,n'=e_B$, $d'=(l-1)/2$, $r'=d'+1$. In the
ordered joint cyclic basis the strict upper space maps
injectively into the quotient by the centralizer, since the
first vector generates the product. Use the strict upper
matrix units in row order, then column order, with the unique
powers of $\nu_0$ at their grades. Either monic change of list
for a cut is upper unitriangular and acts by conjugation with
determinant one on this strict upper space before passage to
the quotient. For the first cut the list is
\[
        1,\ldots,Y^{m'-1},p_A(Y),\ldots,p_A(Y)Y^{n'-1}.
\]
As in the preceding calculation, conjugation by the lower
graph shear leaves the upper rectangle projection unchanged,
and the diagonal projections unchanged when the rectangle is
zero. These two projection statements suffice here. Thus the
projected upper basis is the list of permitted matrix units
composed on the right with $b^{-1}$, and the lower basis for
the other cut has correction $a^{-1}$.

Let $i,j$ index the $A,B$ positions, respectively, starting at
zero. The upper and lower rectangles before the corrections
have conditions
\[
            m'+j-i\equiv r',\qquad n'+i-j\equiv r'
                         \pmod l
\]
respectively. Write $x,y$ for the specialized multiplication
matrices of $c_A,c_B$ and use the same letters $a,b$ for the
specialized multiplications by these two elements $p_B(c_A)$,
$p_A(c_B)$. The matrix of the lower-then-upper pairing between
the two lists, up to the square $c_0'$, is given by
\begin{equation}\label{pair:map}
    (X,Z')\longmapsto\tr(\mathcal T(X) Z'),
      \qquad \mathcal T(X)=b^{-1}(yX-Xx)a^{-1}.
\end{equation}
Indeed the diagonal blocks of the bracket before corrections
are $-Z'X,XZ'$. Inserting the two corrections and cycling
the trace gives \eqref{pair:map}. Specialization commutes with
these products since every contribution to one entry has the
same degree. In computing $\chi(\det D_*)$ the cost of making
the rectangular bases dual is the quadratic character of this
pairing determinant. It remains to include the signs for moving
the internal and rectangular slots into the two basis orders.

Suppose first both symbols are nonzero. Then $m'=n'=l$,
$x^l=\alpha_0\,1$, $y^l=\beta_0\,1$, and
$a=(\alpha_0-\beta_0)1=-b$. On the full space of $l$ by $l$
matrices the determinant of $\mathcal T$ is
$(\alpha_0-\beta_0)^{l(1-2l)}$. To check this, triangularize
$x,y$ over an algebraic closure. Each has a single eigenvalue
with multiplicity $l$, and the $l$-th power of the difference
in the order $y,x$ is $\beta_0-\alpha_0$. The map carries a
fixed class of $j-i\bmod l$ to the next one. In the order by
$B$-row the $l$ determinants of these restricted maps are
equal, since left multiplication by $y$ commutes with
$\mathcal T$ and has the identical cyclic matrix with wrap
$\beta_0$ on each class. The cyclic permutation of the classes
is even. Thus the quadratic character of the relevant restricted
determinant is $\chi(a_0)$. The transpose from the upper list
to $B$-row order likewise incurs only a cyclic shift and has
positive sign.

The two cuts have identical slot orderings by position, so the
permutations extracting the first internal, second internal
and rectangular groups cancel between them. In the reverse
cut one must further exchange the two internal groups of $d'$
vectors each. This gives $(-1)^{d'}$. Here $r_*=l$ and
\eqref{pair:detformula} becomes
\[
         \kappa_h=\gamma^l\chi((-1)^{d'}a_0)
                 =\gamma\chi(a_0).
\]
This calculation also applies at $l=1$ if one symbol is zero,
since then the two lists have just one rectangular slot and
\eqref{pair:map} multiplies by $a_0^{-1}$.

Suppose next $l>1$ and one symbol is zero. There is one
rectangular slot in either cut, using index $d'$ on the longer
side. For $c_A=0$ the map \eqref{pair:map} reduces to
$a_0^{-1}X$, since $b=y$. For $c_B=0$ it is $-b^{-1}X$,
since $a=x$ and $b=-\alpha_0\,1$ in the preceding notation.
Its determinant character is again $\chi(a_0)$ since
$a_0^l=\alpha_0$. In the short-first order the rectangular
slot precedes all $d'$ internal slots. In the long-first
order it follows them, since their row indices are
$0,\ldots,d'-1$. Thus
\[
              \kappa_h=\gamma\chi((-1)^{d'}a_0)
                         =\gamma^l\chi(a_0).
\]
Together with the odd case these computations give
$\kappa_h=\mathcal G_{F,0}(P)^{e_Ae_B}$, using $l^2\equiv1\bmod4$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{pair:theorem}]
By Lemma~\ref{pair:reduction}, the calculation above $h$ and
$d^2\equiv1\bmod4$ we have
\[
                 \Omega=\mathcal G_{F,0}(P)^{mn}.
\]
Equation~\eqref{pair:omega} proves \eqref{pair:central} for
unitary data. A unitary tame twist of the first entry changes
only $l_A$, by the norm pullback, so changes the value by
$\xi(P)^{-1}$. On the second side the change is $\xi(P)$.
Taking all imaginary unramified shifts in the first variable
gives \eqref{pair:parameter} by the monomial formula, with
$S=-v_F(P)$. Every supercuspidal under consideration is an
unramified translate of a unitary one by the extended type
description. Continuation in both unramified characters gives
the formulas and the variation for arbitrary entries.
\end{proof}

\begin{corollary}[The standard exponent]
For $m>1$ the standard exponent at conductor one is
$m\ell(\Theta_A)$.
\end{corollary}
\begin{proof}
Take $m>1$ and the second entry the trivial
line, represented by $B=0$. Then $P=N_{K_A/F} A$. The defining
coefficient has normalized valuation $-\ell(\Theta_A)$,
unchanged by subsequent corrections of smaller depth. Thus
\eqref{pair:parameter} gives the standard exponent
$m\ell(\Theta_A)$ at conductor one, independently of the
level count.
\end{proof}

\begin{corollary}[The central value modulo $p$-power roots of unity]\label{pair:residue}
In $\C^\times/\mu_{p^\infty}$ one has
\[
 [\Delta_F(\pi_A\times\pi_B^\vee,\psi)]
    =[\omega_{\pi_A}(P)]^{-1/m}[\omega_{\pi_B}(P)]^{1/n}
                         [\mathcal G_{F,0}(P)]^{mn}.
\]
For a finite tame extension $M/F$ of degree $a_M$, with the
trace character, the lifted pair has inverse tame variation
represented by $P$ viewed in $M^\times/U_M^1$.
Its central value is
\[
 \Delta_F(\pi_A\times\pi_B^\vee,\psi)^{a_M}
 \left(\frac{\mathcal G_{M,0}(P)}
             {\mathcal G_{F,0}(P)^{a_M}}\right)^{mn}.
\]
\end{corollary}
\begin{proof}
The initial of a norm is the degree power of the initial as
above. Thus $G^m/P$ and $Q^n/P$ are principal units, and
their character values and the displayed additive character
in \eqref{pair:central} are $p$-primary. Powering by $p$
is bijective in the quotient. For the second assertion use
the same monics over $M$. All fields at the successive steps
remain totally ramified of the indicated degrees. The depths
are multiplied by $e(M/F)$, preserving their denominators
relative to prefix shifts since these are powers of $p$.
The same initial equations and their coprimality therefore
apply after base extension. The prescribed characters and
the centered systems transfer with field scalars pulled back
by norm by Proposition~\ref{split:centered} and the paragraph
following it. The norm of each old argument over its original
field is its $a_M$-th power, the trace character has the same
power on $F$ and the resultant is unchanged. Apply the theorem.
\end{proof}

\subsection{The last coefficient and a smaller test}\label{pair:adj}

For a totally wild $\pi_i$ of degree $m_i$ let $\ell_i$ denote
the last-coefficient functional of the prescribed monic $f_i$,
and choose $C(i)\in K_i^\times$ of degree $b_i=b_{f_i}$ in
\emph{ground} units with $\bar\ell_i(\operatorname{in}C(i))=1$.
Put $P_i=N_{K_i/F}C(i)$ modulo $U_F^1$. On a line $P_i=1$.
Write $\bar\psi(x)=\psi_0(\Tr_{k/\mathbb F_p}(\lambda x))$
for some $\lambda\in k^\times$, and let $[\lambda]$ be a lift.
For tame $\xi$ put
\[
 D_i(\xi)=
 \frac{\Delta_F((\pi_i\xi)\times\pi_i^\vee,\psi)}
      {\Delta_F(\xi,\psi)\Delta_F(\pi_i\times\pi_i^\vee,\psi)}.
\]

\begin{proposition}[Variation by a character]\label{pair:tester}
One has $D_i(\xi)=\xi(P_i)^{-1}\xi([\lambda])^{m_i-1}$.
For the pair of Theorem~\ref{pair:theorem}, if $m>n$ and
$p\nmid S$, put $k'=m/n$. Then
\begin{equation}\label{pair:testerformula}
 D_A(\xi)=\xi(P)^{1-k'}D_B(\xi)^{k'}\xi([\lambda])^{k'-1}.
\end{equation}
In particular the final factor is one for the absolute
residue trace character.
\end{proposition}
\begin{proof}
Use the equal-multiplicity computation in
\cite[Th.~16.2 and its proof]{Red}
with both multiplicities one. It gives
\[
 \varepsilon_F(z,(\pi_i\xi)\times\pi_i^\vee,\psi)
     =\varepsilon_{K_i}(z,\xi\circ N_{K_i/F},\psi\circ\ell_i).
\]
Indeed the two Heisenberg coefficients are dual and the field
scalars cancel, leaving the determinant twist on the field.
The sign at $-1$ has exponent $m_i-1$, which is even. To see
the additive character directly, identify a column with $y\in K_i$
in the powers basis and a row with $x\in K_i$ by the pairing
$\ell_i(xy)$. Its Gram determinant is a unit. Both the last
row and the first column correspond to $1$. On the support
modulo upper unipotents write the variable as $jz_0$ with
$j\in J_i$, $z_0\in K_i^\times$. In the direct and transformed
integrals take the row test $1_{1+\mathfrak p_{K_i}}$ and its
Fourier transform. They are invariant by principal units. The
first column of $j^{-1}$ and the last row of $j$ are congruent
to $1$ in these coordinates, the latter since the dual of
$\mathfrak p_{K_i}^t$ is $\mathfrak p_{K_i}^{m_i b_i+1-t}$
and $j-1$ raises the chain. Thus the two tests read $z_0$
and $z_0^{-1}$ after the usual inverse-transpose substitution.
The common compact average gives the inverse type dimension
by Schur orthogonality. The same quotient measure constant
occurs in both integrals by the compact upper intersection
and the normalization of $J_i$ by the field. These are the
two Tate integrals, with nonzero direct integral, proving the
identity by the local equation and the Euler factors.
For $m_i=1$ the identity is immediate.

Choose $\rho_i\in k^\times$ by $\rho_i^{m_i}=\lambda^{1-m_i}$
and put $C'=C(i)[\rho_i]$. The character
$\psi(\ell_i(C'\,\cdot\,))$ has conductor one with residue
character $x\mapsto\bar\psi(x^{m_i})$, by Frobenius invariance
of the absolute trace. The Tate central constant for
$\xi\circ N_{K_i/F}$ with this character equals that of $\xi$
over $F$. Indeed the residue norm is the $m_i$-th power, so
this is a substitution in the ramified tame sum, and for an
unramified character a prime has norm of valuation one.
Scaling the additive character back gives
$D_i(\xi)=\xi(N_{K_i/F}C')^{-1}$, proving the first assertion.

By \eqref{pair:in} we have $S=-(n/d)mw/r$, with $w,r$
still as in \S\ref{pair:flags}. Since $w$ is a shift in one
of the two graded fields, $mw/r$ is integral. Therefore $d=n$
and $p\nmid mw/r$. The second symbol is zero and $e_A=k'$.
The map $\iota:f(B)\mapsto f(A)$ for $\deg f<n$ preserves
valuations and induces the common graded field embedding by
the powers norms. The summands $G^t\iota(K_B)$ for
$0\le t<k'$ have distinct valuation classes modulo $n^{-1}\mathbb Z$
by $v_{K_A}(G)=-S$. They form an adapted direct sum and
monicity gives
\[
     \ell_A\left(\sum_{t=0}^{k'-1}G^t\iota(x_t)\right)
                         =\ell_B(x_{k'-1}).
\]
Consequently $C(A)$ has the initial of
$G^{k'-1}\iota(C(B))$. Taking initial norms gives
$P_A=P^{k'-1}P_B^{k'}$ modulo $U_F^1$. The first assertion
now gives \eqref{pair:testerformula}.
\end{proof}

\begin{corollary}[Separation of two classes]\label{pair:tree}
For different classes put $u_{AB}=S/(mn)$, and for one class
put $a_i=-v_F(P_i)/m_i^2$. Then $u_{AB}>\max(a_A,a_B)$.
Among three different classes the largest of the three numbers
$u_{ij}$ occurs at least twice. At any fixed common prefix and
first differing depth, take a power $M$ of $p$ divisible by all
the degrees in a finite list of continuations. The initials of
$P_{ij}^{M^2/(m_i m_j)}$, with $P_{ij}=N_{K_i/F}f_j(i)$,
are differences of residue labels in the common grade of $F$
for continuations with different symbols.
\end{corollary}
\begin{proof}
In ground units a choice after a prefix of degree $d$ and
last-coefficient bound $b_\delta$ at depth $v$ gives separation
value $u=(v-b_\delta)/d$ by \eqref{pair:in}. The new degree
$d'$ and bound $b'$ satisfy $-b'/d'=u-v/d'$ by the recursion
before Lemma~\ref{split:external}, including the identity.
Consequently the next smaller depth gives strictly smaller
separation value, and every endpoint after this choice is
strictly below $u$. This proves the assertions on the values
by a simultaneous list in Proposition~\ref{split:list}.
Finally in the common purely inseparable graded closure
$p_j(c_i)=(c_i-c_j)^{e_j}$, also for the zero symbol.
By \eqref{pair:in} and the initial norm formula the desired
initial is
\[
      (c_i-c_j)^{M^2/d}=c_i^{M^2/d}-c_j^{M^2/d}.
\]
Each term lies in the ground graded field and has the indicated
grade when nonzero, proving the claim.
\end{proof}

\section{Restriction in the comparison of equal degrees}\label{ram:sec}

We isolate the order in which induction and restriction may be used.
All representations in this section are representations of Weil
groups. Write $G_F^v$ for the upper ramification groups, $d_X$ for
the degree of $X$, and
\[
 S_F(X,Y)=\Sw_F(X\otimes Y^\vee),\qquad
 A_X=S_F(X,X),\qquad
 a_T(X)=\frac{d_T}{d_X}S_F(X,T)-A_T.
\]
Here $T$ is totally wild. We use the open conditions $a_T(X)<h$ for
$h>0$, also after tame extension, multiplying $h$ by the ramification
index. If $T=1$ the condition is a bound on the slope. When a
character is used to translate $T$, all the members of the set are
translated by the same character.

\subsection{Normalized Swan conductors}\label{ram:orders}
For totally wild $X,T$ put
\[
 J_T(u)=\int_0^u\dim\End_{G_F^v}(T)\,dv,\qquad
 d(X,T)=\frac{S_F(X,T)}{d_Xd_T}.
\]
Use $s(X,T)=0$ if the wild restrictions are isomorphic. Otherwise
let $s(X,T)$ be the last $v>0$ for which the restrictions to $G_F^v$
have no common constituent.

\begin{lemma}[Normalized Swan conductors]\label{ram:metric}
One has $a_T(X)=J_T(s(X,T))$ and
\[
 d(X,Z)\le\max\{d(X,T),d(T,Z)\}.
\]
For $X^\prime$ of slope at most $t$, $d(X,X^\prime)\le t$ implies
that $X$ has slope at most $t$. In particular the entire set
$a_T(X)<h$ has slope at most $t$ when $T$ has slope at most $t$
and $A_T+h\le d_T^2t$.
\end{lemma}
\begin{proof}
At $G_F^v$ the irreducible constituents of each restriction form
a single $P_F$-orbit, all with the same multiplicity. A common
constituent therefore gives equality of characters divided by
dimension. This equality persists on all higher groups. At
$v>s(X,T)$ the intertwining space has dimension
$(d_X/d_T)\dim\End_{G_F^v}(T)$, and below the
disagreement it has dimension zero. Integrating codimensions
gives the formula for $a_T(X)$. For three representations, until
two normalized restrictions coincide the three normalized
codimensions are one. Until all three coincide, the two involving
the remaining representation are still one. Thereafter the three
codimensions divided by the products of the dimensions are equal.
This proves the inequality, also when two of the wild restrictions
are isomorphic. If the slope of $X$ were larger than $t$, its
tensor with $(X^\prime)^\vee$ would have just that larger slope,
by restriction to the groups of index greater than $t$.
\end{proof}

\begin{lemma}[A scalar at the last break]
Suppose $T$ acts by scalars on $G_F^{s}$ with $s>0$. Then
$d(X,T)=s$ forces $s(X,T)=s$. If moreover
$d_Xd_Ts$ is prime to $p$ and both dimensions are powers of $p$,
then $X\otimes T^\vee$ is totally wild.
\end{lemma}
\begin{proof}
If the last disagreement
is at least $s$, scalarity gives $d(X,T)=s(X,T)$ by the integral.
If the last disagreement is smaller, the tensor is trivial at
$G_F^s$ and $d(X,T)<s$. In the case of equality the tensor has
only the break $s$. In particular, if $d_Xd_Ts$ is prime to $p$
and both dimensions are powers of $p$, the tensor is totally wild.
For the latter assertion, pass to a finite tame extension fixing
all the irreducible wild constituents and extend any constituent
to its Weil group as in \S\ref{count:sec}. Integrality of its Swan
conductor and the prime-to-$p$ ramification index force its dimension
to be divisible by $d_Xd_T$.
\end{proof}

Let $T_{-1}=1$, $D_i=d_{T_i}$, and suppose that the
consecutive disagreements of
\[
 T_{-1},T_0,\ldots,T_n,X
\]
are $s_{-1}=t>s_0>\cdots>s_n>0$, respectively. Assume that $T_i$
acts by scalars on $G_F^{s_i}$ and that at each preceding endpoint
\[
 \frac{J_{T_i}(s_{i-1})}{D_i}
   =\frac{J_{T_{i-1}}(s_{i-1})}{D_{i-1}}
 \qquad (0\le i\le n).
\]
For instance, writing $Q=D_i/D_{i-1}$, this condition follows
from $A_{T_i}=(Q-1)S_F(T_i,T_{i-1})+Q A_{T_{i-1}}$ by
Lemma~\ref{ram:metric}.

\begin{lemma}[Orders along a sequence]
Put $H_{-1}=1$ and $H_i=J_{T_i}(s_i)/(tD_i)$. Then
\begin{equation}\label{ram:chain}
 a_{T_i}(X)=tD_iH_i,\qquad
 H_{i-1}-H_i=D_i(s_{i-1}-s_i)/t .
\end{equation}
\end{lemma}
\begin{proof}
All later members have the same normalized restriction as
the successor of $T_i$ at $s_i$ and beyond. The second equality
follows by integrating the constant $D_i^2$ on
$(s_i,s_{i-1})$. In particular any two terminal choices having
these successive disagreements belong to the same sets at every
preceding $T_i$. No assertion about the primality of $S_F(X,T_i)$
for $i<n$ is needed here.
\end{proof}

\subsection{The two cyclic operations}\label{ram:cyclic}
Let $K/F$ be totally ramified cyclic of degree $p$, let $\epsilon$
generate the character group of its Galois group, and let $b$ be
its break. For a character $\mu$ of $K^\times$ put
\[
 RY=\mu^{-1}Y|_{W_K},\qquad
 IC=\Ind_{W_K}^{W_F}(\mu C).
\]
Suppose $T'=RT$ is totally wild of the same degree $D$ as $T$.
Put $r=S_F(T,T\epsilon)-A_T$. By Schur's lemma $r>0$.
All nonzero powers of $\epsilon$ have the same distance from $T$,
by Lemma~\ref{ram:metric} applied successively to their translates.

\begin{lemma}[Cyclic restriction and induction]\label{ram:blocks}
Each of $RY,IC$ for totally wild input is of one of the following
forms, with $d$ denoting the output degree.
\begin{enumerate}
\item A totally wild representation of degree $d$.
\item A direct sum of $p$ totally wild representations of degree
$d/p$, with pairwise inequivalent wild restrictions.
\item Induction from the unramified extension of degree $p$ of
one totally wild representation of degree $d/p$ whose conjugates
have pairwise inequivalent wild restrictions.
\end{enumerate}
If $h>r$ and $h'=ph-(p-1)r$, restriction carries the condition
$a_T<h$ into $a_{T'}<h'$ on every constituent, after the unramified
extension when necessary. Induction carries $a_{T'}<h'$ into
$a_T<h$ in the same sense.
\end{lemma}
\begin{proof}
The quotient $P_F/P_K$ is cyclic of order $p$. An invariant
irreducible representation of $P_K$ extends to $P_F$ by rescaling
an intertwiner for a generator to satisfy its $p$-th power
relation. The extensions form a principal homogeneous space for
the character group of $P_F/P_K$. Clifford theory now gives an
irreducible wild restriction or $p$ distinct wild types of
multiplicity one, for either operation. For restriction, the
$W_K$-action on the types commutes with the transitive action
of $P_F/P_K$. For induction, $W_F$ commutes with translation
by the character group. Thus the permutation image in either
case is cyclic of order dividing $p$. It is trivial on wild
inertia, and hence also on tame inertia. The isotypic spaces
give the assertions by taking the Frobenius orbits. In the
third case the stabilizer of one type is exactly the Weil group
of the stated unramified extension.

For any $W_K$-representation $V$ the Swan induction formula is
\[
 \Sw_F(\Ind_{W_K}^{W_F} V)
 =\Sw_K(V)+(p-1)b\dim V.
\]
Indeed the different exponent is $(p-1)(b+1)$, and the inertia
invariants have the same dimension before and after induction.
Applying the formula to the endomorphisms of $T'$ gives
\[
 A_{T'}=pA_T-D^2(p-1)b+(p-1)r.
\]
For a sum use the dimension-weighted mean of the orders. The
projection formula and this identity give
\begin{align}
 a_{T'}(RY)&=\sum_{i=0}^{p-1}a_{T\epsilon^i}(Y)-(p-1)r,
       \label{ram:sum}\\
 a_T(IC)&=\frac{a_{T'}(C)+(p-1)r}{p}.
       \label{ram:mean}
\end{align}
If $v=a_T(Y)>r$, the first expression is $pv-(p-1)r$.
For $v\le r$ it is at most $r$, by Lemma~\ref{ram:metric}.
The constituents on restriction have the same order by conjugacy
after cancelling $\mu$. For induction the $p$ types, when present,
are translates by the powers of $\epsilon$ on wild inertia. If
one order exceeds $r$, they all equal that order. Otherwise they
are all at most $r$. This proves the two bounds, since unramified
extension leaves all these Swan conductors unchanged.
\end{proof}

Write $\gamma_F(Y,Z)$ for the Artin factor of $Y\otimes Z^\vee$,
with spectral variable understood.

\begin{lemma}[Adjunction of factors]
For $p$ odd and the trace
additive character over $K$ we have
\begin{equation}\label{ram:adj}
 \gamma_F(Y,IC)=\gamma_K(RY,C),\qquad
 \gamma_F(IC,Y)=\gamma_K(C,RY).
\end{equation}
\end{lemma}
\begin{proof}
The induction constant for a cyclic extension of odd prime degree
is one. Indeed the characters of the quotient other than the
trivial one occur in inverse pairs and the Tate equation gives
their product at the central point as their value on $-1$, which
is one. The identities follow by induction in dimension zero
and induction of Artin factors, with the different included in
the trace scale. The same argument applies to unramified cyclic
extensions of odd prime degree.
\end{proof}

\begin{definition}[Relative degree]
Let $L/E$ be another totally ramified
cyclic extension of degree $p$, of break $r$. Write $I_0,R_0$
for induction and restriction for $L/E$. Consider bijections
$\Phi,\Phi'$ as follows, for $n$ a power of $p$ with $n\le M$,
where $M$ is a power of $p$.
\[
\begin{aligned}
 \Phi\colon\{Y:d_Y=Dn,\ a_T(Y)<h\}
   &\longrightarrow\{V:d_V=n,\ \Sw_E(V)/n<h\},\\
 \Phi'\colon\{C:d_C=Dn,\ a_{T'}(C)<h'\}
   &\longrightarrow\{V':d_{V'}=n,\ \Sw_L(V')/n<h'\}.
\end{aligned}
\]
All four sets consist of totally wild representations. Call $n$
the relative degree.
\end{definition}

Assume that every totally wild object on
the left satisfying the order bound and having degree a divisor
of $DM$ has degree divisible by $D$. Use trace characters over
$K$ and $L$ from the respective bases. Assume the same data
over compatible tame testing fields, with the tests on the right
exhausting all finite tame extensions there. Require compatibility
with tame restriction and Frobenius. Extend the maps to the
second and third cases of Lemma~\ref{ram:blocks} by direct sums
and by induction of the image of one member of the orbit,
respectively. Frobenius equivariance and injectivity make the
last prescription independent of the choice.

\begin{definition}[Recognition in a slope range]
We say that recognition holds over a field if, within the specified slope bound, equality of
the factors of two totally wild representations of degree $n>1$
against every totally wild test of degree dividing $n/p$ within
the bound, including on all tame extensions, implies isomorphism.
\end{definition}

\begin{proposition}[Order of the cyclic operations]\label{ram:order}
Suppose $p$ is odd and $\Phi'(RY)=R_0\Phi(Y)$ in relative
degree one. Suppose the two bijections preserve the pair
$\gamma$-factors for all unequal relative degrees and all equal
relative degrees at most $M/p$, on the indicated testing fields.
Suppose that recognition holds over $E,L$ and the testing fields.
Then
\[
 \Phi(IC)=I_0\Phi'(C)\quad(d_{IC}\le DM),\qquad
 \Phi'(RY)=R_0\Phi(Y)\quad(d_Y\le DM/p).
\]
For $M>1$ the latter conclusion holds also for a specified $Y$
of degree $DM$ if $\Phi$ preserves its factors against all totally
wild $IC$ with $d_C=DM/p$ in the indicated sets, including after
the testing extensions.
\end{proposition}
\begin{proof}
We first justify use of the recognition property for the two
additional forms of output. Over the unramified extension of
degree $p$, both give sums of totally wild representations.
For a test $H$ of the summand degree the only nonmonomial
contributions to $\gamma$ come from unramified twists of $H$,
by Schur's lemma on inertia. With $z=q^{-s}$ over the present
field and $\alpha$ the Frobenius eigenvalue on the corresponding
invariant line, such a contribution is
\[
 \frac{1-\alpha z}{1-\alpha^{-1}q^{-1}z^{-1}} .
\]
Its zero and pole differ by the factor $q^{-1}$. Hence the
divisor on $\C^\times$ determines the finite multiset of
these eigenvalues. Indeed the difference of two putative zero
divisors would be invariant under dilation by $q^{-1}$, which
is impossible for a nonzero finite divisor. Varying $H$ recovers
the whole sum and distinguishes it from a totally wild object
of degree $n$. An actual sum over the base is detected by the
same argument there. In a transitive orbit a member cannot be
an unramified twist of the restriction of a base test, since
it would then be Frobenius invariant. One recovered member
determines the induction. Moreover comparison of such an orbit
against a totally wild test follows from comparison of one member
against the restricted test, by \eqref{ram:adj} for the unramified
field. For two orbits apply Mackey's formula, pairing one member
with all conjugates of the other. This uses no extraction of
a root of a local constant.

Proceed simultaneously over the testing fields. At relative
degree one, divisibility excludes splitting on restriction. For
$n>1$ suppose restriction known through $n/p$. For $C$ of
relative degree $n/p$ and $Y$ of relative degree dividing $n/p$,
we have
\[
\begin{aligned}
 \gamma_E(\Phi(IC),\Phi(Y))
 &=\gamma_F(IC,Y)=\gamma_K(C,RY)\\
 &=\gamma_L(\Phi'(C),R_0\Phi(Y))
   =\gamma_E(I_0\Phi'(C),\Phi(Y)).
\end{aligned}
\]
The equal-degree comparisons in this calculation have relative
degree at most $n/p$, even for a split output. Surjectivity
and recognition give the induction assertion in degree $n$.
Now let $Y$ have relative degree $n$ and $C$ any relative degree
dividing $n/p$. We obtain
\[
\begin{aligned}
 \gamma_L(\Phi'(RY),\Phi'(C))
 &=\gamma_K(RY,C)=\gamma_F(Y,IC)\\
 &=\gamma_E(\Phi(Y),I_0\Phi'(C))
   =\gamma_L(R_0\Phi(Y),\Phi'(C)).
\end{aligned}
\]
For $n=M$ the third equality requires precisely the additional
comparisons in the statement when $IC$ is totally wild of
relative degree $M$. The other outputs only use smaller members
on the unramified extension. This proves the proposition.
\end{proof}

In particular, for $D=M=p$ the assertion concerning induction
to degree $p^2$ uses comparisons against degree $p$. Restriction
of an arbitrary representation of degree $p^2$ may require a
comparison of two representations of degree $p^2$.

\subsection{The tame tests and the choice of cyclic extensions}
\label{ram:tests}

\begin{lemma}[Descent of tame extensions]
If $M/F$ is totally ramified of $p$-power degree $a$, every
tame extension $N/M$ is of the form $MF'/M$ for a tame
extension $F'/F$ of degree $[N:M]$.
\end{lemma}
\begin{proof}
Take the prescribed
unramified extension $F_0/F$ first and put $M_0=MF_0$.
Then $N=M_0(\alpha)$, where $\alpha^e=u$ has valuation one
in $M_0$ and $e=e(N/M)$ is prime to $p$. One obtains such an
$\alpha$ by adjusting a uniformizer of $N$ by a principal unit,
using Hensel's lemma. Now $u^a/\varpi_F$ is a unit of $M_0$.
It is a unit of $F_0$ times an $e$-th power in $M_0$, since
the residue fields agree. As $(a,e)=1$, adjoining $\alpha^a$
gives the same field as adjoining $\alpha$. Removing this
$e$-th power gives the required totally ramified extension of
$F_0$. In particular no condition on the residue degree enters
this construction. When $M/F$ is separable, its absolute
ramification groups of positive index are unchanged as a family
under this tame extension, with indices multiplied by $e$.
\end{proof}

For the rest of the section through Proposition~\ref{ram:decrease}
suppose $F$ has characteristic zero. Write $e_F=v_F(p)$ and
$U_F^i=1+\mathfrak p_F^i$ for $i>0$.

\begin{lemma}[Choice of cyclic characters]\label{ram:selection}
Let $J$ be a nonempty open interval in $(0,pe_F/(p-1))$.
Given a finite set of excluded breaks and an integer $N>0$,
there is a finite tame extension $F_1/F$ of degree prime to $p$
and there are $N$ totally ramified cyclic extensions of $F_1$
of degree $p$ with the same break $j$ such that
$j/e(F_1/F)$ belongs to $J$ and avoids the excluded set.
The defining characters may be taken to have pairwise distinct
one-dimensional spans on $U_{F_1}^j/U_{F_1}^{j+1}$.
\end{lemma}
\begin{proof}
Choose a sufficiently large $a$ prime to $p$ and an integer
$j$ prime to $p$ in $aJ$ avoiding the scaled excluded set.
Take a totally ramified extension of degree $a$ and then an
unramified extension of arbitrarily large degree prime to $p$.
In the resulting field $F_1$, the map
\[
 U_{F_1}^j/U_{F_1}^{j+1}\ \longrightarrow\
 F_1^\times/\big((F_1^\times)^pU_{F_1}^{j+1}\big)
\]
is injective. Indeed a $p$-th power which is a principal unit
is the power of a principal unit. For $v_{F_1}(x)=i>0$ the
first possible valuation of $(1+x)^p-1$ is
$\min(pi,ae_F+i)$, with equality if the two arguments differ.
If $i\ge ae_F/(p-1)$ the valuation exceeds $j$, and otherwise
it is a multiple of $p$. Extend linear forms from the displayed
subspace to the whole quotient. There are
$(|k_{F_1}|-1)/(p-1)$ lines of nonzero forms on the subspace.
Local reciprocity, with its ramification filtration
\cite[Ch.~XV, \S2]{SerreLF}, gives the assertion.
\end{proof}

\begin{corollary}[Simultaneous exclusions]
The selected lines stay distinct on wild inertia after passage
to a cyclic field of a different break. One can also require
any fixed finite family of totally wild representations to
remain totally wild on the selected fields.
\end{corollary}
\begin{proof}
Every two such characters span a plane in which all nonzero
characters are wild. The compositum is therefore totally ramified.
The same conclusion holds for any one of them together with a
ramified cyclic character of order $p$ of a different break, by
considering the greater break. The resulting lines remain distinct
on wild inertia after restriction to the field defined by that
other character. Indeed the kernel of restriction on characters
of wild inertia is its own span, and nonzero combinations of the
chosen pair have break $j$. All assertions persist under tame
extension, even of residue degree divisible by $p$.

One can impose finitely many further exclusions provided their
number is bounded independently of $F_1$. For instance let $X$
be totally wild of degree $m$. If its restriction to the wild
inertia of one of the cyclic fields is reducible, the corresponding
nontrivial character of the quotient occurs in
$\End(X)|_{P_{F_1}}$ by Clifford theory. There
are at most $m^2-1$ such lines. The same argument works for
a fixed finite collection of representations of bounded degree.
\end{proof}

\begin{lemma}[Recognition by cyclic restrictions]\label{ram:hom}
Let $V,V'$ be representations of $W_B$ of the same degree $n$.
Suppose they become isomorphic on each of more than $n^2$
distinct cyclic extensions $B_i/B$ of prime degree $p$.
Then $V\simeq V'$ over $B$.
\end{lemma}
\begin{proof}
On $\Hom_{W_{B_i}}(V,V')$ the group $W_B$ acts
through the cyclic quotient. If any of its nontrivial characters
occurs, it contributes a character to the $n^2$-dimensional
space $\Hom_{\C}(V,V')$. Characters
arising in this way from distinct fields are distinct since their
kernels are different. For some $i$ all intertwiners are therefore
$W_B$-equivariant, including an isomorphism.
\end{proof}

The lemma requires fixed $V,V'$ over a common base, and
isomorphisms on the Weil groups of the extensions. An
isomorphism only on wild inertia would leave a tame ambiguity.

\subsection{Decrease under restriction}\label{ram:decrease-sec}
For a totally wild $X$ of degree $m>1$ put
\[
 t_F(X)=\min_\chi\frac{\Sw_F(X\chi)}m,\qquad
 E_F(X)=\frac{e_F}{t_F(X)},
\]
\[
 i_F(X)=\min\{i\in\mathbb Z_{\ge0}:(2501/2500)^i E_F(X)\ge1\}.
\]
The first minimum runs over all characters of $F^\times$. It exists by
integrality and is positive since a representation of dimension
greater than one cannot be both totally wild and tame. In a
tame extension the minimizing character may be restricted by
reciprocity. Both its twisted slope and $e_F$ are then multiplied
by the ramification index. Further minimization can only increase
the ratio.

\begin{lemma}[Breaks after restriction]
If $M/F$ is finite separable then
restriction multiplies an upper bound $t$ for the breaks by at
most $e(M/F)$.
\end{lemma}
\begin{proof}
In a finite Galois extension $B/F$ containing
$M$, put $G=\Gal(B/F)$ and
$H=\Gal(B/M)$. By the subgroup rule in lower
numbering $H_u=G_u\cap H$. The change from upper index
$\varphi_G(u)$ to $\varphi_H(u)$ has derivative
\[
 \frac{[G_0:G_u]}{[H_0:H_u]}=
 \frac{e(M/F)}{[G_u:H_u]}\le e(M/F)
\]
away from the finitely many lower breaks. This computation is
independent of the Galois extension by Herbrand's theorem
\cite[Ch.~IV, \S\S2--3]{SerreLF}. For a totally ramified cyclic
extension $A/F$ of degree $p$ and break $j$, the derivative is
one before $j$ and $p$ thereafter. The resulting upper bound is
\begin{equation}\label{ram:psi}
 \psi_{A/F}(t)=
 \begin{cases}
 t&t\le j,\\
 pt-(p-1)j&t\ge j .
 \end{cases}
\end{equation}
\end{proof}

\begin{proposition}[Decrease after restriction]\label{ram:decrease}
Suppose $p\ge5$, $i_F(X)>0$, $t=t_F(X)$ and $E_F(X)>1/2$.
After a tame extension of ramification index $a$ one can choose
arbitrarily many cyclic extensions as in Lemma~\ref{ram:selection}
with
\[
             \frac1{2000}<f=\frac{j}{at}<\frac1{1000}.
\]
Let $A$ be any one of them and $M/A$ any finite extension.
Suppose that a totally wild $Z$ over $M$, of degree greater
than one, admits a twist of slope at most
\begin{equation}\label{ram:bound}
             e(M/A)\,at\{p-(p-1)f\}.
\end{equation}
Then $i_M(Z)<i_F(X)$. This applies to constituents of restrictions
of representations of twisted slope at most $at$ on the tame
base, and to all members of any set as in
Lemma~\ref{ram:metric} with slope bound \eqref{ram:bound}.
\end{proposition}
\begin{proof}
The chosen interval lies strictly below the upper endpoint in
Lemma~\ref{ram:selection} since $e_F/t>1/2$. Formula
\eqref{ram:psi} gives \eqref{ram:bound} for restrictions, and
the further factor $e(M/A)$ is justified by the derivative
calculation. The absolute ramification index is
$e(M/A)pae_F$. Put $\beta=1-1/p$. Then
\[
 E_M(Z)\ge\frac{E_F(X)}{1-\beta f}>
 \frac{2501}{2500}E_F(X),
\]
since $\beta f>1/2500$. The definition of the least integer
gives the assertion, including at an integral logarithmic
endpoint. The same inequality holds for a larger cyclic break
below $at$, with its own value in \eqref{ram:bound}.
\end{proof}

Thus an induction for equal degrees may be formulated for one
specified $X$ against \emph{all} totally wild opponents of the
same degree, simultaneously over the fields in question. In
the restriction assertion of Proposition~\ref{ram:order} at
degree $m$ one only needs the induction hypothesis for the
specified representation, with the indicated induced tests.
On a compositum containing $A$, Proposition~\ref{ram:decrease}
applies as soon as the bound \eqref{ram:bound} holds. This
justification does not extend to an inducing field of smaller
break by itself.

\subsection{Two orders of induction in degree \texorpdfstring{$p^2$}{p squared}}
\label{ram:transitivity}

\begin{definition}[Cyclic composita]
Write $K/F,A/F$ for totally ramified cyclic extensions
of degree $p$ with totally ramified compositum $KA$ of degree
$p^2$. Similarly take $L/I,I'/I$ and $L'=LI'$ over a second
base. For this paragraph write $\Ind_{K/F}$ for
induction of Weil representations and write $Y_K$ for restriction.
Any common twists are incorporated in the chosen coordinates.
\end{definition}

\begin{definition}[The comparison maps]
Consider maps $\mathcal B_F,\mathcal B_A$ on totally wild
representations of degrees $p,p^2$ over $F,A$, respectively,
to those of degrees $1,p$ over $L,L'$. Consider also maps
$\mathcal C_K,\mathcal C_{KA}$ preserving degrees and taking
values over $I,I'$. All assertions are on specified sets of
bounded order as in Proposition~\ref{ram:order}. Assume that
the operations on the arguments used below remain in these sets,
that the maps are bijective on the totally wild objects, and
that the hypotheses on tame testing fields, Frobenius, split
objects and recognition there hold. In particular the sets
over $F,A$ contain no characters. Require the pair identities
for $\mathcal B_F,\mathcal B_A$ in degrees $(p,p)$ and
$(p^2,p)$, in either order. For $\mathcal C_K$ use
\begin{equation}\label{ram:fixedpair}
 \gamma_K(Y_K,C)
     =\gamma_I(\mathcal C_K(Y_K),\mathcal C_K(C))
\end{equation}
and the identity with the two arguments exchanged, whenever
$Y$ has degree $p$ and $C$ has degree $1$ or $p$. The additive
characters over $K$ and $L$ are obtained by trace from $F$
and $I$, respectively. The right side uses the character on $I$.
\end{definition}

\begin{lemma}[Reversing induction and restriction]\label{ram:reverse}
Suppose the induction of a character $C$ over $K$ satisfies
\[
 \mathcal B_F(\Ind_{K/F} C)
       =\mathcal C_K(C)_L .
\]
Then for a totally wild $Y$ of degree $p$ and a totally wild
$C$ of degree $p$ in the indicated sets we have
\begin{align}
 \mathcal C_K(Y_K)&=\Ind_{L/I}\mathcal B_F(Y),
       \label{ram:lowres}\\
 \mathcal B_F(\Ind_{K/F} C)&=\mathcal C_K(C)_L .
       \label{ram:highind}
\end{align}
\end{lemma}
\begin{proof}
Test \eqref{ram:lowres} against $\mathcal C_K(x)$ for a
character $x$ of $K^\times$. By \eqref{ram:fixedpair},
\eqref{ram:adj} and the hypothesis, the resulting factor is
\[
 \gamma_K(Y_K,x)
 =\gamma_F(Y,\Ind_{K/F}x)
 =\gamma_L(\mathcal B_F(Y),\mathcal C_K(x)_L).
\]
Adjunction and recognition, including the orbit argument of
Proposition~\ref{ram:order}, give \eqref{ram:lowres}. For
\eqref{ram:highind} test against $\mathcal B_F(Y)$. We have
\[
\begin{aligned}
 \gamma_F(\Ind_{K/F} C,Y)
   &=\gamma_K(C,Y_K)\\
   &=\gamma_I(\mathcal C_K(C),\Ind_{L/I}\mathcal B_F(Y))\\
   &=\gamma_L(\mathcal C_K(C)_L,\mathcal B_F(Y)).
\end{aligned}
\]
Only the first argument on the first line can have degree
$p^2$. The tests exhaust the characters in the chosen set
over $L$, proving the claim.
\end{proof}

\begin{corollary}[Reversal of the two operations]\label{ram:reversal}
Suppose the same hypotheses hold through degree $m=p^a$,
$a\ge2$. More precisely, let $\mathcal B_F$ divide degrees
by $p$ and $\mathcal C_K$ preserve degrees, with the stated
hypotheses on tests and split outputs. Require
\eqref{ram:fixedpair} in both orders throughout these sets.
Require the pair identities for $\mathcal B_F$ in all unequal
degrees and in all equal degrees through $m/p$. Then
\begin{align*}
 \mathcal B_F(\Ind_{K/F} C)
     &=\mathcal C_K(C)_L &&(d_C\le m/p),\\
 \mathcal C_K(Y_K)
     &=\Ind_{L/I}\mathcal B_F(Y) &&(d_Y\le m/p).
\end{align*}
The second assertion holds for a specified $Y$ of degree $m$
if the pair identities for $\mathcal B_F$ are available against
all the totally wild $\Ind_{K/F} C$ with $d_C=m/p$
in the sets, including on the tame extensions.
\end{corollary}
\begin{proof}
In the first calculation of Lemma~\ref{ram:reverse} take $Y$
of degree $pn$ and $x$ of any degree dividing $n$. Both objects
being compared over $I$ have degree $pn$. Induction for these
$x$ has already been proved, starting with the character
hypothesis when $n=1$. This gives restriction through degree
$pn$ with exactly the stated use of equal-degree tests. For the
next induction take $C$ of degree $pn$ and $Y$ of degree $pb$
for $b\mid n$ in the second calculation. The two objects over
$L$ now have degree $pn$ and are tested against degree $b$.
Recognition and the orbit argument prove the assertion in
output degree $p^2n$ if $p^2n\le m$. Stop with induction in
output degree $m$ before making the optional last restriction.
\end{proof}

\begin{lemma}[The two orders of induction]
Suppose now that the usual cyclic induction assertions for
$A/F$ and $KA/K$ are available in output degrees $p^2$ and
$p$, respectively, with corresponding steps $L'/L$ and $I'/I$.
For the former assertion the rank order is precisely
Proposition~\ref{ram:order} with $D=M=p$. For any admissible
character $x$ over $KA$ put
\[
 z=\mathcal C_{KA}(x)_{L'},\qquad
 w=\mathcal B_A(\Ind_{KA/A}x).
\]
Then
\begin{equation}\label{ram:orbit}
 \Ind_{L'/L}w
 =\big(\Ind_{I'/I}\mathcal C_{KA}(x)\big)_L
 =\Ind_{L'/L}z .
\end{equation}
\end{lemma}
\begin{proof}
Both orders of induction of $x$ give the same
representation over $F$. Apply $\mathcal B_F$ to it, taking
the path through $A$ first and then the path through $K$,
where \eqref{ram:highind} applies. For a sum or unramified
orbit on the latter path use the character case term by term.
In the orbit case unramified induction commutes with the
ramified induction by transitivity and with restriction to the
totally ramified cyclic field by Mackey's formula. The second
equality of \eqref{ram:orbit} is also Mackey's formula.
Consequently $w$ is a conjugate of $z$.
\end{proof}

This conclusion alone
allows the conjugation to depend on $x$. A simultaneous
identification of the coordinates requires an additional argument.

\subsection{Bounds at a reference of degree \texorpdfstring{$p$}{p}}
\label{ram:bounds}
We record a common range of strict inequalities. All upper indices
in this subsection are divided by the same positive number $t$.
On the ground field the slope of the reference $P$ of degree $p$
is thus one. Write $E=e_F/t$, $\beta=1-1/p$ and
$J(u)=J_P(tu)/t$. Suppose
\[
 0<\delta<\kappa\le\frac p{p+1},\qquad
 E\ge\beta\kappa,\quad X=p(1-\delta),\quad
 x=1-\delta/p,\quad J(\kappa)=\kappa,\quad J(x)=X .
\]
The normalized order bound here is $X$. For a cyclic character
of break $k\le x$ in these units put
$c=(S_F(P,P\epsilon)-A_P)/t$. Then $c\le J(k)$ by integration,
since the restrictions agree above $k$. In particular $c\le X$.
For $k<\kappa$ we have $c=k$. Indeed the commutant dimension
is one up to $\kappa$ by $J(\kappa)=\kappa$. A nonzero
intertwiner at $k$ would on the group just beyond $k$ be a
scalar, impossible for a nontrivial character there at $k$.

\begin{lemma}[The numerical margin]\label{ram:margin}
Let $p\ge11$ and
\[
       X\le22/5,\qquad X<L_p=\frac{p(p-3)}{4(p-2)}.
\]
If $2X\ge p-(p-1)k$, put $R=p(1-k)$ and $N=\max(X,R+c)$.
Choose $T$ sufficiently close from above to $2N-R$ when $R>X$
and to $2N$ when $R\le X$. Put
\[
 \Delta=(T-R)/p,\qquad h=R+\Delta,\qquad
 \Delta_0=(N-R)/p,\qquad h_0=R+\Delta_0.
\]
For $1/2000<f<1/1000$ and $w=\beta f$ one has
\begin{align}
 \max(T,2N)&<p(1-f),\qquad T<pE,\qquad
 f<\min(k,R),\quad c<pk, \label{ram:basic}\\
 \min(R,k-\Delta)&>h/(p-2),\label{ram:real}\\
 k-\Delta_0-w&>
 \max\{(h_0-w)/(p-2),\,\Delta_0+(R-w)/p,\,h_0/p,\,f\},
 \label{ram:vertical}\\
 R-w&>(h_0-w)/(p-2). \nonumber
\end{align}
For $R>X$ one has $N<2R$, $2T<p$ and
$k-\Delta>\Delta+R/p$. For $R\le X$ one has
$2(k-\Delta)>\Delta+R/p$. The strict inequalities persist on
increasing $N$ sufficiently little with the same choice of case.
\end{lemma}
\begin{proof}
We have $X>p/(p+1)$, $R\ge\delta>3/4$ and
\[
 R+k\le2X,\qquad
 k\ge\frac{p-2X}{p-1}>\frac{p}{2(p-2)},\qquad
 E>\frac{3\beta}4>\frac23 .
\]
For $k\ge\kappa$ convexity of $p(1-u)+J(u)$ on $[\kappa,x]$
gives $R+c\le X+\delta$. At the left endpoint the value is
$p-(p-1)\kappa<X+\delta$, and at the right it is $X+\delta$.
For $k<\kappa$ use $c=k$.

If $R>X$, then $k<\delta<\kappa$, $R>p/(p+1)>k$ and
$N=R+k<2R$. The limiting value $T=R+2k=p-(p-2)k$ is strictly
less than $p/2$. Also $h=T-\beta(T-R)<p/2-1$ since
$2\beta k>1$. Thus $h/(p-2)<1/2$ and
\[
 k-\Delta=1-T/p>1/2>T/p=\Delta+R/p.
\]
These estimates continue to hold just above the limiting value.

If $R\le X$, then $N\le X+1$, whence at $T=2N$
\[
 T/p\le2(X+1)/p<2/3,\qquad
 h\le X+(X+2)/p < p/4+7/(4p)<(p-2)/3.
\]
Here $L_p=(p-1)/4-1/(2(p-2))$ and the last inequality follows
from $p^2-8p-21>0$. Thus $k-\Delta>1/3$ and
$2(k-\Delta)>\Delta+R/p$ with room to increase $T$.

In either case $N\le2X$ in the first range and $N\le X+1$
in the second. For $11\le p\le17$ use
$2L_p/p\le7/15$ and $(L_p+1)/p<1/3$. For $p\ge19$ use
$N\le44/5$. Thus $N/p<47/100$. Since $h_0\le h$,
$h_0\le N$ and $k-\Delta_0=1-N/p$, the left side of
\eqref{ram:vertical} is greater than $0.529$, while each
quantity on the right is less than $1/2$. These estimates give
the remaining assertions by the strict bounds on $R,k,X$.
\end{proof}

For $p\ge11$ the whole interval $\delta\ge1-2/p$ has
$X\le2<L_p$. Thus the numerical conditions just proved include
this interval also when the source degree is $p^2$. The complementary
interval $L_p\le X\le22/5$ can occur only
for $p=11,13,17$, since $L_p$ is increasing and $L_{19}=76/17$.

\subsection{A common conjugation for the induced characters}
\label{ram:conjugation}
We give a criterion for removing the dependence on the character
in \eqref{ram:orbit}. We first record the needed consequence of
the Tate equation. If $B$ is a local field, write
$U_B^0=\mathcal O_B^\times$ and let $\Psi$ be trivial on
$\mathfrak p_B^{1-A}$ and nontrivial on $\mathfrak p_B^{-A}$.
For brevity write $\gamma(\lambda)$ for the Tate factor with
this character.

\begin{lemma}[Detection by quotients of Tate factors]\label{ram:tate}
Suppose $\lambda,\eta$ are characters of $B^\times$ of the
same Swan conductor $t>0$. Suppose, for some integer $0\le n<t$,
\[
 \gamma(\lambda/y)=\gamma(\eta/y)
       \qquad(\Sw(y)\le n).
\]
Then $\lambda/\eta$ is trivial on $U_B^{t-n}$.
\end{lemma}
\begin{proof}
Fix $c$ of valuation $-A-t$ and take $y$ trivial on a fixed
uniformizer. In the Tate sum for $\lambda/y$, the dependence
on $y$ is the common factor $y(c)$ times the finite Fourier
transform on $U_B^0/U_B^{n+1}$ of
\[
 D_\lambda(u)=\lambda(cu)^{-1}
    \sum_{v\in U_B^{n+1}/U_B^{t+1}}\lambda(v)^{-1}\Psi(cuv).
\]
The remaining factor is independent of $\lambda$ and $y$.
Equivalently one may use the inverse Fourier convention throughout.
Fourier inversion gives $D_\lambda=D_\eta$, and the common
function is nonzero somewhere since a ramified Tate factor
does not vanish. For $w\in U_B^{t-n}$ one has
\[
 D_\lambda(uw)=\lambda(w)^{-1}\Psi(cu(w-1))D_\lambda(u)
\]
because $cu(w-1)(v-1)$ belongs to $\mathfrak p_B^{1-A}$.
Comparing at a nonzero value proves the assertion.
\end{proof}

Let $H_n$ be the group of characters of Swan conductor at
most $n$. Call a character tame if it is trivial on $U_B^1$.
We use the following consequence of the lemma.

\begin{lemma}[Characters on the truncated unit group]\label{ram:homomorphism}
Suppose $n>0$, $p\nmid A+n$, and $|k_B|>2$.
Let $h\colon H_n\longrightarrow H_n$ fix $1$, commute with
multiplication by tame characters, and take characters of
$p$-power order to characters of $p$-power order. Assume
\[
 \Sw(h(x)/h(y))=\Sw(x/y),\qquad
 \gamma(h(x)/h(y))=\gamma(x/y)
\]
for all $x,y\in H_n$, as identities in the spectral variable.
Then $h$ is a homomorphism.
\end{lemma}
\begin{proof}
It suffices to work on characters of $p$-power order, since
every character is a product of such a character and a tame
one. Put $h_x(y)=h(xy)/h(x)$. Induct on $j$ to show
$h_x(y)=h(y)$ for $y\in H_j$ and every $x\in H_n$. This holds
at $j=0$. For $y$ of Swan conductor $j>0$ and $u\in H_{j-1}$,
the induction hypothesis gives
\[
       \gamma(h_x(y)/h(u))=\gamma(y/u)=\gamma(h(y)/h(u)).
\]
The map $h$ carries $H_{j-1}$ onto itself. Indeed it is
injective modulo tame characters by preservation of Swan
conductors, the quotient is finite, and the tame translations
are respected. Lemma~\ref{ram:tate} now shows that
$\nu_x=h_x(y)/h(y)$ is tame. For $x,y$ of $p$-power order it
is therefore unramified, since the residue multiplicative group
has order prime to $p$.

For $x,z$ of $p$-power order with
$\Sw(x/z)=n$, the quotient $h(xy)/h(zy)$ is
$h(x)/h(z)$ times $\nu_x/\nu_z$, and the two ramified factors
agree. The unramified variation in the Tate sum is the prime
value to the power $A+n$. Thus $\nu_x=\nu_z$. Any two such
centers have a common third center at distance $n$ from both,
by the choice of a character on $U_B^n/U_B^{n+1}$ distinct
from the two given ones. This character extends with $p$-power
order. It follows that $\nu_x=\nu_1=1$ for all these centers,
as required.
\end{proof}

Let $B/B_0$ be totally ramified cyclic of degree $p$, with
generator $\tau$ and break $f>0$ in integral units. Suppose
$\Psi$ is $\tau$-invariant, $|k_B|>p$ and $n>f$ is an integer
with $p\nmid(n-f)(A+n)$. Let $G$ be a group of characters of
$B^\times$ containing $H_n$.

\begin{definition}[Auxiliary characters]
A character-valued map $g$ on $G$ admits auxiliary characters if
for each $z\in G$ there are characters $\lambda,\eta$
of a common Swan conductor $t>\max(n,\Sw(z))$,
with $p\nmid t-f$, satisfying
\begin{equation}\label{ram:mate}
      \gamma(\lambda/g(x))=\gamma(\eta/x)
      \qquad (x\in H_n\ \text{or}\ x\in zH_n).
\end{equation}
\end{definition}

\begin{proposition}[A common conjugation]\label{ram:onepower}
Suppose $g$ admits auxiliary characters, commutes with tame
translation and preserves Swan conductors and Tate factors
of all quotients. If $g(z)$ lies in the $\langle\tau\rangle$-orbit
of $z$ for every $z\in G$, then one power of $\tau$ gives $g$
on all of $G$.
\end{proposition}
\begin{proof}
For every $z$ the map $h_z(y)=g(zy)/g(z)$ on $H_n$ satisfies
Lemma~\ref{ram:homomorphism}. To check the $p$-power condition
one may cancel a tame part of $z$ before using the orbit
hypothesis. In particular $h_z$ is a homomorphism. First take
$z=1$. The kernels of $h_1/\tau^i$ for $0\le i<p$ cover
$H_n$. We show that at least one kernel is the whole group.
All tame characters are fixed by $\tau$ and $h_1$, so if each equality
fails somewhere, choose one character of $p$-power order
witnessing each failure. They generate a finite abelian
$p$-group on which each kernel has index at least $p$, and
the kernels overlap at the identity. This is impossible.
Compose $g$ with the inverse of the resulting common power,
adjusting $\lambda$ in \eqref{ram:mate} accordingly. This
preserves the factors by invariance of $\Psi$. We have now
$g(y)=y$ on $H_n$.

For general $z$ the equations
\[
            h_z(y)=\frac{\tau^i z}{g(z)}\,\tau^i y
                    \qquad(0\le i<p)
\]
cover $H_n$ by at most $p$ cosets of kernels. A nonempty
coset of a proper kernel has index at least $p$ on a sufficiently
large finite subgroup of the $p$-part. If none of these equations
holds identically, choose a witness for each failure as before.
A cover of that finite subgroup is possible only by $p$ disjoint
cosets of index $p$. Their kernels must then coincide, since
cosets of two distinct index-$p$ subgroups intersect. Hence
$\tau$ fixes their common kernel.

We can arrange that the image of $y\mapsto\tau y/y$ on the
chosen finite subgroup has order greater than $p$. Indeed take
a uniformizer $\pi$ of $B$ and vary the last residue character
of $y$ of order at most $n$ on the unit filtration. The action
of $\tau$ on $1+[u]\pi^{n-f}$ multiplies it modulo $U_B^{n+1}$
by $1+[cu]\pi^n$ for a fixed $c\ne0$ in $k_B$, since
$p\nmid n-f$. Here brackets denote residue lifts. The resulting
quotients give at least $|k_B|$ distinct restrictions, and we
may include all these witnesses in the subgroup. This
contradicts the existence of the common kernel of index $p$.
It follows that for some $i$ one has $g(zy)=\tau^i(zy)$ for
every $y\in H_n$.

Apply Lemma~\ref{ram:tate} first on $H_n$ in \eqref{ram:mate}
and then on $zH_n$, using the invariance under $\tau$ in the
second application. The two quotients $\lambda/\eta$ and
$(\tau^{-i}\lambda)/\eta$ are trivial on $U_B^{t-n}$. Thus
$\tau^{-i}\lambda/\lambda$ is trivial there. For $i\ne0$
the preceding uniformizer calculation at $t$ in place of $n$
gives a nontrivial value on $U_B^{t-f}\subset U_B^{t-n}$,
a contradiction. Hence $i=0$, proving the proposition.
\end{proof}

In applying this proposition to \eqref{ram:orbit}, the field
$B$ is $L'$ and $B_0=L$. The orbit condition follows from
\eqref{ram:orbit} once the map $z\mapsto w$ is well defined.
The existence of the characters in \eqref{ram:mate} is a
separate hypothesis. It involves only the two indicated cosets
for each $z$.

\subsection{Application to two cyclic extensions}\label{ram:apply}

\begin{definition}[Inducing character and breaks]
Retain the fields of \S\ref{ram:transitivity}, with $p$ odd. In this
subsection all indices are in integral units on the field in
question. Let $R$ be the break of $L'/I'$, let $\epsilon$ be
a generator of its character group, and let $f$ be the break
of $L'/L$. Suppose $f<R$. Use a character $Z$ on $KA$ such that
$U=\Ind_{KA/A} Z$ is totally wild of degree $p$
and
\[
 \Sw_{KA}(Z^\sigma/Z)=R
       \qquad(1\ne\sigma\in\Gal(KA/A)).
\]
\end{definition}

Fix an integer $N>R$ and put $H=R+(N-R)/p$. Use the following
hypotheses on the maps of \S\ref{ram:transitivity}.

\begin{definition}[Character comparison]
On the characters $y$ over $KA$ with
$\Sw_{KA}(y/Z)\le H$, $\mathcal C_{KA}$ is a
bijection onto the characters of $I'$ of Swan conductor at most
$H$, and carries $Z$ to $1$. It identifies conjugation by a
generator of $\Gal(KA/A)$ with multiplication by
$\epsilon$. The corresponding map on a restriction $Y_{KA}$
of degree $p$ gives an object invariant under twisting by
$\epsilon$. Use the pair identity \eqref{ram:fixedpair} over
$A,KA,I'$ for these characters and restrictions.
Assume that $KA$ and $I'$ have the same residue cardinality
and that the corresponding additive characters have the same
conductor.
\end{definition}

\begin{definition}[Comparison in degree $p$]
The map $\mathcal B_A$ takes $U$ to $1$ and identifies
$a_U$ in degree $p$ with the Swan conductor on $L'$. It
preserves factors of pairs of degree $p$. All these identities
hold with enough additional precision for one integer $t>N$
with $p\nmid(t-R)(t-f)$, using $R+(t-R)/p$ in place of $H$ on
the restrictions. For every $y$ in the original range,
$\Ind_{KA/A}y$ is in the domain of $\mathcal B_A$.
\end{definition}

\begin{definition}[Orbit and translation compatibility]
Equation \eqref{ram:orbit} holds on the original range.
The maps on characters commute with the tame translations
under the chosen identifications. In particular multiplying
$\mathcal C_{KA}(y)$ by a tame character multiplies
$\mathcal B_A(\Ind_{KA/A}y)$ by its restriction
to $L'$.
\end{definition}

\begin{lemma}[Order and slope bounds]
The order bound $N$ at $U$ implies the slope bound $H$ after
restriction and division by $Z$. Conversely the slope bound
implies the order bound on induction. Both implications hold
for strict bounds.
\end{lemma}
\begin{proof}
The order conditions in this application are related by an
exact formula. Put $b$ for the break of $KA/A$. For $Y$ of
degree $p d$, Swan induction gives
\begin{equation}\label{ram:reverse-order}
 \begin{aligned}
 A_U&=p(p-1)b+(p-1)R,\\
 a_U(Y)&=\frac{S_{KA}(Y_{KA},Z)}{d}-(p-1)R .
 \end{aligned}
\end{equation}
Consequently the order bound $a_U\le N$ on $A$ gives the
slope bound $H$ on each constituent over $KA$ after division
by $Z$. Indeed if one constituent has slope greater than $R$,
all have the same slope by conjugacy and the bound on
$Z^\sigma/Z$. Conversely the slope bound $H$ gives $a_U\le N$
on induction, by taking the mean over the conjugates. If the
induction splits on wild inertia the orders at $U$ are all
equal, since $U$ is fixed under twists by the characters of
$\Gal(KA/A)$. These arguments work over the
unramified extension splitting the orbit as well. The same
statements with strict inequalities hold for open order bounds.
\end{proof}

\begin{proposition}[Coherence in the character comparison]\label{ram:coherent}
Assume $|k_{L'}|>p$ and that there exists an integer $n$ such
that $f<n<R$ and $p\nmid(n-f)(n+A')$, where $1-A'$ is the
conductor of the trace character over $L'$ in the convention
of Lemma~\ref{ram:tate}. After a single conjugation over $L$,
one has
\[
 \mathcal B_A(\Ind_{KA/A}y)
             =\mathcal C_{KA}(y)_{L'}
\]
for every $y$ in the original range.
\end{proposition}
\begin{proof}
Let $G$ be the group of restrictions to $L'$ of the characters
of $I'$ of Swan conductor at most $H$. It has orders at most
$N$ by \eqref{ram:psi}. It contains $H_n$. Indeed every such
character over $L'$ is invariant under $\Gal(L'/I')$
since a generator moves a uniformizer by relative grade $R$
and fixes the residue lifts. Choose a lift of a generator in
$G_{I'}^R$. Its $p$-th power belongs to $G_{L'}^R$ and is
killed by the character. Thus the character extends by assigning
value one to this generator. The extension is trivial on
$G_{I'}^{n+}$ by the subgroup rule and surjectivity of
$G_{I'}^R$ on the cyclic quotient.

For $z=\mathcal C_{KA}(y)_{L'}$ put
$g(z)=\mathcal B_A(\Ind_{KA/A}y)$. The fibers
of restriction are the translates by powers of $\epsilon$,
so the conjugation hypothesis makes this well defined.
By \eqref{ram:orbit} it belongs to the orbit of $z$ under
$\Gal(L'/L)$. To check the Tate factors of
quotients take another character $y_1$ with image $z_1$.
Adjunction over $KA/A$, the invariant pair identity and Mackey's
formula give
\[
\begin{aligned}
 \gamma_{L'}(g(z)/g(z_1))
 &=\gamma_{KA}\big((\Ind_{KA/A}y)_{KA},y_1\big)\\
 &=\gamma_{I'}\Big(\bigoplus_{i=0}^{p-1}
         \epsilon^i\mathcal C_{KA}(y),\mathcal C_{KA}(y_1)\Big)
   =\gamma_{L'}(z/z_1).
\end{aligned}
\]
This also gives equality of the Swan conductors from the
spectral variable, distinguishing the unramified case by the
nonmonomial factor.

Take a character $\lambda$ of $L'$ of Swan conductor $t$ and
write $Y=\mathcal B_A^{-1}(\lambda)$. By
\eqref{ram:reverse-order} one has
$p^{-1}S_{KA}(Y_{KA},Z)=R+(t-R)/p$.
If $Y_{KA}$ were split on wild inertia, its $p$ lines, after
unramified extension if necessary, would all have the same
distance from $Z$. Indeed one distance exceeds $R$ by the
mean, and all conjugates of $Z$ have distance at most $R$ from
$Z$. The common distance cannot be the nonintegral mean.
Consequently $\mathcal C_{KA}(Y_{KA})$ is totally wild of
degree $p$ and has slope $R+(t-R)/p$ in the converted
coordinates. For this last equality apply the invariant pair
identity with $Z$. The two Euler factors in that identity are
trivial and the two fields have the same residue cardinality
and additive conductor, by hypothesis.

The self twist by $\epsilon$ makes this converted object
$\Ind_{L'/I'}\eta$ for a character $\eta$.
Indeed a normalized intertwiner of order $p$ has $p$ eigenspaces
permuted transitively and stabilized by $W_{L'}$. Swan induction
gives $\Sw_{L'}(\eta)=t$. Applying the same
adjunction argument with $Y$ in place of the first induced
representation gives
\[
 \gamma_{L'}(\lambda/g(z))
   =\gamma_{KA}(Y_{KA},y)
   =\gamma_{I'}(\Ind_{L'/I'}\eta,\mathcal C_{KA}(y))
   =\gamma_{L'}(\eta/z).
\]
This proves \eqref{ram:mate} simultaneously on all of $G$.
Proposition~\ref{ram:onepower} proves the assertion.
\end{proof}

\begin{corollary}[Uniqueness under tame extension]
The power of conjugation is determined on $H_n$. If the maps
commute with tame extension, so does this choice of power.
\end{corollary}
\begin{proof}
The conjugation is unique already on $H_n$. Indeed the
calculation on $U_{L'}^{n-f}$ in the proof of
Proposition~\ref{ram:onepower} gives a character $y\in H_n$
for which $\tau y/y$ is nontrivial on wild inertia. Under a
tame extension of ramification index $a$ the same test, pulled
back by norm, has order $an$, and its discrepancy on wild
inertia stays nontrivial. The automorphism on the composite is
the one fixing the enlarged base. The indices $f,R,A'$ become
$af,aR,aA'$ by the subgroup rule and the tame different formula.
Thus, if the original maps commute with tame change, the power
on any testing extension must agree with that on the given field.
This includes changes of residue degree divisible by $p$.
\end{proof}

\begin{remark}[Choice of the two indices]
The two residue conditions for each of $n,t$ exclude at
most two classes modulo $p$. On intervals of positive length
in the original units, a sufficiently large tame ramification
index therefore permits both choices. An unramified extension
of degree prime to $p$ suffices for the condition on the residue
field. In particular the precision beyond $N$ here is used
for one degree-$p$ comparison. No second order greater than
$2N$ is required in Proposition~\ref{ram:coherent}.
\end{remark}

\subsection{Descent of the comparison}\label{ram:descent}
We state the last step for $m=p^a$, $a\ge2$. Use the notation
of \S\ref{ram:transitivity}, with $\mathcal B_F,\mathcal B_A$
dividing degrees by $p$ and $\mathcal C_K,\mathcal C_{KA}$
preserving them. The maps on sums and orbits have the same
meaning as in Proposition~\ref{ram:order}. The following
criterion specifies separately what must be shown over the
auxiliary fields.

\begin{proposition}[Return to the base field]\label{ram:return}
Let $X=\Ind_{K/F}C$ and $Y$ be totally wild
of degree $m$. Assume
\[
 \mathcal B_F(X)=\mathcal C_K(C)_L,\qquad
 \gamma_K(Y_K,C)=\gamma_I(\mathcal C_K(Y_K),\mathcal C_K(C)).
\]
Suppose that for more than $m^2$ choices of $A$ the resulting
degree-$p$ extensions $I'/I$ are distinct, the maps over $F,K$
are fixed, and
\begin{align}
 \mathcal B_A(Y_A)&=\mathcal B_F(Y)_{L'},\label{ram:earlier}\\
 \mathcal C_{KA}(Y_{KA})
     &=\Ind_{L'/I'}\mathcal B_A(Y_A),\label{ram:primed}\\
 \mathcal C_{KA}(Y_{KA})&=\mathcal C_K(Y_K)_{I'}.\label{ram:lower}
\end{align}
Then
\[
 \gamma_F(Y,X)=\gamma_L(\mathcal B_F(Y),\mathcal B_F(X)).
\]
\end{proposition}
\begin{proof}
The three identities and Mackey's formula give
\[
 \mathcal C_K(Y_K)_{I'}
   =\big(\Ind_{L/I}\mathcal B_F(Y)\big)_{I'}.
\]
Lemma~\ref{ram:hom} applies in degree $m$ over $I$. Thus
\[
\begin{aligned}
 \gamma_F(Y,X)&=\gamma_K(Y_K,C)\\
   &=\gamma_I(\Ind_{L/I}\mathcal B_F(Y),
                            \mathcal C_K(C))\\
   &=\gamma_L(\mathcal B_F(Y),\mathcal B_F(X))
\end{aligned}
\]
by the two adjunctions.
\end{proof}

\begin{lemma}[Restriction of an inducing representation]
For the inducing representation $X$, the two induction identities
and the restriction identity for $C$ give the analogue of
\eqref{ram:earlier}.
\end{lemma}
\begin{proof}
Here is the order of the hypotheses. In \eqref{ram:earlier}
one may first prove the analogous identity for the inducing
representation $X$. Indeed $X_A=\Ind_{KA/A}C_{KA}$.
If the two induction identities and the restriction identity
on $C$ hold, then
\[
 \mathcal B_A(X_A)
 =\mathcal C_{KA}(C_{KA})_{L'}
 =\mathcal C_K(C)_{L'}
 =\mathcal B_F(X)_{L'}.
\]
The restricted input $C$ has degree $m/p$. This gives the
comparison for $X$ against the inductions of the admissible
tests over $A$ of degrees at most $m/p$, by adjunction and
the induction assertion for $A/F$. If the corresponding tests
for $Y$ are obtained on a second set of orders containing the
first, one must verify agreement of the target factors on the
common tests. Proposition~\ref{ram:order} applied to $A/F$ then
gives \eqref{ram:earlier}.
\end{proof}

Conversely the identity for $Y$
gives these tests by adjunction. Formula \eqref{ram:primed}
follows from Corollary~\ref{ram:reversal} over $A$ once the
character identification of Proposition~\ref{ram:coherent},
the invariant pair identity and the required test hypotheses
hold there. The last restriction may use the full comparison
of degree $m$ over $A$, subject to Proposition~\ref{ram:decrease}. Formula \eqref{ram:lower}
is a compatibility of the two maps over $K$ and $KA$. In
particular the numerical decrease for $A$ alone gives no
such compatibility over $K$.

\subsection{The common interval in degree \texorpdfstring{$p^2$}{p squared}
and higher degrees}\label{ram:common}
We describe the application of these criteria at a reference
of degree $p$. This also specifies which parts of the argument
require a construction of the maps. Use the units and hypotheses
of Lemma~\ref{ram:margin}, $p\ge11$. Suppose $P$ has normalized
adjoint Swan conductor $p(p-1)$ and both representations of
degree $m=p^a$, $a\ge2$, have order at most $X$ at $P$.
Their inducing fields are denoted $K_i$, with breaks
$0<k_i\le x$. All the orders, breaks, and Swan conductors
in the following estimates are divided by $t$. In particular
we restore the integral indices when using
Proposition~\ref{ram:coherent}.

\begin{definition}[Ordinary inducing fields]
Call an inducing field ordinary here if
\begin{equation}\label{ram:ordinary}
                  2X<p-(p-1)k_i .
\end{equation}
For a nonordinary field let $N_i$ be $N$ of
Lemma~\ref{ram:margin}. Suppose there is a character $Z_i$ of
$K_i^\times$ whose induction $U_i$ has degree $p$, slope one,
the same adjoint Swan conductor as $P$ and
$a_P(U_i)\le N_i$. Require that distinct conjugates of $Z_i$
have mutual distance $R_i=p(1-k_i)$. For an ordinary field
put $U_i=P$.
\end{definition}

We first give the needed estimates for the ordinary operations.
Suppose a reference of degree $p$ and its restrictions in use
have cut equal to the adjoint Swan conductor divided by $p-1$.
Here cut denotes the bound before division by two in the order
condition for the projection. Thus $P$ has cut $p$. The conditions
for a cyclic step of distance $r$ with order bound $h$, new bound
$h'=ph-(p-1)r$ and cuts $B,B'$ are
\begin{equation}\label{ram:halves}
             2h<B,\qquad 2h'+(p-1)r<B'.
\end{equation}
The second condition retains the loss from the cyclic step.
All uses of a closed working bound allow a slightly larger open
one within these strict inequalities.

\begin{lemma}[Two ordinary fields]\label{ram:square}
For two ordinary fields with totally ramified compositum of
degree $p^2$, \eqref{ram:halves} holds in both orders at
the bound $X$. One of the two fields may be replaced by a
field $A$ as in Proposition~\ref{ram:decrease} with break $f$
different from the given breaks. On the single step $A/F$,
\eqref{ram:halves} holds at $P$ and at every nonordinary $U_i$
through $N_i$.
\end{lemma}
\begin{proof}
An ordinary break $k$ satisfies $k<\delta<\kappa$ since
$X>p/(p+1)$. Also $\delta<X$, and $f$ is ordinary since
$2X<p/2$ and $f<1/1000$. The distance on $P$ is $k$.
The restriction $P_K$ is totally wild, since it is irreducible
on a group of upper index strictly between $k$ and $\kappa$.
By \eqref{ram:sum} and the adjoint calculation the new bound
and cut are
\[
     G_K=pX-(p-1)k,\qquad B_K=p^2-(p^2-1)k .
\]
Thus the second inequality of \eqref{ram:halves} for the
first step is exactly \eqref{ram:ordinary}.

Let $k_*$ be the larger break. The relative break $l$ on
the next step satisfies $l\le pk_*-(p-1)k$ by
\eqref{ram:psi}, and $l<G_K$. A group of index strictly
between $k_*$ and $\kappa$ is contained in both kernels.
It acts irreducibly on $P$. Thus the next twist distance
is $l$, and the same formulas give new cut $pB_K-(p^2-1)l$
and bound $pG_K-(p-1)l$. The required second inequality follows
from
\[
 B_K-(p-1)l-2G_K
 \ \ge\ p\big(p-(p-1)k_*-2X\big)>0.
\]

For a nonordinary field $f<\min(k_i,R_i)$. A nontrivial
character of order $p$ and break $f$ restricts to a nontrivial
character of the same break on $K_i$. The same assertion holds
on wild inertia. It cannot carry $Z_i$ to any of its conjugates
there, by the distance $R_i$. More generally the restriction of
$U_i$ to $G_F^{f+}$ is irreducible. Indeed this group maps
onto $\Gal(K_i/F)$, and on its intersection with
$W_{K_i}$ the conjugates of $Z_i$ are distinct, by
\eqref{ram:psi} and $f<R_i$. This proves that the distance
on $U_i$ is $f$. Now \eqref{ram:halves} at $N_i$ reduces
to $2N_i<p-(p-1)f$, which holds even with $p(1-f)$ on the
right by \eqref{ram:basic}. For $P$ the same computation
uses $f<\kappa$.
\end{proof}

We state the resulting implication in terms of a prescribed
factor $\Gamma_F(Y,X)$, for instance the factor of the two
assigned supercuspidal representations. In every use of a map
$\Phi$ dividing degrees by $p$ we require
\begin{equation}\label{ram:target}
              \Gamma_F(Y,X)=\gamma_E(\Phi(Y),\Phi(X))
\end{equation}
on its domain, with the appropriate base and additive character.
The analogous condition applies to $\mathcal B_F$. When the
maps are obtained by projection on the general linear group
and an inverse correspondence in smaller degree, this condition
is a statement on that projection and on degrees at most $m/p$.

\begin{definition}[Comparison for ordinary fields]
At every ordinary step satisfying \eqref{ram:halves},
the maps and degree-one comparison of Proposition~\ref{ram:order}
are available with \eqref{ram:target}. Use the same maps on
intersecting ranges at a fixed reference. For two such steps,
require compatible cyclic fields and identifications on the
compositum, with the trace characters. More precisely the two
composite maps agree up to one automorphism of the corresponding
composite field over its base. The degrees of the intersections and the residue degrees of
the composita agree on the two sides, and the maps on
the unramified steps are given by tame compatibility.
\end{definition}

\begin{definition}[Comparison for nonordinary fields]
For each nonordinary field the hypotheses of
Corollary~\ref{ram:reversal} are available before and after
restriction to $A$, except possibly for the character identity
after restriction. Use \eqref{ram:target} for the maps dividing
degrees by $p$. For that character identity assume the
character and precision hypotheses of \S\ref{ram:apply},
with the orbit identity supplied by the two orders of induction.
The step $A/F$ at $U_i$ is the ordinary operation in these
coordinates. The maps preserving degrees commute with cyclic
induction on characters from $K_iA$ to $K_i$ and with restriction
from $K_i$ to $K_iA$ on the needed entries, including
\eqref{ram:lower}. Require distinct resulting $I'/I$ on more
than $m^2$ simultaneous choices, with the original maps fixed.
\end{definition}

\begin{definition}[Comparison after restriction]
If one of the two fields is nonordinary, assume the
comparison in degree $m$ over $A$ for each specified restriction
against every opponent in its transported set, including on
tame extensions. Choose $A$ so that the two specified
restrictions are totally wild. Use the corresponding recognition
hypotheses throughout.
\end{definition}

\begin{proposition}[Comparison of a given pair]\label{ram:conditional}
Assume the arithmetic hypotheses above and the three preceding
comparison conditions. Suppose the prescribed and Artin factors
agree in unequal degrees through $m$ and in all degrees through
$m/p$, also on the indicated testing fields. Then they agree
for the given pair.
\end{proposition}
\begin{proof}
If both fields are ordinary, write the two representations as
$\Ind_{K_i/F}C_i$. The induction assertions give
the corresponding inductions over the cyclic fields of the
images of $C_i$. When $K_1=K_2$, pair the first block with
each conjugate of the second by Mackey's formula. Their images
are precisely the conjugates of the second image. Indeed the
$p$ conjugates have equal inductions and distinct images by
injectivity. Restricting their common induction on the other
side shows that all these images lie in a single orbit of
size at most $p$. In the case of distinct fields put $K_{12}=K_1K_2$. The double coset
space consists of one element, so the Artin factor equals
that of $(C_1)_{K_{12}},(C_2)_{K_{12}}$ with the trace character.
The maps identify both restrictions by Proposition~\ref{ram:order}
through degree $m/p$, using Lemma~\ref{ram:square} for total
composita. If $K_{12}/K_i$ is unramified use tame compatibility
instead. The orbit calculation of Proposition~\ref{ram:order}
gives the comparison on $K_{12}$. A conjugation in one
identification is absorbed by conjugating the corresponding
inducing representation, since the composite group is abelian.
Applying Mackey's formula over the corresponding fields and
then \eqref{ram:target} proves the result.

Suppose at least one field is nonordinary. On each nonordinary
field the two orders of induction give \eqref{ram:orbit}, and
Proposition~\ref{ram:coherent} permits a single conjugation.
Conjugation over $L$ leaves the induction to $L$ and the
restriction from $L$ unchanged up to isomorphism. The induction
half of Corollary~\ref{ram:reversal} now applies also over $A$.
For the inducing source in question the calculation following
Proposition~\ref{ram:return} gives \eqref{ram:earlier} for
that source in its own coordinates. For an ordinary partner,
the same computation at $P$ uses ordinary inductions on both
paths and restriction on its inducing representation of degree
$m/p$. It uses the square through $X$ only. The resulting
identity uses the maps on the single step $A/F$, which extend
through the larger $N_i$ by Lemma~\ref{ram:square}.

If both fields are nonordinary, use the smaller of the two
$N_i$ for the final comparison. If just one is nonordinary,
use its $N_i$. Call the chosen bound $N$ and the corresponding
reference $U$. Both original representations have order at
most $N$ at $U$ by Lemma~\ref{ram:metric}. At the two references
the adjoint Swan conductors are equal. Under restriction to
$A$ they remain equal since both twist distances are $f$.
Formula \eqref{ram:sum} shows that the distance of the two
restricted references is at most the larger of the transported
bounds $pN_i-(p-1)f$, using $N$ also at an ordinary partner.
Hence the smaller set of tests over $A$ is contained in the
larger, by Lemma~\ref{ram:metric}. Open bounds can be increased
by a common small amount within the strict margins.

For the partner, \eqref{ram:earlier} in its own coordinates
therefore gives the comparison against each required induction
from $A$ by \eqref{ram:adj} and the induction assertion for
$A/F$. On a totally wild induced test the compared value is
the same in the two coordinates by \eqref{ram:target}. On
split or orbit outputs use the lower degrees directly.
Proposition~\ref{ram:order} gives \eqref{ram:earlier} in the
chosen coordinates. Hypothesis \textup{(iii)} gives the last
restriction over $A$ by Corollary~\ref{ram:reversal}, so
\eqref{ram:primed} holds. Proposition~\ref{ram:return} and
\eqref{ram:target} prove the desired identity. Either order
of the arguments is obtained by the same adjunction with the
arguments interchanged.
\end{proof}

In characteristic zero, hypothesis \textup{(iii)} is justified
by induction on $i_F$ when the common twist gives the minimizing
slope $t$ of the specified source and $i_F>0$. In fact
\[
 A_{U_A}+pN-(p-1)f=p(A_U+N)-p^2(p-1)f
                  \le p^2\{p-(p-1)f\}.
\]
Thus all required entries satisfy the slope bound of
Proposition~\ref{ram:decrease}, by Lemma~\ref{ram:metric}
and \eqref{ram:psi}. The same holds after a further tame
extension. The induction must cover every order at the smaller
integer, since the next reference can change. At $i_F=0$
the needed initial assertion is a separate comparison. Also
hypotheses \textup{(i)} and \textup{(ii)} concern the actual
construction and compatibility of maps, independently of the
numerical inequalities.

\needspace{11\baselineskip}
\part{Smaller tests and adjoint factors}
\section{Tests with pair Swan conductor prime to the residue characteristic}
\label{wit:sec}

We use the notation of \S\ref{ram:orders}. The following numerical
identity at a single break is the input to the argument.
For a power $M$ of $p$, denote by $\mathcal C(M)$ the assertion
that over every finite separable extension of the base field,
\begin{equation}\label{wit:C}
 A_V=(n-1)\Sw V
 \quad\text{if } V\text{ is totally wild of degree }n\mid M,
                         \quad p\nmid\Sw V .
\end{equation}
A useful point about the bound is that the existence of a test
in degree $pM$ requires only the preceding counts and, for $M>1$, $\mathcal C(M^2/p)$. A relation on
the residues of epsilon factors is a separate matter.

\subsection{The first degree}
In checking \eqref{wit:C} we may work in a totally ramified finite
Galois extension with group a $p$-group. Indeed a Frobenius power
centralizing the finite inertia image acts by a scalar. Remove
an unramified character to make that scalar one and pass to the
field fixed by the image of wild inertia. This last extension of
the base is tame. All the Swan conductors in question multiply by
its ramification index, prime to $p$. This also works simultaneously
for a finite list of representations.

\begin{lemma}[Degree $p$]\label{wit:degreep}
The assertion $\mathcal C(p)$ holds in both characteristics.
\end{lemma}
\begin{proof}
Only degree $p$ needs proof. Denote the prepared group by $\Gamma$
and let $N=\Sw V$, $z=N/p$. The projective image is a nontrivial
$p$-group. Lift a nonidentity element of order $p$ in its center
to an operator $B$ on $V$. Conjugation on $B$ defines a character
$\mu$ of order $p$, by Schur's lemma. The eigenspaces of $B$ are
permuted transitively and are lines. The corresponding field $D/F$
of $\ker\mu$ is cyclic of degree $p$, and $V=\Ind_{W_D}^{W_F}\xi$
for a character $\xi$. The group $\Gamma^z$ acts by scalars since
$[\Gamma,\Gamma^z]\subset\Gamma^{z+}$. Thus the break $c$ of
$\mu$ is strictly below $z$. It is integral by reciprocity.

The subgroup theorem gives $m=\Sw_D\xi=N-(p-1)c$. Put
$j=m-c=N-pc>0$, so $p\nmid j$. With $u$ a uniformizer of $D$
and $\sigma$ a generator, write
$\sigma(u)/u\equiv1+\alpha u^c\bmod\mathfrak p_D^{c+1}$ with
$\alpha$ a unit. For a Teichm\"uller representative $a$,
\[
 \frac{\sigma^i(1+au^j)}{1+au^j}
       \equiv 1+ij\alpha a u^{m}\pmod{\mathfrak p_D^{m+1}}
           \qquad (1\le i<p).
\]
All units of depth $j+1$ give a quotient of depth at least $m+1$,
by expansion in $u$. Consequently $\Sw_D(\xi^{\sigma^i}/\xi)=j$
for $1\le i<p$. The different of $D/F$ has exponent $(p-1)(c+1)$.
The decomposition of $\End V$ into inductions of the $p$ quotients,
including the trivial one, now gives
\[
 A_V=p(p-1)c+(p-1)j=(p-1)N.
\]
\end{proof}

\subsection{Two projective factors}
For a projective representation $R$ we use $J_R$ and $A_R$ for
the quantities defined by its linear endomorphism representation.
All groups in the next lemma are in the prepared situation above.

\begin{lemma}[Tensor factors with opposite multipliers]\label{wit:tensor}
Let $U=R\otimes W$ be linear irreducible, of dimension $n=ml$,
where $R,W$ have dimensions $m,l$ and opposite multipliers.
Suppose $N=\Sw U$ is prime to $p$ and $\mathcal C(n)$ holds.
For $z=N/n$ one has
\[
                       J_R(z)/m=J_W(z)/l.
\]
\end{lemma}
\begin{proof}
When one factor is a line the assertion follows from
\eqref{wit:C} since $J_U(z)=n^2z-A_U$. Suppose $m,l>1$.
Let $v$ be the largest break in the projective image of $U$.
It is positive and $v<z$, since $\Gamma^z$ acts by scalars.
Put $c=n(z-v)$. For a self twist $\mu$ of $U$ of order $p$ with
break $e$, necessarily $e\le v$. Diagonalizing an intertwiner
whose $p$-th power is one gives
$U=\Ind_{W_D}^{W_F}V$ over the cyclic field for $\mu$.
Each eigenspace is irreducible over $\Gamma_D=\ker\mu$, since the
sum of the translates of a proper subrepresentation would be
proper. Put
\[
 a=n/p,\qquad z_D=pz-(p-1)e,\qquad v_D=pv-(p-1)e,
 \qquad N_D=az_D.
\]
The $p-1$ Swan conductors between $V$ and its other conjugates
are the same. Indeed each nonidentity element generates the
cyclic group and we can apply Lemma~\ref{ram:metric} repeatedly.
Denote the common value by $S$. By \eqref{wit:C} at both degrees
and induction of conductors,
\[
 (n-1)N=(a-1)N_D+(p-1)S+pa^2(p-1)e.
\]
Here $p\mid a$, so $N_D=N-a(p-1)e$ is prime to $p$.
We obtain $S=a(N_D-e)\le a^2v_D$, the inequality following
from the common scalar action above $v_D$. Thus $e\ge c$.

Choose $h\in\Gamma^v$ with $U(h)$ nonscalar. Conjugation on this
operator gives a character $\chi$ of order $p$, since $h^p$ and
$[\Gamma,h]$ act by scalars. For $\mu=\chi$ use $U(h)$ as
intertwiner. Now $h\in\Gamma_D^{v_D}$ distinguishes the
eigenspaces, so $S=a^2v_D$ and $\chi$ has break $c$.
Furthermore $U|_{\Gamma^c}$ is irreducible. Indeed if there
are several isotypes, a maximal subgroup containing one stabilizer
gives an order-$p$ self twist trivial on $\Gamma^c$, by induction
from the stabilizer. For one isotype of multiplicity greater than
one, the irreducible projective action of $\Gamma/\Gamma^c$ on
the multiplicity space has nontrivial projective image. As in
Lemma~\ref{wit:degreep}, a central element of order $p$ of that
image gives the same contradiction.

Write $\chi_R,\chi_W$ for the conjugation characters on $R(h)$
and $W(h)$. They have orders dividing $p$ and product $\chi$.
Interchange factors to have $\chi_W\ne1$. Apply the preceding
cyclic construction with $\mu=\chi_W$, of break $e\ge c$.
We have $V=R'\otimes W'$ for $R'=R|_{\Gamma_D}$ and an
eigenspace $W'$ of $W(h)$, of dimension $l'=l/p$.

For $1\le i<p$ the twist $\mu^i$ cannot fix $R$ on $\Gamma^x$
for $0<x\le c$. Both factors are irreducible on $\Gamma^c$,
and a nonzero intertwiner combined with the opposite power of
$W(h)$ would contradict irreducibility of $U$ there.
For $x>c$ the twist does fix $R$, since $\chi_W=\chi_R^{-1}$
on this group. Integration gives
$\Sw(\End R\otimes\mu^i)=A_R+c$. Inducing $\End R'$ back gives
\[
 A_{R'}+m^2(p-1)e=p A_R+(p-1)c,\qquad
 J_{R'}(z_D)=pJ_R(z)-(p-1)c.
\]
On the other hand, between two distinct eigenspaces of $W(h)$
the linear Hom representation has sole break $v_D$. Indeed $h$
distinguishes them there and $W$ acts by scalars above that group.
Grouping blocks of $\End W$ by the difference of the indices
modulo $p$ gives one induced summand for each difference. Thus
\[
\begin{aligned}
 A_W&=A_{W'}+(p-1)(l')^2v_D+p(l')^2(p-1)e,\\
 J_W(z)&=J_{W'}(z_D)+(p-1)l'c/m .
\end{aligned}
\]
By induction on $n$, $J_{R'}(z_D)/m=J_{W'}(z_D)/l'$.
Substitution proves the assertion.
\end{proof}

\begin{proposition}[The adjoint Swan conductor]\label{wit:ad}
Let $X,T$ be totally wild of dimensions $d,b$, where $b\mid d/p$.
Suppose $p\nmid S_F(X,T)$ and $\mathcal C(db)$ holds.
Write $r=d/b$ and $s=s(X,T)$. Then
\begin{equation}\label{wit:adj}
  J_X(s)=rJ_T(s),\qquad A_X=(r-1)S_F(X,T)+r A_T.
\end{equation}
\end{proposition}
\begin{proof}
Make the tame change described above. The two integrals scale by
the ramification index, as does the last disagreement. In the
prepared group $\Gamma$ put $K=\Gamma^{s+}$. Choose a common
irreducible constituent $\tau$ on $K$, write $\Delta$ for its
stabilizer, and let $L$ be the field of $\Delta$. Use the same
system of intertwining operators for $\tau$ in both isotypic
spaces, extending from representatives of $\Delta/K$ by $\tau$.
The two spaces are $E_\tau\otimes R$ and $E_\tau\otimes B$,
where the multiplicity spaces $R,B$ carry projective actions
of $\Delta/K$ with the same multiplier. Their dimensions $m,l$
satisfy $m/l=r$.

Write $z=\Psi_{L/F}(s)$, with $\Psi_{L/F}$ the change from
upper indices over $F$ to those over $L$. For $0<x\le s$,
endomorphisms commuting with $\Gamma^x$ preserve each $K$-isotype.
On each orbit of isotypes they are determined by an endomorphism
on one multiplicity space commuting with the stabilizer action.
There are $[\Gamma:\Delta\Gamma^x]$ orbits. This is
$\Psi_{L/F}'(x)$ off the jumps, by division of the derivatives
of the two changes from lower to upper indices. Here the extension
is totally ramified. Normality gives the same dimension on each
orbit, so the subgroup theorem gives
\[
                        J_X(s)=J_R(z),\qquad J_T(s)=J_B(z).
\]
The linear representation $U=R\otimes B^\vee$ is trivial on
$\Delta^{z+}=K$ and has no invariants on $\Delta^z$.
Indeed an invariant would induce an intertwiner on the chosen
isotype which extends by translation to its $\Gamma^s$-orbit
and by zero elsewhere. This contradicts the definition of $s$.
It follows that
\[
 \Sw_L U=mlz=r(J_B(z)+A_B)=S_F(X,T)-rA_T+rA_B.
\]
Since $\End B$ is linear, $A_B$ is an integer. Thus $p\nmid mlz$.
The denominator of $z$ is $ml$, so Swan integrality on every
constituent forces irreducibility. Apply Lemma~\ref{wit:tensor}
in degree $ml\mid db$. This gives the first equality of
\eqref{wit:adj}. The second follows by applying
Lemma~\ref{ram:metric} in both orders.
\end{proof}

\subsection{Restrictions at a positive ramification group}

\begin{lemma}[The number of continuations]\label{wit:children}
Let a finite set of totally wild representations have equal
characters divided by dimension on $G_F^{s+}$ for some $s>0$.
On $G_F^s$ there are at most $q_F$ different such normalized
characters, without a bound on the dimensions.
\end{lemma}
\begin{proof}
Pass to a common finite Galois quotient, with images $H,K$ of
$G_F^s,G_F^{s+}$. Fix one representation $T$. For each other
one $Z$ the space $\Hom_K(T,Z)$ is nonzero. Choose a character
$\xi$ of $H/K$ in it. Since $[P_F,H]\subset K$ in the quotient,
$\xi$ is fixed by wild inertia. The restrictions of $T\otimes\xi$
and $Z$ to $H$ have a common constituent, and in each case
the constituents form a single wild orbit with constant
multiplicity. Thus the normalized restrictions coincide.

Let $B$ be the subgroup of characters of $H/K$ fixing $T|_H$
by twisting. The choices inject into the Frobenius-fixed part
of $\widehat{H/K}/B$. By finite duality its order is that of the
Frobenius coinvariants of $B^\perp\subset H/K$, hence also that
of the invariants of $B^\perp$. When the grade is nonzero, the
lower ramification injection of \cite[Ch.~IV, \S2]{SerreLF}
sends it into the residue field of the Galois extension. On the
image a lift of arithmetic Frobenius acts by $x\mapsto ax^{q_F}$
with $a\ne0$, since changing the uniformizer rescales the leading
coefficient by a unit. This map has at most $q_F$ fixed points.
\end{proof}

\begin{theorem}[Existence of a smaller test]\label{wit:tree}
Fix $M$ a power of $p$. Assume the counts of Theorem~\ref{count:main}
through degree $M$. When $M>1$ assume $\mathcal C(M^2/p)$.
For every $X\in\Gtw_{pM}(F)$ there is $T$ of degree dividing $M$
satisfying \eqref{intro:witness}. One can take its slope at most
that of $X$. In particular the conclusion for $p^2$ requires
only the count through degree $p$ and Lemma~\ref{wit:degreep}.
\end{theorem}
\begin{proof}
Fix a positive integral slope bound $L$ containing $X$ and put
$q=q_F$. For $a\mid M$ consider the set $\mathcal T_a$ of wild
restrictions in degrees dividing $a$ with slope at most $L$.
The count gives $|\mathcal T_a|=q^{aL}$. Partition the set by
normalized restriction, moving from large indices to small.
At index $s$ a part for $G_F^{s+}$ splits into its parts for
$G_F^s$. Call these the children of the part. This is a finite
tree, since all representations can be considered on one finite
quotient. On a path through $s$ choose a continuation $T$ of
smallest degree $b$ among the leaves agreeing on $G_F^{s+}$,
and set
\[
                        H_a(s)=(a/b)J_T(s).
\]
We prove that the coordinate is independent of this choice and
continuous along the path, strictly increasing with $s$ from
zero to $aL$. In traversing a path from $aL$ to zero there are
$q$ children at every positive integral height and no splitting
elsewhere. For $a=1$ this is the principal unit filtration.

Suppose the statement proved at $a$ and take a new wild class
of degree $d=pa$. Choose an old class $T$ minimizing $s=s(X,T)$,
and of least degree $b$ among the minimizers. By
Lemma~\ref{ram:metric},
\[
        C=pH_a(s)=(d/b)J_T(s)=S_F(X,T)-(d/b)A_T
                            \in\mathbb Z_{>0}.
\]
If $p\mid C$, then at $H_a(s)$ the old part already has $q$
children. Lemma~\ref{wit:children} applied after adjoining $X$
forces agreement with one of them through $G_F^s$, contrary to
minimality. Thus $p\nmid S_F(X,T)$. A higher slope of $T$ would
give $S_F(X,T)=d\Sw_F T$, which is impossible. This proves the
desired conclusion when $a=M$ and requires no count in degree $pM$.

If $a<M$, then $db\mid M^2/p$, and
Proposition~\ref{wit:ad} gives $J_X(s)=C$. Multiply the old
height by $p$. At each integer $C$ prime to $p$ through $dL$
there are $q^{aL-\lfloor C/p\rfloor}$ different old parts and
at most $q-1$ new children per part. Within a new child every
leaf has degree $d$. A subsequent split at $v<s$ between $X$
and $X'$ has positive integral height
$J_X(v)=S_F(X,X')-A_X<C$. There are therefore at most $C-1$
further splits on any path and at most $q^{C-1}$ leaves in this
child. The upper bound for the total number is
\[
 q^{aL}+(q-1)\sum_{\substack{1\le C\le dL\\p\nmid C}}
                q^{aL-\lfloor C/p\rfloor+C-1}=q^{dL}.
\]
Indeed $C-\lfloor C/p\rfloor$ runs through all the integers
from $1$ to $(p-1)aL$ once. Equality holds by the count.
Consequently each bound is attained, including the bound on
every path in a new child. The commutant dimensions of two
leaves in that child coincide wherever they still agree, since
their ranks are equal. Integrating back from their common value
$C$ proves that $J_X$ is independent of the continuing leaf.
At the joining point it equals the rescaled old height. On paths
with an old continuation the least degree is unchanged. This
proves the induction.
\end{proof}

\begin{corollary}[The denominator of the order]\label{wit:separate}
Suppose $d_X=d$, $d_T=b\mid d/p$ and $p\nmid S_F(X,T)$.
Then $a_T(X)$ has reduced denominator $d/b$. No representation
$Y$ of dimension $h$ with $d\nmid h$ has $a_T(Y)=a_T(X)$.
Both statements persist after tame extension.
\end{corollary}
\begin{proof}
Equality would give $d S_F(Y,T)=h S_F(X,T)$. Apply Swan
integrality and use that tame restriction multiplies both Swan
conductors by the ramification index.
\end{proof}

\section{The adjoint at a Swan conductor prime to \texorpdfstring{$p$}{p}}
\label{cop:sec}

We address the numerical hypothesis \eqref{wit:C}. Throughout
this section $n$ is the degree of a totally wild representation
$V$, $N=\Sw_F V$ is prime to $p$, and $n$ is a power of $p$.
We assume $n>1$. No identity for a local constant of an
adjoint will be used.

\subsection{Equal characteristic and small breaks}

\begin{proposition}[The adjoint conductor at small slope]\label{cop:small}
One has $A_V=(n-1)N$ in equal characteristic. The same holds
in characteristic zero for $N/n<pv_F(p)/(p-1)$.
\end{proposition}
\begin{proof}
In equal characteristic $W(V)$ of \S\ref{fourier:sec} is
irreducible on inertia and has dimension $b=n+N$, prime to $p$.
The argument of \S\ref{count:low} realizes it as the induction
of a character of Swan conductor $N$ from a totally tamely
ramified field of degree $b$. After an unramified extension
splitting the roots of unity the field is cyclic. Use a
uniformizer $y$ on which that group acts by multiplication
by the $b$-th roots of unity. The conjugate characters on
the grade $N$ are all different since $(N,b)=1$. The diagonal
quotients are trivial and the $b(b-1)$ other quotients have
Swan conductor $N$. By tame scaling and
Proposition~\ref{fourier:swan},
\[
                     A_V=(b-1)N-N^2=(n-1)N .
\]
In mixed characteristic the construction of \S\ref{count:low}
transports the finite quotient of $V$ after an unramified
twist, preserving the ramification groups. Its wild restriction
is still irreducible, and $\End V$ is transported on the same
quotient. This gives the assertion.
\end{proof}

\subsection{The minimum of the different}

\begin{definition}[The wild part of the different]
For a finite totally ramified separable extension $K/F$ put
$w_{K/F}=v_K(\mathfrak D_{K/F})-[K:F]+1$, where
$\mathfrak D_{K/F}$ is the different. In this notation
\[
 w_{L/F}=w_{L/K}+[L:K]w_{K/F},\qquad
 \Sw_F(\Ind_{W_K}^{W_F}Z)=\Sw_K Z+(\dim Z)w_{K/F}.
\]
\end{definition}

\begin{lemma}[A minimizing monomial presentation]
After tame preparation one can induce $V$ from a character of
a totally ramified field $K$ of degree $n$ with $w_{K/F}$ minimal
in the given finite quotient.
\end{lemma}
\begin{proof}
Make the tame preparation in \S\ref{wit:sec}, retaining the
letters $F,V,N$. The resulting group is a finite $p$-group and
all the subfields are totally ramified. Choose a presentation
\[
        V=\Ind_{W_K}^{W_F}\xi,\qquad [K:F]=n,
                 \qquad m=\Sw_K\xi=N-w_{K/F}
\]
with $w_{K/F}$ least, in this finite group. Such a presentation
exists by induction on the dimension. In dimension greater
than one the intertwiner from a central element of order $p$
in the projective image gives induction of an eigenspace
from a subgroup of index $p$.
\end{proof}

Let $u$ be a uniformizer of $K$ and put
\[
 A=\max_{g\ne1}v_K(gu/u-1)
\]
over all embeddings of $K$ other than the given one. Write
$L$ for the normal closure, $G=\Gal(L/F)$, $H=\Gal(L/K)$.
Valuations on subfields are extended to $L$.
For a uniformizer $\Pi$ of $L$ put $i(x)=v_L(x\Pi-\Pi)$.

\begin{lemma}[The displacement of a uniformizer]
For $g\notin H$ one has
\begin{equation}\label{cop:coset}
 |H|v_K(gu/u-1)=\sum_{x\in gH}(i(x)-1)
               =\sum_{j\ge1}|gH\cap G_j|.
\end{equation}
\end{lemma}
\begin{proof}
Evaluate the $g$-translate of the minimal polynomial of
$\Pi$ over $K$ at $\Pi$ and subtract its former value zero. The
constant term is a uniformizer of $K$. Its displacement has
the same valuation as that of $u$, as follows by expanding one
uniformizer in the other with residue representatives. Every
other changed coefficient has at least that valuation before
multiplication by a positive power of $\Pi$. The product
formula for the polynomial gives the first equality. The second
uses the lower ramification groups $G_j$.
\end{proof}

\begin{lemma}[Minimum of the different]\label{cop:minimum}
The number $A$ is a positive integer and $m\ge2A$.
\end{lemma}
\begin{proof}
Let $j_0$ be the last positive lower index. Its group is
central elementary abelian since $G=G_1$, and acts freely
on the embeddings by faithfulness. Each nonidentity element
restricts to an automorphism $\sigma$ of $K$ of order $p$.
In \eqref{cop:coset} its coset attains the largest possible
intersection $|H\cap G_j|$ at every $j\le j_0$. Hence its
displacement is $A$, and $K/K_1$ for $K_1=K^{\langle\sigma\rangle}$
has break $A$.

Suppose $m<2A$. Choose $s\in G_{K_1}^A$ inducing $\sigma$
and let $\chi=\xi^s/\xi$. This character is nontrivial since
$\Ind_{W_K}^{W_{K_1}}\xi$ is irreducible. It is trivial on
$U_K^A$ because $\sigma(x)/x\in U_K^{2A}$ there. Since
$\sigma(x)/x\in U_K^A$ for all $x\in K^\times$, $\chi$ is
invariant under $\sigma$ and has order $p$ by telescoping.
It takes the value one on $s^p$ and hence extends with value
one at $s$ to a character $\chi_1$ of $W_{K_1}$. It is trivial
on $G_{K_1}^A$, by the subgroup formula at $A$.
Twisting the intermediate induction by $\chi_1$ replaces
$\xi$ by $\xi^s$ and so fixes it. The intertwiner realizes this
induction on the lines of a different cyclic field $K_2/K_1$
of degree $p$. The character $\chi_1$ is trivial on the kernel
of the intermediate representation, by the intertwining
identity itself. Thus the new presentation belongs to the
original finite quotient and $K_2/K_1$ is totally ramified.
Its break is strictly less than $A$, contradicting minimality
by transitivity of the different.
\end{proof}

Let $c$ be the last upper index at which $G^c$ is transitive on
the embeddings of $K$. A maximal subgroup containing $HG^{c+}$
gives a cyclic field $D/F$ of degree $p$ in $K$ of break $c$.
Indeed $HG^{c+}$ is proper whereas $HG^c=G$. The break $c$
is integral. Every displacement in \eqref{cop:coset} is at
least $c$, and equals $c$ when $g$ acts nontrivially on $D$.
To see this, sum $|H\cap G_j|$ through the last lower grade
corresponding to $c$. Dividing by $|H|$ gives $\Psi_{K/F}(c)=c$,
since the derivative is the number of orbits and is one
through that interval. A coset changing $D$ meets no later
group. Put
\[
 r=n/p,\qquad U=\Ind_{W_K}^{W_D}\xi,\qquad
 N_D=\Sw_D U=N-r(p-1)c=m+w_{K/D}.
\]
In particular $N_D/r>c$, since $m\ge2A$ and $w_{K/D}\ge(r-1)c$
by the derivative of the minimal polynomial of $u$ over $D$.

\begin{lemma}[Reduction of the adjoint identity]\label{cop:reduction}
For $r>1$ assume $A_U=(r-1)N_D$. Then $A_V=(n-1)N$ if and only if
\begin{equation}\label{cop:move}
       S_D(U,U^\sigma)=r(N_D-c)
\end{equation}
for a generator $\sigma$ of $\Gal(D/F)$.
\end{lemma}
\begin{proof}
The nonidentity conjugates all give the same Swan conductor by
Lemma~\ref{ram:metric}. Mackey decomposition and induction give
\[
 A_V=A_U+(p-1)S_D(U,U^\sigma)+pr^2(p-1)c .
\]
Substitute $N=N_D+r(p-1)c$.
\end{proof}

\subsection{The calculation on the compositum}

\begin{proposition}[The separated range]\label{cop:separated}
Suppose $r>1$, $p$ odd, and
\begin{equation}\label{cop:margin}
                         (p-1)(m-A)>pc .
\end{equation}
Then \eqref{cop:move} holds.
\end{proposition}
\begin{proof}
Use a character $\psi$ of conductor one on $F$. Put $z=m-c$.
By \eqref{cop:margin} and Lemma~\ref{cop:minimum},
$z>A$ and $2z>m$. There is a coefficient $B\in K$ such that
\[
   \xi(1+x)=\psi(\Tr_{K/F}(Bx))\quad(v_K(x)\ge z),
                    \qquad v_K(B)=-m-w_{K/F}=-N .
\]
Indeed the character there is additive by $2z>m$, and the
conductor ideal of $\psi\Tr_{K/F}$ is $\mathfrak p_K^{1-w_{K/F}}$.
Use embeddings differing on $D$ and identify the first with the
given one. For the other, denoted $g$, the expansion of $B$ in
$u$ and $p\nmid N$ give
\[
           v_K(B-gB)=-N+c .
\]
The leading term comes from the increment of $u^{-N}$ since
all residue digits lie in $F$.

We justify the precision on $E=K\,gK$. Use a tower of cyclic
steps of degree $p$ from $K$ to $E$ in the normal closure $L$.
For an intermediate field $K_i$ put
\[
 e_i=[K_i:K],\quad w_i=w_{K_i/K},\quad
 m_i=e_i m-w_i,\qquad z_i=e_i z-w_i.
\]
The next cyclic break $h$ is at most $e_i A-w_i$. In fact
\eqref{cop:coset} gives $|H| A=j_0+w_{L/K}$ by summing
$|H\cap G_j|$. The last upper index of $L/K_i$ is at most
$(j_0+w_{L/K_i})/[L:K_i]$, by lower numbering for subgroups.
Transitivity gives the claimed bound. In particular $z_i>h$.
The next required order is
\[
 j=pz_i-(p-1)h,\qquad
 j-m_i=(p-1)(m_i-h)-pe_i c
       \ge e_i\{(p-1)(m-A)-pc\}>0 .
\]
For $x$ of order at least $j$ in the next field, expand
$N(1+x)-1$ in the $p$ conjugates of $x$. For degrees $1\le a<p$
the terms are sums of traces of products, since the cyclic action
on the $a$-element subsets is free. The trace ideal formula gives
\[
 v_{K_i}\!\left(\Tr\prod_{\nu\in I}\nu x\right)
       \ge \left\lfloor\frac{a j+(p-1)(h+1)}p\right\rfloor
                      \qquad(|I|=a).
\]
This is at least $z_i$, and the final norm term has order at
least $j$. Thus the norm increment has order at least $z_i$.

Put $P(X)=\sum_{a=1}^{p-1}(-1)^{a-1}X^a/a$.
The polynomial
$P(\prod_\nu(1+X_\nu)-1)-\sum_\nu P(X_\nu)$ has no terms
of total degree below $p$, by the formal logarithm over
$\mathbb Q$ and reduction over $\mathbb Z_{(p)}$. Its value
on the conjugates has order at least $j$ in $K_i$, hence
strictly greater than $m_i$. This proves inductively that
the norm pullback of $\xi$ acts on $1+x$ at order $z_i$
and deeper by $\psi\Tr_{K_i/F}(B P(x))$. The initial step
uses $2z>m$, and the induction uses $v_{K_i}(B)=-m_i-w_{K_i/F}$.
Using a tower from $gK$ gives the same orders on $E$ by
transitivity of the different.

Put $a_E=[E:K]$. The quotient of the two norm pullbacks
therefore has exact Swan conductor $a_E(m-c)-w_{E/K}$,
since $v_E(B-gB)=-a_E(N-c)$ and $P(x)\equiv x$ modulo the
next order. The displayed order is positive by the preceding
bounds. Induction to $D$ adds $w_{E/D}$, giving $a_E(N_D-c)$.
The Mackey summands are indexed by orbits on the $r$ opposing
embeddings extending $\sigma$, each of size $a_E$. Summing
proves \eqref{cop:move}.
\end{proof}

\subsection{The remaining change of uniformizer}
The complementary range reduces to an automorphism of a
Laurent series field. The automorphism need not have finite order.

\begin{proposition}[The complementary range in mixed characteristic]\label{cop:remainder}
Assume $p\ge11$, $r>1$ and that \eqref{cop:margin} fails in
mixed characteristic. There are a Laurent series field
$D'=k_D((t))$, a totally wild representation $U'$ over $D'$
of degree $r$ and Swan conductor $N_D$, and a continuous
$k_D$-automorphism $\sigma'$ with
\[
 \sigma'(t)=t(1+\alpha t^c+\cdots),\qquad\alpha\ne0,
 \qquad S_D(U,U^\sigma)=S_{D'}(U',(U')^{\sigma'}).
\]
\end{proposition}
\begin{proof}
Write $a=v_D(p)$ and $x=N_D/r$. The cyclic break satisfies
$(p-1)c\le a$. Indeed the derivative of an Eisenstein
polynomial of degree $p$ for $D/F$ has valuation at most
$a+p-1$, since term valuations are distinct modulo $p$
and the leading derivative term has that valuation. Moreover
$w_{K/D}\le(r-1)A$. Failure of \eqref{cop:margin} gives
\[
 A\le pc/(p-1),\qquad
 x\le A+\frac{pc}{(p-1)r}
     \le\frac{p(1+1/r)}{(p-1)^2}\,a .
\]
In particular $a>2(1+x)$, since $a\ge p$ and $r\ge p$.

Use the totally ramified finite Galois extension over $F$ of
our preparation, denoted here by $B$. Take its group to
be the image of $V$, by factoring out the kernel before taking
the monomial presentation. On restriction to $W_D$ this faithful
representation is the sum of the conjugates of $U$, all of
slope $x$. Thus $B/D$ has last break $x$. Apply the Hensel
construction in \S\ref{count:low} directly at length $a$, without
a preliminary radical extension. Identify a uniformizer of $D$
with $t$ and lift the image of that uniformizer under $\sigma$
modulo depth $a$ to a series defining $\sigma'$. Its first
increment has relative order $c$, since $c+1<a$.

If $g$ is the Eisenstein polynomial for $B/D$
and $\delta$ the valuation of its derivative at a uniformizer
in ground units, then $\delta\le(1-1/[B:D])(1+x)$.
Transport an element of $\Gal(B/F)$ over $\sigma$ by applying
Hensel's lemma to the $\sigma'$-translate of the transported
polynomial. The old image of the generator gives a root modulo
depth $a$. The lifted root defines a semilinear automorphism of
the new field agreeing with the given action through precision
$a-\delta>\delta$. Conjugation on the transported Galois group
is unchanged since the actions modulo this precision are faithful.
Transporting $U$ on this group consequently preserves the
tensor with its conjugate, including the filtration. This proves
the assertion without imposing $(\sigma')^p=1$.
\end{proof}

It follows by induction on $n$ that the only additional numerical
assertion required by this argument is
\begin{equation}\label{cop:displacement}
  S_{D'}(U',(U')^{\sigma'})=r(N_D-c)
                \qquad(0<c<N_D/r,\quad p\nmid N_D).
\end{equation}
Indeed for $r=1$ we have Lemma~\ref{wit:degreep}, and otherwise
$p\nmid N_D$.

We conclude the argument using the following section.

\begin{theorem}[Existence of a primitive test]\label{cop:all}
For $p\ge11$ assertion $\mathcal C(M)$ holds for every power
$M$ of $p$ over all local fields of residue characteristic $p$.
Consequently every totally wild $X$ of degree $pM$ admits a
totally wild $T$ of degree dividing $M$, of slope at most that
of $X$, such that $p\nmid S_F(X,T)$.
\end{theorem}
\begin{proof}
Induct on the degree, starting with Lemma~\ref{wit:degreep}.
Over the tame preparation the induction hypothesis for $U$
is available since $p\nmid N_D$ for $r>1$. Apply
Lemma~\ref{cop:reduction} and Proposition~\ref{cop:separated}
when \eqref{cop:margin} holds. In the other case in mixed
characteristic use Proposition~\ref{cop:remainder} and
Theorem~\ref{disp:main} below, whose proof uses only the
Fourier calculation of \S\ref{fourier:sec} and character
tests. This proves \eqref{cop:displacement}. The equality
descends since both sides scale by the tame ramification index.
Equal characteristic is covered directly by
Proposition~\ref{cop:small}. The second assertion now follows
from Theorems~\ref{count:main} and~\ref{wit:tree}.
\end{proof}

\section{A change of uniformizer in equal characteristic}\label{disp:sec}

Let $F=k((t))$ and let $U$ be totally wild of degree $r>1$,
a power of $p$, with $N=\Sw_F U$ prime to $p$. We take $p\ge11$.
Use the characters of \S\ref{fourier:sec}, with $\psi_0$ obtained
from a nontrivial character of $\mathbb F_p$ by trace. Write
$U^\sigma$ for the representation obtained by expressing $U$
in the new parameter
\[
                t'=f(t)=t(1+\alpha t^c+\cdots),\qquad
                \alpha\in k^\times,\quad 0<c<N/r,
\]
and then renaming $t'$ as $t$. Thus on an inducing field one
keeps the character and replaces the series defining the
base parameter by its composite with $f$. The inverse convention
replaces $\alpha$ by $-\alpha$ in the assertion below.

\begin{theorem}[The conductor of the conjugate pair]\label{disp:main}
One has
\[
                   S_F(U,U^\sigma)=r(N-c).
\]
For a tame character $\nu$ of $F^\times$ one has in addition
\begin{equation}\label{disp:Delta}
 \frac{\Delta_F(U\nu\otimes(U^\sigma)^\vee)}
      {\Delta_F(U\otimes(U^\sigma)^\vee)}
  =\nu(-N\alpha t^c)^{-r}
                \left(\frac{\Delta_F(U\nu)}{\Delta_F(U)}\right)^r .
\end{equation}
There is no condition on the order of the automorphism or
on the residue of $c$ modulo $p$.
\end{theorem}

We prove the assertion by testing the transformed representation
on a field splitting its inducing field. The tests have a single
Swan conductor, one less than the Swan conductor of each
transformed line on that field. Their inverse transforms are
computed by the rank-one local formula. In particular we will
not need a correspondence with representations of a general
linear group for the change of uniformizer.

\subsection{Characters and the two Fourier directions}

\begin{definition}[Ordinary coefficients]
Write $U_L^j=1+\mathfrak p_L^j$ for $j>0$. For a Laurent
series field $L$ put
\[
 [\omega]_L=\psi_0(\Res_L\omega),\qquad
 \operatorname{AS}_L(a)(u)=[a\,d\log u]_L .
\]
Use the residue trace in this notation over an extended field
of constants. When $\omega$ gives a conductor-one additive
character, an ordinary coefficient $a$ of a character $\chi$
of Swan conductor $l>0$ means
\[
 v_L(a)=-l,\qquad \chi(1+x)=[ax\omega]_L
                                      \quad(v_L(x)>l/2).
\]
\end{definition}

\begin{lemma}[Existence and tame extension]
Ordinary coefficients exist. Tame norm pullback preserves
the coefficient for the pulled back differential.
\end{lemma}
\begin{proof}
Existence follows by additivity on this subgroup modulo $U_L^{l+1}$
and residue duality. Two choices differ by an element of
valuation at least $-\lfloor l/2\rfloor$. Under a tame extension
of ramification index $e$ a norm pullback has the same coefficient
for the pulled back differential and Swan conductor $el$.
Indeed above $el/2$ only the trace term of the norm increment
contributes, and residue trace is onto on the last grade.
\end{proof}

\begin{lemma}[The ratio for two characters]
For characters $\lambda,\chi$ of Swan conductors $m>l>0$
and coefficients $d,a$ one has
\begin{equation}\label{disp:line}
 \frac{\Delta_L(\lambda\chi,\omega)}{\Delta_L(\lambda,\omega)}
  =\lambda(1+a/d)^{-1}\chi(d+a)^{-1}[a\omega]_L .
\end{equation}
\end{lemma}
\begin{proof}
To verify the formula, take the Tate sum over units modulo
$U_L^{m+1}$ with argument $d$ times a unit. Summation on
$U_L^{\lfloor m/2\rfloor+1}$ leaves just the units congruent
to one modulo $\mathfrak p_L^{\lceil m/2\rceil}$, by the
strict character rule. For the product take $d+a$ in place
of $d$. After removing the factors at these two arguments,
the terms agree since the remaining increments have valuation
strictly greater than $l/2$. The normalizing factors are
identical. The same proof with a tame $\chi$ gives
$\chi(d)^{-1}$.
\end{proof}

Let $J=k((z))$. In the next lemma the same field of Laurent
series $B$ occurs over $F$ and over $J$. We denote it by $T$
when using its $F$-structure. The two parameters are related
by $t=za$. Use the normalized Fourier transform $W$ of
\S\ref{fourier:sec}.

\begin{lemma}[Coefficients for the inverse transform]\label{disp:lower}
Suppose $b=Q+l$, $Q,l>0$, $p\nmid bQ$.
\begin{enumerate}
\item Given a totally tamely ramified $T/F$ of degree $Q$
and a character $\xi$ of $T^\times$ of Swan conductor $l$,
one can choose an ordinary coefficient $a$ against $d\log t$
such that $z=t/a$ gives a totally tamely ramified $B/J$ of
degree $b$ and
\[
 W(\Ind_{T/F}\xi)=\Ind_{B/J}\chi,\qquad
         \chi=\xi\,\operatorname{AS}_B(a)\quad\text{on }U_B^1 .
\]
The character $\chi$ has ordinary coefficient $a$ against
$d\log z$.
\item Conversely, given $B/J$ as above and any $\chi$ of
Swan conductor $l$, there is an ordinary coefficient $a$ for
$d\log z$ such that $t=za$ gives $T/F$ of degree $Q$ and
the same identities hold, with $a$ an ordinary coefficient
of $\xi$ for $d\log t$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the Legendre formula of \cite[Proposition~9.2]{UedaLFT}
with its Weil action, or \cite[Theorems~3.7 and 3.9(iv)]{DispAS}
in the numbering of the arXiv version.
Write $u$ for a uniformizer of the given
tame field, chosen so that the given parameter is a constant
times $u^Q$ or $u^b$, respectively. Separate the tame and
constant factors of the character. For its wild part take
a reduced polar Witt representative $(w_0,\ldots,w_j)$.
One obtains it successively modulo Frobenius minus one, removing
positive terms and polar terms of exponent divisible by $p$
in each coordinate. Constant terms can be put into the unramified
factor. Write
\[
        D=\sum_{i=0}^j w_i^{p^{j-i}-1}\,dw_i .
\]
The largest weighted pole $l_0=\max_i\{-p^{j-i}v(w_i)\}$
is attained just once among the nonzero coordinates, by the
prime-to-$p$ polar exponents. Hence $D$ has order $-l_0$
in the basis $d\log u$.

In the sign convention of the positive kernel the character on
$1+x$, $v(x)>l_0/2$, is $[-xD]_B$. Indeed the last ghost
component in the Schmid--Witt formula
\cite[\S3, in particular Proposition~3.5]{DispThomas} is
$\sum p^i\widetilde w_i^{p^{j-i}}$ for coefficient lifts to the
unramified integers. Pair it by residue with $d\log(1+\widetilde
x)$. Terms beyond $d\widetilde x$ have zero residue by the
valuation bound. Integration by parts gives the common factor
$p^j$ times the negative lifted differential paired with
$\widetilde x$. Reduction after canceling $p^j$ gives the stated
formula. More explicitly, the residue pairing for geometric
reciprocity has a minus sign, and the action on functions on
the Witt torsor contributes a second minus sign
\cite[proof of Lemma~12.5]{UedaLFT}. Thus in length one
the character attached to $w$ before integration by parts
is $[w\,d\log(\cdot)]_B$. In particular $l_0=l$ by the
nonzero last coefficient. This argument retains the Witt
differential when $p\mid l$.

In the first case put $a=-D/d\log t$, and take the two functions
$t,1/z=a/t$ in the Legendre triple. In the second put
$a=-D/d\log z$, and take $1/z,-t=-za$ for the inverse transform.
In both cases the sum of $D$ and the second function times the
differential of the first is zero. Both logarithmic derivatives
have order zero in the basis $d\log u$, by $p\nmid bQ$.
Thus the three conditions of \cite[\S2.13]{DispAS} hold, the
last being $0<(p-2)l$. The functions define finite generically
\'etale maps on the henselized traits, using the polar
polynomials above, and then we pass to completions. In the
inverse direction the induced slope at infinity is $l/b<1$.
Here the target affine coordinate is $-t$, so pulling back
along the sign change gives the negative kernel of
\eqref{fourier:inverse}. The two Artin--Schreier terms are
the products of the two functions, respectively $a$ and $-a$.
The quadratic character of the derivative ratio and the
constant Gauss line are tame. We include them in the actual
inducing characters. The half
twists are constant and the two normalized transforms are
inverse by \eqref{fourier:inverse}. Finally integration by
parts on the strict half gives the other coefficient in each
case from $a\,d\log t-da=a\,d\log z$.
\end{proof}

\subsection{The untwisted coefficient field}

\begin{lemma}[The inducing field of the transform]
The transform $W(U)$ is induced by a character of Swan conductor
$N$ on a totally tamely ramified extension $E/J$ of degree $r+N$.
One can choose $t$ of valuation $r$ so that $[E:F]=r$ and
the strict character rule holds over $F=k((t))$.
\end{lemma}
\begin{proof}
Put $R=r+N$. By the argument of \S\ref{count:low},
\[
       S=W(U)=\Ind_{E/J}\lambda,\qquad
       E=k((y)),\quad z=a_0 y^R,\quad \Sw_E\lambda=N .
\]
Indeed $W(U)$ is irreducible on inertia by Fourier equivalence
over the extensions of constants, and has prime-to-$p$ rank
$R$. Its wild types are lines and its tame orbit has length
$R$. Choose an ordinary coefficient $\beta$ of $\lambda$ for
$d\log z$ and put
\begin{equation}\label{disp:data}
             t=z\beta,\qquad
 \eta=\lambda\,\operatorname{AS}_E(-\beta)\quad\text{on }U_E^1.
\end{equation}
This makes $E$ a field of degree $r$ over $F$, possibly
inseparable. Since $v_E(\beta)=-N$, $\beta$ generates it.
We have
\begin{equation}\label{disp:rule}
       \eta(1+x)=[\beta x\,d\log t]_E\qquad(v_E(x)>N/2)
\end{equation}
by integration by parts. This equation makes sense also when
$d\log t=0$ in $E$.
\end{proof}

\begin{lemma}[The two norm polynomials]
In any Laurent series field $H$ with two parameters of positive
valuations $v_H(t)=d$, $v_H(z)=d+n$, $n>0$, write $M=t/z$.
Denote by $P(T,Y)$ and $P_*(Z,Y)$ the norm polynomials of
$Y-M$ over $k((t))$ and $k((z))$, with base variables $T,Z$.
Then
\begin{equation}\label{disp:pol}
 P_*(Z,Y)=Y^nP(ZY,Y)\frac{v(ZY,Z)}{v(ZY,0)}
                    \qquad(v(T,Z)\in k[[T,Z]]^\times).
\end{equation}
\end{lemma}
\begin{proof}
The norm polynomials of $T-t$ over $k[[Z]]$ and $Z-z$
over $k[[T]]$ generate the same ideal in $k[[T,Z]]$. Both
are generators of the zeroth Fitting ideal of $\mathcal O_H$.
For the first presentation use a basis over $k[[Z]]$, with
relations given by $T$ times the identity minus multiplication
by $t$. This presents the module since that multiplication
is topologically nilpotent, so successive substitution of the
matrix in any series converges. The other presentation follows
by interchanging the variables. Denote the quotient of the
two determinants by $v(T,Z)$. The first determinant at $Z=0$
is $T^{d+n}$. The second divided by its value at $Z=0$ is
the norm of $1-ZM/T$. Substituting $T=ZY$ gives
\eqref{disp:pol}. In particular the extra factor is one
modulo $(Z)$ when both $Z$ and $ZY$ have positive valuation.
This proof uses the full degrees in the norms.
\end{proof}

\begin{definition}[The two norm arguments]
For $Q,l,b$ as in Lemma~\ref{disp:lower} assume
\[
          l/Q<N/r,\qquad Q\text{ odd},\qquad R\mid b.
\]
Enlarge the constants so that $E/J$ is split by
$B=k((u))$, $z=u^b$. It suffices to adjoin the $R$-th roots
of unity and an $R$-th root of $a_0$. We allow any isomorphic
copy of $B/J$. Write $V=\Ind_{T/F}\xi$, and use the field $B$
and character $\chi$ of Lemma~\ref{disp:lower} in either
direction. Set
\[
 G=\Nr_{E\otimes_F T/T}(a-\beta),\qquad
 H=\Nr_{E\otimes_F T/E}(1-a/\beta).
\]
The second argument is principal by the strict inequality of
slopes. Norms of finite free algebras here and below mean
determinants of multiplication. With the same notation define
$G_*,H_*$ using $E\otimes_J B$ in place of $E\otimes_F T$.
The common parameter in this last tensor product is $z$,
so its two occurrences of $t$ need not agree.
\end{definition}

\begin{lemma}[Variation of the transformed factor]\label{disp:probe}
There exists a nonzero constant $C$ depending on $U$, its
data, $B/J$ and the degrees and conductors, independent of
the lower character and its inducing field over $F$, such that
\begin{equation}\label{disp:ratio}
        \Delta_F(V\otimes U^\vee)=C\,\xi(G)^{-1}\eta(H).
\end{equation}
After $B/J$ has been fixed by the transform, the right hand
side may be evaluated with any ordinary coefficient of $\xi$
against $d\log t$.
\end{lemma}
\begin{proof}
Write $W=W(V)=\Ind_{B/J}\chi$ and $\Pi_B=\Ind_{B/J}1$.
In the computation use $\doteq$ for equality up to a constant
of the indicated kind. From \eqref{fourier:central} and
\eqref{fourier:single} we have
\[
 \Delta_F(V\otimes U^\vee)
   \doteq \det V(t)^N\det W(z)^{-N}
     \frac{\Delta_J(W\otimes S^\vee)}
          {\Delta_J(\Pi_B\otimes S^\vee)} .
\]
The two original slopes are different and the denominator
on the right is independent of the lower character. By
induction in dimension zero the quotient is that over $B$ of
$\chi S_B^\vee$ and $S_B^\vee$. The latter is the sum of
the inverses of the $R$ conjugates of $\lambda$ pulled back
by norm. Apply \eqref{disp:line} to each of them. Their
coefficients are the negatives of the corresponding images of
$\beta$, and $l/b<N/R$. The result for the quotient is
\[
             \chi(G_*)^{-1}\lambda(H_*)[Ra\,d\log z]_B .
\]
The determinant of an induction is the determinant of the
permutation representation times the restriction of the
inducing character to base scalars. Thus $\det W(z)\doteq
\chi(z)$ and $\det V(t)\doteq\xi(t)$. For the second assertion
the permutation determinant is unramified and its value on a
prime depends only on $Q$ and the residue field. Indeed label
the embeddings by the $Q$-th roots of unity. Inertia acts by
rotations of odd order and Frobenius by a fixed power map
followed by a rotation.

The unit $z^N G_*$ has fixed residue, that of
$z^N\Nr_{E/J}(-\beta)$. On residue units
$\chi/\xi$ is fixed by \eqref{fourier:residue} and the same
two permutation determinants. Hence we may use
$\xi\,\operatorname{AS}_B(a)$ at $z^N G_*$ up to the allowed
constant. Inserting also $\lambda=\eta\,\operatorname{AS}_E(\beta)$
at $H_*$, the total additive phase is trivial. In fact on each
component use
\[
       a\,d\log(a-\beta)-\beta\,d\log(1-a/\beta)=da .
\]
The sum of residues of these exact differentials is zero and
the remaining term is $(R-N)a\,d\log z=0$. This uses the
residue trace formula on the tame components.

Apply \eqref{disp:pol} first to $E$ evaluated in $B$ at $Y=a$,
and then to $B$ evaluated in $E$ at $Y=\beta$. This gives
\[
          z^N G_*\equiv t^N G\pmod{U_B^b},\qquad
                H_*\equiv H\pmod{U_E^R}
\]
in multiplicative notation. For the second relation divide
the two norm polynomials by $\beta^b$ and $\beta^Q$,
respectively. Both precisions exceed the character conductors.
The factor $\xi(t)^N$ now cancels, proving \eqref{disp:ratio}.

Finally replace $a$ by $a+\delta$ with
$v_T(\delta)\ge-\lfloor l/2\rfloor$. The tensor over $F$
is a field, since the ramification indices $Q$ and $r$ are
coprime and their least common multiple is the full degree.
With the valuation of $F$ on this field put
\[
              x=\delta/(a-\beta),\qquad
              v_F(x)\ge N/r-\lfloor l/2\rfloor/Q>N/(2r).
\]
The relative changes in the two norms are the norms of $1+x$.
All terms beyond the trace have valuation $>N/r>l/Q$.
Applying the strict rules for $\xi$ and \eqref{disp:rule}
therefore gives the residue of $(\beta-a)x\,d\log t$ on
the compositum, which is zero since $(\beta-a)x=-\delta$
and the degree over $T$ is $r=0$ in $k$. The residue trace
formula used here holds in the separable case. For an
inseparable extension over $T$ the field trace is zero and
the pullback of $d\log t$ is zero as well, by factoring
through the purely inseparable last step. This proves the
independence.
\end{proof}

\subsection{Separation after the transform}

The following elementary test distinguishes all the lines at
once. It applies with $z=y^R$, after a change by a constant in
the choice of $y$.

\begin{lemma}[Separation after transformation]\label{disp:separate}
Let $\lambda_i,\lambda'_i$ ($1\le i\le R$) be two lists of
characters of $E=k((y))$ of Swan conductor $N$. Suppose that
within each list their leading coefficients are pairwise
different. Let $e>2R$ be even and prime to $p$ and put
$B=k((u))$, $y=u^e$, $L=eN$. Use a common conductor-one
differential on $E$ pulled back to $B$. A subscript $B$
on a character denotes norm pullback. Suppose
\begin{equation}\label{disp:constant}
    \prod_{i=1}^R
       \frac{\Delta_B(\chi\lambda_{i,B}^{-1})}
            {\Delta_B(\chi(\lambda'_{i,B})^{-1})}
\end{equation}
is independent of $\chi$ of Swan conductor $L-1$. Then the
lists agree on principal units after a permutation.
\end{lemma}
\begin{proof}
Take ordinary coefficients $\beta_i,\beta'_i$ on $E$.
Given any $a$ of valuation $1-L$ on $B$, take all extensions
of its strict rule for $\chi$. Such extensions exist since
this rule is a character of $U_B^{L/2}$ trivial on $U_B^L$.
By \eqref{disp:line} their variation in \eqref{disp:constant}
gives
\[
         \frac{\prod_i(a-\beta_i)}{\prod_i(a-\beta'_i)}
                                      \in U_B^{L/2}.
\]
Indeed the variations range over all characters trivial on
$U_B^{L/2}$. Put $A=y^N a$, $b_i=y^N\beta_i$ and
$b'_i=y^N\beta'_i$. The difference of the two monic polynomials
with roots $b_i$ and $b'_i$, evaluated at $A$, has valuation
at least $L/2$. Its terms of indices $0,\ldots,R-1$ have
distinct valuations modulo $e$ when nonzero, since $v_B(A)=1$.
Thus each coefficient has $E$-valuation at least
$\lceil N/2\rceil$. Here when $N$ is odd we use $R<e/2$.
The reductions have simple roots. After matching these roots,
evaluation at $b_i$ gives
$v_E(b_i-b'_i)\ge\lceil N/2\rceil$. We may therefore take the
same ordinary coefficients on the two lists.

Write $\rho_i=\lambda_i/\lambda'_i$ and $d_i=b_i^{-1}$.
Again by \eqref{disp:line} the product
\[
          \prod_i\rho_i\big(\Nr_{B/E}(1-A d_i)\big)
\]
is constant for $v_B(A)=1$. Suppose $m=\max_i\Sw_E\rho_i>0$.
For each $j=1,\ldots,R$ compare $A=u$ with
$A=u+xu^{em-j+1}$, $x\in k$. The quotient of the two unit
arguments before norm is
\[
              1-\frac{x u^{em-j+1}d_i}{1-u d_i}.
\]
Products with two increments have valuation greater than $em$
since $e>2R$. In the linear trace only powers divisible by
$e$ survive, and the first one is $em$. Thus the norm is
$1-e x\bar d_i^{\,j}y^m$ modulo $U_E^{m+1}$. Writing the
last grade of each character as $s\mapsto\psi_0(h_i s)$,
we obtain
\[
               \sum_i h_i\bar d_i^{\,j}=0
                         \qquad(1\le j\le R)
\]
by variation of $x$. The Vandermonde determinant is nonzero
since the $\bar d_i$ are nonzero and distinct. This contradicts
the choice of $m$.
\end{proof}

We give the consequence for representations over $F$.

\begin{corollary}[Separation before transformation]
Choose the integer $e$ of Lemma~\ref{disp:separate} and take
\begin{equation}\label{disp:choice}
                 b=eR,\qquad l=eN-1,\qquad Q=er+1 .
\end{equation}
Then $p\nmid bQ$, $Q$ is odd and $l/Q<N/r$. For each $\chi$
of Swan conductor $l$ on $B$, use the inverse transform of
$\Ind_{B/J}\chi$ for $V$. If $X_1,X_2$ are positive of
degree $r$, Swan conductor $N$, of sole slope $N/r$, with
transforms induced from lines as above, the condition
\begin{equation}\label{disp:criterion}
           \Delta_F(V\otimes X_1^\vee)/
           \Delta_F(V\otimes X_2^\vee)
                    \quad\text{independent of }\chi
\end{equation}
implies that their transforms agree on wild inertia.
\end{corollary}
\begin{proof}
Enlarge the constants initially to split both inducing
fields by $B$, and impose \eqref{disp:criterion} there.
The $R$ leading coefficients in either orbit are distinct since
$(N,R)=1$. Use \eqref{fourier:central} for the two pairs.
The factors involving $\Delta_F(V)$ cancel and all remaining
individual factors are independent of $\chi$. The two
induction constants from $B$ cancel since the degrees are
equal. Thus \eqref{disp:constant} holds and
Lemma~\ref{disp:separate} applies. All these statements concern
the original wild inertia group, which is unchanged by the
extension of constants.
\end{proof}

\subsection{The change of the two parameters}

Keep the field $E$ of \eqref{disp:data} and on it put
\begin{equation}\label{disp:change}
\begin{aligned}
 h&=t f'(t)/f(t), & t'&=f(t),& \beta'&=\beta/h,\\
 z'&=z f'(t),& y'&=y f'(t)^{1/R},&
 \lambda'&=\eta\,\operatorname{AS}_E(\beta')\quad\text{on }U_E^1 .
\end{aligned}
\end{equation}
Take the root with constant term one. Then $z'=a_0(y')^R$
and $t'=z'\beta'$. By \eqref{disp:rule} and
$\beta'\,d\log t'=\beta\,d\log t$, integration by parts gives
$\beta'$ as ordinary coefficient for $\lambda'$ relative to
$d\log z'$. In particular $\Sw_E\lambda'=N$. Extend this
character arbitrarily on a prime and residue units.

\begin{proposition}[Identification on wild inertia]\label{disp:identify}
In the coordinates $t',z'$ the transform of $U$ agrees on
wild inertia with $\Ind_{E/k((z'))}\lambda'$. Also in the
original coordinates $W(U\nu)$ agrees on wild inertia with
$W(U)$ for any tame character $\nu$.
\end{proposition}
\begin{proof}
For the first assertion put $X_1=U$ in the new coordinates
and take $X_2$ to be the inverse transform of the proposed
induction. Its conjugate lines have distinct leading
coefficients, so the induction is irreducible on inertia.
Consequently the inverse has sole slope $N/r$, degree $r$
and Swan conductor $N$, by the rank formulas. Prepare constants
as in \eqref{disp:criterion}. Take the tests of
\eqref{disp:choice} on the $z'$ side. By
Lemma~\ref{disp:lower}(ii) the inverse test is
$V=\Ind_{T/F}\xi$ where $t'=z'a'$ in the field of the
test, with $a'$ an ordinary coefficient of $\xi$.
Use the same field and character in the old coordinates, so
$t=f^{-1}(t')$ on $T$. The element $a=h a'$ is an ordinary
coefficient relative to $d\log t$.

Apply Lemma~\ref{disp:lower}(i) in the old coordinates to
this $V$. Its coefficient $a_1$ satisfies $a_1/a\in U_T^1$.
The old transformed parameter $t/a_1$ therefore differs from
$t'/a'$ by a principal unit. The old transformed field over
$J$ is isomorphic to the fixed $B/J$ of degree $b$, by taking
a principal $b$-th root. We may now use
Lemma~\ref{disp:probe} with $a$ for $U$ in the old coordinates
and with $a'$ for $X_2$ in the new ones. In $E\otimes_F T$
the factor $h$ is a base scalar. Thus
\[
                G'=h^{-r}G,\qquad H'=H
\]
and the principal character $\eta$ is unchanged. The ratio
of the new expression to the old one is therefore $\xi(h)^r$
times a constant independent of $\chi$. On changing the
additive character from $d\log t$ to $d\log t'$ the central
factor for $V\otimes U^\vee$ acquires
\[
               \det V(h)^r\det U(h)^{-Q}
                   =\xi(h)^r\det U(h)^{-Q}.
\]
Here $h$ is principal. These calculations prove
\eqref{disp:criterion} for $X_1,X_2$.

For the second assertion take the same tests in the original
coordinates. In comparing $U\nu$ with $U$, replace $V$ by
$V\nu^{-1}$ on the $U$ side. This replaces $\xi$ by
$\xi(\nu^{-1}\circ\Nr_{T/F})$ without changing
its ordinary coefficient. As before the transformed field
remains isomorphic to $B/J$. In \eqref{disp:ratio} the change
is the factor $\nu(\Nr_{T/F}G)$. It is constant,
since $G/\Nr_{E/F}(-\beta)$ is principal on $T$
by the strict inequality of slopes. This proves the second
assertion by the same criterion.
\end{proof}

\subsection{The aligned quotient}

\begin{proof}[Proof of Theorem~\ref{disp:main}]
Write $\beta\sim B_0y^{-N}$ and $t\sim T_0y^r$, with $\sim$
denoting equality modulo principal units. Identify the new
field with the old by matching $y'$ with $y$. Put
$i=N-rc>0$. In the common abstract field used for
\eqref{disp:change}, modulo terms of relative order $>rc$,
\[
       \frac{\beta'}{\beta}=1-c\alpha T_0^c y^{rc},\qquad
       \frac{y'}y=1+\frac{c+1}{R}\alpha T_0^c y^{rc}.
\]
The first coefficient can vanish, as can the second one.
Compare $\lambda'$ on $1+x(y')^i$ with $\lambda$ on $1+xy^i$
for $x\in k$. The two arguments differ by a factor in $U_E^N$,
where $\eta$ is trivial by \eqref{disp:rule} since the constant
term of $d\log t/d\log y$ is $r=0$ in $k$. The difference of
the Artin--Schreier residues is
\[
          i x\alpha T_0^c B_0
             \left(-c+\frac{N(c+1)}R\right)
                       = i x\alpha T_0^c B_0 .
\]
Indeed the first change multiplies the old logarithmic
derivative at grade $i$, and the unit argument changes first
at grade $i+rc=N$, giving the factor $N$ in the second term.
Higher units give zero by the same valuation bound. Since
$i=N=R$ in $k$ and $p\nmid N$, the quotient of the old line
by the new one has Swan conductor $i$ and leading coefficient
$-\alpha t^c\beta$ against $d\log z$.

At the other embeddings the quotients have Swan conductor $N$
and leading coefficients $(1-\zeta^{-N})\beta$ for
$\zeta^R=1$, $\zeta\ne1$. By
Proposition~\ref{disp:identify} these computations give the
actual wild characters. On splitting the roots of unity by a
constant extension and restricting to $E$, we obtain $R$
copies of these conductor lists. Dividing by the tame
ramification index $R$ and using \eqref{fourier:S} gives
\[
          S_F(U,U^\sigma)=i+(R-1)N-N^2=r(N-c).
\]

We retain the original field of constants for the central
values. By Proposition~\ref{disp:identify} we can write
\[
                     W(U\nu)=\Ind_{E/J}(\lambda\tau)
\]
for a tame character $\tau$ of $E^\times$. Indeed the wild
types are distinct of multiplicity one, with stabilizer
$W_E$ at the selected type. Take its actual isotypic line.
The same reasoning permits the use of an actual extension
of $\lambda'$ for $W(U^\sigma)$. By
Proposition~\ref{fourier:individual}, induction in dimension
zero and the tame case of \eqref{disp:line},
\[
                  D:=\Delta_F(U\nu)/\Delta_F(U)
                     =\tau(\beta)^{-1}.
\]
By \eqref{fourier:residue} and \eqref{fourier:single},
respectively,
\[
          \tau|_{k^\times}=\nu^r|_{k^\times},\qquad
          \tau(z)=\nu(t)^rD,\qquad \tau(t)=\nu(t)^r
                       \quad(t=z\beta\text{ in }E).
\]

All the quotient lines just calculated are positive, so
\eqref{fourier:central} applies. By the projection formula
write the transformed tensor as the induction from $E$ of
$\lambda\otimes W(U^\sigma)^\vee|_{W_E}$. The change by
$\tau$ on this representation gives the inverse evaluation
of $\tau$ on the product of the leading coefficients,
\[
             -\alpha t^c\beta
              \prod_{\zeta^R=1,\,\zeta\ne1}\big((1-\zeta^{-N})\beta\big)
                         =-R\alpha t^c\beta^R .
\]
In fact a Frobenius orbit of roots gives one unramified
induction over $E$, by the factorization of $Y^R-y^R$.
For each orbit use \eqref{disp:line} with the norm pullback
of $\tau$. Induction in dimension zero then gives the
product over the orbit, without taking a root of a local
constant. Thus by \eqref{fourier:central} the desired quotient
over $F$ is
\[
       \tau(-R\alpha t^c\beta^R)^{-1}D^{-N}
                  =\nu(-N\alpha t^c)^{-r}D^r .
\]
This proves \eqref{disp:Delta}.
\end{proof}

In particular, suppose the tame variation of $U$ is written
$\nu(P_U)^{-1}$ with $P_U\in F^\times/U_F^1$. Formula
\eqref{disp:Delta} gives the representative
$(-N\alpha t^c P_U)^r$ for $U\otimes(U^\sigma)^\vee$. For
the first $p-1$ positive powers of $\sigma$ the initial
coefficients are $j\alpha$, $1\le j<p$. Hence
\begin{equation}\label{disp:product}
 \prod_{j=1}^{p-1}P_{U\otimes(U^{\sigma^j})^\vee}
                         =-(\alpha t^c P_U)^{r(p-1)} ,
\end{equation}
since $(p-1)!=-1$ in $k$ and $r$ is odd.

\subsection{The lower character factors over a tame field}
\label{disp:low}
We give also the exact normalization for the individual lower
tests. For this application only we use the tame determinant
formula \eqref{res:tame} and its consequences for positive
representations. The preceding proof of Theorem~\ref{disp:main}
is independent of that formula.

\begin{proposition}[Recovery of the wild restriction]\label{disp:exact}
Use \eqref{disp:data}. Let $T/F$ be totally tamely ramified
of odd degree $Q$, let $\xi$ have Swan conductor
$0<l<QN/r$ with $p\nmid Q+l$, and let $a$ be any ordinary
coefficient for $d\log t$. Then
\begin{equation}\label{disp:lowerfactor}
  \frac{\Delta_T(U_T^\vee\xi)}{\Delta_T(U_T^\vee)}
      =\xi\big(\det(a-\beta)\big)^{-1}
       \eta\left(\Nr_{E\otimes_F T/E}(1-a/\beta)\right).
\end{equation}
Here the determinant is over $T$ after scalar extension. Also
$P_U\sim \Nr_{E/F}\beta$ for the normalized
character. If two sets of data \eqref{disp:data} for $U_1,U_2$
give conjugate minimal simple characters with their ideal
chains, then $U_1,U_2$ agree on wild inertia.
\end{proposition}
\begin{proof}
We retain all permutation factors in the proof of
Lemma~\ref{disp:probe}. Write $\delta_B,\delta_T$ for the
two permutation determinants and $\Pi_T=\Ind_{T/F}1$.
We no longer require $B$ to split $E$. The calculation of
the quotient over $B$ there holds unchanged, by using
\eqref{disp:line} on each field component of $E\otimes_J B$.
Indeed the inducing constants cancel by equality of degrees,
the coefficients pull back for the trace differentials, and
multiplying the two character arguments takes exactly the two
algebra norms. The additive terms sum by residue trace with
total multiplicity $R$. The same componentwise calculation
applies to the exact differential in that proof.

Put $D_*=\Nr_{E/J}(-\beta)$. The tame determinant
formula and induction of the leading coefficient give
\[
 \frac{\Delta_J(\Pi_B\otimes S^\vee)}{\Delta_J(S^\vee)^b}
       =\delta_B(D_*)^{-1},\qquad
 \frac{\Delta_F(\Pi_T\otimes U^\vee)}{\Delta_F(U^\vee)^Q}
       =\delta_T(t)^N .
\]
The second equality uses that $\delta_T$ is unramified.
By the functional equation, \eqref{fourier:residue} and
Proposition~\ref{fourier:individual},
$\Delta_J(S^\vee)=(-1)^N\Delta_F(U^\vee)$. Thus in the
ratio with $\Pi_T$ the sign $(-1)^{bN}$ cancels that from
\eqref{fourier:single}. The factor $\delta_T(t)^N$ from
$\det V(t)^N$ cancels its denominator. The remaining
permutation factor is $\delta_B(z^N D_*)^{-1}$. On the unit
$z^N G_*$ of the same residue as $z^N D_*$, passing from
$\chi$ to $\xi\,\operatorname{AS}_B(a)$ in the inverse
evaluation contributes $\delta_B(z^N D_*)$, by
\eqref{fourier:residue}. All constants have now canceled.
Induction in dimension zero identifies the quotient with
the left hand side of \eqref{disp:lowerfactor}, proving
the formula, including the change of ordinary coefficient.

For the representative, use the character $\tau$ at the end of
the proof of Theorem~\ref{disp:main}. Its construction uses only
the tame twist assertion of Proposition~\ref{disp:identify}.
For every $x\in E^\times$,
\[
          \tau(x)^r=\nu(\Nr_{E/F}x)^r .
\]
Indeed this holds on units and on $t$ by the two determinant
identities. More precisely $x^r/t^{v_E(x)}$ is a unit whose
residue is that of $\Nr_{E/F}(x)/t^{v_E(x)}$,
since every embedding has the same leading term on a prime
of $E$. To see the latter assertion, the ratio of two images
of a prime has $r$-th power with residue one and $r$ is a
power of $p$. This argument counts inseparability degrees.
Applying $\tau$ to $x^r$ gives the displayed identity. Take
$x=\beta$ and use $\tau(\beta)=\nu(P_U)$ and injectivity of
the $r$-th power on $F^\times/U_F^1$.

We give the argument for conjugate simple characters. As
$v_E(\beta)$ is prime to $r$, the minimal character is
specified on
\[
 U_E^1 U_{\mathfrak A}^{\lfloor N/2\rfloor+1}
\]
by $\eta$ and the matrix trace rule of coefficient $\beta$
on the second group, with $\mathfrak A$ the order of the
ideal chain \cite[\S3.2]{BK}. The rules agree on the
intersection by \eqref{disp:rule} and residue trace, also
for inseparable $E/F$. They define a character since the
first group normalizes the second and centralizes $\beta$.
In the common chain write $s=N/r$ and use shifts in $F$
units. If the characters agree, the difference
$A=\beta_1-\beta_2$ of the multiplication matrices has
shift at least $-s/2$. Indeed on the strict group its trace
pairing vanishes. In a split basis of distinct shifts modulo
one, an entry of smaller shift would be detected by an
opposite entry making their product have valuation zero.

For a lower test with coefficient $a$ write
$g(Y)=\prod_\iota(1-\iota(a)/Y)$ over the $Q$ embeddings
of $T$. Thus $g(\beta_i)$ is the principal argument in
\eqref{disp:lowerfactor}. Every perturbation term has
strictly positive shift. Each insertion of $A$ in place
of $\beta_2$ gains at least $s/2$, also on expanding inverse
powers. Consequently $1+Z=g(\beta_1)g(\beta_2)^{-1}$ is in
the strict group. The common character gives
\[
 \frac{\eta_1(g(\beta_1))}{\eta_2(g(\beta_2))}
       =[\tr(\beta_2 Z)d\log t]_F .
\]
Discarding two insertions and cyclically permuting the factors
at a single insertion gives modulo $\mathfrak p_F$
\[
 \tr(\beta_2 Z)
   \equiv\tr\!\left(
      \beta_2 g'(\beta_2)g(\beta_2)^{-1} A\right)
   =\Tr_{T/F}\tr\big(a(\beta_2-a)^{-1} A\big).
\]
On the other hand $\det(a-\beta_1)/\det(a-\beta_2)$ is
$\det(1+(\beta_2-a)^{-1}A)$. The increment has shift at
least $s/2>l/(2Q)$. All terms in the determinant of degree
at least two thus have valuation $>l/Q$. The strict rule for
$\xi$ gives exactly the same phase. This proves agreement
of the right sides of \eqref{disp:lowerfactor}. The argument
continues to hold over larger constants, by norm and trace,
since the original equality on the principal units extends
to the same trace computation after base change. More
explicitly, for principal units represented by a polynomial
over the extended constants take its product over residue
conjugates. The field evaluations then give the two norms,
and the single-insertion trace for the product is the trace
of the single-insertion term since logarithmic derivatives
add.

Use now just the tests of \eqref{disp:choice}. Agreement
of these right sides in Lemma~\ref{disp:probe} gives
\eqref{disp:criterion}, since each of its two constants is
fixed on this family. The transforms therefore agree on
wild inertia, and Proposition~\ref{fourier:swan} gives the
assertion for $U_1,U_2$.
\end{proof}

In particular for the representation $U^\vee$ the ordinary
data for its lower character twists are $-\beta,\eta^{-1}$.
The extra additive factor at $ra$ is one. The formulas apply
also over unramified extensions, by Fourier base change and
norm on the characters. At level strictly above $QN/r$,
tame variation on $U_T^\vee\xi$ is the variation on $r$
copies of $\xi$, by Lemma~\ref{res:positive} at the last
break. Thus the two assertions on the summand of least
slope required in Proposition~\ref{sep:least} hold in equal
characteristic. One can take $l$ to be the largest multiple
of $p$ strictly below $QN/r$, decreasing it by $p$ if
necessary to have $Q\nmid l$ for the large primes $Q$.

\section{Tame variation of arithmetic adjoints}\label{res:sec}

Throughout this section $p\ge11$. Fix a nontrivial character
$\psi_*$ of $\mathbb F_p$. Call an additive character $\psi$
of $F$ normalized if it is trivial on $\mathfrak p_F$ and has
residue character $\psi_*\circ\Tr_{k_F/\mathbb F_p}$. Set
\[
 \mathcal B_F=F^\times/U_F^1,\qquad
 b_\psi\in\mathcal B_F,\quad \psi(b_\psi\,\cdot\,)
                       \text{ normalized}.
\]
The class $b_\psi$ exists and is unique by additive duality.
Write $x\sim y$ for equality of the classes of two nonzero
elements. In a product of classes we use the residue of a unit
and the unit interchangeably. The map $\mathcal B_F\to\mathcal B_L$
is injective for every finite extension $L/F$, by the valuation
and the injection of residue fields. Raising to a power of $p$
is injective on $\mathcal B_F$.

\subsection{Positive representations}

\begin{definition}[The argument of tame variation]
For a representation $Y$ with $Y^{P_F}=0$ let $P_{Y,\psi}$
be the element of $\mathcal B_F$ characterized by
\begin{equation}\label{res:def}
 \frac{\Delta_F(Y\nu,\psi)}{\Delta_F(Y,\psi)}
                         =\nu(P_{Y,\psi})^{-1}
                 \qquad(\nu\text{ a tame character}).
\end{equation}
We take $P_{0,\psi}=1$, and omit $\psi$ when it is normalized.
Here and below one may semisimplify Weil representations.
\end{definition}

\begin{lemma}[Tame variation]
The class $P_{Y,\psi}$ exists, is multiplicative on direct sums,
and is unchanged by tame twisting. For any tame virtual $D$ of
dimension zero,
\begin{equation}\label{res:tame}
 \Delta_F(Y\otimes D,\psi)=(\det D)(P_{Y,\psi})^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
To see existence, apply \cite[Th.~4.6 and \S\S4.7--4.8]{ResDH}
to the tensor product of $Y$ with the virtual representation
$\nu_1\nu_2-\nu_1-\nu_2+1$. Its second factor is tame of
dimension zero and determinant one. The break bound is strict
since the smallest break of a nonzero $Y$ is positive.
Thus the quotient in \eqref{res:def} is multiplicative in $\nu$.
On unramified characters it is given by the conductor formula,
and on residue characters we use finite duality. In particular
\[
 v_F(P_Y)=-\Sw_F Y,\qquad
 P_{Y,\psi(a\,\cdot\,)}=a^{-\dim Y}P_{Y,\psi}.
\]
The latter formula follows from additive covariance. These
classes multiply on direct sums and are unchanged by tame twists.
For the virtual representation assertion apply the same
determinant-one argument to $D-(\det D-1)$. This use of
\cite{ResDH} takes only the local determinant-one assertion.
Its induction steps use the character calculation, local
norm and trace estimates, Brauer induction and induction in
dimension zero as in \eqref{intro:lambda}.
\end{proof}

\begin{lemma}[Induction and tame restriction]
For a finite separable $L/F$ and positive $Z$ over $L$,
the induction is positive since $P_L=P_F\cap W_L$.
The projection formula and \eqref{intro:lambda} give
\begin{equation}\label{res:ind}
 P_{\Ind_{W_L}^{W_F}Z,\psi}=\Nr_{L/F}P_{Z,\psi_L}.
\end{equation}
For $L/F$ tame we also have
\begin{equation}\label{res:incl}
 P_{Y|_{W_L},\psi_L}=P_{Y,\psi}\quad\text{in }\mathcal B_L .
\end{equation}
\end{lemma}
\begin{proof}
In fact for a tame character $\nu$ over $L$ take
$D=\Ind_{W_L}^{W_F}(\nu-1)$ in \eqref{res:tame}. This is
tame because $P_L=P_F$ and its determinant is the restriction
of $\nu$ to $F^\times$, by transfer. The left side computes
the quotient over $L$ by induction in dimension zero. This
argument also applies when $p$ divides the residue degree.
\end{proof}

\begin{lemma}[The last unit group]
For a character $\xi$ of Swan conductor $m>0$, and a normalized
$\psi$, the class $P_\xi$ is represented by the coefficient
$B$ on the last unit group,
\begin{equation}\label{res:lastline}
 v_F(B)=-m,\qquad \xi(1+y)=\psi(By)\quad(v_F(y)\ge m).
\end{equation}
\end{lemma}
\begin{proof}
One may choose $B$ giving this rule on $v_F(y)>m/2$,
by additive duality there. The last group fixes its class.
In the Tate sum with arguments $Bu$ for units $u$, summation
on $U_F^m$ leaves only $u\equiv1\bmod\mathfrak p_F$, giving
\eqref{res:def}. For arbitrary $\psi$ the rule on that group
still gives $P_{\xi,\psi}$, with valuation $v_F(b_\psi)-m$.
\end{proof}

\begin{lemma}[The tame argument at positive depth]\label{res:positive}
Suppose that $Y_1,Y_2$ have isomorphic restrictions to
$G_F^s$ for $s>0$, with zero invariants there. Then
$P_{Y_1,\psi}=P_{Y_2,\psi}$.
\end{lemma}
\begin{proof}
After unramified twists of the irreducible summands we can
assume finite image. Apply \eqref{res:incl} to the simultaneous
tame preparation in \S\ref{wit:sec}, scaling the upper index
by the tame ramification index. We may thus assume the common
group $\Gamma$ is a totally ramified $p$-group.

We first check a restriction rule for lines. Suppose $L/K$
is cyclic of degree $p$ with break $h$, and $\xi$ over $K$
has Swan conductor $m>h$. Put $j=pm-(p-1)h$. At $v_L(y)\ge j$
one has
\[
 \Nr_{L/K}(1+y)\equiv 1+\Tr_{L/K}y
                        \pmod{\mathfrak p_K^{m+1}}.
\]
Indeed the norm term of degree $p$ has order at least $j>m$,
and the terms of degrees $2\le i<p$ are sums of traces with
order at least $\lfloor(ij+(p-1)(h+1))/p\rfloor>m$,
as in Proposition~\ref{cop:separated}. The trace ideal of
$\mathfrak p_L^j$ is $\mathfrak p_K^m$ and that of
$\mathfrak p_L^{j+1}$ is $\mathfrak p_K^{m+1}$.
Consequently the norm pullback has Swan conductor $j$,
and \eqref{res:lastline} with trace characters shows that
its representative is the image of the old one.

Now let $Y$ be an irreducible summand of break $v\ge s$.
The group $\Gamma^v$ acts on it through a nontrivial scalar
character since $[\Gamma,\Gamma^v]\subset\Gamma^{v+}$.
Take a normal subgroup $J$ containing $\Gamma^v$ acting by
scalars on $Y$, and let $M$ be its field. Then
$Y|_{W_M}=\lambda^{\oplus d}$ with $d=\dim Y$, and
\begin{equation}\label{res:scalar}
              P_{Y,\psi}=P_{\lambda,\psi_M}^{\,d}
                                    \quad\text{in }\mathcal B_M .
\end{equation}
To prove this, write $Y=\Ind_{W_K}^{W_F}\xi$ in the given
finite group as in \S\ref{cop:sec}. The scalar subgroup fixes
every inducing line, so $K\subset M$. In a tower from $K$ to
$M$ with cyclic steps of degree $p$, each step has break
strictly less than the current break of the line. Indeed the
upper group of index $\Psi_{K_i/F}(v)$ over any intermediate
$K_i$ is $\Gamma^v$ in this quotient by the subgroup theorem.
It acts nontrivially on the line, acts trivially on the next
field, and all higher groups act trivially on the line.
Thus the rule just proved takes the class of $\xi$ to that
of $\lambda$. The same applies to each conjugate inducing line,
since $J$ acts through the same scalar on all of them.
Multiplying and using \eqref{res:ind} proves \eqref{res:scalar}.

For a given $v$ the two restrictions in the lemma identify
the actions of $\Gamma^v$ on the break-$v$ parts, obtained by
taking $\Gamma^{v+}$-invariants and removing $\Gamma^v$-invariants.
Take $J$ to be the intersection of the projective kernels
of all the summands at $v$ in both representations. Lines over
$M$ with the same scalar character on $\Gamma^v$ agree on their
last unit group by reciprocity, and hence have the same
representative. Formula \eqref{res:scalar} uses the multiplicity
of each scalar character in the restriction. These multiplicities
agree, giving the same product at $v$ by injectivity. All
breaks are at least $s$, so multiplying proves the assertion.
\end{proof}

\subsection{The scalar contribution under induction}
We give the cyclic character calculation with its scalar,
since the individual last character will also be needed for
a change of characteristic. For a totally ramified separable
extension $D/F$ of degree $a$, take a uniformizer $t$ of $D$
with minimal polynomial $f$. For normalized $\psi$ one has
\begin{equation}\label{res:b}
 b_{\psi_D}\sim t^{a-1}/f'(t).
\end{equation}
Indeed interpolation at the conjugates of $t$ gives trace
one for this element. Its valuation is $-w_{D/F}$, which
normalizes the conductor by the different formula. As the
residue fields agree this proves the claim.

\begin{lemma}[A totally ramified cyclic step]\label{res:cyclic}
Suppose $D/F$ is cyclic, totally ramified of degree $p$.
Let $t$ be a uniformizer of $D$, $x=\Nr_{D/F}t$, and
\[
      \sigma t/t\equiv1+\alpha t^c
                            \pmod{\mathfrak p_D^{c+1}}
             \quad(\sigma\text{ a generator},\ \alpha\in k_F^\times).
\]
Use Teichm\"uller lifts for residue coefficients. If a character
$\chi$ of $\Gal(D/F)$ has $\chi(\sigma)=\psi_*(l)$,
$l\in\mathbb F_p^\times$, then
\begin{equation}\label{res:cyc}
 P_\chi=l\alpha^{-p}x^{-c},\qquad
 b_{\psi_D}=-(\alpha t^c)^{1-p}\quad(\psi\text{ normalized}).
\end{equation}
\end{lemma}
\begin{proof}
For $1\le i<p$ the initial of $t-\sigma^i t$ is
$-i\alpha t^{c+1}$. The second formula follows from
\eqref{res:b} since the product of the nonzero elements of
$\mathbb F_p$ is $-1$.

With these two uniformizers the norm on the unit grade $c$
is
\begin{equation}\label{res:normpoly}
                 y\longmapsto y^p-\alpha^{p-1}y .
\end{equation}
Indeed the terms in the norm of $1+[y]t^c$ of degrees
$1\le i<p$ are sums of traces of products of order at least
$ic$ in $D$. The trace ideal formula gives order at least $c$
in $F$, and at least $c+1$ for $i>1$. For a change of
argument in $U_D^{c+1}$ the norm is trivial modulo
$U_F^{c+1}$ by the same estimate. The last term gives $y^p$
and the remaining linear coefficient follows by evaluating
at $\sigma t/t$, of norm one. These calculations hold also
after unramified extension. Over $k_F$ the image is the
kernel of $z\mapsto\Tr_{k_F/\mathbb F_p}(z/\alpha^p)$ since
the kernel of \eqref{res:normpoly} has order $p$.

For the precise reciprocity convention, take the unramified
extension $F_1/F$ of degree $p$ and let $\phi$ be arithmetic
Frobenius acting trivially on $D$ in $D F_1$. Extend $\sigma$
trivially on $F_1$. Let $D_1$ be fixed by $\sigma\phi$.
It is totally ramified of degree $p$ over $F$. There is a
uniformizer $v$ of $D_1$ with
\[
                   v/t\equiv1+[y]t^c
                            \pmod{\mathfrak p_{D F_1}^{c+1}} .
\]
In fact expand $t$ in a uniformizer of $D_1$ with residue
digits in $k_{F_1}$. Through degree $c$ the digits belong
to $k_F$, since $(\sigma\phi)t-t$ has order $c+1$.
Take that truncation for $v$. Its invariance gives
$y^{q_F}-y=-\alpha$. Consequently for
$z=y^p-\alpha^{p-1}y\in k_F$ we have
$\Tr_{k_F/\mathbb F_p}(z/\alpha^p)=-1$ by telescoping.
Moreover
\[
 \Nr_{D_1/F}(v)/x=\Nr_{D F_1/F_1}(v/t)
                         \equiv1+[z]x^c\bmod\mathfrak p_F^{c+1}.
\]
By geometric reciprocity the norm of $v$ acts on $D F_1$
by $(\sigma\phi)^{-1}$, since $D F_1/D_1$ is unramified.
The element $x$ acts trivially on $D$. Thus the character
on this grade takes value $\psi_*(-l)$ at $z$, and is trivial
on the image of \eqref{res:normpoly}. This identifies it
on the whole grade and proves \eqref{res:cyc} by
\eqref{res:lastline}.
\end{proof}

\begin{definition}[The class with trivial summands]
In a finite totally ramified $p$-group quotient put
\[
 \mathcal P_\psi(Y)=b_\psi^{\dim Y^{P_F}}\,
                      P_{Y/Y^{P_F},\psi}.
\]
\end{definition}

\begin{lemma}[Induction with trivial summands]
This convention for the trivial summands makes the scaling
degree $-\dim Y$. It is multiplicative on direct sums and
satisfies
\begin{equation}\label{res:fullind}
 \mathcal P_\psi(\Ind_{W_D}^{W_F}Y)
                    =\Nr_{D/F}\mathcal P_{\psi_D}(Y)
\end{equation}
for all intermediate fields $D$.
\end{lemma}
\begin{proof}
Equation~\eqref{res:ind}
handles positive summands. For a trivial line, reduction
by a subgroup tower gives the cyclic case of degree $p$.
Normalize $\psi$ by covariance. The product over the
nontrivial quotient characters in Lemma~\ref{res:cyclic} is
\[
       -(\alpha^p x^c)^{1-p}=\Nr_{D/F}b_{\psi_D},
\]
as required. In particular for arbitrary $\psi$ the norm
of $b_{\psi_D}$ equals $b_\psi$ times the product of the
representatives of these characters for $\psi$.
\end{proof}

\subsection{Transport of the last character}

\begin{lemma}[Transfer of the alternating form]\label{res:transfer}
In Proposition~\ref{cop:remainder} identify
$\mathcal B_D$ with $\mathcal B_{D'}$ by the chosen uniformizers
and residue field. Let $Y$ be a positive representation of
$\Gal(B/D)$ in that proof. Its representative for a normalized
character agrees with the representative of its transport.
This applies simultaneously to $U$ and
$U\otimes(U^{\sigma^i})^\vee$ for $1\le i<p$.
\end{lemma}
\begin{proof}
Recall that $B/D$ is totally ramified with $p$-group $\Gamma$
and last break $x$, and $a=v_D(p)>2(1+x)$. Denote the transported
extension by $B'/D'$ and the corresponding uniformizers of
$B,B'$ by $\Pi,\Pi'$. Measure valuations in units of $D,D'$.
The identifications of the rings modulo depth $a$ match the
uniformizers, residue digits and the two base rings. The
conjugates of $\Pi,\Pi'$ agree under this identification
through errors of valuation at least $a-\delta>1+x$, with
$\delta\le(1-1/[B:D])(1+x)$ the valuation of the derivative
in the Hensel construction. This precision holds for each
group element and is preserved under sums and products of
integral elements.

For every intermediate field $E$ take the uniformizer
$u_E=\Nr_{B/E}\Pi$, and likewise after transport. All conjugates
of these elements correspond to the same precision by the
product expression for the norms. If $f_E$ is the minimal
polynomial of $u_E$ over $D$, the derivative $f'_E(u_E)$
is a product of differences of these conjugates, with valuation
at most $\delta$ by transitivity of the different. In particular
each nonzero difference has valuation at most $\delta$.
Their initial terms are thus preserved. The trace normalizers
\eqref{res:b} for $E/D$ correspond as classes. In making
these comparisons one can include all the classes in
$\mathcal B_B$ and $\mathcal B_{B'}$, identified by $\Pi,\Pi'$.
The identifications respect inclusion from $D,D'$ and the
intermediate fields, since each of the uniformizers used
has matching initial term.

Take an irreducible $Y$, let $C$ be the field of its kernel
and $H$ the last nontrivial ramification group of $C/D$.
It is central elementary abelian, and acts by faithful scalars,
so has order $p$. Put $M=C^H$. The restriction to $W_M$
is a multiple of a character $\lambda$ of $H$.
In Lemma~\ref{res:cyclic} for $C/M$ we may use
$u_C,u_M=\Nr_{C/M}u_C$. The break and the initial increment
of a chosen generator are preserved by the preceding precision
check. Its character value is the same by transport on $\Gamma$.
Thus $P_\lambda$ is preserved, as is $P_{\lambda,\psi_M}$
for the trace character from a normalized character of $D$,
by \eqref{res:b}. Apply \eqref{res:scalar} over $D$ with
the subgroup over $M$ and use injectivity. This proves the
assertion on irreducibles and hence on their sums.

Finally the semilinear transport of Proposition~\ref{cop:remainder}
identifies the conjugations, also on taking the indicated powers.
The distinct conjugates of $U$ are inequivalent on $\Gamma$,
since their induction to $\Gal(B/F)$ is irreducible. The
asserted tensors are positive since $\Gamma$ is the wild image.
\end{proof}

\subsection{The coprime formula}
We use \eqref{disp:product} of \S\ref{disp:sec} in equal
characteristic and in the case of Proposition~\ref{cop:remainder}.
This is the only input on the effect of an arbitrary change
of uniformizer in the proof below. The numerical equality
\eqref{cop:displacement} alone would determine only a valuation.

\begin{proposition}[The coprime formula]\label{res:coprime}
For a totally wild $V$ of degree $n$ with $p\nmid N=\Sw_F V$,
\begin{equation}\label{res:cop}
                          P_{\Ad V}=P_V^{n-1}.
\end{equation}
In a finite totally ramified $p$-group quotient this is
equivalent to
\begin{equation}\label{res:fullcop}
 \mathcal P_\psi(\End V)=\mathcal P_\psi(V)^{n-1} b_\psi^{\,n}
\end{equation}
at any additive scale. The latter holds also for all lines.
\end{proposition}
\begin{proof}
The line case follows from the scalar convention.
For $n>1$, both $V$ and $\Ad V$ are positive by
irreducibility on $P_F$ and Schur's lemma. The formulas
are equivalent by scaling, since $n^2=n(n-1)+n$.
As in \S\ref{wit:sec} pass to a finite totally ramified
$p$-group by tame extension after an unramified twist.
The representatives extend by inclusion for the trace character
by \eqref{res:incl}. Its residue character is the normalized
one scaled by the ramification index $e$, since the trace
on integral residues is $e$ times residue trace. The factor
$e^{1-n}$ in the ratio in \eqref{res:cop} is one in the
residue field, so we may normalize again. The Swan conductor
remains prime to $p$. This also proves descent by injectivity.

Induct on $n$. Use the notation of \S\ref{cop:sec}, in particular
the presentation of minimum different, the fields $K,D$,
the representations $\xi,U$, and the integers
\[
 r=n/p,\qquad N_D=N-r(p-1)c,\qquad m=N-w_{K/F}.
\]
Take $u$ a uniformizer of $K$, $t=\Nr_{K/D}u$, and
$\sigma,\alpha$ for $D/F$ as in Lemma~\ref{res:cyclic}.
For a normalized additive character on $D$ we claim
\begin{equation}\label{res:product}
 \prod_{i=1}^{p-1}P_{U\otimes(U^{\sigma^i})^\vee}
                    =-(\alpha t^c P_U)^{r(p-1)}.
\end{equation}
The tensors are positive by the irreducibility of the
induction and the totally ramified preparation. Reversing
the conjugation convention merely permutes the factors.

For $r=1$ the calculation of Lemma~\ref{wit:degreep}
on $U_D^{m-c}$ gives the coefficient
$\pm i(m-c)\alpha t^c P_U$ for each quotient, with a
common sign. Here $m-c=N-pc$ is prime to $p$, so taking
the product gives \eqref{res:product}. For $r>1$ one
has $p\nmid N_D$ and $0<c<N_D/r$. In equal characteristic
\eqref{res:product} follows from \eqref{disp:product}.
When \eqref{cop:margin} fails in characteristic zero,
Proposition~\ref{cop:remainder} and Lemma~\ref{res:transfer}
give the same formula, since the uniformizer and $\alpha$
correspond and $\sigma'$ has initial increment $\alpha t^c$.

For completeness in the range \eqref{cop:margin}, take
the coefficient $B$ of Proposition~\ref{cop:separated},
relative to trace from normalized $\psi$ on $F$. Set
$b=b_{\psi_D}$ and choose a representative of $b$. For
the trace from $\psi_D(b\,\cdot\,)$ the coefficient on
$K$ is $\beta=B/b$, of valuation $-N_D$, and
$\Nr_{K/D}\beta\sim P_U$. Over $E=K\,gK$ for $g$ inducing
$\sigma^i$ on $D$, the last unit calculation of that
proposition gives the coefficient $(B-gB)/b$ for the
quotient of the two norm pullbacks. Indeed the logarithm
polynomial used there agrees with its linear term on
the last grade. Since $v_K(gb/b-1)\ge rc>c$, we obtain
\[
        (B-gB)/b\sim\beta-g\beta
                   \sim N_D\beta(gu/u-1).
\]
For the last equality expand in $u$, recalling that the
displacement is $c$ in $K$-units and $p\nmid N_D$.

Let $f_0$ be the minimal polynomial of $u$ over $D$.
Its constant term is $-t$ as $r$ is odd. Thus
\[
 \prod_{g|_D=\sigma^i}(gu/u-1)
               =-(\sigma^i f_0)(u)/u^r\sim i\alpha t^c .
\]
Indeed subtract $f_0(u)=0$. Every changed coefficient
has valuation at least $c+1$ over $D$, and all but the
constant term have an additional positive power of $u$.
Moreover $t\sim u^r$ since all conjugate ratios are
principal. In the Mackey decomposition the norms from
the composita to $D$ use each ordered pair of embeddings
over $1,\sigma^i$ exactly once, by orbit and stabilizer.
For each first embedding the product over second embeddings
just computed multiplies its $(N_D\beta)^r$. Multiplying
over the $r$ first embeddings and using $N_D^r=N_D$
in the residue field gives
\[
                P_{U\otimes(U^{\sigma^i})^\vee}
                           =(N_D i\alpha t^c P_U)^r
\]
in the chosen orientation. The product over $i$ proves
\eqref{res:product}.

Return to the trace character $\psi_D$ and put
$T=P_{U,\psi_D}=P_U b^r$. By Lemma~\ref{res:cyclic}
the product for this scale is
\[
 -(\alpha t^c P_U)^{r(p-1)} b^{r^2(p-1)}
                             =T^{r(p-1)}b^{-r}.
\]
The diagonal term contributes
$\mathcal P_{\psi_D}(\End U)=T^{r-1}b^r$ by induction,
including the case of a line. The endomorphism space of
$V$ is the sum of the inductions of these $p$ terms by
Mackey. Applying \eqref{res:fullind} gives its representative
$\Nr_{D/F}(T^{pr-1})=P_V^{n-1}$. Since $\psi$ is normalized,
this is precisely \eqref{res:cop}.
\end{proof}

By valuation Proposition~\ref{res:coprime} gives \eqref{wit:C}
in every degree. In particular the numerical hypothesis in
Lemma~\ref{wit:tensor} holds over each intermediate field
in the following calculation.

\subsection{Projective multiplicities}
Work in a finite totally ramified $p$-group quotient $\Gamma$.
Let $U=R\otimes W$ be linear irreducible of dimension $n=ml$,
where $R,W$ are projective representations of dimensions
$m,l$ with opposite multipliers. Suppose $N=\Sw U$ is prime
to $p$. Both factors are projectively irreducible, and the
dimensions are powers of $p$ since $n$ is a power of $p$.

Suppose first $m,l>1$. Write $z=N/n$, $v$ for the last
break of the projective action of $U$, $c=n(z-v)$ and $H$
for the image of $\Gamma^v$ in $\operatorname{PGL}(U)$.
The group $H$ is elementary abelian. Both projective actions
of $\Gamma^v$ factor through $H$, since a scalar tensor has
scalar factors. For $h\in H$ take a lift to $\Gamma^v$,
denoted by the same letter. Conjugation by $U(g)$ multiplies
$U(h)$ by $\chi_h(g)$ for a character $\chi_h$ of $\Gamma$.

\begin{lemma}[The first self twists]\label{res:first}
The map $h\mapsto\chi_h$ identifies $H$ with the group of
self twists of $U$ trivial on $\Gamma^{c+}$. Put
$C=\{a\in H: W(a)\text{ is scalar}\}$. Then
\begin{equation}\label{res:low}
                  (\End R)^{\Gamma^{c+}}
                            \simeq\bigoplus_{a\in C}\chi_a .
\end{equation}
\end{lemma}
\begin{proof}
Recall from the proof of Lemma~\ref{wit:tensor} that $U$
is irreducible on $\Gamma^c$, that the order-$p$ self twists
have break at least $c$, and that $\chi_h$ for $h\ne1$ has
break $c$. The map is a homomorphism, injective by Schur's
lemma. Every nontrivial self twist $\mu$ trivial on
$\Gamma^{c+}$ has order $p$, since its $p$-th power is
trivial on $\Gamma^c$ and an order-$p$ power of a nontrivial
self twist of lower break is impossible. In particular
$\mu$ has break $c$.

If $\mu$ is outside the image, finite abelian duality gives
$g\in\Gamma$ killed by all the $\chi_h$ with $\mu(g)\ne1$.
For the cyclic extension cut out by $\mu$ let $V$ denote
one eigenspace of the intertwiner giving this self twist.
The element $U(g)$ carries $V$ into a different eigenspace
and commutes with $U(\Gamma^v)$. But in the calculation in
Lemma~\ref{wit:tensor} we have $e=c$, so the pair Swan
conductor of these two eigenspaces equals
$(n/p)^2(pv-(p-1)c)$. Their Hom space is trivial as a
representation above index $pv-(p-1)c$, and therefore has
zero invariants at that index by equality. The group there
is $\Gamma^v\cap\ker\mu$ by the subgroup formula. The
intertwiner $U(g)$ contradicts this vanishing.

For \eqref{res:low}, the group $\Gamma^c/\Gamma^{c+}$
acts on the left. Each weight has multiplicity at most one,
since $R|_{\Gamma^c}$ is projectively irreducible by the
irreducibility of $U$ there, and a weight vector intertwines
a character twist of $R$. The group $\Gamma$ centralizes
the grade, so each weight line is $\Gamma$-stable. Included
in $\End U$ via $\End R\otimes1$, it is a self twist line
trivial on $\Gamma^{c+}$. By the first assertion and Schur's
lemma it is the span of $U(a)$ for some $a\in H$. This
line belongs to $\End R\otimes1$ exactly for $a\in C$.
All such lines occur, proving the assertion.
\end{proof}

\begin{proposition}[The tensor identity for tame arguments]\label{res:tensor}
For $\psi$ arbitrary put $A=\mathcal P_\psi(\End R)$,
$B=\mathcal P_\psi(\End W)$ and $T=\mathcal P_\psi(U)$.
Then
\begin{equation}\label{res:tensoreq}
                        A^l/B^m=T^{m-l}.
\end{equation}
\end{proposition}
\begin{proof}
Induct on $n$. If either factor is a line the assertion is
\eqref{res:fullcop}, since the endomorphism action of the
other is the one of $U$. Otherwise use the preceding notation.
Normalize $\psi$, since $m^2l-l^2m=n(m-l)$. For $a\in H$ put
\[
 Z(a)=\prod_{i=1}^{p-1}\mathcal P_\psi(\chi_a^i),\qquad
 Z_C(h)=\prod_{a\in C}Z(ha)/Z(a).
\]
In particular $Z(1)=1$. For $V=U,R,W$ let $O_V(a)$ be the
sum of the eigenspaces of conjugation by $V(a)$ on $\End V$
with eigenvalue different from one. Each is a linear
$\Gamma$-subrepresentation since every conjugate of $V(a)$
is proportional to it. It has zero invariants at $\Gamma^v$.
Write $Q_V(a)=\mathcal P_\psi(O_V(a))$.

For $a\ne1$ one has
\begin{equation}\label{res:off}
                  Q_U(a)=\big(T^{p-1}/Z(a)\big)^{n/p}.
\end{equation}
Indeed for the cyclic field $D_a$ cut out by $\chi_a$ take
one eigenspace $V_a$ of $U(a)$. Its induction is $U$,
and its Swan conductor is $N-(n/p)(p-1)c$, prime to $p$
since $p\mid n/p$. The fixed part of conjugation is
$\Ind_{W_{D_a}}^{W_F}\End V_a$ by the permutation of the
eigenspaces. By \eqref{res:fullind} and \eqref{res:fullcop}
its representative is $T^{n/p-1}Z(a)^{n/p}$, using
$\Nr_{D_a/F}b_{\psi_{D_a}}=Z(a)$. Divide $T^{n-1}$
by this class to get \eqref{res:off}.

Interchange $R,W$ if needed to have $C\ne H$ and take
$h\notin C$. Write $\mu$ for the conjugation character on
$W(h)$, which is nontrivial by irreducibility and has order
$p$ since $W(h)^p$ is scalar. Let $D/F$ be its cyclic field.
We claim that for $R'=R|_{\ker\mu}$ and $Q=Q_W(h)$,
\begin{align}
 \Nr_{D/F}\mathcal P_{\psi_D}(\End R')&=A^p Z_C(h),
                                               \label{res:cor1}\\
 Q^{m^2}&=\big(T^{p-1}/Z_C(h)\big)^{n/p}.       \label{res:cor2}
\end{align}

For \eqref{res:cor1} induce $\End R'$ back. We obtain
the twists of $\End R$ by $\mu^i$ for $0\le i<p$.
We may replace each $\mu^i$ by $\chi_h^i$, since
$\chi_h/\mu$ is the conjugation character on $R(h)$,
hence a self twist of $R$. This replacement allows $\mu$
to have break greater than $c$. On the complement of
\eqref{res:low}, twisting by $\chi_h^i$ preserves the
representative by Lemma~\ref{res:positive} just beyond $c$.
On the low part the product of the changes is
\[
 \prod_{i=1}^{p-1}\prod_{a\in C}
    \frac{\mathcal P_\psi(\chi_a\chi_h^i)}{\mathcal P_\psi(\chi_a)}
                        =Z_C(h)
\]
by reindexing $a$ by $a^i$ for each $i$. This proves
\eqref{res:cor1} by \eqref{res:fullind}.

For \eqref{res:cor2} the following identity holds in the
character ring of $\Gamma^v$,
\begin{equation}\label{res:cosets}
          \sum_{a\in C}\big(O_U(ha)-O_U(a)\big)=m^2O_W(h).
\end{equation}
Indeed the characters of $\End U,\End W$ on $y\in H$
are $n^2[y=1]$, $l^2[y\in C]$, respectively, with brackets
denoting indicators. A nonscalar lift has trace zero since
some conjugation multiplies it by a nonidentity scalar.
Removing the cyclic averaging projector gives
\[
 \Tr(y\mid O_U(x))=
 n^2\left([y=1]-\frac1p\sum_{i=0}^{p-1}[yx^i=1]\right).
\]
In the difference on the left of \eqref{res:cosets} the
term $i=0$ cancels. Summing over $a$ gives
\[
          \frac{n^2}p\sum_{i=1}^{p-1}
                          \big([y\in C]-[yh^i\in C]\big),
\]
which is the character on the right by the same projector.
Apply Lemma~\ref{res:positive} at $v$ to the two actual sums
obtained by moving negative terms across the equality.
Formula \eqref{res:off} gives \eqref{res:cor2} since $ha\ne1$
for all $a\in C$, whereas the term at $a=1$ in the denominator
is $Q_U(1)=1$.

Finally let $W'$ be an eigenspace of $W(h)$ of dimension
$l'=l/p$. The linear representation $U'=R'\otimes W'$ of
$\ker\mu$ induces to $U$. It is irreducible and its Swan
conductor is $N-(n/p)(p-1)\Sw\mu$, prime to $p$.
The diagonal part of $\End W$ is induced from $\End W'$.
Apply the induction hypothesis to $U'$ and take norms.
By \eqref{res:fullind} and \eqref{res:cor1} this gives
\[
                  (A^p Z_C(h))^{l'}(Q/B)^m=T^{m-l'} .
\]
By \eqref{res:cor2} and injectivity of the $m$-th power
on $\mathcal B_F$,
$Q^m=(T^{p-1}/Z_C(h))^{l'}$. Substitution gives
\eqref{res:tensoreq}.
\end{proof}

\subsection{The representative for a smaller test}

\begin{theorem}[The argument for a smaller test]\label{res:adj}
Let $X,T$ be totally wild of dimensions $d,b$ with
$b\mid d/p$ and $p\nmid S_F(X,T)$. For $k=d/b$ one has
\begin{equation}\label{res:adjoint}
 P_{\Ad X}=P_{X\otimes T^\vee}^{k-1} P_{\Ad T}^{\,k}.
\end{equation}
For an additive character $\psi(a\,\cdot\,)$ with $\psi$
normalized, take all three representatives at this new scale
and multiply the right side by $a^{1-k}$.
\end{theorem}

\begin{proof}
All three representations are positive, by Schur's lemma
on $P_F$ and the distinct dimensions. The assertion on
scaling follows from
$(k-1)db+k(b^2-1)=d^2-k$. Since $p-1$ divides $k-1$,
the tame preparation of Proposition~\ref{res:coprime}
again permits normalization and descent. Work in the
resulting group $\Gamma$.

Use the notation of the proof of Proposition~\ref{wit:ad},
with $K=\Gamma^{s+}$ for $s=s(X,T)$. We recall that
the common isotype on $K$ has stabilizer $\Delta$ with
field $L$, and the two isotypic spaces have the form
$E_\tau\otimes R,E_\tau\otimes B$ with a common multiplier
on $R,B$, of dimensions $m=kl,l$ respectively.
The representation $U=R\otimes B^\vee$ over $L$ is linear
irreducible of Swan conductor prime to $p$, by the calculation
there preceding the use of Lemma~\ref{wit:tensor}.
Proposition~\ref{res:tensor} applied to $R,B^\vee$ gives
\begin{equation}\label{res:L}
 \mathcal P_{\psi_L}(\End R)=
 \mathcal P_{\psi_L}(U)^{k-1}\mathcal P_{\psi_L}(\End B)^k
\end{equation}
by cancellation of the $l$-th power. Here transpose identifies
the endomorphism actions for $B$ and $B^\vee$.

The $K$-invariants of $\End X,X\otimes T^\vee,\End T$
are the respective inductions of $\End R,U,\End B$ from
$L$. Indeed a $K$-map preserves each isotype and there
is the identity on the common irreducible factor times
a map on multiplicity spaces. Since $X|_K\simeq kT|_K$,
the three complementary representations on $K$ occur
in proportions $k^2,k,1$ and have no $K$-invariants.
Lemma~\ref{res:positive} just beyond $s$ gives the same
powers of one representative $Y$ for these complements.
The zero complement gives the value one. Using
\eqref{res:fullind} and $b_\psi=1$ we have
\[
\begin{aligned}
 P_{\Ad X} &=Y^{k^2}\Nr_{L/F}\mathcal P_{\psi_L}(\End R),\\
 P_{X\otimes T^\vee}&=Y^k\Nr_{L/F}\mathcal P_{\psi_L}(U),\\
 P_{\Ad T} &=Y\Nr_{L/F}\mathcal P_{\psi_L}(\End B).
\end{aligned}
\]
Now \eqref{res:L} gives \eqref{res:adjoint} by
$k(k-1)+k=k^2$.
\end{proof}

In particular, at a normalized additive character, applying
$\nu^{-1}$ to \eqref{res:adjoint} gives the arithmetic equality
of \eqref{diag:required} for every tame $\nu$. The scalar
line of $\End X$ accounts for the divisor $\Delta_F(\nu,\psi)$
there since $\Delta_F(\mathbf1,\psi)=1$. At another scale
the correction in Theorem~\ref{res:adj} must be retained on
both sides of the comparison.

\section{The adjoint test and return from a tame field}\label{ret:sec}

We use \S\S\ref{pair:sec} and \ref{res:sec} in both
characteristics, with $p\ge11$. First we specify the additive
scale in the test of an adjoint. We then prove the congruence
and the two exact induction identities needed for returning
from a tame preparation. These identities apply before the
existence of a comparison in the degrees under consideration.

\subsection{The split adjoint at an arbitrary scale}

Write $\psi$ for a normalized character as in \S\ref{res:sec}
and $\psi_a(x)=\psi(ax)$, $a\in F^\times$. Use $B_\pi(\xi)$
and $D_{\pi,\tau}(\xi)$ as in \S\ref{diag:sec}, indicating
the additive character by a further subscript. Here $\xi$ is
any tame character.

\begin{proposition}[The split adjoint factor]\label{ret:adj}
Let $\pi,\tau$ be totally wild of degrees $d,b$ with $b\mid d/p$.
Suppose the exponent $S$ in Theorem~\ref{pair:theorem} is
prime to $p$ and put $r=d/b$. Then
\[
 B_{\pi,\psi_a}(\xi)=D_{\pi,\tau,\psi_a}(\xi)^{r-1}
                         B_{\tau,\psi_a}(\xi)^r\,\xi(a)^{r-1}.
\]
In particular the split identity in \eqref{diag:required} holds
at $\psi$. It also holds for the trace pullback of a normalized
character under a tame extension, using the ranks and exponent
over that field.
\end{proposition}
\begin{proof}
At $a=1$ use Proposition~\ref{pair:tester} with residue
character given by the absolute trace and the fixed character
of $\mathbb F_p$. Its $D_i$ is $B_{\pi_i,\psi}$, and
Theorem~\ref{pair:theorem} gives $D_{\pi,\tau,\psi}(\xi)=
\xi(P)^{-1}$. This includes $b=1$ and the trivial class on
a line. At $\psi_a$ the changes in $B_{\pi}$,
$D_{\pi,\tau}$ and $B_{\tau}$ are the respective powers
$d^2-1,db,b^2-1$ of $\xi(a)$ by additive covariance. The
difference of exponents is
\[
             d^2-1-(r-1)db-r(b^2-1)=r-1 .
\]
The residue character of a tame trace pullback of $\psi$ has multiplier
the ramification index in $\mathbb F_p^\times$, whose
$(r-1)$-st power is one. This proves the assertion.
\end{proof}

\begin{corollary}[Tame variation of the adjoint factor]
The inverse variation of $B_{\pi,\psi}$ is represented by
$P_i$ of \S\ref{pair:adj}. Under tame extension with the
trace character its class maps by inclusion.
\end{corollary}
\begin{proof}
The powers basis extends, the last-coefficient functional
extends by scalars, and its degree is multiplied by the
ramification index in normalized extension units. For the last
assertion use the adapted reduced monics, whose valuation
classes remain distinct since the degrees are powers of $p$.
The old $C(i)$ still has last residue coefficient one and
the determinant defining the norm is unchanged. The multiplier
of the trace character has trivial $(d-1)$-st power, as above.
For arbitrary scale the representative acquires $a^{1-d^2}$
on both fields. In particular no choice of prime in a parameter
field enters its descent.
\end{proof}

\subsection{The congruence to be proved}

Use $\doteq$ for equality in $\C^\times/\mu_{p^\infty}$,
where raising to a power of $p$ is bijective. For a character
$\varphi$ of conductor one, let $\mathcal G_{F,\varphi}(P)$
denote the Gaussian $\mathcal G_{F,0}(P)$ of \S\ref{pair:sec}
formed with $\varphi$. For arbitrary $\varphi$ choose $c$
so that $\varphi(c\,\cdot\,)$ has conductor one and set
\[
       \mathcal G_{F,\varphi}(y)=
         \mathcal G_{F,\varphi(c\,\cdot\,)}(y/c).
\]
This is independent of $c$ by the residue sum and depends
only on the square class of $y$. Put $\Delta(Y)=\Delta_F(Y,\varphi)$
and $P_Y=P_{Y,\varphi}$ of \eqref{res:def} when the field and
character are clear. Over extensions we use the trace pullback
unless specified.

\begin{theorem}[Reduction to the primary part]\label{ret:primary}
Let $X,T$ be totally wild Weil representations of dimensions
$d,b$ with nonisomorphic wild restrictions. Put $Z=X\otimes T^\vee$.
For every conductor-one $\varphi$,
\begin{equation}\label{ret:primaryformula}
 \Delta(Z)\doteq
    \det X(P_Z)^{-1/d}\det T(P_Z)^{1/b}
                          \mathcal G_{F,\varphi}(P_Z)^{db}.
\end{equation}
Consequently, for a split pair in different classes with these
centers and the same argument of tame variation, the quotient
of the two central values has $p$-power order. This last
assertion is valid at every additive scale.
\end{theorem}

The assertion about the quotient follows from the formula and
Corollary~\ref{pair:residue}, since determinants evaluated on
principal units are trivial in the quotient. Under additive
scaling the two arguments are multiplied by the same power
$a^{-db}$ and the central values have the same covariance.
We give the arithmetic proof. It uses the local rules of
\S\ref{res:sec}, the first sign of Lemma~\ref{diag:sign} and
a calculation with the weights at the last disagreement.

\subsection{Lower ramification in a tensor}

\begin{lemma}[The quadratic formula for a character]
For a character $\eta$ of positive Swan conductor $m$ one
can take $y$ representing $P_\eta$ with
\begin{equation}\label{ret:line}
 \eta(1+x)=\varphi(y(x-x^2/2))
          \quad(v_F(x)\ge\lceil m/2\rceil),\qquad
 \Delta(\eta)=\eta(y)^{-1}\varphi(y)\mathcal G_{F,\varphi}(y).
\end{equation}
\end{lemma}
\begin{proof}
First use conductor one. The divided square identifies
the indicated units modulo $U_F^{m+1}$ with their additive
increments since cubic terms vanish there, and additive duality
gives $v_F(y)=-m$. In the Tate sum
\[
 q_F^{-(m+1)/2}
   \sum_{u\in\mathcal O_F^\times/U_F^{m+1}}\eta(yu)^{-1}\varphi(yu)
\]
averaging over $U_F^{\lfloor m/2\rfloor+1}$ forces
$u\in U_F^{\lceil m/2\rceil}$. The linear terms then cancel.
For odd $m$ the remaining sum is constant, and for even $m$
it gives precisely the Gaussian in \eqref{ret:line}. Scaling
proves the general case. Thus multiplying $\eta$ by a character
of $p$-power order of strictly smaller break preserves its
central value modulo $\mu_{p^\infty}$. The two linearizers
agree modulo principal units by the last group, which suffices
for the multiplicative and Gaussian terms.
\end{proof}

\begin{lemma}[Tensoring by a representation of smaller break]\label{ret:lower}
Let $V,W$ have finite image, $H=G_F^t$ with $t>0$, $V^H=0$
and $W|_H$ trivial. Then
\[
        \Delta(V\otimes W)\doteq
                   \Delta(V)^{\dim W}(\det W)(P_V)^{-1}.
\]
This applies to virtual differences in $W$.
\end{lemma}
\begin{proof}
First suppose $V$ has a single break $t$ with $H$ acting
by a nontrivial scalar character. We show that a twist by
a $p$-power order character trivial on $H$ preserves
$\Delta(V)$ in the quotient. Induct on the order of the finite
projective image $G$ of $V$. If its wild image is cyclic, the
linear wild image is abelian, since it is cyclic modulo scalars.
Each irreducible summand is then induced from a line over a
tame extension. Indeed on a wild eigenspace for its stabilizer
wild inertia acts by scalars and the remaining inertia quotient
is cyclic, so inertia acts through an abelian group. An inertia
eigencharacter has stabilizer cyclic modulo inertia, giving a
line by irreducibility. Apply \eqref{ret:line} there and use
induction in dimension zero.

Otherwise some $p$-power multiple of the trivial character of
$G$ is a sum with integral coefficients of linear characters
induced from proper subgroups. We recall a proof. For each
prime $\ell\ne p$ use subgroups which are direct products of
a cyclic $\ell'$-group and an $\ell$-group. They are proper
since a Sylow $p$-subgroup of $G$ is noncyclic. The span of
their induced linear characters is an ideal by the tensor
identity and monomiality of finite $\ell$-groups. The latter
follows by factoring out the kernel and inducing from a proper
eigencharacter stabilizer of an abelian normal subgroup generated
by the center and a noncentral element central modulo the center.
Over cyclotomic integers localized at a prime over $\ell$,
for an $\ell$-regular class represented by $g$ take $S$ a
Sylow $\ell$-subgroup of its centralizer and induce
$\sum_\chi\chi(g)^{-1}\chi$ from $\langle g\rangle\times S$,
summing over the characters of the cyclic factor. On regular
classes the result vanishes except at $g$, with value
$|C_G(g)|/|S|$ there. Divide by this unit and sum over the
regular classes. All class values are then congruent to one
since reduction retains only the regular part of an element.
Multiplication on the character ring has determinant the product
of the class values, hence a unit. The ideal is therefore the
whole ring locally. By elementary divisors and variation of
$\ell\ne p$ the claimed $p$-power multiple belongs to the
integral span.

Tensor this relation with $V$ and its twist. On a subgroup
with fixed field $D$, the restricted representation times the
inducing character has smaller projective image. The group
$H$ acts trivially on the cutting field of $G$, so it is the
upper group over $D$ at the converted index by the subgroup
theorem, and similarly above this index. In particular the
top action remains nontrivial scalar and the twisting character
is trivial there. Induction in dimension zero proves the twist
assertion to a $p$-power, which suffices.

Now let $G$ be the finite image of $W$ and $P$ its wild
subgroup. In its representation ring we may disregard
\[
     \Ind_J^G(\lambda\chi)
                     -\Ind_J^G\lambda
\]
for characters of $J$ with $\chi$ of $p$-power order. The
determinant ratio is $p$-primary by transfer, and the epsilon
ratio after tensoring with $V$ is $p$-primary by the twist
assertion over the fixed field, with the same subgroup argument.
Modulo these differences every representation is a virtual
combination of tame ones. Start with Brauer induction and in
one term remove the $p$-primary part of $\lambda$, so it kills
$Q=J\cap P$. If $Q\ne P$, let $A/Q$ be the subgroup killed
by $p$ in the center of $N_P(Q)/Q$. It is nonzero by the
normalizer property and is $J$-stable. In
$AJ/Q=(A/Q)\rtimes(J/Q)$ extend $\lambda$ trivially over $A$.
Induction from $J$ to $AJ$ is its product with the permutation
representation on $A/Q$. In the character basis, each orbit
gives induction from $AJ_\rho$, where $\rho$ is a character of
$A/Q$ extended trivially across its stabilizer $J_\rho$.
Remove this $p$-primary character after transitive induction.
Each new subgroup has larger wild intersection. Iteration
proves the assertion. The tame case now follows from
\eqref{res:tame} by subtracting $\dim W$ trivial characters.

For general $V$ treat each irreducible summand at its last
break $s\ge t$. The last positive grade is abelian. Induce
a character space of this grade from its stabilizer with field
$D$. Over $D$ the last group is scalar and nontrivial, and
the restriction of $W$ is trivial there. Apply the case just
proved and induce the dimension-zero difference. The determinant
evaluation descends by norm and \eqref{res:ind}. Multiplication
over summands completes the proof.
\end{proof}

\subsection{Gaussian normalization and scalar last action}

For a finite separable extension $D/F$ put $a=[D:F]$,
$e=e(D/F)$ and $w=v_D(\mathfrak D_{D/F})-e+1$. Let
$\delta_{D/F}$ be the determinant of its permutation
representation. For $\varphi$ of conductor one, put
$\varphi_D=\varphi\circ\Tr_{D/F}$ and
$\lambda_{D/F}=\lambda_{D/F}(\varphi)$.

\begin{lemma}[Normalization of the Gaussian]\label{ret:cal}
For every $y\in F^\times$,
\[
   \lambda_{D/F}\mathcal G_{D,\varphi_D}(y)
      =\delta_{D/F}(y)^{-1}\mathcal G_{F,\varphi}(y)^a.
\]
\end{lemma}
\begin{proof}
Replace $y$ by a square multiple of valuation $-m$ with $m$
arbitrarily large. Choose a finite character $\eta$ with the
rule \eqref{ret:line} for $y$, by extension on the finite unit
quotient. The pullback by norm has the same rule for $y$ at
$J=\lceil(em-w)/2\rceil$ in the $D$-valuation, with character
$\varphi_D$. Indeed for $v_D(x)\ge J$, the trace of $x$ has
valuation at least $\lceil(J+w)/e\rceil\ge\lceil m/2\rceil$.
The elementary norm terms of degree $i\ge2$ have valuation
at least $\lceil iJ/e\rceil$ by the conjugates. Thus the full
increment has the required depth for large $m$. Since $3J>em$,
applying the divided square to that increment gives
$\Tr_{D/F}(x-x^2/2)$ modulo degree $>m$ by
the second elementary identity. The trace character has
conductor $1-w$, so the new Swan conductor is $em-w$.

Take $m$ beyond all permutation breaks. Apply
Lemma~\ref{ret:lower} to $\eta$ and the permutation representation,
then use induction and \eqref{ret:line}. The multiplicative
and additive terms cancel by norm and trace of $y$, giving
the assertion modulo $\mu_{p^\infty}$. The permutation
determinant is quadratic or trivial, and $\lambda_{D/F}$ has
fourth power one by self-duality. Thus both sides are fourth
roots of unity and equality is exact.
\end{proof}

\begin{lemma}[A scalar last action]\label{ret:scalar}
Suppose $V$ has finite image, dimension $n$ a power of $p$,
and a single positive break $s$ with nontrivial scalar last
action. For $\varphi$ of conductor one,
\[
            \Delta(V)^n\det V(P_V)\doteq
                                \mathcal G_{F,\varphi}(P_V).
\]
\end{lemma}
\begin{proof}
In the finite projective image take a Hall $p'$-subgroup,
possible by solvability of the local Galois group. Write
$D$ for its fixed field and $a=[D:F]$, a power of $p$.
All permutation breaks are below $s$. Over $D$ write
$V_D=\eta\otimes\Theta$ with $\eta$ a $p$-primary character
and $\Theta$ tame. Indeed the $p$-Sylow of the linear image
is central scalar and the quotient has prime-to-$p$ order.
The central extension splits by averaging its cocycle, giving
the asserted factorization. The last action makes $\eta$
positive. Take its coefficient $y$ in \eqref{ret:line} for
$\varphi_D$.

For every tame character $\zeta$ of $D^\times$ of finite
order prime to $p$, \eqref{res:tame} applied over $D$ gives
\[
                \Delta_D(V_D\zeta)/\Delta_D(V_D)=\zeta(y)^{-n}.
\]
On the other hand induction in dimension zero and
Lemma~\ref{ret:lower} applied to
$\Ind_{W_D}^{W_F}(\zeta-1)$ give this ratio
congruent to $\zeta(P_V)^{-1}$ by transfer. Indeed $G_F^s$
fixes all cosets and acts through wild inertia in their
stabilizers. The two character values have order prime to
$p$, so agree. Such characters separate $D^\times/U_D^1$,
including its valuation part. Hence
\begin{equation}\label{ret:initial}
                          y^n\sim P_V\quad\text{over }D.
\end{equation}

Now apply Lemma~\ref{ret:lower} to the permutation representation.
With $\delta=\delta_{D/F}$, $\lambda=\lambda_{D/F}$, we obtain
\[
 \begin{aligned}
   \Delta(V)^a\delta(P_V)^{-1}
    &\doteq\lambda^n\Delta_D(V_D)\\
    &\doteq \det V_D(y)^{-1}
                   \big(\lambda\mathcal G_{D,\varphi_D}(P_V)\big)^n\\
    &=\det V_D(y)^{-1}\delta(P_V)^{-n}
                           \mathcal G_{F,\varphi}(P_V)^{an}.
 \end{aligned}
\]
Here the second line uses \eqref{res:tame} for the tame
factor of $V_D$, \eqref{ret:line}, and the equality of square
classes from \eqref{ret:initial}. The last line uses
Lemma~\ref{ret:cal}. The two determinant signs cancel since
$n$ is odd. Raising to $n$, use \eqref{ret:initial} and norm
restriction of $\det V$, and $n^2\equiv1\bmod4$. Cancelling
the $a$-th power in the quotient proves the lemma.
\end{proof}

\subsection{Reduction at the last disagreement}

\begin{proof}[Reduction of Theorem~\ref{ret:primary} to $p$-primary determinants]
By tame twists arrange
that both determinants have $p$-power order. Indeed on
residue characters raising to the degree is bijective, and
the prime value can be chosen independently. These irreducible
representations have finite image since a power of Frobenius
acts by a scalar. Formula \eqref{res:def} will restore exactly
the displayed determinant terms, with $P_Z$ unchanged by the
twists. We may take $d\ge b$. In fact duality and tame variation
give $P_{Z^\vee}=-P_Z$ for odd dimension. Negating the argument
inverts the Gaussian, and the normalized determinant at $-1$
is one.
\end{proof}

\begin{lemma}[The adjoint argument]
For a totally wild representation $V$ of degree $h$ one has
\begin{equation}\label{ret:square}
       \Delta(\End V)=1,\qquad
       P_{\Ad V}\ \text{is a square in }\mathcal B_F .
\end{equation}
\end{lemma}
\begin{proof}
The first assertion is Lemma~\ref{diag:sign} in odd degree.
For any quadratic character $\eta$ with field $D/F$, restriction
remains totally wild. Induce the restricted adjoint back and
use the first assertion over both fields. The induction constant
has fourth power one and $4\mid h^2-1$, giving
$\Delta((\Ad V)\eta)=1$. Thus every quadratic character kills
$P_{\Ad V}$ by \eqref{res:def}, proving the assertion, also
for a line.
\end{proof}

\begin{lemma}[Lifting the projective action]
A finite projective action of $p$-power degree on
inflation to the absolute Galois group admits a finite linear
lift.
\end{lemma}
\begin{proof}
Choosing lifts of determinant one gives a cocycle with
values in the trivial module of scalar $p$-power roots of
unity of some order $p^i$. In characteristic zero local
duality \cite[I, Cor.~2.3]{PairMilne} identifies the dual of
the map on $H^2$ induced by inclusion into the scalars of
order $p^{i+j}$ with the $p^j$-power map on the corresponding
roots of unity \emph{in the field}. For large $j$ the latter
is zero. In characteristic $p$, Artin--Schreier and additive
Galois cohomology give $H^2(F,\mathbb Z/p)=0$, and then the
same for $\mathbb Z/p^i$ by induction. A continuous trivializing
cochain with finite values factors through a finite quotient.
This proof puts no bound on the breaks of the lift.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ret:primary}, reduction to the last grade]
Let $s>0$ be the largest upper index where $X,T$ have no
common constituent on $G_F^s$, and put $K=G_F^{s+}$.
This index exists by finiteness and disjointness on wild
inertia. Choose a common irreducible $K$-constituent $\tau$.
Its stabilizer has fixed field $L$ of degree $r$ a power of
$p$ and totally ramified, since wild inertia acts transitively
on the isotypes. On the corresponding spaces write
\[
                   X_\tau=E\otimes R,\qquad T_\tau=E\otimes B .
\]
The intertwining action on the space of $\tau$ is projective.
Apply the preceding lift over $L$ to this action to obtain
$E$, with the scalar change absorbed inversely in $R,B$.
Thus all three are linear, $E|_K$ acts by $\tau$ times a
scalar character $\xi$ and both $R,B$ act on $K$ by $\xi^{-1}$.
All groups in the following calculation can be read in one
larger finite Galois quotient containing these lifts, using the
images of the indicated absolute ramification groups. A proper
wild invariant subspace of either isotypic space would, on
summing its wild translates, contradict wild irreducibility.
Thus $R,B$ are themselves totally wild. Put
\[
  e=\dim E,\quad m=\dim R,\quad l=\dim B,\quad
  a=m/l,\quad U=R\otimes B^\vee,\quad n=ml .
\]
Thus $d=rem$ and $b=rel$. The determinant of $U$ has
$p$-power order. In fact
$(\det U)^e=(\det X_\tau)^l(\det T_\tau)^{-m}$.
On $F^\times$ the permutation determinants in determinant
induction cancel as their exponents are equal. The right
side there is $(\det X)^l(\det T)^{-m}$. Now use
$[L^\times:F^\times U_L^1]=r$ and the pro-$p$ principal units.

Over $L$ the decompositions into $K$-invariants and their complements are
\[
 X_\tau\otimes T^\vee|_{W_L}=U\oplus Y,\qquad
 T_\tau\otimes T^\vee|_{W_L}=\End B\oplus Y_0 .
\]
Indeed the $\xi$-space of $E\otimes T^\vee|_{W_L}$ for $K$
is $B^\vee$ by Schur's lemma, and $\xi$ is invariant under
$W_L$ by the scalar restriction of $B$. Tensoring the same
complement by $R$ or $B$ gives $Y$ or $Y_0$. Consequently
\[
                    Y\otimes\End B\simeq Y_0\otimes U .
\]
Both second factors are trivial on $K$, while both first
factors have no invariants there. In the finite quotient $K$
is an upper group just beyond the converted index over $L$.
Lemma~\ref{ret:lower} and the determinant assertion give
$\Delta_L(Y)^{l^2}\doteq\Delta_L(Y_0)^{ml}$, hence
$\Delta_L(Y)\doteq\Delta_L(Y_0)^a$. Applying the same identity
after twisting both first factors by any finite tame character
of order prime to $p$ gives $P_Y=P_{Y_0}^a$. Indeed the
ratios have order prime to $p$, and raising to $l^2$ is
injective on $\mathcal B_L$. This includes zero complements.

Induction of the displayed decompositions gives $Z$ and
$\End T$. Comparing with $a$ copies of the latter in dimension
zero and applying \eqref{ret:square} gives
$\Delta_F(Z)\doteq\Delta_L(U)$. Put
$Q=\Ind_{W_L}^{W_F}1-1$, positive by wild
transitivity. Formula \eqref{res:ind} gives
\[
 P_Z=\Nr_{L/F}(P_U P_{Y_0}^{\,a}),\qquad
 P_{\Ad T}=P_Q\,\Nr_{L/F}(P_{\Ad B}P_{Y_0}).
\]
Here $U$ is positive since otherwise induction would give
wild invariants in $Z$. Thus $P_Z$ has the square class of
$\Nr_{L/F}(P_U)P_Q$, by \eqref{ret:square}.

For a uniformizer $\varpi$ of $L$ of minimal polynomial $f$
put $c=\varpi^{r-1}/f'(\varpi)$ and
$\varphi_L^0=\varphi_L(c\,\cdot\,)$. This has conductor one
and the residue character of $\varphi$ by the different and
$\Tr_{L/F}c=1$. For a quadratic character
$\eta$ the Tate constants of $\eta\circ\Nr_{L/F}$ at
$\varphi_L^0$ and of $\eta$ at $\varphi$ agree, by the residue
norm of odd degree and equality of the normalized valuations
under norm. Induce the difference of the pulled back character
and $1$. Dividing out the corresponding ratio over $F$ gives
$\eta(P_Q)=\eta(\Nr_{L/F}c)$. Thus, writing $P_U^0=P_Uc^{-n}$,
\begin{equation}\label{ret:reduction}
 \Delta_F(Z)\doteq\Delta_L(U,\varphi_L^0),\qquad
 P_Z\equiv\Nr_{L/F}(P_U^0)\pmod{F^{\times2}} .
\end{equation}
We used that $\det U(c)$ is $p$-primary. The two normalized
Gaussians on these arguments agree, since when the valuation
is even the uniformizer power is a square and the residue norm
preserves square classes. Also $db=(re)^2 n\equiv n\bmod4$.
\end{proof}

\subsection{The weights on the last grade}

\begin{proof}[Proof of Theorem~\ref{ret:primary}, inertia on the weights]
Let $z=\Psi_{L/F}(s)$ be the converted upper index,
$H=G_L^z=G_F^s\cap G_L$. Thus $G_L^{z+}=K$.
The action on $U$ is trivial on $K$ and $U^H=0$. Indeed an
$H$-intertwiner between the two isotypic spaces would extend
by transport to their $G_F^s$-orbit and by zero elsewhere,
contradicting the choice of $s$. In a common finite quotient
let $P$ be the wild group over $L$ and $\mathcal C$ the set
of weights of $H/K$ on $U$. This is an elementary abelian
grade, and the zero weight is absent.

For $x\in P$, the map $R(x)\otimes1$ acts on the weights by
translation. Indeed its commutator with the action of $h\in H$
is scalar because $[P,H]\subset K$ and $R|_K$ is scalar. It
is a character in $h$, trivial on $K$. The translations form
a subgroup $A$ of the dual of $H/K$. Its annihilator consists
of those $h$ with $R(h)$ scalar by irreducibility on $P$.
For such $h$ also $B(h)$ is scalar, since its commutators
with $B(x)$ are the same by the equal scalar characters on
$K$. Hence $U(h)$ is scalar there. Thus all weights lie in
one coset of $A$, and translation fills it with constant
multiplicity $t$. Write $j=|\mathcal C|$, so $jt=n$.

Inertia fixes every weight. Indeed in lower numbering the
positive grade embeds additively into the residue field of the
finite Galois extension by the leading increment on a prime.
Conjugation by inertia acts by multiplication by a power of
the tame character \cite[Ch.~IV, \S2]{SerreLF}. If an inertia
element acts by a scalar different from one, its difference
from the identity is invertible on the grade, hence on its
dual and on the quotient by the stable subgroup
$A=\mathcal C-\mathcal C$. This contradicts the fixed nonzero
coset given by $\mathcal C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ret:primary}, determinants of the weight spaces]
Let $\epsilon$ be the sign of Frobenius on the weights. For
each orbit of length $f_i$ choose one weight, with space $U_i$
over the unramified extension $L_i/L$ of degree $f_i$. Thus
$U=\bigoplus_i\Ind_{W_{L_i}}^{W_L} U_i$.
Modulo $p$-power roots $\det U_i$ is unramified and its value
on a prime is $\epsilon^{f_i}$. To prove this let $g$ fix a
weight and write $D$ for its determinant on that weight space.
The determinants at all fixed weights agree modulo $p$-power
roots. A translating $R(x)\otimes1$ between them commutes
with the action of $g$ up to a wild element acting on the
first factor, of $p$-power order preserving the target space.
For a cycle of length $h$ its determinant contribution is
$(-1)^{t(h-1)}$ times the determinant of $g^h$ on one member,
congruent to $D^h$ apart from the sign by the fixed-weight
comparison for $g^h$. Consequently
\[
          1\doteq\det U(g)\doteq
                  \operatorname{sgn}(g|\mathcal C)^t D^j.
\]
Since $j,t$ are powers of the odd prime $p$, this gives
$D\doteq\operatorname{sgn}(g|\mathcal C)$. Apply this to
inertia and the $f_i$-th power of Frobenius.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{ret:primary}]
Use $\varphi_L^0$ and its unramified trace pullbacks. Write
$P_i$ for the representative for $U_i$. These spaces have
nontrivial scalar last action and dimension $t$, so
$v_{L_i}(P_i)=-tz=-u$ is the same integer for all $i$.
By \eqref{res:ind},
\[
          P_U^0=\prod_i\Nr_{L_i/L}P_i,\qquad
                    v_L(P_U^0)=-ju .
\]
The unramified induction constant in degree $f_i$ is
$(-1)^{f_i-1}$ by decomposing the permutation representation
into unramified characters at conductor one. Their product
is $\epsilon$. Lemma~\ref{ret:scalar}, the determinant
calculation and $t^2\equiv1\bmod4$ therefore give
\[
 \Delta_L(U,\varphi_L^0)\doteq
             \epsilon^{t+ju}\prod_i\mathcal G_{L_i}(P_i)^t ,
\]
where the additive characters in the Gaussians are the stated
trace pullbacks. For odd $u$ both the sign and all Gaussians
are one. For even $u$ we have
\[
              \prod_i\mathcal G_{L_i}(P_i)
                   =\epsilon\,\mathcal G_L(P_U^0)^j.
\]
Indeed take a common prime and use the finite residue trace
pairings multiplied by the leading units of $P_i$. The
quadratic character of the trace discriminant in degree $f_i$
is $(-1)^{f_i-1}$, since the determinant of the embedding
matrix is changed by that sign under Frobenius and its square
is the discriminant. The unit determinants multiply to the
norm product. Diagonalization gives the identity since $j$
is odd. Thus in both parities the result is
$\mathcal G_L(P_U^0)^n$ in the quotient. Formula
\eqref{ret:reduction} and restoration of the tame twists
prove the theorem.
\end{proof}

\subsection{Exact return of the central value}

Let $M/F$ be finite tame, of degree $f$, with
$\varphi_M=\varphi\circ\Tr_{M/F}$ for a
conductor-one $\varphi$. For either member of the following
list use $P,\Delta$ for its argument of inverse tame variation
and central value.
\begin{enumerate}
\item $X\otimes T^\vee$ with nonisomorphic wild restrictions
as in Theorem~\ref{ret:primary}, restricted to $W_M$.
\item $\pi\times\tau^\vee$ for totally wild supercuspidals in
different classes, with the actual lifts of
Theorem~\ref{split:lift} taken before dualizing the second.
\end{enumerate}

\begin{proposition}[Return of the central value]\label{ret:base}
For either pair of ranks $d,b$ above,
\begin{equation}\label{ret:actual}
     P_M=P_F\quad\text{by inclusion},\qquad
     \lambda_{M/F}(\varphi)^{db}\Delta_M
              =\Delta_F^{\,f}\delta_{M/F}(P_F)^{-1}.
\end{equation}
Here $P_F$ in the display denotes the argument over $F$.
Both formulas hold for arbitrary additive characters and their
trace pullbacks.
\end{proposition}
\begin{proof}
On the arithmetic side use \eqref{res:incl} and
\eqref{res:tame} with the tame difference
$\Ind_{W_M}^{W_F}1-f$. The tensor identity
and \eqref{intro:lambda} give the result. On the split side
Corollary~\ref{pair:residue} gives inclusion and the exact
quotient of Gaussians after dividing by the $f$-th power.
Apply Lemma~\ref{ret:cal} and use that $db$ is odd. In
particular the $p$-primary factors in \eqref{pair:central}
have been raised to the full degree by norm and trace on
the fixed monics. There is no extraction of a root here.

Under a change to $\varphi(a\,\cdot\,)$ the arguments on
both fields are multiplied by $a^{-db}$. The central value
on the extension is changed by the $f$-th power of the
change over $F$, by norm compatibility of the determinants
and centers. The induction constant changes by
$\delta_{M/F}(a)$, which gives the same correction as the
new argument in \eqref{ret:actual}. This proves the assertion.
\end{proof}

Consequently for pairs with the prescribed centers and disjoint
classes, Proposition~\ref{ret:base} supplies \eqref{inv:base}
and Theorem~\ref{ret:primary} supplies its accompanying
$p$-power condition. This holds also with one or both degrees
one, provided the two wild characters in the latter case are
distinct. No comparison with an opponent of current degree was
used. For a common class, Theorem~\ref{res:adj} and
Proposition~\ref{ret:adj} supply \eqref{diag:required} at the
normalized character as soon as the smaller test has the same
exponent prime to $p$ on the two sides. At another scale both
right sides acquire the identical factor $\xi(a)^{r-1}$.

\needspace{11\baselineskip}
\part{Character twists, recognition and inversion}
\section{A presentation for tests by characters}\label{line:sec}

Let $d>1$ be a power of $p$, $p\ge11$, and let $X\in\Gtw_d(F)$
have Swan conductor $n$ prime to $p$. We construct a split
representation over a tame extension of degree prime to $p$.
On that field and every further tame extension it has the
prescribed center and standard factors after all character twists.
The same calculation applies in either characteristic. The
passage back to the initial field and the recognition of $X$
are separate questions.

\subsection{The choice of inducing field}

\begin{lemma}[A monomial presentation after tame extension]
Over a suitable tame extension of degree prime to $p$, $X$ is
induced by a character of a totally ramified field of degree $d$.
Its determinant is the restriction of this character.
\end{lemma}
\begin{proof}
After an unramified twist take a finite Galois quotient and
pass to the field fixed by a Sylow $p$-subgroup. This subgroup
contains the normal wild group, so the field extension is
tame and of degree prime to $p$. We keep $F,X,n$ for the
new data. Irreducibility on wild inertia is preserved and $n$
has been multiplied by the tame ramification index. The
resulting finite $p$-group can have a nontrivial unramified
quotient. As in \S\ref{cop:sec} take a monomial presentation
minimizing $w=w_{K/F}$ in this group. Write
\begin{equation}\label{line:ind}
 X=\delta\otimes\Ind_{W_K}^{W_F}\xi,\qquad
 [K:F]=d,\qquad \delta=\det\Ind_{W_K}^{W_F}\mathbf1.
\end{equation}
The permutation sign $\delta$ is trivial in a $p$-group, but
we display it in the formulas. The extension $K/F$ is totally
ramified since wild inertia acts transitively on the lines.
We may restore the unramified twist by including its restriction
in $\xi$. By transfer $\det X=\xi|_{F^\times}$, since
$\delta^{d+1}=1$.
\end{proof}

Write $v=dv_F$ on a separable closure, so $v|_K=v_K$.
For any uniformizer $u$ of $K$ put
\[
 C_0=\Sw_K\xi=n-w,\qquad
 A=\max_{g\ne1}v(gu/u-1),\qquad D=v(p).
\]
Here $g$ runs over embeddings other than the fixed one,
and $D=+\infty$ in equal characteristic. Fix a conductor-one
additive character $\psi_F$ and use $\psi_K=\psi_F\circ\Tr_{K/F}$.
Its conductor ideal is $\mathfrak p_K^{1-w}$.

\begin{lemma}[Minimum of the different]\label{line:minimum}
We have $A\in\mathbb Z_{>0}$ and
\begin{equation}\label{line:bounds}
                   C_0\ge2A,\qquad w,D\ge(p-1)A.
\end{equation}
The last upper break of the normal closure of $K/F$ is
$(w+A)/d$.
\end{lemma}
\begin{proof}
Let $E/F$ be the normal closure with group $G$ and let $F_0$
be its maximal unramified subfield. The inertia group
$I=\Gal(E/F_0)$ acts transitively on the embeddings of $K$.
Put $H_0=\Gal(E/KF_0)$. The last nonzero lower group $G_b$,
$b>0$, has an element $\sigma\ne1$ central in $G$, since
this nontrivial normal elementary abelian group has a
nonzero fixed vector under the $p$-group $G$. Such an
element fixes no embedding by transitivity and faithfulness.
It induces an automorphism of $K$ of order $p$.
Apply \eqref{cop:coset} over $F_0$, using that $u$ is
also a uniformizer of $KF_0$. The coset of $\sigma$ attains
the maximum at each lower index $1,\ldots,b$. Thus
\[
 |H_0|A=b+w_{E/KF_0}.
\]
The last upper break is $(b+w_{E/F_0})/|I|$.
Transitivity of the different gives the asserted formula.
In particular $A$ is the break of $K/K_1$ where
$K_1=K^{\langle\sigma\rangle}$. The $p-1$ nonidentity
powers of $\sigma$ attain $A$, so $w\ge(p-1)A$ by the
product formula for the derivative of the minimal polynomial.

The minimum argument of Lemma~\ref{cop:minimum} now applies.
In detail, if $C_0<2A$ the quotient of the conjugate character
by $\xi$ is nontrivial by irreducibility of the intermediate
induction, is trivial on $U_K^A$ and is invariant of order $p$.
Extend it by one at a lift of $\sigma$ in $G_{K_1}^A$ as
in that lemma, before restoring unramified twists. It fixes
the intermediate induction by twisting and is trivial on
$G_{K_1}^A$. Its intertwiner gives another inducing field
of degree $p$ over $K_1$ inside the original finite quotient.
The resulting monomial system for $X$ is transitive under
wild inertia, so this new field too is totally ramified
over $F$. Its break over $K_1$ is smaller, contradicting
the minimum of $w$.

For the remaining bound in mixed characteristic write
$f(u(1+Z))=\sum_{i=1}^d b_iZ^i$ for the Eisenstein polynomial
$f$ of $u$. The nonzero terms contributing to $b_1$ have
distinct valuations modulo $d$. Since
$i\binom ji=j\binom{j-1}{i-1}$,
$v(b_i)\ge v(b_1)-D v_p(i)$. For $v(Z)>D/(p-1)$ the
linear term dominates by $v_p(i)\le(i-1)/(p-1)$.
The nonzero roots give the desired bound.
\end{proof}

\subsection{Depths and traces of products}

\begin{definition}[Depths and active indices]
For a character $\chi$ of $F^\times$ of Swan conductor $s$
write
\begin{equation}\label{line:depth}
\begin{aligned}
 S&=\max(n,ds),& C&=S-w,\\
 m(C)&=\max\{C/2,(C+(p-1)A)/p\},&
 \ell(C)&=C-m(C),\\
 L&=\lceil\ell(C)\rceil,& H&=\lfloor m(C)\rfloor+1.
\end{aligned}
\end{equation}
Use the subscript zero for the values at $C_0$. In particular
$L=C+1-H$. For $i=p,p^2,\ldots,d$ set
\begin{equation}\label{line:indices}
 \begin{aligned}
 D_i&=(i/p-1)A,& E_i&=\min\{w,(i-1)A,D+D_i\},\\
 a_i&=(C_0+E_i)/i,& M_i&=C_0+E_i-i\ell_0 .
 \end{aligned}
\end{equation}
Let $\mathcal I=\{i:M_i\ge0\}$ and
$M_*=\max(\{0\}\cup\{M_i:i\in\mathcal I\})$.
\end{definition}

\begin{lemma}[Bounds for the active indices]
Sums over an empty set will be zero. For $C\ge C_0$ we use
\begin{equation}\label{line:est}
 \begin{gathered}
 3\ell(C)>C,\qquad i\ell(C)>C+D_i,\qquad
 2\ell(C)+w>C,\qquad 2i\ell(C)-(i-1)A>C,\\
 C-iL+E_i\le M_i<\min(D,n/2,w-D_i),\qquad
                            (C+E_i)/i\le m(C).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
We have $\ell(2A)=(1-1/p)A$ and $j\ell(C)-C$ increases
on both linear pieces for $j\ge3$. At $2A$ the second
and fourth inequalities reduce to $i(1-2/p)>1$, and
$m(C)-\ell(C)\le2A/p<w$. For the bounds on $M_i$ use
$E_i\le D+D_i,w$ and
\[
          n-2M_i\ge 2i\ell_0-C_0-(i-1)A>0.
\]
The last assertion follows from
$(C+E_i)/i\le A+(C-A)/i\le (C+(p-1)A)/p$.
In particular if $C_0>2(p-1)A/(p-2)$ then $\ell_0=C_0/2$
and $A+(C_0-A)/i<C_0/2$, so $\mathcal I$ is empty.
\end{proof}

\begin{lemma}[The trace bound]
For a finite separable extension $B/F$ write
$r_B=(v_B(\mathfrak D_{B/F})-e_B+1)/e_B$, where $e_B=e(B/F)$.
The trace ideal formula gives
\begin{equation}\label{line:trace}
              v(\Tr_{B/F}z)\ge v(z)+d r_B .
\end{equation}
\end{lemma}
\begin{proof}
The usual lower bound in $F$-units is
$\lfloor(v_B(z)+v_B(\mathfrak D_{B/F}))/e_B\rfloor$,
equal to $\lceil v_F(z)+r_B\rceil$. For $B\subset B_1$
tracing from $B_1$ to $B$ gains $d(r_{B_1}-r_B)$ in
$v$-units by transitivity.
\end{proof}

\begin{lemma}[Disjoint sets of embeddings]\label{line:orbit}
Take disjoint nonempty subsets of the embeddings of $K$
of sizes $m_1,\ldots,m_j$, and let $B$ be the field of their
simultaneous setwise stabilizer. Put $b=\min_h p^{v_p(m_h)}$.
Then
\[
                      w-d r_B\le\min\{w,(b-1)A\}.
\]
For a single subset of size $i=p^h$, $1\le h\le v_p(d)$,
one has the sharper bound $w-d r_B\le E_i$.
\end{lemma}
\begin{proof}
Let $o_T(x)$ be the common size of the orbits of $G^x$
on the embeddings of $T=K,B$, common by normality. With
$z=(w+A)/d$, the conductor formula for a permutation
representation gives
\[
                r_T=\int_0^z (1-o_T(x)^{-1})\,dx .
\]
Indeed its Swan conductor is the residue degree times
$v_T(\mathfrak D_{T/F})-e_T+1$, and no higher group acts
by Lemma~\ref{line:minimum}. In particular
$\int_0^z o_K(x)^{-1}\,dx=A/d$. In $G^x$ let $J$ stabilize
the subsets. All $J$-orbits in a subset realizing $b$ have
$p$-power sizes, so one of them has size at most $b$.
Its point has $G^x$-orbit of size at most
$b[G^x:J]=b\,o_B(x)$. Integration proves the first assertion.

Fix now a subset $I$ of size $i$ with field $B$, and let
$E_I=w-d r_B$. For $q\in K^\times$ consider the elementary
symmetric function of degree $j$, $0<j<i$, on its images
indexed by $I$. A term indexed by a $j$-subset with own
stabilizer field $T$ contributes a trace from $BT$ to $B$
on its orbit under the stabilizer of $I$. Its valuation is
therefore at least
\begin{equation}\label{line:sub}
             jv(q)+d(r_{BT}-r_B)\ge jv(q)+E_I-D_i .
\end{equation}
Here $r_{BT}\ge r_T$ and $p^{v_p(j)}\le i/p$. With $q=1$
and $j=i/p$ this bounds the valuation of $\binom i{i/p}$
below by $E_I-D_i$. The binomial has $p$-adic valuation
one since it is $p\binom{i-1}{i/p-1}$ and the second factor
is a unit. This proves the bound with $D+D_i$ as well.
\end{proof}

For $y\in K$ write $s_j(y)$ for the elementary symmetric
function of degree $j$ of its conjugates over $F$.
Summing on orbits in Lemma~\ref{line:orbit} and applying
\eqref{line:trace} gives
\begin{align}
 v(s_j(y))&\ge jv(y)+w-(p^{v_p(j)}-1)A,\label{line:elem}\\
 v(s_i(y))&\ge iv(y)+w-E_i\qquad(i=p,p^2,\ldots,d).
                                                     \label{line:power}
\end{align}

\begin{lemma}[Dual coefficients]\label{line:dual}
For each $i=p,p^2,\ldots,d$ there is $r_i\in K$ such that
\begin{equation}\label{line:ri}
 \psi_F(-s_i(z))=\psi_K(r_i z)\quad(iv(z)+w>D_i),\qquad
                  v(r_i)\ge-w+(w-E_i)/i.
\end{equation}
The same $r_i$ may be used after any tame extension, with trace
characters and the corresponding scaled inequalities.
\end{lemma}
\begin{proof}
Expand $s_i(z+z')-s_i(z)-s_i(z')$. Each mixed term involves
two nonempty disjoint subsets of total size $i$, each size
having $p$-part at most $i/p$. Each orbit sum has valuation
at least $i\min(v(z),v(z'))+w-D_i$, by Lemma~\ref{line:orbit}.
This proves additivity on the indicated ideal. By
\eqref{line:power} the character is trivial
when $iv(z)+w>E_i$. If $D_i\ge E_i$ take $r_i=0$.
Otherwise the character is trivial from order
$\lfloor(E_i-w)/i\rfloor+1$, giving \eqref{line:ri}
by duality with conductor ideal $\mathfrak p_K^{1-w}$.

Here are the scaling facts used for tame change. For a
finite tame $M/F$ of ramification index $e$, $K'=KM$
has degree $d$ over $M$ and is totally ramified. Indeed
its ramification index over $F$ is divisible by $de$.
The extension $K'/K$ is tame of index $e$, so $w'=ew$
by transitivity. Also $A'=eA$. To check this choose integers
$a,b$ with $ea+db=1$. A uniformizer of $K'$ is
$u^a\varpi_M^b$ and $p\nmid a$. All conjugate ratios of $u$
are principal and their displacements are unchanged in $v$
on taking the $a$-th power. Hence $D',D'_i,E'_i$ also
scale by $e$. The proof of Lemma~\ref{line:orbit} applies
over $M$ since the last upper break scales by $e$ by tame
restriction and the action on the embeddings is the restricted
permutation action. The positive ramification groups still
have $p$-power order.

Take a tame Galois closure $M_1/F$ of $M$. Each conjugate
of $z\in K'$ over $K$ lies in $KM_1$ and satisfies the same
scaled inequality there. Apply the mixed-term estimate over
$M_1$ to their sum. Since the elementary functions are
coefficients of the norm polynomial, they commute with
extension of scalars. Thus
\[
 s_{i,K/F}(\Tr_{K'/K}z)
        -\Tr_{M/F}s_{i,K'/M}(z)\in\mathfrak p_F
\]
as the difference lies in $F$ and has positive valuation in
$M_1$. The trace argument on the left belongs to the old
ideal. Now \eqref{line:ri} and transitivity of trace give
the assertion, with no restriction on the residue degree.
\end{proof}

\subsection{The coefficient and the choice of a uniformizer}
Put $P_2(Y)=Y-Y^2/2$. Choose $\beta\in K$ with
\begin{equation}\label{line:beta}
 v(\beta)=-n,\qquad
 \xi(1+y)=\psi_K\big(\beta P_2(y)\big)\qquad(v(y)\ge L_0).
\end{equation}
In fact $3L_0>C_0$, so $P_2$ identifies the multiplicative
quotient through order $C_0$ with the additive quotient on
this lattice, with inverse $Y+Y^2/2$ on increments. The
valuation follows by trace duality at the last grade.
It forces $F[\beta]=K$, as $(n,d)=1$. Choose
\begin{equation}\label{line:tau}
       \tau=\varpi_F^R\beta^{j_0},\qquad dR-nj_0=1,\quad
                         1\le j_0<d .
\end{equation}
For $i\in\mathcal I$ we use Teichm\"uller expansions in
$\tau$ through relative degree $M_i$. This means through
$\lfloor M_i\rfloor$ after removing the initial power
of $\tau$. Since $M_i<D$, integral expansions to this
precision form the truncated residue series ring even in
mixed characteristic.

\begin{lemma}[Support of the unit parts]\label{line:support}
For $i\in\mathcal I$ the unit parts of $\beta$ and of every
nonzero scalar from $F$ have only exponents divisible by
$i$ through relative degree $M_i$.
\end{lemma}
\begin{proof}
Write $f(X)=\sum_{j=0}^d u_j X^j$ for the Eisenstein
polynomial of $\tau$. In
\[
 \tau^{-d} f(\tau(1+Z))=
          Z\prod_{g\ne1}\big(Z-(g\tau/\tau-1)\big)
\]
the coefficient of $Z^b$ has valuation at least
$w-(b-1)A$, since the sum of all the displacements is $w$.
On the left the terms contributing to that coefficient have
distinct valuations modulo $d$. If $0<j<d$ and $i\nmid j$,
choose $b=p^{v_p(j)}\le i/p$. The binomial $\binom jb$
is a unit by the expansion of $(1+Z)^j$ in characteristic
$p$. Consequently
\[
             v(u_j)+j-d\ge w-(b-1)A\ge w-D_i>M_i .
\]
Write $u_j=\varpi_F V_j(\varpi_F)$ for $j<d$ in integral
residue expansions. In the equation
\[
 \frac{\varpi_F}{\tau^d}
       =-\left(\sum_{j<d} V_j(\varpi_F)\tau^j\right)^{-1}
\]
all terms with $i\nmid j$ disappear to the stated precision.
Substitute $\varpi_F=\tau^d(\varpi_F/\tau^d)$ on the right.
As $V_0(0)\ne0$, the coefficients of the unknown unit are
determined recursively from lower degrees and only powers
divisible by $i$ occur, since $i\mid d$. This proves the
assertion for scalars. Finally
\[
 (\varpi_F^n\beta^d)^{j_0}=\tau^d/\varpi_F,\qquad
 \tau^n\beta=(\varpi_F^n\beta^d)^R .
\]
Taking a $j_0$-th root on principal units preserves the
support since $p\nmid j_0$.
\end{proof}

For $s>0$ choose $c\in F$ of valuation $-s$ over $F$ such
that $\chi(1+z)=\psi_F(cP_2(z))$ for
$v_F(z)\ge\lceil s/2\rceil$. This follows from the same
cubic error argument as \eqref{line:beta}. For tame $\chi$
put $c=0$. For $c\ne0$ and each $i\in\mathcal I$ choose
$q_i\in K$ independently with
\begin{equation}\label{line:roots}
                      v(q_i^i/c-1)>M_i .
\end{equation}
Indeed $i\mid v(c)$ and Lemma~\ref{line:support} and
perfection of the residue field give the required root
of the unit part in residue series. Put $q_i=0$ for $c=0$.
Set
\[
                 x=\beta+c,\qquad Z_c=\sum_{i\in\mathcal I} r_i q_i .
\]
The two valuations are distinct when $c\ne0$, so $v(x)=-S$.

\begin{lemma}[Evaluation on a norm]\label{line:norm}
For $v(y)\ge L$ one has
\[
 \chi(\Nr_{K/F}(1+y))=\psi_K(cP_2(y)-Z_c y),\qquad
                           v(Z_c)\ge-w-m(C).
\]
\end{lemma}
\begin{proof}
For the norm increment the trace term has valuation
$\ge L+w>S/2$ by \eqref{line:est}. The second elementary
function is
$\big((\Tr y)^2-\Tr(y^2)\big)/2$ with the first square
of valuation $>S$. Its remaining term has valuation
$\ge2L+w>S/2$. For $j\ge3$ other than a power of $p$ put
$b=p^{v_p(j)}$. If $b=1$, then $jL>C$. Otherwise $j\ge2b$
and $2bL-(b-1)A>C$. Thus \eqref{line:elem} gives valuation
$>S$. For a power $i$, \eqref{line:power} gives valuation
$\ge iL+w-E_i\ge S-M_i>S/2$, and $>S$ if $i\notin\mathcal I$.
The increment therefore has $F$-valuation $>s/2$. In
evaluating $\chi$ only its linear rule is needed. The
preceding computations leave $c\Tr P_2(y)$ and the terms
$c\,s_i(y)$ for $i\in\mathcal I$ in the phase over $F$.

Suppose $c\ne0$ and fix such an $i$. We show that
\begin{equation}\label{line:mult}
            \psi_F(c\,s_i(y))=\psi_F(s_i(q_i y)).
\end{equation}
On a subset $I$ of size $i$ use the notations $B,E_I$
of Lemma~\ref{line:orbit}. Evaluate the monic polynomial
of the $i$ images of $q_i$ on one of its roots $q'$.
By \eqref{line:sub} and oddness of $i$, the product of
the images differs from $(q')^i$ by a term of valuation
at least $v(c)+E_I-D_i$. Also $(q')^i-c$ has valuation
$>v(c)+M_i$. Multiply by the product of the $i$ images
of $y$ and sum on the orbit. The total difference before
tracing belongs to $B$, so tracing gains $w-E_I$.
The two lower bounds after this gain are respectively
\[
                iL-C-D_i>0,\qquad iL-C+M_i-E_I\ge0
\]
with strict inequality in the valuation for the second one.
This proves \eqref{line:mult}. Since $iv(q_i y)+w\ge iL-C>D_i$,
\eqref{line:ri} changes this phase to $\psi_K(-r_i q_i y)$.
Finally $v(r_i q_i)\ge-w-(C+E_i)/i\ge-w-m(C)$.
The case $c=0$ is immediate.
\end{proof}

\subsection{A character accounting for all the norm terms}

\begin{definition}[The logarithmic derivative]
Let $T$ be the residue series variable for $\tau$ and put
$\partial=T\,d/dT$. For $y\in K^\times$, write
$y=\tau^b V(\tau)$ with $V(0)\ne0$, using residue expansions.
Put
\begin{equation}\label{line:t}
       t(y)=n^{-1}\big(b+\partial V/V\big)
                       \quad\text{through degree }M_* .
\end{equation}
\end{definition}

This is additive on products since $M_*<D$ and $\partial$
preserves the truncation ideal. If $\mathcal I\ne\varnothing$,
use Lemma~\ref{line:support} with an index attaining $M_*$
to get $t(F^\times)=0$ and $t(\beta)=-1$. These identities
at degree zero also hold for $\mathcal I=\varnothing$.

\begin{lemma}[Projection and extraction of roots]
For $i\in\mathcal I$ and $1\le j<i$ write $P_{i,j}$ for
projection through degree $M_i$ to exponents congruent to
$nj$ modulo $i$. For an integral residue series $h$ choose
$T_{i,j}(h)\in K$ satisfying
\begin{equation}\label{line:proj}
 v\big(T_{i,j}(h)^i-(-1)^{j-1}\beta^{j-i}P_{i,j}(h)\big)
                                      >(i-j)n+M_i .
\end{equation}
\end{lemma}
\begin{proof}
Here a series in $K$ is evaluated by lifting the coefficients
and substituting $\tau$. After multiplication all exponents
are divisible by $i$ by Lemma~\ref{line:support}. Taking
Frobenius roots term by term thus gives a choice. It is
additive and unique up to terms of valuation
$>((i-j)n+M_i)/i$. In fact the mixed terms in an $i$-th
power of a sum of elements of order $\ge(i-j)n/i$
have order at least $(i-j)n+D$. If $h$ starts in degree
$b\ge0$, the output starts in order $\ge((i-j)n+b)/i$
up to this precision.
\end{proof}

\begin{definition}[The correcting character]
For $i,k\in\mathcal I$, $i\ge k$, put
\[
    P=i/k,\qquad j_{ik}=1+P<i,\qquad
    N_{ik}=i(a_i+a_k-C_0).
\]
Define
\begin{equation}\label{line:kappa}
 \kappa(y)=\psi_K\left(
    -\frac12\sum_{i\in\mathcal I} r_i^2 T_{i,2}(t(y))
    -\sum_{\substack{i,k\in\mathcal I\\i>k}}
                r_i r_k T_{i,j_{ik}}(t(y))\right).
\end{equation}
\end{definition}

\begin{lemma}[The correcting character]\label{line:correction}
Formula \eqref{line:kappa} defines a character of $K^\times$,
trivial on $F^\times$, on $\beta$ and on the units of depth
$>M_*$. For $x=\beta+c$ as above it satisfies
\begin{equation}\label{line:evaluate}
                         \kappa(x)=\psi_K(-Z_c^2/(2x)).
\end{equation}
\end{lemma}
\begin{proof}
For $i\ge k$ we have
\begin{equation}\label{line:loss}
 \frac{N_{ik}}i=a_i+a_k-C_0
                  \le\min(M_i/i,M_k/k),
\end{equation}
since $a_i,a_k\le m_0$ and $\ell_0=C_0-m_0$.
For the term indexed by $i,k$ a series input starting
in degree $b$ gives order at least
\[
 -2w+(w-E_i)/i+(w-E_k)/k+((i-j_{ik})n+b)/i
                        =-w+(b-N_{ik})/i
\]
up to the precision of \eqref{line:proj}. By
\eqref{line:loss} all ambiguities thus have order $>-w$.
This proves additivity in the input and hence multiplicativity
on $K^\times$. Each term uses only degrees
$b\le N_{ik}$, $b\equiv nj_{ik}\bmod i$. In particular it
vanishes on a constant input since $(i,n)=1$ and
$0<j_{ik}<i$. This proves the assertions of triviality.

It remains to evaluate at $x$ when $c\ne0$. Write $u=x/\beta$
if $ds<n$ and $u=x/c$ if $ds>n$. In each case $u$ is
principal. With $z=c/x$, logarithmic differentiation gives
$t(u)=z$ in the first case and $t(u)=z-1$ in the second
to the stated precision. We have
\begin{equation}\label{line:geometric}
        P_{i,j}(t(u))=(-1)^{j-1}z^j(1-z)^{i-j}
                                 \quad\text{through degree }M_i.
\end{equation}
In the first case expand $z$ geometrically in $c/\beta$.
Only powers with positive index congruent to $j$ modulo $i$
survive by Lemma~\ref{line:support}, and their sum is
$(-1)^{j-1}(c/\beta)^j/(1+(c/\beta)^i)$. In the second
case expand $z-1$ in $\beta/c$, retaining powers of index
$i-j$ modulo $i$. Their sum is
$(-1)^{i-j}(\beta/c)^{i-j}/(1+(\beta/c)^i)$.
Both expressions equal \eqref{line:geometric} by Frobenius.

Multiplication by $(-1)^{j-1}\beta^{j-i}$ now gives
$c^j/x^i$ to order $>(i-j)n+M_i$. Indeed $v(c^j/x^i)
=iS-jds\ge(i-j)n$. Using \eqref{line:roots} gives
\[
         v\big(T_{i,j}(t(u))-q_i^j/x\big)
                               >((i-j)n+M_i)/i .
\]
In a mixed term use $j=1+i/k$ and replace $q_i^{i/k}$
by $q_k$. Their ratio has $k$-th power congruent to one
through degree $\min(M_i,M_k)$, hence is one through
degree $\min(M_i,M_k)/k$ by Frobenius at this precision.
This suffices by \eqref{line:loss} since
$v(q_i q_k/x)\ge(i-j)n/i$. Thus the expression in
\eqref{line:kappa} evaluates the diagonal and mixed terms
of $-(\sum_i r_i q_i)^2/(2x)$. The value on $u$ is that
on $x$, proving \eqref{line:evaluate}.
\end{proof}

\subsection{The stationary sum and the induction constant}
For $x\in K^\times$ with $v(x)=-S$ and $C=S-w$ put
\[
 \mathcal G_K(x)=
 \begin{cases}
  1& C\text{ odd},\\
  q_F^{-1/2}\displaystyle\sum_{z\in k_F}
       \psi_K(x\tau^C[z]^2/2)& C\text{ even}.
 \end{cases}
\]
In the second case $x\tau^C$ has order $-w$, so the sum
uses a nontrivial residue character. Both this quantity
and $\mathcal G_{F,0}(\Nr_{K/F}x)$ of \S\ref{pair:sec}
depend only on the square class of $x$, by changing the
residue variable.

\begin{lemma}[The stationary coefficient]\label{line:stationary}
Suppose a character $\zeta$ of $K^\times$ has the rule
\[
 \zeta(1+y)=\psi_K(xP_2(y)-Zy)\qquad(v(y)\ge L),
\]
where $C\ge C_0$, $L,H$ are as in \eqref{line:depth} and
$v(Z)\ge-w-m(C)$. Its Swan conductor is $C$ and
\begin{equation}\label{line:tate}
 \Delta_K(\zeta,\psi_K)=\zeta(x)^{-1}\psi_K(x)
                    \psi_K(-Z^2/(2x))\,\mathcal G_K(x).
\end{equation}
\end{lemma}
\begin{proof}
Since $2H>C$ and $H>m(C)$, the character has linear
coefficient $x$ on $U_K^H$. In particular its last unit
grade is $C$, since $H\le C$. In the central Tate sum
\[
 q_F^{-(C+1)/2}\sum_{u\in\mathcal O_K^\times/U_K^{C+1}}
                              \zeta(xu)^{-1}\psi_K(xu)
\]
average over $U_K^H/U_K^{C+1}$. The character of an
increment $z$ in this average is $\psi_K(x(u-1)z)$.
Thus only $u=1+y$ with $v(y)\ge C+1-H=L$ contribute.
After taking out $\zeta(x)^{-1}\psi_K(x)$ the sum becomes
\[
 q_F^{-(H-L)/2}
 \sum_{y\in\mathfrak p_K^L/\mathfrak p_K^H}
                    \psi_K(xy^2/2+Zy).
\]
The translation by $-Z/x$ lies in the summation lattice
since $v(Z/x)\ge C-m(C)$. It gives the extra factor in
\eqref{line:tate}. In the remaining quadratic sum average
over the subgroup of elements of order
$\ge\lceil(C+1)/2\rceil$. Its annihilator consists of
elements of order $\ge\lfloor(C+1)/2\rfloor$. For odd $C$ the two
agree and the normalized sum is one. For even $C$ the
remaining quotient is the single grade $C/2$, giving
$\mathcal G_K(x)$.
\end{proof}

\begin{lemma}[Normalization under induction]\label{line:calibration}
For every $x\in K^\times$,
\begin{equation}\label{line:cal}
 \lambda_{K/F}(\psi_F)\delta(\Nr_{K/F}x)^{-1}\mathcal G_K(x)
                              =\mathcal G_{F,0}(\Nr_{K/F}x)^d .
\end{equation}
\end{lemma}
\begin{proof}
The map on square classes from $F$ to $K$ is surjective by
oddness of $d$, equality of residue fields and divisibility
of the principal units by two. Choose a scalar $c_1$ in the
class of $x$ with $s_1=-v_F(c_1)$ arbitrarily large. Take a
character $\nu$ with coefficient $c_1$ on the closed half,
using $P_2$ as above and extending from that open subgroup.
For $s_1$ larger than twice every break of the permutation
representation, the determinant-one assertion of
\cite[Th.~4.6]{ResDH} applied to
$\Ind_{W_K}^{W_F}\mathbf1-(d-1)\mathbf1-\delta$ against $\nu$
gives
\[
 \lambda_{K/F}(\psi_F)\Delta_K(\nu\circ\Nr_{K/F},\psi_K)
                         =\delta(c_1)^{-1}\Delta_F(\nu,\psi_F)^d .
\]
Here $\delta$ is tame by oddness of $p$, so \eqref{res:lastline}
applies to its effect.

For clarity, put $S_1=ds_1$, $C_1=S_1-w$ and
$j=\lceil C_1/2\rceil$. For large $s_1$ all the terms of
degree at least three in $\Nr_{K/F}(1+y)$ have valuation
$>S_1$ for $v(y)\ge j$, since $3j>S_1$ then. The square
of the trace has valuation at least $2(j+w)>S_1$.
Thus the increment agrees with $\Tr_{K/F}P_2(y)$ to
order $>S_1$ and has valuation $>S_1/2$. This gives the
closed half rule for the norm pullback with coefficient
$c_1$ and $Z=0$. At this height $m(C_1)=C_1/2$.
Apply \eqref{line:tate} and its identical rank-one calculation
over $F$ with $w=0$. The character and additive terms cancel
because $\Nr_{K/F}c_1=c_1^d$ and $\Tr_{K/F}c_1=dc_1$.
The remaining terms give \eqref{line:cal} since $c_1$ and
$c_1^d$ have the same square class in $F$.
\end{proof}

\subsection{The actual extension and its tame lifts}

In the presentation \eqref{line:ind} satisfying
\eqref{line:bounds}, take the minimal coefficient $\beta$ of
\eqref{line:beta} and the field character
\begin{equation}\label{line:field}
                              l=\xi/\kappa\quad\text{on }K^\times .
\end{equation}

\begin{theorem}[Character twists after tame extension]\label{line:prepared}
The pair $(\beta,l)$ specifies a totally wild supercuspidal representation
$\pi$ of $\GL_d(F)$ with center $\det X$. For every finite
tame extension $M/F$ and every character $\chi$ of $M^\times$,
\[
 \varepsilon_M(z,\mathbf l_{M/F}(\pi)\times\chi,\psi_M)
       =\varepsilon_M(z,X|_{W_M}\otimes\chi,\psi_M).
\]
Both Euler factors are one. Over $F$ the common exponent
is $S$ in \eqref{line:depth} and the common central value is
\begin{equation}\label{line:actual}
 l(x)^{-1}\chi(\Nr_{K/F}x)^{-1}\psi_F(\Tr_{K/F}x)
                              \mathcal G_{F,0}(\Nr_{K/F}x)^d .
\end{equation}
\end{theorem}
\begin{proof}
Use the single step from zero to $\beta$ of depth $n/d$.
Its degree is $d$, since $p\nmid n$. In the filtration
of \S\ref{split:prescribed}, the minimal polynomial of
$\beta$ has initial form $Y^d-c_*$ with $c_*$ nonzero
homogeneous of degree $-n$. Indeed all conjugates have
the same initial in an extension of the graded field,
and $d$ is a power of the residue characteristic. The
prescription on the field units for this step is valid
since $L_0\le\lceil n/2\rceil$ and $M_*<n/2$. Thus
\eqref{line:beta} and Lemma~\ref{line:correction} give
precisely \eqref{split:square} at and above the half,
including the divided square when $n$ is even.
Proposition~\ref{split:centered} makes $K^\times$
equivariant. On the simple character take $l$ on principal
field units and the matrix trace character on the strict
matrix group. Extend the Heisenberg representation to its
normalizer using $l(y)T_{\mathcal D}(g_y)$ on $y\in K^\times$
as in \eqref{split:prime}. This is possible by
Lemma~\ref{split:torsor} and Corollary~\ref{split:fieldnorm}.
Compact induction gives $\pi$. In particular the scalar at
a uniformizer is prescribed in \eqref{line:field}.
On the center the normalized operator is one and
$\kappa$ is trivial. This gives $\omega_\pi=\xi|_{F^\times}$.

On the split side apply Theorem~\ref{pair:theorem} with
second entry $\chi^{-1}$ and coefficient $-c$. This is a
valid one-step prescription by the closed half rule for
$\chi$, with the zero coefficient for a tame character.
The depths $n/d$ and $s$ are distinct. In \eqref{pair:args}
the first argument is $x$, and the second with its sign
is $(-1)^d f_\beta(-c)=\Nr_{K/F}x$ for $f_\beta$ the
minimal polynomial of $\beta$. The trace argument is
$\Tr_{K/F}\beta+dc=\Tr_{K/F}x$. This gives
\eqref{line:actual} and the exponent $S=-v_F(\Nr_{K/F}x)$.

On the arithmetic side set
$\zeta=\xi\cdot\big((\chi\delta)\circ\Nr_{K/F}\big)$, a product
of characters on $K^\times$. By \eqref{line:beta} and
Lemma~\ref{line:norm} its rule at order $L\ge L_0$ is
that of Lemma~\ref{line:stationary} with $Z=Z_c$.
Induction of conductors gives $C+w=S$. By
\eqref{intro:lambda}, \eqref{line:tate} and \eqref{line:cal}
the central factor equals
\[
 \xi(x)^{-1}\chi(\Nr_{K/F}x)^{-1}\psi_K(x)
       \psi_K(-Z_c^2/(2x))\,\mathcal G_{F,0}(\Nr_{K/F}x)^d .
\]
This is \eqref{line:actual} by \eqref{line:evaluate}.
Irreducibility of degree greater than one on wild inertia
after twisting gives the trivial arithmetic Euler factor.

It remains to prove the assertion after tame change. Write
$K'=KM$ and $e=e(M/F)$ as in Lemma~\ref{line:dual}.
The original arithmetic induction restricts to the single
induction from $K'$ with character
$\xi'=\xi\circ\Nr_{K'/K}$ and restricted permutation sign,
by Mackey since $[K':M]=d$. We have $n'=en$ by tame
restriction. Thus $C'_0=eC_0$, and the quantities of
\eqref{line:indices}, $m_0,\ell_0$ and $N_{ik}$ scale
by $e$. The set $\mathcal I$ is unchanged. On the split
side the centered system lifts by Proposition~\ref{split:centered}
and the paragraph following its proof. Its field character
is $l\circ\Nr_{K'/K}$ by Corollary~\ref{split:fieldnorm}.

First \eqref{line:beta} holds on $K'$ with $\xi'$ and the
same $\beta$. For $v_{K'}(y)\ge L'_0=\lceil e\ell_0\rceil$,
the norm increment has $K$-order at least
$\lceil L'_0/e\rceil=L_0$. In the conjugates of $y$ the
polynomial
\[
 P_2(\Nr_{K'/K}(1+y)-1)-\Tr_{K'/K}P_2(y)
\]
has only terms of degrees at least three. Their orders in
$K'$ exceed $eC_0$ by $3L'_0>eC_0$, so they do not enter
the character. This proves the assertion by trace transitivity.
The same $r_i$ are admissible by Lemma~\ref{line:dual}.

Choose a uniformizer $\tau'$ of $K'$ with
$(\tau')^e=[a]\tau$, $a\in k_{K'}^\times$, by extracting
an $e$-th root of a principal unit. The proof of
Lemma~\ref{line:correction} needs only the support property
of Lemma~\ref{line:support} in this coordinate and
$v_{K'}(\beta)=-n'$. For $\beta$ the support follows by
substitution. For a prime of $M$ choose one whose $e$-th
power is a Teichm\"uller unit times $\varpi_F$, as $M$
contains its maximal unramified subextension. Its unit part
in $\tau'$ has the required support by taking the $e$-th
root on principal units. This proves the support through
$eM_i$ for all scalars of $M$.

Let $t',P'_{i,j},T'_{i,j}$ be the operations of
\eqref{line:t} and \eqref{line:proj} for the new data.
For $y'\in U_{K'}^1$, at precision through $M_i$ over $K$,
\begin{equation}\label{line:traceproj}
 \begin{aligned}
 t(\Nr_{K'/K}y')&=\Tr_{K'/K}t'(y'),\\
 P_{i,j}\big(t(\Nr_{K'/K}y')\big)
                &=\Tr_{K'/K}\big(P'_{i,j}(t'(y'))\big).
 \end{aligned}
\end{equation}
For the first identity place the conjugates in a common
unramified extension of $K'$ containing the required residue
units and their $e$-th roots. The conjugate primes differ
from $\tau'$ by Teichm\"uller factors, since their $e$-th
powers do. Thus $\partial'$ commutes with the conjugations
and on old series it acts as $e\partial$. Logarithmic
differentiation of the product and $n'=en$ give the first
identity. For the second, in the sum over the $e$ conjugates
above each residue embedding, a power survives only if
its exponent is $eb$. Its congruence $eb\equiv n'j\bmod i$
is equivalent to $b\equiv nj\bmod i$. This argument uses
no division by the residue degree.

To pass through the root, take the $i$-th power of the
trace of $T'_{i,j}(t'(y'))$. In $K'$-orders all mixed
terms are of order at least $(i-j)n'+D'$, strictly above
$(i-j)n'+eM_i$. The pure terms sum to the trace of the
$i$-th power, to which \eqref{line:traceproj} applies
after factoring out $(-1)^{j-1}\beta^{j-i}$. By the
uniqueness precision in \eqref{line:proj} we obtain
\[
 v\left(T_{i,j}(t(\Nr_{K'/K}y'))-
            \Tr_{K'/K}T'_{i,j}(t'(y'))\right)
                       >((i-j)n+M_i)/i .
\]
Using \eqref{line:loss} in each term of \eqref{line:kappa}
proves $\kappa'=\kappa\circ\Nr_{K'/K}$ on principal units.
Both sides are trivial on $\beta$ and on $M^\times$, since
$\Nr_{K'/K}|_{M^\times}=\Nr_{M/F}$ and the norm of $\beta$
is a power of $\beta$. These groups generate $K'^\times$
with the principal units, since the residue fields agree
and $(d,n')=1$. This proves the identity on the whole
field. Hence the lifted field character is precisely
$\xi'/\kappa'$. Applying the proved computation over $M$
to every character of $M^\times$ completes the proof.
\end{proof}

\section{The ambiguity of an inducing field}\label{exh:sec}

We study the injectivity on wild classes of the construction
with a line as test. The question can be asked on a common
tame extension on which both finite images, after unramified
normalization, are totally ramified $p$-groups. The extension
may have degree divisible by $p$. It will be used only to
identify restrictions to wild inertia.

Throughout this section let
\[
 X=\Ind_{W_K}^{W_F}\xi,\quad [K:F]=d>1,\quad
 n=\Sw_F X,\quad w=w_{K/F},\quad C=n-w,\quad p\nmid n
\]
with $w$ minimal in the finite image, and retain $A$ for
the greatest relative displacement of a uniformizer of $K$.
In particular $C\ge2A$. We use the principal character
$\xi/\kappa$ and its minimal coefficient $\beta$ of order $-n$
of \S\ref{line:sec}. We first count a collection of
presentations when $C=2A$. We then bound the total number
which can give a specified simple character. Both counts
concern fields up to $F$-isomorphism, with principal parts
of the inducing characters when these are specified.

\subsection{The last permutation group}
Suppose $C=2A$. Let $\Gamma$ be the finite image, and
$S\subset\Gamma$ the stabilizer of one inducing line.
Its fixed field is $K$. In the action on the $d$ lines let
$b_0$ be the last upper break and put
\[
              D_0=\Gamma^{b_0},\qquad H_0=\Gamma^{b_0+}.
\]
The image of $D_0$ in the permutation group is central,
elementary abelian and acts freely. Write $e=p^s$ for its
order. In the normal closure of $K/F$, \eqref{cop:coset}
shows that the closest conjugates, including the given
embedding, constitute exactly one such orbit. Indeed equality
with the greatest displacement requires meeting the very
last lower group. Integrating the sizes of the lower groups
intersected with the stabilizer gives
\[
           \Psi_{K/F}(b_0)=A,\qquad d b_0=w+A .
\]
For the second equality the derivative of $\Psi_{K/F}$ is the
number of orbits, and the integral of $d$ minus this number
is the Swan conductor $w$ of the permutation representation.

\begin{lemma}[Systems of imprimitivity]\label{exh:systems}
If $C=2A$, the representation $X$ has at least
$\prod_{j=1}^s(p^j+1)$ presentations with the same $w,A,e$
and pairwise nonisomorphic inducing fields.
\end{lemma}
\begin{proof}
The kernel $B$ of $D_0$ on the lines equals $D_0\cap S$,
and $H_0\subset B$. These groups act diagonally. We show
that the $B$-characters distinguish all lines and that the
$H_0$-isotypes are exactly the spans of the $D_0$-orbits.

Let $g\in N_\Gamma(S)\smallsetminus S$. It induces a
nonidentity automorphism of $K$. Write $A'$ for its relative
displacement on a uniformizer, $A'\le A$. Expansion of
$\beta$ in that uniformizer gives
\[
                    v_K(g\beta-\beta)=-n+A'
\]
since $p\nmid n$. If $A'<A$, the linear rule for $\xi$ and
its conjugate on $U_K^{2A-A'}$ distinguishes their restrictions
there, by trace duality. This distinguishes the two
$H_0$-characters by the subgroup theorem at $b_0$ and local
reciprocity. When $A'=A$, take $x$ of valuation $A$ and
compare the values on $1+x$. The quotient of the arguments
has increment $(gx-x)/(1+x)$, of order at least $2A$.
Its digit at $2A$ ranges over the residue field, since
$p\nmid A$. Indeed $e\mid w+A$ as proved in
\S\ref{exh:face} below, so $A\equiv n\bmod p$.
The last character of $\xi$ detects this digit, which
distinguishes the $B$-characters, since the image of
$G_K^A$ is $B$.

The stabilizer of the $B$-character of the chosen line
contains $S$. If the inclusion were proper, the normalizer
of $S$ in this stabilizer would strictly contain $S$, by
the normalizer property of finite $p$-groups. Both cases
just considered contradict this. The $B$-characters are
therefore distinct. In the stabilizer of a given
$H_0$-character, conjugation acts on the $B$-characters
extending it by a common translation. In fact
$[\Gamma,D_0]\subset H_0$, so the multiplier on each
element of $B$ depends only on the common restriction.
An element fixing one of these lines thus fixes every
line in this isotype. Consequently $S$ is normal in the
stabilizer of the corresponding $H_0$-character. By the
calculation for $A'<A$ all its cosets modulo $S$ are in
the closest orbit, which already lies in this isotype.
This proves both assertions.

Each block is irreducible for $D_0$, since the $B$-lines
are distinct and transitive in the block. The subgroup
$H_0$ acts by scalars in each block, so it centralizes $D_0$.
Consequently the commutator of two elements of $D_0$ is
in $H_0$ and is unchanged when both arguments are conjugated
by any element of $\Gamma$. Its scalar is thus the same in
all blocks. The commutator gives a nondegenerate alternating
pairing on $D_0/Z(D_0)$ with values in $\mu_p$, since
$D_0/H_0$ is elementary abelian and the representation of
$\Gamma$ is faithful. The character of each block vanishes
off $Z(D_0)$, by conjugating by an element with nontrivial
commutator. Its norm being one, the symplectic space has
order $e^2$.

For a Lagrangian take the inverse image $J$ in $D_0$.
It is normal in $\Gamma$. In each block a $J$-eigenline
has $e$ distinct character translates under $D_0$ by
nondegeneracy. These exhaust the block by its dimension.
Thus the new lines are permuted transitively by $\Gamma$,
and their stabilizers intersect $D_0$ in $J$. Different
Lagrangians give nonconjugate stabilizers. At each upper
index through $b_0$ the orbits of lines are obtained from
orbits of blocks, and beyond $b_0$ each line is fixed.
The permutation Swan conductor and the last break are
unchanged. Hence $w,A,e$ are unchanged. Finally, counting
ordered independent isotropic $s$-tuples and dividing by
the number of ordered bases gives
\[
      \prod_{i=0}^{s-1}\frac{p^{2s-i}-p^i}{p^s-p^i}
                       =\prod_{j=1}^s(p^j+1).
\]
\end{proof}

\subsection{Comparison of the coefficients}

\begin{definition}[A common chain]
Suppose that two or more presentations give conjugate
minimal simple characters with their chains. Realize them
on a single chain with common character $\theta$. The deep
trace rule gives the same $n$ and identifies their coefficients
modulo $\mathfrak P^{-\lfloor n/2\rfloor}$, where
$\mathfrak P^j$ consists of the maps increasing the lattice
index by at least $j$. Write $v$ for this degree, with the
value on a scalar equal to $d v_F$. Put
\[
 \tau=\varpi_F^{R}\beta^{j_0},\qquad dR-nj_0=1,\qquad
                1\le j_0<d,\qquad b=\overline{\tau^n\beta}.
\]
Thus $b$ is common to all the presentations. Normalize the
residue character to the absolute trace character $\psi_0$.
\end{definition}

\begin{definition}[The space of digits]
Use the notation of \eqref{line:depth}--\eqref{line:indices} with $C=C_0$.
In particular put
\[
 \ell=C-m(C),\quad L=\lceil\ell\rceil,\quad
 m_*=\lfloor M_*\rfloor,\qquad
 V=\bigoplus_{L\le j\le m_*}k_F T^j .
\]
An empty sum means zero. For active powers $I\ge k\ge p$
of $p$, set
\[
 P=I/k,\quad a_i=(C+E_i)/i,\quad N_{Ik}=I(a_I+a_k-C),
                     \qquad E_1=0 .
\]
We denote by $\Phi_{Ik}$ the individual additive factors
of \eqref{line:kappa}, with input in $V$ in place of the
logarithmic derivative. Thus the diagonal term includes
the multiplier $-1/2$. The only possible digits $l$ are
\begin{equation}\label{exh:digits}
       l\le N_{Ik},\qquad l\equiv n(1+P)\pmod I .
\end{equation}
Here and below, by a digit we mean the restriction of an
additive character to the indicated direct summand.
\end{definition}

\begin{lemma}[Bounds for the support]
The support satisfies
\begin{align}
 N_{Ik}-C &\le (P-1)A-(I-P)(C-2A),\label{exh:N}\\
 N_{Ik} &\le C+E_P .\notag
\end{align}
\end{lemma}
\begin{proof}
For the first inequality use $E_h\le(h-1)A$ in the two
terms. When $E_P<(P-1)A$ it is at least $\min(w,D)$,
where $D=v(p)$, and $N_{Ik}\le M_I<\min(w,D)$.
In particular both bounds by $C+(P-1)A$ and by $C+E_P$
are strict for $C>2A$.
\end{proof}

\begin{lemma}[Changing the prime]
A perturbation $\beta\mapsto\beta+X_0$ with $v(X_0)\ge-J$,
$L\le J\le m_*$, preserves the chain. Matched Laurent series
change by a relative term of grade at least $n-J$.
\end{lemma}
\begin{proof}
Write $\partial=T\,d/dT$, $t(y)=\partial y/(ny)$, and
$P_2(f)=f-f^2/2$. Use residue series with coefficient lifts
when evaluating at $\tau$. A change $\beta\mapsto\beta+X_0$
with $v(X_0)\ge-J$, $L\le J\le m_*$, changes the prime
$\tau$ to $\tau'=\varpi_F^R(\beta+X_0)^{j_0}$.
The initial is unchanged. A matrix shifting the entire
chain by one with invertible initial has Eisenstein
characteristic polynomial. Indeed its $d$-th power
has shift $d$, and its reduction on one period is a
single nilpotent block, with determinant of valuation one.
Thus the new field and its powers give the same chain.
With $g=n-J$ the relative change of every matched Laurent
series is of grade at least $g$, by expansion, including
negative powers. We have $2g>n$ and $g>M_*$.
\end{proof}

\begin{lemma}[Prescribing a change of discrepancy]
For any character $\Psi$ supported as in \eqref{exh:digits}, one
can multiply the discrepancy by $\Psi(t(1+f))^{-1}$ by perturbing
the coefficient. The perturbations may be made simultaneously.
\end{lemma}
\begin{proof}
A character $\Phi$ on $V$ supported through $J$ can be
represented by $X_0$ as above with
\[
                 \psi_F(\tr(X_0f(\tau)))=\Phi(f).
\]
Indeed the trace pairing is perfect between opposite graded
pieces of the matrix order, and one successively specifies
the values starting at $J$. Carries of digits do not affect
this pairing since $J<D$. For an increment $f$ starting at
$L$ put
\[
 \mathcal D_\beta(f)=
 \theta(1+f(\tau))\,\psi_F(-\tr(\beta P_2(f(\tau)))) .
\]
Terms above $m_*$ in $f$ are allowed. We have
\begin{equation}\label{exh:change}
 \frac{\mathcal D_{\beta+X_0}(f)}{\mathcal D_\beta(f)}
     =\Phi\big(P_2(f)+f^2t(1+f)\big)^{-1}.
\end{equation}
Indeed $z=f(\tau')-f(\tau)$ has grade at least $L+g>n/2$,
so the value of $\theta$ on the quotient is given by its
strict trace rule. Cyclically permuting factors, the difference
of the trace arguments is the trace of
\[
             -X_0P_2(f)+\beta z f^2/(1+f)
\]
modulo the additive kernel. All multiple insertions have
positive resulting grade. The single insertion in the
second term becomes $j_0 X_0(\partial f)f^2/(1+f)$ under
trace, proving \eqref{exh:change} since $j_0=-1/n$ in
the residue field. For the new field the entire group in
the definition of the minimal character agrees with the old
one, since matched principal units differ by a strict element.

For a character $\Psi$ supported as in \eqref{exh:digits}
we can thus multiply the discrepancy by $\Psi(t(1+f))^{-1}$.
For $P>1$ take $\Phi=\Psi$. Indeed
\[
 P_2(f)+f^2 t(1+f)=(1-\partial/n)P_2(f)+t(1+f)
\]
and $l\equiv n\bmod p$ on this support. For $P=1$ take
$\Phi=\Psi\circ(\partial/n)$, since $N_{II}\le C<3L$.
The formula is additive in the perturbing matrices, so we
can make all the changes simultaneously.
\end{proof}

\subsection{Bounds for changes of the projected characters}
For a perturbation associated to $(I,k)$, with last occupied
grade $J$ in \eqref{exh:digits}, put
\[
                  \lambda=(C+E_P-J)/P.
\]
By \eqref{exh:N} this number is nonnegative. Equality requires
\begin{equation}\label{exh:zero}
 C=2A,\qquad J=(1+P)A,\qquad
 E_I=(I-1)A,\quad E_k=(k-1)A,\quad I\mid n-A .
\end{equation}
Indeed equality cannot occur for $E_P<(P-1)A$, and
$1+P$ is prime to $p$. To measure changes of the field write
\[
 Q_\tau(Z)=\tau^{-d}f_\tau(\tau(1+Z)),\qquad
       t_h=v([Z^h]Q_\tau)
\]
for the characteristic polynomial $f_\tau$ of the prime.
The greatest relative displacement gives
$t_h\ge w-(h-1)A$ by multiplying out the linear factors.

\begin{lemma}[Bounds after a change of polynomial]\label{exh:bounds}
The changed polynomial satisfies the same lower bounds.
The initial coefficient at equality is unchanged for $h>P$,
and also for every $h$ if $\lambda>0$. In the latter case
$w,A$ are unchanged and, for any active pair $i\ge j$,
the projected characters on $V$ change only in grades
\[
                              l\le N_{ij}-i\lambda .
\]
For a sum of positive changes one may use the least $\lambda$.
\end{lemma}

\begin{proof}
Write $s_h(z)$ for the elementary coefficients, without sign.
The variation of $s_h(\tau)$ starts at $h+g$, and terms with
two or more insertions have grade $\ge h+2g>h+w$. The sum
of the terms with one insertion is
\[
 j_0\sum_{a=1}^{h}(-1)^{a-1}s_{h-a}(\tau)
             \tr(X_0\beta^{-1}\tau^a).
\]
This follows by taking the linear term of
$\det(1+Y\tau')/\det(1+Y\tau)$ and cycling under the trace.
If $P>1$ the trace has grade $>a+w$ unless
$a\equiv nP\bmod I$. To see this, multiply by any ground
scalar of grade at least $-a-w$. Its product with
$\beta^{-1}\tau^a$ starts at grade at least $C\ge L$.
Through $J$ all exponents are congruent to $a+n\bmod I$
by the support of ground scalars and the unit part of
$\beta$ through $M_I$. Now apply \eqref{exh:digits} and
trace duality on ground scalars.

In the exceptional congruence $P\mid a$. If $P\nmid h$,
$h-a$ has the same $p$-part $p^{v_p(h)}$ as $h$, and
the orbit trace bound for $s_{h-a}$ gives the strict
inequality in
\[
          v\big(s_h(\tau')-s_h(\tau)\big)
                   \ge h+w-(p^{v_p(h)}-1)A\qquad (0<h<d).
\]
Otherwise use $g\ge w-(P-1)A$, strict when $\lambda>0$.
This also treats $P=1$. In the Taylor coefficient of index
$a>0$ arising from the term of degree $d-h$, use this bound
if $a\ge p^{v_p(h)}$. For a smaller $a$ the binomial
coefficient is divisible by $p$, and $D+g>w$ suffices.
For $a>P$ even the bound by $g$ is strict. The unit changes
in $\tau^{-h}$ have relative grade at least $g$ and satisfy
the same estimates, using the orbit bound for $s_h$.
The leading monic term is unchanged. This proves the
assertion on the polynomial, including the stability of the
different and the last side of the Newton polygon in the
strict case.

Suppose $\lambda>0$. For an active $i$ put $u_i=(w-E_i)/i$
and fix $0\le a\le M_i/i$ with $a<\lambda$. First, the trace
characters agree on matched series from grade $-w-a$.
For $P=1$ use $g-w-a=\lambda-a>0$. For $P>1$, only
the single insertion can matter. For a series $z$ it gives
the trace against $j_0X_0\beta^{-1}\partial z$. Its argument
after $X_0$ starts at $C-a\ge 2\ell$, since
$a\le m(C)-\ell$. Exponents of $z$ visible in this trace
are multiples of $P$ by the support just used. Their Euler
derivatives vanish modulo $p$.

Next, for matched $z,z'$ of grade $t\ge-u_i-a$, the phases
of $s_i(z)$ and $s_i(z')$ agree. We have
\[
       it+w\ge i\ell-C>D_i,\qquad it+2g>0 .
\]
In the single insertion formula the terms with index $h<i$
involve $s_{i-h}(z)$, so have grade at least $it+g+w-D_i$
by the orbit bound, as $p^{v_p(i-h)}\le i/p$.
The remaining trace is against
$j_0 X_0\beta^{-1}z^{i-1}\partial z$, up to sign.
If $P=1$ or $i>P$, use $it+g\ge i\ell-J>0$, since
$J<C+(P-1)A$ and $D_i\ge(P-1)A$ when $i>P$.
For $i=P>1$ use $it+g\ge C+E_i-J-ia>0$.
For $i<P$ the argument after $X_0$ starts at $i\ell$ or
higher. The visible exponents in $z^{i-1}\partial z$ are
multiples of $P$, thus of $pi$. They vanish by
\[
            [T^{ih}](z^{i-1}\partial z)
                         =h\big([T^h]z\big)^i
\]
in residue series. Indeed first differentiate the $i$-th
power of a Laurent polynomial over the integers, cancel $i$
there, and then reduce and truncate.

By duality in the defining equation of $r_i$, the adjoints,
matched in the prime coordinates, differ in grade
$>-w+u_i+a$. In using the first trace comparison here the
product $r_i z$ has grade at least $-w-a$. Digit products
may be matched to this precision since $a<D$, so carries
lie in the trace kernel. For a digit $l\le N_{ij}$ with
$a=(N_{ij}-l)/i<\lambda$ use this conclusion on both
adjoints, since $a\le\min(M_i/i,M_j/j)$. The unperturbed
argument of the trace character in the projection has grade
at least $-w-a$. The projected root itself matches to the
required precision since $g>M_*$ and the unit series are
identical through that bound. Thus the two characters agree
at $l$. Larger digits than $N_{ij}$ contribute nothing.
All estimates for one insertion apply separately to the
summands of a sum. For two insertions take twice the
smallest relative grade $g$, still greater than $n$.
\end{proof}

\subsection{Intrinsic Taylor coefficients}\label{exh:face}

\begin{lemma}[The minimum in the original field]
In the original field put $R_0=C/2$. We have
\begin{equation}\label{exh:min}
             \min_{1\le h\le d}(t_h+hR_0)=n-R_0 .
\end{equation}
\end{lemma}
\begin{proof}
The polynomial $Q_\tau$ has roots the relative displacements and
$0$, so its valuation at weight $R_0\ge A$ is $w+R_0$.
The largest minimizing index is one if $C>2A$, and $e$
if $C=2A$. In the latter case put $U=n-A=w+A$.
We have $e\mid U$. In fact $t_e=U-eA$ is attained by
a monomial of degree divisible by $e$ in $f_\tau$.
The valuations of the individual Taylor terms have distinct
residues modulo $d$ among the positive degrees. If the
attaining degree $j$ were not divisible by $e$, the unit
binomial at $p^{v_p(j)}<e$ would give
$t_{p^{v_p(j)}}\le t_e$, contradicting the lower bound.
Since the grade from $j$ is divisible by $e$, this proves
the claim, and in particular $p\nmid A$.
\end{proof}

\begin{lemma}[Preservation of the minimum]
A simultaneous correction of the additive components of $\kappa$
can be chosen to preserve \eqref{exh:min} and its largest
minimizing index. The new coefficient satisfies the quadratic
character rule from grade $L$.
\end{lemma}
\begin{proof}
Make a single change by the inverses of all the additive
components of $\kappa$ on $V$ as in \eqref{exh:change}.
Write $\beta^\flat$ and $\tau^\flat$ for the resulting
coefficient and prime. Since $\mathcal D_\beta(f)=
\kappa(1+f(\tau))^{-1}$, the new coefficient has the
quadratic character rule on its field from grade $L$.
We shall show that \eqref{exh:min} and the largest
minimizing index still hold after this change. For $C>2A$
this follows from Lemma~\ref{exh:bounds}. Take $C=2A$.

For powers $h$ of $p$ with $h\mid U$, $1\le h\le d$, put
\[
           v_h=A-U/h,\qquad S_h=\overline{s_h(\tau^{v_h})},
\]
and set $S_h=0$ for the remaining powers. These expressions
are integral by the orbit bound since $hv_h+w=(h-1)A$.
The exact trace conductor gives $S_1\ne0$, by testing the
single residue grade at $-w$. A nonzero $S_h$ with $h>1$
forces $E_h=(h-1)A$. Moreover
\begin{equation}\label{exh:vanishing}
                          S_h=0\qquad (h>e).
\end{equation}
Indeed in the orbit estimate for a subset of size $h$
the orbit size on embeddings just before the last break
is $e<h$. The upper bound by $h$ times the orbit size on
subsets is strict on an interval of positive length.
Integration gives $w-d r_B<(h-1)A$ for each stabilizer
field, where $r_B$ is its wild different divided by its
ramification index.

For a term of weight zero in \eqref{exh:zero}, take $h=I,k$.
The residue of the adjoint $r_h$ at grade $-w-v_h$
is $-S_h^{1/h}/S_1$, allowing zero. Indeed applying the
adjoint formula to $y\tau^{v_h}$ pairs $S_1$ times this
residue with $y$ against $-S_h y^h$ under absolute trace.
The formula applies since $(h-1)A>D_h$.

For the input $yT^{(1+P)A}$ the projected root has residue
$-(b^{1+P-I}y)^{1/I}$ at grade $n-(1+P)U/I$.
The two adjoints and this root have combined grade $-w$.
Thus before inverting the components, the matrix functional
at this digit is $y\mapsto\psi_0(x_P y)$, where
\begin{equation}\label{exh:digit}
           x_P=\sum_{\substack{I=Pk\\ k\ge p}}
                   b^{1+P-I} S_I S_k^P/S_1^I .
\end{equation}
The sum here and below uses powers of $p$. Indeed the minus
in the projection cancels the sign of the root, and one raises
the residue trace argument to the $I$-th power. In the
diagonal term the derivative contributes $2A/n=2$ and
cancels the denominator. Conversely every nonzero term of
\eqref{exh:digit} has the stated support by $I\mid U$ and
equality in the bounds for $E_I,E_k$. These equalities give
$N_{Ik}=(1+P)A>0$ and hence activity of both indices.
By \eqref{exh:vanishing} every contributing $P$ satisfies
$P\le e/p$. Remove any zero digits before choosing the matrices.
Lemma~\ref{exh:bounds} now preserves the minimum and its
largest index $e$, even if the new different has changed.
\end{proof}

\begin{lemma}[Intrinsic depths]\label{exh:intrinsic}
The numbers $C,w,A$ are common to all the original
presentations. In the case $C=2A$ so are $e$ and the residues
\[
 Z_h=\overline{s_h((\tau^\flat)^{v_h})}\qquad
                  (h\text{ a power of }p,\ 1\le h\le e).
\]
They satisfy $Z_h=S_h+x_h/b$.
\end{lemma}
\begin{proof}
Consider two corrected coefficients with the same simple
character, using the larger depth $J_0$ of their two
quadratic rules. We can make them equal modulo
$\mathfrak P^{1-J_0}$ by conjugations preserving $\theta$.
Indeed, starting at $j=\lfloor n/2\rfloor$ and proceeding
down to $J_0$, suppose they differ in $\mathfrak P^{-j}$.
For a field increment of grade $j$ compare with the matched
increment in the other prime. Its difference starts at $n$,
hence the strict rule for the quotient cancels exactly its
linear contribution to the quadratic phase. The remaining
grade $-j$ discrepancy annihilates the field line of grade
$j$ by the two quadratic rules. This annihilator is the image
of commutation with the initial coefficient on degree $n-j$.
Indeed each graded matrix piece has dimension $d$ and the
commuting piece has dimension one by the single cyclic shift
of step $-n$ modulo $d$. The trace pairing with the opposite
degree is perfect. Conjugation by $1+\mathfrak P^{n-j}$
with a suitable initial removes this difference. It preserves
$\theta$, since on field units the first commutator pairs
trivially by cyclicity, and all subsequent terms for a
principal unit have grade at least $2(n-j)+1>n$. On strict
increments even the first has grade greater than $n$.

The resulting relative precision $n-J_0+1$ exceeds
$n-\max R_0$. The Taylor polynomials therefore agree at
weight $\max R_0$ through $n-\max R_0$, by expansion of
each minor and of the powers of the primes. Since
$x+\min_h(t_h+hx)$ is strictly increasing, \eqref{exh:min}
determines the same $R_0$ on both sides, with the same
largest index. This identifies $C,w$ and separates the
strict case from equality. In the strict case the relative
precision exceeds $w+A$, so it preserves the last side and
thus $A$. In the equality case it exceeds $U=w+A$.
The powers $v_h$ are integral by $e\mid U$, and
$hv_h\ge-w$. Hence the residues are intrinsic once
integrality is established.

Compute the change of $s_h(\tau^{v_h})$ at the original
field. Two insertions vanish since $hv_h+2g>0$. In the
single insertion terms of index $<h$, for $h>1$, the orbit
gain is at least $w-(h/p-1)A$, giving grade at least
$g+(h-h/p)A>0$. The last trace has argument after the
perturbing matrix equal to
\[
             j_0 v_h\beta^{-1}\tau^{hv_h},
\]
of grade $(1+h)A$ or greater. A perturbation with $P<h$
does not contribute. For $P>h$ the exponents lie in the class
$n+hA-U=(1+h)A\bmod I$ through the needed precision
by Lemma~\ref{line:support}. For this class to contribute
one needs $(1+h)A\equiv n(1+P)\bmod I$. Since
$h<P$, reduction modulo $ph$ excludes this by $e\mid U$,
$p\nmid A$ and $ph\mid e$. Thus this exclusion also works
for positive changes, for which $I\mid U$ need not hold.
At $P=h$ only the digit of weight zero can remain. When
it occurs $ph\mid U$, so $j_0 v_h=-1$ in the residue field.
Since the change uses the inverse in \eqref{exh:digit},
the trace contributes $x_h/b$. More explicitly one tests
first against ground scalars of positive valuation. They
raise the matching top digit and preserve exclusion of the
other exponents since their grades are multiples of $d$ and
their unit series have the required support. This shows
integrality. Testing against all residue scalars now gives
$Z_h=S_h+x_h/b$.
\end{proof}

\subsection{The finite symplectic bound}
Continue with $C=2A$. Let $\mathcal F$ be Frobenius over the
algebraic closure of the residue field. Use the skew Laurent
ring with $\mathcal F a=a^p\mathcal F$ and the involution $*$
fixing scalars and sending $\mathcal F$ to $\mathcal F^{-1}$.
Let $R_1$ be the self-adjoint element with coefficients
$Z_h/b^h$ at $\mathcal F^{\log_p h}$ for $1\le h\le e$
and zero at higher exponents. By Lemma~\ref{exh:intrinsic}
and \eqref{exh:digit},
\begin{equation}\label{exh:factor}
 R_1=L_1(bS_1)^{-1}L_1^*,\qquad
         L_1=\sum_{h\le e} S_h\mathcal F^{\log_p h}.
\end{equation}
Indeed at the exponent for $P$ the summand with $k=1$
gives $S_P/b^P$ and the others give $x_P/b^{1+P}$.
The highest exponent $l$ of $R_1$ is that of $L_1$ since
$S_1\ne0$, so $0\le l\le s$.

\begin{lemma}[The number of tuples]\label{exh:bound}
There are at most $\prod_{j=1}^l(p^j+1)$ possibilities
for the tuple $(S_h)_{h\le e}$.
\end{lemma}
\begin{proof}
For a Laurent operator $D_1$ let $C_{D_1}(x,y)$ denote the
additive Laurent expression with zero constant satisfying
\[
  C_{D_1}(x,y)^p-C_{D_1}(x,y)=xD_1(y)-D_1^*(x)y .
\]
For $a\mathcal F^j$, $j>0$, take
$\sum_{i=1}^j(a x y^{p^j})^{p^{-i}}$, for a scalar take
zero, and for an adjoint take the negative transpose.
These expressions verify the formula and uniqueness follows
since the kernel consists of constants. Consequently
\[
 C_{AB}(x,y)=C_A(x,By)+C_B(A^*x,y).
\]
On $\ker R_1$ the form $C_{R_1}$ is alternating with values
in $\mathbb F_p$. This kernel has dimension $2l$ over
$\mathbb F_p$, by applying $\mathcal F^l$ to obtain a
separable additive polynomial of degree $p^{2l}$.
For nonzero $x$ and $l>0$ the least Frobenius exponent
of $y$ in the form is $-l$, with nonzero coefficient,
and the greatest is at most $l-1$. Raising to the $p^l$-th
power gives too small a degree for vanishing on the kernel.
Thus the form is nondegenerate.

By the composition formula and \eqref{exh:factor},
$\ker L_1^*$ is isotropic and has dimension $l$, hence is
Lagrangian. Equal kernels give proportional separable
polynomials after applying $\mathcal F^l$. Thus a second
possibility for $L_1$ with this kernel has the form $L_1 z$
for a nonzero scalar $z$. Its constant is $S_1 z$, and
substitution in \eqref{exh:factor} gives $z=1$ by
cancellation in the skew ring. The number of Lagrangians
gives the assertion, also for $l=0$.
\end{proof}

\subsection{Uniqueness at a fixed residue solution}
We return to the original fields and coefficients. Use primes
related to the respective coefficients by the same monomial.
All comparisons of series in this paragraph refer to those
prime coordinates.

\begin{lemma}[Rigidity of the presentation]\label{exh:rigid}
Two presentations giving the same simple character as above
are isomorphic on the inducing fields with their principal
characters if $C>2A$. At $C=2A$ the same conclusion holds
when their tuples $(S_h)$ coincide.
\end{lemma}
\begin{proof}
We first record consequences of agreement of two coefficients
modulo $\mathfrak P^{1-L}$, without assuming equality of
simple characters. Set
\[
      g=n-L+1,\qquad a=g-w=C-L+1>m(C)\ge C/2.
\]
Then $a>A$, $2g>n$ and $g>M_*$. For each active $i$, put
$u_i=(w-E_i)/i$ and $\delta_i=M_i/i\le m(C)-\ell$.
Trace characters agree on matched series from grade
$-w-\delta_i$, since $a>\delta_i$. For the $i$-th elementary
functions on a matched input of grade $t\ge-u_i-\delta_i$
the difference has grade at least
\[
                it+g\ge i\ell-L+1>0 .
\]
Thus the adjoints match to precision $>-w+u_i+\delta_i$
by duality, as in Lemma~\ref{exh:bounds}. The projected roots
match because $g>M_*$. It follows that all projected characters
agree on $V$ and that the corrections agree on all matched
principal units. Indeed the same estimates for a digit $l>0$
use only $(N_{ij}-l)/i\le\min(\delta_i,\delta_j)$ when
$l\le N_{ij}$. The statements remain valid if one matches
principal arguments by a polynomial of degree less than $d$
in the two coefficients, by the split powers basis and
$g>M_*$. These comparisons also hold for intermediate
coefficients with the same $w,A$ and the same bounds on
their Taylor coefficients.

Start now with the common character. Write $\beta,\beta'$
for the two original coefficients. On the field groups
above $m_*$ from grade $L$ both quadratic rules are
uncorrected. Apply the graded commutator argument of
Lemma~\ref{exh:intrinsic}. If $m_*<L$, the desired precision
is reached. Otherwise we may suppose
$\beta'-\beta\in\mathfrak P^{-m_*}$.
Consider the ratios of corresponding $\Phi_{Ik}$ on $V$.
Their digits of weight zero are trivial by the hypothesis
on the tuple and the computation of each summand in
\eqref{exh:digit}. If any ratio is nontrivial, let $\lambda>0$
be the least weight of a nontrivial digit among all ratios.
Apply \eqref{exh:change} to $\beta$ with these ratios
in the direction $\Phi_{Ik,\beta'}/\Phi_{Ik,\beta}$.
This gives a coefficient $\beta''$ with
$\mathcal D_{\beta''}=\mathcal D_{\beta'}$ on the matched
series. Lemma~\ref{exh:bounds} preserves the different,
the displacement and the support bounds. For the latter,
the Taylor lower bounds again exclude exponents not divisible
by $i$ through $M_i$, by the same unit binomial argument
as for the original prime.

Subtracting the two versions of \eqref{exh:change} gives
\begin{equation}\label{exh:ann}
 \psi_F(\tr((\beta'-\beta'')f(\tau)))=1
                                      \qquad(f\in V).
\end{equation}
Indeed $f\mapsto P_2(f)+f^2t(1+f)$ is bijective on $V$ by
successive coefficients, with linear term $f$.
Use this annihilation to conjugate $\beta'$ into agreement
with $\beta''$ modulo $\mathfrak P^{1-L}$ by the same
graded commutators. At grade $-j$ the initial of the field
is the same one as for $\beta$. The conjugation preserves
\eqref{exh:ann}, since the first commutator with $\beta$
pairs trivially with its field and all remaining terms have
grade at least $n-2m_*>0$. Thus each projection of $\beta''$
on $V$ agrees with that of $\beta'$ by the first paragraph.
In this comparison it suffices to define the adjoints on
the tested ideals $t\ge-u_i-\delta_i$. Their existence
there follows by matching with $\beta'$ and the strict
inequalities in that paragraph. No normal closure condition
on the intermediate field is needed.

By Lemma~\ref{exh:bounds}, however, the change of a projection
at $i,j$ is supported only through $N_{ij}-i\lambda$.
Each changed digit therefore has weight at least
$i\lambda/(i/j)=j\lambda\ge p\lambda$. This contradicts
the choice of $\lambda$. All ratios are trivial, and
\eqref{exh:ann} with $\beta''=\beta$ gives the desired
precision by conjugation.

Let $Z=\beta'-\beta$ after this conjugation. The characteristic
polynomial of $\beta$ at $\beta'$ has grade at least $-dn+g$
by expansion, since $v(Z)\ge-n+g$. In evaluating at a field
root for $\beta'$ choose a closest root of the old polynomial.
The sum of the valuations of the differences to the other
roots is at most $-(d-1)n+w$, by comparison with the closest
root and the different of the prime. Indeed $\beta$ has the
same relative displacements as the prime because $p\nmid n$.
The closest difference thus has grade $\ge-n+a$ with $a>A$.
Krasner's lemma identifies the two fields over $F$.
In $K$ write the transported second coefficient as
$\beta+\Delta$, $v(\Delta)\ge-n+a$.

It remains to identify the characters under this isomorphism.
With $T$ of weight $n$ compare
\[
 \det(1-T Z(1-T\beta)^{-1})
       =\Nr_{K/F}\big(1-T\Delta/(1-T\beta)\big).
\]
Both members are the quotient of the characteristic
determinants. Terms with two or more $Z$ on the left have
weight $>n$. On the right the terms of degree $i$ in $\Delta$
have weight at least
$ia+w-(p^{v_p(i)}-1)A$ by the orbit estimate on conjugate
products. The same bound holds coefficientwise for series,
by applying the orbit trace to each subset before expanding
the product. For $2\le i<p$ use $2a>C$ and for $i\ge p$
use $ia-(i-1)A>C$, which follows from
$a>(C+(p-1)A)/p$ and $a>A$. Thus the linear terms agree
through weight $n$. Comparing the coefficients of $T^{j+1}$
and using the split powers basis gives
\begin{equation}\label{exh:linear}
     \psi_F(\tr(Z z_0))=\psi_K(\Delta z_0)
                                      \quad(z_0\in\mathcal O_K).
\end{equation}
Indeed the coefficient error has valuation $>-jn$ in
chain grades and the multiplier of $\beta^j$ in $z_0$ has
valuation at least $jn$.

Take $y=f(\beta)\in\mathfrak p_K$ with $\deg f<d$ and
put $z_0=\beta f'(\beta)/(1+y)\in\mathcal O_K$.
The quotient of the second inducing character at $1+f(\beta')$
by the first at $1+y$ is the left hand side of
\eqref{exh:linear}. In fact the corrections cancel by the
first paragraph, and the quotient of the two matrices lies
in the strict group. The linear insertion in this quotient
gives precisely the trace displayed after cycling, since
$2g>n$. In $K$ the quotient of the transported second
character at $1+f(\beta+\Delta)$ by its value at $1+y$
is the right hand side of \eqref{exh:linear}. The ratio
of arguments has depth at least $1+a>C/2$, so its linear
rule applies, and $2a>C$ eliminates the higher terms and
permits the coefficient $\beta$ there. Comparing proves
equality of the principal characters.
\end{proof}

\begin{proposition}[Injectivity after tame preparation]\label{exh:inject}
On the totally ramified preparation suppose that every
minimum presentation of each of two arithmetic wild classes
gives the same conjugacy class of minimal simple characters
with their chains. Then the arithmetic wild classes coincide.
\end{proposition}
\begin{proof}
In the strict case this follows from Lemma~\ref{exh:rigid},
since the principal character determines the restriction
of the induction to wild inertia by Mackey decomposition
and local reciprocity. At equality the upper bound of
Lemmas~\ref{exh:bound} and~\ref{exh:rigid} on the total
number of inducing pairs, up to isomorphism with principal
character, is at most $\prod_{j=1}^s(p^j+1)$. But each
arithmetic wild class accounts for at least that many
by Lemma~\ref{exh:systems}. Distinct classes could not
share a pair, by the same restriction argument. This proves
the proposition.
\end{proof}

\section{Separating a summand of least slope}\label{sep:sec}

Let $p$ be odd. Use $\psi_F$ of conductor one and its trace
extensions. If $f$ is a nonzero complex-valued function without
zeros on an abelian group put
$\nabla_\xi f(\chi)=f(\chi\xi)/f(\chi)$.
We first bound the order of difference necessary to remove
summands of larger slope. We then show that for the summand of
least slope such differences still determine the simple character
from the lower character twists.

\subsection{A bound independent of the testing field}

\begin{lemma}[Vanishing of higher differences]\label{sep:bound}
Let the slopes $u$ of $Z$ be strictly greater than $t_*>0$.
Choose an integer $h\ge2$ with
\[
                   h>1+\max_u\frac{u}{u-t_*}
\]
when $Z\ne0$. For every finite tame $L/F$ of ramification
index $e$, all $h$-fold differences of
$\chi\mapsto\Delta_L(Z|_{W_L}\otimes\chi,\psi_L)$
on the group $\Sw_L\chi\le e t_*$ are identically one.
\end{lemma}
\begin{proof}
By multiplicativity take one irreducible constituent over $L$,
of slope $eu$. An unramified normalization to finite image
contributes a constant since the tensor keeps its rank and
slope. In a finite Galois quotient let $A$ be the last group
acting nontrivially on this constituent, taking the quotient
faithful. Choose a weight $\lambda$ on $A$ and pass to its
stabilizer. In the stabilizer modulo $\ker\lambda$, the image
$A_0$ is central. Apply Brauer induction to the weight space
and project to this central character. An induction of a line
from $H$ contributes zero if the characters disagree on
$H\cap A_0$. Otherwise its projection is induction from $HA_0$
of the extension prescribed on $A_0$, by induction in stages.
Restoring the stabilizer induction gives a signed sum of
inductions from subgroups containing $A$, with lines nontrivial
on $A$.

For an inducing field $D$ the line $\theta$ has Swan conductor
$a=\Psi_{D/L}(eu)$ by the subgroup theorem. The test characters
restrict with Swan conductor at most
$b=\lfloor\Psi_{D/L}(et_*)\rfloor<a$. Convexity gives
$a/(a-b)\le u/(u-t_*)$. The constants in \eqref{intro:lambda}
do not vary. Changing the additive character to one of conductor
one contributes at most a character times a constant. It suffices
to prove the assertion for the line over $D$, absorbing the
origin of the differences in $\theta$.

Take $j=\lceil a/2\rceil$. There is a coefficient $B$ of
valuation $-a$ with
\[
 \theta(1+x)=\psi_D(B(x-x^2/2))\qquad (v_D(x)\ge j).
\]
Indeed $x\mapsto x-x^2/2$ identifies the multiplicative
increments with the additive ideal modulo depth $a+1$,
since $3j>a$ and $p$ is odd. For the directions $\xi_i$
choose coefficients $c_i$ of valuation at least $-b$ such
that $\xi_i(1+x)=\psi_D(c_ix)$ on this same group. This is
possible since $2j>b$. For a subset $S$ put $\xi_S=\prod_{i\in S}\xi_i$,
$c_S=\sum_{i\in S}c_i$. Then
\begin{equation}\label{sep:line}
 \frac{\Delta_D(\theta\xi_S)}{\Delta_D(\theta)}
   =\xi_S(B)^{-1}(\theta\xi_S)(1+c_S/B)^{-1}\psi_D(c_S).
\end{equation}
Indeed in the Tate integral over the shell of valuation $-a$,
averaging over $U_D^{\lfloor a/2\rfloor+1}$ leaves the coset
$(B+c_S)U_D^j$, by additive orthogonality. On this coset the
linear terms cancel and the remaining phase is
$\psi_D(Bx^2/2)$, the same as for the denominator. The shell
volumes also agree. This proves \eqref{sep:line}, including
the midpoint when $a$ is even.

The linear terms in the alternating product cancel. Put
$Y_i=c_i/B$. The alternating product of $1+\sum_{i\in S}Y_i$
is congruent to one modulo $\prod_iY_i$ in the formal power
series ring, since setting any variable to zero cancels opposite
faces. Its depth is at least $h(a-b)>a$. For the value of
$\xi_i$ one uses the face containing $i$, of depth at least
$(h-1)(a-b)>b$. Thus the product is one. This proves the
assertion for all the inducing terms.
\end{proof}

\subsection{The determinant test}

\begin{definition}[The two minimal characters]
Let $d>1$ be a power of $p$, $t=n/d>0$, $p\nmid n$. For $i=1,2$
let $B_i$ be an element of a totally ramified extension
$E_i/F$ of degree $d$ with $v_{E_i}(B_i)=-n$, also denoting by
$B_i$ its matrix of multiplication. It generates $E_i$.
Let $\eta_i$ be the restriction to $U_{E_i}^1$ of a minimal
simple character for $B_i$. It is trivial beyond order $n$.
The simple character is specified on
\[
 H_i=U_{E_i}^1 U_{\mathfrak A_i}^{\lfloor n/2\rfloor+1}
\]
by $\eta_i$ and by $1+x\mapsto\psi_F(\tr(B_ix))$
on the second factor, where $\mathfrak A_i$ preserves the
ideal chain. This is the minimal case of \cite[\S3.2]{BK}.
On tame extension extend the matrices by scalars and pull
$\eta_i$ back by the field norm.
\end{definition}

\begin{definition}[The predicted ratio]
Let $H/F$ be finite unramified and $L=H(\rho)$,
$\rho^Q=\varpi_F$, with $Q$ a prime different from $p$.
Use $v$ extending $v_F$. Write
$P_i(Z)=\det(B_i+Z)$ and, for a character $\chi$ of Swan
conductor $l<Qt$ with coefficient $c$ on the strict half, put
\begin{equation}\label{sep:prediction}
   R_i(\chi,c)=
       \chi(P_i(c))^{-1}\eta_{i,L}(1+c/B_i)^{-1}\psi_L(dc).
\end{equation}
Thus $v(c)=-l/Q$ and $\chi(1+x)=\psi_L(cx)$ for
$v(x)>l/(2Q)$.
\end{definition}

For the statement below use an unbounded
sequence of primes $Q$ and integers $l>0$ with
$0<Qt-l$ bounded and $Q\nmid l$. Allow every sufficiently
large unramified degree prime to $p$ at each such index.

\begin{lemma}[Detection of the simple character]\label{sep:class}
Suppose that for some fixed $h\ge1$ the alternating product
of $R_1/R_2$ on every $h$-dimensional cube of characters of
level $l$ is one. Here each vertex has the form
$\chi_0\prod_{i\in S}\xi_i$ with coefficient
$c_0+\sum_{i\in S}c_i$, using the linear restrictions of the
directions on the strict half. All vertices must have level
$l$, while a direction may have smaller level. Then the two
simple characters are conjugate. In particular it suffices
that the values in \eqref{sep:prediction} agree at all such
characters and coefficients.
\end{lemma}
\begin{proof}
Give $Z$ weight $-t$ and coefficients their valuation, taking
the minimum over terms. We first prove
\begin{equation}\label{sep:wt}
                 \operatorname{wt}(P_1-P_2)\ge-dt+t/2 .
\end{equation}
Write $c=\rho^{-l}$, $\delta=t-l/Q$ and
$z_S=z_0+\sum_{i\in S}z_i$ for integral $z_i$ over $H$, with
all $z_S$ units. Use coefficients $z_Sc$, extending the
characters on the strict half independently. Multiply every
vertex by the same character trivial on that half and divide
the identities. The other factors in \eqref{sep:prediction}
are unchanged. Thus character separation gives, with $D=P_1/P_2$,
\[
           \prod_S D(z_S c)^{(-1)^{|S|}}
                         \equiv1\pmod{v>l/(2Q)} .
\]
Suppose $a=dt+\operatorname{wt}(P_1-P_2)<t/2$. Every root
has valuation $-t$, so $a\ge0$. With the $z_i$ indeterminate
of weight zero, clear denominators in the alternating product
with $c$ replaced by $Z$ and subtract its denominator.
The resulting polynomial has weight $-2^hdt+a$. Indeed
scale $Z$ to weight zero in a valued extension and normalize
the two polynomials by the same multiplier to be monic.
For $a=0$ the reduced ratio is nonconstant with nonzero
constant term. A zero or pole in the variable $z_0$ from the
empty subset cannot cancel against the other translates, each
of which contains another independent variable. For $a>0$,
after division by an element of valuation $a$ the first
difference is governed by the alternating sum of translates
of a nonzero proper rational function. Its pole for the empty
subset likewise cannot cancel.

Choose residues in a sufficiently large unramified field
preserving this weight and the unit conditions. The degree
in $Z$ is at most $2^hd$. Take $Q>2^hd$. At $Z=c$ distinct
powers have distinct valuations modulo integers. The loss is
at most $2^hd\delta$, whereas every denominator factor has
valuation $-dt$ by its constant term. This contradicts the
congruence for large $Q$, proving \eqref{sep:wt}.

\subsubsection*{A trace formula}
Use the bases $1,B_i,\ldots,B_i^{d-1}$ to identify the two
spaces. They split the ideal chains with the same weights,
since the valuations are distinct modulo $\mathbb Z$.
The difference $A=B_1-B_2$ has only its last column nonzero.
For the coefficient at $B_i^j$ of that column
\eqref{sep:wt} gives valuation at least $-dt+t/2+jt$.
Subtracting the input weight $-(d-1)t$ gives filtration shift
at least $-t/2$. The determinant of a rank-one perturbation gives
\begin{equation}\label{sep:rankone}
            D(Z)-1=\tr((B_2+Z)^{-1}A).
\end{equation}
In the variable $X$ of weight $t$, for $g=1+$ terms of
strictly positive weight, define
\[
 \Phi(g)=\frac{\eta_1(g(B_1^{-1}))}{\eta_2(g(B_2^{-1}))}
  \psi_F\!\left(\tr
  \left(\frac{g'}{g}(B_2^{-1})B_2^{-1}A\right)\right).
\]
Use the same formula with the indicated extensions over $H,L$.
This function is multiplicative. For $v(c')=-l/Q$ one has
$v(D(c')-1)\ge t/2>l/(2Q)$. Applying the strict-half character
and \eqref{sep:rankone} gives
\begin{equation}\label{sep:norm}
   R_2(\chi,c')/R_1(\chi,c')
    =\Phi_L(1+c'X)=\Phi_H(N_{L/H}(1+c'X)).
\end{equation}
Indeed the trace argument is $c'(D(c')-1)$. The polynomial
norm is the product over the embeddings, so its logarithmic
derivative is the trace of the logarithmic derivative.
The same formula holds for unramified change. This computation
does not require separability of either $E_i/F$.

We specify two finite reductions. Terms of weight greater
than $t$ in a perturbation can be discarded. They evaluate
beyond the field character levels, and their contribution to
the logarithmic derivative multiplied by $B_2^{-1}A$ has
shift strictly greater than $t-t-t/2+t=t/2$, hence positive
trace valuation. Geometric expansions therefore suffice for
inverses. Also let $J$ be the product of the squares of the
characteristic polynomials of $B_i^{-1}$, of total degree $b$.
Reduction modulo $J$ preserves both evaluations and the
derivative at $B_2^{-1}$, by Cayley--Hamilton and the squared
factor. Since its roots have valuation $t$, the monic relation
for $X^b$ does not decrease weights. Nor does the expression
for $X^{-1}$ obtained using the constant term. Consequently
one may represent any perturbation in any block of $b$
consecutive positive powers starting at $K$ without weight
loss. Multiply by $X^{-K}$, reduce, and multiply back by $X^K$.

\subsubsection*{Recovering all positive weights}
Choose the block so that the sum of the base-$p$ digits of
each $k-1$ in it is at least $h-1$. One can take
$K-1=u p^j$ with $p^j>b$ and $u$ of digit sum at least $h-1$.
For each $k$ choose $z_0,\ldots,z_{h-1}$ over $H$ with all
subset translates units and
\[
       B=\sum_{S\subset\{1,\ldots,h-1\}}(-1)^{|S|}z_S^{k-1}
                         \quad\text{a unit},
\]
where the sum includes the full subset. Indeed, writing the
power as a product of Frobenius powers in the residue field,
assign at least one factor to each direction. The resulting
monomial survives alternating summation, with nonzero
coefficient by the multinomial formula in each digit. These
finitely many open conditions can be met, with separate
choices, in one sufficiently large unramified extension.

Take $Q$ larger than the block. Given $z\in H$ with
$0<w=v(z)+kt\le t$, use as last direction the coefficient
\[
                    v_0=\frac{(-1)^{k-1}z}{QB c^{k-1}} .
\]
For large $Q$ one has $v(v_0)+t=w-(k-1)\delta>w/2$
and $v(v_0)>v(c)$, uniformly since $w\ge1/d$. Both groups of
vertices, with coefficients $z_S c$ and $z_S c+v_0$, are
allowed. By \eqref{sep:norm} the alternating product of
\[
              N_{L/H}\left(\frac{1+(z_Sc+v_0)X}{1+z_ScX}\right)
\]
has value one under $\Phi_H$. Its initial perturbation is
$zX^k$. In fact two occurrences of $v_0X$ have weight greater
than $w$. The linear part before alternating summation is
\[
  \sum_{i\ge1}(-1)^{i-1}z_S^{i-1}\Tr_{L/H}(v_0c^{i-1})X^i.
\]
The trace vanishes unless $i\equiv k\bmod Q$, since $Q\nmid l$.
The first possible index is $k$ and all later terms have
larger weight. This proves the assertion, without division by $k$.

Remove the terms of least weight of a given perturbation by
these products, using inverses modulo weights greater than $t$.
Reduce through the block again. The weights strictly increase
in $d^{-1}\mathbb Z$, so the process terminates. Thus
$\Phi_H=1$, and on ground polynomials this gives
$\Phi^{[H:F]}=1$. All its values have $p$-power order, so
$\Phi=1$.

\subsubsection*{Identifying the simple characters}
The two trace characters agree at shift $>t/2$ by the bound
on $A$. Write any principal field unit in the form
$g(B_i^{-1})$ with $g$ as above, by the powers basis. Put
$G(Y)=g(Y^{-1})$ and $1+Y_0=G(B_1)G(B_2)^{-1}$.
In a perturbation of positive weight each replacement of
$B_2$ by $A$ gains at least $t/2$, also for inverse powers
by the inverse series. Thus $Y_0$ has shift $>t/2$, which
identifies the two groups $H_i$ in both directions. Two or
more replacements give shift $>t$. Moving factors cyclically
under the trace for one replacement gives
\[
 \tr(B_2Y_0)\equiv
  \tr\!\left(B_2G'(B_2)G(B_2)^{-1}A\right)
  =-\tr\!\left(\frac{g'}{g}(B_2^{-1})B_2^{-1}A\right)
                                      \pmod{\mathfrak p_F}.
\]
Consequently $\Phi(g)=1$ says precisely that the value of
the first character on $G(B_1)$ equals that of the second,
evaluated on $(1+Y_0)G(B_2)$. This finishes the proof.
\end{proof}

\subsection{Removing the last tame character}
The following formulation makes the inputs on the summands
of least slope explicit. The larger slopes need no construction
by simple characters.

Let $Z_i=U_i\oplus W_i$ be semisimple, where $U_i$ are totally
wild of common degree $d>1$ and slope $t=n/d$ with $p\nmid n$,
and every slope of $W_i$ exceeds $t$. Fix $t_*>t$ strictly
below all those larger slopes. Assume that on the fields $L$
above the ratios
\[
 f_i(\chi)=\frac{\Delta_L(U_i|_{W_L}\otimes\chi)}
                       {\Delta_L(U_i|_{W_L})}
\]
are given by \eqref{sep:prediction} at the specified levels,
with data for which conjugacy of the simple characters implies
equality of the wild classes of $U_1,U_2$.

\begin{proposition}[Recognition at the smallest slope]\label{sep:least}
Under the preceding hypotheses, suppose that for
a character of level $j>Qt$ tame variation of the tensor evaluates
a tame twist at the inverse $d$-th power of its leading coefficient
modulo principal units. If the corresponding ratios for $Z_1,Z_2$
agree for $\Sw_L\chi\le Qt_*$ on all these fields, then $U_1=U_2$.
\end{proposition}
\begin{proof}
Lemma~\ref{sep:bound} shows that $f=f_1/f_2$ has all $h$-fold
differences one for a fixed $h$, uniformly in the fields.
Lemma~\ref{sep:class} gives $U_2=U_1\alpha$ for a tame character
$\alpha$. On each stratum of level $j>Qt$, $f$ now depends
only on the leading residue, by the assumed variation. Thus
$\nabla_\eta f$ is one there for $\Sw_L\eta<j$.

Choose $Qt<j_0<j_0+1<j\le Qt_*$ integral except for the two
end bounds, and choose $h$ directions of level $j$ with every
nonempty subset product of level $j$. This amounts to avoiding
finitely many hyperplanes in a sufficiently large residue field.
Taking the $h$-fold difference of $\nabla_\eta f$ at the identity
leaves only its value there. Hence $f(\eta)=1$ at every lower
level. Vary the leading residue at $j_0$. The residue character
of $\alpha_L$ has trivial $d$-th power, so is trivial. The norm
on residue units is the residue norm followed by the $Q$-th
power. Choosing $Q>q_F-1$ shows that $\alpha$ itself is
unramified. For $z=\alpha(\varpi_F)^{[H:F]}$ the two levels
give $z^{dj_0-Qn}=z^{d(j_0+1)-Qn}=1$ by unramified variation.
Since $(d,Qn)=1$, this gives $z=1$. Two relatively prime
unramified degrees give $\alpha=1$.
\end{proof}

\section{Descent and recognition for character twists}
\label{ld:sec}

Assume $p\ge11$. Let $d>1$ be a power of $p$. Fix $n>0$
prime to $p$ and put $t=n/d$. We use every finite tame
extension, with the characters obtained by trace from a
conductor-one character of $F$.

\subsection{The lower twists on a single minimal stratum}

\begin{lemma}[The single minimal stratum]
For a totally wild supercuspidal $\pi$ of normalized level $t$
take its presentation from Proposition~\ref{split:list}.
The first nonzero step has order $t$, hence degree $d$.
Subsequent steps have unchanged degree. The final coefficient
$B$ still has field valuation $-n$ and is minimal over $F$.
Write $E=F[B]$ and $\eta$ for the character of $U_E^1$
in the final simple character. The one-step prescription
with this $B,\eta$ gives the same strict character and
centered system.
\end{lemma}
\begin{proof}
On the strict group telescope
\eqref{split:strictchange} at degrees $>t/2$. At the half
the formula \eqref{split:op} for the first step uses the
final $B$, and the later half contributions are radical.
In particular its denominator on a field increment of
degree $t/2$ is the character itself. The closed quadratic
rule needed for the one-step prescription follows. All
these assertions hold in the extended presentation for a
tame base change by the norm and trace calculation following
Proposition~\ref{split:centered}.
\end{proof}

\begin{lemma}[The lower twist ratio]
Let $\chi$ have Swan conductor $l$ with $0<l<t$, and let $c$
be an ordinary coefficient for the strict half. Then
\begin{equation}\label{ld:ratio}
 \frac{\Delta_F(\pi\times\chi)}{\Delta_F(\pi\times\mathbf1)}
   =\chi(\det(B+c))^{-1}\eta(1+c/B)^{-1}\psi_F(dc).
\end{equation}
\end{lemma}
\begin{proof}
First choose $c$ for the closed quadratic rule, possible
by the argument of Lemma~\ref{sep:bound}. Theorem~\ref{pair:theorem}
applies to the single steps with coefficients $B,-c$
and $B,0$. The ratio of the two norm arguments is principal,
so the Gaussians cancel. The first arguments differ by a
principal unit and the second use the determinant with sign
as in \eqref{pair:args}. This gives \eqref{ld:ratio}.

For a change $c\mapsto c+z$ of ordinary coefficient,
$v_F(z)\ge-\lfloor l/2\rfloor$. The multiplication
$Y=z(B+c)^{-1}$ has shift at least $t-l/2>t/2$ in
ground units. Thus
\[
 \eta(1+Y)=\psi_F(\tr(BY)),\qquad
 \chi(\det(1+Y))=\psi_F(c\tr Y).
\]
The second formula holds since all higher minors have
valuation $>l$. Their product equals $\psi_F(dz)$, proving
independence. The same proof on any tame field $M/F$
uses level $e(M/F)t$, the extended matrix and the norm
pullback of $\eta$. It therefore gives precisely
\eqref{sep:prediction} for the fields used in
Lemma~\ref{sep:class}.
\end{proof}

\begin{lemma}[Separation by character twists]\label{ld:sp}
Two totally wild supercuspidals of degree $d$ with the same
center and identical standard epsilon factors after every
character twist on every finite tame extension are isomorphic
if their common standard exponent over $F$ is $n$.
\end{lemma}
\begin{proof}
The exponent gives level $n/d$ by the standard conductor
formula. Apply \eqref{ld:ratio} on the fields of
Lemma~\ref{sep:class} with $h=1$. For instance at the large
primes $Q$ take $l=\lfloor Qt\rfloor$, decreasing by one
if $Q\mid l$. Conjugacy gives the same endo-class, so by
Lemma~\ref{split:torsor} the difference is a tame twist
$\nu$ with $\nu^d=1$. Its residue character is trivial.
Equality at the trivial test gives $\nu(\varpi_F)^n=1$
by unramified variation, which proves the assertion.
\end{proof}

\subsection{The actual standard comparison}

\begin{theorem}[The comparison with line tests]\label{ld:line}
For every $X\in\Gtw_d(F)$ of Swan conductor $n$ there is a
unique $\pi\in\Atw_d(F)$ with center $\det X$ such that for
every finite tame extension $M/F$ and every character $\chi$
of $M^\times$,
\begin{equation}\label{ld:desired}
 \varepsilon_M(z,\pi^M\times\chi,\psi_M)
      =\varepsilon_M(z,X|_{W_M}\otimes\chi,\psi_M).
\end{equation}
This construction commutes with tame extension, isomorphisms
of fields, duals and tame twists. Two such representations
giving the same endo-class agree on wild inertia.
\end{theorem}
\begin{proof}
By Theorem~\ref{line:prepared} and Lemma~\ref{line:minimum}
there is a tame field $L/F$ of degree prime to $p$ on which
the required representation exists with all subsequent tests.
Pass to a tame Galois closure over $F$. All conjugates of
the lift have the required center and satisfy the same
character tests there and on further tame extensions, by
transport of the tests and additive covariance. The new
standard exponent is $e n$, with $e$ the ramification index
of the closure over $F$, still prime to $p$. By
Lemma~\ref{ld:sp} the lifts agree. Corollary~\ref{split:return}
gives a representation $\pi$ over $F$ with center $\det X$
and the prescribed lift over $L$.

For any tame $M/F$ choose a factor $D$ of $L\otimes_F M$
of degree prime to $p$ over $M$. On $D$ the values for the
two sides of \eqref{ld:desired} agree also after every tame
twist of the restricted test. The inverse variation arguments
therefore agree, and by Proposition~\ref{ret:base} so do
the arguments over $M$. The ratio of the central factors
over $M$ is killed by $[D:M]$ by the same proposition and
has $p$-power order by Theorem~\ref{ret:primary} and
Corollary~\ref{pair:residue}, since the centers agree.
It is one. Unramified twists give the spectral dependence.
The Euler factors are one and covariance allows every
additive character. This proves existence, and uniqueness
is Lemma~\ref{ld:sp}. The same uniqueness gives the asserted
compatibilities, using transitivity, the change of variables
by a field isomorphism, the functional equation with inverse
additive character and the translation of $\chi$ by a tame
twist, respectively.

Suppose two images have the same endo-class. They have the
same exponent by the standard conductor formula. After
unramified twists of the sources take a common finite image
and pass to the field fixed by its wild group. Its degree
need no longer be prime to $p$. The two lifted classes
still agree. Choose a normalized additive character there,
as we may by covariance. Every minimum presentation of
either representation in its totally ramified image gives
the required representation on this field by
Theorem~\ref{line:prepared} and uniqueness. The same applies
if the two sources are changed by the unramified normalizations,
which leave the classes unchanged. By the conjugacy theorem
for maximal simple characters all these presentations give
conjugate characters with their ideal chains.
Proposition~\ref{exh:inject} identifies the two wild
restrictions. Wild inertia is unchanged by the tame extension.
\end{proof}

\begin{corollary}[The least order in both characteristics]\label{ld:least}
The conclusion of Proposition~\ref{sep:least} holds in both
characteristics without the assumptions on the formulas
for the least summands.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{ld:line} to the two least summands.
Equation~\eqref{ld:ratio} supplies the lower formulas and
the last assertion of the theorem gives the implication
from conjugacy. At a level $j>Qt$ the restricted tensor
on the group of index $j$ is a sum of $d$ copies of the
testing character, nontrivial there. Lemma~\ref{res:positive}
and \eqref{res:lastline} give exactly the required upper
variation. This verifies all three inputs.
\end{proof}

For a given character twist of a representation of Swan
conductor prime to $p$ one can twist the answer by the
same character, by moving the twist to the test in
\eqref{ld:desired}. Uniqueness is unchanged by the inverse
twist. No choice of a character minimizing the conductor
among all twists is needed for this assertion.

\section{Recognition on an open interval}\label{rec:sec}

We give a descent of the multiplicities in the restriction of a
Weil representation. In this argument a fixed continuation over
an unramified extension of degree $p$ is needed. We prove its
existence using only the number of restrictions on a grade.

\subsection{An invariant continuation}
Suppose $L/K$ is unramified of degree $p$, and use the sets
$\mathcal T_b$ over $L$ constructed in Theorem~\ref{wit:tree},
for an integral slope bound and $b$ a power of $p$. Assume the
description of the tree in that proof holds through degree $b$.

\begin{lemma}[An invariant continuation]\label{rec:fixed}
If a specified normalized restriction at a positive ramification
group is stable under $\Gal(L/K)$ and has a continuation in
$\mathcal T_b$, it has a continuation fixed by $\Gal(L/K)$.
\end{lemma}
\begin{proof}
At a stable part which splits, let $H,H^+$ denote the images
of the ramification group and its successor in a common
finite Galois quotient over $K$. The two fields have the same
positive ramification groups. Let $\phi$ lift arithmetic
Frobenius over $K$. As in Lemma~\ref{wit:children}, choose one
child as origin and let $B$ be its stabilizer under twists
by $\widehat{H/H^+}$. Any other child is obtained by twisting
the normalized restriction, so has the same stabilizer. In
particular $B$ is $\phi$-stable. All differences belong to
\[
                   V=(\widehat{H/H^+}/B)^{\phi^p}.
\]
By the fixed-point bound in that lemma $|V|\le q_L$.
There are exactly $q_L$ children. Their differences from the
origin therefore give all of $V$.

The action on children in these coordinates is $v\mapsto
\phi v+u$ for some $u\in V$, with $N u=0$,
$N=1+\phi+\cdots+\phi^{p-1}$. Put $q_K=p^f$. Then
$\dim_{\mathbb F_p}V=pf$ and $\dim V^\phi\le f$, by the same
bound for $\phi$ on the quotient over $K$. Since $\phi^p=1$
on $V$, all the Jordan blocks have length at most $p$. The
dimensions force exactly $f$ blocks, each of length $p$.
Thus $N=(\phi-1)^{p-1}$ and $\ker N=(\phi-1)V$.
The affine action has a fixed point. Continue at this child,
or take the unique child when there is no split. Finiteness
gives the required leaf.
\end{proof}

\subsection{The tests on a stabilizer field}
Write $d=p^a>1$ and fix $\lambda>0$. For a tame extension $M/F$
put $\lambda_M=e(M/F)\lambda$. We now have the tree and
the smaller tests in all degrees by Theorem~\ref{cop:all}.
The assertions on the summand of least slope, including
the multiplicity tensors of degree as large as $d^2/p$,
are supplied by Corollary~\ref{ld:least}.

\begin{theorem}[Recognition by tests of bounded slope]\label{rec:bounded}
Let $X,X'\in\Gtw_d(F)$ have slopes strictly less than $\lambda$.
Suppose that over every finite tame $M/F$ the epsilon factors
of the restrictions against $Y^\vee$ agree for every totally
wild $Y$ of degree dividing $d/p$ and slope strictly less than
$\lambda_M$. Then $X=X'$. It suffices to use the trace characters.
\end{theorem}
\begin{proof}
First, these tests supply all irreducible Weil tests of dimension
at most $d/p$ in the same open interval. Indeed choose one wild
constituent of the test. Its stabilizer is the Weil group of a
tame extension, and the constituent extends to the stabilizer
by \S\ref{count:low}. The remaining multiplicity space is an
irreducible representation of the tame quotient. Eigenspaces
of tame inertia form a single Frobenius orbit. The stabilizer
of one eigenspace is unramified over this field, and the
eigenspace is a line since the remaining quotient is cyclic.
Induction in stages gives the test from a totally wild one.
Its slope satisfies the scaled bound by the subgroup theorem.
The induction constants agree by equality of the two source
dimensions. Multiplication gives the assertion for semisimple
tests of total dimension at most $d/p$ as well.

Choose a totally wild $T$ of dimension $b\mid d/p$ as in
Theorem~\ref{wit:tree}, of slope at most the slope of $X$.
The comparison against $T$ gives $S_F(X,T)=S_F(X',T)$ by
the spectral exponent, so Lemma~\ref{ram:metric} gives a common
last disagreement $s<\lambda$. Put $K=G_F^{s+}$. The three
restrictions to $K$ have the same normalized character.
Fix a constituent $\tau$ there and let $W_J$ be its stabilizer.
Its index is the size of the $P_F$-orbit, so $J/F$ is totally
ramified of $p$-power degree. Write $w=\Psi_{J/F}(s)$, so
$K=G_J^{w+}$. Let $A,A',B$ be the $\tau$-isotypes of $X,X',T$
over $J$, with multiplicities $m,m,l$. Clifford theory applied
to wild inertia gives wild irreducibility on $P_J$. We have
$m/l=d/b$ and $[J:F]\dim B=b$. The calculation in the proof
of Proposition~\ref{wit:ad} gives that
\begin{equation}\label{rec:least}
          \Hom_K(B,A),\qquad \Hom_K(B,A')
\end{equation}
have sole slope $w$, common dimension $ml$ and Swan conductor
prime to $p$. Indeed all the assertions in that calculation
up to the application of Lemma~\ref{wit:tensor} are independent
of the adjoint identity. One may make the common tame change
there: the stabilizer field becomes the compositum, since the
wild orbit is unchanged. The two valuations of the upper index
are related by tame scaling. Both tensors are totally wild by
the denominator argument in \S\ref{ram:orders}.

We prove $A=A'$ by induction on $l$. At a later step of the
induction we continue to take the full $\tau$-isotypes of the
two sources. We only require that $B$ be totally wild,
restrict to $l$ copies of $\tau$ on $K$, and satisfy
$[J:F]\dim B=b$ and the assertions just made about
\eqref{rec:least}. In particular $m$ remains divisible by $p$
in the induction below.

At each step the spaces in \eqref{rec:least} are isomorphic.
Indeed they are the $K$-invariant summands of
\[
   (X|_{W_J})\otimes B^\vee,\qquad
   (X'|_{W_J})\otimes B^\vee .
\]
All other summands have slopes strictly greater than $w$.
Choose $w_*>w$ below all these slopes and below
$\Psi_{J/F}(\lambda)$. Twist $B$ by lines of slope at most
$w_*$ and induce back to $F$. This test has dimension $b$
and is trivial on $G_F^\lambda$, since that group is normal,
is contained in $K$, and acts trivially on $\tau$ and the
twisting character. Thus all its constituents lie in the
required open interval. The same procedure is available over
every tame extension of $J$ by \S\ref{ram:tests}, changing
$F$ simultaneously. In particular the whole $J$-field and
all its subfields in the tower extend with unchanged relative
degrees. The trace character on $J$ may be changed to one of
conductor one in the ratios, since both tensors have dimension
$d\dim B$. Corollary~\ref{ld:least} gives the isomorphism.
When $l=1$ evaluation against $B$ now identifies $A$ with
$A'$, since $B|_K=\tau$.

\subsubsection*{Two cyclic fields}
Suppose $l>1$. The multiplicity space of $B$ on $\tau$ has
an irreducible projective action of $P_J$. As in
Proposition~\ref{wit:ad}, use common intertwiners on $\tau$.
The action on this multiplicity space is projectively trivial
on $G_J^w$, since this group acts by scalars on the totally
wild tensor \eqref{rec:least}. Its projective image on $W_J$
is finite: after unramified normalization one can take the
intertwiners in a finite quotient, and an element in the kernel
of $B$ acts by a scalar on each tensor factor. Pass by tame
extension to the field fixed by the image of wild inertia
in this projective action. This can again be done by changing
the ground field as in \S\ref{ram:tests}. If $A,A'$ become
isomorphic there, they differ originally by a tame character.
The already established isomorphism of \eqref{rec:least}
before this change makes that character a self twist of a
totally wild representation and hence trivial.

After this preparation the projective image is a $p$-group.
A central element of order $p$ gives by conjugation on a
representative an order-$p$ character $\nu$ as in the proof
of Lemma~\ref{wit:degreep}. It is nontrivial on $P_J$ and
trivial on $G_J^w$. Put $\kappa=\Sw_J\nu<w$. Let $D,D'$
be the fields of $\nu,\nu\nu_0$, with $\nu_0$ unramified of
order $p$. Both fields are cyclic totally ramified over $J$
of degree $p$ and break $\kappa$. The compositum $L=DD'$ is
unramified of degree $p$ over either. For $v=pw-(p-1)\kappa$
we have
\[
           G_D^v=G_{D'}^v=G_L^v=G_J^w,\qquad G_L^{v+}=K.
\]
On this group $B$ is $l$ copies of a single representation
$\rho$ extending $\tau$, by the projective triviality just
proved. Hence $\rho$ is $W_J$-invariant. On $D$ an eigenspace
of the representative gives a totally wild $B_1$ of
multiplicity $l/p$ by transitivity of $P_J$ on the eigenspaces.

Over $L$ consider the tree of degree bound $(\dim\tau)l/p$
with normalized restriction at $G_L^v$ prescribed by $\rho$.
Choose the integral height bound large enough to include
$B_1|_{W_L}$. Every continuation has multiplicity exactly
$l/p$ on $\tau$. Indeed, for multiplicity $j\le l/p$ its
$K$-Hom into $A|_{W_L}$ has dimension $mj$ and sole break $v$.
There are no invariants at $v$ since $\rho$ does not occur in
$A$ there. Its Swan conductor is
\[
    mjv=\frac{j}{l/p}\{mlw-m(l/p)(p-1)\kappa\}.
\]
The braces give an integer prime to $p$, as $p\mid m$.
Integrality gives $j=l/p$. Lemma~\ref{rec:fixed} over $L/D'$
now gives an invariant continuation of this exact degree.
Since $P_L=P_{D'}$, it extends to a totally wild representation
$B'_1$ over $D'$ by \S\ref{count:low}.

Over either field the new multiplicity tensors have dimension
$m(l/p)$ and Swan conductor prime to $p$, as just proved for
$A$ and equally for $A'$. Thus the restricted isotypes remain
totally wild, since a decomposition on wild inertia would
give a decomposition of the tensor by applying $\Hom_K$
from the new test. The full isotypes are unchanged since
$K$ has not changed, and the degree of the induced test
remains $b$. Apply induction over $D$ and $D'$ separately.
The two intertwiners are proportional by Schur's lemma on
their common wild inertia $P_L$. Since $W_D,W_{D'}$ generate
$W_J$, this gives $A=A'$ over $J$. Finally induce from the
initial stabilizer to obtain $X=X'$.
\end{proof}

For unrestricted tests in a fixed degree, take $\lambda$ larger
than both slopes. In particular the arithmetic separation required
in \S\ref{inv:sec} follows from this theorem for every $p\ge11$.

\section{Inversion from the tests of smaller degree}\label{inv:sec}

Fix $d=p^a>1$. Work simultaneously over the local fields under
consideration, including their finite tame extensions. Suppose
that \eqref{intro:map}--\eqref{intro:eps} and the compatibilities
of \S\ref{sec:intro} hold in all degrees dividing $d/p$.

\subsection{The two separation questions}

\begin{definition}[Candidates for the correspondence]
For $X\in\Gtw_d(F)$ write $\mathcal R_F(X)$ for the set of
$\pi\in\Atw_d(F)$ with $\omega_\pi=\det X$ such that, for
every finite tame $K/F$ and every $Y\in\Gtw_b(K)$, $b\mid d/p$,
\begin{equation}\label{inv:test}
 \varepsilon_K(s,\pi^K\times C_K(Y)^\vee,\psi_K)
       =\varepsilon_K(s,X|_{W_K}\otimes Y^\vee,\psi_K).
\end{equation}
Here $\pi^F=\pi$ and $\pi^K=\mathbf l_{K/F}(\pi)$.
\end{definition}

\begin{lemma}[Independence of the additive character]
One additive character per field suffices in \eqref{inv:test}.
Both Euler factors are one.
\end{lemma}
\begin{proof}
We may
use one character $\psi_K$ for each $K$, since the determinants
agree. Indeed a change by $c\in K^\times$ multiplies the left
side by
\[
   \omega_{\pi^K}(c)^b\omega_{C_K(Y)}(c)^{-d}
                        |c|_K^{db(s-1/2)},
\]
and the determinant of the tensor gives the same factor.
Both Euler factors in this comparison are one. On the Weil side
this follows from wild irreducibility, and on the split side
from the pole criterion for supercuspidal pairs
\cite[Lemma~15.1]{Red}.
\end{proof}

We consider the following conditions.
\begin{enumerate}
\item\label{inv:exist} For every $X$ the set $\mathcal R_F(X)$
is nonempty.
\item\label{inv:recog} If $X,X'$ have the same determinant
and all the right sides of \eqref{inv:test} agree for $X,X'$,
then $X=X'$.
\end{enumerate}
The second condition holds for $p\ge11$ by
Theorem~\ref{rec:bounded}, taking the bound larger than the
two slopes. This is a statement about Weil representations alone. No
uniqueness of a split representation has been imposed in the first.

\begin{proposition}[Inversion of the correspondence]\label{inv:bij}
Assume \textup{\ref{inv:exist}} and \textup{\ref{inv:recog}},
the two counts in Theorem~\ref{count:main} and
Proposition~\ref{split:count}, and the lifting properties of
Theorem~\ref{split:lift}. Then each $\mathcal R_F(X)$ has one
element. The resulting maps are bijective, preserve central
characters as in \S\ref{sec:intro}, and commute with character
twists, contragredients, transport of structure and tame lifting.
\end{proposition}
\begin{proof}
A wild class for the Weil group is determined by the restriction
to $P_F$. Its extensions form a principal homogeneous space
under the group of tame characters of $F^\times$ by Schur's lemma. On the other side we have the
same assertion by Lemma~\ref{split:torsor}. For a character
$\nu$ of $F^\times$ put $\nu_K=\nu\circ\Nr_{K/F}$. Moving a
twist in the first argument to the second replaces $Y$ by
$Y\nu_K^{-1}$, because our second argument is dualized.
Theorem~\ref{split:lift} and the smaller-degree compatibility
therefore give
\begin{equation}\label{inv:twist}
                   \mathcal R_F(X\nu)=\mathcal R_F(X)\nu .
\end{equation}
For the moment use this only for tame $\nu$.

If $\pi\in\mathcal R_F(X)$ and $\pi\nu\in\mathcal R_F(X')$
for such a $\nu$, the latter representation also belongs to
$\mathcal R_F(X\nu)$. Its center gives equality of determinants.
Condition~\ref{inv:recog} gives $X'=X\nu$. Thus different wild
classes determine disjoint nonempty sets of endo-classes.
The trivial test over $F$ identifies $\Sw_F X/d$ with the
normalized level of each of these classes, by the standard
conductor formula used in \S\ref{split:sec}. For every integral
$L\ge0$ the number of wild classes and the number of endo-classes
in degree exactly $d$ through this bound are both
\[
                         q_F^{dL}-q_F^{(d/p)L}.
\]
Each of the disjoint sets is consequently a singleton and their
union exhausts the endo-classes. If $\pi,\pi\nu$ both answer
$X$, then $X=X\nu$, so $\nu=1$. Conversely \eqref{inv:twist}
gives every member of each split class. This proves bijectivity
on the actual representations.

The determinant assertion is part of the definition. Transitivity
in a tower $M/K/F$ shows that $\pi^K$ answers $X|_{W_K}$:
every test over $M/K$ occurs over $F$ and the centers agree by
norm. Uniqueness proves \eqref{intro:lift}. Transport by a field
isomorphism works in the same way. Equation~\eqref{inv:twist}
now gives the assertion for every character. Finally the
functional equation for a pair of different degrees gives
the dual comparison at $1-s$ with $\psi_K^{-1}$ by taking the
reciprocal of the original comparison, since both Euler factors
are one. Apply this to $Y^\vee$ in place of $Y$ and use the
compatibility of the lift and of the lower maps with duality.
This proves the remaining assertion.
\end{proof}

\begin{corollary}[Equality of Euler factors]\label{inv:L}
Under the hypotheses of Proposition~\ref{inv:bij},
\eqref{intro:L} holds for every pair through degree $d$.
\end{corollary}
\begin{proof}
For different wild restrictions there are no wild intertwiners
and the two supercuspidals cannot differ by an unramified twist,
by the proposition. For a common wild restriction write $X=Y\nu$
with $\nu$ tame. The wild intertwining line carries $\nu$.
Thus the Euler factor is one if $\nu$ is ramified and otherwise
is $(1-\nu(\varpi_F)q_F^{-s})^{-1}$. The supercuspidal pole
criterion gives the identical factor since the unramified
stabilizer is trivial.
\end{proof}

\subsection{Return from a tame extension}
The following elementary step separates descent of a local
constant from descent of the representation in
\S\ref{split:sec}. For a pair with disjoint wild restrictions
write $P_F^{\mathrm{ar}},P_F^{\mathrm{sp}}\in F^\times/U_F^1$
for the two arguments of tame variation when these exist.
Our convention is that twisting the first member by a tame
character $\nu$ multiplies $\Delta$ by $\nu(P)^{-1}$.
Write $\delta_{M/F}$ for the determinant of the permutation
representation $\Ind_{W_M}^{W_F}\mathbf1$.

\begin{lemma}[Descent of the comparison]\label{inv:return}
Let $L/F$ be finite tame of degree prime to $p$. Suppose a pair
of degrees $d,b$ and its lifts satisfy on both sides, on the
extensions in use,
\begin{equation}\label{inv:base}
 P_M=P_K,\qquad
 \lambda_{M/K}(\psi_K)^{db}\Delta_M
    =\Delta_K^{[M:K]}\delta_{M/K}(P_K)^{-1}
 \qquad(M/K\text{ tame}),
\end{equation}
where the first equality uses inclusion. Assume also that the
quotient of the two central values over $K$ has $p$-power order
once the two arguments agree. If the factors agree after every
tame extension of $L$, including all tame twists over that
extension, then they agree over $F$ and all its finite tame
extensions.
\end{lemma}
\begin{proof}
Fix $K/F$ tame. In $K\otimes_F L$ there is a field factor $M$
with $p\nmid[M:K]$, since the sum of the degrees is $[L:F]$.
Compare all tame twists over $M$. They separate
$M^\times/U_M^1$, and $K^\times/U_K^1$ injects into this group
by valuation and reduction. Thus the two arguments agree over
$K$. Dividing \eqref{inv:base} for the two pairs shows that the
quotient of the central values is killed by $[M:K]$. It is
therefore one. Unramified variation gives the spectral exponent,
and disjointness gives the Euler factors. This proof does not
require the normal closure of $L/F$ to have degree prime to $p$.
\end{proof}

\section{Pairs on one wild class}\label{diag:sec}

\subsection{The two central signs}
The sign at the untwisted pair can be calculated before matching.
We give a proof using characters, induction in dimension zero
and the two local functional equations.

\begin{lemma}[The diagonal sign]\label{diag:sign}
Suppose $p$ is odd. For an irreducible Weil representation $V$
and a supercuspidal representation $\pi$, both of degree $n$,
one has
\[
 \Delta_F(\End V,\psi)=\det V(-1)^{n-1},\qquad
 \Delta_F(\pi\times\pi^\vee,\psi)=\omega_\pi(-1)^{n-1}.
\]
\end{lemma}
\begin{proof}
For a quadratic extension $L/D$ with involution $\sigma$, write
$L=D(\delta)$, $\delta^2=b\in D^\times$, $\sigma\delta=-\delta$.
Let $\mu=\theta/\theta^\sigma$, with $\theta$ a character of
$L^\times$. For the trace character from $D$ we claim
\begin{equation}\label{diag:quadratic}
                  \Delta_L(\mu)=\mu(\delta)=\theta(-1).
\end{equation}
Indeed $\mu$ is trivial on $D^\times$ and $\mu^\sigma=\mu^{-1}$.
At $s=1/2$ the two Euler terms in the functional equation agree.
Up to a common constant the integral on a test function $\Phi$
is, in coordinates $tv$ with $v=1+z\delta$,
\[
  \int_D\mu(v)|N_{L/D}v|_D^{-1/2}
                 \int_D\Phi(tv)\,dt\,dz.
\]
The Jacobian cancels the factor $|t|_D^{-1}$. The chart
$v=z+\delta$ has the same formula. The omitted line has measure
zero in either case. The self-dual measure in coordinates
$x+y\delta$ is $|4b|_D^{1/2}dx\,dy$. Fourier inversion in $x$ gives
\[
 \int_D\widehat\Phi(tv)\,dt=|b|_D^{1/2}\int_D\Phi(tw)\,dt,
 \qquad w=-bz+\delta=\delta\sigma v.
\]
In the integral for $\mu^{-1}$ change $z$ to $-bz$ and use
$|Nw|_D=|b|_D|Nv|_D$ and $\mu(w)=\mu(\delta)\mu(v)^{-1}$.
The absolute values cancel. Since $\mu(\delta)^2=1$, the
functional equation gives \eqref{diag:quadratic}.

An unramified twist lets us assume $V$ factors through a finite
Galois group $G$. For every representation $Y$ of $G$ put
\[
            D(Y)=\Delta_F(\End Y,\psi)(\det Y)(-1)^{1-\dim Y}.
\]
Duality on the two off-diagonal summands shows
$D(Y\oplus Z)=D(Y)D(Z)$. Let $Y=\Ind_H^G\theta$ for a linear
character, and let $Q=\Ind_H^G\mathbf1$. Consider the orbits
on ordered pairs of cosets $i,j$ of $H$. Let $G_i$ be the
stabilizer and $\theta_i$ the transported character. On the
orbit with stabilizer $J=G_i\cap G_j$, the contribution to the
quotient of the two endomorphism constants is
$\Delta((\theta_i/\theta_j)|_J)$ over the field of $J$.
Indeed the induction constants in \eqref{intro:lambda} cancel.
The diagonal contributes one. For two different reversed orbits
the product is one by duality, since the two characters restrict
at $-1$ to the same value $\theta(-1)^r$, with
$r=[G_i:J]=[G_j:J]$, by norm compatibility.

If an off-diagonal orbit is its own reverse, $J$ has index two
in the unordered stabilizer. The trace character is transitive,
so \eqref{diag:quadratic} gives the contribution $\theta(-1)^r$.
Fixing $i$ and summing $r$ over these last orbits gives
$\dim Y-1$ modulo two. Finally $\det Y/\det Q$ is the transfer
of $\theta$, with value $\theta(-1)$ at $-1$ by reciprocity.
Consequently $D(Y)=D(Q)$.

By Brauer induction it suffices to treat permutation
representations. The group $G$ is solvable by its ramification
filtration. For $G\ne1$ choose a nontrivial abelian normal
subgroup $B$. The action of $BH$ on $BH/H$ is the affine action
on $B/(B\cap H)$. The character basis of this finite abelian
group gives a decomposition by $H$-orbits into inductions of
linear characters from $BH_\rho$, where $H_\rho$ stabilizes the
character $\rho$. Induce to $G$ and apply the equality just
proved to each summand. The resulting permutation representations
factor through $G/B$ since $B$ is normal. Induction on $|G|$
proves $D(Q)=1$, and hence the first formula.

On the split side twist to make $\pi$ unitary. This leaves
the pair and the value at $-1$ unchanged. In the equal-rank
integral of \cite[Th.~(2.7)(iii)]{JPSS} take a nonzero
Whittaker function $W$, its complex conjugate, and the
indicator of $\mathcal O_F^n$. Its Fourier transform is a
positive constant times the indicator of the dual lattice.
At $s=1/2$ both integrals are strictly positive. Indeed the
Whittaker functions have compact support modulo the center
and the maximal unipotent subgroup. After quotienting by that
subgroup the integral in the central coordinate is a convergent
geometric tail, and small central multiples of a point of
nonvanishing contribute positively. This argument applies also
to the transformed Whittaker functions, which again are complex
conjugates. Thus $\omega_\pi(-1)^{n-1}\gamma_F(1/2,\pi\times
\pi^\vee,\psi)$ is positive. The Euler terms agree there,
and the central epsilon factor has modulus one by duality and
unitarity. This proves the second assertion.
\end{proof}

\subsection{Reduction to the tame variation of an adjoint}
Fix a normalized character $\psi$ as in \S\ref{res:sec} and write $X$ for a
totally wild representation of degree $d$, $\pi=C_F(X)$.
For a tame character $\nu$ define
\[
 \begin{aligned}
 B_X(\nu)&=\frac{\Delta_F((\End X)\nu,\psi)}
                   {\Delta_F(\nu,\psi)\Delta_F(\End X,\psi)},\\
 B_\pi(\nu)&=\frac{\Delta_F(\pi\nu\times\pi^\vee,\psi)}
                   {\Delta_F(\nu,\psi)\Delta_F(\pi\times\pi^\vee,\psi)}.
 \end{aligned}
\]
The division by the character constant removes the contribution
of the invariant line. In degree one both functions are one.
For a pair $X,T$ define
\[
 D_{X,T}(\nu)=
    \frac{\Delta_F((X\otimes T^\vee)\nu,\psi)}
         {\Delta_F(X\otimes T^\vee,\psi)}
\]
and use $D_{\pi,\tau}$ for the corresponding quotient on the
split side, twisting the first representation.

\begin{proposition}[Comparison on the diagonal]\label{diag:comparison}
Assume Proposition~\ref{inv:bij} applies in degree $d$,
with all smaller pairs known and $p\ge11$.
Then \eqref{intro:eps} holds for all pairs in degree $d$ with
isomorphic wild restrictions.
\end{proposition}
\begin{proof}
Take $T$ as in \eqref{intro:witness} of degree $b\mid d/p$
by Theorem~\ref{cop:all}. Put $\tau=C_F(T)$ and $r=d/b$.
By \eqref{inv:test} the split exponent for $\pi,\tau$ is
the same integer prime to $p$. Thus Theorem~\ref{res:adj}
and Proposition~\ref{ret:adj} give, for every tame $\nu$,
\begin{equation}\label{diag:required}
 B_X(\nu)=D_{X,T}(\nu)^{r-1} B_T(\nu)^r,\qquad
 B_\pi(\nu)=D_{\pi,\tau}(\nu)^{r-1} B_\tau(\nu)^r.
\end{equation}
For $\psi(a\,\cdot\,)$ both right sides acquire the same
additional factor $\nu(a)^{r-1}$. Indeed the difference
of the scaling exponents is
$d^2-1-(r-1)db-r(b^2-1)=r-1$.
The tests \eqref{inv:test} for $T$ and $T\nu^{-1}$ give equality
of the two $D$-values. The smaller comparison gives equality of
the two functions at $T,\tau$. Thus $B_X=B_\pi$.
Lemma~\ref{diag:sign} gives the constants at $\nu=1$ by equality
of the centers, so the definitions give the comparison for every
tame twist. This includes every unramified translate and hence
the full spectral variable. Every other member of the wild class
is a tame twist, and the maps commute with twisting. The
change of additive character was checked in \S\ref{inv:sec}.
\end{proof}

\section{Separation by a smaller split test}\label{ssep:sec}

Let $p\ge11$ in either characteristic. Take powers of $p$
with $1\le D<m$. Use conductor-one additive characters and
their trace pullbacks. Call a test of degree $D$ primitive
for an entry of degree $m$ if the integer $S$ of
\eqref{pair:parameter} is prime to $p$.

\begin{theorem}[Separation by a primitive test]\label{ssep:main}
Let $\pi_0,\pi_1\in\Atw_m(F)$ have the same center. Suppose
that for every finite tame $E/F$ and every $\tau\in\Atw_D(E)$
one has
\begin{equation}\label{ssep:test}
 \varepsilon_E(z,\pi_0^E\times\tau^\vee,\psi_E)
   =\varepsilon_E(z,\pi_1^E\times\tau^\vee,\psi_E).
\end{equation}
If one such test over $F$ is primitive, then $\pi_0=\pi_1$.
\end{theorem}

Only one smaller degree is used. In fact, after finding the
common part of the presentations from the primitive test,
we shall use perturbations at depths immediately above the
last proper change. We include the case $D=1$ in the argument.

\subsection{The common part of the presentations}

\begin{lemma}[The common sequence]
The two entries first disagree with the primitive test at the
same depth. At that depth each has a proper step of multiplier
$m/D$, and all subsequent steps preserve degree.
\end{lemma}
\begin{proof}
Put $q=m/D$. Take the two entries and a primitive test $T$
over $F$ in a single list of Proposition~\ref{split:list},
with degree bound $m$ and a sufficiently large level bound.
At the first disagreement of an entry with $T$, let $d$ be
the preceding degree, $\delta$ the preceding coefficient
and $u$ the depth in ground units. By \eqref{pair:in},
\[
                    S=(D/d)m(u-b_\delta).
\]
Here $mu$ is integral since some choice is nonzero, and
$mb_\delta$ is integral as well. Hence $d=D$. Along $T$
the bound $b_\delta$ is constant from the time degree $D$
is reached, by the recursion before Lemma~\ref{split:external}.
For $D=1$ it is zero throughout.

Measure degrees from now on in units of $D v_F$, also on
extensions. Put $W=D b_\delta$. Thus $W\in\mathbb Z$ and
both entries first disagree with $T$ at
\[
                    g=W+S/q,\qquad \operatorname{denom}(g)=q .
\]
The test must have the identity step there. Each entry has
a proper change of multiplier $q$, and its subsequent changes
all preserve the degree. We use exactly the common sequence
strictly before $g$ in the construction, including changes
of unchanged degree. Both entries retain their original polynomials and field
scalars.
\end{proof}

\begin{definition}[Notation for the common steps]
Denote the nonidentity steps of this sequence by
\[
 B_1>\cdots>B_h>g,\quad
 f_1,\ldots,f_h,\quad \Gamma_1,\ldots,\Gamma_h,
 \qquad d_i=\deg f_i,\quad n_i=d_i/d_{i-1},
\]
where $f_i$ is the monic and $\Gamma_i$ its coefficient.
Start with $d_0=1$, $f_0=X$, $\Gamma_0=0$ and the trivial
character. Put $f=f_h$, $\Gamma=\Gamma_h$, $d_h=D$ and
$B=B_h$, using $B=\infty$ for the empty sequence. Write
$Y=f(X)$. A low polynomial has degree $<D$, with weight
$\operatorname{wt}(b)=\nu(b(\Gamma))$, where $\nu$ uses
the indicated scaling. In particular the reduced monomials
of \S\ref{split:prescribed} give a valuation basis.
\end{definition}

\begin{lemma}[The last proper step]
After the last proper step the two final monics retain their
initial terms, and the two strict characters are obtained from
the common character by trace correction above half this depth.
These assertions persist under tame extension.
\end{lemma}
\begin{proof}
Let $P_a,C_a,K_a,\Theta_a$ be the final monic, coefficient,
field and strict character of $\pi_a$, $a=0,1$. We have
\begin{equation}\label{ssep:monic}
 P_a=Y^q+\sum_{l=1}^q d_{al}Y^{q-l},\qquad
      \operatorname{wt}(d_{al})\ge l(W-g)
\end{equation}
with low coefficients and equality for $l=q$. Indeed at $g$
this is the construction, with strict inequalities for $l<q$
by the denominator. The new last-coefficient bound is
$q(W-g)+g$. An equal-degree correction at depth $v<g$ has
weight at least $q(W-g)+g-v>q(W-g)$ in the same reduced basis.
It therefore preserves all these initial conditions. Use
the common basis of low monomials times $Y^j$, $0\le j<q$,
with offsets $j(W-g)$. On this space
\begin{equation}\label{ssep:strict}
 \begin{aligned}
  H_{C_a}^1&=U_{K_a}^1 H_\Gamma((g/2)+),\\
  \Theta_a(1+Z)&=\theta_\Gamma(1+Z)
       \psi_F(\tr((C_a-\Gamma)Z))
               \quad(1+Z\in H_\Gamma((g/2)+)).
 \end{aligned}
\end{equation}
Here and below the preceding action is repeated on the
indicated copies. Indeed $\Gamma$ is the approximation at
the last proper depth $g$, still valid after the later
changes, and we telescope \eqref{split:strictchange}.
All these assertions hold for the extended presentations
on a finite tame field $E/F$ by
\S\ref{split:prescribed} and Theorem~\ref{split:lift}.
For ramification index $e$ the value groups of the
preceding and final fields are $e^{-1}\mathbb Z$ and
$(eq)^{-1}\mathbb Z$.
\end{proof}

\subsection{A first use of the field characters}

\begin{lemma}[The first comparison of the two characters]
In the common basis one has $\nu(C_1-C_0)\ge-g/2$.
The strict groups coincide and the characters agree on
$H_\Gamma((g/2)+)$, also after tame extension.
\end{lemma}
\begin{proof}
Take $g<s<B$ with $es$ an odd integer. Over $E$ use the
test of monic $G=f-H_0$ for any low $H_0$ of weight $W-s$.
This is an allowed nonzero step of multiplier one, since
$s$ lies on the preceding grid. The two entries have the
identity step there. We can make this comparison for each
test separately, keeping the two presentations fixed. The
new symbols separate, and \eqref{split:strictchange} with
Lemma~\ref{split:half} permits all extensions of the field
character from degrees $>s/2$, since $s/2$ is absent on
this field. Denote its coefficient by $M$. Put
\[
   \Delta P=P_1-P_0=\sum_{l=1}^q D_lY^{q-l},
       \qquad H=\Delta P/P_0 .
\]
On $M$, $Y$ has weight $W-s$ and $P_0$ has initial $Y^q$
by \eqref{ssep:monic}. In particular $1+H(M)$ is principal.
In the quotient of the two formulas \eqref{pair:central}
the test character occurs on this very element, since
the two signs $(-1)^m$ cancel. The norm arguments differ
by a principal unit, so even the Gaussians are identical.
Varying the test character now gives
\[
                          \nu(H(M))>s/2
\]
by separation on the finite quotient of the principal units.

Choose arbitrarily large odd primes $e\ne p$ and take $es$
the least odd integer greater than $eg$. For large $e$ the
denominator of $s$ is $e>q$, since $g$ is nonintegral.
The nonzero $D_l$ have integral weights over the original
field, so the weights of the terms on $M$ are distinct.
Letting $s$ tend to $g$ gives
\begin{equation}\label{ssep:gain}
         \operatorname{wt}(D_l)\ge l(W-g)+g/2 .
\end{equation}
Thus $\nu(C_1-C_0)\ge-g/2$. Indeed only the last column
changes, the input of weight $W+(q-1)(W-g)$ producing
the difference $-\Delta P$ in reduced coordinates.

It follows that $H_{C_1}^1=H_{C_0}^1$. For a $K_1$-increment
$Z$ of degree $i>0$ one has $\nu([C_0,Z])\ge i-g/2$.
By \eqref{split:crit} subtract a $K_0$-increment leaving a
remainder $V$ of degree at least $i+g/2$. Its commutator
with $\Gamma$ has degree at least $i-g/2$, strictly greater
than $-\nu(V)$ for $V\ne0$. Use the strict test following
\eqref{split:crit}, additivity of the order lattices and
\eqref{ssep:strict}, then interchange the indices. Moreover
\[
                 \chi=\Theta_1/\Theta_0
         \quad\text{is trivial on } H_\Gamma((g/2)+).
\]
These statements hold also on every tame extension in the
same bases.
\end{proof}

We must still determine $\chi$ on $U_{K_1}^1$.
We give two calculations used for this purpose.

\subsection{Projection through the preceding fields}

Work over $E$ and put $M_i'=E[\Gamma_i]$. Write $\eta_i'$
for the character on its principal units. Use a repetition
of the preceding sequence, with any offsets, and a coefficient
$C$ with $\nu(C-\Gamma_h)\ge-t$, $0<t<B$. Put $B_{h+1}=t$.
For matrices, degree means least shift on the repetition.
For a formal variable $x$ set
\[
 L(Z)=Z-Z^2/2,\qquad
 L_x(S)=([x]+[x^2])L(S-1)
\]
where $S$ has constant term $1$. Take also parameters
$\alpha_1,\ldots,\alpha_h$. Denote a specialization to zeros
and ones by $a$, and put $\epsilon_a=(-1)^{\#\{i:a_i=0\}}$.
Set $C^{[{\bf1}]}=C$ and $C^{[a]}=\Gamma_{i(a)}$ at every other
corner, where $i(a)$ is the first zero.

Let $S(x,\boldsymbol\alpha)$ be a matrix series equal to $1$
at $x=0$, with
\begin{equation}\label{ssep:degrees}
 \nu([x^d\boldsymbol\alpha^{\boldsymbol r}](S-1))
   \ge dI+\rho+\sum_{i=1}^h r_i(B_i-B_{i+1})\qquad(d\ge1),
\end{equation}
where $I>0$, $\rho\ge0$, $3I>t$ and $2I+B>2t$.
At each $a\ne{\bf1}$ suppose $S_a(x)$ is $M_{i(a)}'$-linear.

\begin{lemma}[Projection through the preceding fields]\label{ssep:projection}
For such a series, $U=S_{\bf1}(1)$ belongs to $H_{\Gamma_h}^1$, and
\begin{equation}\label{ssep:projectionvalue}
 \begin{aligned}
 &\theta_{\Gamma_h}(U)\,
           \psi_E(\tr((C-\Gamma_h)L(U-1)))\\
 &\quad=\prod_{a\ne{\bf1}}
      \eta_{i(a)}'\big(\det_{M_{i(a)}'} S_a(1)\big)^{-\epsilon_a}
      \ \psi_E\left(\sum_a\epsilon_a
                     \tr(C^{[a]} L_x(S_a))\right).
 \end{aligned}
\end{equation}
If $2I+\rho>t$, one may replace $L_x(S_a)$ by $S_a'(0)$
throughout. When $I+\rho>t/2$ and the strict recursion at
$t$ holds for $C$, the left side equals $\theta_C(U)$.
\end{lemma}
\begin{proof}
Let $\delta_i$ specialize $\alpha_i$ to zero and form
\[
 R_{h+1}=S,\qquad D_i^*=\delta_i R_{i+1},\qquad
 R_i=R_{i+1}(D_i^*)^{-1}\qquad (i=h,\ldots,1).
\]
Bound \eqref{ssep:degrees} persists on the increments by
multiplication and geometric inversion. It ensures convergence
at the specializations. Every term of $R_i-1$ contains
$\alpha_i\cdots\alpha_h$ as a factor, by setting the respective
parameters to zero. Hence its extra gain is at least $B_i-t$
and $I+B_i-t>B_i/2$.

Evaluate at ones unless otherwise marked. The operator $D_i^*$
is $M_i'$-linear since the corners entering it all have first
zero $i$. Its increment has positive degree, so it acts on
the character at $\Gamma_i$ by the indicated determinant.
Starting with the full positive group at $\Gamma_0$, induction
gives $R_i\in H_{\Gamma_{i-1}}((B_i/2)+)$ and
$R_{i+1}=R_iD_i^*\in H_{\Gamma_i}^1$ at each step. This uses
\eqref{split:strictchange} also when $n_i=1$. At the end
we have the required membership. Expansion of each determinant
of $D_i^*$ gives the corners with first zero $i$, with signs
$-\epsilon_a$ by the successive divisions.

The additive corrections before expansion are traces against
$C-\Gamma_h$ on $L(S-1)$ and against
$\Gamma_i-\Gamma_{i-1}$ on $R_i-1$. In the latter one may
insert $L$, since $2(I+B_i-t)>B_i$. Now truncate in $x$
before expanding the traces. Terms of degree at least three
are invisible since $3I>t$ and in $R_i-1$ there is the extra
gain $B_i-t$. If $2I+\rho>t$ one can omit degree two already
here. For the quadratic truncation, in trace against $\Gamma_i$
one has
\[
 \tr(\Gamma_i L_x(R_{i+1}))
   =\tr(\Gamma_i L_x(R_i))
       +\tr(\Gamma_i L_x(D_i^*)).
\]
Indeed the error is half a commutator of the linear terms
and $D_i^*$ commutes with $\Gamma_i$. Thus the total trace is
\[
   \tr(C L_x(S))-
      \sum_i\tr(\Gamma_i L_x(D_i^*)).
\]
Within each $D_i^*$ all factors commute with $\Gamma_i$,
so the same identity expands its weighted trace with exactly
the signs of the determinant expansion. This proves
\eqref{ssep:projectionvalue}, and the linear truncation follows
in the same way. In the final assertion the square in the
left side is invisible and \eqref{split:strictchange} applies.
\end{proof}

\subsection{Two orientations of a resultant}

\begin{definition}[The algebra of the deformed relations]
Use the variables $X_0=X,\ldots,X_h=Y$.
Write $F_i(X_0,\ldots,X_{i-1})$ for $f_i$ in the reduced
preceding monomials with leading term $X_{i-1}^{n_i}$.
Use the relations
\begin{equation}\label{ssep:slots}
             F_i=\alpha_i X_i\quad(1\le i\le h)
\end{equation}
and as last relation a monic $P$ in $Y$ of degree $r$ with
reduced low coefficients. Denote the algebra by $\mathcal B(P)$.
\end{definition}

\begin{lemma}[Freeness in reduced monomials]
The algebra $\mathcal B(P)$ is free in the reduced monomials times $Y^j$, $0\le j<r$.
\end{lemma}
\begin{proof}
Order the terms first by polynomial degrees $d_i$
of $X_i$ and at equal degree lexicographically with earlier
variables first. The leading powers are monic in distinct
variables. Division terminates and is unique, since two
applicable reductions on a common monomial can first be made
on the two disjoint powers in either order. This proof works
over any coefficient ring. At ones the algebra is the
ordinary monic quotient in $X$. At a first zero $i$ the
relations through $i$ give $M_i'$, and multiplication by
$X$ is precisely its repeated coefficient $\Gamma_i$.
\end{proof}

For two such monics write $[Q:P]_a$ for the determinant
of $Q$ on $\mathcal B(P)$ at $a$, taken over $M_{i(a)}'$
at a first zero and over $E$ at ones. We allow additional
formal scalar parameters, extending the determinant rings.

\begin{lemma}[The resultant at a corner]\label{ssep:resultant}
At every corner the expression
\begin{equation}\label{ssep:cross}
        \frac{[Q_1:P_1]_a[Q_0:P_0]_a}
             {[Q_0:P_1]_a[Q_1:P_0]_a}
\end{equation}
is symmetric in the two lists whenever each list has
constant degree and the denominators are units.
For ordinary monics $P,Q$ in $X$ with invertible resultant
over a field, let a dot denote a first order variation of
both monics preserving their degrees. Write $C_P,C_Q$ for
multiplication by $X$, $A=Q(C_P)$ and $A'=P(C_Q)$. Then
\begin{equation}\label{ssep:log}
 \begin{aligned}
 &\tr(C_P\dot A A^{-1})
              -\tr(C_Q\dot A'(A')^{-1})\\
 &\qquad=(\deg Q)\tr\dot C_P-
                      (\deg P)\tr\dot C_Q .
 \end{aligned}
\end{equation}
Both assertions allow inseparable or repeated factors.
\end{lemma}
\begin{proof}
At ones use the symmetry of the resultant with its degree
sign, which cancels. At a corner with first zero $i$ and
last zero $j$, the algebra through relation $j$ on
$X_0,\ldots,X_{j-1}$ is common and finite free over $M_i'$.
Eliminate $X_{j+1},\ldots,X_h$ successively to get ordinary
monics in $X_j$ over this algebra. A last degree $r$ gives
degree $rD/d_j$, by the reduced exponents. Take resultants
there and apply the norm to $M_i'$. Indeed the determinant
of an algebra-linear matrix over the ground field is the norm
of its algebra determinant. One may triangularize the commuting
regular multiplications after extending the ground field to
an algebraic closure, also for a nonreduced algebra. The
triangularization works coefficientwise with formal parameters.
This proves the symmetry.

For \eqref{ssep:log}, take independent coefficients and first
variations over the integers and invert just the resultant.
The ring injects into its fraction field of characteristic
zero. There we may diagonalize after splitting the two monics
and vary the simple roots to first order. A moving basis makes
no change in a weighted logarithmic trace, since the extra
commutator with $A$ has trace zero against $A^{-1}C_P$, and
likewise for $A'$. A pair of roots $z,w$ contributes
\[
     z\frac{\dot z-\dot w}{z-w}-
     w\frac{\dot w-\dot z}{w-z}=\dot z-\dot w .
\]
Summing proves the identity in the fraction field, hence in
the localized ring and in every indicated specialization.
\end{proof}

\begin{corollary}[Dilation of a pair of monics]\label{ssep:dilation}
Take two monics of last degrees $r,r'$ with reduced low
coefficients and form ordinary monics
\[
       P_b=b^r P(X,f(X)/b),\qquad Q_b=b^{r'}Q(X,f(X)/b).
\]
Assume $P_1,Q_1$ relatively prime. In the preceding notation
take $A=b^{-r'}Q_b(C_{P_b})$, $A'=b^{-r}P_b(C_{Q_b})$
and let the dot denote differentiation at $b=1$. Then
\begin{align*}
  &\tr(C_{P_1}\dot A A^{-1})-
        \tr(C_{Q_1}\dot A'(A')^{-1})\\
  &\qquad=(D-1)\big(r'\tr C_{P_1}
                                  -r\tr C_{Q_1}\big).
\end{align*}
\end{corollary}
\begin{proof}
In degree $Dr-1$ only $f^r$ and the term with $b f^{r-1}$
can contribute. Thus $\tr\dot C_{P_b}=
\tr C_{P_1}-r\tr\Gamma$ and similarly
for $Q_b$, where $\Gamma$ acts on one copy. Substitute in
\eqref{ssep:log} and include the logarithmic derivatives of
the two powers of $b$.
\end{proof}

\begin{lemma}[Weights in the deformed relations]
Reduction preserves the weight bounds, with a gain of
$B_i-B_{i+1}$ for each use of $\alpha_i$. The same gains hold
for the inverse of a matrix with invertible initial, after
reversing the constant shift.
\end{lemma}
\begin{proof}
We specify how the degree estimates in
Lemma~\ref{ssep:projection} are checked on these algebras.
For the last depth $t$, give $X_{i-1}$ weight
$w_{i-1}=D b_{\Gamma_{i-1}}-B_i$ and give $Y$ weight
$w_h=W-t$, with the $b$'s in ground units. Thus
\[
                  w_i=n_iw_{i-1}+B_i-B_{i+1}.
\]
In division by \eqref{ssep:slots}, a reduction never lowers
the indicated weight and each use of $\alpha_i$ increases
it by $B_i-B_{i+1}$. This follows directly from the
coefficient bounds of \S\ref{split:prescribed}. If the last
monic also respects its weight, and a term with $x^d$ has
additional weight at least $dI$, the same bounds therefore
hold in multiplication matrices, subtracting the source
offset and using the target offset in the shift calculation.
For a matrix of given shift with invertible initial at
$\boldsymbol\alpha=0,x=0$, invert the constant matrix first.
Its inverse has opposite shift by graded invertibility.
Expanding about it gives the same additional gains for
the inverse, since the parameter terms have strictly positive
gains. In particular these inverses converge at all corners.
For a nonzero low initial the graded invertibility follows
from the preceding graded field acting on the separate
blocks at $\boldsymbol\alpha=0$. With no preceding step
the argument uses only the last relation.
\end{proof}

\subsection{Two nearby test polynomials}

Over a tame $E/F$ as above take the two tests
\[
 G_0=f-H_0,\qquad G=G_0+b,\qquad
        \operatorname{wt}(b)=W-s+i',\quad i'>0,\qquad R=G/G_0
\]
with $b$ low. Denote the coefficients and principal characters
by $M_0,\eta_0$ and $M,\eta$. Continue to use $\Theta_a$
for the extended strict characters.

\begin{lemma}[Two nearby tests]
For these choices the character $\chi$ is trivial on $R(C_1)$.
\end{lemma}
\begin{proof}
The two comparisons
\eqref{ssep:test}, divided using \eqref{pair:central}, give
\begin{equation}\label{ssep:two}
 \frac{\Theta_1(R(C_1))}{\Theta_0(R(C_0))}
       =\frac{\eta(1+H(M))}{\eta_0(1+H(M_0))}.
\end{equation}
Indeed the trace difference of the two entries has the
same multiplier $D$ for both tests. The norm quotients
are principal as above, and $R(C_a)$ is principal since
$G_0(C_a)$ has initial $-H_0(C_a)$. Thus only restrictions
of the actual field scalars to principal units occur after
division.

Use the deformed relations \eqref{ssep:slots}. On the space
of the monic $P(x)=P_0+x\Delta P$ take the matrix
\[
       S_R(x)=R\big|_{\mathcal B(P(x))}
                 \left(R\big|_{\mathcal B(P_0)}\right)^{-1}.
\]
Here a restriction means the matrix of multiplication in the
same reduced basis, using the same parameters in both
matrices. On the spaces of $G,G_0$ take, respectively,
$S_G(x),S_{G_0}(x)$ given by multiplication by $1+xH$.
All have constant term $1$ and satisfy the linearity at each
first zero. At ones the first of these matrices is the
product $R(C(x))R(C_0)^{-1}$ for multiplication $C(x)$ by
$X$. The two factors need not commute.

For $S_R$ use $t=g$ and $I=g/2$ in
\eqref{ssep:degrees}. By \eqref{ssep:gain} each $x$ in the
last reduction gains at least $g/2$. The inverse of $G_0$
has the required bounds, by its invertible low initial.
Since $R=1+b/G_0$, every term of positive $x$-degree has
the additional gain $\rho=i'$. Multiplication by the fixed
right inverse preserves these bounds. For $S_G,S_{G_0}$
use $t=s$, $I=s/2$. The substitution for $Y$ respects
weight $W-s$ with invertible initial $H_0$. The initial
of $P_0$ is $Y^q$ and
\[
   \operatorname{wt}(D_l)-l(W-s)
               \ge g/2+l(s-g)\ge s-g/2 .
\]
Thus we have $\rho=(s-g)/2$ on the two outer spaces. In
each case the extra gain is positive, so
Lemma~\ref{ssep:projection} gives the strict character by
the linear version of \eqref{ssep:projectionvalue} with
$C=C_0,M,M_0$, respectively.

At each corner other than ones the determinant of $S_R(x)$
over the field at the first zero is the determinant of
$S_G(x)$ divided by that of $S_{G_0}(x)$, by
\eqref{ssep:cross} applied to $P(x),P_0$ and $G,G_0$.
At $x=1$ this compares all determinant factors. Differentiating
at zero gives equality of the corresponding traces over the
preceding field. To recover the weighted traces over $E$,
multiply by $\Gamma_i$ and apply $\Tr_{M_i'/E}$, valid also
for inseparable extensions. At ones subtract \eqref{ssep:log}
for $P(x),G_0$ from that for $P(x),G$. The right sides
cancel by equality of the two test degrees. By cyclicity,
since the two multipliers at $x=0$ commute with $C_0$,
we get
\[
   \tr(C_0 S_{R,{\bf1}}'(0))=
      \tr(M H(M))-
          \tr(M_0 H(M_0)).
\]
Consequently the right side of \eqref{ssep:two} equals
$\Theta_0(R(C_1)R(C_0)^{-1})$. Both factors lie in the
common strict group. We conclude that
\begin{equation}\label{ssep:zero}
                         \chi(R(C_1))=1 .
\end{equation}
\end{proof}

\subsection{Generation on one tame field}

\begin{proof}[Proof of Theorem~\ref{ssep:main}]
Choose a single tame $E/F$ of degree prime to $p$ with residue
cardinality $Q$ satisfying $Q-1>q$. Choose its ramification
index $e$ sufficiently large and prime to $2p$ that there is
$g<s<B$, $es$ odd integral, with
\[
                   (q-1)\epsilon<1/(3q),\qquad \epsilon=s-g .
\]
One may first enlarge the residue degree by an integer prime
to $p$ and then adjoin an $e$-th root of a uniformizer.
The order of $\epsilon$ modulo $e^{-1}\mathbb Z$ is $q$.

For any $i\in(eq)^{-1}\mathbb Z$ with $i\ge1/q$ there is
$0\le j<q$ for which $i'=i-j\epsilon\in e^{-1}\mathbb Z$.
Then $i'>i/2$. Choose $H_0,b$ as above with this $i'$,
possible by the low valuation basis. For each nonzero
Teichm\"uller lift $\omega$ of the residue field of $E$
take the quotient
\[
               1+\frac{a\omega^{j+1}b}{f-\omega H_0},
                   \qquad a\in\mathfrak o_E^\times .
\]
At $C_1$ each is killed by \eqref{ssep:zero}. In their
product all cross terms have degree greater than $i$.
Expand the fractions geometrically in $f/H_0$ of degree
$\epsilon$ at $C_1$. The term of exponent $k$ carries
$\omega^{j-k}$, hence the sums vanish for $0\le k<j$.
The increment at degree $i$ is the initial of
\[
           -(Q-1)a\,(b/H_0)(C_1)\,(f/H_0)^j(C_1).
\]
It runs through every nonzero initial there since the
field over $E$ is totally ramified. Descending from the
conductor on this one field proves that $\chi$ is trivial
on all its units of depth at least $1/q$.

These include the original $U_{K_1}^1$. By
\eqref{split:strict} applied on the common old strict group,
the restriction of the extended quotient is the old quotient
raised to $[E:F]$. This degree is prime to $p$ and the
strict character values have $p$-power order. Thus the old
quotient is trivial on $U_{K_1}^1$ and hence everywhere by
\eqref{ssep:strict}. Lemma~\ref{split:torsor} gives
$\pi_1=\pi_0\xi$ with $\xi$ tame. The centers give
$\xi^m=1$, so $\xi$ is unramified. The primitive test gives
$\xi(\varpi_F)^S=1$ by Theorem~\ref{pair:theorem}.
\end{proof}

\begin{corollary}[A primitive split test]\label{ssep:full}
Every totally wild split entry of degree $m>1$ has a primitive
test of some degree dividing $m/p$. Consequently equality
of centers and all smaller comparisons \eqref{ssep:test}
in these degrees determines the entry.
\end{corollary}
\begin{proof}
Take the presentation of the entry in
Proposition~\ref{split:list} and stop just before its last
proper change. Use the sequence so obtained, continued by
identities, for the test. If its degree is $D$ and the change
is at $g$ in $D v_F$ units, the denominator of $g$ is exactly
$q=m/D$ by the rule for the degree. The exponent $q(g-W)$
is prime to $p$. Now apply Theorem~\ref{ssep:main}.
\end{proof}

\subsection{Return of a system of smaller comparisons}

Here is a formulation allowing a restricted set of tests.
For each finite tame $E/F$ take a collection $\mathcal T_E$
of pairs $(Y,\tau)$ of totally wild Weil and split entries
of the same degree dividing $m/p$, with $\det Y=\omega_\tau$.
Suppose the collections are preserved by transport over $F$,
by restriction and actual lift along tame embeddings, and by
simultaneous tame twists. They need not be graphs of maps.
For $X\in\Gtw_m(F)$ say that $\pi_L\in\Atw_m(L)$ over a
tame field $L/F$ gives the required comparisons if it has
center $(\det X)\circ N_{L/F}$ and
\begin{equation}\label{ssep:row}
 \varepsilon_E(z,\pi_L^E\times\tau^\vee,\psi_E)
   =\varepsilon_E(z,X|_{W_E}\otimes Y^\vee,\psi_E)
\end{equation}
for all finite tame $E/L$ and all $(Y,\tau)\in\mathcal T_E$.

\begin{proposition}[Descent from a preparation]\label{ssep:return}
Suppose $p\nmid[L:F]$ and $\pi_L$ gives the required
comparisons. Take a tame Galois closure $\Omega/F$ of $L$.
Suppose that for some $D\mid m/p$ the second members of
$\mathcal T_E$ include every entry of degree $D$ for every
finite tame $E/\Omega$, and that $\pi_L^\Omega$ has a
primitive test of degree $D$ over $\Omega$. There is a unique
$\pi\in\Atw_m(F)$ of center $\det X$ with $\pi^L=\pi_L$,
and it gives the required comparisons over $F$. If some
member of $\mathcal T_L$ gives a primitive test for $\pi_L$,
these comparisons determine $\pi$ even without specifying
its lift.
\end{proposition}
\begin{proof}
By transport of all the tests, every conjugate of
$\pi_L^\Omega$ gives the same comparisons over $\Omega$ and
its tame extensions. Their centers agree. For each split test
of degree $D$ choose a corresponding first member. The right
side of \eqref{ssep:row} is common to the conjugates, so
Theorem~\ref{ssep:main} identifies them. The lifted class is
therefore fixed, and Corollary~\ref{split:return} gives a
unique $\pi$ of center $\det X$ with $\pi^L=\pi_L$.

Fix any finite tame $K/F$ and $(Y,\tau)\in\mathcal T_K$.
Over any field factor $M$ of $K\otimes_F L$ and every
further tame extension, the lifted pair gives the desired
comparison by transitivity and transport, including the
embedding of $L$ into $M$. All tame twists of the first
entry are allowed, by moving their inverses to the test.
Choose a factor with $p\nmid[M:K]$, possible since the
degrees sum to $[L:F]$. Apply Lemma~\ref{inv:return} over
$K$ with this extension. The degrees are distinct, the
centers agree, Proposition~\ref{ret:base} gives
\eqref{inv:base}, and Theorem~\ref{ret:primary} supplies
the $p$-power assertion. Thus \eqref{ssep:row} holds over
$K$. This proves existence at all testing fields.

If a second representation over $F$ gives the comparisons,
the two lifts to $\Omega$ agree by Theorem~\ref{ssep:main}.
Their classes over $F$ therefore agree by Lemma~\ref{split:fixed}.
The possible difference is an unramified twist of order
dividing $m$. Under the additional hypothesis the comparison
over $L$ with the primitive test kills its norm pullback by
unramified variation. Since $p\nmid f(L/F)$ the original
twist is trivial.
\end{proof}

\begin{corollary}[Uniqueness before the tame extension]\label{ssep:prepared}
In the setting of \S\ref{inv:sec}, let $m=d$ and suppose
$\mathcal R_L(X|_{W_L})$ is nonempty on a finite tame
extension $L/F$ of degree prime to $p$. Then $\mathcal R_F(X)$
is a singleton and its member lifts to the given member
over $L$.
\end{corollary}
\begin{proof}
Use $(Y,C_E(Y))$ for all smaller degrees in
Proposition~\ref{ssep:return}. The lower compatibilities and
surjectivity give the assumptions on the collections. The
primitive tests over $L$ and $\Omega$ exist by
Corollary~\ref{ssep:full}. Alternatively a primitive arithmetic
test in the collection gives such a test by equality of
exponents, and its exponent stays prime to $p$ under tame
scaling. No condition on the residue degree of the normal
closure is used.
\end{proof}

\section{From character twists to pairs of unequal slopes}
\label{sl:sec}

We work in either characteristic, with $p\ge11$. Fix an
additive character $\psi_F$ of conductor one and use trace
pullbacks. Say that $V,\pi$ satisfy the \emph{character
tests} if they are totally wild of the same degree, have
$\omega_\pi=\det V$, and satisfy \eqref{ld:desired} over
every finite tame extension, using the actual lifts of
Theorem~\ref{split:lift}. In degree one use reciprocity.
We write tensors and pairs here without dualizing the
second entry.

\begin{theorem}[Pairs of different slopes]\label{sl:main}
Let $V,\pi$ and $W,\tau$ satisfy the character tests. If
$V,W$ have different slopes, then
\[
 \varepsilon_F(s,\pi\times\tau,\psi_F)
                  =\varepsilon_F(s,V\otimes W,\psi_F).
\]
Both Euler factors are one. The assertions hold also on
every finite tame extension and for every additive character.
\end{theorem}

We give the proof in several steps. We shall first evaluate
the split quotient from the individual tests and then compute
the same quotient by induction of Weil representations.
The first calculation involves two separate inducing fields.
The second involves all the field factors of their tensor
product. We compare the translation terms in the quadratic
sums by transitivity of norms.

\subsection{The split quotient and the inducing data}
Write $r=\dim V$, $N=\dim W$, and order the entries so that
their slopes are $t>b$. Symmetry permits this ordering.
If either entry is a character the assertion is immediate.
Hence $r,N>1$ and $b>0$. The normalized levels on the split
side are $t,b$ by the standard exponents in the character tests.

\begin{definition}[The two quotients]
Put
\[
 Z_{\rm s}=\frac{\Delta_F(\pi\times\tau)}{\Delta_F(\pi)^N},
 \qquad
 Z_{\rm a}=\frac{\Delta_F(V\otimes W)}{\Delta_F(V)^N},
\]
where the individual split factor uses the trivial line.
\end{definition}

\begin{lemma}[The strict trace rule]
Take the final coefficients $A,B$ of the presentations of
Proposition~\ref{split:list}, and the principal parts
$\eta_A,\eta_B$ of their field characters. Both paths
may be prescribed since the first nonzero depths differ.
The characters on field units have the strict trace rule
\begin{equation}\label{sl:strict}
 \eta_A(1+y)=\psi_F(\tr(Ay))
                                  \qquad(v(y)>t/2),
\end{equation}
and likewise for $B$ at $b$. Here $v=v_F$ extended to all
fields, and $\tr$ denotes matrix trace.
\end{lemma}
\begin{proof}
The formula \eqref{split:strictchange} telescopes on this group
from the scalar start. This applies also on the tame lifts,
using the same matrices and the norm pullbacks of the
principal characters by \S\ref{split:prescribed}.
\end{proof}

Throughout, when retaining $v$ over an extension of ramification
index $e$ we divide its normalized breaks by $e$.

\begin{definition}[The expression on the split side]
Set
\[
 D_A=\det A,\quad P_A(Z)=\det(A+Z),\quad
 f_B(X)=\det(1+XB),\quad g_A(X)=\det(1+XA^{-1}).
\]
When changing a coefficient we include its principal character
in the change. Define
\begin{equation}\label{sl:ordinary}
 \mathcal D(A,B)=
  (\det W)(D_A)^{-1}\eta_B(g_A(B))^{-1}
      \eta_A(f_B(A^{-1}))^{-1}\psi_F(r\tr B).
\end{equation}
Both character arguments are principal by $t>b$.
\end{definition}

\begin{lemma}[Evaluation of the split quotient]
We have $Z_{\rm s}=\mathcal D(A,B)$.
\end{lemma}
\begin{proof}
Apply
Theorem~\ref{pair:theorem} with second entry $\tau^\vee$,
using coefficient $-B$ and inverse field character.
The dual prescription follows by inversion in
\eqref{split:strictchange} and \eqref{split:op}, and by
duality of the normalized operators in Lemma~\ref{split:weil}
(the trace condition is preserved). In \eqref{pair:args}
the two arguments are
$A^N f_B(A^{-1})$ and $P_A(B)=D_A g_A(B)$.
The resultant agrees with $D_A^N$ modulo principal units.
Thus its valuation is $-rNt$ and its square class is
that of $D_A$, since $N$ is odd. The Gaussians cancel
upon dividing by the standard value to the power $N$,
as do the scalar at $A$ and the additive term from $A$.
This gives \eqref{sl:ordinary}. In particular
\[
                      P_{V,\psi_F}\sim D_A
\]
by the tame character tests for $\pi$ against a line.
\end{proof}

For a single entry of degree $a$ and slope $x>0$ write
$M$ for its coefficient, $\eta_M$ for its principal
character and $\omega$ for its center. For a character
$\chi$ of positive slope $s\ne x$, let $c$ be its coefficient
on the closed half with the rule of \eqref{ret:line}. Use
$c=0$ at a tame character.

\begin{corollary}[Tests by characters]
For the two possible slope orders, the normalized split factors are
\begin{equation}\label{sl:tests}
 \begin{aligned}
 s<x:\quad&
 \chi(P_M(c))^{-1}\eta_M(1+c/M)^{-1}\psi_F(ac),\\
 s>x:\quad&
 \omega(c)^{-1}\chi(f_M(1/c))^{-1}
      \eta_M(1+M/c)^{-1}\psi_F(\tr M).
 \end{aligned}
\end{equation}
Here $P_M(c)=\det(M+c)$ and $f_M(Y)=\det(1+YM)$.
The first is the twisted value divided by the individual
value. The second is the twisted value divided by
$\Delta_F(\chi)^a$. The formula over every tame extension
uses its trace character and the lifted center.
\end{corollary}
\begin{proof}
Apply the calculation of the split quotient with the character
as the second entry if $s<x$ and as the first if $s>x$.
\end{proof}

Make a common tame change of degree prime to $p$ by the Sylow
construction of \S\ref{line:sec} for the joint finite image
after unramified twists. We return from this change at the end.
Retain the letters for the new base and normalized data,
restoring unramified twists in the inducing characters.

\begin{definition}[The inducing fields]
Choose minimum-different systems of lines for the two entries,
\[
               V=\Ind_{W_K}^{W_F}\xi_K,\qquad
               W=\Ind_{W_L}^{W_F}\xi_L.
\]
Both fields are totally ramified, the permutation signs are
trivial and the two determinants are the restrictions of the
respective characters. For every intermediate field $J$ use
\[
 r_J=\frac{v_J(\mathfrak D_{J/F})-e(J/F)+1}{e(J/F)}
\]
as in \eqref{line:trace}. Thus $\psi_J$ is trivial above
order $-r_J$ in $v$-units and nontrivial at that grade.
Write $u_J$ for the last positive break of its permutation
action, using zero if there is none.
\end{definition}

\begin{lemma}[Bounds in base units]
For either $I=K,L$ let $x=t,b$ respectively, and set
\[
 w=r_I,\quad A_0=u_I-w,\quad C_0=x-w,\quad D=v(p)
\]
with $D=+\infty$ in equal characteristic. In this paragraph
$A_0$ denotes a displacement in base units. Then
\begin{equation}\label{sl:min}
        C_0\ge2A_0>0,\qquad w,D\ge(p-1)A_0 .
\end{equation}
\end{lemma}
\begin{proof}
The entire proof of Lemma~\ref{line:minimum} uses only
irreducibility on wild inertia, the minimizing choice and the
$p$-group condition. The central automorphism, the quotient
character if $C_0<2A_0$, and its smaller-different induction
exist without any coprimality of the Swan conductor.
The bounds in that lemma have been divided by $[I:F]$.
\end{proof}

Put $\ell(C)=\min(C/2,(p-1)(C-A_0)/p)$ for $C\ge C_0$.
As $3\ell(C_0)>C_0$, choose $\beta_I$ of valuation $-x$ with
\begin{equation}\label{sl:beta}
 \xi_I(1+y)=\psi_I(\beta_I P_2(y))
                      \qquad(v(y)\ge\ell(C_0)).
\end{equation}
Inequalities on a field are rounded there. Existence and
persistence under tame extension follow from the quadratic
coordinate and the cubic norm estimate in \S\ref{line:sec}.
Write $A',B'$ for the multiplication matrices of
$\beta_K,\beta_L$ on their full fields and use
$\eta_{A'},\eta_{B'}$ for the principal parts of $\xi_K,\xi_L$.
They satisfy \eqref{sl:strict} since $C_0\le x$.
No coefficient is required to generate its inducing field.

\subsection{The scalar translation as a function of the power sums}

\begin{definition}[Indices of the elementary functions]
Continue with either $I$ and its $x,w,A_0,C_0$. For a positive
upper index $v_0$ let $o_I(v_0)$ be the common size of the
orbits on embeddings of $I$. For powers $i$ of $p$ with
$p\le i\le[I:F]$ put
\begin{equation}\label{sl:single}
 \begin{aligned}
 D_i&=(i/p-1)A_0,&
 H_i&=\int_0^{u_I}(i/o_I(v_0)-1)_+\,dv_0,\\
 E_i&=\min\{(i-1)A_0-H_i,D+D_i\},&
 M_i&=C_0-i\ell(C_0)+E_i,\qquad
 a_i=(C_0+E_i)/i .
 \end{aligned}
\end{equation}
Here $q_+=\max(q,0)$.
\end{definition}

\begin{lemma}[The adjoint coefficients]
The elementary functions admit additive representatives $\rho_i$
with the refined loss $E_i$ in \eqref{sl:single}. The same
representatives work on further tame extensions.
\end{lemma}
\begin{proof}
The first bound on $E_i$ is
$\int_0^{u_I}(\min(i,o_I)-1)\,dv_0/o_I$, at most $w$.
It sharpens \eqref{line:indices}. Indeed the orbit of a
subset of size $i$ has size at least $\max(1,o_I/i)$.
In the different integral of Lemma~\ref{line:orbit} this
gives exactly the asserted sharper loss bound. That lemma's
proper-subset proof of the other bound is unchanged.
Consequently, for the elementary functions of $I/F$, there
are $\rho_i\in I$ satisfying
\begin{equation}\label{sl:adj}
 \psi_F(-s_i(y))=\psi_I(\rho_i y)\quad(iv(y)+w>D_i),\qquad
                  v(\rho_i)\ge-w+(w-E_i)/i .
\end{equation}
Use Lemma~\ref{line:dual} in base units. The same choices
work on every further tame extension since the positive
orbits are unchanged with the scaled indexing.
\end{proof}

\begin{lemma}[Approximate roots of scalars]
Use the indices with $M_i\ge0$. All bounds in \eqref{line:est}
apply, in particular $M_i<\min(D,w-D_i,x/2)$.
For a scalar $z\ne0$ choose $q_i(z)\in I$ with
\[
                   v(q_i(z)^i/z-1)>M_i
\]
and put $q_i(0)=0$. These choices can also be made over tame extensions.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{line:support}
for ground scalars uses an arbitrary uniformizer of $I$
and $i\mid[I:F]$. Only the support assertion for $\beta$
in that lemma used a special uniformizer. We need only
the scalar assertion here.
\end{proof}

\begin{lemma}[Variation on the inducing field]\label{sl:root}
For the arithmetic induction from $I$, the corresponding
ratios in \eqref{sl:tests} are given by the same expressions
with the primed data, multiplied by
\begin{equation}\label{sl:scalar}
    \psi_I\left(-\frac{Z_c^2}{2(\beta_I+c)}\right),\qquad
              Z_c=\sum_{i:\,M_i\ge0}\rho_i q_i(c).
\end{equation}
This holds for both strict orders and on every tame extension.
\end{lemma}
\begin{proof}
With $C=\max(x,s)-w$ the proof of Lemma~\ref{line:norm}
applies, using \eqref{sl:adj} and the sharpened
\eqref{sl:single}. In particular $C-i\ell(C)+E_i\le M_i$,
so the scalar roots have the required precision even when
$s>x$. That calculation uses neither the power support
of $\beta_I$ nor a projection involving its valuation.
It gives the quadratic rule on $v(y)\ge\ell(C)$ for
$\xi_I(\chi\circ\Nr_{I/F})$ with coefficient $\beta_I+c$
and linear correction $-Z_c y$, with
$v(Z_c)\ge-w-(C-\ell(C))$. Apply Lemma~\ref{line:stationary}
in integral field units. For $s<x$ the square class of
$\beta_I+c$ equals that of $\beta_I$ and division by the
untwisted factor gives the first assertion. For $s>x$ it
equals that of $c$. The high-character calibration of
Lemma~\ref{line:calibration} uses only the odd degree and
the different and gives the second assertion, since the
permutation sign is trivial. At a tame test the multiplier
is one. The norm and trace arguments used above commute
with tame extension, including the norm pullback of $\xi_I$.
\end{proof}

\begin{definition}[Power sums and their coefficients]
For a polynomial $f(X)=1+\sum_{j\ge1}f_jX^j$ let $p_j(f)$
be $(-1)^{j-1}$ times the coefficient of $X^j$ in $Xf'/f$.
It is the sum of the $j$-th powers of the $z$ in the factors
$1+zX$, with multiplicity, including in characteristic $p$.
For $I=K$ require $v(f_j)>-jt$ and for $I=L$ require
$v(f_j)>jb$. For $i\ge k$ among the indices of
\eqref{sl:scalar} put
\[
 P=i/k,\qquad N_{ik}=i(a_i+a_k-C_0),\qquad
 N_{ik}\le\min(M_i,P M_k)
\]
as in \eqref{line:loss}. For $h\ge0$ put
\begin{equation}\label{sl:exponents}
 (j_h,B_h)=
 \begin{cases}
  (ih+1+P,\ \beta_I^{-1-h}) & I=K,\\
  (i(h+1)-1-P,\ \beta_I^h) & I=L .
 \end{cases}
\end{equation}
All the $j_h$ are positive. With $\delta_{ik}$ the
Kronecker delta, define
\begin{equation}\label{sl:Omega}
 \Omega_I(f)=\psi_I\left(
 -\sum_{i\ge k}\frac{\rho_i\rho_k}{1+\delta_{ik}}
        \sum_{h\ge0}(-1)^h B_h q_i(p_{j_h}(f))\right).
\end{equation}
\end{definition}

\begin{lemma}[Multiplicativity of the phase]\label{sl:power}
The function $\Omega_I$ is multiplicative and independent of
the root choices. With a fixed positive margin in the coefficient
inequalities it factors through truncation at a finite degree
independent of the tame extension. On a polynomial from the
initial base it takes the extension degree as a power.
Its value on $1+cX$ at $K$ for $s<t$, or $1+X/c$ at $L$
for $s>b$, equals \eqref{sl:scalar}. At $K$ its value on
$1+cX$ for $v(c)\ge0$ is one.
\end{lemma}
\begin{proof}
Choose $\epsilon>0$ so that $v(f_j)\ge-jt+j\epsilon$
or $v(f_j)\ge jb+j\epsilon$, respectively. The same
bounds hold for $p_j(f)$ by the logarithmic derivative.
Each term in \eqref{sl:Omega} has order at least
\begin{equation}\label{sl:powermargin}
                -w+(j_h\epsilon-N_{ik})/i
\end{equation}
by \eqref{sl:adj} and \eqref{sl:exponents}. Thus only
boundedly many powers matter. For scalars of valuation
at least $v_0$, the roots $q_i$ are additive up to errors
of valuation $\ge(v_0+M_i)/i$. Indeed the $i$-th power of
the difference has this bound multiplied by $i$, since
every mixed term gains $D>M_i$. The same estimate covers
the ambiguity of the roots. This additional $M_i/i$ in
\eqref{sl:powermargin} makes the error invisible. Additivity
of the power sums gives multiplicativity. With old
coefficients the same roots work on a tame extension, and
trace transitivity gives the power assertion.

For the indicated linear factors replace the root of the
power sum by $q_i(c)q_k(c)c^h$ at $K$ or
$q_i(c)q_k(c)c^{-1-h}$ at $L$. Their $i$-th powers agree
with the power sums to relative precision at least
$\min(M_i,P M_k)$, by the binomial formula for a power
of $p$. As above this suffices in \eqref{sl:powermargin}.
The two geometric series are precisely the expansions of
$1/(\beta_I+c)$, giving \eqref{sl:scalar} after summing the
square. For integral $c$ at $K$ we may take $\epsilon=t$.
Then $j_h\epsilon>N_{ik}$ for all terms.
\end{proof}

\subsection{Interpolation from the individual character tests}

\begin{lemma}[Generation by linear factors]\label{sl:generate}
Fix a real number $a$ and a positive integer $q$. On every
field $E$ in a tower obtained by successively adjoining square
roots of a prime of $F$, take the group of series
\[
          1+\sum_{j=1}^q f_j X^j\bmod X^{q+1},
                              \qquad v(f_j)>ja .
\]
Suppose a character of this group on each field has values
of $p$-power order and restricts on earlier fields to the
old character raised to the extension degree. If each
character is trivial on the factors $1+zX$ with $v(z)>a$,
it is trivial on the whole group.
\end{lemma}
\begin{proof}
Suppose a remaining term starts with $1+cX^j$ through
degree $j$, $c\ne0$. Choose heights $h_0=0,h_j=v(c)$
and intermediate heights in a sufficiently large field of
the tower such that
\[
               a<h_1-h_0<\cdots<h_j-h_{j-1}.
\]
Indeed slightly perturb the constant slope $v(c)/j$
keeping the sum fixed, and approximate the intermediate
heights by dyadic rationals. Choose $c_i$ of valuation
$h_i$ and put $g=1+\sum_{i=1}^{j-1}c_iX^i$.
Both $g$ and $g+cX^j$ split there. At each edge rescale the variable by an element
of valuation opposite to the slope. The initial terms then
consist of two consecutive monomials. Their nonzero residue root is simple and lifts
by Hensel's lemma. Equivalently all linear factors have
coefficients of valuations the successive slopes, hence
greater than $a$. The quotient of the two polynomials
removes the degree-$j$ term without changing earlier
coefficients. Continue through degree $q$. The character
value over the resulting field is one and the degree is
a power of two, proving the assertion as $p$ is odd.
\end{proof}

\begin{proposition}[Interpolation of the two phases]\label{sl:interpolate}
On the prepared field,
\begin{equation}\label{sl:two}
        Z_{\rm s}=\mathcal D(A',B')\,
                           \Omega_K(f_{B'})\,\Omega_L(g_{A'}).
\end{equation}
\end{proposition}
\begin{proof}
Choose $b<s<t$ dyadic with odd numerator, and put
\[
 H(Z)=P_A(Z)/P_{A'}(Z)-1=\sum_{j\ge0}h_jZ^j .
\]
Then
\begin{equation}\label{sl:high}
       v(h_j)-js>s/2,\qquad v(h_j)-js\longrightarrow+\infty .
\end{equation}
To see this, use a tame extension of index $e$ with $es$
odd and integral, enlarging the residue field to have more
than $r$ nonzero elements. For each $z$ with $v(z)=-s$
choose a character with coefficient $z$ on the closed half.
Vary it by all characters of Swan conductor at most
$\lfloor es/2\rfloor$. This preserves the coefficient and
the correction of Lemma~\ref{sl:root}. The first ratios in
\eqref{sl:tests} therefore imply $v(H(z))>s/2$ by character
duality. Indeed the variation also includes unramified
characters. Clear the denominator $P_{A'}(Z)/D_{A'}$,
whose nonconstant terms have positive weighted order at
$v(Z)=-s$. Evaluating the resulting polynomial of degree
at most $r$ at a fixed $z$ times $r+1$ distinct residue
units separates its coefficients by a unit Vandermonde
determinant. Divide back by the denominator using its
convergent geometric expansion. This gives \eqref{sl:high},
including the limit. The bound at the constant term is
consistent with $D_A/D_{A'}\in U_F^1$ from tame tests.

For every further tame testing field $E$ and $v(z)>-s$,
the lower line ratios now give
\[
 \frac{\eta_A(1+z/A)}{\eta_{A'}(1+z/A')}\,
       \psi_E(zH(z))\,\Omega_K(1+zX)=1 .
\]
The characters in this display and below are lifted to $E$.
For $v(z)<0$ use a test of coefficient $z$, whose strict
rule applies to $1+H(z)$ by \eqref{sl:high}. For integral
$z$ both principal terms evaluate to $\psi_E(rz)$, and
the remaining factors are one. Apply Lemma~\ref{sl:generate}
with $a=-s$ to the character
\[
 \frac{\eta_A(f(A^{-1}))}{\eta_{A'}(f(A'^{-1}))}
   \psi_E\left(\sum_{j\ge0}h_j p_{j+1}(f)\right)\Omega_K(f).
\]
Indeed the principal evaluations ignore degrees $j$ with
$j(t-s)>t$. The additive sum ignores all sufficiently large
$j$ by \eqref{sl:high}, uniformly since $v(p_{j+1}(f))
\ge-(j+1)s$. Use Lemma~\ref{sl:power} with margin $t-s$
for the last factor. A single truncation thus works, the
values have $p$-power order, and the power rule follows
from norms and traces. Evaluating the identity at $f=f_B$
gives
\begin{equation}\label{sl:first}
 \frac{\eta_A(f_B(A^{-1}))}{\eta_{A'}(f_B(A'^{-1}))}
             \eta_B(1+H(B))=\Omega_K(f_B)^{-1}.
\end{equation}
Here $p_j(f_B)=\tr(B^j)$ and the trace
evaluation of $1+H(B)$ is valid since $v(H(B))>b/2$.
The ratio of the lower field arguments, with their center
terms, is exactly $1+H(B)$ since $D_A/D_{A'}$ is principal
and $\eta_B$ on principal base units equals $\det W$.
Thus \eqref{sl:first} gives
$Z_{\rm s}=\mathcal D(A',B)\Omega_K(f_B)$.

For the lower coefficient put
\[
 U(Y)=f_B(Y)/f_{B'}(Y)-1=\sum_{j\ge1}u_jY^j,\qquad
                    u_1=\tr(B-B').
\]
Use the second line ratios in \eqref{sl:tests} with
coefficient $1/y$ for $v(y)=s$, and repeat the variation
with $es$ odd. Clearing $f_{B'}$, using $N+1$ residue
multipliers and dividing back gives
\begin{equation}\label{sl:low}
       v(u_j)+js>s/2,\qquad v(u_j)+js\longrightarrow+\infty .
\end{equation}
For $v(y)>s$ the absence of a constant term gains the
additional $v(y)-s$, so $v(U(y))>v(y)/2$.
Using the strict rule at $1+U(y)$ now yields
\[
 \frac{\eta_B(1+yB)}{\eta_{B'}(1+yB')}\,
       \psi_E(U(y)/y-u_1)\,\Omega_L(1+yX)=1 .
\]
The subtraction is from the additive terms of the upper
line ratios. For $y=0$ take the quotient $U(y)/y$ to
mean $u_1$. Apply Lemma~\ref{sl:generate} with $a=s$ to
\[
 \frac{\eta_B(g(B))}{\eta_{B'}(g(B'))}
     \psi_E\left(\sum_{j\ge2}u_j p_{j-1}(g)\right)\Omega_L(g).
\]
This time \eqref{sl:low}, the bounds $j(s-b)>b$ for large
$j$ and Lemma~\ref{sl:power} with margin $s-b$ give the
uniform truncation. At $g=g_{A'}$ the additive argument is
\[
       \tr(A'U(A'^{-1}))-r u_1 .
\]
The first term evaluates $\eta_{A'}(1+U(A'^{-1}))$ since
$v(U(A'^{-1}))>t/2$. Thus
$\mathcal D(A',B)=\mathcal D(A',B')\Omega_L(g_{A'})$.

Finally \eqref{sl:low} holds for dyadic $s$ decreasing
to $b$, so $v(u_j)+jb\ge b/2$. Taking the logarithmic
derivative gives
\[
              v(p_j(f_B)-p_j(f_{B'}))\ge -jb+b/2 .
\]
In \eqref{sl:powermargin} for $K$ at margin $t-b$ this
change gives an additional $b/(2i)$ up to the invisible
root error. Since $j_h(t-b)+b/2>t/2\ge N_{ik}$,
$\Omega_K(f_B)=\Omega_K(f_{B'})$. This proves
\eqref{sl:two}.
\end{proof}

\subsection{Relative norm coefficients}

\begin{definition}[Relative breaks]
Order the inducing fields now by their permutation breaks.
Write $I,T$ for $K,L$ in the order $u=u_I\ge u_T$.
Keep the slope order in \eqref{sl:ordinary}. Write
$\beta=\beta_I$, $\gamma=\beta_T$, of orders $-x,-x'$
respectively, with $\{x,x'\}=\{t,b\}$. Set
\begin{equation}\label{sl:cut}
 A_0=u-r_I,\qquad d=t-u,\qquad L_*=(p-1)d/p .
\end{equation}
Here $d$ is a difference of breaks. By \eqref{sl:min}
$d\ge A_0>0$. Take a tower from $F$ to $T$ of cyclic
extensions of degree $p$ by a subgroup chain in the finite
$p$-group. For an intermediate field $B$ and one field
factor $J$ of $I\otimes_F B$ set
\[
       l=r_B,\quad w=r_J,\quad A_*=u-w,\quad C=t-w=d+A_* .
\]
\end{definition}

\begin{lemma}[The different in the relative tower]
The relative orbit sizes give the different integrals
\eqref{sl:integrals}, even when $J/B$ has an unramified part.
\end{lemma}
\begin{proof}
The embeddings are specified by the factor. The last
permutation break of $J$ is $u$ since it contains $I$
and is generated by the two images. In particular
$0<A_*\le A_0$. On $0<v_0\le u$ put
\[
        d\lambda=dv_0/o_J(v_0),\qquad a=o_J(v_0)/o_B(v_0).
\]
By the different integral of Lemma~\ref{line:orbit},
\begin{equation}\label{sl:integrals}
       \int d\lambda=A_*,\qquad
       \int(a-1)\,d\lambda=w-l,\qquad a\le e(J/B).
\end{equation}
In fact $a$ is the orbit size on the embeddings of $J$
extending the given embedding of $B$, under the subgroup
of the upper group fixing this embedding of $B$. The upper
index for $B$, divided by $e(B/F)$, has differential
$dv_0/o_B(v_0)$ by the subgroup formula. These identities
allow an unramified part in $J/B$.
\end{proof}

\begin{definition}[Retained powers]
For powers $j\ge p$ of $p$ use the relative quantities
\begin{equation}\label{sl:tower}
 \begin{aligned}
 D_j&=(j/p-1)A_*,& H_j&=\int(j-a)_+\,d\lambda,\\
 E_j&=\min\{(j-1)A_*-H_j,D+D_j\},&
 M_j&=C-jL_*+E_j,\\
 Q_j&=\min\{D,w-l-D_j\},&
 B_j&=jL_*-C-D_j .
 \end{aligned}
\end{equation}
In this calculation $B_j$ is a real number distinct from
the coefficients in \eqref{sl:exponents}. Set $E_1=0$.
We have $E_j\le w-l$ by \eqref{sl:integrals}. Retain
a power $j$ at this stage if
\begin{equation}\label{sl:retain}
                             jL_*\le t-l .
\end{equation}
\end{definition}

\begin{lemma}[Bounds for a retained power]
The list decreases as $B$ increases. We have
\begin{equation}\label{sl:room}
 B_j\ge(j(p-2)/p-1)d>0,\quad M_j\le t-l-jL_*,
                       \quad Q_j\ge M_j+B_j .
\end{equation}
\end{lemma}
\begin{proof}
For a retained $j$ one has $w-l\ge jL_*-C>D_j$,
hence $Q_j>0$. Also $j\mid e(J/B)$, since the latter
is a power of $p$ and $w-l\le(e(J/B)-1)A_*$.
\end{proof}

\begin{lemma}[Weights in the norm polynomial]\label{sl:weighted}
Let $s_j^{J/B}$ be the coefficient of $X^j$ in the norm
polynomial of $1+Xy$ over $B$, considered as a function
of $y\in J$. For each retained $j$ there exist $\rho_j\in J$
and, for $z\in B^\times$, $q_j(z)\in J$ with
\begin{align}
 v(\rho_j)&\ge-w+(w-E_j)/j,\qquad
                  v(q_j(z)^j/z-1)\ge Q_j,\label{sl:rhoroot}\\
 \psi_B(-s_j^{J/B}(y))&=\psi_J(\rho_j y)
                                  &&(jv(y)+w>D_j),\label{sl:adjrel}\\
 \psi_B(zs_j^{J/B}(y))&=\psi_J(-\rho_j q_j(z)y)
                           &&(jv(y)+v(z)+w>D_j).\label{sl:weightednorm}
\end{align}
Take $q_j(0)=0$. At $B=F$ we may use the adjoints of
\eqref{sl:adj} and choose the roots with the precision
of \eqref{sl:rhoroot}.
\end{lemma}
\begin{proof}
The orbit estimate for a subset of size $j$ gives loss
at most $\int(\min(j,a)-1)\,d\lambda$ from the trace
gain $w-l$. Indeed its orbit has size at least
$\max(1,a/j)$ at each relative index. For a proper
nonempty subset, or two nonempty colors of total size $j$,
the same argument using a smallest orbit inside a color
bounds the loss by $D_j$, as in Lemma~\ref{line:orbit}.
For a subset of loss $E$ apply \eqref{line:sub} relatively
to its $j/p$-subsets with entries one. The trace between
the stabilizer fields gains at least $E-D_j$, so
$E\le D+D_j$. This proves $E\le E_j$. In particular
\[
           v(s_j^{J/B}(y))\ge jv(y)+w-l-E_j .
\]
For arbitrary degree $m$ with $p$-part $m_0$ we may
use the loss $\int(\min(m_0,a)-1)\,d\lambda$ by the
smallest orbit argument. These estimates use
\eqref{sl:integrals} even after the relative action has
stopped. The mixed-term estimate and duality with the
cutoff $-l$ on $B$ give \eqref{sl:adjrel} and the bound
on $\rho_j$ as in Lemma~\ref{line:dual}. If $E_j\le D_j$
take $\rho_j=0$.

For the root calculation first replace $B$ by its maximal
unramified extension in $J$. The relative different excess
in $v$-units is still $w-l$. The greatest relative
displacement of a uniformizer of $J$ is at most $A_*$.
Indeed the last relative permutation break in base units is
at most $\int_0^u dv_0/o_B(v_0)=u-l$ by the subgroup
formula. Subtract $w-l$ using the coset calculation of
Lemma~\ref{line:minimum} over the unramified base.
For this last calculation the maximum is attained on a
coset meeting the last lower group in the faithful
permutation action. Now the Eisenstein calculation of
Lemma~\ref{line:support} bounds all excluded exponents
for the prime of this base below by $w-l-D_j$. Its
initial exponent is divisible by $j$. Taking Frobenius
roots in the residue expansion strictly below relative
precision $Q_j$ gives \eqref{sl:rhoroot}, including for
a negative valuation of $z$.

On an orbit of loss $E$ the product of the $j$ conjugates
of $q_j(z)$ differs from $z$ by a term of valuation at least
$v(z)+\min(Q_j,E-D_j)$, by evaluation of the monic
polynomial on one root as in \eqref{line:mult}. Since
$Q_j\ge E-D_j$, tracing the difference times the product
of $y$-entries gives valuation at least
$jv(y)+v(z)+w-l-D_j>-l$. Use \eqref{sl:adjrel} on
$q_j(z)y$ to obtain \eqref{sl:weightednorm}.
At $B=F$ the loss bounds in \eqref{sl:single} and
\eqref{sl:tower} agree, and $Q_j$ is strictly greater
than the individual $M_j$ of \eqref{sl:single} whenever
that index is active, by \eqref{line:est}.
\end{proof}

For a product of fields with the same relative invariants,
the identities \eqref{sl:adjrel} and \eqref{sl:weightednorm}
hold with the coefficient of the whole algebra and the
product of the characters. Indeed in each mixed term a
positive subsize is less than $j$, giving a gain at least
$w-l-D_j$. The other factors gain at least zero. Use the
least valuation among the components.

\subsection{Trace of a quadratic term}
Let $i\ge k\ge p$ be powers of $p$, $P=i/k$. For $c\in J$
and $z\in B$ with
\begin{equation}\label{sl:margin}
                m=i v(c)+v(z)-(i-1-P)t\ge0
\end{equation}
define
\[
 \Phi_{J/B}(c,z)=\psi_J(c\rho_i\rho_k q_i(z))
\]
when $i$ is retained, and set the value equal to one
otherwise. Zero arguments give one. Put
\[
              N_{ik}=(1+P-i)C+E_i+P E_k .
\]
This uses the common slope $t$ in $C$, also if $x=b$.
The order of the argument is at least $-w+(m-N_{ik})/i$,
and
\begin{equation}\label{sl:loss}
 \begin{aligned}
 N_{ik}&\le\min(M_i,P M_k),\\
 N_{ik}&\le(1+P)A_*-(i-1-P)(d-A_*)-H_i-PH_k .
 \end{aligned}
\end{equation}
For the first use $(C+E_j)/j\le A_*+d/j\le C-L_*$
for $j=i,k$. The second follows by substitution.
In particular $\min(D,Q_i,P Q_k)>N_{ik}$ when $i$ is
retained, by \eqref{sl:room}. Root choices in $\Phi$
are immaterial by the binomial estimate of Lemma~\ref{sl:power}.

\begin{proposition}[Trace at a cyclic step]\label{sl:trace}
At a cyclic step $B'/B$ of the tower let
$\mathcal J=J\otimes_B B'$. For $z\in B'$ satisfying
\eqref{sl:margin} and $c\in J$ we have
\begin{equation}\label{sl:qtrace}
 \prod_{J'\mid\mathcal J}\Phi_{J'/B'}(c,z)
                 =\Phi_{J/B}(c,\Tr_{B'/B}z).
\end{equation}
\end{proposition}
\begin{proof}
The algebra $\mathcal J$ is a field or a product of $p$
copies of $J$. In the latter case the new invariants
are common to all the components since the different
integrals use the same images of $J,B'$ and all conjugate
embeddings of $B'/B$ have the same stabilizer. Use primes
on the new invariants. If $i$ is omitted before the step
it remains omitted. If it first drops out, then
$l'-l>t-l-iL_*\ge N_{ik}$. Tracing $z$ gains $l'-l$,
so both sides are one. We may assume $i$ retained at
both stages.

Put
\[
 R=u-w',\quad W_0=w'-l',\quad
 U=(l'-l)/(p-1),\quad h=k/p,\quad f=o_{B'}/o_B .
\]
The relative orbit size $f$ is $1$ or $p$. Integrating
the different formulas gives
\begin{equation}\label{sl:step}
 u-l'=\int(a/f)\,d\lambda,\qquad
 U=\int_{f=p}(a/p)\,d\lambda,\qquad U\le u-l' .
\end{equation}
Let $S_j(y)$ denote the coefficient of degree $j$ in the
norm polynomial of $1+Xy$ from the whole algebra
$\mathcal J$ to $B'$. We first prove, for
$v(y)\ge L_*-t/k$ on every component,
\begin{equation}\label{sl:stepnorm}
 \psi_B(-s_k^{J/B}(\Tr_{\mathcal J/J}y))
       =\psi_{B'}(-S_k(y))\psi_B(-\Nr_{B'/B} S_h(y)).
\end{equation}

Compare the coefficients of degree $k$ of the two composed
norms to $B$. Through $J$ the selection of linear terms
on $k$ embeddings gives the coefficient on the left.
Every other selection has some degree at least two on
a nonempty set of at most $k/2$ embeddings. A smallest
orbit in that set under the stabilizer has size at most
$k/p$, as orbit sizes are powers of $p$. Thus its orbit
sum gains at least $w-l-D_k$ beyond $kv(y)$ by the same
colored-subset bound. This suffices since
$kL_*-t+w-D_k=B_k>0$.

Through $B'$ the selections on one embedding give
$\Tr_{B'/B} S_k(y)$. A constant assignment gives the
norm of $S_h(y)$. Every remaining assignment has a
full cyclic orbit and gains $l'-l$ by trace. At least
one positive subsize is less than $k$ and gains
$W_0-D'_k$ in its coefficient as well, also for the
product algebra. The total order is greater than $-l$
since $kL_*-t+w'-D'_k>0$. This proves
\eqref{sl:stepnorm}.

By the same additive duality as in Lemma~\ref{sl:weighted}
choose $\theta\in B'$ with
\[
 \psi_B(-\Nr_{B'/B}v_1)=\psi_{B'}(\theta v_1)
             \quad(pv(v_1)+l'>0),\qquad
 v(\theta)\ge-l'+l/p=-(p-1)(l'+U)/p .
\]
In fact mixed terms gain $l'-l$ by cyclic trace and
the norm is invisible for $pv(v_1)+l>0$.
On the indicated lattice,
\[
 v(S_h(y))\ge h v(y)+W_0-E'_h .
\]
For mixed products when $h>1$, the loss on a positive
proper subsize is at most both
$\int(\min(h,a')-1)d\lambda'$ and $D'_h$ by its $p$-part,
hence at most $E'_h$. For $h=1$ this is the trace.
It follows that
\[
 p v(S_h(y))+l'\ge k v(y)+w'-E'_h
               \ge kL_*-(d+R)-(h-1)R>0
\]
since $R\le d$ and $k=ph$. For $h>1$ we also have
\[
 h v(y)+v(\theta)+w'-D'_h
       \ge \big((h(p-1)-1)d-hR\big)/p>0
\]
by \eqref{sl:step}. Thus we can apply
\eqref{sl:weightednorm} to $\theta S_h(y)$ when $h>1$.
For $h=1$ use ordinary trace. Apply \eqref{sl:adjrel}
to both coefficients of index $k$ in \eqref{sl:stepnorm},
using that trace to $J$ cannot lower valuation. Duality
on each component separately gives
\begin{equation}\label{sl:smaller}
 \rho'_k=\rho_k+
 \begin{cases}
       \rho'_h q'_h(\theta)&h>1,\\
       -\theta&h=1
 \end{cases}
 +\epsilon,\qquad v(\epsilon)>-w'-L_*+t/k .
\end{equation}
Indeed the error pairs trivially with every element of
order at least $L_*-t/k$, giving exactly the displayed
strict inequality even after rounding to the field lattice.

We now prove \eqref{sl:qtrace} by induction on $k$.
Substitute \eqref{sl:smaller} for the second adjoint,
including when $i=k$. The error is invisible since
$v(\rho'_i)\ge-(1-1/i)u$ by \eqref{sl:rhoroot} and hence
\[
 v(c\rho'_i q'_i(z))\ge-t/k+(1-1/i)d+m/i
                             \ge L_*-t/k+m/i.
\]
For the term with $\rho_k$ put $y=c\rho_k$. We have
\[
       i v(y)+v(z)\ge-t+(i-P)d+m\ge iL_*-t+m .
\]
So \eqref{sl:weightednorm} applies at both stages. This
term on the left of \eqref{sl:qtrace} is exactly
\[
 \psi_{B'}(-z S_i(y))
      =\psi_B(-\Tr_{B'/B}(z)\,s_i^{J/B}(y))
      =\Phi_{J/B}(c,\Tr_{B'/B}z),
\]
as the full norm polynomial of $y\in J$ is preserved
by scalar extension.

We show that the added term in \eqref{sl:smaller} contributes
one. The following estimate will be used in both cases,
\begin{equation}\label{sl:surplus}
 H_i+(p-1)(u-l')
   =\int\big((i-a)_++(p-1)a/f\big)d\lambda
   \ge (p-1)iA_*/p>(1+P)A_* .
\end{equation}
Here $f\le p$, $P\le i/p$ and $p\ge11$.
When $h=1$ use \eqref{sl:weightednorm} on $c\theta$,
allowed by $v(\theta)\ge-(1-1/p)u$. The additional
factor is
\[
      \psi_B\big(\Tr_{B'/B}(z\theta^i)\,s_i^{J/B}(c)\big).
\]
The trace gains $(p-1)U$ and the elementary coefficient
gains $w-l-E_i$. Adding $l$ to the order of the argument
gives at least
\[
\begin{aligned}
 &m+(i-1-P)t+w-E_i-(p-1)P(l'+U)+(p-1)U\\
 &\qquad\ge m+(i-1-P)(d-A_*)-(1+P)A_*+H_i+(p-1)(u-l')>0 .
\end{aligned}
\]
Indeed $i=pP$, $u-l'\ge U$, and we used
\eqref{sl:surplus}. This proves the base case.

For $h>1$ we can omit a zero $\theta$. Otherwise put
$z_1=z\theta^{pP}$. The new margin for $i,h$ is
\[
 m_1=m+(p-1)Pt+pP v(\theta)
             \ge m+(p-1)P(d+u-l'-U)>0 .
\]
In the new term we may replace $q'_i(z)q'_h(\theta)$
by $q'_i(z_1)$. Indeed the $i$-th powers agree to
relative precision at least $\min(D,Q'_i,pP Q'_h)$,
strictly above $N'_{ih}$ by \eqref{sl:room} and
\eqref{sl:loss}. The same binomial estimate on the
difference of the two roots makes the error invisible.
By induction the product is $\Phi_{J/B}(c,\Tr_{B'/B}z_1)$
for $i,h$. Its margin is at least $m_1+(p-1)U$.
By \eqref{sl:loss} the loss is at most $(1+pP)A_*-H_i$.
Their difference is at least
\[
             m-(1+P)A_*+H_i+(p-1)(u-l')>0
\]
by $d\ge A_*$, $P\ge1$, \eqref{sl:step} and
\eqref{sl:surplus}. This proves the induction and the
proposition.
\end{proof}

\subsection{The arithmetic quotient}
At the last stage take one field factor $J$ of
$I\otimes_F T$, with $B=T$ in \eqref{sl:tower}. Use
$\beta,\gamma$ for the images on this factor. Put
\[
 Z_J=\sum_{j\ {\rm retained}}\rho_j q_j(\gamma),\qquad
                         l=r_T,\quad w=r_J .
\]
The lower of the two slopes need not belong to $T$.

\begin{lemma}[The arithmetic phase]\label{sl:tensor}
The arithmetic quotient is
\begin{equation}\label{sl:phase}
 Z_{\rm a}=\mathcal D(A',B')\prod_J
                  \psi_J\left(-\frac{Z_J^2}{2(\beta+\gamma)}\right).
\end{equation}
\end{lemma}
\begin{proof}
The inducing character on $J$ is
$\zeta_J=(\xi_I\circ\Nr_{J/I})(\xi_T\circ\Nr_{J/T})$
by Mackey. First suppose $C\ge2L_*$ and $v(y)\ge L_*$.
Here $3L_*>C$ and $pL_*>t-r_I$, since $A_*\le A_0\le d$.
For the norm to $I$ all terms of degree at least $p$
are thus invisible after applying the coefficient $\beta$.
The required depth in \eqref{sl:beta} is at most
$(1-1/p)(x-u)\le L_*$. For the norm to $T$ the linear
trace has order at least $L_*+w-l$. This is at least
$(1-1/p)(x'-u_T)$ since on $(u_T,u]$ the orbit for $T$
is trivial and that for $J$ has size at least $p$,
giving $w-l\ge(1-1/p)(u-u_T)$ by integration.

For the latter norm a degree $j\ge3$ with $p$-part $m_0$
has order at least
\[
                   jL_*+w-l-(m_0-1)A_* .
\]
It is invisible above $t-l$ when $m_0=1$, or
$j\ge2m_0$ with $m_0\ge p$, since respectively $3L_*>C$
or $2m_0L_*-(m_0-1)A_*>C$. Only powers satisfying
\eqref{sl:retain} can remain, by the elementary bound
$jL_*$. Each has order strictly greater than $(t-l)/2$.
Indeed its loss from $t-l$ is at most
\[
       \min(t-l-jL_*, C-jL_*+(j-1)A_*)<(t-l)/2,
\]
using $2jL_*>C+(j-1)A_*$. Thus it satisfies the required
depth of \eqref{sl:beta} and its square is invisible.
Its product with the linear trace is invisible too by
$(j+1)L_*>C$ and the trace gain $w-l$.

For either norm to a field of normalized different $v_1$
the ordinary power traces of degree $j$ have order
$\ge jL_*+w-v_1$. The second elementary function is
half the difference of the square of the trace and the
trace of the square. It therefore has sufficient depth
and its first term cancels in $P_2$ of the increment.
All products of traces of total degree at least three
are invisible by $3L_*>C$. The preceding estimates and
\eqref{sl:weightednorm} consequently give
\begin{equation}\label{sl:productrule}
      \zeta_J(1+y)=\psi_J\big((\beta+\gamma)P_2(y)-Z_Jy\big).
\end{equation}
In applying \eqref{sl:weightednorm} we have
$jL_*-t+w-D_j=B_j>0$. The bound
$(C+E_j)/j\le C-L_*$ gives $v(Z_J)\ge-t+L_*$.

If $C<2L_*$, take $v(y)\ge C/2$ instead. To either
target the first trace has order at least
$C/2+w-v_1\ge(t-v_1)/2$. The terms of degree $j\ge p$
have order at least $jC/2+w-v_1-(j-1)A_*>t-v_1$
by the relative orbit estimate, since $C<2L_*$
implies $(p-2)d>pA_*$. For this estimate relative
to $I$ the integral for the radius is again bounded by
$\int dv_0/o_J=A_*$. Degrees below $p$ give just the
quadratic trace as before. Thus \eqref{sl:productrule}
holds with $Z_J$ replaced by zero. This change has no
effect on \eqref{sl:phase}, since $v(Z_J)\ge-t+L_*$
makes $v(Z_J^2/(\beta+\gamma))>-w$ in this case.

In either case $v(\beta+\gamma)=-t$. The stationary sum
of Lemma~\ref{line:stationary}, now with the residue field
of $J$ and orders multiplied by $e(J/F)$, gives the
ordinary evaluations of $\zeta_J^{-1}$ and $\psi_J$ at
$\beta+\gamma$, the Gaussian for its square class and
the phase of \eqref{sl:phase}. Explicitly, with
$a=\min(C/2,L_*)$ the averaging subgroup has orders
$>C-a$, hence selects $v(y)\ge a$ by duality at $C$.
The translation by $-Z_J/(\beta+\gamma)$ in the first
case preserves the lattice. The proof uses only
$3a>C$, the displayed character rule and the bound on
$Z_J$. It gives Swan conductor $e(J/F)C$ for the line.

We verify the constant remaining after dividing by
$\Delta_F(V)^N$. Denote by $\alpha=\beta_K$ the coefficient
of slope $t$ on the original higher field $K$ and write
$\lambda_J=\lambda_{J/F}(\psi_F)$. The quotient of
induction constants and homogeneous Gaussians is
\begin{equation}\label{sl:constant}
              \frac{\prod_J\lambda_J\mathcal G_{J,\psi_J}(\alpha)}
              {(\lambda_{K/F}\mathcal G_{K,\psi_K}(\alpha))^N}.
\end{equation}
Here the notation is that of \S\ref{ret:sec}, with the
corresponding embedding of $K$ in each $J$. Indeed the
initial of the sum is the higher coefficient and the
unperturbed inducing character on $K$ has its ordinary
quadratic rule on the closed half. Choose a scalar $c_1$
of arbitrarily negative valuation in the square class
of $\alpha$ on $K$, possible by odd total degree, and
a character $\nu$ with this closed half coefficient.
Put $\Pi_M=\Ind_{W_M}^{W_F}\mathbf1$ for any of the
fields here. The virtual representation
$\Pi_K\otimes\Pi_L-N\Pi_K$ has dimension zero and trivial
determinant since the permutation signs are trivial.
Choose $-v(c_1)$ greater than twice all its breaks and
apply \cite[Th.~4.6]{ResDH} with $\nu$. This gives
\[
      \prod_J\Delta_F(\nu\otimes\Pi_J)
                              =\Delta_F(\nu\otimes\Pi_K)^N.
\]
For all these fields the high character pulls back by
norm with coefficient $c_1$ on the closed half by the
calculation of Lemma~\ref{line:calibration}. It applies
also for arbitrary residue degree when the different
bound is measured in base units. Indeed the cubic terms
in the norm have order at least $3(-v(c_1)-r_J)/2>
-v(c_1)$ for sufficiently high order, and the quadratic
trace calculation gives the claimed rule. The character
and trace evaluations cancel, since $\sum_J[J:F]=rN$.
Induction now shows \eqref{sl:constant} is one. In
particular this calibration tests only an auxiliary
character of sufficiently high order.

Finally the products of the norms of $\beta+\gamma$
to $K,L$ over the respective embeddings are
\[
         \alpha^N f_{B'}(\alpha^{-1}),\qquad P_{A'}(\beta_L),
\]
by determinants of multiplication on the tensor algebra.
Dividing by the $N$-th power of the higher standard value
removes $\xi_K(\alpha)^{-N}$ and the additive term
$N\Tr_{K/F}\alpha$. What remains is \eqref{sl:ordinary}
for the primed data since $\xi_L|_{F^\times}=\det W$,
together with the indicated phases.
\end{proof}

\subsection{Evaluation on the two inducing fields}

\begin{proposition}[Identification of the product of phases]\label{sl:complete}
The product of phases in \eqref{sl:phase} equals
$\Omega_K(f_{B'})\Omega_L(g_{A'})$.
\end{proposition}
\begin{proof}
On each component expand the square in \eqref{sl:phase}
in pairs $i\ge k$ with multiplier $-1/(1+\delta_{ik})$.
In the expansion of $1/(\beta+\gamma)$ write a term as
$c\gamma^j$, where for $h\ge0$ we take
\[
  (c,j)=
 \begin{cases}
  ((-1)^h\beta^{-1-h},\,h)&x=t,\\
  ((-1)^h\beta^h,\,-1-h)&x=b .
 \end{cases}
\]
Put $P=i/k$ and $z=\gamma^{1+P+ij}$.
At the common order $t$ the two margins are
\[
 \begin{array}{c|c}
 x=t&(ih+1+P)(t-b)\\
 x=b&ih(t-b).
 \end{array}
\]
In particular they are nonnegative, and in either case
increase without bound. For retained indices
$q_i(\gamma)q_k(\gamma)\gamma^j$ may be replaced by
$q_i(z)$. The $i$-th powers agree to relative precision
at least $\min(D,Q_i,PQ_k)>N_{ik}$ by \eqref{sl:loss}
and the binomial estimate. This applies also at zero
margin and to negative $j$. The multiplier
$-1/(1+\delta_{ik})$ can be included in $c$. We can
therefore use \eqref{sl:qtrace} successively from $T$
to $F$ for each term. The multiplier $c$ is always in
the image of $I$, and tracing $z$ through the tower
keeps it in the corresponding intermediate base fields. The trace ideal bound preserves the
required margin on $z$, and the product over the factors
at each step is the one in Proposition~\ref{sl:trace}.
The resulting phase for this term is
\begin{equation}\label{sl:descended}
  \psi_I\left(-\frac{c\rho_i\rho_k}{1+\delta_{ik}}
                 q_i(\Tr_{T/F}\gamma^{1+P+ij})\right)
\end{equation}
with the omission convention at $I/F$.

For clarity compare the lists used at $I/F$. The loss
$E_j$ is common. The individual cutoff
$M_j(x)=x-r_I-j\ell(x-r_I)+E_j$ of \eqref{sl:single}
is at least the tower cutoff $M_j=t-r_I-jL_*+E_j$,
since
\[
            L_*-\ell(x-r_I)\ge (1-1/p)(t-x).
\]
A retained term with an individually inactive index
is thus one by \eqref{sl:loss}. Conversely, if $i$ is
omitted by \eqref{sl:retain}, its formal $M_i<0$.
The same valuation bound in \eqref{sl:loss} makes the
corresponding individual term one, using only
$v(q_i(z))=v(z)/i$. For the common indices use the
same adjoints and roots by Lemma~\ref{sl:weighted}.
The power sums for $x=t$ are $\Tr_{T/F}\gamma^{j_h}$
and those for $x=b$ are $\Tr_{T/F}\gamma^{-j_h}$,
including all multiplicities. The latter, evaluated
with the individual $x=b$, have margin $j_h(t-b)$
in \eqref{sl:powermargin}. Thus the product of
\eqref{sl:descended} is exactly the factor
\eqref{sl:Omega} belonging to $I$.

It remains to show that the factor belonging to $T$
is one. In the individual notation for this field,
\[
                N_{ik}\le (1+P)(u_T-r_T)-H_i
                                  \le 2u_T/p .
\]
The first inequality follows by substituting
$C_0\ge2(u_T-r_T)$ as in \eqref{sl:loss}. For the second,
$1+P\le2i/p$ and
$(2/p)y-(y-1)_+\le2/p$ for $y\ge0$. Integrate with
$y=i/o_T(v_0)$. The power sums from $I$ are traces of
powers of $\beta$, so they gain at least $r_I$ above
the ordinary valuation bound by the trace ideal formula.
But $r_I\ge(1-1/p)u>2u_T/p$ since all positive orbit
sizes through $u$ are at least $p$. This makes every
term invisible in \eqref{sl:powermargin}. The proposition
follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sl:main}]
Proposition~\ref{sl:interpolate}, Lemma~\ref{sl:tensor}
and Proposition~\ref{sl:complete} give $Z_{\rm s}=Z_{\rm a}$
over the prepared field. We check the return directly for
these quotients. Over the initial field $P_{V\otimes W,\psi_F}
=P_{V,\psi_F}^N$ by Lemma~\ref{res:positive} at $t$, since
$W$ is trivial there. Thus for a tame change of degree $h$,
\eqref{res:tame} applied to the permutation representation
minus $h$ trivial lines gives the new arithmetic quotient
$Z_{\rm a}^h$, since the determinant terms cancel, as do
the induction constants. Formula \eqref{sl:ordinary} gives
$Z_{\rm s}^h$ on the split side by the actual field norms,
the norm center and the trace character.

Both quotients multiplied by $(\det W)(D_A)$ have
$p$-power order. On the split side this follows from
\eqref{sl:ordinary}. On the arithmetic side apply
Lemma~\ref{ret:lower} at $t$ using $P_{V,\psi_F}\sim D_A$.
We can do this after unramified normalization to finite
image. Indeed an unramified twist of $V$ cancels in the
ratio by equality of the exponents, and a twist $\nu$ of
$W$ gives $\nu(\varpi_F)^{rNt}$, canceled in the corrected
quantity by $\nu(D_A)^N$. Since the preparation has
degree prime to $p$, equality there gives equality over
the initial field.

The individual factor for $V$ agrees by hypothesis.
Thus the central values agree. The common exponent is
$rNt$, since the tensor has sole break $t$ and the signed
resultant has the computed valuation. Both Euler factors
are one by positivity and Theorem~\ref{pair:theorem}.
Determinant covariance gives the assertion at all
additive characters. Finally the hypotheses hold after
any finite tame extension by transitivity and the two
slopes remain distinct. The same proof gives the dual
identities since the character tests pass to duals by
the functional equations and Theorem~\ref{split:lift}.
\end{proof}

\begin{corollary}[A smaller test at a different slope]\label{sl:witness}
Let $d>1$ be a power of $p$ and suppose the correspondence
and its compatibilities are known through degree $d/p$
over all the fields under consideration. Let
$X\in\Gtw_d(F)$ have a character $T$ with
$p\nmid S_F(X,T)$. Then $\mathcal R_F(X)$ of
\S\ref{inv:sec} is nonempty.
\end{corollary}
\begin{proof}
Put $V=XT^{-1}$ and $n=\Sw_F V$, prime to $p$.
Theorem~\ref{ld:line} gives a single $\pi_0$ satisfying
the character tests for $V$. Put $\pi=\pi_0 T$. This
has center $\det X$. Over a finite tame extension $M/F$
of ramification index $e$ the slope of $V|_{W_M}$ has
reduced denominator $d$, since $p\nmid en$. For
$Y\in\Gtw_b(M)$ with $b\mid d/p$ the representation
\[
                  W=Y^\vee (T\circ\Nr_{M/F})
\]
has slope of denominator dividing $b$ by Swan integrality.
It satisfies the character tests with
$C_M(Y)^\vee(T\circ\Nr_{M/F})$ by the lower-degree
correspondence. Apply Theorem~\ref{sl:main}, or just the
line test for $b=1$. Moving the character to the first
entry and using Theorem~\ref{split:lift} gives
\eqref{inv:test} for $\pi$. Thus the same extension
works for all smaller opponents and all tame fields.
\end{proof}

\needspace{11\baselineskip}
\part{The correspondence in equal characteristic}
\section{A change of parameter for simple characters}
\label{mov:sec}

We work over a finite field $\kappa$ of characteristic $p\ge11$.
Let $k>1$ be a power of $p$, $u>0$ an integer prime to $p$ and
$b=k+u$. Put
\[
  R=\kappa((y)),\quad J=\kappa((z)),\quad z=c y^b,\quad
  F=\kappa((t)),\quad \gamma=a y^{-u},\qquad a,c\in\kappa^\times.
\]
We use $d\log z=b\,d\log y$ on $R$ and $d\log t$ on $F$,
with the residue character $\psi_0$ of \S\ref{disp:sec}.
For a coefficient $A$ write $K_A=R[A]$. On each field line
we change the base by putting
\begin{equation}\label{mov:t}
                  t_A=zA .
\end{equation}
At the end of a sequence of coefficients with final term $B$
the parameter on the new space is $t=t_B$. The parameter
at an earlier term must be identified with $t$ by a change
of frame. We give this identification and the accompanying
character calculation.

Use the prescriptions of \S\ref{split:prescribed} over $R$,
starting with the common scalar $\gamma$ and its determinant
character. The latter is included in all the characters below.
Every subsequent depth is strictly smaller than $u$ in $R$
units. At a scalar step use a character with the chosen
coefficient and with the quadratic rule at the half. Thus the
nontrivial steps below $\gamma$ may include steps of unchanged
field degree. Use one choice for each symbol after a fixed
sequence of preceding choices. In a comparison of two different
sequences the first different symbols have relatively prime
homogeneous minimal polynomials.

\begin{proposition}[Change of parameter]\label{mov:main}
The substitutions \eqref{mov:t} give prescriptions of
\S\ref{split:prescribed} over $F$. A field line of degree
$g$ over $R$ has degree $kg$ over $F$ and slope $u/k$,
with the same abstract fields and the same first separation
in common chain grades. The leading unit of $t^u B^k$ is
$c^u a^b$. On each line, also with repetitions, one has
\begin{equation}\label{mov:field}
       \theta_{B,F}|_{U_{K_B}^1}
          =\theta_{B,R}|_{U_{K_B}^1}\operatorname{AS}_{K_B}(-B).
\end{equation}
Transport by the trace correction identifies the centered
systems on the old layers with their images in the new system.
The remaining summand is the layer at the half of the new
leading order. These statements apply also to the two
opposite rectangular spaces in Lemma~\ref{pair:compact}.
\end{proposition}

\subsection{The filtrations and the preceding fields}

Use integer degrees for the common filtration, taking the
period $P$ over $R$ divisible by four times the degrees of the
lines in use. A degree is the least shift of the filtration,
denoted by $v$. Include one copy of each line at every offset
modulo the shift of a field prime when a full chain is needed.
This gives all the individual and rectangular calculations
by restriction to the chosen summands. Put
\[
         N=uP,\qquad d=kP,\qquad
         l=\lfloor N/2\rfloor+1,\qquad j=\lceil N/2\rceil .
\]
We keep the integer parts so that the formulas apply on an
individual line with its own period as well. Write $Q_A$ for
the critical depth in these integer units, with $Q_A=\infty$
for a scalar. All the coefficients $A$ following the first
scalar satisfy $v(A-\gamma)>-N$, so $t_A$ has shift $d$.

\begin{lemma}[Transport of the filtration]
The substitution $t_A=zA$ preserves the coefficient algebra,
its linear centralizer and the critical depths below $N$ in
chain grades. A step of order $q<N$ admits a change of frame
congruent to the identity in degree $N-q$.
\end{lemma}
\begin{proof}
For any such coefficient one recovers the old parameter by
\begin{equation}\label{mov:inverse}
  W=\frac{t_A^u A^k}{c^u a^b},\qquad
  y=\frac{t_A^i A^m}{c^i a^{i+m}}W^{-(i+m)/b},
                        \qquad ki-um=1 .
\end{equation}
Indeed $W=(A/\gamma)^b$ and the principal $b$-th root is
unique. The formula holds also on sums, using the convergent
power series in $W-1$. Thus the old and new coefficient
algebras and their linear centralizers agree, as do their
actions on the filtration. On each simple term the degree
over the new base is multiplied by $k$ since the valuation of
$t_A$ in $K_A$ is $k[K_A:R]$.

Here is a comparison on a rectangle, including the diagonal
case. Take two coefficients $A_1,A_2$, with separate
$t_{A_i}$ on the two spaces. For any $v_0\in\mathbb Z$ and
$q<N$ consider the initials of degree $v_0$ of maps $X$
satisfying
\begin{equation}\label{mov:cross}
   v(X)\ge v_0,\qquad v(A_1 X-XA_2)\ge v_0-q .
\end{equation}
The sets of initials are identical with $R$-linearity or
$F$-linearity imposed. In fact the second condition means
relative precision $N-q$ in intertwining the coefficients.
Exact intertwining of either parameter gives intertwining of
the other to this relative precision, by \eqref{mov:t} and
\eqref{mov:inverse}. This follows by telescoping, also for
inverse powers, and then by the principal power series. On
a split basis for the other parameter keep the images under
$X$ and extend linearly. On every positive or negative power
of a basis vector this changes the map by degree at least
$v_0+N-q$, by the same telescoping. The estimate holds on
the completed space by continuity. This proves the assertion
since the change leaves \eqref{mov:cross} valid.

The degree-zero critical test now preserves every finite
critical depth below $N$. Indeed the images of the integral
centralizers are identical, and we can test at the critical
depth and one step before it. The scalar terms on the old
side have new critical depth $N$, since their degree is $k$
and their slope has reduced denominator $k$. They are
minimal. The chain is normalized by the same field group
in each case.

If $v(B-A)\ge-q$ with $q<N$, then
$v(t_B-t_A)\ge d+N-q$. We choose a frame $T$ with
\begin{equation}\label{mov:frame}
       Tt_A T^{-1}=t_B,\qquad v(T-1)\ge N-q .
\end{equation}
For this, match the powers of the two parameters on the same
split generators, as above. Choose the frame on each separate
line, repeating it on translated copies. Thus $A'=TAT^{-1}$
is an approximation to $B$ with $v(B-A')\ge-q$. Successive
frames compose with the same estimate for the largest depth
passed. In particular the old defining approximations give
defining approximations over $F$. This argument places the
preceding fields as operators. It requires no embedding as
multiplication subfields of $K_B$.
\end{proof}

\subsection{The relative symbols}

\begin{lemma}[Separation of symbols]
The transformed coefficients satisfy the relative monic conditions.
Coprime symbols at the first difference remain coprime.
\end{lemma}
\begin{proof}
Take
a step from $A$ to $B$ of order $q<N$, so $Q_A>q$ and
$Q_B\ge q$. On the new side the corresponding inequalities
hold for $A',B$. On a single line
\cite[Prop.~6.6]{Red} applies in both presentations. To recall
the conclusion, write $Z$ for the monic of the preceding
coefficient and $b_A$ for the negative degree of its last
coefficient functional, in the current presentation. The
initial of $Z(B)$ of degree $w=b_A-q$ acts as multiplication
by a homogeneous element of the graded final field. It
generates that field over the graded preceding field, and its
monic relation is the initial polynomial for the weights of
\S\ref{split:prescribed}. The norm on the reduced expansions
is the powers norm there. At degree ratio $n$ the relation
is $Y^n-c_1$ with $c_1$ homogeneous, since the graded fields
are totally ramified of $p$-power degrees and the residue
field is perfect. The order of $w$ modulo the preceding
value group is $n$ for a nonzero symbol. A zero symbol is
possible only at unchanged degree. It includes the identity
step. A zero at unchanged degree means that the coefficient
change can be taken at a strictly smaller order, as also
follows from the last-column formula
\cite[(6.8)]{Red}.

We verify that the first differing symbols after the change
of parameter are still relatively prime. We give the details
because equality of the two critical depths alone would not
show this. On a pair of lines with common preceding coefficient
$A$ let the following coefficients be $B_1,B_2$, allowing
the identity step. In either presentation the symbols
intertwining the two relative symbols over the graded preceding
field are precisely the initials in \eqref{mov:cross} with
coefficients $B_1,B_2$ and bound $q-1$ in place of $q$.
To see necessity, use
$v([A,X])\ge v_0-q$ and \eqref{split:crit} on the sum to
make the initial linear over the preceding graded field.
Project the commutator of $X$ with the two coefficients modulo
$A$-commutators at degree $v_0-q$. The projection of
\cite[(6.6)]{Red} gives exactly the intertwining condition
on the relative symbols, with the same nonzero normalization
on both sides. In this calculation one can replace $X$ in
the two differences from $A$ by an $A$-linear lift of its
initial. The last-column description of this projection is
the one in the proof of Proposition~\ref{split:centered}.
On the new side use the frames of \eqref{mov:frame} to put
the two copies of the preceding field in common coordinates.

Conversely take an $A$-linear lift of such a symbol. Its
commutator error of degree at least $v_0-q$ has zero
projection in that degree. Subtract the degree-preserving
section of the projection, as in Lemma~\ref{split:trunc}.
The remaining error is $[A,Y]$, where we can take
$v(Y)\ge v_0-q+Q_A>v_0$ by \eqref{split:crit}. Subtract $Y$
from the lift. The additional error from the two differences
from $A$ has degree $>v_0-q$. For scalar $A$ the original
error is already of this higher degree. This proves sufficiency.

Before the change there is no nonzero intertwining symbol
at any degree by coprimality. Formula \eqref{mov:cross}
preserves this assertion. If the new homogeneous minimal
polynomials coincided, one could take a map between two
homogeneous basis lines over the common graded field
generated by the symbol, with a suitable shift. This would
give a nonzero intertwining symbol. Thus the new polynomials
are relatively prime and the strict cross bound is preserved.
The argument includes comparison with the identity on the
same preceding coefficient. In particular a nonzero step of
unchanged degree stays nonzero. Later changes of smaller
order do not affect this test.
\end{proof}

\subsection{A trace correction on the two groups}

\begin{lemma}[Trace at a cut]
The commutator with projection onto the nonnegative grades
defines an alternating trace pairing. On Laurent matrices in a
powers basis with cut at zero it is the residue of
$\tr(C\,dA)$ on the pair $(A,C)$.
For commuting arguments it is independent of the cut.
\end{lemma}
\begin{proof}
Let $\mathcal R$ be the algebra of $\kappa$-linear operators
bounded below in degree on the filtered space. Take a basis
by grades, completed towards positive grades. Let $\mathcal I$
consist of the operators in $\mathcal R$ with only finitely
many nonzero entries on each diagonal of given shift. It is
a two-sided ideal. Indeed for any fixed output shift there
are finitely many pairs of shifts contributing to a product,
and each grade has finite dimension. Its diagonal trace
$\Tr$ is cyclic against $\mathcal R$ by this
same finiteness. Let $P_+$ project onto the nonnegative grades
in this basis, respecting the line summands. Put
\[
 \mathfrak c(A,C)=\Tr([P_+,A]C),\qquad
 M(x)=x^{-1}P_+x-P_+ .
\]
Both $[P_+,A]$ and $M(x)$ belong to $\mathcal I$ for
$A\in\mathcal R$, $x\in\mathcal R^\times$. The form is
alternating since the diagonal trace of $[P_+,AC]$ vanishes.
It satisfies the product rule
\[
        \mathfrak c(AB,C)=\mathfrak c(A,BC)+\mathfrak c(B,CA).
\]
Changing the split basis or the location of the cut changes
$P_+$ by an element of $\mathcal I$ of degree at least zero.
Indeed both projections are the identity sufficiently far
above the cut, and are bounded projections into the respective
lattices. In particular $\mathfrak c(A,C)$ for commuting
arguments is independent of the cut.

On matrices over $\kappa((w))$ in a split powers basis with
the cut at power zero on each basis line one has
\[
              \mathfrak c(A,C)=\Res_w\tr(C\,dA).
\]
For a pair of monomials the trace requires opposite exponents
and opposite matrix slots. The signed number of powers
crossing the cut is the first exponent, proving the identity
by the finite diagonal calculation. In particular for a
$w$-linear operator $V$ and a field-linear translation $x$
commuting with a coefficient $B$ in a field $K$ we have
\begin{align}
 \mathfrak c(w,w^{-1}V)&=\Res_w\tr(V)d\log w ,
                   \label{mov:trace}\\
 \Tr(M(x)B)&=\Res_K B\,d\log\det_K x .
                   \label{mov:det}
\end{align}
In the second formula $x$ is $K$-linear and $B$ acts by
multiplication. Use $\mathfrak c(x,Bx^{-1})$ and a powers
basis for a prime of $K$. These two formulas hold for every
cut. In the sequel put $D=z^{-1}$ and use $B=tD$. For any
$R$-linear $V$ one also has
\begin{equation}\label{mov:product}
 \mathfrak c(t,DV)=b\,\mathfrak c(y,y^{-1}BV)-\mathfrak c(V,B),
\end{equation}
by expanding $t=zB$ and using $[V,z]=0$.
\end{proof}

Consider pairs $(x',x)$ of positive units, respectively
$t$-linear and $y$-linear, with $v(x'-x)\ge l$. These form
a group. Define
\begin{align}
 \mathcal L_B(x',x)
    &=\mathfrak c(t,D(x'x^{-1}-1))-\Tr(M(x)B),
                 \label{mov:L}\\
 \Phi_B(x',x)&=\psi_0(\mathcal L_B(x',x)).\nonumber
\end{align}

\begin{lemma}[Additivity of the trace correction]\label{mov:cocycle}
The map $\mathcal L_B$ is additive under multiplication of
pairs. It is independent of the cut and invariant under
simultaneous conjugation by translations commuting with
$y$ and $B$.
\end{lemma}
\begin{proof}
Write $\epsilon_x=x'x^{-1}-1$. For a second pair $(h',h)$
the new increment is
$\epsilon_x+x\epsilon_h x^{-1}$ modulo degree $2l>N$.
Also $v(x^{-1}t x-t)\ge d+l$ by matching with $x'$.
In conjugating $[P_+,t]$ by $x^{-1}$ in the first trace we
can thus replace $x^{-1}tx$ by $t$, the error having total
degree at least $2l-N>0$. Since $x$ commutes with $D$ the
cross term is
\[
 \mathfrak c(t,Dx\epsilon_h x^{-1})-\mathfrak c(t,D\epsilon_h)
     =\Tr\big(M(x)[t,D\epsilon_h]\big)
     =\Tr\big(M(x)(hBh^{-1}-B)\big).
\]
In fact
\[
       [t,D\epsilon_h]=D(1+\epsilon_h)(hth^{-1}-t),
\]
and dropping the term with $\epsilon_h$ costs degree at least
$2l-N$. This is the cross term of the subtracted trace by
$M(xh)=h^{-1}M(x)h+M(h)$. This calculation remains valid
on adjoining diagonal pairs of simultaneous translations.
Their relative increments vanish and their projection
differences have nonnegative degree. This gives conjugation
invariance. Replacing $P_+$ by $P_++C$ changes
\eqref{mov:L} by the trace against $C$ of
$[t,D\epsilon_x]-(xBx^{-1}-B)$, which has degree at least
$2l-N$. This proves independence.
\end{proof}

\subsection{The prescribed restrictions}

Write $H_R,J_R$ and $H_F,J_F$ for the two pairs of first
strict and weak groups belonging to $B$. Use the same letters
with the coefficient indicated at a preceding term. On a sum
of two different blocks take the groups of
Lemma~\ref{pair:compact}, using the common approximations
already constructed on its rectangular slots.

\begin{lemma}[Matching the strict and weak groups]\label{mov:groups}
The images of $H_R,H_F$ modulo increments of degree $l$
are identical. Each contains its full linear group of that
depth. The analogous assertion holds for $J_R,J_F$ at $j$.
The same assertions apply on intersecting with any earlier
positive depth.
\end{lemma}
\begin{proof}
At a scalar over $R$ the new coefficient is minimal, with the
old linear group as centralizer. This gives the assertion by
the minimal formulas. At a subsequent step of depth $q<N$
use \eqref{split:rec} at the proper steps. The field-linear
parts are unchanged, and at depths
$q^+=\lfloor q/2\rfloor+1$ and $q^-=\lceil q/2\rceil$ the
frame \eqref{mov:frame} changes increments only in degrees
\[
              N-q+q^+\ge l,\qquad N-q+q^-\ge j ,
\]
respectively. At unchanged degree the same predecessor at
the critical depth may be used in the recursion. Equivalently
the two groups at the current strict and weak half cutoffs
agree with the corresponding groups for the preceding term
in the same base, by \cite[Lemma~6.9]{Red} and the weak
membership test following \eqref{split:crit}. To see this for
the weak test, replace the coefficient by its approximation
in each summand of degree $i$ with commutator bound $-i$,
$i\ge q^-$, since $i-q\ge-i$. The strict test uses $i>q/2$.
Indeed, recursively factoring at the proper changes gives
increments linear over one of the earlier fields. For such
an increment of degree $i$, the largest subsequent change
of coefficient has order at most $2i$ in the weak recursion,
strictly less in the strict one. Commuting the increment
with the difference of coefficients gives precisely the
bound just used. A current centralizer increment has zero
commutator before replacement.
Below the respective cutoffs at this step, the only additional
generators needed are the current field-linear units. In fact
\eqref{split:rec} gives this at once when $Q_B=q$, and when
$q<Q_B<\infty$ its second factor is already in the indicated
cutoff group. In the scalar case all increments are field-linear.
The field-linear units are common to both presentations.
This proves the assertions on any one line and its repetitions.
To intersect at an earlier depth, a match to degree $l$ or
$j$ automatically retains every smaller depth bound. At the
matching depth and beyond the full corresponding linear
groups are available. On a rectangle
take the corresponding slots of the preceding order lattices
at the first separation. The same bounds apply, since the
frame preserves the summands.
\end{proof}

\begin{lemma}[Transport of the strict character]
For $x'\in H_F$ choose $x\in H_R$ matching $x'$ to depth $l$.
The value
\[
 \theta_{B,R}(x)\Phi_B(x',x)
\]
is independent of the match. It gives the prescribed simple
character on each diagonal and is trivial on the shears.
\end{lemma}
\begin{proof}
Write
\begin{equation}\label{mov:character}
              \Theta_B(x')=\theta_{B,R}(x)\Phi_B(x',x).
\end{equation}
For $x=1+X$ of degree $v(X)\ge l$ the old character is
$\psi_0(b\mathfrak c(y,y^{-1}BX))$ by the strict rule.
At $(1,x)$ the exponent in \eqref{mov:L} is
$-\mathfrak c(t,DX)-\mathfrak c(X,B)$, since $2l>N$.
It cancels the preceding exponent by \eqref{mov:product}.
Thus \eqref{mov:character} is independent of $x$ and is a
character by Lemma~\ref{mov:cocycle}. At $(x',1)$ it gives
the required new deep trace character by \eqref{mov:trace}.
On the common centralizer take diagonal pairs. Formula
\eqref{mov:det} gives the factor
$\operatorname{AS}_{K_B}(-B)(\det_{K_B}x)$, proving
\eqref{mov:field} and the determinant rule on repetitions.
It also gives the required invariance under the centralizer
translations. In either off-diagonal shear one can match by
a shear, and both traces vanish by the block decomposition.
Thus the character restricts to its assigned values on
the diagonal and is trivial on these shears.

We verify the restriction at a step from $A$ to $B$ with
depth $q<N$. Write $t_A=zA$, $A'=TAT^{-1}$ as in
\eqref{mov:frame}. For $x=1+X$ in the preceding strict
group at degree $q^+$ choose a strict match $x'_0$ for
the parameter $t_A$, and put $x'=T x'_0T^{-1}$. Then
\begin{align}
 \mathcal L_B(x',x)-\mathcal L_A(x'_0,x)
     &=\mathfrak c(t,D(x'-1))
            -\mathfrak c(t_A,D(x'_0-1))\nonumber\\
     &\quad-b\mathfrak c(y,y^{-1}(B-A)X).
                    \label{mov:step}
\end{align}
In fact we can replace the relative increments in the
difference of the first terms by $x'-x$ and $x'_0-x$.
The error is the sum
\[
 \mathfrak c(t,D(x'-x'_0)(x^{-1}-1))+
 \mathfrak c(t-t_A,D(x'_0-x)(x^{-1}-1)).
\]
The grades are at least $2q^+-q$ and $l+q^+-q$,
respectively, both positive. In the second trace of the
difference replace $M(x)$ by $[P_+,X]$, with error of
degree at least $2q^+-q$. Now \eqref{mov:product} applied
to the two parameters gives \eqref{mov:step}.

By \eqref{mov:trace} the first two terms on the right of
\eqref{mov:step} give the new trace of $(B-A')(x'-1)$.
The last term cancels the old trace correction of
\eqref{split:strictchange}. Consequently the new characters
satisfy that same recursion, with the transported preceding
character. This argument works on the actual restriction at
$q^+$, also if $A$ is a common term on two different blocks.
Only the prescribed restriction of the preceding character
is used. At the original scalar the field determinant and the
new deep rule are precisely the minimal character conditions.
The recursion now proves that the new characters are simple
on each diagonal. At a step of unchanged degree the preceding
defining approximation at the common critical depth suffices,
since the indicated restriction already includes its strict
half group. On the sum the diagonal restrictions and triviality
on shears specify the character by block decomposition,
as in the proof of Lemma~\ref{pair:compact}.
\end{proof}

\subsection{The calculation at a lower half}

Let $0<s<N/2$ be an integer. Use as $A$ the approximation
remaining after dropping all changes of orders at most $2s$.
Thus $v(B-A)\ge-2s$ and $Q_A>2s$. On the two blocks use
a common term from the first separation upward, and the
individual approximations below it. Take the frame $T$ in
\eqref{mov:frame} with $q=2s$, using the composite frames
if necessary. The strict restriction just proved telescopes
at degree $s+1$. If the half is itself present at a step,
the centralizer character at depth $s$ is the one of the
chosen preceding prescription. The construction does not
infer its value there from the restriction at $s+1$.

For $X$ of degree at least $s$ linear over $K_A$, put
$X'=TXT^{-1}$, $P_2(X)=X-X^2/2$. With
$\psi_R,\psi_F$ corresponding to $b\,d\log y,d\log t$
define
\begin{align*}
 C_R(X)&=\theta_{A,R}(1+X)
       \psi_R(\tr_R((B-A)P_2(X))),\\
 C_F(X')&=\Theta_A(1+X)
       \psi_F(\tr_F((B-A')P_2(X'))).
\end{align*}
Here $\Theta_A$ is taken in the parameter $t_A$ before the
change of frame. The increment $X'$ belongs to the weak order
for $B$ by $v([B,X'])\ge-s$ and the weak test. On a rectangle
the common layer has $s$ at least the separating half.

\begin{lemma}[The lower half]\label{mov:half}
With these choices,
\begin{equation}\label{mov:halfidentity}
 C_F(X')=\Phi_B(1+X',1+X)C_R(X).
\end{equation}
\end{lemma}
\begin{proof}
Write $G=B-A$ and $Y=X'-X$, so $v(Y)\ge N-s\ge l$.
The part $-\Tr(M(1+X)A)$ in \eqref{mov:L}
is precisely the determinant correction at $A$, since
$[A,X]=0$. For an $R$-linear $V$, \eqref{mov:product} gives
\[
 \mathfrak c(t,DV)-\mathfrak c(t_A,DV)
       =b\mathfrak c(y,y^{-1}GV)-\mathfrak c(V,G).
\]
For $V=P_2(X)$ the term with $t_A$ is the residue trace of
$A' P_2(X')$ in the new frame. In the first term of
\eqref{mov:L} retain $Y-YX$, in the second against $G$ retain
$(1-X)[P_+,X]$, and in $P_2(X')-P_2(X)$ retain
$Y-(XY+YX)/2$. The neglected terms have total degrees at
least $(N-s)+2s-N$, $3s-2s$ and $2(N-s)-N$, all positive.
After canceling the determinant terms, twice the difference
of the exponents on the right and left of
\eqref{mov:halfidentity} is therefore
\[
       \Tr([P_+,X][G,X])+
                  \mathfrak c(t,D[X,Y]).
\]
Indeed the two mixed terms in the divided square give the
commutator with $Y$, while
$[P_+,X^2]=[P_+,X]X+X[P_+,X]$ gives the first trace.
By $[D,X]=0$ and cyclicity, the second summand equals
\[
  \Tr\big(
       ([P_+,[t,X]]+[[P_+,X],t])D Y\big).
\]
The first part has degree at least $N-2s>0$, since
$[t,X]=z[G,X]$. The other part equals
$\Tr([P_+,X]D[t,Y])$. As $[t,X']=0$ we have
$D[t,Y]=-[G,X]$, proving the cancellation.
\end{proof}

\subsection{The leading half and the operators}

\begin{proposition}[Orthogonal decomposition at the leading half]
The centered system on the new space is the orthogonal sum
of the transported old system and the layer at the new leading
half. This decomposition respects restriction to any of the
chosen lines and their opposite rectangular slots.
\end{proposition}
\begin{proof}
At $v(X)\ge j$ on the $R$-side the character on the full
group has the rule
\begin{equation}\label{mov:quadratic}
        \theta_{B,R}(1+X)
              =\psi_R(\tr_R(BP_2(X))).
\end{equation}
Indeed the scalar character on the determinant has this rule
for $\gamma$. An $i$-th principal minor has $R$-valuation at
least $ij/P$ by cancellation of the offsets around each
permutation. Hence through valuation $u$ the divided square
of $\det(1+X)-1$ is $\tr_R P_2(X)$ by the
first two elementary symmetric functions. The remaining
coefficient has order strictly less than $N$, so contributes
only its strict trace at this depth. Equivalently apply
\eqref{split:strictchange} successively, noting
$v((B-\gamma)X^2)>0$. This also proves the assertion on
the sum with the same scalar term. All scalar choices needed
here exist. At a positive integer order $m$ the map
$x\mapsto P_2(x)$ gives an additive coordinate on increments
of valuation at least $\lceil m/2\rceil$ modulo
$\mathfrak p_R^{m+1}$, by $3\lceil m/2\rceil>m$.
One may prescribe the character there using the given
coefficient and extend it to principal units. In particular
the construction is valid for an integral restoration at
an order divisible by $p$.

Suppose $N$ even and put $s=N/2$. The action on $1+X'$
for $v(X')\ge s$ on the $F$-side is divided by
\[
               \psi_F(\tr_F(BP_2(X'))).
\]
Expansion through length two gives the Weyl law with
the half bracket of $B$. The radical on degree $s$ consists
of the symbols commuting with the initial of $B$, by opposite
entry trace duality. In fact the commutator with that initial
has degree $-s$, and any nonzero entry there is detected by
an opposite entry of degree $s$ with varying residue scalar.
These symbols commute also with the initial of $y$ by
\eqref{mov:inverse}. Lift one to an $R$-linear $X$ with
$v(X'-X)\ge l$ by lifting the images of homogeneous basis
vectors over the graded field of $R$. Since $1+X$ belongs
to $H_R$ by \eqref{mov:quadratic}, $1+X'$ belongs to $H_F$
by Lemma~\ref{mov:groups}. Its strict character is exactly
the proposed divisor. In fact put $Y=X'-X$ in
\eqref{mov:L} and use \eqref{mov:product} on $P_2(X)$.
The mixed products with $Y$ have degree $>N$. After
\eqref{mov:quadratic} is inserted the only possible remaining
error in twice the exponent is
\[
              \Tr([P_+,X][B,X])=0
\]
since $v([B,X])\ge1-s$. Thus the entire preimage of the
radical has the indicated scalar. When $N$ is odd the weak
and strict leading groups are the same and there is no
additional symplectic space.

Let $\Lambda_F$ be the Heisenberg action for the new character.
On two different blocks its existence at this point uses only
the proof of Lemma~\ref{pair:compact}. The strict restriction
and the coprimality of the symbols proved above give the
pairing there independently of any choice of divisors for
the centered operators.
The pairs $x'\in J_F$, $x\in J_R$ with $v(x'-x)\ge l$
project onto $J_R$. For elements of $H_R$ this is
Lemma~\ref{mov:groups}. For a lower weak lift $1+X$ the
lift of Lemma~\ref{mov:half} gives the assertion. These
generate modulo $H_R$ by Proposition~\ref{split:centered}
and \eqref{pair:layer}, since the leading term on the
$R$-side is scalar. Define
\begin{equation}\label{mov:operator}
            \widehat\Lambda_R(x)=\Phi_B(x',x)^{-1}\Lambda_F(x').
\end{equation}
The kernel with $x=1$ is in the full strict group at depth
$l$ and acts by the scalar $\Phi_B(x',1)$. Thus the formula
is well defined and multiplicative by Lemma~\ref{mov:cocycle}.
Its restriction to $H_R$ is exactly $\theta_{B,R}$.
Also $x'\in H_F$ if and only if $x\in H_R$ for a matched
pair, by the strict group comparison. We have obtained an
embedding of the old symplectic quotient preserving the
commutator character. Formula \eqref{mov:halfidentity}
identifies its centered operators, including the scalars on
every radical and at a step with zero symplectic quotient.
On each individual shear $\Phi_B$ is one.

The image is orthogonal to the new leading layer. Indeed for
a lower lift $g=1+X'$ at $s<N/2$ one has
$v(g^{-1}Bg-B)\ge-s$. For a leading increment $Z$ the
commutator has degree at least $s+N/2>N/2$. In its strict
trace the term for the linear increment is the trace of
$(g^{-1}Bg-B)Z$, of positive degree. The correction from
the right inverse of $1+Z$ has degree at least $s+N-N>0$.
The old lifts together with the full weak leading group
generate modulo $H_F$ by the weak comparison in
Lemma~\ref{mov:groups}. Indeed match a given new unit to
degree $j$ by an old unit, then lift the latter to a match
of degree $l$. The quotient of the two new units belongs
to the leading group. If $N$ is even the map of its symbols
to $J_F/H_F$ has kernel precisely the radical, since that
radical belongs to $H_F$ and a symbol with a nonzero pairing
cannot belong to $H_F$. If $N$ is odd this group already
lies in $H_F$. Hence the two systems give an
orthogonal direct sum and the corresponding tensor product
of Heisenberg representations by uniqueness. Projection to
any chosen lines keeps entire opposite slots and uses the
identity on omitted lines. The cut projection, determinant
and trace corrections restrict under this operation. This
includes a supported rectangular half even when neither
diagonal supports that grade.
\end{proof}

\subsection{The powers coordinates and the field extension}

\begin{proof}[Proof of Proposition~\ref{mov:main}]
We finish the verification of the prescriptions by passing to the
powers coordinates used in Proposition~\ref{split:list}. The
comparison so far used the actual preceding term $A'$ from
\eqref{mov:frame}. We first check the half prescription on
the new field at the step from $A$ to $B$ of depth $2s$.
Take a field increment $Z\in K_B$ of degree at least $s$.
The unit $1+Z$ belongs also to the preceding strict group,
since $v([A',Z])\ge-s$, $Q_{A'}>2s$ and the proof
of Lemma~\ref{split:half} applies. In the old coordinates choose an $A$-linear
$X$ agreeing with $Z$ in degree $s$ by \eqref{split:crit}.
For scalar $A$ use $X=Z$. Its new lift $X'=TXT^{-1}$ still
agrees with $Z$ in that degree. On the old side the symbol
is in the radical since it comes from the field of $B$.
Thus the old centered displacement is the identity. By
\eqref{mov:operator} and Lemma~\ref{mov:half}, $1+X'$ acts
by $C_F(X')$. It belongs to $H_F$ by the strict comparison.
Replacing $X'$ by $Z$ changes this value by precisely the
strict character on $(1+Z)(1+X')^{-1}$, because the
difference has degree $>s$ and the mixed quadratic terms
have degree $>2s$. Hence the prescription
\eqref{split:square} holds on the field. At the first new
step of order $N$ the same conclusion follows from the
leading radical calculation. At a missing field grade the
strict restriction suffices.

We record what happens on replacing $A'$ by $D_0 A'D_0^{-1}$
while keeping $B$ fixed. We require $v(D_0-1)>0$,
$v([A',D_0])\ge-2s$ and, when $A'$ is nonscalar,
$v(D_0-1)\ge Q_{A'}-2s$. Transport the preceding character
along with its coefficient. By \cite[Prop.~6.3]{Red} the
strict correction becomes the one for $B-D_0 A'D_0^{-1}$.
For an $A'$-linear increment $X'$ at $s$, put
$Y=D_0X'D_0^{-1}$. We claim that the centered operator is
unchanged on replacing $X'$ by $Y$ in the new presentation.
For scalar $A'$ this follows directly from the determinant
and $v(Y-X')>s$. In the nonscalar case, by
\cite[Lemma~6.2]{Red} applied with depths $Q_{A'}-2s,s$
and parameter $Q_{A'}$, the quotient
$(1+Y)(1+X')^{-1}$ belongs to the preceding strict group
above $s$ and its character there is
$\psi_F(\tr_F(A'(Y-X')))$. The additional
boundary term vanishes since $[A',X']=0$. Applying the
strict correction replaces $A'$ by $B$ in this expression.
The divisor for the centered operator changes by exactly
this factor. Indeed its determinant part is transported
and the preceding trace terms are conjugate. In the
remaining quadratic term
\[
 \tr_F(B(Y^2-X'^2))
  =\tr_F((B-A')(Y^2-X'^2))
     +\tr_F(D_0^{-1}[A',D_0]X'^2)
\]
the first term has positive degree. In the second we can
drop $D_0^{-1}$ and then the trace is zero by cyclicity.
This proves the claim and gives the same prescription on
field increments by the lifting argument above.

For clarity, take on the new line the two bases described
in the proof of \cite[Prop.~6.6]{Red}. If $Z_0$ is the
monic of $A'$ and $n=[K_B:R]/[K_A:R]$ denotes the degree ratio
of the two fields over their respective bases, use the
vectors $v_i=Z_0(B)^i$ for $0\le i<n$. The coordinate
change takes
\[
                f(A')v_i\longmapsto f(B)v_i,
                     \qquad \deg f<[F[A']:F].
\]
The vectors on either side, using
a split basis of reduced polynomials, are adapted by the
powers norm. The change $D_0$ has the preceding bounds.
Indeed on one such field line the map $L$ just defined
satisfies
\[
             BL-LA'=Z_0(B)v_i\otimes\ell_{A'}
\]
on the copy generated by $v_i$. The last-column estimate
gives degree at least $-2s$ with the assigned shift, whence
$v([A',L])\ge-2s$. By \eqref{split:crit} its difference
from an $A'$-linear map has degree at least $Q_{A'}-2s$.
Evaluation at $1$ gives the same precision for its difference
from the original identification. This is also the calculation
of \eqref{pair:transport}. The new preceding term is therefore
the one in the polynomial prescription, with its character
and operators as proved above.

Proceeding in decreasing order of the depths, each common
term is first constructed on its own field line and then
repeated. Indeed the trace computation on repeated strict
groups agrees on the diagonal copies and on the two shear
groups, which generate by elimination. The above change to
powers coordinates is made on the two sides separately and
transports the preceding term with the same action on every
copy. It has identity initial map, so preserves the symbol
test on the rectangles. Thus the choices through the common
part of the sequence are identical. Neither the polynomial
nor the individual field character at a later step depends
on the opponent. For two complementary blocks the same
centered identity holds on the sum, since it holds on the
diagonal lifts and the elementary shears and these generate
the homogeneous space by the Weyl law. This also verifies
the case where an additional scalar term occurs on only one
side at the first different symbol. That term acts by its
quadratic determinant rule on the diagonal radical.

Finally let $w\in K_B^\times$ on a single field line. It
commutes with the two parameters and $B$. Conjugating a match
in \eqref{mov:operator} by $w$ preserves $\Phi_B$ by
Lemma~\ref{mov:cocycle}. Hence equivariance of the original
centered system gives equivariance on the entire old summand,
even if the conjugate of a chosen lift no longer centralizes
the approximation. On the leading summand use invariance
of the divided trace by $w$. For the normalization of
Lemma~\ref{split:weil} the operator implementing $w$ on the
orthogonal sum is the tensor product of the normalized
operators, since the orders are powers of $p$ and the traces
multiply.
\end{proof}

\begin{corollary}[Extension to the field group]
Writing $L_R,L_F$ for the field characters in
\eqref{split:prime}, one can take
\begin{equation}\label{mov:full}
                      L_F=L_R\operatorname{AS}_{K_B}(-B).
\end{equation}
\end{corollary}
\begin{proof}
This gives one extension since the prescription agrees on
principal units by \eqref{mov:field}, and the conjugation
relation holds by equivariance. It may be multiplied by a
tame character of $K_B^\times$. Each such multiplier is uniquely
$\xi\circ\Nr_{K_B/R}$ for a tame character $\xi$
of $R^\times$. Indeed the norm on the residue units is the
$[K_B:R]$-th power, an automorphism, and the norm of a prime
has valuation one. The particular normalization
at a prime for a comparison of central factors must still be
specified. If a scalar twist was removed before forming the
old character, its restoration multiplies $L_R$ by that
character composed with $\Nr_{K_B/R}$.
\end{proof}

\subsection{Restoring scalar terms}

\begin{lemma}[Restoration of a common scalar]
Restoring a common scalar of higher order preserves the
relative symbols and the first separation. On the field group
it restores the corresponding norm twist.
\end{lemma}
\begin{proof}
Suppose a common scalar term $D_1$
with character $\xi_1$ of Swan conductor $m_1$ is added before
a sequence whose leading order is strictly smaller. Use
$D_1$ as the first coefficient, with
$\xi_1$ on its determinant. Translate every later monic
$P(Y)$ to $P(Y-D_1)$ and every coefficient $A$ to $A+D_1$.
The parameter fields, their value groups and the relative
symbols do not change. Indeed evaluation of the translated
preceding polynomial on the translated coefficient gives
the old evaluation, and passage from one reduced basis to
the other is triangular with diagonal one, preserving the
last coefficient functional. The relative powers norms
therefore give exactly the old weights. The critical
depths are unchanged by the scalar addition. In the strict
recursion all coefficient differences stay the same, and
the additional determinant on a preceding field is the
norm pullback of $\xi_1$. In the half formula the same
determinant appears in numerator and divisor. At the new
leading half use \eqref{mov:quadratic} at order $m_1$ times the
period of the current base. This proves compatibility also
for successive restorations, including the start at the
zero coefficient on a line.

Thus one can first remove common scalar characters and make
common substitutions to smaller degrees, then construct the
two prescribed sequences in reverse order. At the first
difference a comparison with a smaller slope gives the zero
symbol on that side. For two integral leading terms of the
same order use different scalar coefficients. For two
fractional leading terms of reduced slope $u/k$ the leading
monic over the graded base is $Y^k-c^u a^b t^{-u}$, by
\eqref{mov:t} and the denominator $k$. Different leading
units again give coprime symbols. Make one choice of $c,a$
at each such unit. An equality of the leading units admits
a simultaneous scaling of $y$, since $(u,b)=1$. Each reverse
operation preserves the common preceding choices and the
first separation by the preceding proofs.
\end{proof}

\subsection{The resultant in the two presentations}

Let $A,B$ now denote the final coefficients on two different
lines of respective degrees $g,h$ over $R$ as above. For
$D=R,F$ put
\[
       f_{B,D}(Y)=\Nr_{K_B/D}(Y-B),\qquad
       P_D=\Nr_{K_A/D} f_{B,D}(A),\qquad
       S_D=-v_D(P_D).
\]
These are the quantities of Theorem~\ref{pair:theorem}. Define
$\mathcal N$ on $R^\times/U_R^1$ by taking the norm for the
parameter $t_*=ca y^k$, then identifying $t_*$ with $t$.

\begin{corollary}[Norms under the two substitutions]\label{mov:norm}
With the two indicated residue characters one has
\[
 \begin{aligned}
        S_F&=S_R+(k-1)ugh,\\
        P_F&\sim\mathcal N\big(P_R b^{gh}\gamma^{(k-1)gh}\big).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Apply \eqref{disp:pol} to the field of $B$ over $J,F$ at
the argument $A$ in the field of the other line. The factor
from the unit series is principal, also at arbitrarily close
arguments. Thus
\[
                 f_{B,J}(A)\sim A^{uh} f_{B,F}(A).
\]
Over the splitting constants of $R/J$ the identity embedding
contributes $f_{B,R}(A)$. For $y\mapsto\zeta y$ the other
factors are equivalent to $(A(1-\zeta^{-u}))^h$, since the
difference of the scalar leading terms has full order.
Their product contributes $b^h A^{(b-1)h}$ since $(u,b)=1$.
Equality of initials descends by injection, giving
\[
              f_{B,F}(A)\sim b^h A^{(k-1)h} f_{B,R}(A).
\]
For $x\in K_A^\times$ the norm to $F$ has the same initial
as $\mathcal N(\Nr_{K_A/R}x)$. Both have
initial that of $x^{kg}$ after inclusion in $K_A$, as the
two total degrees are powers of $p$ and $t/t_*$ is principal.
Indeed the images of a prime under all embeddings have
the same initial, by taking the power given by the total
degree and using the residue field. This argument counts
inseparable multiplicities. Taking norms proves the second
assertion and taking valuations gives the first.
\end{proof}

\section{The leading term in equal characteristic}\label{eq:sec}

Let $\kappa$ be finite of characteristic $p\ge11$.
Over $F=\kappa((t))$ and $J=\kappa((z))$ take the Fourier
transform and the differentials of \S\ref{fourier:sec}.
Allow also a fixed prime-field multiplier of the absolute
trace character. We treat first a totally wild $V$ of
nonintegral slope. Write
\[
 d=kg,\qquad n=\Sw_F V=ug,\qquad (u,k)=1,\qquad b=k+u.
\]
Here $k>1$ and $g$ are powers of $p$. In particular $p\nmid b$.
Over a tame extension we always use the trace differential.

\subsection{The scalar on the stabilizer field}

\begin{lemma}[The inducing representation]
The Fourier transform of $V$ is induced from a representation
$U$ of degree $g$ and Swan conductor $ug$ over a totally tamely
ramified extension of $J$ of degree $b$. The orbit of its last
scalar determines the choice of parameter up to scaling. With
these parameters aligned, equality on wild inertia for two
representations of this slope is equivalent to equality on
wild inertia for their inducing representations.
\end{lemma}
\begin{proof}
By the proof of Theorem~\ref{count:main}, $W(V)$ has one
orbit of $b$ wild types of multiplicity one. For one of them
take the actual isotypic space $U$ for its stabilizer. Thus
\[
 W(V)=\Ind_{W_R}^{W_J}U,\qquad R=\kappa((y)),\quad z=c y^b,
               \qquad \dim U=g,\quad \Sw_R U=ug .
\]
The form of $z$ follows by taking a principal $b$-th root.
The last group of $U$, at index $u$, acts by an invariant
scalar. By the integral slope argument of \S\ref{count:low}
this is the restriction of a line of Swan conductor $u$.
Write $\gamma=a y^{-u}$ for its leading coefficient relative
to $d\log z=b\,d\log y$, with $a\in\kappa^\times$.
By Lemma~\ref{res:positive} one has $P_U\sim\gamma^g$.
Put $Z=c^u a^b$. This is unchanged on replacing $y$ by a
constant multiple or taking a conjugate embedding. Indeed
over splitting constants the $b$ coefficients are
$\zeta^{-u}\gamma$, $\zeta^b=1$, all distinct. Two sets of
constants $c,a$ giving $Z$ differ by a unique scaling of $y$
over $\kappa$, by B\'ezout's identity for $u,b$. We may
therefore use the same $R,y,\gamma$ for the same $Z$.
If the wild restrictions of two original representations
with this slope agree, their aligned inducing representations
agree on wild inertia, and conversely. This follows from
Proposition~\ref{fourier:swan} and the uniqueness of the
matching scalar over splitting constants.
\end{proof}

Define $\mathcal N$ as in Corollary~\ref{mov:norm}, by
$t_*=z\gamma=ca y^k$. It identifies $R^\times/U_R^1$
with $F^\times/U_F^1$. In particular
\[
        \mathcal N(z)\mathcal N(\gamma)=t^k,\qquad
                    \mathcal N(\gamma)=t^{-u}Z .
\]

\begin{proposition}[The tame argument]\label{eq:tame}
The inverse variation argument of $V$ is
\begin{equation}\label{eq:label}
                       P_V\sim t^{-ug}Z^g .
\end{equation}
For any tame character $\nu$ of $F^\times$ the actual
aligned representation for $V\nu$ is $U(\nu\circ\mathcal N)$.
\end{proposition}
\begin{proof}
The aligned representation after twisting is $U\eta$ for
some tame $\eta$, by Schur's lemma and the preceding paragraph.
The determinant of the permutation representation cancels
in the ratio of the two induced determinants. By
\eqref{fourier:residue}, \eqref{fourier:single} and
Proposition~\ref{fourier:individual}, respectively,
\begin{equation}\label{eq:three}
 \eta^g|_{\kappa^\times}=\nu^{kg}|_{\kappa^\times},\qquad
 \eta^g(z)=\nu(t)^{kg}\nu(P_V)^{-1},\qquad
 \eta(\gamma)^g=\nu(P_V).
\end{equation}
In the last equation use induction in dimension zero on the
two inducing representations and $P_U\sim\gamma^g$.
Evaluate $\eta^g$ on $z^u\gamma^b=Z$. This gives
\[
            \nu(Z)^{kg}=\nu(t)^{kgu}\nu(P_V)^k .
\]
All tame characters separate the valuation and residue
quotient, in which taking the $k$-th power is injective.
This proves \eqref{eq:label}, independently of the
construction of any split representation.

Equations \eqref{eq:three} now give
$\eta^g=(\nu\circ\mathcal N)^g$, since $z,\gamma$ have
coprime valuations. The discrepancy is unramified of order
dividing $g$. Suppose $g>1$ and first take $\nu$ of finite
order prime to $p$. By Theorem~\ref{cop:all} choose $T$
over $R$ of degree $h\mid g/p$ and slope at most $u$ with
$p\nmid S_R(U,T)$. Its slope must be $u$ and its leading
scalar the same as that of $U$, since otherwise the Swan
conductor would be $ghu$. The $b$ conjugate scalars of $T$
are distinct. Consequently $\Ind_{W_R}^{W_J}T$ is irreducible
on inertia. Its inverse under the normalized Fourier transform
is a representation $X$ irreducible on inertia of degree $kh$
and Swan conductor $uh$, by \eqref{fourier:inverse} and the
rank formula. Since $kh$ is a power of $p$, the tame inertia
orbit has size one and $X$ is totally wild.

Put $Q=U\otimes(W(X)|_{W_R})^\vee$. The identity embedding
contributes Swan conductor $S_R(U,T)$. Each other embedding
gives $ghu$ after splitting constants by the distinct scalars.
Thus $p\nmid\Sw_R Q$, and $Q$ is positive since $U,T$ have
different degrees and the other summands have positive slope.
Use \eqref{fourier:central} on $(V,X)$ and $(V\nu,X)$.
The projection formula, with the induction constants canceled,
gives
\[
                 \eta(P_Q)=\nu(P_{V\otimes X^\vee} P_V^{uh}).
\]
This and $(\nu\circ\mathcal N)(P_Q)$ have order prime to
$p$, so they agree by the $g$-th power identity. Since the
valuation of $P_Q$ is prime to $p$, the unramified discrepancy
is trivial. Finally an unramified twist commutes with the
local Fourier transform by the projection formula, and
$R/J$ has residue degree one. This gives the same conclusion
for unramified characters, since $\mathcal N$ preserves
valuations. The case $g=1$ was already settled by
\eqref{eq:three}.
\end{proof}

\subsection{A common leading scalar}
Consider two distinct wild classes $V,X$ with this reduced
slope and the same $Z$. Use inducing spaces $U,T$ of
dimensions $g,h$ over $R$ as above. Write
$P_{V,X}=P_{V\otimes X^\vee}$ and similarly over $R$.

\begin{corollary}[Transport of the conductor and tame argument]\label{eq:transport}
One has
\[
 \begin{aligned}
             S_F(V,X)&=S_R(U,T)+(k-1)ugh,\\
             P_{V,X}&\sim\mathcal N(P_{U,T} b^{gh}
                                              \gamma^{(k-1)gh}).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
With the same $Q$ as in the proof, $\Ind_{W_R}^{W_J}Q$
is the transformed tensor. Now the aligned term is positive
by the disjointness criterion, and the other terms give the
same Swan calculation. Subtracting $u^2gh$ as in
\eqref{fourier:S} gives the first formula. For the second,
a nonidentity embedding over splitting constants contributes
$(\gamma(1-\zeta^{-u}))^{gh}$ to $P_Q$ by
Lemma~\ref{res:positive}. Multiply over each orbit using
unramified induction and \eqref{res:ind}. As
$\prod_{\zeta\ne1}(1-\zeta^{-u})=b$, this gives
\[
              P_Q\sim P_{U,T} b^{gh}\gamma^{(b-1)gh}.
\]
The same twist calculation with Proposition~\ref{eq:tame}
gives $P_{V,X}P_V^{uh}\sim\mathcal N(P_Q)$. Apply
\eqref{eq:label} to conclude.
\end{proof}

In particular these two identities agree with the two
identities of Corollary~\ref{mov:norm} on the prescribed split
presentations when the lower quantities agree. This argument
compares variation under tame characters. The central factor
itself still requires the field character on the whole
multiplicative group.

\section{The extension at a uniformizer in equal characteristic}
\label{or:sec}

\begin{lemma}[Removal of an integral slope]
In the notation of \S\ref{eq:sec}, a last scalar at a positive
integral slope admits a character lift satisfying the closed
quadratic rule. The choices can be made compatibly with extension
of constants and constant scaling of the parameter. On a line the
sum of the successive coefficients is a closed half coefficient.
\end{lemma}
\begin{proof}
At an integral
slope $m=p^j r>0$, $p\nmid r$, choose a line realizing the
given last scalar by the Witt vector $[a_0 t^{-r}]$ of
length $j+1$, using a compatible system of characters of
the Witt groups. We use the local symbol of
Lemma~\ref{disp:lower}. With the absolute trace character
the negative differential of the symbol is
$r a_0^{p^j}t^{-m}\,d\log t$. This realizes each nonzero
leading coefficient exactly once as $a_0$ runs over
$\kappa^\times$. For a multiplier of the additive character
divide the coefficient by the multiplier. The coefficient
satisfies the closed quadratic rule. Indeed in the ghost
calculation of that lemma use the terms
$d\widetilde x-\widetilde x\,d\widetilde x$ in the logarithmic
derivative. The other terms have zero residue by
$3\lceil m/2\rceil>m$. Integration by parts uses
$\widetilde x-\widetilde x^2/2$ instead of $\widetilde x$.
These choices are preserved by extension of constants and
scaling the parameter by a constant, by substitution in
the Witt vector. At every integral step we remove the chosen
character, continuing until the remaining level is fractional
or the remaining representation is tame of degree one.
This terminates by the strict decrease of the integral
Swan conductor. On a line use reciprocity and the same
successive removals to obtain its coefficients. In particular
the sum of the coefficients is a closed half coefficient of
the original line. On that half every lower line contributes
only its strict term, and the square paired with any lower
coefficient has positive valuation. The assertion applies
at any stage of the removals. The tame remainder contributes
no coefficient.
\end{proof}

\subsection{The tame part of the field character}
Suppose now the slope is fractional. For the actual $U$ on
$R$ use an already constructed representation with the
specified center and standard factors at degree $g$. Include
the scalar of order $u$ in the coefficient over $R$ by
the preceding rule with differential $d\log z$. Write $K$
for its field, $\beta$ for the final coefficient and $L_R$
for the field character. Thus $\beta/\gamma$ is principal
and $t=z\beta$ makes $K$ a field of degree $kg$ over $F$.
All Gaussian factors below are formed with the indicated
trace characters, and $\epsilon_\kappa$ denotes the quadratic
character of $\kappa^\times$. Put
\[
 \delta=\det\Ind_{W_R}^{W_J}\mathbf1,\quad
 \lambda_b=\lambda_{R/J},\quad
 G=\mathcal G_{R,0}(\gamma),\qquad
 H=\mathcal G_{F,0}(t^{-u}Z)^k.
\]

\begin{lemma}[The tame multiplier]\label{or:xi}
There is a unique tame character $\xi$ of $R^\times$ satisfying
\begin{equation}\label{or:values}
 \xi|_{\kappa^\times}=\delta|_{\kappa^\times},\qquad
 \xi(z)=(-1)^b\delta(z)/H,\qquad
 \xi(\gamma)=(-1)^u\lambda_b^{-1}H/G .
\end{equation}
\end{lemma}
\begin{proof}
The two valuations are $b,-u$ with $(b,u)=1$.
Thus the prescribed values, if consistent, determine the
character, and it has order dividing four. Indeed the
normalized Gaussians are fourth roots of unity, and
$\lambda_b^2=\delta(-1)$ by self-duality.
The sole relation to check is the value on $z^u\gamma^b=Z$,
namely
\begin{equation}\label{or:relation}
             \delta(z)^u\lambda_b^{-b}H^kG^{-b}=\delta(Z).
\end{equation}
Suppose first that $u$ is odd. Then $b$ is even,
$G=H=1$ and $\delta|_{\kappa^\times}=\epsilon_\kappa$
since a tame inertia generator acts as a $b$-cycle.
Write $i=\epsilon_\kappa(-1)$, so $\lambda_b^2=i$.
The sign character is the
quadratic character of the discriminant of $Y^b-z/c$,
since the product of the pairwise root differences changes
by this sign. Its square class is $(-1)^{b/2+1}z/c$.
A norm from the associated quadratic extension is the
negative of this radicand. Thus
$\delta(z)=i^{b/2}\epsilon_\kappa(c)$, proving
\eqref{or:relation} since $\delta(Z)=\epsilon_\kappa(c)$.

If $u$ is even, then $b$ is odd and $\delta$ is unramified.
Denote the residue Gaussians at $1$ over $J,R$ by $G_J,G_R$.
As $k^2\equiv1\bmod4$ and $Z=c^u a^b$ we have
$H^k=G_J\epsilon_\kappa(a)$ and $G=G_R\epsilon_\kappa(a)$.
By Lemma~\ref{ret:cal}, $\lambda_b G_R=G_J^b$.
Equation~\eqref{or:relation} follows from $b^2\equiv1\bmod4$.
\end{proof}

Take on the parameter field over $F$ the character
\begin{equation}\label{or:field}
       L_F=L_R\,\operatorname{AS}_K(-\beta)
                              (\xi\circ\Nr_{K/R}).
\end{equation}
Its restriction to principal units is the prescribed one
by Proposition~\ref{mov:main}, so \eqref{mov:full} and
the construction of \S\ref{split:sec} give an actual
representation $\pi_V$. The choice of $\xi$ depends only on
the common leading scalar and the coordinates.

\begin{proposition}[Normalization at a uniformizer]\label{or:prime}
With this choice the standard central value equals
$\Delta_F(V)$, and the central character agrees with $\det V$
on constants and at $t$. The standard exponent is $ug$ and
the argument of inverse tame variation is $P_V$. These
assertions on standard factors persist on the specified
lifts to every finite tame extension for the trace character.
\end{proposition}
\begin{proof}
The initial of $\Nr_{K/F}\beta$ is that of $t^{-ug}Z^g$
by $\beta\sim\gamma$ and $t=z\beta$, since the initial norm
is the power of degree $kg$. Thus Theorem~\ref{pair:theorem}
against the trivial line and \eqref{eq:label} give the
exponent and the variation. In the same way over $R$ the
norm of $\beta$ has initial $\gamma^g$. The split standard
values in the two fields are
\begin{align}
 \Delta_F(\pi_V)&=L_F(\beta)^{-1}
                    \psi_F(\Tr_{K/F}\beta) H^g,\label{or:standard}\\
 \Delta_R(U)&=L_R(\beta)^{-1}
                    \psi_R(\Tr_{K/R}\beta) G^g .\notag
\end{align}
Here we use the standard comparison for the smaller degree
$g$, including the scalar term. For $g=1$ the second
formula is the ordinary character calculation with the
quadratic rule. Both Gaussian powers follow from oddness of
$g$ and invariance under multiplication by squares.

The two additive values agree by
$\beta\,d\log t=\beta\,d\log z+d\beta$ and residue trace.
For an inseparable extension the field trace is zero and
the pulled back base differential is zero, so this argument
includes the inseparable case. Moreover
\[
 \operatorname{AS}_K(-\beta)(\beta)=1,\qquad
 \operatorname{AS}_K(-\beta)(z)=\psi_R(-\Tr_{K/R}\beta).
\]
Since $\xi$ is tame, the last factor in \eqref{or:field}
at $\beta$ is $\xi(\gamma)^g$. Inserting \eqref{or:values}
into \eqref{or:standard} gives
\[
 \Delta_F(\pi_V)=(-1)^{ug}\lambda_b^g\Delta_R(U)
                =(-1)^n\Delta_J(W(V))=\Delta_F(V)
\]
by \eqref{intro:lambda} and Proposition~\ref{fourier:individual}.
On constants \eqref{or:field} restricts to
$\det U\,\delta^g$, equal to $\det V$ by
\eqref{fourier:residue} and transfer. At $t=z\beta$ we have
\[
 L_F(t)=\det U(z)\xi(z)^g H^g/\Delta_F(V)
       =(-1)^{bg}\det W(V)(z)/\Delta_F(V)
       =\det V(t)
\]
by \eqref{fourier:single}. Finally the two standard values
and their arguments over every finite tame extension agree
by Proposition~\ref{ret:base} for this particular lift and
the trivial line. This last use requires no assertion on
the center over principal units.
\end{proof}

\section{Strict character tests in equal characteristic}
\label{rat:sec}

We keep the fields and additive characters of \S\ref{eq:sec}.
A character on a tame extension is tested with the trace
differential. Each inverse variation argument $P_V$ here
refers to the indicated character, including its multiplier.
We shall determine two quotients without using
the value of the untwisted factor in the degree under consideration.

\subsection{The two quotients}

Let $V$ be totally wild of degree $d$ and slope $s>0$.
Take a totally ramified field $K/F$ of degree $d$, an element
$\beta\in K$ with $v_F(\beta)=-s$, and a character $\eta$ of
$U_K^1$ satisfying
\begin{equation}\label{rat:rule}
 \eta(1+y)=\psi_F(\Tr_{K/F}(\beta y))
                           \qquad(v_F(y)>s/2).
\end{equation}
Here we extend $v_F$ to the fields in use. In particular
$\eta$ is trivial at depths $>s$ in these units. Put
$P(Z)=\Nr_{K/F}(\beta+Z)$, including all multiplicities.
For a character $\chi$ of Swan conductor $m$ take an ordinary
coefficient $x$ in the sense of \S\ref{disp:sec}, with $x=0$
for $m=0$. The assertions to be proved in the two strict
orders are
\begin{align}
 \frac{\Delta_F(V\chi)}{\Delta_F(V)}
  &=\chi(P(x))^{-1}\eta(1+x/\beta)^{-1}\psi_F(dx)
                                      &&(m<s),\label{rat:low}\\
 \frac{\Delta_F(V\chi)}{\Delta_F(\chi)^d}
  &=\det V(x)^{-1}\eta(1+\beta/x)^{-1}
       \chi(P(x)/x^d)^{-1}\psi_F(\Tr_{K/F}\beta)
                                      &&(m>s).\label{rat:high}
\end{align}
In particular the lower expression uses no center.

\begin{lemma}[Tame extension of the strict rule]
Under finite tame base change the coefficient field remains a
field of degree $d$, and the norm pullback of $\eta$ satisfies
\eqref{rat:rule} with the scaled slope.
\end{lemma}
\begin{proof}
For a finite tame $T/F$ we use
\[
     K_T=K\otimes_F T,\qquad \beta_T=\beta,\qquad
     \eta_T=\eta\circ\Nr_{K_T/K}.
\]
This is a field of degree $d$ over $T$, by total ramification
of $K$ on extending constants and coprimality of the total
ramification indices after that extension. In $T$ units the
slope is $e(T/F)s$. Rule \eqref{rat:rule} persists. Indeed
in the norm of $1+y$ at the strict half the terms after the
trace have depth $>s$, and the two traces in the resulting
formula compose. This also proves the norm assertion on
ordinary coefficients of lines.
\end{proof}

\begin{lemma}[The two split quotients]
For the prescribed split presentation the right sides of
\eqref{rat:low} and \eqref{rat:high} give the corresponding
quotients with the central character in place of $\det V$.
They are independent of the ordinary coefficient of $\chi$.
\end{lemma}
\begin{proof}
Let $L$ be the field character extending $\eta$, so that the
center is $L|_{F^\times}$. Choose $x$ first with the closed half rule of
\eqref{ret:line}. In Theorem~\ref{pair:theorem} take the
second entry $\chi^{-1}$ with coefficient $-x$, using zero
for a tame character. The first argument is $\beta+x$
and the second with its sign is $P(x)$. In the lower order
the Gaussian is unchanged from $x=0$. In the upper order
$P(x)\sim x^d$, so the Gaussian is the $d$-th power of
that for $x$ since $d$ is odd. Division by the untwisted
value or by \eqref{ret:line} to the $d$-th power gives
the respective formulas. For $d=1$ both arithmetic assertions
follow directly from \eqref{disp:line} in the corresponding
order, taking $\eta$ to be the given character on principal
units.

We check independence of $x$. In the lower order, for another
coefficient $x'=x+z$, $m>0$, put $w=z/(\beta+x)$. Then
$v_F(w)\ge s-\lfloor m/2\rfloor>s/2$. The product of the
changes in the two evaluations before inversion is
$\psi_F(\Tr_{K/F}((\beta+x)w))=\psi_F(dz)$, by
\eqref{rat:rule} and the strict rule for $\chi$ on the
norm. In the upper order suppose the exterior character
agrees with $\eta$ on $U_F^1$. Write $x'=x(1+z)$,
$v_F(z)\ge\lceil m/2\rceil$. The relative change in
$1+\beta/x$ is $1+w$ with
\[
       w=-\frac{\beta z}{(1+z)(\beta+x)},\qquad
                 v_F(w)\ge m-s+\lceil m/2\rceil>m/2 .
\]
The two interior evaluations before inversion now change by
$\psi_F(\Tr_{K/F}(-\beta z/(1+z)))$. This cancels
$\eta(1+z)$ since $2v_F(z)>s$. In both calculations every
norm term of degree at least two has valuation $>m$.
\end{proof}

\begin{proposition}[Strict character twists]\label{rat:main}
In the situation of \S\ref{eq:sec} suppose $s=u/k$ is
nonintegral and $d=kg$, $n=ug$. Assume the standard
comparisons with center in degrees strictly less than $d$
over the Laurent series fields in use, including their
specified tame lifts. Take the actual inducing representation
$U$ over $R$ for $W(V)$, with its scalar term included, and
write $K,\beta,L_R$ for its prescribed field, coefficient
and field character. Use
\begin{equation}\label{rat:choice}
            t=z\beta,\qquad
   \eta=L_R\operatorname{AS}_K(-\beta)\quad\text{on }U_K^1 .
\end{equation}
Then $\eta|_{U_F^1}=\det V|_{U_F^1}$ and \eqref{rat:low},
\eqref{rat:high} hold over $F$ and every finite tame $T/F$
with the extended data and $V|_{W_T}$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{rat:main} for tame characters]
The prescription \eqref{rat:choice} is the actual principal
character of Proposition~\ref{mov:main}. Its strict rule is
also immediate by integration by parts. At $v_K(y)>n/2$
the two residues combine to the residue of
$\beta y\,d\log z-\beta\,dy$, which is that of
$\beta y\,d\log t$. The residue trace formula gives
\eqref{rat:rule}, also when the trace and the pulled back
differential both vanish by inseparability. Further,
\begin{equation}\label{rat:initial}
                 \Nr_{K/F}\beta\sim P_V .
\end{equation}
In fact $\mathcal N(\gamma)^g=t^{-ug}Z^g$ is the initial
of this norm by the last norm calculation in the proof of
Corollary~\ref{mov:norm}. Use \eqref{eq:label}.
The case $m=0$ follows already over every $T$ by
\eqref{res:incl}.
\end{proof}

\subsection{Recovering both orders from the lower one}

We give the comparison of ordinary data needed in the proof.
The powers basis of a generating element in
Lemma~\ref{sep:class} will be replaced by a formal powers
basis. This permits multiple roots with their full orders.

\begin{lemma}[Recovery of the two strict orders]\label{rat:recover}
Take two data $K_i,\beta_i,\eta_i$ over $F$ as above with
the same $d,s$. Suppose that for arbitrarily large primes
$Q\ne p$, on $B=F(\rho)$, $\rho^Q=\varpi_F$, their
right sides of \eqref{rat:low} agree at one level $l>0$
with $0<Qs-l$ bounded and $Q\nmid l$. Require all
coefficients of valuation $-l$ in $B$ and all character
extensions of their strict rules. Then the two principal
restrictions to $F$ agree. With a common exterior character
the two predictions \eqref{rat:low} and \eqref{rat:high}
agree in their respective orders, also on every tame
extension with data extended by norm.
\end{lemma}
\begin{proof}
Set $P_i(Z)=\Nr_{K_i/F}(\beta_i+Z)$ and
$D(Z)=P_1(Z)/P_2(Z)$. Give $Z$ weight $-s$ and coefficients
their valuations, taking the minimum for a polynomial.
Varying the extensions at $c=\rho^{-l}$ gives
\[
              v_F(D(c)-1)>l/(2Q).
\]
Indeed the characters trivial on the strict half separate
the quotient by that subgroup. Both denominators and
numerators $P_i(c)$ have valuation $-ds$. Distinct
powers in $P_1-P_2$ have distinct term valuations modulo
$\mathbb Z$ for $Q>d$. With $\delta=s-l/Q$ this gives
\[
      \operatorname{wt}(P_1-P_2)\ge -ds+s/2
\]
by letting $Q$ increase, since the weight loss is at
most $d\delta$.

Let $C_i$ be multiplication by $Y$ in
$F[Y]/((-1)^dP_i(-Y))$ in the basis $1,\ldots,Y^{d-1}$.
Give $Y^j$ weight $-js$. The two $C_i$ shift the filtration
by $-s$ and their inverses by $s$, by the monic relations
and the valuations of the constant terms. The matrix
$A=C_1-C_2$ has just its last column possibly nonzero
and has shift at least $-s/2$ by the weight bound. Thus
\begin{equation}\label{rat:rankone}
 D(Z)-1=\tr((C_2+Z)^{-1}A),\qquad
 \tr A=\Tr_{K_1/F}\beta_1-\Tr_{K_2/F}\beta_2 .
\end{equation}
The first equality is the determinant of a perturbation
of rank at most one and the second follows from the
coefficients of degree $d-1$. We use no identification
of either formal algebra with its field $K_i$.

For $X$ of weight $s$ take Laurent polynomials $h$ equal to
one plus terms of strictly positive weight. Put
\begin{equation}\label{rat:Phi}
 \Phi(h)=
 \frac{\eta_1(h(\beta_1^{-1}))}{\eta_2(h(\beta_2^{-1}))}
 \psi_F\left(\tr\left(
       \frac{h'}h(C_2^{-1})C_2^{-1} A\right)\right).
\end{equation}
This is multiplicative. Over a tame extension $T/F$ the
corresponding function satisfies
\begin{equation}\label{rat:PhiNorm}
                 \Phi_T(h)=\Phi(\Nr_{T/F}h).
\end{equation}
Here the polynomial norm multiplies the conjugates in the
coefficients. Evaluation gives the field norms and
logarithmic differentiation gives the trace, since $C_2,A$
are extended matrices. These assertions hold also with
residue degree divisible by $p$.

For every $v_F(c)=-l/Q$ the trace in \eqref{rat:Phi} at
$1+cX$ is $c(D(c)-1)$ by \eqref{rat:rankone}.
The weight bound gives $v_F(D(c)-1)\ge s/2>l/(2Q)$.
Thus the hypothesis on \eqref{rat:low} gives
\[
                 \Phi(\Nr_{B/F}(1+cX))=1 .
\]
We recall the generation argument in this case. Perturbations
of weight $>s$ are invisible in \eqref{rat:Phi}. Indeed
they give depths $>s$ on field evaluation, and their
logarithmic derivatives multiplied by $C_2^{-1}A$ give
shifts $>s/2$, hence positive trace valuation. We may
therefore use finite geometric series for inverses through
weight $s$. Let $J_0$ be the product of the squares of the
characteristic polynomials of $C_i^{-1}$, of degree $b_0$.
Reduction modulo $J_0$ preserves the two field evaluations
and the derivative at $C_2^{-1}$ by the squared factor.
All roots have valuation $s$, so reduction by the monic
relation and expression of $X^{-1}$ by the constant term
do not lower weights. We can reduce any perturbation to
the powers $1,\ldots,b_0$ of $X$ by first dividing by $X$,
reducing, and multiplying back.

Choose $Q>b_0$ so large that $b_0\delta<1/(2d)$.
For $1\le i\le b_0$ and $z\in F$ with
$0<w=v_F(z)+is\le s$, put
\[
          c=\rho^{-l},\qquad v_0=\frac{(-1)^{i-1}z}{Q c^{i-1}} .
\]
Then $v_F(v_0)+s=w-(i-1)\delta>w/2$ and
$v_F(v_0)>v_F(c)$, since $w\ge1/d$. The norm of
$(1+(c+v_0)X)/(1+cX)$ is in the kernel of $\Phi$
through the indicated precision. Its initial perturbation
is $zX^i$. Indeed two insertions of $v_0X$ have weight
$>w$, and the linear part is
\[
       \sum_{j\ge1}(-1)^{j-1}
                        \Tr_{B/F}(v_0c^{j-1})X^j .
\]
Only $j\equiv i\bmod Q$ survive by the power basis, the
first coefficient is $z$, and every later surviving term
has larger weight. This uses no division by $i$.
Remove all terms of least weight of a reduced perturbation
by these products and reduce the error again. The weights
strictly increase in $d^{-1}\mathbb Z$ through $s$, proving
$\Phi=1$. By \eqref{rat:PhiNorm} the same holds on every
tame extension.

Constants in \eqref{rat:Phi} give agreement on principal
base units. For the lower order use $h=1+xX$ as above,
including $x=0$ by equality of initials. In the upper
order use $h=1+x^{-1}X^{-1}$. The trace in \eqref{rat:Phi}
is then
\[
       -\tr(C_2(C_2+x)^{-1}A)
                    =x(D(x)-1)-\tr A .
\]
Also $v_F(D(x)-1)\ge m-s/2>m/2$ by \eqref{rat:rankone}.
Consequently $\chi(D(x))=\psi_F(x(D(x)-1))$ and the
subtracted trace supplies precisely the remaining phase
in \eqref{rat:high}. This proves both assertions.
\end{proof}

\subsection{The two induced transforms}

\begin{definition}[The two inducing data]
Order the inputs by increasing slope. Either may be the test.
Write $Y,X$
for positive representations of single slopes with
\[
 \dim Y=r,\quad \Sw_F Y=l,\quad \dim X=h,\quad \Sw_F X=m,
 \qquad l/r<m/h .
\]
For this computation put $a=r+l$, $b=h+m$. Suppose
\[
 W=W(Y)=\Ind_{L/J}U_1,\qquad S=W(X)=\Ind_{R/J}U_2
\]
with $L,R$ totally tame over $J$ and $U_1,U_2$ of
respective degrees $g,j$ powers of $p$, including one.
Use data $(K/L,B,\lambda)$, $(H/R,M,\mu)$ for the
inducing representations, with coefficients of respective
field valuations $-l,-m$, the two strict rules and principal
restrictions $\det U_1,\det U_2$. When a representation is
a line take the line on principal units and any ordinary
coefficient. Set
\[
  t=zB\ \text{on }K,\qquad t=zM\ \text{on }H,\qquad
  \eta=\lambda\operatorname{AS}_K(-B),\quad
  \rho=\mu\operatorname{AS}_H(-M)
\]
on principal units. These give degrees $r,h$ over $F$.
The strict rules over $F$ follow as for \eqref{rat:choice}.
Extend $\eta$ on residue lifts by $\det Y$, denoting the
result on units by $\widehat\eta$. Define
\[
 \begin{array}{lll}
 C_*=K\otimes_J H,&G_*=\Nr_{C_*/K}(B-M),&
             A_*=\Nr_{C_*/H}(1-B/M),\\
 C=K\otimes_F H,&G=\Nr_{C/K}(B-M),&
             A_0=\Nr_{C/H}(1-B/M).
 \end{array}
\]
\end{definition}

The two $A$ arguments are principal since both slope
orders are strict. Use full algebra norms throughout.

For a field factor $E$ of $L\otimes_J R$ use the extended
data $K_E,H_E,\lambda_E,\mu_E$. Write $C_E=K_E\otimes_E H_E$
and $D_E=\Nr_{H_E/E}(-M)$. The component formula we need is
\begin{equation}\label{rat:component}
\begin{aligned}
 \frac{\Delta_E(U_{1,E}\otimes U_{2,E}^\vee)}
      {\Delta_E(U_{2,E}^\vee)^g}
   ={}&(\det U_{1,E})(D_E)^{-1}
      \lambda_E\big(\Nr_{C_E/K_E}(1-B/M)\big)^{-1}\\
     &{}\cdot\mu_E\big(\Nr_{C_E/H_E}(1-B/M)\big)
        \psi_E(j\Tr_{K_E/E}B).
\end{aligned}
\end{equation}
Here $\psi_E$ uses $d\log z$.

\begin{lemma}[A linear inducing representation]
If either $U_1$ or $U_2$ is a line, the component formula
\eqref{rat:component} follows from the strict comparison
for the other inducing representation over $E$.
\end{lemma}
\begin{proof}
When $U_2$ is a line this
is \eqref{rat:high} on $U_{1,E}$ with test $U_{2,E}^{-1}$
of coefficient $-M$. When $U_1$ is a line apply
\eqref{rat:low} on $U_{2,E}$ with test $U_{1,E}^{-1}$
of coefficient $-B$ and use the functional equation.
Indeed taking duals inverts that ratio and contributes
$U_{1,E}(-1)^j$, which changes the argument
$\Nr_{H_E/E}(M-B)$ to $\Nr_{H_E/E}(B-M)$.
The order of the transformed slopes is strict since
$x/(1+x)$ is increasing. Thus when one inducing representation
is a line only a lower-degree standard comparison on tame
fields is required.
\end{proof}

\begin{corollary}[Independence of the inducing data]\label{rat:replace}
For either input in \eqref{rat:component} the right hand
side is unchanged on replacing its data by others satisfying
the comparison of Lemma~\ref{rat:recover}, keeping its
center fixed.
\end{corollary}
\begin{proof}
Use \eqref{rat:Phi} over $E$ with $R_0=D-1$ for the data
being replaced. Write $s<t_1$ for the two slopes over $E$.
On replacing the lower data use
$h(X)=\Nr_{H_E/E}(1-X^{-1}/M)$.
The trace term in \eqref{rat:Phi} is
\[
            \Tr_{H_E/E}(-M R_0(-M)-\tr A).
\]
Indeed the logarithmic derivative of a norm is the trace
of the logarithmic derivative by differentiation of the
determinant, and we use the upper calculation in
Lemma~\ref{rat:recover}. The ratio of the arguments of
$\mu_E$ is $D(-M)$, with
$v_E(R_0(-M))\ge t_1-s/2>t_1/2$. Its evaluation by
\eqref{rat:rule} and the change in the exterior trace
therefore cancel the displayed term.

On replacing the higher data, the change in $D_E$ is
principal by the weight bound at zero. The determinant
evaluation and that of $\lambda_E$, taken together before
inversion, change by $\lambda_E(D(-B))$. Here
$v_E(R_0(-B))\ge t_1/2>s/2$. For the higher character
use $h(X)=\Nr_{K_E/E}(1-BX)$ in \eqref{rat:Phi}.
The trace term is $-\Tr_{K_E/E}(B R_0(-B))$, so $\Phi(h)=1$
and \eqref{rat:rule} give the required cancellation.
\end{proof}

\begin{lemma}[The quotient after Fourier transformation]\label{rat:fourier}
Assume \eqref{rat:component} on every factor and
$P_{U_2}\sim\Nr_{H/R}M$ with the trace character.
Then
\begin{equation}\label{rat:strict}
 \frac{\Delta_F(Y\otimes X^\vee)}{\Delta_F(X^\vee)^r}
    =\det Y(t)^m\,\widehat\eta(t^m G)^{-1}
             \rho(A_0)\,\psi_F(h\Tr_{K/F}B).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{fourier:central}, \eqref{fourier:single} and
Proposition~\ref{fourier:individual} the left hand side is
\[
   \det Y(t)^m
     \frac{\Delta_J(W\otimes S^\vee)}
          {\Delta_J(S^\vee)^a\det W(z)^m}.
\]
Indeed $\Delta_J(S^\vee)=(-1)^m\Delta_F(X^\vee)$ by the
functional equation and \eqref{fourier:residue}, so the
two signs $(-1)^{am}$ cancel.
Put $\Pi_L=\Ind_{L/J}1$, $\delta_L=\det\Pi_L$ and
$D_*=\Nr_{H/J}(-M)$. This last element represents
$P_{S^\vee}$ by \eqref{res:ind} and the identity
$P_{Z^\vee}\sim(-1)^{\dim Z}P_Z$ from the functional
equation. Replacing $W$ in the numerator by $g\Pi_L$
gives $\Delta_J(S^\vee)^a\delta_L(D_*)^{-g}$ by
\eqref{res:tame}. Since
$\det W(z)=\delta_L(z)^g\det U_1(z)$ the factor besides
$\det Y(t)^m$ at this stage is
\[
                  \delta_L(z^m D_*)^{-g}\det U_1(z)^{-m}.
\]

The quotient of the original numerator by the replacement
is the product of \eqref{rat:component} over $E$, by
Mackey decomposition and induction in dimension zero.
It is
\[
  \det U_1(D_*)^{-1}\lambda(G_*/D_*)^{-1}
       \mu(A_*)\,\psi_J(b\Tr_{K/J}B).
\]
Indeed $\prod_E\Nr_{E/L}D_E=D_*$ by base change of the
norm to $L$. The two principal arguments similarly use the
norms on $\prod_E C_E=C_*$, and
$\sum_E j[E:L]=b$ gives the trace multiplicity. In particular
$G_*/D_*$ is principal. Now $z^m D_*$ is a unit. On its
principal part $\lambda$ restricts to $\det U_1$ and on
residue lifts $\delta_L^g\det U_1$ equals $\det Y$ by
\eqref{fourier:residue}. Thus the inverse evaluations combine
to $\widehat\lambda(z^m G_*)^{-1}$, where $\widehat\lambda$
extends $\lambda$ by $\det Y$ on residue lifts. This accounts
also for a ramified permutation determinant.

We spell out the residue rule for the correction. On a
finite algebra over a Laurent series field, sum the residues
on the reduced fields with the residue field traces and
the lengths of the local algebras. For a base element $a_0$
and an invertible algebra element $f$ the residue of
$a_0\,d\log\Nr f$ on the base equals that of
$a_0\,d\log f$ on the algebra. For a field this follows by
the residue trace formula in a separable step. In a purely
inseparable step with parameters $w,w^q$, $q$ a power of
$p$, write $d\log f=\sum c_iw^i\,d\log w$. Factoring out
a monomial and a constant and then successive $1-cw^i$
shows $c_{qi}=c_i^q$. Indeed the factors with $p\mid i$
give zero and for all others $q\mid ij$ implies $q\mid j$.
This gives the assertion since the norm is $f^q$ in
the parameter $w^q$. For an algebra the norm multiplies
the field norms to their length powers by taking composition
series. The analogous trace rule for $a_0\,d\log f$ with
$f$ from the base and $a_0$ in the algebra follows in
the same way, both sides vanishing at a purely inseparable
step.

On passing from $\widehat\lambda,\mu$ to
$\widehat\eta,\rho$ the two Artin--Schreier terms involving
$G_*,A_*$ therefore cancel by the identity
\[
       B\,d\log(B-M)-M\,d\log(1-B/M)=dB
\]
on each reduced field. The remaining residue is that of
$(b-m)B\,d\log z$ on $K$, equal to that of $hB\,d\log t$
since $B\,d\log B=dB$. This gives the asserted phase.
Finally apply \eqref{disp:pol} to $H$ at $B$ and to $K$
at $M$ respectively. It gives in multiplicative notation
\[
      z^mG_*\equiv t^m G\bmod U_K^a,\qquad
             A_*\equiv A_0\bmod U_H^b .
\]
In the second application divide the norm polynomials by
$M^a$ and $M^r$ respectively. The precisions are the
valuations of $z$ in $K,H$, hence strictly greater than
$l,m$. This proves \eqref{rat:strict}.
\end{proof}

\subsection{A total extension and the principal center}

\begin{proof}[Proof of Proposition~\ref{rat:main} for the initial range]
We first prove the
lower formula on any totally tame $T/F$ of degree $r$ at
a positive level $l<rs$ with $p\nmid r+l$. Over $T$ take
a character $\chi$ of this level. In Lemma~\ref{rat:fourier}
use
\[
                  Y=\Ind_{T/F}\chi^{-1},\qquad X=V .
\]
The induction has a single slope $l/r$ by tame restriction.
Lemma~\ref{disp:lower}(i) gives a coefficient $-x$ for
$\chi^{-1}$ and the inducing line of $W(Y)$ on the same
field in the parameter $z=t/(-x)$. Its principal character
is $\chi^{-1}\operatorname{AS}_T(-x)$. Thus the lower
coefficient and principal character after correction in
\eqref{rat:strict} are $-x,\chi^{-1}$. The other data
are precisely $\beta,\eta$ of \eqref{rat:choice}.
The transformed component tests use \eqref{rat:low} for
the actual $U$ restricted to tame fields. This is supplied
by the hypothesis in smaller degree, as is
$P_U\sim\Nr_{K/R}\beta$. For $g=1$ the line formulas suffice.

Write $\Pi_T=\Ind_{T/F}1$, $\delta_T=\det\Pi_T$,
$G=\Nr_{K_T/T}(-x-\beta)$. In \eqref{rat:strict}
$\det Y(t)=\delta_T(t)\chi(t)^{-1}$ and the extension
on residue lifts is $\delta_T\chi^{-1}$, since the two
residue fields agree. The unit $t^nG$ has the same residue
as $t^n P_{V^\vee}$ by \eqref{rat:initial}, taking a
representative over $F$. The extra factor besides $\chi(G)$
in these two evaluations is therefore
\[
          \delta_T(t)^n\delta_T(t^nP_{V^\vee})^{-1}
                         =\delta_T(P_{V^\vee})^{-1}.
\]
This is exactly the factor for replacing $Y$ by $\Pi_T$
on the left, by \eqref{res:tame}. Division and induction
in dimension zero give
\[
 \frac{\Delta_T(V_T^\vee\chi^{-1})}{\Delta_T(V_T^\vee)}
   =\chi(G)\eta_T(1+x/\beta)\psi_T(-dx),
                 \qquad V_T=V|_{W_T}.
\]
Taking duals contributes $\chi(-1)^d$ to the inverse
quotient, removing the sign in $G$. This proves
\eqref{rat:low} over $T$, including even $r$ and every
ordinary coefficient by independence. In particular it
gives the ground field assertion for $p\nmid 1+l$.
We have used the transform of an induction of a line only
as a way to compute this character twist.

Next let $m>s$ with $p\nmid 1+m$ and take a character
$\chi$ of level $m$ on $F$. Use $Y=V$, $X=\chi^{-1}$.
The inducing line supplied by Lemma~\ref{disp:lower}(i)
has coefficient $-x$ for some ordinary coefficient $x$
of $\chi$. The transformed tests now use \eqref{rat:high}
in smaller degree. Consequently \eqref{rat:strict} reads
\begin{equation}\label{rat:before}
 \frac{\Delta_F(V\chi)}{\Delta_F(\chi)^d}
  =\det V(t)^m\widehat\eta(t^m(\beta+x))^{-1}
      \chi(P(x)/x^d)^{-1}\psi_F(\Tr_{K/F}\beta),
\end{equation}
where $\widehat\eta$ extends \eqref{rat:choice} by $\det V$
on residue lifts.

Choose $m>2s$. Then $\eta(1+\beta/x)=1$, and the norm
evaluation by $\chi$ cancels the trace phase since
$m-s>m/2$ and every higher minor has depth $>m$.
The left hand side of \eqref{rat:before} is
$\det V(x)^{-1}$. Indeed apply \cite[Th.~4.6]{ResDH} to
$\chi$ and the dimension-zero determinant-one difference
$V-\det V-(d-1)\mathbf1$. Its breaks are at most $s<m/2$.
For the remaining line $\det V$ use \eqref{disp:line},
whose strict terms at this distance leave only
$\det V(x)^{-1}$, or its tame case. One may first normalize
to finite image by unramified twists, which restore this
identity by the unramified conductor formula since the
tensor has Swan conductor $dm$.

It follows that $\widehat\eta(t^m x)=\det V(t^m x)$.
Given $v\in U_F^1$, extend the strict rule of coefficient
$t^{-m}v$ to a character $\chi$ of level $m$. The coefficient
from Lemma~\ref{disp:lower}(i) differs by a factor of depth
at least $\lceil m/2\rceil>s$, invisible both to $\eta$
and to $\det V$. Thus
\begin{equation}\label{rat:center}
                   \eta|_{U_F^1}=\det V|_{U_F^1}.
\end{equation}
For every $m>s$ with $p\nmid 1+m$, the exterior factors in
\eqref{rat:before} now combine to
$\det V(x)^{-1}\eta(1+\beta/x)^{-1}$. This proves the
upper formula, including its independence of the ordinary
coefficient. Equality \eqref{rat:center} also holds for
the extended data by the norm identity on base scalars.
\end{proof}

\subsection{Arbitrary tame indices and all character levels}

\begin{proof}[Conclusion of the proof of Proposition~\ref{rat:main}]
Let $T/F$ be finite tame, $F'/F$ its maximal unramified
subextension and $e=e(T/F)$. Over $F'$ the total extension
calculation just made applies to the original data with
constants extended. Indeed Fourier transformation commutes
with extension of constants, and $R/J$ being total, the
induction has one Mackey component on this extension.
Use the norm pullback of $L_R$ on the extended field.
The assumption on $U$ supplies exactly its comparisons on
all the tame fields now used. The Artin--Schreier correction
pulls back by norm by the residue formula, and
\eqref{rat:initial} persists by \eqref{res:incl}. This
requires no division by $[F':F]$.

Write $t=Cv^e$ with $v$ a prime of $T$ and $C$ a residue
lift, by extraction of a principal $e$-th root. Compare over
$T$ the extended data of \eqref{rat:choice} with those
obtained by applying the same construction independently to
$V_T$ in the coordinate $v$. Its slope $es$ is nonintegral
since $(e,k)=1$. Use the residue character with multiplier
$e$ for the latter construction, so the trace characters
agree. For a large prime $Q\nmid pe$ put $B=T(w)$,
$w^Q=v$. Choose $l$ such that
\[
      0<Qes-l\le 2pe,\qquad p\mid l,\qquad (l,eQ)=1 .
\]
Indeed take the last two terms below $Qes$ of the progression
modulo $pe$ congruent to zero modulo $p$ and one modulo $e$.
Both are positive for large $Q$, and at most one is divisible
by $Q$. For the two total extensions $B/F'$ and $B/T$ the
conditions $p\nmid eQ+l$ and $p\nmid Q+l$ hold. Both lower
formulas on $B$ therefore compute the same arithmetic quotient
for every test at level $l$. The norm pullbacks from $F'$
are the extensions from $T$ of the first data by transitivity.
Lemma~\ref{rat:recover} now identifies the two predictions
over $T$ in both orders, using the common exterior character
$\det V_T$. Thus the assertion over $T$ for $p\nmid 1+m$
follows from the ground field computation for the independent
construction. We have not needed an identification of the
two coefficient fields over $T$.

Finally suppose $p\mid 1+m$. For each of
\[
                         j=2p-1,\quad 4p-1
\]
take $A/T$ by adjoining a $j$-th root of $v$.
These are odd total tame degrees and $1+jm\equiv2\bmod p$.
Apply the assertion over $A/F$ to the norm pullback of
$\chi$. In either order the two representations defining
the arithmetic quotient over $T$ are positive of the same
rank and Swan conductor. In the upper order the denominator
uses $d$ copies of $\chi$. By \eqref{intro:lambda} and
\eqref{res:tame}, the quotient over $A$ is the $j$-th power
of that over $T$. Indeed the induction constants cancel
and the permutation determinant is unramified, since tame
inertia acts by rotations of odd order. Its two arguments
have the same valuation. The predicted quotients also
acquire the $j$-th power, by norm and trace on the old
arguments, using the same ordinary coefficient for the
lifted line. Since $(2p-1,4p-1)=1$, the discrepancy is
one.
\end{proof}

\section{Simultaneous presentations over a Laurent series field}
\label{indiv:sec}

Fix the parameter $t$ and the residue character of
\S\ref{eq:sec}. The prescriptions above are made recursively
over all finite fields of constants. We first keep the
parameter fixed under extension of constants. A ramified
change of parameter will be addressed after comparing pairs.

\begin{theorem}[The correspondence at a fixed parameter]\label{indiv:main}
In equal characteristic the preceding prescriptions give a
bijection $V\mapsto\pi_V$ in each totally wild degree. The
bijection respects centers and tame twists. Each pair
$V,\pi_V$ satisfies \eqref{ld:desired} over all finite tame
extensions using the indicated actual lifts. At the level
of endo-classes the construction commutes with extension
and transport of constants and with $t\mapsto Ct'$, for
a nonzero constant $C$.
\end{theorem}
\begin{proof}
Induct on the degree over all these fields and with the
allowed residue multipliers. For the last assertion we keep
the stronger induction statement that the successive monics,
coefficients and characters on principal field units can be
transported together. We do not impose a condition at the
field uniformizer in this statement. On lines take reciprocity,
using the successive Witt choices of \S\ref{or:sec} for the
presentation. At a fractional step \eqref{or:field} is defined by the
actual lower entry with its full integral leading character.
Proposition~\ref{or:prime} supplies the center on constants
and a uniformizer and the untwisted value. By
Proposition~\ref{rat:main} the center agrees on principal
units too. Thus it agrees everywhere and the lifted center
is the norm pullback. At any finite tame index the slope
still has denominator $k>1$. Each testing character
therefore occurs in one of the two strict orders.
On extending the split presentation we may use its monics
and the field character pulled back by norm, by
Corollary~\ref{split:fieldnorm} and the paragraph following
Proposition~\ref{split:centered}. This includes a newly
supported half index. Thus the character on principal units
is precisely the extended datum of \S\ref{rat:sec}.
Equations~\eqref{rat:low} and \eqref{rat:high} give the
same central value on both sides, by Proposition~\ref{or:prime}
on the lifted untwisted factor in the first order and the
same line denominator in the second. The spectral exponents
are the degree times the
larger slope by Theorem~\ref{pair:theorem} and the last
ramification group on the arithmetic side. The equality
of determinants supplies every additive scale.

Tame translation by $\nu$ changes the actual inducing
representation by $\nu\circ\mathcal N$ by
Proposition~\ref{eq:tame}. Over $R$ the lower construction
commutes with this translation, leaving its principal
choices unchanged. The change in \eqref{or:field} is
\[
       \nu\circ\mathcal N\circ\Nr_{K/R}
                           =\nu\circ\Nr_{K/F}
\]
by the initial norm calculation of Corollary~\ref{mov:norm}.
This is the determinant twist on the actual extension.
At integral slopes use induction on the Swan conductor within
the degree, removing the chosen character of the last group
and restoring it on the representation just obtained.
The discussion following \eqref{mov:full} identifies the
translated prescriptions. The standard comparison persists
since one moves the character to the test, including its
norm pullback on a tame field. Tame translation commutes
with the removal and restoration. Thus the assertions on
standard factors and translation hold without using any
pair of nonlinear entries at the current degree.

We give more detail about the choices in this recursion.
For a fixed slope and leading scalar use a single Witt
character at an integral step, and a single $c,a$ at a
fractional step for each $Z$. In the latter case the
embedding with prescribed leading scalar is unique by
distinctness over splitting constants. A change of the
extensions of the same wild type changes only a tame
character at each stage. Comparing two different wild
classes, continue as long as the leading choices agree.
An integral removal lowers the Swan conductors, and a
fractional step decreases the ranks. On the latter
step two different classes with the same $Z$ give different
aligned classes by Proposition~\ref{fourier:swan}.
Consequently there is a first separation, allowing zero
on one side. This argument applies in unequal degrees as
well. Each common fractional step divides both degrees by
the same integer, and reaching a tame character on both
sides would give equal wild restrictions by reversing the
steps. The two homogeneous monics at the separation are
coprime by the integral scalar rule or by the different
leading units in the fractional monic. The separation
persists on reversing the operations by Proposition~\ref{mov:main}
and scalar restoration. Thus Proposition~\ref{split:list},
or its first-disagreement proof applied to these two paths,
gives distinct endo-classes in the same degree.

The class injection preserves levels. By Theorem~\ref{count:main}
and Proposition~\ref{split:count} the two finite sets in each
exact degree through any integral bound have the same size.
Hence this is a bijection on classes. The free transitive
actions of tame characters then give bijectivity on actual
entries.

For a change $t=Ct'$ take $z=Cz'$ simultaneously, preserving
the Fourier kernel. The differential on each base is
unchanged. At a fractional step the transported label is
$Z'=C^{-u}Z$. Indeed in the old variable $y$ we have
$z'=(c/C)y^b$ with the same $\gamma$. If $c',a'$ are the
chosen constants at $Z'$, there is a unique $D$ with
\[
        c'=(c/C)D^b,\qquad a'=aD^{-u}
\]
by $(b,u)=1$. The substitution $y=Dy'$ therefore identifies
the selected scalars. This includes an extension of constants,
with $C=1$, even when the choices there differ from the old
ones. Fourier transformation commutes with that extension,
and distinctness of the conjugate scalars identifies the
selected isotypic space with the transported one. Apply
the stronger induction statement to this smaller space with
the common differential $b\,d\log y=b\,d\log y'$. The new
relation $t'=z'\beta$ follows from $t=z\beta$. In particular
each monic after substitution is obtained by transporting
the original monic, since the field degree is unchanged
under extension of constants. At an integral step the same
assertion follows from substitution in the Witt vector and
translation of the preceding monics.

The principal field characters thus pull back by norm at
each step. For \eqref{or:field} the Artin--Schreier term has
this property by residue trace over the constants and the
factor involving $\xi$ is trivial on principal units. The strict
trace rule on the other generators is the scalar extension
of \eqref{split:strictchange} at each step, and the
restriction on the field gives the principal prescription.
These determine the new character by \eqref{split:rec}.
They are exactly the character transfer of
Theorem~\ref{split:lift}. The same argument transports
isomorphisms of the finite fields of constants, since the
absolute residue character is invariant under Frobenius.
It uses no averaging by a residue degree.
\end{proof}

In this theorem the lift used in the standard comparison
is the lift of the constructed entry. On a general tame
extension we have yet to compare the construction made
with a new parameter to this lift. In particular the
standard comparison by itself does not determine the
unramified scalar at that parameter when $p\mid n$.

\section{Two entries of the same fractional slope}
\label{fp:sec}

There is a single computation of the central factor whether
the leading terms coincide or not. It uses all the components
of the tensor product of the two tame stabilizer fields.
The common argument of inverse variation will be determined
first. We may then use Theorem~\ref{ret:primary} to omit
roots of unity of order prime to $p$ in the remaining
calculation. This avoids a choice of roots of any equality
of central factors.

\subsection{A residue identity with inseparable multiplicities}
Write $\operatorname{res}_L$ for the residue of a differential
over a Laurent series field $L$, followed by absolute residue
trace. For a finite extension $L/D$ and $a\in D$, $x\in L^\times$,
\begin{equation}\label{fp:res}
       \operatorname{res}_D(a\,d\log\Nr_{L/D}x)
                        =\operatorname{res}_L(a\,d\log x).
\end{equation}
This is the residue rule proved in
Lemma~\ref{rat:fourier}, applied to a field. In particular
the formula holds without separability.

\begin{lemma}[Symmetry of the Artin--Schreier factors]
Let $K,H$ be finite extensions of $F$ with elements $A,B$
respectively, such that $A\otimes1-1\otimes B$ is invertible
in $K\otimes_F H$. For a base field $D$ in the respective
presentations write
\[
 f_{A,D}(Y)=\Nr_{K/D}(Y-A),\qquad
 f_{B,D}(Y)=\Nr_{H/D}(Y-B).
\]
Then
\begin{equation}\label{fp:AS}
 \operatorname{AS}_K(A)(f_{B,F}(A))
                      =\operatorname{AS}_H(B)(f_{A,F}(B)).
\end{equation}
\end{lemma}
\begin{proof}
On each local Artin factor of $K\otimes_F H$ the
determinant of multiplication is the field norm from the
residue field raised to the length, by a composition series.
The length is the same in the two norm calculations.
By \eqref{fp:res} the difference of the two residues is the
sum, with these lengths, of the residues of
$(A-B)d\log(A-B)=d(A-B)$ in these fields. They all vanish.
The sign change inside the second logarithmic derivative
has no effect.
\end{proof}

\subsection{The lower pairs over unramified extensions}
Let $V,X$ have dimensions $kg,kh$, common slope $u/k$ as in
\S\ref{eq:sec} and distinct wild restrictions. Use
\[
 \begin{aligned}
 W(V)&=\Ind_{W_R}^{W_J}U,& z&=c y^b,&
                    K&=R[A],& t&=zA,\\
 W(X)&=\Ind_{W_{R'}}^{W_J}T,& z&=c'(y')^b,&
                    H&=R'[B],& t&=zB .
 \end{aligned}
\]
Here $b=k+u$, $[K:R]=g$, $[H:R']=h$.
The letters $A,B$ denote the specified final coefficients in
the smaller presentations including the integral scalar terms.
Write $L_R,L_{R'}$ for their actual field characters,
$L_{F,A},L_{F,B}$ for the two characters of \eqref{or:field}.
For $D=J,F$ put
\[
             G_D=f_{B,D}(A),\qquad Q_D=(-1)^{[K:D]}f_{A,D}(B).
\]

\begin{proposition}[Comparison at a common fractional slope]\label{fp:comparison}
Suppose the pair comparison for the choices of
Theorem~\ref{indiv:main} and their compatibility on actual
entries with changes of constants and constant scalings of
the parameter have been proved in all degrees through
$\max(g,h)$. Then \eqref{intro:eps} holds for the indicated
$V,X$ over $F$.
\end{proposition}
\begin{proof}
The algebra $R\otimes_J R'$ is a product of fields $M_i$
unramified over both factors. In fact $y'/y$ satisfies
$Y^b=c/c'$ over the constants, a separable equation.
Each orbit contributes one field, and
$\sum_i [M_i:R]=\sum_i[M_i:R']=b$.
Both sets of lower data on $M_i$ are transported by a
constant extension and a scaling. Their differentials are
the same, namely $d\log z$. In the Mackey decomposition
the two entries on each $M_i$ have disjoint wild restrictions
by Proposition~\ref{fourier:swan}. The split presentations
are separated. For unequal leading scalars they separate at
that scalar, and for equal leading scalars use the common
recursive choices of Theorem~\ref{indiv:main}. More explicitly
in the latter case the labels $Z$ agree, so the original
$R,R'$ can be identified and this component is the identity
embedding. Thus the lower pair formula can be applied to
these very presentations. In particular if $g=h=1$, equality
of the two leading scalars may leave a nontrivial comparison
of two lines at a smaller order. Removing their common scalar
characters gives the first different coefficient. By the
closed half rule of \S\ref{or:sec}, $A-B$ is a closed half
coefficient of the quotient character on this component.
The two line evaluations then give precisely \eqref{ret:line}
with that coefficient.

Put
\[
         Y=U\otimes(W(X)|_{W_R})^\vee .
\]
This is positive. The tensor on $J$ is its induction.
The arguments of inverse variation of the component pairs
are their oriented resultants by the lower comparison,
including tame twists, and Theorem~\ref{pair:theorem}.
Multiplication of the norms, using \eqref{res:ind}, gives
\begin{equation}\label{fp:Q}
                       P_Y\sim\Nr_{K/R}G_J .
\end{equation}
Indeed after tensoring with $K$ over $R$ the product of
the component determinants of $A-B$ is
$\Nr_{K\otimes_J H/K}(A-B)=G_J$. This also proves
$G_J\ne0$. On the second side each sign $(-1)^g$ in
\eqref{pair:args} is raised under norm to the power
$[M_i:R']$, since $H/R'$ is total. Their product is
$(-1)^{bg}$, giving $Q_J$. This calculation takes the full
norm on every residue orbit.

By the tame twist formula of Proposition~\ref{eq:tame}
applied in \eqref{fourier:central},
\[
               P_{V,X}\,P_V^{uh}\sim\mathcal N(P_Y).
\]
No equality of leading scalars is used in this application.
Use \eqref{disp:pol} on $H$ at the argument $A$ of $K$,
and on $K$ at the argument $B$ of $H$. In each case
the correction is one modulo the ideal generated by $z$,
since both $z$ and the substituted $t$ have positive order.
Consequently
\begin{equation}\label{fp:pol}
 \frac{G_J}{A^{uh}G_F}\in U_K^{bg},\qquad
 \frac{Q_J}{(-1)^{ug} B^{ug}Q_F}\in U_H^{bh}.
\end{equation}
The signs in the second quotient use $bg-kg=ug$.
In particular the denominators are nonzero. Since
$\mathcal N(\Nr_{K/R}x)\sim\Nr_{K/F}x$ for $x\in K^\times$,
and $P_V\sim\Nr_{K/F}A$, equations \eqref{fp:Q} and
\eqref{fp:pol} give
\[
                  P_{V,X}\sim\Nr_{K/F}G_F .
\]
Thus the split and arithmetic arguments agree, including
their valuations. In particular the quotient of the two
central factors has $p$-power order by Theorem~\ref{ret:primary}.

\subsubsection*{The central factor}
For the rest of the proof write $\equiv$ for equality in
$\C^\times/\mu_{p'}$, where $\mu_{p'}$ is the group
of all roots of unity of order prime to $p$. The fourth
roots of unity disappear in this quotient. In particular
the induction constants of permutation representations
disappear by self-duality, as do the Gaussians and the tame
characters in \eqref{or:values}. The full field characters
$L_R,L_{R'}$ need not have finite order and are retained.

The projection formula, Mackey decomposition and the lower
pair formula give
\begin{align}
 &\Delta_J(W(V)\otimes W(X)^\vee)\notag\\
 &\qquad\equiv
 L_R(G_J)^{-1}L_{R'}(Q_J)
 \psi_J\big(bh\Tr_{K/J}A-bg\Tr_{H/J}B\big).
                                      \label{fp:whole}
\end{align}
For the first field argument use the product calculation
of \eqref{fp:Q} before taking the norm to $R$. The field
characters on the components are norm pullbacks of $L_R$
by the compatibility of the actual lower entries and
Corollary~\ref{split:fieldnorm} in the transferred centered
systems. Thus
their values multiply to $L_R(G_J)$, and likewise on the
other side. The two trace sums have multiplicity $b$ by
the two sums of unramified degrees. This proves
\eqref{fp:whole} also when some of those degrees are
divisible by $p$.

By Proposition~\ref{fourier:individual} and induction,
the two individual factors occurring in \eqref{fourier:central}
satisfy
\[
 \begin{aligned}
 \Delta_F(V)&\equiv L_R(A)^{-1}\psi_J(\Tr_{K/J}A),\\
 \Delta_F(X^\vee)&\equiv L_{R'}(B)\psi_J(-\Tr_{H/J}B).
 \end{aligned}
\]
In the second formula use duality, which contributes at
most a sign. Divide \eqref{fp:whole} by their respective
powers $uh,ug$. The trace now has the multiplier $b-u=k$,
zero in the field. As the field character conductors on
principal units have Swan at most $ug,uh$, and $bg>ug$,
$bh>uh$, we obtain from \eqref{fp:pol}
\begin{equation}\label{fp:ar}
       \Delta_F(V\otimes X^\vee)
                    \equiv L_R(G_F)^{-1}L_{R'}(Q_F).
\end{equation}
For the conductor bound use the field restriction on
increments above the half and the trace of the coefficient
of slope $u$.

On the split side the external additive factor in
\eqref{pair:central} is one, since both new degrees are
multiples of $p$. Thus the central factor is congruent to
$L_{F,A}(G_F)^{-1} L_{F,B}(Q_F)$. By \eqref{or:field} the
only remaining correction to the right side of
\eqref{fp:ar} is
\[
             \operatorname{AS}_K(A)(G_F)
                         \operatorname{AS}_H(-B)(Q_F)=1
\]
by \eqref{fp:AS}. Hence the quotient of the central factors
also has order prime to $p$. It is one. The spectral
exponents were identified by the arguments of variation.
Determinant covariance proves the assertion at every
additive character.
\end{proof}

\section{The correspondence in equal characteristic}
\label{et:sec}

We first finish the comparison with a fixed choice of base
parameter. We then impose compatibility on a finite system
of tame fields and use uniqueness to pass to all such fields.

\subsection{The comparison on a fixed field}

\begin{proposition}[Pair factors for a fixed parameter]\label{et:fixed}
For the assignments of Theorem~\ref{indiv:main},
\eqref{intro:L} and \eqref{intro:eps} hold for all pairs
over each Laurent series field. These assignments commute
on actual representations with extensions and transport
of constants and with constant scalings of the parameter.
\end{proposition}
\begin{proof}
Induct on the larger degree simultaneously over all the
fields and the indicated residue multipliers.
Use reciprocity in degree one. By the bijection of classes
and the tame translation assertion, the argument of
Corollary~\ref{inv:L} gives the Euler factors already.
First consider two distinct wild classes with larger
degree $d$. A line test follows from Theorem~\ref{indiv:main}
and duality of the functional equation. For different slopes
apply Theorem~\ref{sl:main}, dualizing the second entry.
Indeed the dual pair of a representation and its assigned
entry satisfies the same character tests with all dual
characters, by the functional equation, duality of the
lifts and the determinant identity. This use does not require
that the assignment itself commute with duality.

At a common positive integral slope remove the prescribed
line for the scalar of the first entry on its last
ramification group from both arguments. If the scalars differ the two new slopes differ.
The translated second representation on each side still
satisfies all the character tests since the line can be
moved to the tester, also after every tame lift. Apply
Theorem~\ref{sl:main}. If the scalars agree the removal
is the prescribed one for both arguments. The Swan sum
strictly decreases, and the pair is unchanged on each side.
This proves the assertion by induction on that sum once
the fractional case is proved. At a common fractional slope
the two transformed inducing degrees are strictly less
than $d$. Hence Proposition~\ref{fp:comparison} applies
by the induction hypothesis including compatibility on
actual entries over extensions of constants.

For one wild class, use Theorem~\ref{cop:all} and take
a smaller test with pair Swan conductor prime to $p$.
It has already been compared, as have all its tame twists.
The two identities \eqref{diag:required} apply by
Theorem~\ref{res:adj} and Proposition~\ref{ret:adj} at a
normalized character. Thus the proof of
Proposition~\ref{diag:comparison} gives the desired equality,
since it needs only this smaller comparison, the centers
and tame translations once the assignments have been made.
This finishes the pair comparison in degree $d$.

For the remaining compatibility take an extension of constants.
The assigned entry over the new field and the lift of the
old one have the same class by Theorem~\ref{indiv:main} and
the same center. Their difference is an unramified twist
of order dividing $d$. Over the new field test against the
lift of the smaller test just used. This lift agrees with
the new assignment by induction. The split pair and
arithmetic tensor on the original field have equal arguments
of variation by the comparisons for all tame twists.
Proposition~\ref{ret:base} therefore gives equality of the
two central values after lifting. The other candidate also
gives this value by the pair comparison over the new field.
The new exponent is the same integer prime to $p$, so
the difference twist is trivial. The argument for transport
of constants and constant scalings is identical, using
transport of the factors and of their additive characters.
The induction therefore closes without canceling a residue
degree.
\end{proof}

\subsection{Working at one ramification index}
Fix $F_0=\kappa_0((t_0))$ and a positive integer $m$ prime
to $p$. Use all the finite tame extensions $F/F_0$ with
$e_F=e(F/F_0)\mid m$. Take a uniformizer $t_F$ with
$t_0=C_F t_F^{e_F}$ for a nonzero constant $C_F$.
It exists by taking a principal $e_F$-th root. Two choices
differ by a constant, since the quotient has a power which
is constant. The same computation for an embedding at
equal ramification index shows that it is given by transport
of constants and a constant scaling. Thus we have compatible
assignments at index exactly $m$ by Proposition~\ref{et:fixed},
using the absolute residue character in each parameter.

\begin{lemma}[Compatibility on a finite diagram]\label{et:diagram}
There are bijections satisfying \eqref{intro:L},
\eqref{intro:eps}, the center identity and compatibility
with tame twists on the fields just specified, compatible
also with lifting along their inclusions.
\end{lemma}
\begin{proof}
Put $s=m/e_F$ and $L=F(t_F^{1/s})$, totally ramified of
degree $s$. Its normal closure over $F$ needs only a
constant extension of $L$. On this closure the assignment
is equivariant and gives a bijection on fixed classes.
The arithmetic fixed classes are precisely those over $F$
since $P_F$ is unchanged, and an invariant irreducible
wild representation extends by \S\ref{count:low}. The
split fixed classes are those over $F$ by
Lemma~\ref{split:fixed}. Thus we have a bijection of
classes over $F$. For an actual $V$ descend the answer for
$V|_{W_L}$ with the center $\det V$ by
Corollary~\ref{split:return}. This is possible since the
class lifted to the closure is fixed. The result commutes
with tame twists by uniqueness of this descent. Hence the
bijection on classes gives a bijection on representations
by the two free actions.

For an inclusion $F\subset M$ write
$e'=e(M/F)$, $s'=s/e'$ and $t_F=C t_M^{e'}$ with $C$
a constant in $M$. In a constant extension of
$M(t_M^{1/s'})$ of degree prime to $p$ one can embed $L$
over $F$ by sending $t_F^{1/s}$ to $C^{1/s}t_M^{1/s'}$.
Indeed $Y^s-C$ has an irreducible factor of degree prime
to $p$, by summing the degrees. The resulting comparison
field has index $m$ over $F_0$, and residue degree prime
to $p$ over $M$. The embedding of $L$ extends to
an automorphism of the separable closure over $F$, so the two
restrictions of $V$ to the Weil group of the comparison field
are isomorphic. Both proposed answers over $M$ therefore
agree on lifting there by Proposition~\ref{et:fixed} and
transitivity.
Their classes agree by injectivity, and their centers agree
by norm. The remaining difference is unramified of order
dividing the degree of $V$. Since the residue degree from
$M$ is prime to $p$, it is trivial. This proof also gives
independence of the uniformizer by taking $M=F$ with
the second choice. No assumption on the residue degree
of $M/F$ has been made.

For two different wild classes compare the factors on $L$
for the trace pullback of a conductor-one character on $F$.
Proposition~\ref{et:fixed} applies at this scale. The tame
twists on $L$ give equality of the arguments of variation,
hence equality on $F$ by inclusion, since a ground element
which becomes a principal unit was already principal. Dividing
the two instances of \eqref{ret:actual} shows the quotient
of central values is killed by $s$. Theorem~\ref{ret:primary}
makes its order a power of $p$, so the values are equal.
This gives the exponent as well by unramified variation.
For one class repeat the smaller test argument of
Proposition~\ref{et:fixed} in increasing degree over $F$.
It uses only pairs of different classes already compared,
the lower diagonal and the normalized adjoint identities.
The Euler factors follow from the class bijection as before,
and the centers give all changes of additive character.
\end{proof}

\begin{theorem}[Equal characteristic]\label{et:table}
For local fields of characteristic $p\ge11$, the family
of bijections in Theorem~\ref{main:tw} exists and is unique.
\end{theorem}
\begin{proof}
Fix $F_0$ as above and consider all finite tame extensions
in a separable closure. At each field and for each
arithmetic wild class fix one representation. Give it
the finite discrete set of possible answers at its level
and center. Finiteness follows from Proposition~\ref{split:count}
and Lemma~\ref{split:torsor}. Prescribe reciprocity on lines,
and extend choices to actual representations by tame twists.
The sets are nonempty by Proposition~\ref{et:fixed}.
In their compact product impose the two factor identities,
compatibility for each inclusion, and injectivity on classes
in each degree. Each individual requirement concerns finitely
many coordinates and is closed. Every finite collection is
met by Lemma~\ref{et:diagram}, taking $m$ divisible by the
ramification indices involved and making arbitrary choices
elsewhere. Thus there is a simultaneous choice. It is bijective
by the equality of the finite counts through each integral
bound and the free tame actions.

Apply this construction over every base, and induct on the
degree, beginning with reciprocity. Suppose the smaller
assignments are independent of the system containing the
field and have all the required compatibilities. For a field
$F$ in a system, every answer for $X$ must then lie in
$\mathcal R_F(X)$ for these smaller assignments. Indeed every
finite tame extension of $F$ occurs there, up to $F$-isomorphism,
by transitivity of tameness. Thus the existence hypothesis of
Proposition~\ref{inv:bij} holds simultaneously over all fields,
and Theorem~\ref{rec:bounded} gives its recognition hypothesis.
The proposition proves uniqueness and the remaining
compatibilities in this degree, completing the induction.
In particular transport by any field isomorphism produces
the unique family over the target.
This removes the choice of the original parameter, including
under nonlinear changes of variable. The functional equation
gives the gamma factors.
\end{proof}

\needspace{11\baselineskip}
\part{Primitive tests and the first mixed characteristic comparison}
\section{The last change of degree and its preceding test}
\label{rk:sec}

\begin{definition}[Primitive test]
Let $p\ge11$. For $T$ totally wild
of degree $D>1$ put
\[
       B_T=\min_{d_Z\mid D/p} a_T(Z),
       \qquad a_T(Z)=D S_F(Z,T)/d_Z-A_T ,
\]
where $Z$ is totally wild. Put $B_T=\infty$ on lines. We
call $W$ with $d_W\mid D/p$ and $p\nmid S_F(T,W)$ a
primitive test for $T$. Such a $W$ exists by
Theorem~\ref{cop:all}.
\end{definition}

\begin{lemma}[The least order of a smaller test]\label{rk:cut}
For any primitive test $W$, write $d=d_W$ and $Q=D/d$.
Then
\begin{equation}\label{rk:rec}
 B_T=a_T(W)=S_F(T,W)-Q A_W,\qquad
 A_T=Q^2 A_W+(Q-1)B_T,\qquad B_T/Q<B_W .
\end{equation}
In particular $B_T$ is a positive integer prime to $p$ and
scales by the ramification index on tame extension.
If $v_T$ denotes the largest break of $\End T$, then
\begin{equation}\label{rk:bounds}
       (D-1)B_T\le A_T\le(D^2-1)v_T,\qquad
                        B_T\le(D+1)v_T .
\end{equation}
\end{lemma}
\begin{proof}
Let $u=S_F(T,W)/(Dd)$. A strictly smaller normalized
Swan conductor for $T,Z$ would give $S_F(W,Z)=d d_Z u$
by Lemma~\ref{ram:metric}. This is impossible since
$d_Z/D$ has denominator divisible by $p$ and $S_F(T,W)$
is prime to $p$. Thus $W$ attains the minimum. The two
identities follow from \eqref{wit:adj}. If a preceding
test of $W$ gave a strictly smaller normalized Swan conductor
than $u$, interchanging $T,W$ in the same reasoning gives
a contradiction. Equality is excluded by integrality as
well, since the degree of that test is strictly below $d$.
Thus $a_W(T)=B_T/Q<B_W$. This proof works after every
tame extension because the Swan conductor stays prime to $p$.
For the left inequality in \eqref{rk:bounds} apply induction to
$A_W$ in \eqref{rk:rec}, using $B_W>B_T/Q$ when $d>1$.
For the right inequality integrate the codimensions using
the scalar endomorphisms. The bound on $B_T$ follows.
\end{proof}

\begin{lemma}[The split minimum]
On the split side the minimum is the depth of the last
increase in degree, measured in the final field.
\end{lemma}
\begin{proof}
A smaller degree cannot have followed that change. Among
the possible earlier departures the separation value strictly
increases towards earlier steps by Corollary~\ref{pair:tree}.
One can depart at the specified depth by terminating at the
preceding coefficient, which amounts to choosing zero there.
For the separation value $u$ and the final coefficient bound
$b$ in ground units, the recursion of that corollary gives
$-b/D=u-v/D$ at the last proper change of depth $v$, with
$b$ unchanged thereafter. Hence $D^2u-A_\pi=Dv$ since
$A_\pi=-Db$. This identifies the minimum and the critical
depth used in Theorem~\ref{proj:main}. In particular a
correspondence in all degrees through $D$ preserving pair
conductors identifies these two meanings of $B_T$.
\end{proof}

\subsection{The common scalar}
Let $X$ have degree $m$, let $T$ be a primitive test for
$X$, of degree $D$, and put
\[
 q=m/D,\qquad s=s(X,T),\qquad
 g=a_T(X)=B_X/q<B_T .
\]
This use of $q$ is independent of the residue cardinality
$q_F$. The common normalized restriction to $G_F^{s+}$
may or may not be scalar. We record some consequences in
the scalar case.

\begin{lemma}[Scalar disagreement]\label{rk:scalar}
Suppose the common action on $G_F^{s+}$ is scalar, by
$\lambda$. Then $X\otimes T^\vee$ is totally wild with
only the break $s$, and on $G_F^s$ the two actions are
scalar by distinct characters $\alpha,\beta$, respectively.
For a totally wild $Y$ of degree $b<m$ the following
conditions are equivalent:
\[
       Y|_{G_F^{s+}}=b\lambda,\qquad
       Y|_{G_F^s}=b\beta,\qquad a_T(Y)<g .
\]
They imply $D\mid b$. In this case $X\otimes Y^\vee$
has only the break $s$. Otherwise $Y\otimes X^\vee$
and $Y\otimes T^\vee$ have all breaks greater than $s$
with multiplicities proportional to $m$ and $D$.
\end{lemma}
\begin{proof}
The tensor is trivial on $G_F^{s+}$ and has no invariants
at $s$, so $S_F(X,T)=mDs$. Its only break has reduced
denominator $mD$. The argument after Lemma~\ref{ram:metric}
gives total wildness. The last positive grade centralizes
wild inertia modulo the group strictly beyond it. Thus it
acts by scalars on this tensor and hence on each factor
separately. The characters are invariant and distinct.
If $\lambda$ occurs in $Y$ it acts throughout. In that
case, if $\beta$ is absent, the only break of $Y\otimes
T^\vee$ is $s$, so $m\mid b$ by integrality, impossible.
The presence of $\beta$ again makes its action scalar.
Comparing now with $X$ gives $D\mid b$. The converse
implications and the inequality follow from restriction
and Lemma~\ref{ram:metric}. In the remaining case neither
tensor has invariants under $G_F^{s+}$ and the two
normalized restrictions beyond $s$ agree. This gives
the last assertion.
\end{proof}

\begin{corollary}[Successive primitive tests]
In the scalar case the successive disagreements strictly
increase down to the last line. Twisting by the inverse of that
line gives every nonlinear member the same slope. Its reduced
denominator is the degree immediately preceding the line.
\end{corollary}
\begin{proof}
If $D>1$, choose a primitive test $W$ for $T$, of degree
$d$, and put $x=s(T,W)$. Then $x>s$, by
Lemma~\ref{rk:scalar}, since $d<D$. The restriction of
$T$ being scalar there, so is the common action beyond
$x$. Thus the lemma applies successively until we reach
a line. In particular
\begin{equation}\label{rk:chain}
 g=D^2s-A_T,\qquad B_T=D^2x-A_T,\qquad
                  B_T-g=D^2(x-s).
\end{equation}
Divide the whole sequence by its final line. All nonlinear
members now have the same slope $t$, the final disagreement
with that line. Indeed the other disagreements are strictly
smaller and the normalized restrictions at $t$ are equal.
The degree of the member next to the line is the reduced
denominator of $t$, by the prime-to-$p$ Swan condition.
In general the Swan conductor of the pair of $X$ with
$W$ is $qS_F(T,W)$, which is divisible by $p$.
\end{proof}

\subsection{Order of the two assertions in mixed characteristic}
Suppose now that the full result is known over all fields
of mixed characteristic in degrees through $m/p$. For
each $X$ of degree $m$ the first assertion to be established
is $\mathcal R_F(X)\ne\varnothing$. When $D=1$ it follows
from Corollary~\ref{sl:witness}. In general it suffices to
give the answer on a tame preparation of degree prime to
$p$, with all subsequent tame tests, by
Corollary~\ref{ssep:prepared}. The opposing degree runs
from one through $m/p$ among the powers of $p$, including
in the tests after preparation. In this assertion we cannot
use equality of factors for two entries of degree $m$.

Once this existence assertion holds simultaneously over the
fields, Proposition~\ref{inv:bij}, Corollary~\ref{inv:L}
and Proposition~\ref{diag:comparison} apply. In particular
the actual entries commute with all tame lifts, and all
that remains is the comparison of different classes in
degree $m$. In the following arguments we distinguish
applications requiring this second stage of the induction.

\section{Duality of the ramification algebras}
\label{rf:sec}

For an irreducible representation $U$ of degree $n>1$
of a finite totally wild quotient $\Gamma$, suppose
$N=\Sw U=ns$ prime to $p$. Such computations apply to
the wild image of a totally wild Weil representation after
a tame preparation as in \S\ref{wit:sec}. All upper
indices and Swan conductors are multiplied by its
ramification index. For a representation $V$, also
projective, put
\[
 E_V(x)=\End_{\Gamma^x}V,\quad e_V(x)=\dim E_V(x),
 \quad \mathcal B_V(x)=\C[V(\Gamma^x)],\qquad
                  J_V(x)=\int_0^x e_V(t)\,dt .
\]
The algebra generated by a projective image is independent
of the choice of representatives. In the identities of
algebras and their dimensions use open intervals away
from the finitely many breaks and their indicated images,
then take one-sided limits. For $0\le x\le s$ put
\[
                   H_U(x)=s-J_U(x)/n .
\]
For a line of any positive slope $s$ put $H_U(x)=s-x$.

\begin{proposition}[Reflection and the commutant]\label{rf:algebra}
The map $H_U$ is a decreasing involution, and
\begin{equation}\label{rf:dual}
                  E_U(x)=\mathcal B_U(H_U(x)).
\end{equation}
If $U=X\otimes T^\vee$ for possibly projective factors
with the same multiplier, of dimensions $m,D$, then
\begin{equation}\label{rf:prod}
 \begin{aligned}
   e_X(x)&=e_U(x)e_T(H_U(x))/D^2,\\
   J_X(x)/m+J_T(H_U(x))/D&=J_T(s)/D.
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
The line case is immediate. Let $v$ be the last projective
break and $c=n(s-v)$. Recall the argument in
Lemma~\ref{wit:tensor}: the least break of a nontrivial
self twist is $c$, the restriction to $\Gamma^c$ is
irreducible, and a nonscalar operator $U(h)$ with
$h\in\Gamma^v$ realizes such a twist. Only the numerical
formula of Theorem~\ref{cop:all} for $U$ and the block of
degree $n/p$ enters this part of that argument. If $n=p$
the block has degree one and adjoint Swan zero, so the
same computation applies without any condition on its Swan
conductor. In particular $0<c\le v$. Since $J_U(s)=ns$,
\[
 H_U(x)=
 \begin{cases}
     s-x/n & (0\le x\le c),\\
     n(s-x)& (v\le x\le s).
 \end{cases}
\]
On these paired intervals the identity of algebras follows
from irreducibility and scalarity.

Use the cyclic extension $K/F$ cut out by the conjugation
character on $U(h)$. Let $P$ be one eigenspace, a block
for the restriction, and put $\Psi=\Psi_{K/F}$. For
$0<y<v$ each element of $E_U(y)$ preserves the blocks
because $h\in\Gamma^y$. Its values on one orbit of blocks
are determined by an element commuting with
$\Gamma^y\cap\Gamma_K$ on one block. There are
$\Psi'(y)$ such orbits. Thus $J_U(x)=J_P(\Psi(x))$ through
$v$. In the middle interval $[c,v]$ both $x$ and $H_U(x)$
are at least $c$, and $\Psi(t)=pt-(p-1)c$ there. Hence
\[
                   H_P(\Psi(x))=\Psi(H_U(x)).
\]
Here $P$ has slope $\Psi(s)$ and Swan conductor
$N-(n/p)(p-1)c$, prime to $p$ unless it is a line.
Induction proves involutivity on this interval. The
groups for $x,H_U(x)$ in its interior lie in $\Gamma_K$
and contain $h$. The algebras they generate therefore
contain the projectors to every block. Both sides of
\eqref{rf:dual} split over the blocks and the assertion
on each is the induction hypothesis. In particular the
limits on opposite sides of a break are paired.

Take unitary representatives. With the normalized
Hilbert--Schmidt inner product, the projection onto
$E_U(x)$ is averaging of conjugations by $\Gamma^x$.
The trace of its compression to $\End X\otimes1$ is
$e_X(x)$. By \eqref{rf:dual}, putting $y=H_U(x)$,
the same projection is
\[
    Z\longmapsto
      \frac{e_U(x)}{|\Gamma^y|}
          \sum_{h\in\Gamma^y}\langle Z,U(h)\rangle U(h).
\]
In fact all constituents of $U$ on the normal subgroup
have equal dimension and equal multiplicity. Orthogonality
of matrix coefficients gives the same eigenvalue on each
simple summand of the generated algebra, and the average
before multiplication by $e_U(x)$ has trace one.
The squared length of the compression of $U(h)$ is
$|\Tr T(h)|^2/D^2$. This proves the first formula in
\eqref{rf:prod}. The second follows by integration, using
$H_U'=-e_U/n$.
\end{proof}

Write $r$ for the unique fixed point of $H_U$. For $x<r$
we have $\mathcal B_U(H_U(x))\subset \mathcal B_U(x)$, so $E_U(x)$ is
commutative. Thus $U|_{\Gamma^x}$ is multiplicity free.
Moreover $e_U(r-)e_U(r+)=n^2$. In \eqref{rf:prod}, if
$m>D$ then $e_X(r+)\ge m/D>1$. Consequently $X$ has
a wild self twist of order $p$ of break at most $r$, by
the isotypic and multiplicity space argument of
Lemma~\ref{wit:tensor}.

\begin{corollary}[Cyclic induction]\label{rf:system}
For any cyclic induction $U=\Ind_{W_K}^{W_F}P$ of index $p$
in the prepared group,
\[
        H_P(\Psi_{K/F}(x))=\Psi_{K/F}(H_U(x))
                                \quad(0\le x\le s).
\]
In particular in any system $U=\Ind_{W_L}^{W_F}\eta$
of lines there,
\begin{equation}\label{rf:half}
      \Psi_{L/F}(x)+\Psi_{L/F}(H_U(x))
                  =2\Psi_{L/F}(r)=\Sw_L\eta .
\end{equation}
\end{corollary}
\begin{proof}
Let $R$ implement the corresponding self twist $\chi$,
$h$ its break and $y=H_U(h)$. Since $U$ is scalar
at $s$, $h<s$. For $x<y$ the operator $R$ lies in
$E_U(H_U(x))=\mathcal B_U(x)$, so every element of $E_U(x)$
preserves the $R$-eigenspaces. The orbit count of the
preceding proof gives $J_P(\Psi(x))=J_U(x)$ through $y$.
As $H_U(x)\ge h$ this gives the assertion there, now
using $\Psi=\Psi_{K/F}$ of break $h$. If $h\le r$,
involutivity completes the proof.

Otherwise take $y<x<r$. The restriction to $\Gamma^x$
is multiplicity free. The operator $R$ permutes its
constituent spaces. If it preserved all it would belong
to $\mathcal B_U(x)$ by the double commutant theorem, whereas
$\chi$ is nontrivial on $\Gamma^{H_U(x)}$. The permutation
commutes with the transitive $\Gamma$-action and $R^p$
is scalar. Thus each orbit has size $p$. The constituents
in an orbit are the distinct twists by powers of $\chi$.
Their restrictions to the kernel in $\Gamma^x$ are
irreducible and identical, with distinct orbits giving
disjoint restrictions, by cyclic Clifford theory. Each
eigenspace of $R$ contains one such copy per orbit. Hence
$e_P(x)=e_U(x)/p$, with $\Psi(x)=x$, and
\[
        J_P(x)=J_U(y)+(J_U(x)-J_U(y))/p,\qquad
                         J_U(y)=n(s-h).
\]
Substitution gives the desired formula through $r$ and
involutivity gives the rest. Refine a line stabilizer by
subgroups of index $p$ and compose. At each step a block
of degree greater than one has prime-to-$p$ Swan conductor
as in the proposition. The line formula then gives
\eqref{rf:half}.
\end{proof}

\section{The preceding tests after cyclic restriction}
\label{path:sec}

We work with the scalar case of Lemma~\ref{rk:scalar},
with $m=qD$, $D>1$, and $W$ a primitive test for $T$
of degree $d$. Continue to use $s,x,g$ as in
\eqref{rk:chain} and put $Q=D/d$, $B=B_T$.
Take a cyclic induction
\[
           X=\Ind_{W_K}^{W_F}P,\qquad [K:F]=p ,
\]
with $K/F$ totally ramified of break $h$, and let
$\epsilon$ generate the characters of the cyclic group.
A tame preparation may have been made before this choice.
Write
\[
 \begin{gathered}
 R=(p-1)h,\qquad s'=ps-R,\qquad x'=px-R,\\
 c=S(T,T\epsilon)-A_T,\qquad b=S(W,W\epsilon)-A_W,
                 \qquad V=T|_{W_K}.
 \end{gathered}
\]
Here $c,b$ are measured by the pair Swan conductors,
whereas $h$ is a break in the upper numbering.

\begin{proposition}[The first test after restriction]\label{path:step}
We have $h<s$ and $V$ is totally wild. Let $Z$ be a
primitive test for $V$, of degree $r$, let $y=s(V,Z)$,
$x_0=(y+R)/p$ and $l_0=J_T(x_0)$. Then
\begin{equation}\label{path:ranks}
 \begin{aligned}
 J_V(s')&=pg-(p-1)c,& B_V&=p l_0-(p-1)c,\\
 l_0&=B-\max(0,Qb-c),&
 r&=\begin{cases}
         D/p& (Qb>c),\\
         d/p& (Qb<c).
       \end{cases}
 \end{aligned}
\end{equation}
Equality $Qb=c$ is impossible. Moreover $0<c<g<l_0\le B$
and $c$ is an integer prime to $p$. In the first case
$W|_{W_K}$ is totally wild and has scalar disagreement
with $Z$ at $x'$, with prime-to-$p$ pair Swan unless
both are lines. In the second case $\Ind_{W_K}^{W_F}Z$
may be used in place of $W$.
\end{proposition}

\begin{proof}
As $X$ acts by scalars at $s$, its self twist $\epsilon$
is trivial there. The tensor $P\otimes V^\vee$ has only
the break $s'$ by the subgroup rule and the two different
scalar characters. Its Swan conductor
$(m/p)Ds'=mDs-(m/p)DR$ is prime to $p$. The full
denominator therefore gives wild irreducibility, hence
also that of both factors. In particular $c>0$, since
a wild self twist of $T$ by $\epsilon$ would split the
restriction. By the ultrametric and the self twist of
$X$, $c\le g$, with strict inequality by the denominator
of $g$.

We have $y>s'$. Otherwise $Z$ agrees with the common
scalar beyond $s'$ and one of the pairs with $P,V$ must
have only the break $s'$. This is impossible since $r<D$
and $m/p\ge D$. Also $y\le x'$ because the wild constituents
of the restriction of $W$ continue the common scalar
beyond $x'$ in smaller degree. Here one may extend a
wild constituent over a tame extension and use the
scaling of the minimum in Lemma~\ref{rk:cut}.
Consequently $V,Z$ have scalar disagreement at $y$.
For $Y_0=\Ind_{W_K}^{W_F}Z$ the pair with $T$ has only
the break $x_0$ by the subgroup rule: beyond $y$ all
conjugates have the scalar from $T$, and at $y$ none
has its scalar. Its Swan conductor $Dry+DrR$ is prime
to $p$, proving wild irreducibility of the tensor and
of $Y_0$. If $x_0<x$ then $pr=D$ by minimality of $x$,
since $pr\le D$. If $x_0=x$, equality of the reduced
denominators $Dpr$ and $Dd$ gives $pr=d$.

The formula $A_V=pA_T-D^2R+(p-1)c$ from
Lemma~\ref{ram:blocks} gives the first line of
\eqref{path:ranks} by scalarity. As
$l_0=(D/(pr))S(T,Y_0)-A_T$ is integral and $B_V$
is prime to $p$, so is $c$. Also $s<x_0\le x$ gives
$g<l_0\le B$.

Suppose $x_0<x$. The disagreement of $Y_0,W$ is the
same scalar disagreement at $x$ as for $T,W$. On the
inducing block this gives a single break $x'$ and
\[
                rd x'=Dd x-rdR .
\]
Unless $r=d=1$ this is prime to $p$, so $W|_{W_K}$ is
totally wild, as it also is for a line. The two
normalized endpoints are equal by \eqref{rf:prod},
including for equal degrees. Write $W'=W|_{W_K}$.
By \eqref{wit:adj} at $y$, scalarity on $(y,x')$ and
induction of the endomorphisms of $W'$ we obtain
\[
 \begin{aligned}
 J_Z(x')&=B_V/p+(B-l_0)/p,\\
 J_Z(x')&=(r/d)J_{W'}(x')=B-(p-1)(r/d)b .
 \end{aligned}
\]
In the first equality $r^2(x'-y)=(B-l_0)/p$. Substitution
gives $l_0=B-Qb+c<B$.

Suppose $x_0=x$. The two entries $Y_0,W$ agree even at $x$,
since otherwise $d^2x$ would be integral, impossible by
the reduced denominator $Dd$. If $W'$ is reducible on
wild inertia, Clifford theory gives $b=0$. Otherwise
$W',Z$ agree at $y$ and above, and
\begin{equation}\label{path:strict}
                       J_{W'}(y)/d>J_Z(y)/r .
\end{equation}
Indeed on the bounded tree in the proof of
Theorem~\ref{wit:tree} divide the common height by the
degree bound. At an index where the least continuing
degree is $k$, the derivative along the path to $W'$
is $e_L/k$ for a least continuation $L$. The derivative
of $J_{W'}/d$ is $d/k$ times this derivative, by equality
of normalized restrictions. The two functions start at
zero and the inequality of derivatives is strict immediately
below $y$, where $k\le r<d$. At $y$ the least degree is
$r$, since any smaller continuation of $V$ beyond $y$
would either improve the minimum or contradict the
denominator of $y$ by comparison with one of the two
different scalars of $V,Z$. Thus the common normalized
height there is $J_Z(y)/r$, proving \eqref{path:strict}.
By endomorphism induction the difference in
\eqref{path:strict} is $(p-1)(c/D-b/d)$, proving $Qb<c$.
\end{proof}

\subsection{Iteration along the tests}

\begin{corollary}[Iteration along the preceding tests]
After restriction to $W_K$ the successive primitive tests
are obtained by advancing either one or two places at a time
in the original sequence. At every index reached, the restricted
representation is totally wild. The new scalar pairs have Swan
conductor prime to $p$ unless both entries are lines.
\end{corollary}
\begin{proof}
At each stage let $Z$ denote the primitive test of the restricted
representation, as in Proposition~\ref{path:step}. Denote the successive tests, starting
at $T$, by $T_0=T,T_1=W,\ldots,T_k$ with $T_k$ a line.
Use $D_i$ for their degrees, $x_i$ for the disagreement
of $T_i,T_{i+1}$, $x_{-1}=s$, and put
\[
 x_i'=px_i-R,\qquad
 d_i=\frac{S(T_i,T_i\epsilon)-A_{T_i}}{D_i},
       \qquad V_i=T_i|_{W_K}.
\]
Thus $d_k=h$. Start at $i=0$. At each index reached the
representation $V_i$ is totally wild. For $i<k$ the
following rules give its next smaller test.
\begin{enumerate}
\item If $d_{i+1}>d_i$, the degree of $Z$ is $D_i/p$
and the disagreement with $V_i$ is
\[
              x_i'-\frac p{D_i}(d_{i+1}-d_i)
                         \quad\text{in }(x_{i-1}',x_i').
\]
The pair $Z,V_{i+1}$ has scalar disagreement at $x_i'$.
Continue at $i+1$.
\item If $d_{i+1}<d_i$, then $i+1<k$, the degree of $Z$
is $D_{i+1}/p$ and the disagreement is $x_i'$. The pair
$Z,V_{i+2}$ has scalar disagreement at $x_{i+1}'$. Also
\begin{equation}\label{path:skip}
       d_{i+2}=d_i+D_{i+1}(x_{i+1}-x_i)>d_i .
\end{equation}
Continue at $i+2$.
\end{enumerate}
The alternative is strict. Each new pair just described
has Swan conductor prime to $p$ unless both entries are
lines. For equal degrees greater than one, continue using
either member to find the next strictly smaller test.

The proof of Proposition~\ref{path:step} uses for
the rank calculation only an incoming scalar pair at
$x_{i-1}'$ with second member $V_i$ and first degree at
least $D_i$, with prime-to-$p$ Swan. This suffices to
exclude every smaller continuation at or below $x_{i-1}'$.
If the degrees are equal, every smaller test first differs
strictly beyond this break for both members and has exactly
the same comparison of restrictions with each there.
The rank calculation and the formula for $l_0$ give the
first rule.

In the second case $\Ind_{W_K}^{W_F}Z$ has degree $D_{i+1}$
and agrees with $T_{i+1}$ at $x_i$ and above. Thus it has
the same scalar disagreement with $T_{i+2}$ as $T_{i+1}$.
Restriction to the inducing block proves the assertion
about $Z,V_{i+2}$ as in the first case of the proposition.
To check \eqref{path:skip} put $u_j=J_{T_j}(x_j)/D_j$
and $r=D_{i+1}/p$. Scalarity and \eqref{wit:adj} give
$u_{i+1}-u_i=D_{i+1}(x_{i+1}-x_i)$. At the two endpoints
we have
\[
  J_Z(x_i')/r=pu_i-(p-1)d_i,\qquad
  J_Z(x_{i+1}')/r=pu_{i+1}-(p-1)d_{i+2},
\]
by endomorphism induction and \eqref{rf:prod}. Subtract.
The left difference is $r(x_{i+1}'-x_i')=u_{i+1}-u_i$,
proving the formula.
\end{proof}

\section{The normalized commutant dimensions along a scalar sequence}
\label{pf:sec}

Use the increasing order of degrees in \S\ref{ram:orders}.
Start with $T_{-1}=1$ and write $T_0,\ldots,T_n$ for the
successive nonlinear tests, $T_{n+1}=X$. At each consecutive
pair assume scalar disagreement and prime-to-$p$ Swan
conductor, as obtained in \S\ref{rk:sec}. Put $D_i=\dim T_i$,
$s_i=s(T_i,T_{i+1})$, $s_{-1}=t$. Thus $t>s_0>\cdots>s_n$.
Put
\[
 \begin{aligned}
       F_i(x)&=J_{T_i}(x)/D_i,& f_i(x)&=F_i'(x),\\
       L_i&=F_i(s_i)=tH_i,&
       \delta_i&=L_{i-1}-L_i=D_i(s_{i-1}-s_i),\\
       U_i&=T_i\otimes T_{i-1}^\vee,&
       \iota_i&=H_{U_i},\qquad z_i=\iota_i(s_i).
 \end{aligned}
\]
Use $F_{-1}(x)=x$, $L_{-1}=t$, and take $0\le i\le n$
when using $z_i$. The functions $F_i$ are continuous,
increasing, convex and piecewise linear with slopes integral
powers of $p$, possibly with negative exponent, by Clifford
theory on a finite wild preparation. Write $K_i$ for the
least break of a nontrivial wild self twist of $T_i$ and
$v_i$ for its last projective break. In mixed characteristic
put $E=v_F(p)$ and $\beta=1-1/p$. Compute the breaks in
the original units, allowing tame preparation. A self twist
of least break may be taken of order $p$, so $K_i\le E/\beta$
by the power map on principal units after preparation.

\begin{lemma}[The initial interval]
For $0\le i\le n$ the following identities hold.
\begin{equation}\label{pf:dual}
 F_i(x)+F_{i-1}(\iota_i(x))=L_{i-1},\qquad
 F_{i-1}(z_i)=\delta_i,\qquad F_i(z_i)=z_i/D_i .
\end{equation}
Moreover
\begin{equation}\label{pf:initial}
           z_i<\iota_i(v_i)\le K_i\le v_i<s_i .
\end{equation}
\end{lemma}
\begin{proof}
The first two identities follow from \eqref{rf:prod} and
\eqref{ram:chain}. For the last one it suffices to check
\eqref{pf:initial}. At $x<\iota_i(v_i)$ the algebra of $U_i$ at
$\iota_i(x)$ acts only on the second factor. Its equality
with the commutant at $x$ forces $E_{T_i}(x)$ to be
scalar. The first jump of the latter is $K_i$ by the
isotypic argument of Lemma~\ref{wit:tensor}. This proves
\eqref{pf:initial} by scalarity of $T_i$ at $s_i$.
\end{proof}

\subsection{A recurrence from a variable cyclic extension}

\begin{proposition}[Recurrence of the commutant dimensions]\label{pf:rec}
For $j\ge1$, $0<x\le\min(s_{j-1},E/\beta)$ one has
\[
 F_j(x)>F_{j-1}(x)\quad\Longrightarrow\quad
 F_j(x)=F_{j-2}(x)-\delta_{j-1}.
\]
In particular
\begin{equation}\label{pf:bound}
  F_j(x)\le\max\{F_{j-1}(x),F_{j-2}(x)-\delta_{j-1}\}.
\end{equation}
\end{proposition}
\begin{proof}
Work first at a dense set of cyclic degree $p$ breaks $x$
off the adjoint breaks of the entries, strictly below both
endpoints, using Lemma~\ref{ram:selection}. In each
calculation scale to integral field units. Write
$T=T_j$, $P=T_{j-1}$, $D=D_j$, $b=D_{j-1}$, $s=s_{j-1}$,
and denote the extension by $K/F$ with character $\epsilon$.
For $u>x$ put $u'=pu-(p-1)x$. For each entry $C$ in use,
the twist distance is $J_C(x)$. Indeed an invariant at
$x$ for $\End C$ twisted by $\epsilon$ would be fixed just
after $x$ but not at $x$ in $\End C$. This would make $x$
an adjoint break. Above $x$ twisting has no effect. Thus
every restriction $C'=C|_{W_K}$ remains totally wild and
\begin{equation}\label{pf:restriction}
       J_{C'}(u')=pJ_C(u)-(p-1)J_C(x)
\end{equation}
by endomorphism induction and the subgroup rule.

Take a primitive test $Z$ for $T'$ with disagreement $y$.
We have $y\le s'$ by using $P'$. If $y<s'$, induction
of $Z$ has the same scalar as $T$ at $s$ and above.
Every wild constituent therefore has dimension divisible
by $D$ by comparison with $P$ at $s$, so $\dim Z=D/p$.
The disagreement of $Z,P'$ at $s'$ gives Swan conductor
$Db s-(D/p)b(p-1)x$ prime to $p$. By \eqref{rf:prod}
the normalized heights of $Z,P'$ at $s'$ coincide. That
of $T'$ is strictly greater. At $y$ it coincides with
that of $Z$ by \eqref{wit:adj}, and on $(y,s')$ the
normalized characters agree so the slope of the height
of $T'$ is $p$ times that of $Z$. By \eqref{pf:restriction}
this gives $F_j(x)<F_{j-1}(x)$.

Thus under the strict premise $y=s'$. The denominator of
$s'$ is $Db/p$, so $\dim Z=b/p$. Its induction agrees
with $P$ above $s$ and consequently has the same scalar
disagreement with $T_{j-2}$ as $P$ has at $s_{j-2}$.
As in \eqref{path:skip}, the two normalized heights of
$Z$ at $s'$ and $s_{j-2}'$ are
\[
  pL_{j-1}-(p-1)F_j(x),\qquad pL_{j-2}-(p-1)F_{j-2}(x).
\]
Their difference is $\delta_{j-1}$ by scalarity. This
proves the asserted identity. Continuity on the strict
locus proves the result also at the excluded indices.
\end{proof}

\subsection{Propagation along earlier indices}

\begin{corollary}[Propagation of the initial bound]
For $j\ge i$ one has
\[
 F_j(x)\le x/D_i\qquad
                 (0\le x\le\min(z_i,s_{j-1})).
\]
\end{corollary}
\begin{proof}
We have $F_i(x)=x/D_i$ there and $F_{i-1}(x)\le\delta_i$,
so one may iterate \eqref{pf:bound}, using $z_i<E/\beta$.
\end{proof}

Call an index $i$ saturated if $f_{i-1}(z_i-)=1$.

\begin{lemma}[Saturation]
At a saturated index,
$L_i=z_i/D_i+s_i-z_i$. At every other index
$f_{i-1}(z_i-)\le1/p$.
\end{lemma}
\begin{proof}
Index zero is saturated. For $x$ just below $z_i$ the algebra
of $U_i$ at $\iota_i(x)$ acts only on the second factor.
Hence \eqref{rf:dual} gives
$E_{T_{i-1}}(z_i-)=\mathcal B_{T_{i-1}}(s_i+)$, with
the natural identification for the dual. Since $z_i<s_i$
this algebra is commutative. Its dimension is at most
$D_{i-1}$, with equality precisely when it is a full
diagonal algebra. In that case the two bounding groups
and all groups in between act by distinct lines, and
$f_{i-1}=1$ on this interval. In particular
\begin{equation}\label{pf:sat}
                     L_i=z_i/D_i+s_i-z_i
\end{equation}
by \eqref{pf:dual} and involutivity. Otherwise
$f_{i-1}\le1/p$ through the left limit at $z_i$.
\end{proof}

\subsection{A common algebra of intertwiners}
Let $X_1,X_2$ of degree $m=qD$ have scalar primitive
disagreement at $s$ with the same $T$ of degree $D<m$.
Write $g=J_T(s)$ and
\[
           \lambda=(m^2s-S(X_1,X_2))/q .
\]

\begin{lemma}[Transfer of a wild self twist]
We have $0\le\lambda\le g$. A wild self twist $\chi$ of $X_1$
is a wild self twist of $X_2$ whenever
\begin{equation}\label{pf:inter}
                   S(T,T\chi)-A_T<\lambda .
\end{equation}
Here the conductor for wild characters is the integral on wild
inertia.
\end{lemma}
\begin{proof}
The adjoint Swans of the two entries are equal to
$m^2s-qg$ by \eqref{wit:adj}. Thus $0\le\lambda\le g$.
For $0<\lambda<g$ put $u=J_T^{-1}(\lambda)$ and
$a=s(X_1,X_2)$. Then $J_{X_i}(a)=q(g-\lambda)$, so
$H_{X_i\otimes T^\vee}(a)=u$ by \eqref{rf:prod}.
Choose an isomorphism $I$ of the restrictions of
$X_i$ to $G_F^{a+}$. Conjugation by $I\otimes1$ identifies
\begin{equation}\label{pf:algebra}
 E_{X_i\otimes T^\vee}(u)=
               \mathcal B_{X_i\otimes T^\vee}(a+)
\end{equation}
for the two values of $i$, using the left limit at $u$.
The identification is independent of $I$ and equivariant
for conjugation by $W_F$, since it takes each generating
matrix to the matrix for the same group element. For
$\lambda=g$ use a wild identification.

Suppose \eqref{pf:inter} holds. There is a nonzero operator $M$ on $T^\vee$
transforming by $\chi^{-1}$ under $G_F^u$, by the last
disagreement formula. If $R$ realizes the self twist under
conjugation on $X_1$, then $R\otimes M$ belongs to
\eqref{pf:algebra}. Equivariance sends it to
$IRI^{-1}\otimes M$, and comparison under conjugation
by each wild element gives the required self twist.
This argument includes a line as reference.
\end{proof}

\subsection{Restriction at a break below the reflected index}
Fix a scalar primitive pair $W,P$ of degrees $d>b$, with
disagreement $x$, and take $v_W<y<x$. For this calculation
write $F_C=J_C/\dim C$ for any entry $C$, and put
\[
       B=F_W(x)=F_P(x),\quad J=F_W(y),\quad
       z=H_{W\otimes P^\vee}(y),\quad L(u)=F_P(u)-u/d .
\]
Thus $F_P(z)=B-J=d(x-y)$, $z<K_W$ by
\eqref{pf:initial}, and $L$ is strictly increasing.

Take a cyclic field $K/F$ of degree $p$ with break
$0<k<z$ and character $\epsilon$. Put $\Psi=\Psi_{K/F}$,
\[
       a=(S(P,P\epsilon)-A_P)/b,\qquad
       \Delta=\max(0,a-k/d)\le L(k).
\]
The inequality holds since $P,P\epsilon$ agree above $k$.
The twist distance on $W$ is $k$ by irreducibility through
$z$. Let $V=W|_{W_K}$, totally wild, let $Z$ be its
primitive test, and put $U=\Ind_{W_K}^{W_F}Z$.

\begin{lemma}[Exclusion of an earlier test]\label{pf:early}
No smaller test of $V$ agrees with its scalar strictly above
$\Psi(y)$. The disagreement of $V,Z$ is $\Psi(x_K)$
where $x_K=x-\Delta/d>y$. The entry $U$ is totally wild of
degree $d$ if $\Delta>0$ and of degree $b$ otherwise. The
pair $W,U$ has scalar disagreement at $x_K$ with prime-to-$p$
Swan. Moreover
\begin{equation}\label{pf:earlyfun}
                  F_U(f)=\max\{f/d,F_P(f)-\Delta\}
                                  \qquad(0\le f\le z).
\end{equation}
\end{lemma}
\begin{proof}
A smaller continuation above $\Psi(y)$ would induce an
entry of dimension at most $d$ agreeing with the scalar of
$W$ above $y$. Its tensor with $P^\vee$ has only the break
$x$, hence the full denominator forces degree $d$ and
wild irreducibility. Its pair with $W$ has normalized
Swan at most $y$, so the deficit $\lambda$ of
\eqref{pf:inter} at $P$ is at least $bd(x-y)=bF_P(z)>ba$.
The induced entry has self twist $\epsilon$. This contradicts
\eqref{pf:inter} since $W$ is irreducible through $z$.

We have obtained the lower bound on the disagreement
needed in the proof of Proposition~\ref{path:step} in
the absence of an incoming representation. That proof now
applies with $W,P$ in place of $T,W$ and with twist
distances $k,ba$. It gives the degree assertions, the
primitive pair and the formula for $x_K$. In particular
$F_U(x_K)=F_W(x_K)=B-\Delta$ by \eqref{rf:prod}.

Take $0<f<z$ with $L(f)>\Delta$, initially a generic cyclic
break off all the indicated adjoint breaks as in the proof of
Proposition~\ref{pf:rec}. Use a new cyclic extension $C/F$
at $f$ and write $\Psi_C=\Psi_{C/F}$. Its corresponding
test $Z_C$ has degree $d/p$ and departs from $W|_{W_C}$
at $\Psi_C(x_C)$ with
\[
                  y<x_C=x-L(f)/d<x_K.
\]
Consequently $Z_C$ is scalar at $\Psi_C(x_K)$ with the
scalar of $W$. Its disagreement with $U|_{W_C}$ there is
primitive since for $r=\dim U$,
\[
       (d/p)r\Psi_C(x_K)=drx_K-(d/p)r(p-1)f
\]
is prime to $p$ in the actual units, using $p\mid r$.
By \eqref{pf:restriction} the normalized height of the
restricted $U$ at this point is
$p(B-\Delta)-(p-1)F_U(f)$. That of $Z_C$ at $\Psi_C(x)$
is $pB-(p-1)F_P(f)$ by the comparison with $P|_{W_C}$
in Proposition~\ref{path:step}. Moving back to $\Psi_C(x_K)$
subtracts exactly $\Delta$ by scalarity. Equating heights
there gives $F_U(f)=F_P(f)-\Delta$.

By continuity this holds down to $f_0$ with $L(f_0)=\Delta$
and up to $z$. If $\Delta>0$ then $r=d$ and $F_U(f_0)=f_0/d$.
Since $F_U'\ge1/d$, equality holds up to $f_0$ as well.
This proves \eqref{pf:earlyfun}.
\end{proof}

\begin{corollary}[A bound on the slope of the profile]\label{pf:orbit}
If $i<h$ then
\begin{equation}\label{pf:der}
        f_{h-1}(u)\le 1/D_i\qquad(0<u<\min(z_i,z_h))
\end{equation}
off the jumps.
\end{corollary}
\begin{proof}
In the lemma one has $J_Z(\Psi(f))\le J_U(f)$.
Through $k$ use Frobenius reciprocity for the group at $f$,
which permutes the blocks transitively and whose intersection
with the cyclic kernel acts on a block. Beyond $k$ the
commutant contains the sum of the $p$ block commutants.
Integration with the two derivatives of $\Psi$ gives the
inequality. Thus
\[
 \begin{aligned}
 F_Z(\Psi(z))&\le pF_U(z)=p(B-J-\Delta)\\
      &=F_V(\Psi(x_K))-F_V(\Psi(y)).
 \end{aligned}
\]
The last equality follows from endomorphism induction since
$k<y<x_K$. By \eqref{rf:prod} this says that the reflected
index for $V,Z$ at $\Psi(y)$ is at least $\Psi(z)$.
The last projective break of $V$ is strictly below $\Psi(y)$.
We can therefore iterate Lemma~\ref{pf:early} along any
tower of cyclic steps of degree $p$ whose breaks are
strictly below the successive images of $z$. At each stage
the restriction of $W$ remains totally wild and no smaller
entry continues its scalar beyond the image of $y$.

Apply this with $W=T_i$, $P=T_{i-1}$ and $y=s_i$.
For $u$ in \eqref{pf:der} the restriction of $T_{h-1}$
to $\Gamma^u$ is multiplicity free. Its commutant embeds
in that of $U_h$, which is commutative at $u$ by
\eqref{rf:dual} and $u<z_h<s_h$. Work in a finite
totally wild preparation and take the stabilizer of a
constituent. Since the constituent occurs once, its
space carries an actual representation of this stabilizer,
irreducible already on $\Gamma^u$. Refine the inclusion
of the stabilizer in the wild group into normal steps of
index $p$. Each has break strictly below the current image
of $u$, since the stabilizer contains $\Gamma^u$. The
constituent space carries the scalar of $T_i$ beyond the
transported $s_i$. Hence its dimension is at least $D_i$
by the preceding iteration. The number of constituents
is thus at most $D_{h-1}/D_i$, which proves the bound.
\end{proof}

\begin{lemma}[Loss after a saturated index]\label{pf:loss}
If $i$ is saturated and $i+1,\ldots,l$ are nonsaturated,
then
\[
  L_i-L_l\le \frac{s_i-z_i}{p}
                +\sum_{j=i}^{l-1}\frac{z_j}{D_j}
       \le \frac{L_i}p+\frac{\beta z_i}{D_i}
                       +\frac{t}{(p-1)D_i}.
\]
In particular if $D_iL_i>4.4t$ the entire loss is less
than $0.321L_i$.
\end{lemma}
\begin{proof}
At $u>0$ list in increasing order the indices from $i$
to $l$ for which $u<z_j$. In computing
\[
              \sum_{h=i+1}^l\delta_h
                   =\sum_{h=i+1}^l\int_0^{z_h} f_{h-1}(u)\,du ,
\]
each listed $h$ after the first contributes at most $1/D_j$
where $j$ immediately precedes it in the list, by
Corollary~\ref{pf:orbit}. The first costs zero when it is
$i$ and otherwise at most $1/p$ by nonsaturation. This
last cost occurs only on $[z_i,s_i)$, since $z_h<s_h<s_i$
for $h>i$. Integrating gives the first inequality. Use
\eqref{pf:sat} and $D_j\ge p^{j-i}D_i$ for the second.
Finally
\[
      \frac1p+\frac{1-1/p+1/(p-1)}{4.4}
          \le\frac1{11}+\frac{1+1/110}{4.4}<0.321 .
\]
\end{proof}

\subsection{The first jump after a saturated index}

\begin{proposition}[Two successive saturated indices]\label{pf:single}
Suppose $i$ is saturated and $K_i<z_{i+1}$. Then
\begin{equation}\label{pf:profile}
 f_i(x)=
 \begin{cases}
  1/D_i&0<x<K_i,\\
  1&K_i<x<v_i,\\
  D_i&v_i<x,
 \end{cases}
 \qquad s_i-v_i=K_i/(D_iD_{i+1}).
\end{equation}
In particular $i+1$ is saturated.
\end{proposition}
\begin{proof}
Put $k=K_i$, $y=\iota_{i+1}(k)$. Since
$k<z_{i+1}<\iota_{i+1}(v_{i+1})$, the action of
$T_{i+1}$ at $y$ and just before it is scalar. Hence
\eqref{rf:dual} gives
\[
 E_{T_i}(k+)=\mathcal B_{T_i}(y),\qquad
 E_{T_i}(k)=\mathcal B_{T_i}(y+).
\]
We claim $\iota_i(k)=y$. If $\iota_i(k)>y$ then
$E_{T_i}(k+)\subseteq\mathcal B_{T_i}(\iota_i(k))
 \subseteq\mathcal B_{T_i}(y+)$
by applying \eqref{rf:dual} to $U_i$ and projecting to
the first factor. This contradicts the jump. If
$\iota_i(k)<y$, the actions of $\Gamma^k$ and $\Gamma^y$
commute on $U_i$. They commute on $T_{i-1}$ too since
$k>z_i$ and $y>k$ and the preceding algebra is diagonal
there by saturation. Hence they commute on $T_i$, again
contrary to the jump. This proves the claim.

Write $\varphi=\iota_i\circ\iota_{i+1}$. It increases
from $k$ to $s_{i-1}$ on $[k,s_i]$. While $\varphi(x)\le s_i$
one has
\[
             \varphi'(x)=f_{i+1}(x),\qquad
             f_i(\varphi(x))\ge f_i(x).
\]
For the first differentiate
$F_{i-1}(\varphi(x))=\delta_i+F_{i+1}(x)$ using saturation.
For the second, on the interval $[z_i,s_i]$ preserved
by $\iota_i$, \eqref{pf:dual} and saturation give
$f_i(u)f_i(\iota_i(u))=1$ by differentiation twice.
Also $f_i(x)f_i(\iota_{i+1}(x))\le1$ by
\eqref{rf:prod}, since the tensor product of the separate
commutants is contained in the commutant on $U_{i+1}$.
These statements use one-sided limits at jumps.

Through the fixed point $r$ of $\iota_{i+1}$ the derivative
$f_{i+1}$ is at most one, since the commutant on $U_{i+1}$
is commutative before $r$. It is strictly smaller initially
since $K_{i+1}>z_{i+1}>k$. Hence $\varphi(x)<x$ through
$r$ for $x>k$, and the interval of validity cannot end
earlier. A further jump of $f_i$ strictly before $r$
would now contradict $f_i(\varphi(x))\ge f_i(x)$ just
after that jump. Since $\iota_i(r)=\varphi(r)<r$ and
$\iota_i(k)>k$, the fixed point of $\iota_i$ is in the
interior of the constant interval. Reflection by $\iota_i$
shows that this constant is one and the next jump is to
$D_i$ at $\iota_i(k)=v_i$. In particular $f_i(z_{i+1}-)=1$.
Finally the equality $v_i=\iota_{i+1}(k)$ gives
$s_i-v_i=F_i(k)/D_{i+1}$ by scalarity of $T_{i+1}$ on
the opposite interval, proving \eqref{pf:profile}.
\end{proof}

\begin{corollary}[A bound for the terminal height]\label{pf:height}
For $p\ge11$, if $D_jL_j>4.4t$ at all $j<h$ and
$2L_h<L_{h-1}$, then $h$ is saturated. Moreover put
$M(a)=\max(4.4,1.2a)$. Suppose $D_h=p^{r-1}$ and
\[
 D_hL_h\le 2(1+1/p)M(r)t,\qquad
 D_iL_i>M(a)t\quad(D_i=p^a,\ i<h\text{ saturated}).
\]
Then $h$ is saturated.
\end{corollary}
\begin{proof}
Otherwise let $i<h$ be the last saturated index. In the
first assertion $L_h>0.679L_i\ge0.679L_{h-1}$ by
Lemma~\ref{pf:loss}. For the second put $j=r-1-a\ge1$.
Then
\[
 D_hL_h>0.679 p^j M(a)t>2(1+1/p)M(a+1+j)t .
\]
The last inequality follows at $j=1$ from
$M(a+2)\le M(a)+2.4$, and persists since the left bound
is multiplied by $p$ and the right one by less than two.
\end{proof}

\section{Pairs of degree equal to the residue characteristic}
\label{pr:sec}

Let $p\ge11$. We work in mixed characteristic. We first
give the assignment in degree $p$, including its actual lifts.
For two entries at the same fractional slope we use
cyclic fields on a common tame extension. We choose the
coefficients in the arithmetic inducing fields themselves,
using a longer logarithm than is needed for character twists.

\begin{proposition}[Smaller tests in degree $p$]\label{pr:row}
In degree $p$ the sets of \S\ref{inv:sec} are singletons.
The resulting maps are bijective and have all the
compatibilities of Proposition~\ref{inv:bij}. They preserve
Euler factors, the factors with a character, and the factors
of pairs on one wild class.
\end{proposition}
\begin{proof}
For $X$ take a line $T$ with $\Sw(XT^{-1})$ prime to $p$ by
Theorem~\ref{cop:all}. Apply Theorem~\ref{ld:line} and twist
back as in \eqref{inv:twist}. This supplies all the smaller
tests. Proposition~\ref{inv:bij}, Corollary~\ref{inv:L}
and Proposition~\ref{diag:comparison} apply.
\end{proof}

Take two different wild classes and dualize the second entry
in the pair. By a common twist we may suppose the first has
Swan conductor $m$ prime to $p$. If the second has a different
slope, apply Theorem~\ref{sl:main} to the first and the dual
of the second. Thus it suffices to work with $V,W$ of common
Swan conductor $m$. Write $\pi,\tau$ for their images.

\subsection{Two cyclic presentations}

\begin{definition}[Cyclic data]
Pass to a common tame extension of degree prime to $p$ by
the Sylow construction of \S\ref{line:sec} in a finite joint
quotient, after unramified twists. Keep the letters $F,m$
for the new base and the scaled conductor. Restore the twists
on the inducing characters. Use the minimum presentations
\[
         V=\Ind_{W_E}^{W_F}\eta,\qquad
         W=\Ind_{W_K}^{W_F}\eta'.
\]
Both fields are totally ramified cyclic of degree $p$, since
a subgroup of index $p$ in a finite $p$-group is normal.
Write $w,v$ for the two wild differents and order the entries
so that $w\ge v$. Exchanging the entries is harmless by the
functional equations and equality of the centers. Put
\[
 \begin{gathered}
 b=w/(p-1),\qquad b'=v/(p-1),\qquad
 B=m-w,\qquad c=m-v,\\
 H=2m-pB,\qquad H_K=2m-pc,\qquad
 j_E=\min(\lceil B/2\rceil,B-\lfloor m/p\rfloor).
 \end{gathered}
\]
\end{definition}

Here $b,b'$ are the cyclic breaks. By
Lemma~\ref{line:minimum}, $B\ge2b$, $c\ge2b'$ and
$p v_F(p)\ge w$. In particular $H\le B$ and $H\ne0$.

\begin{lemma}[Choice of coefficients]
The inducing characters admit logarithmic coefficients
$\beta\in E$ and $M\in K$ of valuation $-m$ which give the
split presentations on the same two fields, with the prescribed
scalars at their uniformizers.
\end{lemma}
\begin{proof}
Write $\mathcal L(y)=\sum_{i=1}^{p-1}(-1)^{i+1}y^i/i$.
Choose $\beta\in E$ and $M\in K$ with
\begin{equation}\label{pr:log}
 \begin{aligned}
 \eta(1+y)&=\psi_E(\beta\mathcal L(y))
                         &&(p v_E(y)>B),\\
 \eta'(1+y)&=\psi_K(M\mathcal L(y))
                         &&(p v_K(y)>c).
 \end{aligned}
\end{equation}
Indeed $\mathcal L$ is an additive coordinate on the indicated
unit quotient through depth $B$, respectively $c$, by its
formal identity through degree $p-1$ and its linear term.
Extend the resulting additive character and use trace duality.
The valuations of both coefficients are $-m$ in their fields.
For degree $p$ the index $L_0$ of \eqref{line:depth} is exactly
$j_E$ on $E$ and the analogous index on $K$. Since
$3j_E>B$, \eqref{pr:log} implies \eqref{line:beta} there.
Consequently Theorems~\ref{line:prepared} and \ref{ld:line}
give the actual presentations of $\pi,\tau$ with coefficients
$\beta,M$ and field scalars
\begin{equation}\label{pr:fields}
                  l_E=\eta/\kappa_\beta,\qquad
                  l_K=\eta'/\kappa_M .
\end{equation}
For $H<0$ the first correction is trivial. For $H>0$ the
only index in \eqref{line:kappa} is $p$ and $M_p=N_{pp}=H$.
These assertions hold with $H_K$ on the second side.
The choice \eqref{pr:log} was made before forming either split
presentation. In particular no change of an inducing field or
of a scalar at its uniformizer is necessary.
\end{proof}

Write $f,g$ for the two minimal monics and use the powers
bases with weights $-im$, $0\le i<p$. Denote the least shift
of a matrix by $\nu$, using $p v_F$ throughout on this space.
Put
\begin{equation}\label{pr:contact}
 \begin{gathered}
 R=g-f,\quad G=R(\beta)=g(\beta),\quad C=R(M)=-f(M),\\
 \delta=pm+\nu(G)=pm+\nu(C),\qquad n=m-\delta,\qquad
 P=\Nr_{E/F}G=\Nr_{K/F}C .
 \end{gathered}
\end{equation}
Use $\delta=+\infty$ for $R=0$.

\begin{lemma}[Contact of the last columns]
The two expressions for $\delta$ agree and are nonnegative.
If $w>v$, then $\delta\le v$, with constant initial term
of $R$ when the inequality is strict.
\end{lemma}
\begin{proof}
The equalities of weights
follow from the distinct weights modulo $p$ on both bases.
In particular $\delta\ge0$. As matrices
\begin{equation}\label{pr:column}
 M-\beta=-G\otimes\ell_\beta,\qquad \nu(M-\beta)=-m+\delta,
\end{equation}
where $\ell_\beta$ is the last coefficient functional. Here
$G$ in the tensor denotes its vector. For every reduced
polynomial $Q$ the two multipliers $Q(\beta),Q(M)$ differ
in degree at least $\nu(Q(\beta))+\delta$, by telescoping.

For $w>v$ one has $\delta\le v$. Indeed the intermediate
coefficients of $f$ involving $i$ roots, $1\le i<p$, have
degree at least $-im+w$ by trace ideals and Newton identities,
and similarly for $g$. Since $g'(M)$ has valuation
$v-(p-1)m$ and $p v_F(p)>v$, some intermediate coefficient
attains its bound. This term cannot cancel. The derivative
valuation follows by multiplying the $p-1$ conjugate
differences of $M$, all of valuation $-m+b'$ since $p\nmid m$.
If $\delta<v$ the initial term of $R$ is constant.
\end{proof}

\subsection{Changing the last column in the split pair}

Write $\mathfrak P^i$ for the maps of degree at least $i$
and $U^i=1+\mathfrak P^i$. The strict and weak groups at
$\beta$ are respectively $U_E^1 U^{\lfloor m/2\rfloor+1}$
and $U_E^1 U^{\lceil m/2\rceil}$. For $\delta>m/2$, the two
fields have the same products with either of the displayed
matrix subgroups, also using the full multiplicative fields.
This follows by matching the reduced polynomials and dividing
by their common shift. On the strict matrix subgroup the
characters agree. When $m$ is even the Weyl operators on
$U^{m/2}$ have the same normalization wherever the underlying
actions are identified, since replacing $\beta$ by $M$ in
\eqref{split:op} makes no change in the trace phase there.

\begin{lemma}[A change of last column]\label{pr:successor}
Suppose $0<\delta<m$. Assume the actual strict characters
satisfy on $Y\in K$ of degree at least $n/2$
\begin{equation}\label{pr:relative}
 \theta_M(1+Y)=\theta_\beta(1+Y)
             \psi_F(\tr((M-\beta)(Y-Y^2/2))).
\end{equation}
Then
\begin{equation}\label{pr:split}
 \begin{aligned}
 S&=pm-\delta,\\
 \Delta_F(\pi\times\tau^\vee)
   &=l_E(G)^{-1}l_K(C)\,
       \psi_F(p\tr(\beta-M))\,
                       \mathcal G_{F,0}(P)^{p^2}.
 \end{aligned}
\end{equation}
The same holds at $\delta=0$ without \eqref{pr:relative}.
\end{lemma}
\begin{proof}
At zero the two initial polynomials differ, and
Theorem~\ref{pair:theorem} applies directly. Otherwise take
$M$ as the next step after $\beta$ at depth $n$ in chain
units. The degree multiplier is one and $R$ has exactly
the required weight $-(p-1)m-n$. Equation~\eqref{pr:relative}
is the prescription of Lemma~\ref{split:half}. To check the
restriction above the half, the strict groups there are
generated by the $K$-units above that depth and the strict
matrix subgroup. On the latter the linear correction is
the ordinary difference of the two matrix trace characters.
On the former it follows from \eqref{pr:relative}.
The centered system at the first step uses the final
coefficient $M$ in \eqref{split:op}, exactly as in the
one-step presentation of $M$. The new half contributes
only radical, since the degree is unchanged. Hence the
actual field scalar on $K^\times$ is still $l_K$.
With the first entry continued by identities,
Theorem~\ref{pair:theorem} proves \eqref{pr:split}.
\end{proof}

\begin{lemma}[Comparison on matched units]
For $\delta>0$, the relative character formula
\eqref{pr:relative} holds at positive degrees $i\ge n/2$
where $pi>c$ and the two corrections agree on the matched units.
\end{lemma}
\begin{proof}
For $Y=Q(M)$ of degree $i\ge n/2$ put $Z=Q(\beta)$ with
$\deg Q<p$. Then $\nu(Y-Z)\ge i+\delta>m/2$ and
\[
 \theta_\beta(1+Y)=
     l_E(1+Z)\psi_F(\tr(\beta(Y-Z)(1+Z)^{-1})).
\]
In particular $1+Y$ is in the first strict group. If $pi>c$
and $\kappa_\beta(1+Z)=\kappa_M(1+Y)$, use
\eqref{pr:log} and replace the linear increment of the log
under the trace by $\mathcal L(Y)-\mathcal L(Z)$. Indeed
$Z$ commutes with $\beta$, two insertions have degree at
least $2i+2\delta-m>0$ in the trace, and the truncation error
has degree at least $pi+\delta-m>0$. Thus
\begin{equation}\label{pr:matched}
 \frac{\theta_M(1+Y)}{\theta_\beta(1+Y)}
    =\psi_F(\tr((M-\beta)\mathcal L(Y))).
\end{equation}
The terms of degree at least three on the right are invisible,
giving \eqref{pr:relative}. The same computation applies
whenever $i+\delta>m/2$, $pi>c$ and $pi+\delta>m$,
including $n\le0$.
\end{proof}

\begin{lemma}[Two types at the same coefficient]\label{pr:common}
Suppose two different classes are presented at the same
minimal coefficient $\beta$, with field scalars $l_1,l_2$
such that $\chi=l_1/l_2$ has positive Swan conductor
$l<m/2$ on $E$. Then
\begin{equation}\label{pr:commonvalue}
 S=(p-1)m+l,\qquad
 \Delta_F(\pi\times\tau^\vee,\psi_F)
                =\Delta_E(\chi,\psi_F\circ\ell_\beta).
\end{equation}
\end{lemma}
\begin{proof}
Put $\Psi=\psi_F\circ\ell_\beta$. Take a closed quadratic
coefficient $G$ of $\chi$ for $\Psi$ on degrees at least
$l/2$. It has valuation $-(p-1)m-l$ by the powers basis.
Write $G=R(\beta)$ in reduced degree and set $g=f+R$, with
coefficient $M$ on the same basis. This is a step of
unchanged degree at $l$, so $\delta=m-l>m/2$ and
$K=F[M]$ is a field by \S\ref{split:prescribed}.

The second strict character can be retained at $M$, by the
argument after \eqref{split:detect}. For a $K$-increment $Y$
of degree $i\ge l/2$ take $Z$ as above. The quotient of the
original characters on $1+Y$ is $\chi(1+Z)$, since the
matrix adjustment lies above $m/2$. By \eqref{pr:column}
and the quadratic prescription for $\chi$ this gives
\eqref{pr:relative}, since replacing $Z$ by $Y$ costs
at least $i+\delta-l>0$ in the trace. Thus
Lemma~\ref{pr:successor} applies with the actual second
scalar at $C=R(M)$.

To compute this scalar put $D=CG^{-1}$. Then $\nu(D-1)\ge\delta$.
The action of $D$ on the second type is the scalar
$\psi_F(\tr(\beta(D-1)))$. The normalized
implementers of $C,G$ there agree, since $D$ acts by a
scalar and the centered systems on the common weak quotient
agree by the preceding observation. Consequently
\[
 l_K(C)=l_2(G)\psi_F(\tr(\beta(D-1))).
\]
In expanding $R(M)-R(\beta)$ a second insertion costs
$2\delta-m>0$ after division and trace against $\beta$.
Cyclicity and \eqref{pr:column} therefore give
\[
 \tr(\beta(D-1))
       \equiv-\ell_\beta(\beta R'(\beta))
       =-(p-1)\ell_\beta(G)\pmod{\mathfrak p_F}.
\]
Also $\tr(\beta-M)=\ell_\beta(G)$.
The additive factor in \eqref{pr:split} becomes $\Psi(G)$.

Finally $\Psi(\beta^{p-1}\,\cdot\,)$ has conductor one and
residue character $\bar\psi_F$. The coefficient $G/\beta^{p-1}$
has valuation $-l$ and the same square class as $P$ in $E$,
since $G^p/P$ is principal and $p$ is odd. Its Gaussian is
$\mathcal G_{F,0}(P)^{p^2}$ by the parity of the valuation,
total ramification and $p^2\equiv1\bmod4$. This is exactly
the Tate formula for the indicated additive character.
\end{proof}

\begin{lemma}[A common presentation]
If $\delta>m/2$, both types admit either coefficient.
The quotient of their field scalars agrees on matched
elements and has level strictly between $0$ and $m/2$.
\end{lemma}
\begin{proof}
When $\delta>m/2$ we can always put both entries at $M$,
or both at $\beta$. Indeed the matrix character above the
half and the centered rule at the half agree, and we take
the actual restriction of the type on the new field as in
the preceding proof. The quotient of the two field scalars
has the same values on matched elements in either field.
For the matrix relating them is above the half, and has
the same scalar on both types. Denote the quotient in the
order first over second by $\chi$. Its level $l$ satisfies
$0<l<m/2$, by the common closed half and the assumption of
different classes.
\end{proof}

\subsection{A small difference of the field scalars}

\begin{lemma}[A quotient of small level]\label{pr:small}
In the preceding common presentation at $\beta$, if $l<j_E$
then the pair comparison holds.
\end{lemma}
\begin{proof}
The parameter of the second entry is
$\Ind_{W_E}^{W_F}(\eta/\chi)$. Indeed the same $\beta$ and
$\kappa_\beta$ work in Theorem~\ref{line:prepared}, since
$\chi$ is trivial from $j_E$ onwards. This induction is
irreducible on wild inertia. For a generator $\sigma$ the
quotient of a conjugate of $\eta/\chi$ by itself has
positive level $a=B-b=m-pb$. In fact conjugation on an
increment of degree $i>0$ changes it in degree at least $i+b$,
with nonzero initial scalar for $p\nmid i$ by expansion in a
uniformizer. Apply this at $i=a$ and above. The conjugates
are therefore distinct on wild inertia and permuted
transitively. Identification follows from
Proposition~\ref{pr:row}.

Compare the Mackey decompositions of $V\otimes W^\vee$ and
$\End V$. The character $1$ on the diagonal over $E$ is
replaced by $\chi$. Off the diagonal the characters
$\mu_i=\eta^{\sigma^i}/\eta$ are replaced by $\mu_i\chi$,
$1\le i<p$, where conjugation is chosen to give the
coefficient $c_i=\sigma^i\beta-\beta$ of valuation $-w-a$.
Set $r=a-l$, $t=\min(r,\lceil a/2\rceil)$. We have
$2l<B$ and $pr>a$ by $l<j_E$ and
$B-m/p=(p-1)a/p$. Hence $pt>a$ and $2(t+b)>B$.
For $v_E(y)\ge t$,
\[
              \mu_i(1+y)=\psi_E(c_i\mathcal L(y)).
\]
Indeed $\sigma^{-i}y-y$ has degree at least $t+b$.
Evaluate $\eta$ on the quotient by its linear rule.
Replacing the quotient increment by the difference of
the two logarithms is legitimate since $2(t+b)>B$ and
$pt+b>B$. Choose a single $z$ of valuation at least $-w-l$
with $\chi(1+y)=\psi_E(z\mathcal L(y))$ at these depths,
using $pt>a>l$.

Both characters have level $a$ and the same Gaussian since
$u_i=z/c_i$ has degree at least $r>0$. Their Tate quotient is
\[
 \frac{\Delta_E(\mu_i\chi)}{\Delta_E(\mu_i)}
   =\chi(c_i)^{-1}
       \psi_E\big(-c_i((1+u_i)\mathcal L(u_i)-u_i)\big).
\]
The additive factors multiply to one. The term of degree
$p$ is invisible by $pr>a$. For $2\le j<p$ the sum
$\sum_i c_i^{1-j}$ gains at least $b$ over the individual
bound, since $c_i/c_1\equiv i\bmod\mathfrak p_E^b$ by
telescoping and $v_E(p)\ge b$. The resulting phase argument
has degree at least $-w-a+jr+b>-w$ by $2l<B$.
Thus the product of the quotients is $\chi(f'(\beta))^{-1}$.
The induction constants cancel and
Lemma~\ref{diag:sign} gives $\Delta_F(\End V)=1$. The
central value is therefore
$\chi(f'(\beta))^{-1}\Delta_E(\chi,\psi_E)$, equal to
\eqref{pr:commonvalue} by
$\ell_\beta(y)=\Tr_{E/F}(y/f'(\beta))$.
The Swan conductor is $(p-1)(a+w)+l+w=(p-1)m+l$ by
induction, as required.
\end{proof}

\subsection{The correction at a matched element}

For $H>0$ put $r=r_p$ from \eqref{line:ri} over $E$.
Its degree is $-w$, since a residue norm has nontrivial
additive evaluations. Put $c_E=-(\Nr_{E/F}r)^{-1}\in F$,
of valuation $w$. Substitution of $y/r$ in \eqref{line:ri}
gives
\begin{equation}\label{pr:trace}
 \psi_E(y)=\psi_F(c_E\Nr_{E/F}y)
                   \qquad(v_E(y)>-w-w/p).
\end{equation}
On $E^\times$ the formula for the correction reduces to
\begin{equation}\label{pr:kappa}
 \kappa_\beta(y)=\psi_E(-r^2 T/2),\qquad
 T^p\equiv-\beta^{2-p}P_{p,2}(t(y))
                 \quad\text{through degree }(p-2)m+H=pw .
\end{equation}
Here $t(y)$ is the logarithmic derivative divided by $m$
and the projection selects exponents $2m\bmod p$, as in
\eqref{line:t} and \eqref{line:proj}. All digit computations
in this formula use relative precision $H<w$.

\begin{lemma}[Equality of the corrections on matched elements]\label{pr:matchedkappa}
If $w=v$, $H>0$ and $\delta>w+H/p$, then
$\kappa_\beta(Q(\beta))=\kappa_M(Q(M))$ for every nonzero
polynomial $Q$ of degree less than $p$.
\end{lemma}
\begin{proof}
Take the same exponents in \eqref{line:tau} on both sides.
The two uniformizer matrices agree to relative degree
$\delta$, as do corresponding reduced polynomials. Thus
their digits through relative degree $H$ agree, by subtracting
the same successive powers with lifted residue coefficients.
The two choices of $T$ in \eqref{pr:kappa} may be made with
the same digits starting at degree $\lceil w-H/p\rceil$
through $w$. In particular they agree as matrices modulo
degree $>w$.

Match $r$ with its reduced polynomial on $M$. It gives
the same linear rule \eqref{line:ri} for every matched
argument $z$ of degree $\ge-\lfloor H/p\rfloor$. Indeed
the trace discrepancy has degree at least
$-w-\lfloor H/p\rfloor+\delta>0$ and the norm discrepancy
has ground degree at least
$-\lfloor H/p\rfloor+\lceil\delta/p\rceil>0$ by determinants.
Thus the actual $r_p$ on the other side differs from this
match in degree $>-w+\lfloor H/p\rfloor$ by trace duality.
These errors in $r^2T$ have positive degree. Taking matrix
traces proves the assertion.
\end{proof}

\begin{lemma}[The correction before the last contact]\label{pr:remote}
Suppose $\delta\le v$ and $H_1=H+\delta<w$. Then
$\kappa_M(C)=1$. Also $\kappa_\beta(G)=1$ if $H_1<v$.
For $v\le H_1<w$ one has $w>v$, $H>0$ and
\begin{equation}\label{pr:remoteformula}
         \kappa_\beta(G)=\psi_K\big(-M^2/(2c_E C)\big).
\end{equation}
\end{lemma}
\begin{proof}
For $\delta<v$ both arguments are scalar up to a principal
factor of depth at least $v-\delta$, by the intermediate
coefficient bounds. Since $H_K+\delta<v$, this disposes of
the second correction, also at $\delta=v$ where $H_K<0$.
The same reasoning disposes of the first when $H_1<v$.

In the remaining case use digits in the parameter of
\eqref{line:tau}. The support proof of Lemma~\ref{line:support}
works through any precision $<w$ in degree $p$.
In particular the logarithmic derivative of $\beta$ is
$-m$ and all scalar derivatives vanish at this precision.
Since $H+\delta<w$, division by $G$ after its cancellation
gives through degree $H$
\[
               t(G)=-\beta\sum_j(\beta-M_j)^{-1},
\]
where $M_j$ run over the conjugates and summation precedes
passage to digits. Each $\beta-M_j$ has degree $-m+\delta/p$
in units $p v_F$. Indeed one difference has at most this
degree by \eqref{pr:contact}, and the distances to distinct
conjugates have strictly greater degree since $\delta<pb'$.
Set $C_j=-f(M_j)$. In the displayed expression we may
replace $(\beta-M_j)^{-1}$ by $(\beta-M_j)^{p-1}/C_j$.
To see this, expand $C_j$ in powers of $\beta-M_j$.
The term using all $p$ differences of conjugates from
$\beta$ is zero. The coefficient using $i$ differences,
$1\le i<p$, has degree at least $-im+w$ by translation of
$f$ and $p v_F(p)\ge w$. Thus the relative error is at
least $w-(p-1)\delta/p$. Multiplication by
$\beta/(\beta-M_j)$ leaves degree at least $w-\delta>H$.

In the resulting expansion the terms are
\[
       -\binom{p-1}{i}\beta^{p-i}
                          \Tr_{K/F}((-M)^i/C),\qquad 0\le i<p .
\]
Each has degree at least $-\delta$. No carry occurs through
$H$ because $H+\delta<w\le p v_F(p)$. The projection in
\eqref{pr:kappa} retains only $i=2$, with binomial
coefficient one in the residue field. Consequently
\[
                    T^p\equiv\Tr_{K/F}(M^2/C)
                              \pmod{\mathfrak p_E^{pw+1}} .
\]
Here $v_E(T)\ge w-H/p$. We may replace $T^p$ by its norm
$\Nr_{E/F}T$ at the same precision, since the ratio of the
norm to the $p$-th power has depth at least $w$ for a nonzero
element. This last assertion follows by evaluating the
characteristic polynomial of the element on itself and using
the intermediate trace bounds. Apply \eqref{pr:trace} to
$-r^2T/2$. The norm of $-1/2$ may be replaced by $-1/2$
at this precision, since $H<w\le p v_F(p)$. Using
$c_E(\Nr r)^2=1/c_E$ gives \eqref{pr:remoteformula}.
\end{proof}

\subsection{Reduction to a narrow range of contacts}

We shall compare central values modulo $\mu_{p'}$, the
roots of unity of order prime to $p$, and denote this
equality by $\equiv_*$. This discards the normalized
Gaussians and the induction constants for permutation
representations, which are fourth roots of unity by the
quadratic sum and the functional equation, respectively.
We retain the actual multiplicative characters. If the
arguments of tame variation agree, Theorem~\ref{ret:primary}
turns $\equiv_*$ into equality. In each Tate calculation
the argument is the norm of the stationary coefficient,
taken modulo principal units. Indeed all tame twists
evaluate on this norm with inverse sign. This also applies
to products on an algebra, using the product of the norms.

We call the following range exceptional.
\begin{equation}\label{pr:narrow}
 H>0,\qquad w-v\le H,\qquad
                    w-H\le\delta\le w+H/p .
\end{equation}

\begin{proposition}[Comparison outside the exceptional interval]
On the common tame extension, outside \eqref{pr:narrow},
the arithmetic and split central values, Swan conductors
and arguments of tame variation agree.
\end{proposition}
\begin{proof}
If $H<0$ and $n<B/2$, or if $H>0$, $\delta>w+H/p$
and $n<j_E$, we have $w=v$ and $\delta>m/2$.
On the units of degree $\ge j_E$ the corrections are equal
on matched elements, by triviality or
Lemma~\ref{pr:matchedkappa}. Formula \eqref{pr:matched}
therefore shows that $l<j_E$. Use Lemma~\ref{pr:small}.

In every other case outside \eqref{pr:narrow}, $n>0$ and
\eqref{pr:split} holds. Indeed if $H<0$, either $w>v$ with
$n\ge c$ or $w=v$ with $n\ge B/2$. In both cases
$pn/2>c$ and both corrections are trivial. For $H>0$
and $\delta<w-H$, one has $\delta\le v$ and
$n>B+H\ge 2H$, so the two corrections vanish on units
of degree at least $n/2$ and $n\ge c$. Finally if $H>0$
and $\delta>w+H/p$, then $w=v$ and
$n\ge j_E\ge (1-1/p)B/2$ in the remaining case.
Here $pn/2>B$ and the corrections agree on matched
elements by Lemma~\ref{pr:matchedkappa}. Thus
\eqref{pr:matched} and Lemma~\ref{pr:successor} apply
whenever $\delta>0$, and the zero case is immediate.
In all these cases
\[
                       \kappa_\beta(G)/\kappa_M(C)=1
\]
except possibly when $w>v$ and $v\le H+\delta<w$,
by the two preceding lemmas.

\subsubsection*{At or beyond the distance of conjugates}
Suppose first $\delta\ge pb'$, so $w=v$. In units $p v_F$
the distances of $M$ from the conjugates of $\beta$ all
have valuation $-m+b$ at equality. Above equality there is
a unique closer conjugate and its distance has valuation
$-m+\delta-w$. These assertions follow by summing the
valuations and using the common distance of distinct
conjugates. In the latter case the stabilizer of $M$ fixes
this conjugate, so the fields coincide. At equality translate
the roots of $f$ by $-M$ and divide by a $K$-element of
valuation $-m+b$. The scaled polynomial has separable
reduction with nonzero roots. Hence $E\otimes_F K$ is
unramified over $K$, possibly split, and likewise over $E$.

By Mackey the tensor is induced from the character
\begin{equation}\label{pr:product}
    \zeta=(\eta\circ\Nr_{L/E})(\eta'\circ\Nr_{L/K})^{-1},
                   \qquad L=E\otimes_F K,
\end{equation}
interpreted componentwise. Write $x=\beta-M$ on this algebra.
On each component the level of $\zeta$ is $a=B-b$ or,
on the unique closer component, $n<a$. Its quadratic
coefficient at the closed half of this level is $x$.
Indeed these half indices are $>B/p$ by the preceding
bounds on $n$. The formal log of a norm equals the
trace of the log through degree $p-1$, which suffices
at these depths. Combine the two coefficients and discard
terms of degree at least three. The norm arguments on
$E,K$ are exactly $G,C$ and the trace to $F$ is
$p\tr(\beta-M)$. Thus the Tate formula and
induction give \eqref{pr:split} modulo $\mu_{p'}$, with
the same argument $P$. The Swan conductor is
$(p-1)(a+w)+n+w=pm-\delta$, including equality when $n=a$.

\subsubsection*{Before the distance of conjugates}
Let $\delta<pb'$. All conjugate differences have the same
valuation $-m+\delta/p$ in units $p v_F$. If $L$ is
unramified over the two fields, including the split case,
then $w=v$. Use the preceding log calculation with common
level $B-\delta/p$. Its half is greater than $B/p$ since
$\delta<pb$ and $B\ge2b$. It gives the same result with
Swan conductor $p(B-\delta/p+w)$.

For the rest of this calculation $L/F$ is totally ramified
of degree $p^2$. Put $u_1=w_{L/E}$ and $u_2=w_{L/K}$.
By transitivity the absolute wild different is
$W_*=pw+u_1=pv+u_2$. If $w>v$, then $u_1=v$,
$u_2=pw-(p-1)v$, by summing the conductors of the
$p^2-p$ characters involving the higher break and the
$p-1$ others. In fact in this case $L$ must be totally
ramified, since there is no unramified character of
order $p$ in the product. If $w=v$ the same conductor
sum gives $u_1=u_2=u\le w$. In this case
\begin{equation}\label{pr:different}
                     u/(p-1)\le pb-\delta .
\end{equation}
Indeed a generator over $K$ changes $x$ in relative
degree $pb-\delta$ on $L$, at least its lower break.

Put $T=pB-u_1-\delta=pc-u_2-\delta=-v_L(x)-W_*$.
First suppose $w=v$. For $H<0$ we have $T>2B$ by
$u+\delta\le2w$ by \eqref{pr:different}. For $H>0$,
either $\delta<w-H$ or $\delta>w+H/p$. In the latter
case \eqref{pr:different} gives
$T\ge2B-H+(p-2)(\delta-w)$, which suffices when
$\delta-w>H/(p-2)$.
In all cases take $J=\lceil T/2\rceil$. If $d=B-J\ge0$,
then $r_0=\delta-w>H/p$ and
\[
 2d\le H-(p-2)r_0,\qquad
 d<H/p<r_0,\qquad pd<\min(u,\delta).
\]
Indeed $u\ge(p-2)B-\delta=w-H-r_0$ and
$r_0\le H/(p-2)$, while $w\ge(p-1)H/2$.

For $v_L(y)\ge J$ the two terms
$\psi_E(\beta\Nr_{L/E}y)$ and
$\psi_K(M\Nr_{L/K}y)$ are equal. If $d<0$ both are one.
Otherwise the norms have identical digits through relative
degree $d$ in the matched uniformizers of \eqref{line:tau}.
Each agrees with $y^p$ to relative degree $u$ in $L$ by the
intermediate trace bounds, and the uniformizers agree there
to relative degree $\delta$ by the valuation of $x$.
Distinct digits through $d$ would give a difference at
relative degree at most $pd$. Multiplying the matching
terms by $\beta,M$ gives matrices of degree $\ge-w-d$
which agree to relative degree $\delta>w+d$. Their traces
therefore give the same character, as asserted.

If $w>v$ put $T=pB-v-\delta$, $J=\min(\lceil T/2\rceil,T-c)$.
Here $H_1=H+\delta<w$, $\delta\le v$, whence
\[
 T-c=m-H_1>B,\qquad
 2(T-c)-c=(m-H_1)-H+v-\delta>0 .
\]
Thus $J>B$, $3J>T$, $2J>c$. The last norm in $E$
is invisible. The last norm in $K$ is invisible if
$H_1<v$, since $2c-T=H_1-v$.

For both orders of the differents we now expand the two
norms of $1+y$ at $v_L(y)\ge J$. The intermediate elementary
coefficient of index $i<p$ has lower-field valuation
$\ge\lceil(iJ+u_a)/p\rceil$, using $a=1,2$ for $E,K$.
At $J=\lceil T/2\rceil$ the intermediate increments have
depths at least $(B-\delta/p)/2,(c-\delta/p)/2$,
strictly above $B/p,c/p$. Indeed for equal differents
$\delta<pb$ and $B\ge2b$, and otherwise
$\delta<w-H$, $\delta<w$, so $2\delta<(p-2)B$.
At $J=T-c$ with unequal differents the respective bounds
are $B-(c+\delta)/p$ and $c-(c+\delta)/p$, at least
$B-m/p$ and $c/2$, using $\delta\le v$, $m\le(p+1)B/2$
and in the second inequality $2\delta<(p-2)c$.
Thus \eqref{pr:log} is available. Products of a last norm
with another increment are invisible. In the equal case use
$d<B/p$ when $d\ge0$, and in the unequal case with a visible
last norm use $2J>c$ and the second bound $c/2$.

The intermediate terms of total degree below $p$ give the
trace of $\mathcal L(y)$ by the formal log identity. Terms
of degree at least $p$ involving intermediate coefficients
are invisible since $pJ>T+\delta$. For equal differents
this follows from $pd<u$ when $d\ge0$, and otherwise
from $J>B$. For unequal differents use $3J>T$ and
$(p-3)J>\delta$. Combining the traces before truncation at
degree two, we get
\begin{equation}\label{pr:normlog}
 \zeta(1+y)=\psi_L(x(y-y^2/2))
       \begin{cases}
        \psi_K(-M\Nr_{L/K}y)& w>v,\ H_1\ge v,\\
        1&\text{otherwise}.
       \end{cases}
\end{equation}

\subsubsection*{The translation when one norm survives}
Suppose $v\le H_1<w$, $w>v$. Then
\begin{equation}\label{pr:lifttrace}
      \psi_L(z)=\psi_K(c_E\Nr_{L/K}z)
                    \qquad (v_L(z)\ge-pw-H_1).
\end{equation}
Indeed $\Tr_{L/E}z$ has valuation
$\ge-w+\lceil(v-H_1)/p\rceil$ on $E$. Apply \eqref{pr:trace}.
For generators $\rho,\sigma$ over $K,E$, respectively,
expand
\[
 \Nr_{E/F}(\Tr_{L/E}z)=
       \sum_{\phi:\mathbb F_p\to\mathbb F_p}
           \prod_{i\in\mathbb F_p}\rho^i\sigma^{\phi(i)}z .
\]
The constant graphs give $\Tr_{K/F}\Nr_{L/K}z$. The graphs
of any fixed nonzero affine slope give a trace of a norm
through a degree-$p$ field of wild different $w$, since its
character involves the higher break. After multiplication
by $c_E$ this has valuation $\ge\lceil(w-H_1)/p\rceil>0$.
Each other graph has trivial stabilizer, as translation
invariance by a nonzero element forces an affine function.
Its orbit gives a trace from $L$, with valuation after the
same multiplication at least
\[
            w+\left\lceil
                 \frac{-p(pw+H_1)+pw+v}{p^2}\right\rceil>0 .
\]
This proves \eqref{pr:lifttrace}.

Now $J=T-c$, $c-J=H_1-v<u_2/p$. Choose $z$ in $L$ with
\[
     v_L(z)=-pw-m,\qquad
     c_E\Nr_{L/K}z\equiv-M\pmod{M\mathfrak p_K^{c-J+1}} .
\]
This is possible by taking digits in a uniformizer and
its norm. Through relative degree $c-J$ the norm raises
the digits to the $p$-th powers, by the intermediate bounds
and $v_K(p)\ge u_2/p$. Since $m-J=H_1$, \eqref{pr:lifttrace}
changes the last factor of \eqref{pr:normlog} to $\psi_L(zy)$.
We have $v_L(z/x)=J$ and $2J>c$. The Tate sum in the proof
of Lemma~\ref{line:stationary}, with level $T$, lower bound
$J$ and averaging at $T+1-J$, gives the extra factor
\[
       \psi_L(-z^2/(2x))
         =\psi_K(-M^2/(2c_E C))=\kappa_\beta(G).
\]
Indeed $v_L(z^2/x)=-pw-H_1$, so the same congruence
suffices in \eqref{pr:lifttrace}, including the replacement
of $(-1/2)^p$ by $-1/2$. The final equality is
Lemma~\ref{pr:remote}.

In the cases using the stationary coefficient the arithmetic central value is the
product of $\eta(G)^{-1}\eta'(C)$, the trace phase in
\eqref{pr:split}, and $\kappa_\beta(G)/\kappa_M(C)$,
modulo $\mu_{p'}$. The exponent is $T+W_*=pm-\delta$ in
the totally ramified case. The argument of variation is
$P$ since the translation has positive relative degree.
This proves the full comparison outside \eqref{pr:narrow}
by \eqref{pr:fields} and Theorem~\ref{ret:primary}.
\end{proof}

\subsection{Trace and norm in a common coordinate}

We now work in \eqref{pr:narrow}. Retain $L=E\otimes_F K$,
$x=\beta-M$ and $\zeta$ from \eqref{pr:product}. When $L$ is
totally ramified put $u_1=w_{L/E}$, $u_2=w_{L/K}$,
$W_*=pw+u_1=pv+u_2$ and $T=pB-u_1-\delta$. Write
\[
 \Delta=w-v,\qquad k=w-\delta,\qquad k_2=v-\delta,
   \qquad n=B+k,\qquad S_0=pm-\delta .
\]

\begin{lemma}[Bounds in the exceptional interval]
Throughout \eqref{pr:narrow} the two presentations have a
common coefficient and every conjugate difference has degree
$-m+\delta/p$ in units $p v_F$.
\end{lemma}
\begin{proof}
Thus $w=((p-2)B+H)/2$ and
\begin{equation}\label{pr:size}
  \delta,v\ge w-H\ge4B,\qquad
  B-H/p\le n\le2B,\quad c\le2B,\quad \delta>m/2.
\end{equation}
Also $\delta<pb'$ since $\delta\le v$ for unequal differents
and $H/p<b$ otherwise. The conjugate differences all have
degree $-m+\delta/p$ in units $p v_F$. By
Lemma~\ref{pr:small} we may and do assume that the quotient
$\chi$ in the common presentation has level $l\ge j_E$.
We use it on $K^\times$.
\end{proof}

Write $\mathbf k$ for the residue field of $F$ and
$\Psi^0$ for a nontrivial character of $\mathbb F_p$
composed with the absolute residue trace. Use digit series
with Teichm\"uller coefficients, denoting their reductions
by a tilde. On such series let $\partial_U=U\,d/dU$,
$I(y)=\partial_U y/y$ and let $\operatorname{ct}$ denote
constant term. The operation $[p]$ on a series in $V_0$
raises all coefficients to the $p$-th power and replaces
$V_0$ by $U$, preserving exponents. We shall use arbitrary
lifts of series beyond the indicated precisions.

\begin{lemma}[Compatible uniformizers]
The two coefficients can be written as the same residue lift
times the $(-m)$-th powers of uniformizers agreeing to relative
degree $\delta$ as matrices.
\end{lemma}
\begin{proof}
Take uniformizers $U_1,U_2$ of $E,K$ with
$\beta=[d_0]U_1^{-m}$, $M=[d_0]U_2^{-m}$, and set
$M_0=d_0 U^{-m}$. They may be taken to agree to relative
degree $\delta$ as matrices. Indeed first match a reduced
polynomial for $U_1$, then take the unique principal
$m$-th root adjustment. They also agree to relative degree
$\delta$ in $L$ when it is totally ramified, by the same
argument using $v_L(x)=-S_0$. The two norm uniformizers on
$F$ agree to degree $\lceil\delta/p\rceil$ relatively,
by determinants. Use $t=\Nr_{E/F}U_1$.
\end{proof}

Represent an additive character of conductor ideal
$\mathfrak p^{1-a}$ in uniformizer $z$ by the series
$D(Z)=Z^a\sum_{i\ge0}D_i Z^i$ determined by
\[
          \psi([u]z^{-a-i})=\Psi^0(D_i u)
                \quad(0\le i<v_z(p)).
\]
Here $v_z$ is normalized by $z$. These equations follow
from residue duality since carries gain $v_z(p)$, and
$D_0\ne0$. Evaluation on digits through this range is
$\Psi^0\operatorname{ct}(D\widetilde y)$.
Denote the series for $\psi_F,\psi_E,\psi_K$ in
$t,U_1,U_2$ by $W_{\psi},D_1,D_2$. Set
\[
 W_0=W_{\psi}(U^p),\quad D_0=W_0M_0^{1-p},\quad D_-=D_1-D_2,
                 \quad A=D_0\widetilde C .
\]
The orders of $D_1,D_2$ are $w,v$ and $A$ has pole $n$.

\begin{lemma}[Comparison of the two density series]\label{pr:digits}
Through relative degree $2B$ we have
\[
 D_1=D_0\widetilde{f'(\beta)},\qquad
 D_2=D_0\widetilde{g'(M)}.
\]
The series of the last-coordinate character
$\psi_F\circ\ell_M$ is $D_0$ to this precision.
Modulo positive powers of $U$,
\begin{equation}\label{pr:derivative}
              D_0\,\partial_U\widetilde C=m M_0D_- .
\end{equation}
For matched $y_1,y_2$ given by a nonzero reduced polynomial
with common relative digits $s$ through degree $2B$,
\begin{equation}\label{pr:pairedcorr}
 \frac{\kappa_\beta(y_1)}{\kappa_M(y_2)}
  =\Psi^0\operatorname{ct}\big((Q/(2m))I(s)\big),\qquad
 Q=-\frac{M_0^{2-p} W_0^2 D_-^p}{(D_1D_2)^p}.
\end{equation}
\end{lemma}
\begin{proof}
For $z=\sum_{i<p}a_i\beta^i$ of degree at least $-2B$,
$\ell_\beta(\beta^{p-1}z)\equiv a_0\bmod\mathfrak p_F$.
Indeed for $i>0$ the first constant-coefficient reduction
has zero last coordinate, and all intermediate terms gain
at least $w$. Moreover the digits of $z$ in powers divisible
by $p$ through degree zero come only from $a_0$, since
$t/U_1^p$ has relative error of degree at least $w$.
The identical assertion holds on $K$, since its own norm
parameter can be replaced by $t$ to this precision.
Trace duality for $\ell_\beta,\ell_M$ gives the formulas
for $D_1,D_2,D_0$. Differentiating $(g-f)(M)$ gives
\eqref{pr:derivative}, since scalar coefficients involve
only powers of $U^p$ and $\partial_U M_0=-mM_0$. The
difference polynomial has all terms of degree $\ge-S_0$,
and each derivative series multiplied by $D_0M_0$ has pole
at most $c$. Thus the stated precisions suffice. In taking
the difference the leading monic terms cancel before digit
reduction.

To compute \eqref{pr:kappa}, the parameter $\tau$ of
\eqref{line:tau} divided by $U_1$ has only powers divisible
by $p$ through $H$. Thus the logarithmic derivative and
the congruence classes of exponents in \eqref{line:proj}
are unchanged by use of $U_1$. Equation \eqref{line:ri}
on $[u]U_1^{-i}$ for $0\le i\le H/p$ gives
\[
       D_1\widetilde r=-\sum_i W_{\psi,i}^{1/p}U^i
                       \quad\text{through degree }\lfloor H/p\rfloor ,
\]
where $W_{\psi,i}$ are the coefficients in $t$. Indeed the norm
raises the residue scalar to its $p$-th power.
Take the $p$-th power of the constant term of
$-D_1\widetilde r^2\widetilde T/2$ in \eqref{pr:kappa}.
Frobenius invariance of $\Psi^0$ gives the series
$M_0^{2-p}W_0^2 I(s)/(2mD_1^p)$ in the constant term,
since only the projected exponents contribute.
The second formula uses $D_2$, with zero contribution
when $H_K<0$ by positive order. Subtraction proves
\eqref{pr:pairedcorr}.
\end{proof}

\begin{lemma}[The common character in digits]
On $K^\times$ let $s$ denote both an element and its
digits in $U_2$, and $s_1$ the realization of these digits
in $U_1$. We have
\begin{equation}\label{pr:commonratio}
 \chi(s)=\eta(s_1)\eta'(s)^{-1}\,
     \Psi^0\operatorname{ct}\left(
                  \left(A/m-Q/(2m)\right)I(s)\right).
\end{equation}
\end{lemma}
\begin{proof}
To verify the matrix phase, write $s=P_1(M)$ in reduced
degree. Then $P_1(\beta)$ agrees with $s_1$ through relative
degree $2B$. The first scalar on $s$ is the scalar on
$P_1(\beta)$ multiplied by
$\psi_F\tr(\beta(P_1(M)P_1(\beta)^{-1}-1))$,
as in Lemma~\ref{pr:common}. A single insertion in $P_1$
and cyclicity give the trace modulo $\mathfrak p_F$ as
\[
                  -\ell_M(MP_1'(M)s^{-1}C),
\]
by \eqref{pr:column}. Two insertions are invisible by
$2\delta>m$, also in moving the multipliers to $M$.
Now $\partial_U s=-mM_0\widetilde{P_1'(M)}$ through
relative degree $n$ from $s$, with the product interpreted
at this absolute precision, since the scalar coefficients
have only powers divisible by $p$. Use Lemma~\ref{pr:digits}
for the trace and the corrections to get \eqref{pr:commonratio}.
\end{proof}

\subsection{The first nonconstant derivative}

\begin{lemma}[The first nonconstant derivative]
For totally ramified $L$ the orders of $I(\widetilde C)$
and $D_-$ are $k_2+j$ and $v+j$ when
$j\le j_*=(H-k_2)/(p+1)$, where $j=(v-u_1)/(p-1)$.
Above this threshold they exceed $k+j_*$ and $w+j_*$,
respectively. The strict bounds hold also in the unramified case.
\end{lemma}
\begin{proof}
Suppose first $L$ totally ramified. Use $u_1,u_2,T$ as above,
and set $j=0$ for $w>v$, $j=(w-u_2)/(p-1)$ for $w=v$.
Then
\[
 \begin{aligned}
 u_1&=v-(p-1)j,&u_2&=w+(p-1)\Delta-(p-1)j,\\
 D&=k_2+j\ge0,&j_*&=(H-k_2)/(p+1).
 \end{aligned}
\]
Indeed a generator over $K$ changes $x$ at relative degree
$pb-\delta=u_2/(p-1)+D$. There is $z_0\in K$ with
\[
             v_L(x-z_0)=-S_0+D,\qquad p\nmid S_0-D .
\]
As long as the valuation is lower, the relative change
exceeds the break, so the valuation is divisible by $p$.
Subtract that initial using an element of $K$. The valuation
cannot exceed the indicated bound by the break inequality
and at equality another such subtraction is impossible.

For $j\le j_*$ we claim
\begin{equation}\label{pr:delay}
     \operatorname{ord} I(\widetilde C)=D,\qquad
     \operatorname{ord}D_-=v+j .
\end{equation}
For $j>j_*$ we have $w=v$ and the two orders are strictly
greater than $k+j_*$ and $w+j_*$ respectively. These latter
bounds hold also when $L$ is unramified over $K$, including
a product. For $w>v$ the claim follows at once from
\eqref{pr:derivative}. Otherwise consider
\[
        C'=\Nr_{L/K}(x-z_0)=-f(M+z_0).
\]
When $D=0$ take $z_0=0$. Otherwise $z_0$ has $K$-valuation
$-m+\delta/p$. Translation of the polynomial shows that
$C'=C-z_0^p$ up to error of valuation $\ge-pm+w+\delta/p$,
since each intermediate term gains $w$ and the mixed monic
terms gain $v_K(p)\ge w$. In digits the derivative of
$z_0^p$ vanishes to this precision relative to $C$.
The precision $k+\delta/p$ is strictly greater than
$k+j_*$ by \eqref{pr:size}, since $j_*\le H/p$ for $w=v$.
Thus the first bound follows from the valuation of $C'$
and its primeness to $p$ in the totally ramified case.
In the other case the conjugates of $x$ agree to relative
degree $(pb-\delta)/p$ in component valuations.
All earlier digits are fixed by the unramified action or
common to the split components. Subtract them by $z_0\in K$,
giving $v_K(C')\ge-S_0+b+k$ with $b>j_*$. This proves
the strict bound there as well. The comparison of the
second orders follows by \eqref{pr:derivative}, which needs
only relative precision $j_*$ beyond the starts of the two
density series when $w=v$.
\end{proof}

\subsubsection*{The strict bounds}

\begin{lemma}[Comparison under the strict bounds]
The pair comparison holds if $L$ is unramified over $K$
or if $L$ is totally ramified and $j>j_*$.
\end{lemma}
\begin{proof}
Suppose $j>j_*$ or $L$ unramified over $K$. The pole of $Q$
is strictly less than $H-pj_*=(H+pk)/(p+1)$.
This is at most $n/2$ since $k\le H\le B$. Moreover
$Q I(\widetilde C)$ has positive degree. Thus
\eqref{pr:pairedcorr} is trivial at $G,C$ and on matched
units of degrees at least $n/2$. Equations \eqref{pr:matched}
and \eqref{pr:split} apply. In the unramified case the
preceding unramified log calculation gives the comparison.

In the totally ramified case put $J=\lceil T/2\rceil$,
$d=B-J$. If $d\ge0$, then
\[
 2d\le H-k-(p-1)j<2j_*,\qquad
                    pd<\min(u_1,\delta).
\]
In fact $pd<H$ and $u_1\ge(p-2)B-\delta=w-H+k>H$.
The two last norms therefore have matching digits through
relative degree $d$ as before. The trace densities agree
through index $d$ by the strict bounds just proved, so
the last two phases cancel. If $d<0$ they are trivial.
Since $d<B/p$ and $pd<u_1$, the intermediate terms satisfy
the bounds in the proof of \eqref{pr:normlog}. This gives
the unshifted Tate coefficient $x$, proving the comparison
as in the preceding subsection.
\end{proof}

\subsection{A simultaneous choice of parameter}

We are left with totally ramified $L$ and $j\le j_*$.
Put
\[
 a_1=\delta-pj=u_1-D,\qquad a_2=a_1+p\Delta=u_2-D,\qquad
 H'=H-pj .
\]
We use the following bounds.
\[
 \begin{gathered}
 a_1\ge w-H,\quad j\le H/p,\quad 0\le D\le H,\quad
 0\le H'\le n,\quad T=2n-H'-D,\quad T\ge n,\\
 3a_1>pB,\qquad 3a_2>pc,\qquad
 a_1>n,\qquad (p-1)a_2>pD .
 \end{gathered}
\]
For $w>v$ use $j=0$ and $k\ge\Delta$.
For $w=v$ use $(p+1)j\le H-k$ and $j\ge-k$.
In both cases $T-n=c-H+(p-1)j$. The last inequalities
follow from $w-H\ge(p-3)B/2$, $p\ge11$.
In particular $2n\le4B<w\le v_K(p)$.

\begin{lemma}[Simultaneous choice of a uniformizer]\label{pr:parameter}
There is a uniformizer $V_0$ of $L$ for which
\[
 U_i=V_0^p(1+\epsilon_i),\qquad
 \operatorname{ord}_{V_0}\epsilon_i\ge a_i,\qquad
 \widetilde x^{[p]}/\widetilde C\equiv1\bmod U^{2n+1}.
\]
Here $\widetilde x$ uses the chosen uniformizer and
$\widetilde C$ uses $U_2$.
\end{lemma}
\begin{proof}
First take a uniformizer $V_1$ with $U_2/V_1^p$ principal
of depth $\ge u_2$. The expansion of $U_2$ in any uniformizer
of $L$ uses only $p$-multiple exponents to relative precision
$<u_2$, by expanding in its norm to $K$ and using the
intermediate trace bounds. Extract the roots digitwise.
Then $U_1/V_1^p$ has depth at least $\min(\delta,u_2)\ge a_1$.

In the formal series field in $V_1$, the relative discrepancy
of $\widetilde x^p$ and $\widetilde C(V_1^p)$ has degree
at least $pk+\delta=pD+a_2$. Indeed in $f(M+x)=0$ the
terms with $x^i$, $1\le i<p$, have degrees at least
$-p^2m+pw+i\delta$ by translation and the intermediate
bounds. The leading product $x^p$ has degree $-pS_0$.
Replacing $U_2$ by $V_1^p$ in the digits of $C$ costs
relative degree at least $\min(pD+u_2,pu_2)$
by \eqref{pr:delay}, which suffices. Carries here gain
$v_L(p)\ge pw>pk+\delta$.

Solve $\widetilde C(t_0)=\widetilde x^p$ with
$t_0=V_1^p(1+z)$ in $\mathbf k((V_1^p))$. For a change
of relative degree $h\ge a_2$, a multiple of $p$, the
first effect has relative degree $pD+h$ with nonzero
coefficient by \eqref{pr:delay}. The higher terms from
exponents prime to $p$ have relative degree at least
$pD+2h$, and the other exponents give degree at least
$ph>pD+h$. Thus each successive digit can be solved,
starting with the preceding bound. Take $V_0=t_0^{1/p}$
in series and lift by its digits. The new ratios retain
the bounds $a_i$. Substitution on the unit parts through
$2n$ is legitimate since $2n<v_K(p)$ and
$a_i<v_L(p)$. This proves the claim.
\end{proof}

\subsection{The norm of an arbitrary multiplicative argument}

Consider one of $L/E,L/K$, writing $U_i=V_0^p(1+\epsilon)$,
$a=a_i$, and $B_0=B,c$ respectively. Write
$e=\epsilon-\epsilon^2/2$ in digits. Let $\mathcal C$
send a series in $V_0$ to the series whose coefficient
of $U^j$ is its coefficient of $V_0^{pj}$. For $y\in L^\times$
let $s=\widetilde y^{[p]}$ and realize it in $U_i$.
Denote the norm of the layer by $N$.

\begin{lemma}[Precision of the digit norm]\label{pr:digitnorm}
The unit $Ny/s$ has depth at least $\lceil a/p\rceil$ and
its quadratic logarithm through degree $B_0$ is
\begin{equation}\label{pr:normseries}
       -\mathcal C(I(\widetilde y)e)+
                 \tfrac12\partial_U\mathcal C(I(\widetilde y)e^2).
\end{equation}
\end{lemma}
\begin{proof}
Work first on a unit of constant term one. Through degree
$B_0+1$ the determinant norm in the basis
$1,V_0,\ldots,V_0^{p-1}$ can be calculated with the
substitution $U=V_0^p(1+\epsilon)$ in residue series.
Indeed the lower absolute $p$-valuation is $\ge B_0+2$
and reduction modulo $U^{B_0+2}$ gives this free extension
of truncated series rings. The extra digit permits division
by $U$ for the uniformizer. Lift the substitution integrally
to characteristic zero over the unramified coefficient ring.
Temporarily write $e=\log(1+\epsilon)$ before reduction.
For a series $h$ of positive order the trace satisfies
\begin{equation}\label{pr:tracecoeff}
 [U^j]\Tr h=\operatorname{ct}_{V_0}
          h V_0^{-pj}\exp(-je)(p+\partial_{V_0}e).
\end{equation}
Indeed use the parameter $V_0(1+\epsilon)^{1/p}$ over
the fraction field and the $p$ branches of its $p$-th
power, then change variables in the logarithmic residue.

For $h=\log y$ this trace is $\log Ny$. Through degree
$B_0$ only two insertions of $e,\partial e$ can contribute
by $3a>pB_0$. Integrating by parts in \eqref{pr:tracecoeff}
gives
\[
   p\mathcal C h-\mathcal C((\partial h)e)
                         +\tfrac12\partial_U\mathcal C((\partial h)e^2).
\]
Now $p\mathcal C\log y-\log s$ is integral and divisible
by $p$. Factor into elementary units and lift each
$1-zV_0^i$ with comparison factor $1-z^pU^i$. The difference
is zero for $p\nmid i$ and is
$-p\sum_{p\nmid t}z^t U^{it/p}/t$ otherwise.
For $y=V_0$ use $\log(NV_0/U)=-\Tr e/p$, with constant
term normalized since $p$ is odd. Formula
\eqref{pr:tracecoeff} gives
$\Tr e=p\mathcal C e-(p/2)\partial_U\mathcal C(e^2)$
to the required precision, giving the same result.

For either lifted ratio the logarithm thus has integral
coefficients through $B_0$ with zero reduction below
$\lceil a/p\rceil$. This is true also of its increment
below that degree by exponentiating, since $t>v_p(t!)$.
In a term of degree $\le B_0$ from the $t$-th power of
the increment with $t\ge3$, at least $t-2$ factors must
come from those low coefficients. As $t-2>v_p(t)$,
division by $t$ still gives zero reduction. This justifies
the quadratic logarithm after reduction. Constants have
norm equal to their $p$-th powers and both sides of
\eqref{pr:normseries} are additive on products.
\end{proof}

\subsection{The quotient of the two characters}

Keep $\zeta$ of \eqref{pr:product}, and use $s=\widetilde y^{[p]}$
now realized on $K$. Put
\[
 F_i=M_0D_i,\qquad K_*=A-Q,\qquad
                \mathcal D=K_*^2/(2mQ).
\]
Here $A,Q$ have exact pole orders $n,H'$ by
\eqref{pr:delay}. All congruences of series below are
modulo positive powers unless a precision is specified.

\begin{lemma}[The quotient on the compositum]\label{pr:square}
For every $y\in L^\times$ one has
\begin{equation}\label{pr:squareformula}
        \zeta(y)/\chi(s)=
              \Psi^0\operatorname{ct}(\mathcal D I(s)).
\end{equation}
\end{lemma}
\begin{proof}
Put $u=V_0^p$ and $e_i=\epsilon_i-\epsilon_i^2/2$ in digits.
By Lemma~\ref{pr:digitnorm} and \eqref{pr:log} the two
norm ratios give the series
\[
 \mathcal N=-F_1(u)e_1+F_2(u)e_2
       -\tfrac12(\partial F_1)(u)e_1^2
       +\tfrac12(\partial F_2)(u)e_2^2 .
\]
Indeed multiply \eqref{pr:normseries} by $F_i$ and take
constant terms, integrating by parts. This gives
$\operatorname{ct}_{V_0}\mathcal N I(\widetilde y)$
for the quotient, since $3a_i>pB_0$ and the quadratic
rule applies. Coefficient Frobenius preserves the absolute
trace, so \eqref{pr:commonratio} gives for $\zeta(y)/\chi(s)$
the series
\begin{equation}\label{pr:ratio}
                      \mathcal N^{[p]}-A/m+Q/(2m)
\end{equation}
against $I(s)$ in the constant term.

We show that, with the displayed functions evaluated at $u$,
\begin{equation}\label{pr:polynomial}
    F_1 e_1-F_2 e_2+
       \tfrac12 M_0\big((\partial D_1)e_1^2-
                                  (\partial D_2)e_2^2\big)\equiv0 .
\end{equation}
Work in $L$ first with $Z=[d_0]V_0^{-pm}$.
Subtract $f(Z)-f(\beta)$ from $g(Z)-g(M)$. The difference
$g(Z)-f(Z)$ agrees with $\widetilde C(V_0^p)$ through absolute
degree $-p(p-1)m$, or relative degree $pn$ from $-pS_0$.
In fact the reduced polynomial $g-f$ has every term of
degree at least $-pS_0$ and we may use powers of $V_0^{p^2}$
for the scalar digits with relative precision
$\ge p\min(v,\delta,a_2)>pn$. Carries gain $v_L(p)\ge pw$.
By Lemma~\ref{pr:parameter}, $x^p$ has the same digits to
this precision. The difference
$(\beta-Z)^p-(M-Z)^p$ agrees with $x^p$ there, since the
mixed binomial terms gain at least $pw+pa_1>pm$ relative
to degree $-p^2m$.

Consequently the pure powers cancel. The other terms of
the first polynomial through this order are
\[
 f(Z)-f(\beta)+(\beta-Z)^p
 \equiv mZ f'(Z)e_1-
       \tfrac{m^2}{2}\big(Z^2 f''(Z)+Z f'(Z)\big)e_1^2
\]
and similarly for the second. Use
$\beta/Z=(1+\epsilon_1)^{-m}$, retaining the coefficient
$p$ in the derivative of the leading power before passing
to digits. The discarded terms gain at least $pw+3a_1$
or $pv+3a_2$ from degree $-p^2m$, both greater than $pm$.
Multiply by a lift of $W_0(u)Z^{1-p}/m$. The derivative
coefficients now begin in degrees $\ge-pB,-pc$ respectively,
so we may reduce them separately in digits. For scalar
coefficients the substitution of the common base parameter
gains at least $p\min(v,\delta,a_1)>pc$. Thus by
Lemma~\ref{pr:digits} the linear coefficients become $F_i$.
Differentiating the same digit expressions gives
\[
 W_0 M_0^{1-p}(M_0^2 f''+M_0 f')
                     =-M_0(\partial D_1)/m
\]
at the required orders, and similarly for $g$. This proves
\eqref{pr:polynomial}.

Since $\partial M_0=-mM_0$, we obtain
\[
 \mathcal N\equiv \frac m2(F_1e_1^2-F_2e_2^2)
   =\frac m2\,\frac{(F_1e_1-F_2e_2)^2-F_1F_2(e_1-e_2)^2}
                         {F_1-F_2}.
\]
The first square after division has positive order by
\eqref{pr:polynomial}, since the numerator before squaring
has order at least $\min(1,2a_1-pB)$, the denominator
has order $-pc+pj$ at $u$, and
$4a_1-pB+p\Delta-pj>0$.
The difference $e_1-e_2$ starts at degree $\delta=a_1+pj$
and equals $-\widetilde x/(mM_0(u))$ up to order
$\ge2a_1$. The induced error in the second term has order
at least $-pB-pj+\delta+2a_1>0$. Hence
\begin{equation}\label{pr:squaredensity}
 \mathcal N\equiv-\left(\frac{D_1D_2}{2mM_0D_-}\right)(u)
                            \widetilde x^2,\qquad
 \mathcal N^{[p]}\equiv A^2/(2mQ).
\end{equation}
The second formula uses the pole bound $2n-H'\le2n$
and Lemma~\ref{pr:parameter}. Substitution in \eqref{pr:ratio}
gives \eqref{pr:squareformula}.
\end{proof}

\subsection{The two stationary coefficients}

\begin{proposition}[The two stationary coefficients]
Suppose \eqref{pr:narrow} holds, $L$ is totally ramified,
$j\le j_*$ and $l\ge j_E$. Then the two Tate calculations
have the same argument of tame variation and the same central
value modulo $\mu_{p'}$. Hence the full factors agree.
\end{proposition}
\begin{proof}
Write $D_L$ for the series of $\psi_L$ in $V_0$, of order
$W_*=pw+u_1$, and put $R_*=D_L^{[p]}/D_0$ of order $n-T$.
We claim
\begin{equation}\label{pr:align}
 -\partial_V\mathcal N\equiv D_L\widetilde x,\qquad
 -\partial_U(\mathcal N^{[p]})\equiv R_* A,\qquad
 \partial_U\mathcal D\equiv(1-R_*)K_* ,
\end{equation}
where $\partial_V$ denotes the derivative for $V_0$.
In fact the series of the trace character multiplied by
$\beta$ on $L$ is
$F_1(U_1) I_{V_0}(U_1)$ modulo positive powers, and the
corresponding one for $M$ uses subscript two.
Test against any integral series and take its trace first.
Equation~\eqref{pr:tracecoeff}, including the constant term,
gives precisely this rule, since the differential factor
is $p+\partial_V\log(1+\epsilon_i)$ in the lift.
Reduction commutes with the trace in the free algebra
through degree $B$ or $c$ as in Lemma~\ref{pr:digitnorm}.
The pole orders of the products over $L$ and $M$ are at most
$pB,pc<v_L(p)$, so subtraction gives the product with
$\widetilde x$. In the residue field,
\[
   F_i(U_i) I_{V_0}(U_i)\equiv
         \big(F_i(u)+(\partial_U F_i)(u)e_i\big)\partial_V e_i
\]
by the cubic bounds. Since every coefficient at $u=V_0^p$
has zero derivative, this proves the first assertion.
Apply coefficient Frobenius and Lemma~\ref{pr:parameter},
using $T\le2n$, for the second. Finally
$\partial_U Q=-2mQ$ and $\partial_U D_0=-mD_0$.
Put $Z_*=A+\partial_U A/m$. Differentiating
\eqref{pr:squaredensity} gives $A Z_*/Q\equiv-R_*A$,
so $Z_*+R_*Q$ has positive order since $n\ge H'$.
Differentiate \eqref{pr:ratio} to obtain the last assertion
of \eqref{pr:align}.

We determine the pole order of $K_*$. For $s=1+z$ with
$p\operatorname{ord}z>\max(c,n)$ the character $\chi$
has the rule
\begin{equation}\label{pr:Krule}
           \chi(1+z)=\Psi^0\operatorname{ct}
                              (K_*\mathcal L(z)).
\end{equation}
Indeed in \eqref{pr:commonratio} apply \eqref{pr:log}
to both matched elements. Their difference has series
$F_1-F_2\equiv Z_*$ by \eqref{pr:derivative}.
Replace $I(1+z)$ by the derivative of $\mathcal L(z)$
through order $n$, and integrate by parts. This gives
$Z_*-\partial_U A/m-Q=K_*$ as required.

If $n>H'$ the pole is $n$ and $l=n$ by
\eqref{pr:Krule}. If $n=H'$ then
$0=B-H+k+pj$ forces $H=B$, $k=j=0$, since $k\ge-j$.
Thus $w=v$, $n=c=T=B$. In this case there can be a
cancellation in $K_*$. We have already dealt with
$l<j_E$, and $l\ge j_E\ge(1-1/p)B/2$ implies $pl>B$.
By \eqref{pr:Krule} the pole is therefore exactly $l$
also in this case. Indeed a pole above $l$ would be
detected on its own grade, and one below $l$ would make
the character trivial at $l$. Set
\[
               T'=T-n+l,\qquad s_*=K_*/D_0 .
\]
In both cases $T'\ge l$, $pl/2>\max(c,n)$ and
$pT'/2>2n$ by \eqref{pr:size} and $p\ge11$.
In the case $n=H'$ the latter inequality uses
$(p-1)B/4>2B$.

Consequently $s_*$, realized on $K$ by digits through
relative degree $2n$, is a closed quadratic coefficient
of $\chi$ for $\psi_F\circ\ell_M$, by \eqref{pr:Krule}
at $\lceil l/2\rceil$. Its valuation is $-(p-1)m-l$.
Choose $y_*\in L^\times$ with $\widetilde y_*^{[p]}=s_*$
through the same relative precision. For a unit $1+y$ of
depth $\ge\lceil T'/2\rceil$ on $L$, put $z=\widetilde y^{[p]}$.
Apply \eqref{pr:squareformula} and \eqref{pr:Krule} at
$1+z$. In the former the logarithmic derivative may be
computed with $\mathcal L$ since the pole of $\mathcal D$
is at most $2n$ and $pT'/2>2n$. Integrating by parts and
using \eqref{pr:align} gives the series
\[
            K_*-\partial_U\mathcal D\equiv R_*K_*
                                          =D_L^{[p]}s_* .
\]
Its pole is $T'$, so the cubic and higher terms after
combination are invisible. By Frobenius invariance $y_*$
is therefore the closed quadratic coefficient for $\zeta$
and $\psi_L$, of level $T'$. All the unit and product
computations use at most $2n$ relative digits, within the
absolute $p$-valuation bounds. In particular no assumption
that $l=n$ is required at the exceptional leading degree.

Apply the two Tate formulas at $y_*,s_*$. By
\eqref{pr:squareformula}, their phase quotient, arithmetic
over split, is
\[
  \Psi^0\operatorname{ct}
       \big((R_*-1)K_*-\mathcal D I(s_*)\big)=1 .
\]
The first summand has zero constant term by \eqref{pr:align}.
The second does too, since
$2\mathcal D I(s_*)=\partial_U\mathcal D$ by
$\partial_U D_0=-mD_0$ and $\partial_U Q=-2mQ$.
The arguments of variation agree, since $y_*^p/s_*$
is principal on $L$ by the choice of parameters and
$s_*^p/\Nr_{K/F}s_*$ is principal on $K$.
Indeed the argument for \eqref{pr:commonvalue} is this
last norm, by twisting the quotient $\chi$ through the
determinant on $K^\times$. The induction constant and
both Gaussians disappear modulo $\mu_{p'}$.
Finally $T'+W_*=(p-1)m+l$. Lemma~\ref{pr:common} and
Theorem~\ref{ret:primary} prove the full comparison.
\end{proof}

\begin{theorem}[Pair factors through degree $p$]\label{pr:comparison}
For $p\ge11$ in mixed characteristic, the maps of
Proposition~\ref{pr:row} satisfy \eqref{intro:L}
and \eqref{intro:eps} for all pairs through degree $p$.
\end{theorem}
\begin{proof}
The preceding comparison on the Sylow preparation applies
also after every tame twist there. Such twists use the same
inducing fields and coefficients, and change only tame
factors of the inducing characters. Thus the two arguments
agree there. By Proposition~\ref{ret:base} they agree over
the original field by injectivity of the inclusion.
The same proposition kills the quotient of the two central
values by the degree of the preparation, which is prime
to $p$. By Theorem~\ref{ret:primary} the quotient is one.
Unramified variation gives the spectral dependence.
Restore the common twist and use additive covariance.
The other cases were dealt with in Proposition~\ref{pr:row}
and the reduction following it.
\end{proof}

\needspace{11\baselineskip}
\part{Interpolation, projection and bounded ramification}
\section{Interpolation on a finite list in mixed characteristic}
\label{intp:sec}

In this section $F$ has characteristic zero and $p\ge11$.
We use $\psi_F$ of conductor one. We take the primary part
of a root of unity, i.e.\ its component in $\mu_{p^\infty}$,
writing $[\,\cdot\,]_p$ when necessary. Make finite order
normalizations before doing so. In \eqref{pair:central} the
quadratic constant and the signs in the arguments have trivial
primary part. All products with integral exponents below are
products of values. Only the individual factors have to come
from representations.

\subsection{The test and the two intervals}

\begin{definition}[Weights at a reference]
Use the notation of \S\ref{ssep:sec} for a fixed sequence of
degree $D$, ending in $\Gamma$, with monic $f$, last index $B$
and last coefficient weight $W$. Thus $W=D b_\Gamma$ in the
notation of \S\ref{split:prescribed}. Write $\nu=Dv_F$, extended
without further normalization, $Y=f(X)$, and put
\[
  w_s\Big(\sum_j H_jY^j\Big)=\min_j\{\nu(H_j(\Gamma))+j(W-s)\},
         \qquad \deg H_j<D,\qquad 0<s<B.
\]
The low coefficients $H_j$ use the reduced monomials in the
preceding variables. Use $f=X$, $W=0$, $B=\infty$ at the
trivial line. We can also start after a common line translation.
\end{definition}

The graded low field is purely inseparable over the graded
ground field, since the residue fields agree and $D$ is a power
of $p$. Its homogeneous components of a given degree have
dimension one over the residue field. The low terms have
distinct weights modulo the ground lattice. A product of two
low polynomials has at most one carry into $Y$, with additional
gain at least $B-s$ by the division following
Corollary~\ref{ssep:dilation}. At the trivial line there are
no carries.

\begin{definition}[Entries of the comparison]
For an actual test $C$ write $G$ for its monic, $n$ for its
degree and $\lambda_C$ for its field character. For a column
take $Z_j$, its monic $Q_j$ of degree $b_j$, a multiplicative
character $\omega_j$ on its algebra, and a constant $c_j$.
Products of fields and full traces with multiplicity are
allowed. Put $d_j=d_*^{b_j}$ with $d_*\in F^\times$ fixed.
Consider
\begin{equation}\label{intp:entry}
 E_j(C)=\left[
    \lambda_C(d_jQ_j(C))^{-1}\omega_j(G(Z_j))
    \psi_F(b_j\tr C-n\tr Z_j)c_j^n
                                \right]_p .
\end{equation}
\end{definition}

All opposing evaluations must be invertible. For
\eqref{pair:central} both auxiliary constants are one. To change
the additive character to $\psi_F(b\,\cdot)$, the determinant
rule for central values gives $d_*=b^{-1}$ and a factor
$\det(Z_j)(b)^{-n}$, using the corresponding central character
on the split side. Here $\det(Z_j)$ denotes the determinant
of the representation. Constants independent of $C$ per unit of its degree
can be included in $c_j$.

\begin{definition}[Probes]
A probe at $s$ is a test of degree $D$ with
\begin{equation}\label{intp:probe}
       G=Y+uL+H,\qquad \nu(uL(\Gamma))=W-s,\qquad
       \nu(H(\Gamma))>W-s,
\end{equation}
where $L$ is a low basis monomial, $u$ a ground scalar and
$H$ low. Use every unit multiple of $u$ and every indicated
perturbation. We use the full variations of $\lambda_C$ trivial
on units of degree $>s/2$, including all unramified variations
of finite $p$-power order. These are actual tests at an odd
integral index on the field grid by \eqref{split:strictchange}
and Lemma~\ref{split:half}. In particular no functional at an
attained half has been left free in this assertion.
\end{definition}

Fix an open interval $J$ with closure in $(0,B)$. We work on
a sufficiently fine tame grid and over a sufficiently large
residue field. We specify the choices in the proof. In discussing
gaps keep the original units, so the grid after ramification
index $e$ is $e^{-1}\mathbb Z$ on the reference field.
Congruences are in integral units after this multiplication by
$e$. Assume uniform upper bounds in the original units on the
unit depths of the $\omega_j$. Take the columns, target and
probes in compatible presentations for \eqref{intp:entry}.
We require the same data for a column for all of these tests.
At a first different symbol use the initial of the earlier
path on one side and a distinct symbol, possibly zero, on the
other. We use the actual strict rule on the variable side.
In particular for order bounded by $s<B$ it gives
\begin{equation}\label{intp:strict}
 \lambda_C(1+y)=\theta_\Gamma(1+y)
       \psi_F(\tr((C-\Gamma)y)),
 \qquad y\in F[C],\quad \nu(y)>s/2,
\end{equation}
on a repetition with $\nu(C-\Gamma)\ge-s$. This is
\eqref{ssep:strict} with successive restrictions as in the
proof of Proposition~\ref{split:centered}. For departure before
the last step use the corresponding prefix and the larger
of the two orders there. These are hypotheses on the
presentations when applying the following proposition.

\begin{definition}[The two configurations]
The position of the target relative to $J$ gives two cases.
\begin{enumerate}
\item The target continues the reference with order bounded
by $s_-<\inf J$ and degree divisible by $D$. Every opposing
root $z$ satisfies $\nu(f(z))\le W-s_+$, $s_+>\sup J$.
Use probes in one fixed low slot.
\item Every column continues the reference, has degree divisible
by $D$ and has order bounded by $s_-<\inf J$. The target
departs at an order $s_+>\sup J$, possibly at an earlier step.
Use probes in two low slots whose weights differ by a unit
modulo $p$. For an earlier departure with degree not divisible
by $D$ assume $\prod_j[c_j]_p^{m_j}=1$. At a line reference
one slot suffices, with arbitrary $c_j$.
\end{enumerate}
In either configuration keep the gaps strictly positive and fixed.
\end{definition}

\begin{proposition}[Interpolation across an interval]\label{intp:propagation}
In either configuration, every relation
$\prod_j E_j(C)^{m_j}=1$ with $m_j\in\mathbb Z$ valid on the probes throughout $J$
holds at the target. The preparation depends only on the
intervals, the preceding sequence and the bounds on the
target degree and conductors. In particular it is independent
of the number of terms and their multiplicities.
\end{proposition}

\begin{lemma}[Choice of the two slots]
If the sequence ends at a proper change of multiplicity $n_h>1$,
one may take $L=f_{h-1}$ and $L^2$ in case \textup{(ii)}.
\end{lemma}
\begin{proof}
We have $p\mid D b_{\Gamma_{h-1}}$ and $p\nmid B$
in these integral units by the proper denominator. Thus
$W\equiv B$ and the orders in the two slots are respectively
$2B,3B\bmod p$. In particular $W-s$ is a unit modulo $p$
in both. One can impose odd parity and the required congruence
modulo $D$ simultaneously on a fine grid in any fixed open
subinterval. At a line allow two orders differing by one or
two integral grades. These prescriptions persist on choosing
large ramification indices prime to $p$.
\end{proof}

\subsection{Detecting a quotient}

\begin{lemma}[Detection by variation]
Under the probe relation of Proposition~\ref{intp:propagation}
the product $\prod_j(d_j Q_j)^{m_j}$, after normalization by
its initial as below, differs from one by weight $>s_0/2$ at
an interior detecting order $s_0$. The residue bound is
independent of the multiplicities.
\end{lemma}
\begin{proof}
Put $b_0=\sum_j m_j b_j$ and
\[
       Q=\prod_j(d_j Q_j)^{m_j}.
\]
Unramified variations force $\nu(Q(C))=0$ exactly. On units
the variations force its principal part to be of degree
$>s/2$ relative to one. We explain why this is an estimate
in the polynomial norm.

For an indeterminate $Y$ of weight $W-s$, the determinant
of multiplication by a polynomial $R$ on $f(X)=Y$ has weight
$D w_s(R)$. Indeed on passing to the graded fraction field
with $Y$ transcendental the initial multiplication is injective.
The other expression for the determinant of a monic $R$ is,
up to sign, $\prod_{R(z)=0}(Y-f(z))$. In case (i) its initial
for $R=Q_j$ is constant in $Y$. Hence the initial of $Q_j$
is low, since on the graded algebra its determinant is its
$D$-th power. In case (ii) the initial of $Q_j$ is $Y^{b_j/D}$,
by the same calculation and monicity. In particular the
valuation identity in (ii) is
\[
                   b_0(\nu(d_*)+(W-s)/D)=0 ,
\]
so $b_0=0$. In case (i) invert each low initial first in the
low field and then by a geometric series, using the positive
carry gain. The weight zero initial of $Q$ is a residue unit
of the ground field. Divide by its Teichm\"uller lift, invisible
in primary values. In case (ii) divide the monics by their
leading powers. The resulting increments use strictly negative
powers of $Y$ and these are closed under multiplication.

Write $Q=1+H_0$ after this normalization. At a detecting order
$s_0$ strictly inside $J$ we have
\begin{equation}\label{intp:detect}
                         w_{s_0}(H_0)>s_0/2 .
\end{equation}
In fact the series with nonnegative powers in (i), or negative
powers in (ii), is integral at an order a fixed distance $c>0$
farther towards the opposing orders. This holds for every
integer power of every normalized factor. At $s_0$ the term
of power $i$ therefore has weight at least $c|i|$. In a least
weight $\le s_0/2$ the low part for each $i$ has a unique
initial digit. On setting $f(C)=-\omega u L(C)$ these initials
have fixed low evaluations, since the graded reference field
is purely inseparable. The tied terms give distinct powers
$\bar\omega^i$ with nonzero coefficients. After a fixed shift
their polynomial cannot vanish at all nonzero residues for
large enough residue field. This proves \eqref{intp:detect}
with a residue bound independent of the integers $m_j$.
The same argument at $D=1$ uses ordinary powers of $X$.
\end{proof}

\subsection{The character on a cyclic module}

Here is a change of coordinates used both for interpolation
and for specialization. Let the coefficient $C$ on a sum of
reference slots satisfy $\nu(C-\Gamma)\ge-t$, $0<t<B$.
Let $y$ commute with $C$ and have degree at least $I>0$ with
\begin{equation}\label{intp:margin}
                    3I>t,\qquad 2I+B>2t .
\end{equation}
Use the expression
\begin{equation}\label{intp:value}
 V(C,y)=\theta_\Gamma(1+y)
       \psi_F(\tr((C-\Gamma)(y-y^2/2))).
\end{equation}

\begin{lemma}[Independence of the frame]\label{intp:frame}
The expression \eqref{intp:value} is defined and invariant
under changes of slot frame preserving the indicated bounds
in the same norm. It remains invariant under a change of
coordinates $Z$ to a second such presentation if both $Z$ and
$Z^{-1}$ have degree $\ge-\eta$ for sufficiently small $\eta$
in terms of the strict margins and the fixed sequence. The
bounds on $y,C-\Gamma$ may then also be weakened by $\eta$.
For an isometric change no uniform margin is required.
\end{lemma}
\begin{proof}
We give the details for maps between repetitions, taking a
commutator to mean the difference of the two actions. Write
$B_{h+1}=t$. At step $i$ replace a map $U$ by the
$F[\Gamma_i]$-linear map agreeing with it on the starting
vectors of the $i$-blocks. If $\nu([\Gamma_i,U])\ge L$ this
changes $U$ by a map of degree $\ge L+B_i$. Indeed for
$X_0$ the commutator has degree $\ge L$. Successively for
$X_l=f_l(\Gamma_i)$, $l<i$, the commutator has degree
$\ge L+D b_{\Gamma_l}$. To see this, each earlier variable
$X_{a-1}$ in the $l$-th relation gains at least $L+B_a$
relative to its weight $D b_{\Gamma_{a-1}}-B_a$ on taking
a commutator. The relation has weight at least
$D b_{\Gamma_l}-B_l$ before cancellation. Telescope products.
This also proves the claim for all low monomials, hence for
the map on the full basis.

Apply these linear replacements to $Z$ and $y$, descending
from $h$ to $1$, either making the replacement (flag zero)
or leaving the map unchanged (flag one). At the start
$[\Gamma,Z]$ and $[\Gamma,y]$ have bounds $-t$ and $I-t$
respectively, up to losses at most $2\eta$. Every mixed
difference in a set of flags gains the sum of $B_i-B_{i+1}$
over that set, relative to the original bounds $0,I$ and
allowing these losses. Indeed just before flag $i$ the
commutator with $\Gamma_i$ has the corresponding bound less
$B_{i+1}$. The replacement estimate proves the asserted
new gain. In passing to $\Gamma_{i-1}$ subtract $\Gamma_i$
at cost $B_i$. The commutator with $\Gamma_i$ of the replaced
map is zero and that of the change is the negative of the
old commutator. This proves both estimates by induction.
Each changed $Z$ is invertible since its difference from the
original gains at least $B-t$ up to the fixed losses. The
identity for the difference of inverses gives the same mixed
bounds for the inverses up to $O_h(\eta)$, by expanding in
products with at most one more inverse than the number of
differences.

Use $S=1+xy$ on the first frame, with $x$ formal, and
$ZSZ^{-1}$ on the second, conjugating after the replacements.
The proof of Lemma~\ref{ssep:projection} applies with mixed
differences. Indeed interpolate each corner family by its
multilinear polynomial in the flags. A coefficient has the
gains for the flags occurring in it. The divisions in that
proof are made in formal $x$, and a term of degree $a$ uses
$a$ factors from the linear term, so the losses are at most
$O_h(a\eta)$. Equivalently one may replace $I$ by
$I-O_h(\eta)$ throughout. At a first zero $i$ both maps and
the conjugation are $F[\Gamma_i]$-linear. Thus all corner
determinants agree, and the corresponding weighted traces
through degree two agree by conjugation. At ones the two
traces against the respective $C$ agree by $ZC=C'Z$.
Formula \eqref{ssep:projectionvalue} gives precisely
\eqref{intp:value} for each side. The proof uses the weakened
bound on $C-\Gamma$ only in discarding terms of order at
least three and the strict square errors, so the losses can
be absorbed by \eqref{intp:margin}. This proves the lemma.
\end{proof}

\begin{lemma}[Independence of the norm]
Suppose $I>t/2$. On two norms for which the low slots act by
exact shifts and multiplication modulo $f$ has gain at least
$B-t$, the character \eqref{intp:value} has the same value.
For a regular rational function of $C$ the value is
multiplicative in short exact sequences with these bounds.
\end{lemma}
\begin{proof}
For $I>t/2$ the square in \eqref{intp:value} may be dropped.
We describe in this case how to use two norms on the same
module, including ones with different offsets. Suppose in
both norms the low slots in $C$ act by exact shifts and their
products reduce modulo $f$ up to additional gain $\ge B-t$.
This holds for $\nu(C-\Gamma)\ge-t$ by telescoping, as in
the commutator estimate. In particular $f(C)$ has degree
$\ge W-t$. The two norms have a simultaneous slot basis.
Indeed on the bigraded space with pieces
\[
 \frac{\Lambda_r\cap\Lambda'_{r'}}
 {(\Lambda_{r+}\cap\Lambda'_{r'})+
  (\Lambda_r\cap\Lambda'_{r'+})}
\]
the graded reference field acts with its grades on the
diagonal. Lift a homogeneous basis over that field and use
its low slot vectors. For each $r$ the filtration of
$\Lambda_r/\Lambda_{r+}$ by the images of the intersections
with $\Lambda'_{r'}$ has exactly the displayed successive
quotients. This proves the basis assertion for one norm,
and interchange gives the other. In either norm $C-\Gamma$
in the new basis is supported on the last column of each
block, given by $f(C)$ on the starting vector, and hence has
degree $\ge-t$. The matrix $\Gamma$ is the same for both.
Evaluate the repeated character by elimination in a single
pivot order. Positive degree gives unit pivots, the strict
shears have value one, and each diagonal factor uses the
same one-copy character. The traces are identical as well.
Lemma~\ref{intp:frame} therefore gives independence of the
norm. At the empty sequence the same statement follows from
the ordinary trace.

If $y$ is a rational function of $C$ regular on the module,
\eqref{intp:value} consequently multiplies in a short exact
sequence of such modules with the indicated bounds. Give a
submodule and quotient the induced norms. The low slots are
still exact shifts since their inverses preserve the submodule,
and the multiplication errors retain their bounds. Lift a
graded slot basis adapted to the submodule. The matrices are
block triangular, so the diagonal rule and additivity of traces
give the assertion. This includes the ideal and quotient for
a product of two monics, even if they have a common factor.
\end{proof}

\subsection{Insertion nearer the reference}

\begin{proof}[Proof of Proposition~\ref{intp:propagation}\textup{(i)}]
Put $t=s_0$,
$I=w_t(H_0)>t/2$, taking any sufficiently large lower bound
when $H_0=0$. Work with monics
\[
    G=Y^r+\sum_{l=1}^r D_lY^{r-l},\qquad
                       \nu(D_l(\Gamma))\ge l(W-t).
\]
These bounds hold if every root $z$ has $\nu(f(z))\ge W-t$,
by the determinant calculation above. Give the cyclic module
of $G$ the low basis times $1,Y,\ldots,Y^{r-1}$ with offsets
$j(W-t)$. Multiplication $C_G$ by $X$ differs from repeated
$\Gamma$ by degree $\ge-t$ by the last column formula.
The series $y=H_0(C_G)$ converges and has degree at least $I$.
Its rational denominators are invertible by their low initials.
By the preceding calculation
\[
 \Phi(G)= V(C_G,y)^{-1}
 \left[\prod_j\omega_j(G(Z_j))^{m_j}
 \psi_F\left(b_0\tr C_G-
             (\deg G)\sum_j m_j\tr Z_j\right)
                    \left(\prod_j c_j^{m_j}\right)^{\deg G}\right]_p
\]
is multiplicative. It gives the required relation on actual
probes below $t$ and at the target by \eqref{intp:strict},
using their own field norms. The factor $f$ is allowed here
as a formal polynomial.

For monics of equal degree it suffices for equality of $\Phi$
to agree through a fixed number $M$ of low blocks from the
monic end. Here are uniform bounds. Truncate $H_0$ above
the first cut and the bound for the order of $C_G$, with
positive surplus. The linear gain in the tail in
\eqref{intp:detect} permits a bounded polynomial degree.
Eliminating $1+y$ on the repeated blocks gives diagonal
increments which are sums of products of entries of $y$
along closed sequences of indices. This follows by expanding
the inverses of pivots by the positive degree series. A
product of length $a$ has degree at least $at/2$, and on a
closed sequence the offsets cancel. Thus a bounded length
suffices, since changes above the first cut are invisible on
diagonal blocks. The trace needs at most one further factor
of $C_G$. Each occurrence of $C_G$ advances the block index
by at most one. A changed term from block $r-1$ to block
$r-l$ cannot occur in any such closed sequence for large $l$.
The trace of $C_G$ itself agrees for $M\ge1$. Finally at an
opposing point of order $L>t$ the normalized tail in
$G/f^r$ starting at $l$ gains at least $l(L-t)$ if still on
the path below $B$. At an earlier departure of order $m$
the bound is $m-t+(l-1)(L-t)$ by \eqref{split:loss} with
$L=W-\nu(f(Z_j))$. This also follows directly from the low
weight loss $\le L-m$ there. These bounds prove the precision
assertion. For the trivial line use any fixed positive cutoff
above $t$ for the trace.

Set $U=Y^{-1}$. Use the ring of series in $U$ with low
coefficients in positive powers and ground constants in power
zero, at the weight $t$. Powers $>M$ form an ideal, by the
one-carry bound. Choose an allowed probe order $t-\epsilon$
with $2M\epsilon<t-s_-$ and $M\epsilon<B-t$, and $uL$
of the indicated weight. These choices can be made with
$\epsilon$ in a fixed open subinterval after $M$ is chosen.
Let $\omega$ run over the $N$ nonzero residue lifts. For
$N>DM$ the product
\[
                   \prod_\omega(1+\omega uL U)
\]
is one through power $M$. Indeed the sole error is a signed
$(uLU)^N$, with loss of ordinary polynomial degree at least
$N$ from the monic end.

Vary $M$ of the factors by adding low terms $H_\omega U$.
The derivative at zero, through power $M$, is the sum of the
terms $H_\omega U/(1+\omega uL U)$. Keep the first $M$
geometric terms and first calculate the low products modulo
$f$. The matrix in $-\omega$ is Vandermonde with integral
inverse, followed in block $k+1$ by multiplication with
$(uLU)^k$ of weight $k\epsilon$. The inverse loses at most
$(M-1)\epsilon$. The discarded geometric terms gain at least
$M\epsilon$ and the carries gain $B-t$. Hence the actual
derivative has the same inverse bound by geometric inversion.
The normalized target $G_{\rm tar}/Y^r$ differs from one by
weight at least $t-s_-$. Solve for it by successive corrections
with this inverse. The first correction has weight
$>(M+1)\epsilon$, and the nonlinear differences gain at least
this much before applying the inverse. Completeness gives the
solution and every corrected probe retains its prescribed
initial. Increase $N$ also beyond $r$. The unperturbed probes
now give $\Phi(f)^N=1$, so $\Phi(f)=1$ by primarity. Comparing
the perturbed product with $G_{\rm tar} f^{N-r}$ proves (i).
\end{proof}

\subsection{Insertion farther from the reference}

\begin{proof}[Proof of Proposition~\ref{intp:propagation}\textup{(ii)}]
We give a
calculation on one fixed quotient for the whole relation.
It avoids estimating separate traces on polynomials of
unbounded degree.

Write $P_+,P_-$ for the products of the opposing monics with
positive and negative multiplicities respectively. They have
the same degree $rD$ since $b_0=0$. Put
\[
  P_x=P_-+x\,\Delta P,\quad \Delta P=P_+-P_-,
  \qquad H_0=\Delta P/P_-,\quad
  c=[X^{rD-1}]\Delta P=-\sum m_j\tr Z_j .
\]
The empty product case is immediate. Subtract before using
low coefficients. By \eqref{intp:detect}, since $P_-/Y^r$
has initial one, we have
\begin{equation}\label{intp:numerator}
 \Delta P=\sum_{l=1}^r D_lY^{r-l},\qquad
              \nu(D_l(\Gamma))>l(W-s_0)+s_0/2 .
\end{equation}
The lower terms of $P_-$ satisfy the same weak bounds without
$s_0/2$. Fix $s_0<t<\sup J$, leaving room for the generating
orders above $t$. The multiplication matrices on
$\mathcal B(P_x)$ of \eqref{ssep:slots}, with block offsets
$j(W-t)$, respect the weights and flag gains described after
Corollary~\ref{ssep:dilation}. Each occurrence of $x$ gains
at least $I=t-s_0/2>t/2$ by \eqref{intp:numerator}.

For an exterior monic $G$ with a single low initial at $t$,
use a reduced expression in the variables of
\eqref{ssep:slots} with that initial. We can also keep such
expressions as products. Write $M_G(x)$ for its multiplication
on $\mathcal B(P_x)$ and
\[
          S_G(x)=M_G(x)M_G(0)^{-1},\qquad
          c_0=\prod_j[c_j]_p^{m_j}.
\]
The low initial acts invertibly in the graded algebra, so
$S_G$ satisfies \eqref{ssep:degrees} with $\rho=0$ and this
$I$. For products and quotients one can keep the separate
shifts of the operands. Define
\begin{equation}\label{intp:exterior}
 \Phi(G)= c_0^{\deg G}
   \prod_j[\omega_j(G(Z_j))]_p^{m_j}
   \bigg\{
   \theta_\Gamma(S_{G,{\bf1}}(1))
   \psi_F\Big(\tr\big((C_{P_-}-\Gamma)
                 (S_{G,{\bf1}}(1)-1)\big)\Big)
   \bigg\}^{-1}.
\end{equation}
Here multiplication by $X$ on the ordinary quotient of $P_-$
is $C_{P_-}$, with $\nu(C_{P_-}-\Gamma)\ge-t$. Membership
and the evaluation of the braces follow from
Lemma~\ref{ssep:projection} in its linear case. No commutation
of the two multiplication matrices in $S_G$ is needed.
Indeed the determinant terms at the corners multiply and
the weighted derivatives add. At ones this last assertion
follows by cyclicity since $M_G(0)$ commutes with $C_{P_-}$.
Thus $\Phi$ multiplies. At ones it depends only on the ordinary
polynomial, by its definition.

We verify that \eqref{intp:exterior} equals the relation on
the actual targets and probes under consideration. First
suppose $t<s<B$ is the order of the test. In the algebra of
$G$ use multiplication by $P_x/P_-$ in the reduced variables.
The initial of $Y$ is invertible of weight $W-s$.
The increment has degree at least $s-s_0/2>s/2$, with the
flag gains ending in $B-s$. This follows by
\eqref{intp:numerator} and inversion of $P_-/Y^r$.
If there are further changes on the test path, take its
actual reduced basis, keeping the flags on that path after
the first difference equal to one. Indeed each later monic
reduction respects the indicated weights, and each use of a
preceding flag still gains its full difference of indices.
Lemma~\ref{ssep:projection} and \eqref{intp:strict} now give
$\lambda_C(1+H_0(C))$.

At each nonidentity corner its determinant over the field
of the first zero equals that of $S_G$ by elimination after
the last zero as in Lemma~\ref{ssep:resultant}, applied to
$P_x,P_-$ and $G$ with degrees fixed. This statement is an
identity in $x$, so the weighted derivatives there also
agree. At ones, \eqref{ssep:log} with only $P_x$ varying gives
\begin{equation}\label{intp:derivative}
 \tr(C_{P_-}S'_{G,{\bf1}}(0))
       =\tr(C H_0(C))-c\deg G.
\end{equation}
In fact $\tr\dot C_{P_x}=-c$. The second term on
the right gives exactly the explicit phase of
\eqref{intp:entry} after inversion of the braces. This proves
the identification, including the contribution from degree
when comparing polynomials of different sizes.

Suppose next that the first distinct symbol occurs at $m\ge B$
with common prefix through $i$, so $B_{i+1}\le m<B_i$
with no upper bound for $i=0$. Write the test monic through
$X_i$, keeping the actual common variables. On the inner
quotient its initial is a low unit up to a shift, at every
order strictly between $t$ and $B$ and also at $t$.
Indeed if $m>B_{i+1}$ the reference symbol at $m$ is zero.
If $m=B_{i+1}$, evaluation of the initial test polynomial
on the symbol of the reference is nonzero by separation.
All subsequent reference insertions have positive gains.
Equivalently, in the determinant calculation at $t$ every
root of $G$ is exterior and there is one low initial.

On the test quotient keep only the flags of this prefix
variable. Use $m$ as the order bound for $X_i$ even if the
test symbol is zero. The first differing reference monic
has invertible initial on this quotient. In the zero case
the graded test relation at the larger weight is a power
of $X_i$, and the reference has nonzero constant there.
For distinct nonzero symbols their graded polynomials are
coprime. With $L=W-\nu(f(C))$, the successive estimates of
Lemma~\ref{split:external} give weight $W-L$ with invertible
initial for $f$, and a loss at most $L-m$ on a low term.
They apply in the filtered algebra as well. To see this,
use the test monic in $X_i$ with consecutive offsets for the
bound $m$. Reduction respects those weights, and every
insertion among the prefix flags has the usual gain, ending
with $B_i-m$. In each subsequent reference relation the
leading power strictly dominates by the calculation in
\eqref{split:loss}. Thus the same inverse estimates follow
by expansion about the invertible initial. If using the
actual test norm instead, retain all later test slots at
their own weights. In the zero case $X_i$ then has strictly
higher weight, so the reference constant still suffices.
This gives the same bounds directly for the actual strict
calculation. In particular a numerator term $D_l/f^l$
gains at least
\[
       l(L-s_0)-(L-m)+s_0/2\ \ge\ m-s_0/2>m/2 .
\]
The lower terms of $P_-/Y^r$ have positive gain by the same
argument without $s_0/2$. Hence the linear projection applies
through the prefix. With empty prefix use just the linear
trace, also at a line with zero coefficient.

On the inner side at a corner having a zero after $i$,
take the last such zero. The subalgebra before that zero
contains $G$ and the ambient algebra is free over it of
constant rank independent of $x$. Thus the determinant ratio
there is identically one. At each remaining nonidentity
corner eliminate after the last zero as before, now with
the two monics through that variable and their actual degrees.
This recovers exactly the determinant ratios and derivatives
on the shorter prefix. Equation \eqref{intp:derivative} still
applies at ones. This proves the asserted identification for
all the earlier departures. In using unreduced expressions
through $X_i$ on the inner side, the reduction respects the
bounds just used. In detail, the first test relation at
order $m$ is evaluated with the reference weight for $X_i$,
which is at least $D b_{\Gamma_i}-m$. Its initial after
reduction is the nonzero evaluation above. Thus subsequent
division in the inner slots loses none of this weight.

There is a fixed precision $J_0$ for comparing the values in
\eqref{intp:exterior} after equating the degree contributions.
Indeed if $G/G'$ at ones differs from one by relative weight
$>J_0$ at $t$, first reduce the difference of the ordinary
polynomials, dividing by the common shifted unit. Evaluation
on $P_+$ and $P_-$ respects the bound since their orders are
smaller. Thus $S_{G/G',{\bf1}}(1)-1$ has degree $>J_0$.
Choose $J_0$ larger than the first cut, $t$, and the opposing
character bounds. The repeated action, the additive term
and the opposing unit values are all trivial on this error.
The choice does not involve $r$ or any product lengths.

Choose generating orders $t<s_*<s'<s''<\sup J$ with fixed
gaps. At $s'$ and $s''$ use the two congruences, so the
vectors $(1,W-s')$, $(1,W-s'')$ in integral units have
determinant prime to $p$. With the target $G$ of degree
$n$ associate $(n/D,\nu(G(\Gamma)))$ in these units.
The second coordinate is integral. If $D\mid n$, multiply
the target vector by the absolute determinant and express
it integrally using the two vectors. Otherwise $c_0=1$
by hypothesis and we use just the second coordinate,
multiplying by a nonzero prime-to-$p$ second coordinate
of a probe. The same prescription with just the second
coordinate works for any $n$ when $c_0=1$. Move the negative
powers to the other side. The two products have the required
degree contributions and equal low weights at $s_*$. Add
a probe of the same larger order to each side with unit
multipliers chosen to make their initials equal. This is
possible since the low residue field is the ground residue
field.

In the quotient by $f^M$ at weight $s_*$ the ratio now
differs from one by positive weight. Write $a=uL$ for a
low term of weight $W-s_*$. Every such ratio is a product
in this quotient of the form
\[
             \prod_{\omega}
              \frac{Y+\omega a+H_\omega}{Y+\omega a},
   \qquad \nu(H_\omega(\Gamma))>W-s_* ,
\]
using $M$ distinct nonzero residue lifts. In the graded
quotient, after scaling by the low unit $\operatorname{in}(a)$,
the derivative is the expansion of
$\sum_\omega H_\omega/(Y+\omega a)$ through power $M-1$.
Its matrix is Vandermonde in the inverse residues up to
unit factors. Thus we lift successively on each positive
grade. Clear denominators. The two products agree modulo
$f^M$ and their common weight at $s_*$ is attained on
the low term. Hence their relative difference at $t$ has
weight at least $M(s_*-t)$. Choose this $>J_0$. All added
factors are probes, so the target raised to a prime-to-$p$
power has value one. This gives the assertion by primarity.

At the line reference take two distinct integral probe orders
with difference prime to $p$ in place of the two congruences.
In particular the same argument keeps the degree character
even here. Alternatively write $\Phi_0=\Phi c_0^{-\deg}$
and $A$ for its character on constants. For $N=|k_F|-1$
sufficiently large the split polynomial $X^N-u^N$ at
$\nu(u)=-s_*$ agrees with $-u^N$ at $t$ through $J_0$.
Thus $c_0^N A(-u^N)=1$. Vary the unit in $u$ and use two
orders one or two grades apart. Since $p\nmid 2N$, $A$
is trivial on all scalars and $c_0=1$. For a target $G$,
$N>\deg G$, the polynomial $X^N-u^NG/G(0)$ also splits
into probes by the simple roots after scaling by $u$.
Its comparison with $-u^NG/G(0)$ proves the same result.

\end{proof}

\subsection{Integral products and exact valuation equations}

\begin{lemma}[Integral relations]\label{intp:duality}
Fix a finite list of columns satisfying the preceding hypotheses.
Allow arbitrary finite $p$-power unramified variations on the
probe rows. Assume the vectors of probe values after setting
the field character equal to one on a chosen uniformizer have
bounded exponent. Then the target vector is an integral product
of finitely many actual probe vectors.
\end{lemma}
\begin{proof}
Write $A=\mu_{p^\infty}$. On a finite product $A^l$ the
homomorphisms to $A$ have exponents in $\mathbb Z_p^l$ by
restriction to each finite root group. An element outside a
subgroup is detected by such a homomorphism trivial on the
subgroup. Indeed map the cyclic group of its image in the
quotient faithfully to $A$ and extend by divisibility.
An annihilating vector of exponents satisfies all valuation
equations exactly by the unramified variations. The rows of
these integral equations generate a finitely generated lattice
in $\mathbb Z^l$. By Smith reduction its kernel over
$\mathbb Z_p$ is the closure of the integral kernel. Thus we
can approximate by an integral vector satisfying all these
equations and giving unchanged values on the normalized probes
and at the target, by the exponent bound. It annihilates the
full probes and hence the target by
Proposition~\ref{intp:propagation}. This proves the assertion.
\end{proof}

\begin{lemma}[Bounded exponents for a finite list]
For fixed columns and bounded depths and degrees,
\eqref{intp:entry} satisfies the bounded exponent hypothesis.
\end{lemma}
\begin{proof}
The positive
units to any fixed precision have bounded exponent by successive
$p$-th powers, and the pole orders in the additive arguments
are bounded. The opposing characters and constants have fixed
finite primary orders. On a fixed field the actual probes
modulo unramified characters form a finite set by
Proposition~\ref{split:count} and Lemma~\ref{split:torsor},
retaining all residue characters.
\end{proof}

\begin{definition}[Data for interchanging the two intervals]
To compare $X$ with $Y$, take an auxiliary
interval of rows $X_i$ and a second interval of columns $Z$.
Require the following data.
\begin{enumerate}
\item On the arithmetic side the rows of $X,X_i$ against the
columns $Y,Z$ and the unramified translates of $Z$ are given
over the inducing field by \eqref{intp:entry}, with $X_i$
supplying all probes and $X$ the target of
Proposition~\ref{intp:propagation}.
\item On the original field the comparisons with all $Z$
are known, and so are those of $X_i$ with $Y$. Upon reversal
the split columns $Z$ supply all probes, with $Y$ the target
on that side and the split entries for $X,X_i$ fixed opponents.
Require the hypotheses of Proposition~\ref{intp:propagation}
also for this use, with $c_j=d_*=1$.
\end{enumerate}
\end{definition}

In particular the order of the intervals on each side,
purity of the induced auxiliaries and existence of all the
indicated comparisons are inputs.

\begin{lemma}[The full rank in an induced comparison]
For cyclic induction, direct sums and unramified orbits
the arithmetic expression \eqref{intp:entry} uses the full ranks,
also when changing the additive character.
\end{lemma}
\begin{proof}
For a cyclic induction
\eqref{ram:adj} gives the arithmetic calculation on the first
side, including the trace scale. For a sum use the product,
and for an unramified orbit in Lemma~\ref{ram:blocks} use
the factor of one member over its orbit field. The induction
constant is one by the same argument as in \eqref{ram:adj}.
The varying entry lifts there by \eqref{split:norm}, so its
field argument after norm is the full monic of the opposing
algebra by restriction of scalars. The other evaluation uses
$G$ over the orbit field, and the additive traces compose.
This gives \eqref{intp:entry} with full ranks, including in
the change of additive character.
\end{proof}

\begin{proposition}[Interchanging the two intervals]\label{intp:reverse}
Under these hypotheses the desired primary comparison follows
if the exponents of unramified variation on $Z$, with a common
orientation sign suppressed, have either of the forms
\[
\begin{array}{c|cc}
                &X&X_i\\ \hline
 \textup{(a)}   &a\,b(Z)&b(Z)\\
 \textup{(b)}   &d\,b_X&d\,b_i .
\end{array}
\]
All displayed factors are integers. In \textup{(a)} require a
nonzero $b(Z)$, and in \textup{(b)} require $d\ne0$ and a
fixed auxiliary with $p\nmid b_*$. In \textup{(a)} the final
sum of multiplicities is $a$.
\end{proposition}
\begin{proof}
First take one representative of every $Z$ modulo unramified
twists and include $Y$. Choose one auxiliary $X_*$ as above,
and $p^N$ killing its primary values on this finite list.
Only now adjoin one translate of one $Z$ by a character of
order $p^{N+c}$, with $c=v_p(b(Z))$ in (a) and $c=v_p(d)$
in (b). Apply Lemma~\ref{intp:duality} on the enlarged list.
For the resulting multiplicities $n_i$ the extra coordinate
gives respectively
\[
      a-\sum n_i\equiv0\pmod {p^N},\qquad
      b_X-\sum n_i b_i\equiv0\pmod {p^N}.
\]
In (a) add $a-\sum n_i$ signed copies of $X_*$. In (b)
raise the relation to $b_*$ and add $b_X-\sum n_i b_i$
such copies on the right. Both operations preserve every
original coordinate. The variation identity is now exact on
every probe, so the relation holds for all its translates.
The resulting exponent of $X$ is prime to $p$.

Transfer the relation on those probes to the split side.
Reversal inverts the primary part by the functional equation,
since evaluation at $-1$ has order dividing two. Apply
Proposition~\ref{intp:propagation} in the other variable.
Substitute the known comparisons of all $X_i$ at $Y$ and use
the arithmetic relation at $Y$. Cancellation of the prime-to-$p$
exponent proves the assertion.
\end{proof}

\subsubsection{Rank and divisibility}
Write $m=qD$ for
the upper rank, $q\ge p$ a power of $p$. In each case take
the source order $u_0$ and the order $L\ne u_0$ of the intended
opponent at the indicated upper reference of degree $D$.
Use upper intervals $I,J$ in one of the orders
\[
          u_0<I<J<L,\qquad L<J<I<u_0 ,
\]
strictly below the last cut and as close to $u_0$ as necessary.
Take $X_i$ of order $u_i\in I$ and $Z$ of order $j\in J$.
The lower row interval is the inverse image of $I$ under the
indicated correspondence of orders. These checks assume the
required aligned comparisons, in particular divisibility of
the ranks continuing each reference. Write $A$ for its upper
adjoint conductor, so $A=-W$ when identifying the two orders.
In the first ordering the lower insertion is (i), then the
upper one is (ii). In the second the insertions are reversed.

\begin{lemma}[Ranks for the two insertions]
Assume the aligned comparisons and the rank divisibilities just
specified. In the three cases below the induced rows and columns
satisfy the exponent conditions of Proposition~\ref{intp:reverse}.
The conclusion concerns the primary part of the central value.
\end{lemma}
\begin{proof}
\begin{enumerate}
\item For $q>p$ suppose restriction of the upper reference is
pure of degree $D$ after translation, with twist distance
$c<u_0$. By \eqref{ram:sum} and \eqref{ram:mean} the lower
orders above $c$ are $v=pu-(p-1)c$, and at or below $c$
they are bounded by $c$. Assume $k'=pu_0-(p-1)c$ is below
the lower last cut. The lower probes have rank $D$, their
pure inductions have rank $pD\le m/p$. The exponents in the
first ordering are $q(A+j),p(A+j)$, giving (a) with $a=q/p$.
In the second use (b) with $d=1$, $b_X=q(A+u_0)$ and
$b_i=p(A+u_i)$. The latter is $pA+v_i+(p-1)c$, congruent
to $v_i+A_{\rm low}$ modulo $p$ by the adjoint formula
preceding \eqref{ram:sum}. Thus one of the two lower slots
gives a unit, even without a prescribed congruence for
$A_{\rm low}$.
\item Suppose $q=p$, $N=D/p$, and the upper reference is
induced from a degree-$N$ entry $Z_0$ with conjugate orders
$d_0>0$ over it. Put $R=(p-1)k$ for the step of break $k$.
Assume $u_0=d_0+c$, $a_0=d_0+c/p$ with $c>0$, and use
probes at $v$ near $a_0$ with $d_0<v$ below the lower cut and
pure inductions. Mackey decomposition
and Swan induction give
\[
 \begin{aligned}
 A&=pA_{Z_0}+DN R+(p-1)d_0,\\
 u_v&=pv-(p-1)d_0,\qquad
 A+u_v=pD_v,\quad D_v=A_{Z_0}+N^2R+v .
 \end{aligned}
\]
Indeed the conjugate contributions to the adjoint are
$A_{Z_0}+d_0$ and the $p$ pair contributions for the probe
are $A_{Z_0}+v$. For an arbitrary opponent the mean order
over $Z_0$ after restriction and translation is
$a_0+(L-u_0)/p$ by \eqref{ram:adj} and Swan induction.
If one order exceeds $d_0$ all are equal by conjugacy and
Lemma~\ref{ram:metric}. Otherwise all are at most $d_0$.
Thus the intervals separate even if restriction is reducible.
The lower probes induce at rank $D=m/p$. In the first
ordering use (a) with $a=p$, $b(Z)=A+j$. In the second
use (b) with $d=p$, $b_X=A+u_0$, $b_i=D_{v_i}$.
Here $A+u_0=p(A_{Z_0}+N^2R+a_0)$ is integral,
since the inducing source has rank $D=pN$ and
its order $a_0$ at $Z_0$ has denominator dividing $p$.
The two congruences give a unit among the $D_{v_i}$ for
$N>1$. Only the valuation congruence was divided by $p$.

For $N=1$ translate by the inducing line. Suppose
$0<c<pk$, so $d_0<a_0<d_0+k$. For $d_0<v<d_0+k$ a
line perturbation of order $v$ changes its conjugate
quotient by a character of order at most $\max(0,v-k)$.
Indeed for a nonidentity step automorphism $\sigma$ the
quotient $\sigma(x)/x$ has grade at least $j+k$ on
principal units of grade $j$, and at least $k$ on a
uniformizer. The positive order $d_0$ of the original
quotient therefore persists. Restore the original inducing line before induction. The inductions
are pure since their conjugates on wild inertia are distinct.
Use $D_v=R+v$, taking an allowed $v$ with $p\nmid R+v$.
The line version of (ii) includes the constant $c_0$ from
the trace scale. For $L$ beyond the upper last cut the first
ordering gives exact signed degree zero and the earlier
departure calculation applies without a half bound.
\item Suppose the upper reference is induced from degree
$r=D/p$ and that on an interval above $u_0$ the induced
probes of degree $D$ have order $u_v=v$. Assume that on
restriction the upper probes have one matched order $j$
and all other orders above $J$, and every constituent for
$Y$ is above $I$. Use only the first ordering. This includes
$r=1$ with the conjugate translations retained separately.
The exponents are $q(A+j),A+j$, giving (a) with $a=q$.
The signed degree is again zero.
\end{enumerate}

For clarity, consider also the line predecessor after
a common twist when $D=pN$, $p\nmid B$, and the upper
reference has slope $B/D$, $A=(D-1)B$. Suppose in the
second calculation that
\[
          d_0=B-Dk>0,\quad 0<c< Dk,\quad
          b=B-NR=d_0+Nk,\qquad
          A_{Z_0}=(N-1)b .
\]
If $N>1$, then $p\nmid b$. When $Z_0$ has slope $b/N$,
every test of order $<b$ has this slope, since distinct
slopes give the larger slope as normalized pair conductor
and $(A_{Z_0}+b)/N^2=b/N$. Its rank is divisible by $N$.
For the degree-$N$ probes the slope $b/N>k$ gives sole
induced slope $B/D$ by upper numbering, since
$(b/N+R)/p=B/D$. The denominator $D$ forces purity by
Lemma~\ref{ram:blocks} and integrality of Swan over the
unramified orbit field. Both $D_v\equiv v-b$ and
$A+j\equiv j-B$ are units on the indicated slots.
The same slope argument gives the upper rank divisibility
below $B$.

In the first calculation suppose further that the lower
last cut is $A'=p(d_0+c)-(p-1)c$, with the preceding
translated line when $N=1$. Then $A'\equiv c$ and
$p(A+u_i)\equiv v_i-c$ modulo $p$. If $p\nmid c$, these
are units on both lower slots. A sufficient condition for
purity here is that the lower tensor with the restricted
reference have sole break strictly above the step break.
Indeed its induction is the tensor of the induced probe
with the dual of the upper reference, and has a single
positive break by upper numbering and conjugacy. Its rank
is a power of $p$ and its Swan is prime to $p$, so its
break has denominator equal to its full rank. In particular
the induced probe cannot split as in Lemma~\ref{ram:blocks},
even after unramified extension, since each smaller tensor
summand would have the same break. For rank divisibility
below $A'$ it suffices that the restricted reference have
a primitive test of degree $N$ at $A'$. In fact the
normalized pair conductor against this test then has
denominator $DN$, and any closer constituent has the same
normalized conductor by Lemma~\ref{ram:metric}. These
conditions do not assert that such references or such
cyclic steps exist.

The first calculation also has a use with $q=p$ when
the necessary auxiliary comparisons have already been
obtained independently. The same mean and the same
exponents apply, now with $a=1$ in case (a).
The lower probes still have degree $D$, but their
inductions have degree $pD=m$. In particular the
comparisons of these inductions with $Y$ must be supplied
even when $Y$ has degree $m$. The unramified adjustment
creates no additional row at that degree.

In the three rank ranges originally stated the exponent formulas follow from
$S$ at separated orders by Lemma~\ref{ram:metric} and the
definition of $a_T$. The arithmetic inducing source has
degree $m/p$. When $Y$ is smaller than $m$, every required
lower comparison has ranks at most $m/p$, including possible
equal degrees. For $Y$ of degree $m$, a pure restriction
of degree $m$ is used only against entries of rank at most
$m/p$. In the other cases of Lemma~\ref{ram:blocks} all
constituents have degree $m/p$. Over the original field all auxiliary rows
and probes have smaller rank than $m$. Thus the last use
requires the strict comparisons at $m$ and no comparison of
two distinct degree-$m$ entries. For construction of a strict
row the required comparisons of $X$ with the upper probes
must already be available independently. This argument
recovers primary central values only. The spectral exponent,
tame representative, center and return from the preparation
must be checked separately.
\end{proof}

\section{Variation and specialization of products}\label{intp:spec}

Keep the mixed characteristic hypotheses and the slots of
\S\ref{intp:sec}. We record the amount of control on actual
characters needed for interpolation in a residue parameter.

\subsection{Variation through the half}

Fix $0<g<B$ and choose $\theta<g/2$ so close to $g/2$ that
\begin{equation}\label{intp:theta}
           3\theta>g,\qquad 2\theta+B>2g.
\end{equation}

\begin{lemma}[A quadratic prescription under tame extension]
For a single change at $g$ satisfying \eqref{intp:theta}, the
quadratic rule above $\theta$ transports by norm under every
tame extension with the bounds scaled by the ramification index.
\end{lemma}
\begin{proof}
For a single next change $C$ at $g$ use
\begin{equation}\label{intp:quadratic}
              \lambda_C(1+y)=V(C,y)\qquad(\nu(y)>\theta).
\end{equation}
The same rule is available at a single change of unchanged
degree at $j<g$ near $g$. This follows from
Lemma~\ref{split:half}, taking $\theta<j/2$ in the latter
case. The rule transports under tame extension with the
scaled bounds. Indeed lift $1+xy$ in the reduced variables
of \eqref{ssep:slots} on the new field, and take the product
of its conjugates. The coefficients of this product descend
in the free algebra. At ones the multipliers commute, and
at a first zero take the determinant over the earlier field.
The terms through degree two of the logarithm add in the
first trace and in each of the weighted determinant traces
in \eqref{ssep:projectionvalue}. The latter assertion
follows by taking the trace of the commutator of the two
linear terms over the earlier field. The additive terms
therefore descend by trace, and the determinant arguments
by norm, using \eqref{split:norm}. The degree estimates
follow by monic division as for \eqref{ssep:degrees}.
At ones and $x=1$ this product is the actual norm of the
unit. No residue degree has been divided out.
\end{proof}

\begin{lemma}[Correction at and below the half]
If the strict rule holds above $g/2$ and the last proper
critical depth is at least $g$, changes to the last column
at the retained grades impose \eqref{intp:quadratic}
without disturbing the higher grades.
\end{lemma}
\begin{proof}
Suppose the strict
rule above $g/2$ is already in force on its field and the
last proper critical depth is at least $g$. At a retained
grade $i\le g/2$ the discrepancy after correction of the
higher grades is a character on the additive grade. An edit
$U$ of the last column of order $i$ pairs with the multiplier
$y$ by $\tr(Uy)$. This takes the last coordinate
of the product of the column vector and the field element.
The pairing on opposite grades is perfect by division in
the graded field, as in Proposition~\ref{split:centered}.
The old entry can be kept by the argument preceding
Lemma~\ref{split:variations}. In fact matched multipliers
$y',y$ of degree $a$ after and before this edit differ by
degree at least $a+g-i$. This follows by expanding the
reduced monomials in the edited matrix, each replacement
gaining at least $g-i$ by the successive relations.
For $a\ge i$ their unit quotient has increment of degree
at least $g$. Divide out the actual strict action on that
quotient. The $\theta_\Gamma$ terms cancel, the linear
trace cancels the change of multiplier, and products of
that change with another increment have degree $>g$.
The only remaining change is the pairing with $U$, trivial
above $i$. Descend through the finitely many grades. An
edit strictly below an attained half cannot change its
functional. The scalar of a new uniformizer is always read
in the original extended action.
\end{proof}

\begin{lemma}[Opposite variations through the half]\label{intp:odd}
Use a single change $C$ of relative degree $r$ and order
$g$ with monic $P$, and a degree-$D$ column $A$ of monic
$G=Y+E$ of order $j<g$ near $g$. Assume the prescriptions
\eqref{intp:quadratic} and the separated presentations at
$g$. Let $x$ be a variation of the field scalar of $A$ of
order $t<\min(B/2,g-\theta)$ in the given units. Write $R(x)$
for the primary ratio of \eqref{pair:central} with $A$ first
and $C$ fixed in the dual position, after this variation.
Then
\begin{equation}\label{intp:oddformula}
                  R(x)/R(x^{-1})=[x(P(A))^{-2}]_p .
\end{equation}
\end{lemma}
\begin{proof}
For $t<g/2$ the prescriptions at separation already agree
and the assertion follows by division. Otherwise put
$z=g-t>\theta$. We have $2z>t$ and $3z>g$. On increments of
degree $\ge z$ the character $x$ is additive, hence of the
form $\psi_F(\tr(Uy))$ for a last column $U$
of order at most $t$. Lift successively from the top grade
by the perfect pairing just described. For $v=1,-1$ use
\[
        A_v=A+vU,\qquad G_v=G+vH,\qquad
                 \nu(H(\Gamma))\ge W-t .
\]
The characteristic polynomial changes linearly by the last
column formula. The variation $x^v$ uses the old action
multiplied by its field character extended trivially over
the weak part, since $t<B/2$. The edited coefficient keeps
this varied entry. On matched multipliers of degree $a\ge
g/2$ the change has degree at least $a+B-t$ by the same
estimate, now with the critical bound $B$. The quotient
is strict, and $a+B-t>g$ by \eqref{intp:theta}. Its common
action cancels and the linear pairing realizes $x^v$, with
the square against the edit invisible. On the remaining
earlier generators there is no change, since their grades
are at least $B/2$. Thus the centered presentations at
the separation are valid with these edits. In particular
the relative symbols have not changed.

Use the two matrix quotients
\[
   L_v=G_v(C)G(C)^{-1},\qquad
   J_v=P(A_v)P(A)^{-1}.
\]
In the deformed algebras \eqref{ssep:slots} take $L_v$ as
multiplication by $(Y+E+vH)/(Y+E)$ on $P$. For $J_v$ use
multiplication by $P$ on the varied column, divided on the
right by that on the original column. Make the substitution
$Y=-E-vH$ in the numerator even at a zero last flag.
Both matrices have the bounds \eqref{ssep:degrees} in $v$
with $I=z,\rho=0,t$ there replaced by $g$. Indeed $Y$
dominates $E$ on the source, while the constant low block
of $P$ dominates on the column. Each insertion of $H$ costs
at least $g-t$ and all flag costs are additional. The two
constant matrices used for division have invertible initials
with their respective shifts.

For clarity about the nonunit argument, let $J_v^0$ use
the same changed substitution in $P$ evaluated in the
\emph{old} column algebra, divided by $P(A)$. The quotient
$J_v(J_v^0)^{-1}$ starts at degree $B-t$, since changing
the low evaluation requires a last flag in addition to an
edit. It is in the old strict group. Indeed the variation of
the evaluation commutes with $A$ up to degree $-t$ by
$[A,P(A_v)]=-v[U,P(A_v)]$, after dividing by the shift
$P(A)$. Use $B-t>t$ and the strict test following
\eqref{split:crit}. Its value uses the common strict rule.
The old shift $P(A)$ contributes $x^v(P(A))$ in the varied
action. The two shifts differ by the scalar action of $J_v$,
so have the same symplectic action and the same normalized
implementer by the trace and order normalization after
\eqref{split:relation}. The further variation on $J_v^0$
is even in $v$ at $v=\pm1$, since its terms of degrees
$\ge2$ have grade $\ge2z>t$. For the unvaried evaluation
of $J_v$ we may use \eqref{intp:value} with $A$ in place
of $C$. Indeed combine \eqref{intp:quadratic} on $J_v^0$
with the strict rule on the quotient. The omitted mixed
products have grade at least $B-t+z>g$. For $L_v$ use
\eqref{intp:quadratic} directly.

Apply \eqref{ssep:projectionvalue} to these two evaluations.
Every determinant at a first zero agrees as a function of
$v$ by the last-zero resultant calculation in
Lemma~\ref{ssep:resultant}. In particular all determinant
characters cancel before truncation. Their first derivatives
give identical weighted traces at these corners. In the
remaining phase terms of degree two are even. The linear
term vanishes by \eqref{ssep:log}, which here reads
\[
       \tr(A\dot J)-\tr(C\dot L)
                            =rD\tr U .
\]
The right side is the derivative of the additive phase.
All terms of degree at least three are invisible by
\eqref{intp:theta} and the flag gains in
Lemma~\ref{ssep:projection}. This leaves just the inverse
square in \eqref{intp:oddformula}.
\end{proof}

\subsection{Functions of residue parameters}

Fix the ramification grids and finite precisions, then let
the residue fields grow through unramified extensions.
A digit function has bounded degree if it is the restriction
of a polynomial in residue coordinates over $\mathbb F_p$
of total degree bounded independently of the residue dimension.
Use arbitrary $\mathbb F_p$-bases. For primary values use the
digits of their exponents relative to a primitive root in a
fixed $\mu_{p^N}$. All assertions of boundedness below concern
fixed lengths. They need not be uniform as the ramification
grid is refined.

\begin{lemma}[Operations of bounded degree]\label{intp:digits}
At fixed precision and bounded pole orders the following
assertions hold for digits of bounded degree.
\begin{enumerate}
\item Arbitrary sums, bounded products, fixed shifts and digit
extraction preserve bounded degree. So do products of principal
units of uniform positive gain and inversion about a fixed
invertible initial, also in filtered matrices.
\item Evaluation by fixed characters and recovery from all
character values preserve bounded degree on principal units.
This includes additive evaluation on a fixed interval of grades
and character evaluation on a fixed strict matrix group with
additive filtration quotients.
\item In large residue dimension a primary identity extends across
a bounded number of exceptions if both sides extend with bounded
degree. The assertion iterates in independent variables with
uniformly bounded exceptional sets in each fibre. On a product,
separate bounds in two variables give a joint bound.
\end{enumerate}
\end{lemma}
\begin{proof}
In Witt addition the coordinate of index $j$ is homogeneous
of weight $p^j$ when the inputs of index $i$ have weight
$p^i$, independently of the number of summands. This follows
from the triangular ghost polynomials. For completeness,
integrality in the recursion follows by applying the
substitution $T\mapsto T^p$ on all indeterminates to the
preceding ghost identity. Each integral polynomial $P$
satisfies $P(T^p)\equiv P(T)^p\bmod p$, and raising this
congruence to $p^a$ gives congruence modulo $p^{a+1}$.
Subtracting the preceding identity after substitution thus
leaves a numerator divisible by $p^j$. The same argument
works for a product of ghost polynomials. Frobenius and
its inverse on the residue spaces are linear. A power basis
over the unramified ring and reduction by an Eisenstein
relation of fixed degree give the assertions for uniformizer
digits. One reads a residue, subtracts its lift, divides
by the uniformizer and repeats a bounded number of times.
This works also for integer exponents modulo $p^N$.

In a product of principal units only a bounded number of
increments in each term survive. Expand before summing.
The same proof works in a fixed matrix size, preserving the
order of the factors. Inverse series terminate to the required
precision. A varying exponent with bounded-degree digits
modulo a fixed annihilating power of $p$ is allowed on a
principal group. Indeed each digit lies in $\mathbb F_p$,
so a function of a bounded number of such digits has degree
bounded by interpolation. A $p$-th power strictly raises a
positive integral unit grade, giving a common exponent at
fixed precision.

For (ii) choose lifts of a residue basis over $\mathbb F_p$
at every grade. Read its coordinates and divide by the
ordered product of the lifted generators to these digits.
The number of grades is bounded, and (i) applies even when
the number of generators is unbounded. In the matrix case
extend each coordinate functional from the subspace to the
ambient grade. Sum the resulting character exponents. The
additive version uses the same divisions in additive notation.
For decoding, take each linear functional on the current unit
grade as a character and extend it to the finite abelian unit
quotient. Read all its digits, divide out the recovered lifts
and continue. Bounds are uniform in these choices.

For (iii) reduce the polynomials modulo $X_i^p-X_i$.
The unique reduced indicator of zero in dimension $d$ is
$\prod_i(1-X_i^{p-1})$, of degree $(p-1)d$. A nonzero
function supported at most at $l$ points could be reduced
to a single point by multiplication by at most $l-1$
separating affine forms. This proves the assertion, including
the successive version. For the last claim take the evaluation
subspace of bounded degree on each parameter set. Extend
a basis of each subspace to a basis of all functions.
A matrix whose rows and columns belong to the respective
subspaces lies in their tensor product. Its total degree
is bounded by the sum of the two bounds.
\end{proof}

\begin{corollary}[Extension on a single field]
Under the uniform bounds of Lemma~\ref{intp:digits}, a prescribed
character with bounded-degree digits on high units of a totally
ramified field with fixed slot initials extends with bounded-degree
digits on arguments of fixed weight and initial. Its value at the
origin may be prescribed compatibly.
\end{corollary}
\begin{proof}
All the operations in (i) also apply in varying monic
quotients of fixed size with bounded-degree coefficients
and uniform reduction bounds. Division uses the reduced
slot basis, and an inverse of given shift uses the inverse
of its fixed graded matrix followed by a geometric series.
We use no inverse of an arbitrary varying residue. For a
single totally ramified field with fixed slot initials, take
a fixed low expression for a uniformizer. Extend a prescribed
character of bounded degree on the high units downwards one
grade at a time. On a lifted basis element $v$ assign a
$p$-th root of the value on $v^p$. This makes a character
since the group commutes and the basis is independent modulo
the next grade. A section of the power map on bounded
exponent digits has bounded degree. Multiply the chosen
root by a constant in $\mu_p$ to give the required value
at the origin. The decoding by basis lifts just proved
shows bounded degree on the enlarged group. On the
uniformizer and residue lifts use the prescribed constants
at the origin. This gives actual extensions with control
on arguments of fixed weight and initial.
\end{proof}

\subsection{A product of nearby fields}

We give the conditions for applying this calculation to
products whose individual factors need not have polynomial
digits. A monic $P_z$ of fixed degree $qD$ has bounded-degree
digits in the low basis times $1,Y,\ldots,Y^{q-1}$. At
generic parameters assume it factors into single changes
of relative degrees $q_i$, with $\sum q_i=q$ and pairwise
distinct orders $g_i$ satisfying $|g_i-g|<\delta$. Here a
single change has its split powers norm, with the equality
at the constant block and the primitive binomial initial of
\S\ref{split:prescribed}. At zero allow a single primitive
change or a power of a single change, with the same
bound on its distance in order from $g$. Require
\eqref{intp:quadratic} on the indicated factors with a common
threshold $a$ satisfying \eqref{intp:theta} in place of
$\theta$, and take $\delta$ sufficiently small in terms of
all strict margins. At a power use the specified character
on every diagonal copy.

\begin{lemma}[Multiplication in the product basis]\label{intp:product}
In the product basis at weight $g$ write $C$ for multiplication
by $X$. On an increment $y$ whose component degrees are
$\ge I>a$ with fixed surplus and satisfying
\eqref{intp:margin} at $g$, the product of the actual
characters at $1+y$ equals $V(C,y)$. At a repeated origin
require the degree bound in the product basis itself.
The result has bounded-degree exponent digits on bounded-degree
inputs.
\end{lemma}
\begin{proof}
The change from the product basis to the direct sum costs
at most $O_q(\delta)$ in both directions. Evaluation has this
bound by the factor weights. Conversely divide a component
by the product of the other monics evaluated on it, take its
representative of smaller degree, multiply by those other
monics and sum. Each division costs exactly the negative
of the sum of the opposing weights
$q_j(W-\max(g_i,g_j))$ by distinctness of orders.
The multiplication restores the shifts up to $O_q(\delta)$
by low division. Both companions differ from their repeated
$\Gamma$ by degree at least $-g-O_q(\delta)$ by the last
column description. Lemma~\ref{intp:frame} therefore proves
the formula. At a repeated origin use successive powers of
the single monic in place of the corresponding powers of
$Y$. The monic triangular changes in both directions cost
$O_q(\delta)$ by the coefficient bounds. In that basis the
operators are triangular with identical diagonal copies.
The repeated shears contribute one and the trace adds,
giving the claimed diagonal action. Finally evaluate the
fixed repeated $\theta_\Gamma$ by the matrix assertion of
Lemma~\ref{intp:digits}. The remainder is a trace in fixed
size matrices.
\end{proof}

\begin{lemma}[Extension on a product]
Under the hypotheses of Lemma~\ref{intp:product} and with the
thresholds separated by more than the basis loss, the prescribed
product action admits a compatible extension on positive units
with bounded-degree digits and the given value at zero.
\end{lemma}
\begin{proof}
Take $h=g+2\delta<B$ and use the fixed filtration
$\mathcal F_s$ of degree $\ge s$ at $w_h$ on representatives.
This is a multiplicative filtration since reduction by $P_z$
respects the bound at $h$. Choose
\[
                  a<T_1<T_2<g/2
\]
with the gaps large compared with the change of basis loss.
On $1+\mathcal F_{T_1}$ take the prescribed product action.
It has bounded-degree digits by Lemma~\ref{intp:product}.
Extend down to $1+\mathcal F_{0+}$ by the preceding basis
construction, imposing the actual product value at zero
at each step. The argument at zero works also with a
kernel on passage to diagonal components.

Adjoin the low representative of a prime of the reference
field and the residue roots of unity with their fixed product
values at zero. At each generic parameter this prescription
is compatible with the individual prescriptions on component
units of degree $>T_2$. Indeed membership in those units
forces zero prime exponent and residue one. The inverse
change of basis then puts the increment in $\mathcal F_{T_1}$.
The combined group contains a product of open unit groups,
so its character extends to the full product of multiplicative
groups. One can take finite values since the original values
are finite and the quotient is finitely generated. The
individual characters so obtained are prescribed above $T_2$.
Only their product on the chosen subgroup is used. In
particular a fixed low shift is handled by its prime power,
residue and a positive error in the fixed filtration. On
extended fields use the norm before evaluating, by
\eqref{split:norm}. After removal of the fixed shifts the
norms are products of conjugate positive errors with fixed
gain. Lemma~\ref{intp:digits} applies irrespective of the
number of unramified conjugates.
\end{proof}

\begin{corollary}[Polynomial dependence of the comparison]\label{intp:polynomial}
Take the above choices with fixed total rank and a fixed
generic parameter $z^o$. Assume the actual separated probes
throughout an interval between $h$ and $B$ are available,
with the hypotheses of Proposition~\ref{intp:propagation}(ii)
for a fixed farther opponent. Then the primary central value
against that opponent divided by the value at $z^o$ has
bounded-degree exponent digits, including the prescribed
origin. One can use the same conclusion in two variables
if the hypotheses hold separately upon fixing the other
variable, with uniform bounds and gaps in each direction.
\end{corollary}
\begin{proof}
Work first at conductor one. At a probe the field argument
on the moving product has fixed low initial with positive
relative error at $h$. At the probe coefficient the ratio
of product monics is principal, by the leading power. The
sum of traces is the trace on the product quotient. Thus
the assertion holds on the probe family, with a common
$p^N$ killing all normalized values. Indeed the variation
of an unramified probe character cancels by equal ranks and
orders, and the common prime shift on the moving product
has the same prescribed product value at both parameters.
All remaining unit grades and additive pole orders are
bounded independently of the residue enlargement.

View these vectors as functions on the finite parameter
set. An integral relation on every probe gives a relation
of signed degree zero by including the normalizing vector
at $z^o$. Reverse the pairs and apply
Proposition~\ref{intp:propagation}(ii). Thus the relation
holds also on the exterior vector. In particular $p^N$
kills that vector by testing one coordinate at a time.
Finite character duality modulo $p^N$ now puts it in the
subgroup generated by the probe vectors. Sums of arbitrarily
many exponent digits have bounded degree by
Lemma~\ref{intp:digits}, regardless of the resulting integers.
Restore a trace scale by the determinant on the fixed ground
shift, which is covered by the product prescription. In two
variables use reversal for the second direction and normalize
on the two axes through a fixed generic pair. The axis values
are covered by the one-variable calculation. Apply the tensor
product assertion of Lemma~\ref{intp:digits}. The presentations
for the two directions may be different.
\end{proof}

\subsection{Recovering a monic from actual comparisons}

\begin{definition}[Relative weight]
For a polynomial $H$ of degree bounded by $rD$, its relative
weight at $s$ is $w_s(H)-r(W-s)$.
\end{definition}

Suppose $F_z$ is the product of the actual monics on one
side of a known comparison at the generic parameters, with
orders $g_i$ as in Lemma~\ref{intp:product} and weighted
mean $g$. Put $q=\sum q_i$. Fix
\[
      g/2<\beta_0<\beta<B/2,\qquad
             3(g-\beta)>g,\qquad 2(g-\beta)+B>2g .
\]
Take $\delta$ small in all these strict margins. Choose a
test $A$ of order $j<\min g_i$ with
\begin{equation}\label{intp:denom}
 q(g-j)<\beta-\beta_0,\qquad
      \operatorname{denom}(j)>q
\end{equation}
on the original parameter grid. Take this further denominator
prime to $p$. The test can be chosen before the spread. Use
\eqref{intp:quadratic} with enough surplus for
Lemma~\ref{intp:odd} at every $g_i$ for variations of order
$<\beta$.

\begin{lemma}[Recovery of the low coefficients]
Suppose tame tests give principal ratios of the evaluated
products. Assume each opposite variation relative to a fixed
generic $z^o$ is known from the other side with uniformly
bounded-degree digits. Then the digits of the low coefficients
of $F_z$ of relative weight $<\beta_0$ at $g$ have bounded degree.
\end{lemma}
\begin{proof}
Lemma~\ref{intp:odd} reads the square of each principal
character on $F_z(A)/F_{z^o}(A)$ up to the fixed orientation.
Squaring is invertible on the bounded primary group.
Lemma~\ref{intp:digits} recovers this ratio up to errors of
degree $\ge\beta$. Multiply first by the fixed denominator,
of weight $q(W-g)$ by the mean order and strict separation.
The difference is of ordinary degree $<qD$. The powers
$1,Y,\ldots,Y^{q-1}$ have distinct weight cosets modulo the
original low grid on the test by \eqref{intp:denom}. Within
each power the low monomials have distinct weights modulo
the ground grid. Read each graded coefficient and subtract
its lift before proceeding. The loss at $g$ is at most
$(q-1)(g-j)$, giving the claim. A mean differing from $g$
by at most $\delta$ is also allowed with the additional loss
$q\delta$ in \eqref{intp:denom}.
\end{proof}

\begin{remark}[The order after restriction]
For example, if restriction has the form \eqref{ram:sum}
with $0<c<g$, $k'=pg-(p-1)c$ below the lower cut, choose
$\beta$ close enough to $g/2$ that
\[
        \max(\beta,p\beta-(p-1)c)<k'/2<p(g-\beta).
\]
Both inequalities are strict at $\beta=g/2$. For a test near
$g$ having twist distance $c$, the mutual order after restriction
for a variation of order $t<\beta$ is at most
$t+(p-1)\max(t,c)-(p-1)c$ by \eqref{ram:sum} and
Lemma~\ref{ram:metric}, including $t=c$. When the lower
tests are aligned on one field below that half, the two
responses are then on a fixed field, with arguments given
by the lower monic ratio by \eqref{pair:central}. They need
not be inverse changes of character. This verifies the
bounded-degree hypothesis if that ratio has bounded-degree
digits and fixed initial. Establishing the lower alignment
and these strict comparisons is a separate requirement.
\end{remark}

\begin{lemma}[Independence at zero]
The recovered digits extend uniquely to zero in the given
degree bounds. Two families give the same value there if their
cross ratios satisfy the same hypotheses and the known side is
defined and equal to one at joint zero.
\end{lemma}
\begin{proof}
For large residue dimension the recovered digits extend
uniquely to zero within the degree bounds, by
Lemma~\ref{intp:digits}. To compare families require the
same hypotheses for the cross ratios, with the known side
defined at joint zero and giving the identity there. Decode
the evaluated ratio before projecting to coefficients.
For its multiplier use the second product evaluated to
the full precision $\beta$, itself recovered against a
fixed denominator. Thus the projected differences vanish at
joint zero through the asserted precision. This proves
independence of the value at zero under these hypotheses.
For nested unramified fields retain the smaller parameter
space on the larger field, with actual lifts. Restriction
of coordinates is linear, and the norm argument following
Lemma~\ref{intp:product} gives uniform bounds. First stabilize
on each ramification grid. For two grids take a common
refinement and a further detecting denominator, then enlarge
the residue fields. This order of choices does not require a
degree bound uniform over the refinements.
\end{proof}

\begin{lemma}[Descent of the coefficient class]
Assume the conjugate families agree at their known origins
on a Galois preparation of degree prime to $p$. If $qg$ is
prime to $p$ on the original grid and the leading low constant
is fixed of weight $q(W-g)$, then for sufficiently small spread
the descended class admits a primitive representative. Its
completion can be realized on the generic entries.
\end{lemma}
\begin{proof}
If conjugate families on a Galois preparation of degree prime
to $p$ satisfy this comparison and agree at their known
origins, the resulting coefficient class descends by averaging.
Assume $qg$ is an integer prime to $p$ on the original grid
and the leading low constant is fixed of weight $q(W-g)$.
Choose $q\delta$ smaller than the first positive spacing
of that grid including $g$. All coefficients have relative
weight $\ge-q\delta$ at $g$, by multiplication. On descent
no negative relative weight is possible. No intermediate
power has relative weight zero by the denominator of $g$.
The resulting primitive binomial therefore gives a total
field by \S\ref{split:prescribed}. Complete representatives
with zero tails and then add the constant error imposing the
desired full representative at zero.

We check that this completion can be made on the original
generic entries. For an error $E$ of degree $<qD$ and relative
weight $b\ge\beta_0$ solve
\[
       \sum_i D_i\prod_{j\ne i} F_j=E,\qquad \deg D_i<q_iD ,
\]
where $F_i$ are the current factors. Evaluate on each factor,
divide by the others, and take the low representative there.
These equations give the polynomial identity by coprimality.
By the opposing shifts in Lemma~\ref{intp:product} each
$D_i$ has relative weight $\ge b-q\delta$ at $g_i$ and
$\ge b-(q+q_i)\delta$ at $g$. Each unchanged $F_i$ has
relative weight $\ge-q_i\delta$ at $g$. Terms with two or
more changes thus have relative weight at least
$2(b-2q\delta)-q\delta$. For small $\delta$ this improves
$b$ by a fixed positive amount. Iteration gives exact factors
with the same initials. The order of each last column edit
is at most $g_i-\beta_0+q\delta<g_i/2$. Hence the entries
are retained. On an increment of degree strictly above the
edit order the change of its relative prescription is
invisible, by the quotient calculation before
Lemma~\ref{intp:odd}. For a threshold slightly below $g/2$
choose it above $g-\beta_0$ with fixed surplus before reducing
the spread. At the primitive origin use the actual strict
threshold, with no loss from a change of basis.
\end{proof}

\subsection{Correcting signed relations before specialization}

Two elementary constructions supply changes of a list without
changing its signed degree. They address different coefficient
algebras.

\begin{lemma}[Generators at a primitive specialization]\label{intp:generators}
Suppose the primitive field at zero has degree $m=qD$ and
$u=f(C_0)$ has integral field valuation $-w$ prime to $p$.
On a single primitive family with this fixed initial, the
norms of signed ratios of interior degree-$D$ test monics
arbitrarily near $g$ generate the principal units to any
fixed precision. The same assertion holds with no bound
on the absolute ramification.
\end{lemma}
\begin{proof}
For each integral field grade $i>0$ choose a large $r$ with
$rw\equiv i\bmod m$, and $b_r\in F$ of ground valuation
$(i-rw)/m$. Choose strictly increasing positive rational
$\epsilon_l$ of sum $i$ all as small as desired by taking
$r$ large. Use a sufficiently fine totally tamely
ramified extension, so that the degree itself is prime
to $p$. Keeping $b_r$ in the ground field, take $b_0=1$
and intermediate coefficients on this grid with
\[
                 m v_F(b_j)+jw=\sum_{l\le j}\epsilon_l .
\]
For this, approximate the intermediate partial sums on their
grids and define the final $\epsilon_l$ by differences,
preserving the strict inequalities. Both
$P=\sum_{j=0}^r b_j X^j$ and $P_-=P-b_r X^r$ split over this
grid. Indeed the successive valuations have strictly increasing
differences, giving width one sides with simple residual
roots, which lift by Hensel's lemma. Write their factors as
$1-\delta_l X$. At $X=1/u$ their increments have grades
$\epsilon_l$ and these factors are the ratios $(f-\delta_l)/f$
of orders $g-\epsilon_l/q$ relative to $f$. We have
\[
      (P/P_-)(1/u)=1+b_r u^{-r}/P_-(1/u).
\]
Its initial error at grade $i$ is that of $b_r u^{-r}$.
Norm to the original field multiplies that initial by the
grid degree, a unit modulo $p$. Vary the residue of $b_r$
to obtain a basis at $i$. Repeat at every grade through the
cutoff, including those divisible by $p$. Successive removal
uses only the digits $0,\ldots,p-1$ on these generators,
and the choices before enlargement are bounded independently
of residue dimension.
\end{proof}

For a product family of Lemma~\ref{intp:product}, suppose
a normalized rational argument $U/b$, $b\in F^\times$, has
initial one in the graded algebra at $g$ \emph{before}
evaluation, and at the primitive origin
$\nu(U(C_0)/b-1)>\theta$. All factors are required to have
separated monomial initials.

\begin{lemma}[Correction of a product argument]
For small enough spread the positive errors can be removed
through $\theta$ by bounded-degree corrections vanishing at
zero. On the generic components the resulting precision is
$>\theta-O_q(\delta)$.
\end{lemma}
\begin{proof}
The positive errors in the
product representatives have a common lower bound $a>0$
for sufficiently small spread. Indeed invert a low digit by
its low inverse and correct the positive carry, and invert
$Y$ by the monic relation with fixed constant initial.
The remaining inverse series use the component estimates
with the single inverse basis loss of Lemma~\ref{intp:product}.
One can take $a$ below the initial strict gain before fixing
the spread. A positive increment of component degree $a'$
has $l$-th power of representative degree $\ge la'-O_q(\delta)$.
This gives bounded-degree calculations on the fixed grids.

Choose $0<4q\epsilon<a$ and a scalar $H$ of weight
$W-g-\epsilon$ on a fine grid, with order $g+\epsilon$
in the available exterior interval. Take $\delta$ small
compared to $\epsilon$. Put $H_l=\lambda_l H$ for $q$
distinct nonzero residue lifts. For a low monomial with
coefficient $L$ and $0\le j<q$ of weight
$s=w_g(LY^j)\in[a,\theta]$, solve
$\sum_l d_l\lambda_l^{-i}={\bf1}_{i=j}$ for $0\le i<q$.
The $d_l$ belong to the integer ring of the testing
field since the Vandermonde determinant is a unit.
Then
\begin{equation}\label{intp:correct}
 E_{L,j}=\prod_l\left(1+\frac{d_lH_lH^j L}{H_l-Y}\right)
        =1+LY^j+\text{terms of degree }>s+\epsilon/2 .
\end{equation}
Indeed the low changes have relative gain at least
$s-j\epsilon>0$, so each factor is an actual ratio of probe
monics. The linear series through power $q-1$ has only
$LY^j$. Its tail starts at $s+(q-j)\epsilon$, while products
of two changes start at $2(s-j\epsilon)$, before the basis
loss. For the tail use component gain $\epsilon-\delta$
per further power. This proves \eqref{intp:correct} for
small spread, also at the primitive origin.

At every grade take these generators for a basis of each
slot present, retaining all slots of the same weight.
Remove the error successively through $\theta$ by digit
powers of the inverse generators. Higher products have
strictly higher grades, since the initial positive bound
was fixed before the spread. The digits have bounded degree
by Lemma~\ref{intp:digits}. At zero they all vanish, since
the primitive basis reads the weights exactly there. The
resulting argument at a generic point is of component degree
$>\theta-O_q(\delta)$ relative to one. Thus one needs a
prescription with surplus on the generic components. This
is the reason for the interval beyond half used in
\eqref{intp:theta}.
\end{proof}

\subsection{The remaining value at a reference}

\begin{definition}[The character to be determined]
Let $M_0=F[C_0]$ have degree $m=qD$, put $u=f(C_0)$ and
assume $p\nmid v_{M_0}(u)$ with the normalized integral
valuation. Use a threshold $\theta<g/2$ in the units
$Dv_F$. Let $a_Z$ be the class of a test argument in
\[
      \mathcal H=M_0^\times/(F^\times U_{M_0}^{>\theta}),
\]
where the superscript denotes the indicated threshold in
$Dv_F$ units. Use the norm over the testing field, including
every embedding. Write $d(Z)$ for the exponent of $Y$ in
the initial of the normed monic. For a continuing interior
test of relative degree $b_Z$ over $L$ this is $b_Z[L:F]$,
and for a degree-$D$ exterior test it is zero. Include the
reference $T$, so $a_T=u$ in this group and $d(T)=1$.
Here $a_Z$ denotes an element of $\mathcal H$, independently
of the notation for orders in \S\ref{ram:sec}. Let $R_Z$
be the required primary values of a correcting character,
with orientation chosen so that the required equation is
$\nu_0(a_Z)=R_Z$.
\end{definition}

Assume the generic comparisons for all original and correcting
tests, with the following conditions.
\begin{enumerate}
\item On the varying side the monic and prescribed product
action satisfy the hypotheses above, with surplus at generic
parameters. All original arguments have separated monomial
initials. At zero the centered primitive entry has the given
prescription.
\item On the other side the normalized product arguments
after the corrections are readable on the prescribed product
group, with fixed prime and residue part and bounded-degree
principal digits, or lie in a range covered by
Lemma~\ref{intp:product}. One may also handle a fixed
exterior comparison by Corollary~\ref{intp:polynomial}.
The changes of center and scale must agree or have
bounded-degree normalized primary values.
\item On both sides the ratios of product monics at the
fixed opponents have fixed initial one and bounded-degree
digits. Require uniform depth bounds on the opposing characters.
Assume actual lift and return on the original test fields,
so at zero the product over the components on the preparation
raises the original normalized discrepancy to its degree,
prime to $p$.
\end{enumerate}

\begin{proposition}[Specialization of a signed relation]
Under these hypotheses a relation $\prod_Z a_Z^{n_Z}=1$
with $\sum_Z n_Zd(Z)=0$ implies $\prod_Z R_Z^{n_Z}=1$.
\end{proposition}
\begin{proof}
Choose a ground scalar $b$ realizing the relation
in $\mathcal H$. The zero exponent of $Y$ implies that the
low initial of the product divided by $b$ is one already
before evaluation, since the graded low field embeds at the
primitive origin. Use \eqref{intp:correct} on that product.
Compare the resulting list with the same list at a fixed
generic parameter. The fixed generic source sees weight zero
in every component after division by $b$ and all correcting
ratios have weight zero. Thus the primary part there uses
only fixed characters on principal units. At the moving
source apply Lemma~\ref{intp:product} with the surplus just
specified. The opponent traces cancel by rank, the source
traces are traces of the product matrices, and the remaining
terms have bounded-degree digits by (ii), (iii) and
Lemma~\ref{intp:digits}. In particular raising the added
ratios to their varying digits is harmless after this
normalization. The equality holds generically and hence
at zero. The correction digits vanish at zero, giving by
the stated return rule
\begin{equation}\label{intp:kernel}
  \prod_Z R_Z^{n_Z}=1\qquad
  \left(\sum n_Zd(Z)=0,\quad \prod a_Z^{n_Z}=1\right).
\end{equation}
For a single field family of fixed primitive initial one
can instead use Lemma~\ref{intp:generators} at each grade.
The successive digits have bounded degree and vanish at
zero by the same argument. If all normalized arguments
are principal throughout, irrespective of the exponent
of $Y$, this proves the relation without the zero exponent
condition. For moving products a net exponent of $q$ may
give different valuations on different components, even if
the value at zero is a unit. The zero exponent condition
in the product argument is essential to this reasoning.
\end{proof}

\begin{corollary}[The last character value]\label{intp:last}
Assume \eqref{intp:kernel} for all finite relations, including
all interior generators of Lemma~\ref{intp:generators} and
exterior probes on prime-to-$p$ grids with $W-s$ a unit
modulo $p$ in grid units. There is a unique character
$\nu_1$ on the subgroup $\mathcal H_q$ of valuations divisible
by $q$ satisfying
\[
               \nu_1(a_Zu^{-d(Z)})=R_Z R_T^{-d(Z)} .
\]
For the full correction the sole remaining condition is
\begin{equation}\label{intp:remaining}
                       \nu_1(u^q)=R_T^q .
\end{equation}
\end{corollary}
\begin{proof}
The indicated generators have valuation divisible by $q$
since removing the power leaves a low initial. They generate
the principal units by Lemma~\ref{intp:generators}. An
exterior probe gives $q$ times a unit modulo $p$ as valuation,
since the residue degree occurs in the norm and is prime to
$p$. The valuation quotient has order $m$ and the residue
units come from the ground field. Thus these generators
give $\mathcal H_q$, and \eqref{intp:kernel} gives the
asserted character. The image of $u$ generates the quotient
of order $q$. Assigning $R_T$ to $u$ is therefore possible
precisely under \eqref{intp:remaining}, and the extension
then is unique. Equivalently one may first extend arbitrarily.
The remaining discrepancies have the form $r_0^{d(Z)}$
and the remaining test is $r_0^q=1$. One further relation
of net exponent $q$ times an integer prime to $p$ suffices,
by primarity.
\end{proof}

\section{Projection below the last half on the split side}
\label{proj:sec}

Let $p\ge11$. We work in either characteristic and take an
additive character $\psi_F$ of conductor one. For two totally
wild supercuspidal representations $\pi,\sigma$ use the pair
$\pi\times\sigma^\vee$. Write $S(\pi,\sigma)$ for its Swan
exponent, so that within one tame twist class we take the
adjoint Swan exponent. Equivalently, at conductor one add the
degree of the Euler factor to the exponent of the epsilon
factor. Put $A_\pi=S(\pi,\pi)$.

Fix a representation $\widehat W$ of degree $D>1$ a power
of $p$, with a presentation of \S\ref{split:prescribed}
including the field scalar. Denote its coefficient by $\Gamma$,
its monic by $f$, its field by $E=F[\Gamma]$ and the last
coefficient functional by $\ell_E$. Put
\[
       A=A_{\widehat W},\qquad \Psi_E=\psi_F\circ\ell_E .
\]
Measure all filtration degrees in $E$ units, so that an
element of $F^\times$ has degree $D$ times its valuation.
Let $B$ be the last depth where the field degree increases.
Thus $B$ is the critical depth of $\Gamma$ in these units.
Fix $0<2H<B$. Write $\ell(\rho)$ for the level of a totally
wild supercuspidal over $E$, using the Swan conductor for a line.

For a power $R$ of $p$ consider, in order, the two sets
\begin{equation}\label{proj:ball}
 \begin{aligned}
 &\{\rho\in\Atw_n(E): n\mid R,\quad \ell(\rho)<H\},\\
 &\{\pi\in\Atw_d(F): d\mid DR,\quad
                          DS(\pi,\widehat W)/d-A<H\}.
 \end{aligned}
\end{equation}

\begin{theorem}[Projection below the last half]\label{proj:main}
There is a bijection $\mathcal L$ from the first set in
\eqref{proj:ball} to the second taking the
trivial line to $\widehat W$ and satisfying the following identities
for entries $\rho,\tau$ of degrees $n,m$ and images
$\pi=\mathcal L(\rho)$, $\sigma=\mathcal L(\tau)$.
\begin{align}
 \deg\pi&=Dn,\qquad
     \omega_\pi=\omega_{\widehat W}^{\,n}\omega_\rho|_{F^\times},
                                                     \label{proj:center}\\
 S(\pi,\sigma)&=nm A+S(\rho,\tau),                    \label{proj:S}\\
 L_F(z,\pi\times\sigma^\vee)&=L_E(z,\rho\times\tau^\vee),
                                                     \label{proj:L}\\
 \varepsilon_F(z,\pi\times\sigma^\vee,\psi_F)
       &=\varepsilon_E(z,\rho\times\tau^\vee,\Psi_E).
                                                     \label{proj:eps}
\end{align}
The bijections agree on overlaps as $R,H$ vary and commute with
tame lifting, transport of the reference and tame twisting
by $\nu\circ\Nr_{E/F}$ over $E$ and $\nu$ over $F$.
\end{theorem}

We keep the reference presentation fixed. In particular there
is no identification here of label fields from arbitrary
realizations of one class. The bound $H=B/2$ with both
inequalities in \eqref{proj:ball} still strict is also
allowed, by union over smaller $H$. Indeed any finite
set of entries in the open interval lies below one such
bound. A tame extension multiplies both the orders and
the bound by its ramification index. This convention
excludes entries at order $B/2$ itself. The proof first constructs the
extension on the entire normalizing group. A determinant
calculation is then needed only on the two arguments of
\eqref{pair:args} together.

\subsection{The reference and the lower coefficients}

Use monics $f_0(X)=X,f_1,\ldots,f_h=f$ of respective degrees
$D_i$, with $D_0=1$ and $D_h=D$. Write $d_i=D_i/D_{i-1}$,
$E_i=F[\Gamma_i]$ for the fields and $\Gamma_i$ for the
corresponding coefficients on all repetitions in the reduced
polynomial bases, with $\Gamma_0=0$. Denote the depths by
$B_1>\cdots>B_h=B$. We allow $d_i=1$ before the last step.

\begin{lemma}[Changes at fixed degree]
All changes after the last increase of degree can be
incorporated in the last monic and its field character.
\end{lemma}
\begin{proof}
The successive monics there differ by reduced polynomials
of strictly higher weight than the defining relation, with
unchanged bases of reduced monomials. The strict corrections
telescope above $B/2$, and at $B/2$ the additional terms
against the square have positive trace valuation. Thus both
\eqref{split:square} and \eqref{split:op} at the proper step
hold with the final coefficient. The subsequent quotients
are zero. This gives the indicated presentation with its
actual scalar.
\end{proof}

Let
\[
                 u=\prod_{i=1}^h f_{i-1}(\Gamma)^{d_i-1}.
\]

\begin{lemma}[Normalization of the residue character]
The last reduced monomial $u$ is a square of valuation $-A$.
The character $\Psi_E(u\,\cdot\,)$ has conductor one and the
same residue character as $\psi_F$.
\end{lemma}
\begin{proof}
The reduced monomial basis is split and $u$ is its last
member. Its last coefficient is one. Thus $v_E(u)=D b_f$
in the notation of \S\ref{pair:adj}. By
Proposition~\ref{pair:tester}, varying an unramified character
gives $D b_f=-A$. Consequently
\begin{equation}\label{proj:add}
       v_E(u)=-A,\quad \ell_E(u)=1,\qquad
               \psi_E^0=\Psi_E(u\,\cdot\,)
\end{equation}
has conductor one and the residue character of $\psi_F$.
In fact the last coordinate on $ux$ is in $\mathfrak p_F$
for $v_E(x)>0$ by the powers norm. In particular $\Psi_E$
has conductor $1-A$. Also $u$ is a square because all the
$d_i$ are odd.
\end{proof}

\begin{definition}[Lifting the residual coefficients]
Start with any prescribed sequence on the first side of
\eqref{proj:ball} for $\psi_E^0$. Write its monics in a
variable $T$, starting with $p_0(T)=T$, and let
$\alpha_i$ be the consecutive coefficients with
$\alpha_0=0$. Write $n_i=\deg p_i$, $n_0=1$, and
$r_i=n_i/n_{i-1}$. Write $s_1>\cdots>s_l>0$ for the successive
depths, with $s_1<H$. Include changes of degree ratio one.
For the trivial path take $l=0$ and use $s_1=0$ in bounds.
At the last term put $n=n_l$, $\alpha=\alpha_l$.
Pass first to the monics
\[
                    q_i(Y)=u^{n_i}p_i(Y/u)
\]
over $E$. Expand the $i$-th relation in powers of
$q_0,\ldots,q_{i-1}$ with exponents below
$r_1,\ldots,r_i$, apart from the leading $q_{i-1}^{r_i}$.
Lift each scalar coefficient separately to its representative
of degree $<D$ in $X$ over $F$. Retain the successive
relations, writing $\mathcal P_i(X,Y)$ for the resulting
polynomials, with $\mathcal P_0=Y$. Thus in forming each
one we use the preceding lifted polynomials. Define
\begin{equation}\label{proj:monic}
       F_i(X)=\mathcal P_i(X,f(X)),\qquad F_0=f,
              \qquad C_i=X\bmod F_i,\qquad C_0=\Gamma .
\end{equation}
The notation $F_i$ in this section denotes a polynomial.
Let $C=C_l$, $K^+=F[C]$, $K=E[\alpha]$. For the trivial
path $K=E$ and $K^+=E$.
\end{definition}

\begin{lemma}[Lifting a prescribed sequence]\label{proj:slots}
These monics after $f$ are prescriptions of
\S\ref{split:prescribed} with depths $s_i$ in $E$ units
and degree ratios $r_i$. Their reduced bases identify the
underlying filtered $F$-spaces with the corresponding
filtered $E$-spaces on the first side. In these identifications
one has, for every $E$-linear $Z$ on the indicated repetition,
\begin{equation}\label{proj:column}
 \tr_F((C_i-\Gamma)Z)
                    =\ell_E\big(\tr_E(u\alpha_i Z)\big).
\end{equation}
Corresponding field multipliers in the two bases agree to
relative precision $B-s_1$, also on shifted copies.
\end{lemma}
\begin{proof}
For the comparison of multipliers put $\Delta=B-s_1>s_1$.
For a multiplier $x$ of degree $a$ and the multiplier $y$ over
$E$ with the same reduced coordinates, we must prove
\begin{equation}\label{proj:precision}
                   \nu(x-y)\ge a+\Delta .
\end{equation}
For matrices on shifted copies this is read entrywise with
the offsets included.
Use the basis of products of $f_{j-1}$ to powers $<d_j$
followed by products of the $F_{i-1}$ to powers $<r_i$.
The first set of factors gives one copy of $E$ at each
later monomial. The latter monomial corresponds to the same
product of the $q_{i-1}$ at $Y=u\alpha$. To see the weights,
let $b_i'$ be the bound of the last coefficient for $p_i$
in $E$ units. The bound for $F_i$ is
\[
                        b_i'-n_i A .
\]
It starts at $-A$. The recurrence before Lemma~\ref{split:external}
gives this formula successively, since the weight of
$F_{i-1}$ at the next step is $b_{i-1}'-n_{i-1}A-s_i$.
Equivalently this is the weight of $p_{i-1}$ shifted by
$v_E(u^{n_{i-1}})$. In the new relation every term of
the old one gains the same shift $-n_i A$ under the
substitution and scaling. The low coefficient lifts preserve
the graded multiplication by the preceding powers norm.
Thus the initial relation is the one prescribed over $E$
with this homogeneous scaling. The denominator of
$n_{i-1}s_i$ gives the same degree ratio in both
constructions. This proves the weight assertion and the
monic hypotheses inductively, including the separation of
distinct choices at any one step. The field and critical
assertions now follow from the polynomial construction of
\S\ref{split:prescribed}.

Multiplication by $X$ differs from $\Gamma$ only on the
last low vector of each copy of $E$. There it adds the
column of multiplication by $Y$ in the later variables.
Indeed at a full exponent in one variable the monic
relation contributes low digits and the next variable
with coefficient one. Only the latter summand can force
a further reduction, since the preceding exponents on that
summand have been reset to zero. This proves the column
assertion successively, without multiplying two low scalar
digits in one column. In particular in the basis over $E$
each block of $C_i-\Gamma$ is of the form $z\otimes\ell_E$,
where $z$ is the corresponding entry of $u\alpha_i$.
Taking the trace against the opposite entry proves
\eqref{proj:column}.

We record a parameter version of the multiplication estimate.
Use separate variables $X_j$ for the monics $f_j(X)$,
with $X_0=X$, $X_h=Y$. Write the $j$-th defining relation
as $P_j$ in $X_0,\ldots,X_{j-1}$. Insert indeterminates
$a_j$ by
\begin{equation}\label{proj:flags}
             P_j(X_0,\ldots,X_{j-1})=a_jX_j
                               \qquad(1\le j\le h).
\end{equation}
In each later relation use the reduced low digits in
$X_0,\ldots,X_{h-1}$ before making any substitutions.
The later variables are still given successively by these
relations starting with $Y$, with the final polynomial set
to zero. For a path of length zero impose $Y=0$.
The reduced monomials above give a free basis over the
parameter ring. Indeed order the monomials by polynomial
degree with variables of weights $D_j$ and then $Dn_i$,
breaking ties lexicographically with the earlier variables
first. Each leading monomial is a power of a separate
variable. Monic reduction terminates and the reductions
commute modulo smaller monomials since the leading monomials
are relatively prime. This proves freeness also at every
specialization.

For the filtration degrees, reduction of a full power at
an earlier step preserves the bound on every low term.
The term containing $a_j$ gains $B_j-B_{j+1}$, where
$B_{h+1}=s_1$. These are precisely the successive drops
in the last-coefficient recurrence. The later transitions
have nonnegative gains. Consequently for a multiplier of
degree $a$ given in reduced coordinates the coefficient
of $\prod a_j^{k_j}$ in its multiplication matrix has
degree at least
\begin{equation}\label{proj:charges}
                    a+\sum_j k_j(B_j-B_{j+1}).
\end{equation}
All initial multiplications agree at all parameters. At
ones we have the actual field, and at $a_h=0$ with earlier
parameters one we have the field over $E$. This proves
\eqref{proj:precision} and its matrix version. The bounds
apply to products of expressions attaining their weights
and to their inverses when the initial multiplication is
invertible. Indeed invert the constant matrix first and
then use a geometric series in the parameters. The strictly
positive gains ensure convergence at every zero or one.
\end{proof}

\subsection{One action on the earlier groups}

Realize the final space as $E^n$ with the offsets of the
reduced monomials. Modulo integral translation these are
$0,1/n,\ldots,(n-1)/n$ in some order. Write $\mathcal K$
for the group of $E$-linear translations of the chain,
including its isometries. Use the repeated character and
groups of $\Gamma$, and put
\[
     H_*=H_\Gamma((B/2)+),\qquad J_*=J_\Gamma(B/2).
\]
Let $H',J',N'$ be the strict, weak and extended groups of
the residual prescription on this $E$-space, and
$\theta',\Lambda'$ its simple character and extended
Heisenberg action. Thus $N'=K^\times J'\subset\mathcal K$.
Write $H_C,J_C,N_C$ for the three groups over $F$.
Use $L_\Gamma,L'$ for the field characters of the fixed
reference and of the residual entry in \eqref{split:prime}.

\begin{lemma}[Factorization of the two groups]\label{proj:groups}
We have
\begin{equation}\label{proj:factor}
           H_C=H'H_*,\qquad J_C=J'J_*,\qquad N_C=N'J_* .
\end{equation}
Intersection with $\GL_n(E)$ gives $H',J',N'$ respectively.
The simple character can be taken to be
\begin{equation}\label{proj:strict}
      \theta_C(h'h_*)=\theta_\Gamma(h'h_*)\theta'(h')
                  \qquad(h'\in H',\ h_*\in H_*).
\end{equation}
It satisfies the divided prescription at every half.
\end{lemma}
\begin{proof}
The groups $H_*,J_*$ are normalized by $\mathcal K$,
by the centralizer action on the repeated groups. For
a field shift $x$ with corresponding $y$ at step $i$,
\eqref{proj:precision} and $[C_i,x]=[\Gamma,y]=0$ give
\[
          \nu(xy^{-1}-1)\ge\Delta,\qquad
                 \nu([\Gamma,xy^{-1}])\ge-s_1 .
\]
Here $\nu(C_i-\Gamma)\ge-s_1$. Since $\Delta>B/2$
and $\Delta>s_1$, the strict membership test following
\eqref{split:crit} gives $xy^{-1}\in H_*$. Likewise for
a $C_i$-linear matrix increment $Z$ of degree $a>0$ on
the repetitions and the corresponding $\alpha_i$-linear
matrix $Z'$ we obtain
\begin{equation}\label{proj:match}
   (1+Z)(1+Z')^{-1}\in H_*,
       \qquad \nu(Z-Z')\ge a+\Delta .
\end{equation}
Indeed the commutator has degree at least $a-s_1$.
The correspondence of the individual matrix entries works
in both directions. These estimates apply to every
centralizer factor of \eqref{split:rec}. The remaining
earlier factors are exactly $H_*,J_*$, since every later
half is strictly below $B/2$. At a step with unchanged
degree use the equal-degree group comparison in the proof
of Proposition~\ref{split:centered}. This proves the first
two products, also upon intersection with a filtration
depth at most $s_1$. The shift calculation proves the
third. Further, $J_*\cap\GL_n(E)$ is the full group of
$E$-linear increments at depth at least $B/2$, contained
in $H'$ and killed by $\theta'$, since $B/2>s_1$.
The corresponding strict intersection uses depth $>B/2$.
This gives the intersection assertions and makes
\eqref{proj:strict} well defined. It is a character since
$H'\subset H_\Gamma^1$ and both factors are characters.

Check the simple-character recursion after each step $i$,
also on repetitions. Above $s_i/2$ the preceding and current
residual groups agree and the residual correction is the
linear trace against $\alpha_i-\alpha_{i-1}$. By
\eqref{proj:column} and \eqref{proj:add} this gives exactly
the linear trace against $C_i-C_{i-1}$ on the $E$-linear
factor. On $H_*$ this last trace is trivial, as are the
mixed terms with its increments. Thus \eqref{split:strictchange}
holds. On the new field units \eqref{proj:strict} is an
extension of this prescription. On repetitions its value
is obtained by the field determinant. To see this, diagonal
copies give the indicated field character, and an elementary
shear is matched in \eqref{proj:match} by the corresponding
shear. Both characters are trivial there by the repeated
rule. Elimination on the positive matrix group proves the
assertion. Hence the extension argument at
\eqref{split:strictchange} gives a simple character.

For a new field increment $Z$ of degree at least $s_i/2$
take its match $Z'$. The unit $1+Z'$ belongs to the preceding
residual strict group by Lemma~\ref{split:half}, so $1+Z$
belongs to the preceding upper strict group by
\eqref{proj:match}. The earlier factor in
\eqref{proj:strict} cancels on division by this preceding
character. In the remaining trace use \eqref{proj:column}
on $Z'-(Z')^2/2$, since the error on replacing $Z$ by $Z'$
is of degree $>s_1$. This gives \eqref{split:square} including
equality at the half. At the earlier halves all the new
trace terms are invisible since $s_1<B/2$. This completes
the verification.
\end{proof}

\begin{lemma}[The action on the earlier groups]
The repeated Heisenberg representation of $\Gamma$ remains
irreducible on $J_*$. It extends to $\mathcal K J_*$
independently of the choices of later coefficients.
\end{lemma}
\begin{proof}
The repeated Heisenberg action of $\Gamma$ restricts
irreducibly to $J_*$. Indeed its full group is generated
by $J_*$ and the positive $E$-linear units, which act by
the determinant character. We extend this action to
$\mathcal K J_*$, writing the extension as $\Lambda_*$.
On $y\in\mathcal K$ take $L_\Gamma(\det_E y)$ times the
normalized implementation on the earlier symplectic space.
Here is a direct verification on this chain. Every earlier
half lies in $\frac12\mathbb Z$ in $E$ units. No such
symbol goes between two different offsets, since $n$
is odd and those offsets are distinct modulo $\mathbb Z$.
The earlier space is therefore the orthogonal sum of the
one-copy spaces. Modulo positive $E$-linear units the
translations act by permutations of the offsets and field
multiplications. Indeed at a given translation degree
each source has just one possible target modulo integral
shifts. The permutations are rotations of the $n$ offsets.
On the one-copy systems the multiplications act through
the cyclic group of $p$-power order of Lemma~\ref{split:weil}.
Permuting tensor factors and using the one-copy
implementations therefore gives a linear action of
$p$-power order on these operators. Its trace on an
element is the product over its cycles of the traces of
the respective products on one copy, hence belongs to
$\mathbb R_{>0}\mu_4$. This is the required normalization.
The positive units act by the determinant scalar alone,
and the prescription agrees on $\mathcal K\cap J_*$.
This constructs $\Lambda_*$ independently of any of the
later choices.
\end{proof}

\begin{proposition}[Extension of the action]\label{proj:extension}
The extension for $C$ can be taken as
\begin{equation}\label{proj:tensor}
            \Lambda_C=\Lambda_*|_{N'J_*}\otimes\widetilde\Lambda',
\end{equation}
where $\widetilde\Lambda'$ lets $J_*$ act trivially. For
every shift $x\in(K^+)^\times$ with matching $y\in K^\times$
the corresponding field character is
\begin{equation}\label{proj:prime}
       L_C(x)=L_\Gamma(\det_E y)\,
                     \theta_\Gamma(xy^{-1})\,L'(y).
\end{equation}
The construction is independent of the residual presentation
of the same actual entry.
\end{proposition}
\begin{proof}
Inflation is possible by the intersection assertion of
Lemma~\ref{proj:groups}. The restriction to $H_C$ has
character \eqref{proj:strict}. The weak quotient is the
direct sum of $J_*/H_*$ and $J'/H'$ by \eqref{proj:factor},
since their intersection comes from the residual strict
kernel. They are orthogonal for the commutator form by
\eqref{proj:tensor}, as $J'$ acts by scalars on the first
factor. Thus the two dimensions multiply to the degree of
the required Heisenberg representation. This proves the
extension assertion.

The centered systems in \eqref{split:op} are exactly those
of these two summands. On the earlier summand this follows
from the strict depth inequality. For a later lift from the
preceding centralizer, use \eqref{proj:match}. The quotient
of the two matched units is in $H_*$ and acts in both the
numerator and the preceding divisor by the same scalar.
The remaining determinant on the first space cancels too.
In the quadratic part use the last-column identity
\eqref{proj:column} for the difference between the final and
preceding coefficients, as in the proof of
Lemma~\ref{proj:groups}. This yields the residual centered
operator, including every supported grade and its radical.
Consequently $x=(xy^{-1})y$ gives \eqref{proj:prime},
since the first factor acts by its strict scalar and the
product of the two normalized implementations for $y$
is normalized by trace and order. This also verifies the
formula on a uniformizer. For the trivial residual line
it gives the given extension. On a ground scalar it gives
\eqref{proj:center}.

For two presentations of the same residual representation
identify their simple characters by a translation of the
$E$-chain, using maximal conjugacy as in Lemma~\ref{split:torsor}.
The actual extended actions then agree by the isotypic
description there. The translation belongs to $\mathcal K$
on the common space with the stated offsets. It transports
the fixed first factor of \eqref{proj:tensor} by conjugation.
Thus the two upper extensions give the same representation.
Conversely suppose the upper representations are identified.
A chain translation transporting their characters and
extensions normalizes $H_*$ and preserves its character,
by restricting above $B/2$ in \eqref{proj:factor} and
\eqref{proj:strict}. Compose first with an $E$-linear
translation to make it an isometry. Such translations realize
all chain shifts by the complete offsets and preserve the
truncated character. Apply Lemma~\ref{split:trunc} with
critical depth $nB$ and $j=\lfloor nB/2\rfloor$ on the
full chain of period $Dn$. Since $\mathcal K$ normalizes
$J_*$, the original translation lies in $J_*\mathcal K$.
Remove the $J_*$ factor by inner conjugation on the receiving
extension. Intersecting with $\GL_n(E)$ recovers $N'$.
On the multiplicity space $\Hom_{J_*}(\Lambda_*,\Lambda_C)$
the action
\[
              T\longmapsto \Lambda_C(y)T\Lambda_*(y)^{-1}
                                      \qquad(y\in N')
\]
recovers $\Lambda'$ by \eqref{proj:tensor} and irreducibility
on $J_*$. Thus the residual entries agree as well.
\end{proof}

\subsection{Two oriented determinants}

Use two residual prescriptions of degrees $n,m$, with
distinct tame twist classes, agreeing up to their first
different symbols. We may choose them in this way by
Proposition~\ref{split:list} and Proposition~\ref{proj:extension}.
Write $\mathcal P,\mathcal Q$ for their final lifted
expressions and $C,C'$ for the corresponding coefficients
over $F$. In the algebras with parameters \eqref{proj:flags}
take the multiplication matrices
\[
        S=\mathcal Q\quad\text{on the first},\qquad
        T=(-1)^{Dn}\mathcal P\quad\text{on the second}.
\]
Here the polynomials always mean the recursive expressions
in the separate variables, including $Y$. At ones denote
the multipliers by $x,x'$. At $a_h=0$ and earlier parameters
one denote them by $y,y'$. The former are \eqref{pair:args}
on the upper spaces, and the latter are the same oriented
arguments for $u\alpha,u\alpha'$ over $E$, since $D$ is odd.

\begin{lemma}[The two opposite shifts]\label{proj:opposite}
Each of $S,T$ satisfies \eqref{proj:charges} with its
attained degree at ones, and has invertible initial
multiplication. In particular \eqref{proj:prime} applies
to $x,y$ and $x',y'$.
\end{lemma}
\begin{proof}
Use the common reduced monics up to the first difference,
inserting an identity step at the higher of two unequal
depths on the side of the smaller depth. Give the common
variable immediately preceding that difference its weight
$w$ at the separating depth. Its value on either side has
at least that weight, by monic reduction in the given
variables. The two initial relations are coprime. Thus
the relation of degree ratio $r$ evaluated on the opposite
side has weight exactly $rw$, with nonzero homogeneous
value. This includes a zero symbol on one side. In doing
this evaluation use the common variable itself, so that
no separate weight bound on the terms before cancellation
of a common monic is required.

Here are details for the subsequent relations of the
polynomial being evaluated. Call the difference between
the assigned weight of a variable at its next use and
its weight on the opposite space its loss. At the first
continuation the loss is the positive drop to the next
depth. At each further step of ratio $r_i$ and subsequent
drop $\delta_i$ the losses satisfy
\[
                     L_i=r_i L_{i-1}+\delta_i .
\]
Indeed the leading power loses $r_i L_{i-1}$. A low
term loses at most the sum of $(r_j-1)L_{j-1}$ over the
divergent variables through this step. The sum before the
last variable is strictly smaller than $L_{i-1}$ by
telescoping the previous identities and the first positive
drop. Hence the low terms lose strictly less than the
leading power. This proves the recurrence and preservation
of the leading power through the last evaluation.
All these bounds apply before specializing the earlier
parameters, with each occurrence of $a_j$ charged the
gain in \eqref{proj:charges}, since the common operations
are in reduced variables. A nonzero homogeneous value is
invertible in the graded field. This proves the assertion
for both orientations and the inverse bounds. The proof
of \eqref{proj:prime} uses only $xy^{-1}\in H_*$, which
follows as before from the relative bound $\Delta$ and
commutation with the two coefficients.
\end{proof}

Put $\mathcal S=S\oplus T^{-1}$ on the two spaces.
For $1\le i\le h$ write $\delta_i$ for setting $a_i=0$
and define matrices in descending order by
\[
   R_{h+1}=\mathcal S,\qquad D_i^*=\delta_i R_{i+1},
            \qquad R_i=R_{i+1}(D_i^*)^{-1}.
\]
Keep all parameters in these formulas, evaluating the ones
still free at one when taking a character. The operators
are block diagonal. Estimates on $\mathcal S$ and its inverse
use the separate shifts on the two blocks. Every term in
$R_i-1$ contains $a_i\cdots a_h$, since setting any of these
parameters to zero gives the identity. Thus
\begin{equation}\label{proj:remainder}
               \nu(R_i-1)\ge B_i-s_1>B_i/2
\end{equation}
if $s_1$ now denotes the larger first depth. In fact each
block has its own bound with its own first depth.
After setting the first $i-1$ parameters to one, $D_i^*$
is $E_i$-linear since $a_i=0$ leaves the first $i$
relations defining that field.

\begin{lemma}[Determinants at the corners]\label{proj:corners}
Setting $a_1,\ldots,a_{i-1}$ to one gives
$\det_{E_i}D_i^*=1$ at the remaining ones. More generally
$\det_{E_i}\mathcal S=1$ at every choice with these
earlier ones, $a_i=0$ and the later parameters zero or
one. In this latter identity for $i<h$ one may leave
$a_h$ variable near one.
\end{lemma}
\begin{proof}
The first assertion follows from the second by expanding
the divisions in the descending recursion. For the second
let $j\ge i$ be the last zero. The algebra of the variables
through $X_{j-1}$ at this choice is finite free over $E_i$
and common to both calculations. Over this algebra eliminate
the variables after $X_j$ by the monic relations. At ordinary
corners this gives two monics of degrees $nD/D_j,mD/D_j$ in
$X_j$. When $a_h=b$ is variable at one, the last substitution
divides by $b$ and one multiplies the two resulting equations
by $b^n,b^m$ to make them monic. In the opposing evaluations
the two determinant multipliers from the divisions are
$b^{-mnD/D_j}$ on both sides. The signed determinants are
equal by interchange of the two monics in the resultant.
Indeed $(-1)^{Dn}=(-1)^{nD/D_j}$. This identity holds for
finite free polynomial quotients over a commutative ring
by the universal resultant identity. Taking the norm of
the equality to $E_i$ proves the assertion. This norm of
a determinant is the determinant on restricting scalars,
as follows by a composition series over an algebraic closure,
also for nonreduced algebras. The calculation with $b$
may equivalently be made over the dual numbers.
\end{proof}

\subsection{The trace of the remaining derivative}

\begin{lemma}[Derivative of the resultant]
Let $P_b,Q_b$ be
monics of degrees $Dn,Dm$ over a field with coefficients
given to first order in $b-1$, having invertible resultant
at one. Let $C_P,C_Q$ be their companion matrices, let
$t_P,t_Q$ be their traces, and put
\[
               S_b=b^{-m}Q_b(C_P),\qquad
               T_b=(-1)^{Dn}b^{-n}P_b(C_Q).
\]
A dot means differentiation at one. Then at one
\begin{equation}\label{proj:derivative}
 \tr(C_P\dot S_b S_b^{-1})
  -\tr(C_Q\dot T_b T_b^{-1})
           =Dm\dot t_P-Dn\dot t_Q-m t_P+n t_Q .
\end{equation}
\end{lemma}
\begin{proof}
A moving change of basis contributes zero to either
weighted trace by commutation of the weight with the multiplier.
Take independent coefficients and first derivatives over
$\mathbb Z$ and invert the resultant at one. This domain
embeds in its fraction field, where the two polynomials
at one have distinct roots. Diagonalize there after extending
scalars and lifting the roots to first order. A pair of roots
$x_0,y_0$ contributes
\[
        x_0\frac{\dot x_0-\dot y_0}{x_0-y_0}
           -y_0\frac{\dot y_0-\dot x_0}{y_0-x_0}
                         =\dot x_0-\dot y_0 .
\]
The two powers of $b$ supply the last two terms. This
proves \eqref{proj:derivative} in the original domain, hence
on specialization, including inseparable monics.
\end{proof}

\begin{proposition}[Cancellation of the trace phase]\label{proj:phase}
On the above shifts one has
\begin{equation}\label{proj:cancel}
 \frac{\theta_\Gamma(xy^{-1})}{\theta_\Gamma(x'(y')^{-1})}
  =\psi_F\big((D-1)(m\tr_F C
                                  -n\tr_F C')\big).
\end{equation}
The characters on the left are the respective repetitions.
\end{proposition}
\begin{proof}
At ones $R_h$ has blocks $xy^{-1}$ and $(x')^{-1}y'$.
The second is conjugate to $y'(x')^{-1}$ by the $E$-linear
shift $y'$, so the left hand side is $\theta_\Gamma(R_h)$
on the sum. For $i<h$, $D_i^*-1$ has positive degree
at least $B_{i+1}-s_1$. Decompose successively using
$R_{i+1}=R_iD_i^*$. By \eqref{proj:remainder} and the
strict recursion each $R_i$ is in the strict group for
$\Gamma_i$ above $B_i/2$. Indeed this follows upwards
from the scalar start, since $D_{i-1}^*$ is a principal
centralizer unit for $\Gamma_{i-1}$ and both factors have
the required depth. Their determinant evaluations are one
by Lemma~\ref{proj:corners}. Thus the character in question
is $\psi_F$ on
\begin{equation}\label{proj:sum}
       \sum_{i=1}^h
         \tr_F((\Gamma_i-\Gamma_{i-1})(R_i-1)).
\end{equation}

Write $b=a_h$ and
\[
       L=(\partial_b\mathcal S)\mathcal S^{-1}\big|_{b=1},
      \qquad \nabla_i=\prod_{j=i}^{h-1}(1-\delta_j)
                     \quad(\nabla_h=1).
\]
In summand $i$ of \eqref{proj:sum} we may replace $R_i-1$
by $\nabla_i L$ and then evaluate the remaining parameters
at one. Indeed in powers of $b$ the term linear in $b$
of $R_h-1$ has coefficient
$(\partial_b\mathcal S)(0)\mathcal S(0)^{-1}$.
The successive divisions subtract from the linear term
its value at the next zero. To compare with $L$, expand
$b(\partial_b\mathcal S)\mathcal S^{-1}$ at zero before
putting $b=1$. This gives the same linear term. Every
error contains at least two occurrences of $b$ and an
occurrence of every parameter from $i$ through $h-1$.
By \eqref{proj:charges} its degree is at least
\[
                    2(B-s_1)+B_i-B>B_i .
\]
As $\nu(\Gamma_i-\Gamma_{i-1})\ge-B_i$, its trace is
invisible to $\psi_F$.

The modified sum telescopes to
\[
   \tr_F(\Gamma L)
       -\sum_{i<h}\tr_F
                      (\Gamma_i\delta_i\nabla_{i+1}L).
\]
At each indicated zero the $E_i$-trace of the logarithmic
derivative is zero by Lemma~\ref{proj:corners} and the
derivative of the determinant. Multiplication by $\Gamma_i$
and trace to $F$ preserve this vanishing. In the first
term replace $\Gamma$ by $C\oplus C'$ since
$\nu(L)\ge B-s_1>s_1$. At all earlier ones the variable
$b$ gives
\[
         P_b(X)=b^n\mathcal P(X,f(X)/b),\qquad
         Q_b(X)=b^m\mathcal Q(X,f(X)/b).
\]
These are monic. For precision,
$\mathcal P(X,Y)=\det(Y-\widetilde M(X))$ with the entries
of $\widetilde M$ of degree $<D$ in $X$. Indeed this is the
column calculation in Lemma~\ref{proj:slots} for multiplication
by $Y$ over $F[X]$, before imposing the last earlier relation.
The nested monomials are a monic triangular change of the
powers of $Y$. A minor of size $j$ therefore contributes
degree at most $Dn-j$ after substitution. The trace of
$P_b$ is consequently affine in $b$, with constant term
$n\tr_F\Gamma$ from $f^n$. The same holds
for $Q_b$. Thus
\[
   \dot t_P=t_P-n\tr_F\Gamma,\qquad
   \dot t_Q=t_Q-m\tr_F\Gamma .
\]
Use \eqref{proj:derivative} in the nested bases. The inverse
second block of $\mathcal S$ supplies the minus sign by
cyclicity. At one the two multiplication matrices of $X$
are $C,C'$. Substitution gives exactly the right hand
exponent of \eqref{proj:cancel}.
\end{proof}

\subsection{Comparison of the full factors}

\begin{proof}[Proof of the pair identities in Theorem~\ref{proj:main}]
First suppose the classes over $E$ are distinct. They are
also distinct over $F$ by the first differing symbols in
Lemma~\ref{proj:slots} and the separation argument of
Proposition~\ref{split:list}. Write $L_\rho,L_\tau$ for
the two residual field characters. In the formula
\eqref{pair:central} over $F$ use \eqref{proj:prime}
at $x,x'$. The evaluations of $L_\Gamma$ cancel since
$\det_E y=\det_E y'$ by the oriented resultant over $E$.
The additive argument before the correction is
$D(m\tr_F C-n\tr_F C')$.
By \eqref{proj:cancel} it becomes
\[
 \begin{aligned}
       m\tr_F C-n\tr_F C'
        &=\ell_E\big(u(m\tr_E\alpha
                                   -n\tr_E\alpha')\big)
 \end{aligned}
\]
by \eqref{proj:column} at the identity. The remaining
field factor is $L_\rho(y)^{-1}L_\tau(y')$. The arguments
for the normalized coefficients $\alpha,\alpha'$ are
$y/u^m,y'/u^n$ respectively. Thus the extra scalar relative
to their field factor is
\[
                  \omega_\rho(u)^{-m}\omega_\tau(u)^n .
\]
It is the central change of additive character from
$\psi_E^0$ to $\Psi_E$.

Let $P_F=\det_F x$ and $P_E=\det_E(y/u^m)$ in this
calculation. The initial multiplication comparison gives
\begin{equation}\label{proj:initial}
           P_F\sim\Nr_{E/F}(u^{nm}P_E),\qquad
                 v_F(P_F)=-nmA+v_E(P_E).
\end{equation}
Indeed $xy^{-1}$ is a positive unit of the chain order,
of determinant one modulo principal units. Since $u$ is
a square, the valuation parities agree. When they are
even the residue unit square classes agree as well. Divide
by the even power of a prime of $E$ before taking its
norm, which preserves the normalized valuation and induces
the odd degree power on residue units. By \eqref{proj:add}
the two residue characters agree. Hence
\[
     \mathcal G_{F,0}(P_F)^{D^2nm}
                     =\mathcal G_{E,0}(P_E)^{nm},
\]
using $\psi_E^0$ on the right and $D^2\equiv1\bmod4$.
This proves the equality of the central values. With the
common residue cardinality the spectral change from
$\psi_E^0$ to $\Psi_E$ is
$|u^{-1}|_E^{nm(z-1/2)}$, precisely the change in
\eqref{proj:initial}. Both Euler factors are one. This
proves \eqref{proj:S}--\eqref{proj:eps} for distinct classes.

For every tame character $\nu$ of $F^\times$,
\begin{equation}\label{proj:twist}
     \mathcal L\big(\rho(\nu\circ\Nr_{E/F})\big)
                                  =\mathcal L(\rho)\nu .
\end{equation}
In fact on a matching pair of field shifts,
$\det_F x\sim\Nr_{E/F}\det_E y$ by the same calculation.
Apply \eqref{proj:prime}. All tame characters of $E^\times$
occur uniquely since the norm preserves valuations and is
the $D$-th power on residue units.

Within one class therefore take $\rho\xi,\rho$, where
$\xi=\nu\circ\Nr_{E/F}$, and the corresponding $\pi\nu,\pi$.
By the common-class integral in the proof of
Proposition~\ref{pair:tester}, the upper epsilon factor is
\[
 \varepsilon_{K^+}\big(z,\nu\circ\Nr_{K^+/F},
                                   \psi_F\circ\ell_C\big).
\]
The matched additive spaces identify the last-coordinate
characters by
\begin{equation}\label{proj:last}
       \psi_F\circ\ell_C
          \quad\longleftrightarrow\quad
                   \psi_E^0\big(u^{-n}\ell_\alpha(\,\cdot\,)\big).
\end{equation}
Indeed the upper terminal coordinate first takes the last
coefficient in $Y$ on the residual space, then $\ell_E$.
The successive monic bases are triangular with diagonal
one, so the last coefficient in $Y$ is
$u^{1-n}\ell_\alpha$ by $Y=u\alpha$.
The two tame characters of $K^+,K$ obtained from $\nu,\xi$
by norm have identical values on corresponding nonzero
vectors by \eqref{proj:precision}. These data identify the
Tate factors exactly. Indeed on either field, for additive
character $\varphi$ of conductor $c$ and ramified tame
character $\zeta$, take $v(w)=c-1$. The central value is
\[
        \zeta(w)^{-1}q_F^{-1/2}
        \sum_{\bar x\in k_F^\times}\zeta(x)^{-1}\varphi(wx).
\]
The additive isometry identifies the conductors and the
pairings at this grade by equality of the initial
multiplications. If $\zeta$ is unramified the central
value is $\zeta(\varpi)^{-c}$ for a prime $\varpi$, again
the same. The spectral powers agree by equality of the
conductors and residue cardinalities. The Euler factors
agree by the same criterion on residue units and prime
values, or by the common-class calculation with multiplicity
one.

Relative to $\psi_E^0\circ\ell_\alpha$ the scale in
\eqref{proj:last} is $u^{-n}$ on $K$. Its norm to $E$ is
$u^{-n^2}$, giving exactly the central and absolute value
factors for passage from $\psi_E^0$ to $\Psi_E$ in the
rank $n$ self-pair with twist $\xi$. This proves
\eqref{proj:L} and \eqref{proj:eps} in the same class,
including the case of the trivial twist. Comparing exponents
with the common Euler degree gives \eqref{proj:S}.
\end{proof}

\subsection{Exhaustion and change of the base}

\begin{proof}[Conclusion of the proof of Theorem~\ref{proj:main}]
The comparisons with the trivial residual line place the
image in \eqref{proj:ball}. To check exhaustion we count
the paths in Proposition~\ref{split:list}. Use bounds
$R,DR$ on the two sides and sufficiently large integral
level bounds. Such bounds suffice since for a level
larger than that of the reference the first separation is
at that level and $S/(\deg\pi\,D)$ is the level itself.
One may first make the calculation with a larger bound
containing any specified path. On the first side the
available depths are $j/R$ for the positive integers
$j<RH$. On the second side follow the fixed path through
the last proper step at $B$. Indeed at this step the
separation value $S/(\deg\pi\,D)$ is $(A+B)/D^2$.
This follows from the recurrence in the proof of
Corollary~\ref{pair:tree}, since the new bound is $-A/D$
in $F$ units. An earlier difference gives an even larger
value. After this step the reference makes no further
changes. The first different depth $s$ in $E$ units gives
the value $(A+s)/D^2$ by the same corollary. Thus only the
depths $s=j/R$ with $0<j<RH$ are available in the ball,
and all resulting degrees are multiples of $D$. Both sides
have $|k_F|^{\lceil RH\rceil-1}$ classes. Separation gives
an injection, hence a bijection. Equations
\eqref{proj:twist} and Lemma~\ref{split:torsor} give
bijectivity on actual representations. Independence in
Proposition~\ref{proj:extension} gives the assertions on
changing the bounds.

Let $F_1/F$ be finite tame of ramification index $e$,
$E_1=E\otimes_F F_1$. Use the trace characters and multiply
the cuts and the radius by $e$. Both $\ell_E$ and $u$ extend
in the same polynomial coordinates, so the new additive
character is $\Psi_E\circ\Tr_{E_1/E}$. All monic tests persist
on extension by the powers norms and coprimality with $e$.
We verify the action on the principal groups before treating
a shift. Use a split basis of $F_1/F$ as in
Lemma~\ref{split:repeat}. It splits also $E_1/E$ and the
two final extended fields, since the ramification indices
of the original fields are powers of $p$. Transfer first
to the sum with these offsets and then restrict to the
$F_1$-linear maps. The identities for the two group products
and \eqref{proj:strict} hold on the sum. Indeed the
calculation of \eqref{proj:match} is entrywise on these
copies. The character identity follows on diagonal copies
and on the elementary shears by the direct-sum rule.
On restriction one obtains the same two factors in
\eqref{proj:strict} for the new fields. To see this directly,
use \eqref{proj:factor} over $F_1$ to factor a new element
into its residual and earlier parts. These belong to the
respective repeated groups before restriction, and their
characters are the two interior restrictions by
\S\ref{split:sec}. This proves the desired principal
identity even with repeated offsets.

For an old field prime $x$ choose the old matched $y$.
In the extended fields they still match. The right side
of \eqref{proj:prime} acquires the power $[F_1:F]$ on
these arguments. Indeed both field characters there are
lifted by norm, the determinant on $y$ is unchanged, and
the strict scalar on $xy^{-1}$ acquires this power by
diagonal transfer. This is exactly the norm pullback of
the old left side at $x$. On the new base scalars the
two centers agree by \eqref{proj:center} and base change of
the norm. These scalars, principal units and $x$ generate
the new field group. The residue units are base units and
the valuations of an old field prime and a new base prime
are $e$ and $Dn$, which are coprime. Thus the new field
scalar is precisely the required norm character. Use the
transfer of the centered system following
Proposition~\ref{split:centered} to obtain the asserted
compatibility on representations. No power of a character
is canceled in this argument. All formulas commute with
isomorphisms transporting the fixed reference and the
additive characters.
\end{proof}

\section{Passage between bounded ramification groups}
\label{tr:sec}

We turn to a comparison between fields of different
characteristics. The individual representations may have
arbitrarily large scalar breaks. We shall compare the Galois
actions on the endomorphisms of a reference representation
and on the modules obtained by tensoring with its dual.
We first give the field and local constant calculations.

\subsection{Truncated fields}
Write $\Gamma_F(c)=G_F/G_F^c$ for $c>0$, where $G_F$ denotes
the absolute Galois group. In particular a representation of
the Weil subgroup of this quotient has all its breaks strictly
less than $c$. For a finite separable extension $K/F$ use
$\Psi_{K/F}$ for the change of upper numbering to the subgroup,
$g=e(K/F)$ and $w_{K/F}=v_K(\mathfrak D_{K/F})-g+1$.

\begin{lemma}[Change of upper numbering]
If $G_F^c$ acts trivially on the embeddings of $K$, then
\begin{equation}\label{tr:last}
             \Psi_{K/F}(c)=gc-w_{K/F}.
\end{equation}
\end{lemma}
\begin{proof}
The function $\Psi_{K/F}$ has right derivative
$g/[G_F^u:G_F^u\cap G_K]$ at a point $u$ of continuity of the
groups. The index is the size of each orbit on embeddings by
normality. Integration and the conductor of the permutation
representation give \eqref{tr:last}. In particular $\Psi_{K/F}$
is convex and, for a tower, the functions compose.
\end{proof}

For a positive integer $l$ write
\[
 \Tr_l(F)=
 (\mathcal O_F/\mathfrak p_F^l,\ \mathfrak p_F/\mathfrak p_F^{l+1},
                         \ \iota),
\]
where $\iota$ is induced by inclusion.

\begin{theorem}[Deligne's equivalence for truncated fields]
An isomorphism of triples of length $l$ identifies the quotients
$\Gamma_F(l)$ up to inner automorphism, compatibly with Frobenius,
ramification and local reciprocity. For an extension $K/F$ whose
normal closure has breaks $<l$, the functorial length on $K$
is $\Psi_{K/F}(l)=gl-w_{K/F}$.
\end{theorem}
\begin{proof}
We use the equivalence
of Deligne \cite[Th.~2.8, \S\S3.4--3.6]{Del84} for these
triples, with local reciprocity. An isomorphism of triples
induces an identification of $\Gamma_F(l)$ with the corresponding
group for the other field, up to inner automorphism. It respects
residue Frobenius, the filtration and the Weil subgroups. For
characters the identification is the one on $F^\times/U_F^l$,
with the prime specified by the module of the triple. Here
$U_F^l=1+\mathfrak p_F^l$. We recall the two lengths involved
in applying this result to an extension. For the description
by polynomials, filtration and reciprocity see also
\cite[\S\S2.4--2.7, 4.7]{CI16} and
\cite[\S\S1.3.1--1.3.2]{AV24}. For reciprocity one needs
precisely \cite[Prop.~3.6.1]{Del84}, as recalled in the
first step of the proof of \cite[Prop.~3.3.3]{AV24}.

For the assertion about $K$, make first the corresponding unramified
extension on the other side. Choose a uniformizer $x$ of $K$
with Eisenstein polynomial over the unramified field. Lift
each nonleading coefficient by the module of the triple, taking
a separable polynomial. A root $x_*$ specifies a realization
of the corresponding field $K_*$. The power bases give a
representative of length $gl$ over $K$ in this construction.
In particular, for a prime $\pi$ of $F$ the unit $x^g/\pi$
corresponds modulo $\mathfrak p_K^{gl}$, by dividing the
polynomial relation by $\pi$. The induced identification on
the subgroup is the comparison of triples of length
\[
                    L=\Psi_{K/F}(l)=gl-w_{K/F}.
\]
It is this shorter length that is functorial under the
extension and under isomorphisms over isomorphisms of the
base. For the equivalence relation on morphisms and its
semilinear application see \cite[Th.~3.2 and Cor.~3.3]{Kea05},
and for the subgroup identification and compatibility in
towers see \cite[\S2.2.5 and Rem.~2.2.1]{AV24}.
For example, in transporting an automorphism acting
also on the base, comparison of the two polynomial relations
has error of valuation at least $g(l+1)$. Resolution at the
corresponding root loses the different $g-1+w_{K/F}$, giving
precision $1+L$ on a prime. The last conjugate distance is
strictly less than $1+L$ by the break bound. We use the
same compatibility under further truncation. The longer
representative need not be canonical.
\end{proof}

\begin{lemma}[Transport of local constants]\label{tr:eps}
Suppose the fields $F,F_*$ have isomorphic triples of length
$l$, with the indicated identification of the Weil quotients.
Let $\psi,\psi_*$ be additive characters trivial on the
ideals of exponent $c$ and nontrivial on those of exponent
$c-1$. Suppose they agree under the identification
\[
           \mathfrak p_F^{c-l}/\mathfrak p_F^c
        \simeq\mathfrak p_{F_*}^{c-l}/\mathfrak p_{F_*}^c
\]
given by the corresponding tensor power of the module.
Then corresponding representations of these Weil quotients
have the same local constants with self-dual measures.
\end{lemma}
\begin{proof}
We include the deduction from induction in dimension zero
to specify which local constant theorem is used. Scaling by
corresponding powers of primes reduces to $c=1$, since the
determinants correspond. Unramified twists have the same
effect, by equality of the dimensions and conductors. By
additivity we can therefore suppose that the representations
factor through corresponding finite quotients. Indeed each
irreducible has finite image after an unramified twist by
Schur's lemma applied to a power of Frobenius centralizing
the inertia image.

For a virtual character $D$ of degree zero of a finite group,
one has an integral expression in characters
$\Ind_H(\chi-1)$ with $\chi$ linear. To see this, apply
Brauer induction to the trivial character and multiply by
$D$. The resulting characters on elementary subgroups have
degree zero. Such a subgroup is nilpotent, and each of its
irreducibles is induced from a line. For the latter fact
one may work on the Sylow factors, pass to the faithful
quotient and use a nonscalar element central modulo scalars.
Its eigenspaces are permuted transitively, reducing the
degree. The difference between a permutation character on
cosets and its degree is handled along a subnormal chain
with cyclic prime quotients, using the sum of the nontrivial
characters at each step. This proves the assertion. Subtracting
the dimension of our representation, we may consequently
compare on the fields $K$ above the one-dimensional factors
with the trace characters, by \eqref{intro:lambda}.

The trace character on $K$ has conductor ideal of exponent
$1-w_{K/F}$. We need its values on
$\mathfrak p_K^{1-gl}/\mathfrak p_K^{1-w_{K/F}}$.
Take the representatives $\pi^{-l}xu$, $u\in\mathcal O_K$,
choosing lifts corresponding at length $gl$. These arguments
correspond at the required length by the assertion on
$x^g/\pi$. The quantity $\Tr_{K/F}(xu)/\pi$ is integral and
corresponds modulo $\mathfrak p_F^l$. In fact over the
unramified subfield multiplication by $x$ is the companion
matrix. Setting its last column to zero makes multiplication
by $xu$ strictly triangular. The trace is thus a polynomial
each of whose terms contains a nonleading coefficient, and
division by $\pi$ leaves a polynomial in corresponding data
modulo $\pi^l$. The unramified trace preserves this precision.
This proves the assertion for the trace characters. A line
of break strictly less than $L$ is determined on
$K^\times/U_K^L$. Its Tate sum with this additive character
uses at most these $L$ digits and the given prime value.
The unramified case uses just the prime value and the conductor.
The self-dual volumes agree because the conductor ideals
have corresponding exponents and the residue fields agree.
This proves the lemma.
\end{proof}

\subsection{Descent of the group comparison}
We will use an auxiliary extension to compare groups at a
bound larger than the available length on the original field.

\begin{lemma}[The center of the truncated Galois group]\label{tr:center}
The group $\Gamma_F(c)$ has trivial center for every $c>0$.
In this group the centralizer of any open subgroup is trivial.
\end{lemma}
\begin{proof}
The center of the tame quotient is trivial. Indeed Frobenius
acts faithfully on tame inertia since $q_F$ has order $n$
modulo $q_F^n-1$ for arbitrarily large multiples $n$ of any
given integer. Tame inertia has no Frobenius-fixed elements
other than the identity.

A nontrivial central element $z$ would therefore belong to
the image of wild inertia. Choose a finite quotient detecting
it and take the field $J$ fixed by the subgroup generated by
its image. A character of this cyclic subgroup detects $z$
and gives a character over $J$ of break $<\Psi_{J/F}(c)$.
On passing to the union of the finite unramified extensions of
$J$, consider the direct limit under norm pullback of the
principal unit characters of this bounded break. Frobenius
minus the identity is onto on this group. Indeed the
successive quotients, by the trace formula on each positive
grade, are the additive residue closure with Frobenius or
its inverse. The assertion follows successively on the finite
filtration. On wild inertia the detecting character is thus
a quotient of a character by a Frobenius conjugate over a
finite unramified extension of $J$, at the same strict bound.
The latter character also kills $G_F^c$ by the subgroup rule.
Its quotient is trivial at $z$ by centrality, a contradiction.
Finally an element centralizing an open subgroup is central
in the closed subgroup they generate. This subgroup is again
of the indicated form by the subgroup rule.
\end{proof}

\begin{corollary}[Recovery from the outer action]
For an open normal subgroup $N$ of $\Gamma_F(c)$
with quotient $Q$ there is a topological isomorphism
\begin{equation}\label{tr:outer}
 \Gamma_F(c)\simeq
 \operatorname{Aut}(N)\mathop{\times}_{\operatorname{Out}(N)}Q
\end{equation}
by conjugation and projection. Here automorphisms are continuous.
\end{corollary}
\begin{proof}
For a given element of $Q$ every lift of its outer action
differs from one chosen lift by conjugation by a unique element
of $N$. This proves the assertion, including continuity of
the inverse by compactness on each of the finitely many cosets.
For an open subgroup which need not be normal, its normalizer
modulo that subgroup likewise injects into its outer automorphism
group, by the second assertion of Lemma~\ref{tr:center}.
\end{proof}

\subsection{Norms under a cyclic action}
We record the precision gained in computing a norm from a
known action. In comparisons of digit expansions take
Teichm\"uller representatives on the mixed characteristic
side and the corresponding constants on the other. A
relative precision $R$ on a prime means an error of valuation
at least $1+R$.

\begin{lemma}[Precision of a cyclic norm]\label{tr:weight}
Let a cyclic group of order $p$ act on each of two fields
of residue characteristic $p$, with common positive break
$t$. Suppose its generators $\sigma$ agree on residue digits
and on specified uniformizers $z$ to relative precision $R>t$.
Then the expressions for the norms of $z$ in these uniformizers
agree to relative precision $(p-2)t+R$. For corresponding
principal units $1+h$ with $v(h)\ge i>0$ the analogous
absolute precision is $(p-2)t+R+i$, provided their digits
agree modulo the ideal of that exponent. In mixed
characteristic cap the relative precision for the prime and
the absolute precision for the units at $v(p)$, measured
in the upper field.
\end{lemma}
\begin{proof}
For the prime all terms in the product have valuation at
least $p$, so we may factor out $z^p$ before taking residues
modulo $p$. Thus in either assertion the calculation of
the digits up to the stated limit is in characteristic $p$.
Put $\partial=\sigma-1$.
For a nonconstant series beginning in degree $i$ the series
$\partial^j h$ has degree at least $i+jt$. At $j>0$ its error
has degree at least $i+jt+R-t$ up to the precision under
consideration, by substitution and induction,
since use of a different generator series gains $R-t$ in
one of the $j$ differences. With $v=z$ or $1+h$ expand
\[
       \prod_{a=0}^{p-1}\sum_{j=0}^{p-1}
                            \binom{a}{j}\partial^j v.
\]
For a monomial of positive weight $w$, the sum of the selected
positive indices $j$, its coefficient is zero modulo $p$
if $w<p-1$. Indeed sum the products of the binomials over
distinct places and remove the inequalities by inclusion
and exclusion. Every diagonal sum factors into sums of
polynomials of degree less than $p-1$ over $\mathbb F_p$.
The multiplicity factorials are invertible since fewer than
$p$ positive places occur. The term of weight zero is $v^p$.
Every other surviving term costs at least $(p-1)t$ and its
error gains $R-t$. For the prime these valuations are relative
to $z^p$, and for a principal unit one gains at least $i$
in addition. This gives the two bounds.
\end{proof}

\begin{proposition}[Truncation after tame preparation]\label{tr:high}
Let $F$ be of characteristic zero, $e_0=v_F(p)$,
$1\le r<e_0$ integral with $p\nmid r$, and $\pi$ a prime
of $F$. Put $F_*=k_F((\pi_*))$. There is a filtered
identification, preserving residue Frobenius,
\begin{equation}\label{tr:id}
       \Gamma_F(r+r/p)\simeq\Gamma_{F_*}(r+r/p).
\end{equation}
For finite tame extensions $F_a/F$ of ramification $a$ use
primes $\pi_a$ with $\pi_a^a=[c]\pi$, for a residue unit $c$,
and the same convention on the other side. These fields
correspond under \eqref{tr:id}. The induced comparison on
characters of break at most $ar$ is the digit identification
on $F_a^\times/U_{F_a}^{ar+1}$, including the value at $\pi_a$.
\end{proposition}
\begin{proof}
Take on both sides
\[
        x^p-x=\pi^{-r},\qquad y=x^s\pi^j,\qquad -rs+pj=1.
\]
The equation defines a totally ramified extension $E/F$ of
degree $p$, by valuations. The equation for the increment
of $x$ is integral over $E$ and reduces to $Z^p-Z$. Indeed
every mixed coefficient has valuation at least
$pe_0-(p-1)r>r$. Thus the extension is cyclic and the
generator $\sigma$ with increment reducing to one has
$\sigma x-x\equiv1\bmod\mathfrak p_E^r$. The element $y$
is a prime, and
\[
       y^r=x^{-1}(1+\pi^r x)^j,\quad
       \Nr_{E/F}y=\pi,\quad
       \sigma y/y\equiv 1+s y^r\bmod\mathfrak p_E^{2r}.
\]
The same identities hold on the other side. The two actions
therefore agree on the triples of length $2r$ on $E,E_*$,
since $pe_0>2r$. By \eqref{tr:outer} the resulting
identification of $\Gamma_E(2r)$ with $\Gamma_{E_*}(2r)$
extends to \eqref{tr:id}, as $\Psi_{E/F}(r+r/p)=2r$.
It preserves the residue projection since two extensions
of that projection would differ by a homomorphism of a
finite group into $\widehat{\mathbb Z}$.

The groups of index greater than $r$ correspond by the
subgroup rule. To see the assertion at $r$, pass to
$G_F/G_E^r$. The images of $G_F^r$ and $G_E$ are normal,
intersect trivially and generate the quotient. Moreover
$G_E/G_E^r$ has trivial center. Thus the image of $G_F^r$
is the centralizer of $G_E/G_E^r$. This determines it,
and $G_E/G_E^r\simeq G_F/G_F^r$ identifies the earlier
filtration by the subgroup rule.

Pass first to any unramified extension, using the same
identifications of residue closures. Over $F_a$ the field
$E'=EF_a$ has a prime $y_a$ with
\[
             y_a^a=[c^{1/p}]y,\qquad
             y_a^p/\pi_a\in U_{E'}^1 .
\]
Indeed $y^p/\pi$ is principal by the norm identity and the
trivial residue action, so take its unique principal $a$-th
root and use $(a,p)=1$ to solve the two power equations.
It follows by taking $a$-th powers and comparing initials
that $\Nr_{E'/F_a}y_a=\pi_a$. The extension over the
unramified enlargement of $E$ is given by the indicated
tame equation. For the generator over $F_a$ use the
principal $a$-th root of $\sigma y/y$. This identifies
the order-$p$ action on the triples of length $2ar$ and
gives the same intermediate field on the other side.
In detail the comparison on $E'$ is obtained by restriction
from that on $E$. In the normalizer of its group the indicated
action is distinguished by its outer action, by
Lemma~\ref{tr:center}. This proves the assertion about
the tame fields. These identifications also respect the tame
maps. For instance, if $b=ad$ and $\pi_b^d=[u]\pi_a$ in a
common unramified enlargement, then
$y_b^d=[u^{1/p}]y_a$. The $a$-th powers agree by the
equations, and the initials agree by taking $p$-th powers.
This also treats conjugates, while the unramified action
is the given one on the coefficients. Thus restriction and
the action on the subgroups by tame field maps agree up to
inner automorphisms.

Apply Lemma~\ref{tr:weight} at $t=ar$, $R=2ar$.
The expansions of $\pi_a$ in $y_a$ agree to relative
precision $par$ and the norms of corresponding principal
units agree modulo $\mathfrak p_{E'}^{par+1}$.
Here $v_{E'}(p)=pae_0>par$. Consequently the latter agree
modulo $\mathfrak p_{F_a}^{ar+1}$ in the $\pi_a$ digits,
as is seen by subtracting successive positive powers of
$\pi_a$. Residue units have the $p$-th power norm.
A character of break at most $ar$ restricts to one of
break at most $ar$ on $E'$. Hence its transport and
the digit identification agree after norm pullback.
In this argument a principal unit on $E'$ need only be
specified through grade $ar$ for the character evaluation,
so we are free to use matching lifts to the longer precision
in the norm calculation.

The possible discrepancy is a character of the cyclic
extension. The values on the prime already agree by its
norm description, and the values on residue units agree
as well. On taking the union over unramified extensions
by norm pullback, the discrepancy on principal characters
is a homomorphism to the fixed line of order $p$ given
by this extension. It commutes with residue Frobenius.
Indeed the group identification commutes with unramified
restriction and Frobenius by the preceding compatibility.
The digit identification has the same property since
the truncated products for the unramified norm agree.
All finite unramified degrees are used here. Frobenius minus the identity
is onto on the source by the proof of Lemma~\ref{tr:center}
and is zero on this line. Thus the discrepancy vanishes.
Norm pullback along unramified extensions is injective on
principal characters, giving the assertion at the original
residue field.
\end{proof}

A rational choice of $r$ arbitrarily close to $e_0$ from
below will mean that we first pass to a totally tamely ramified
field of degree prime to $p$, multiplying $r,e_0$ and the
other upper bounds by this degree. The numerator of $r$ may
always be chosen prime to $p$. We use the same auxiliary field
for all further tame extensions in Proposition~\ref{tr:high}.

\subsection{Recovery over an inducing field}
In Proposition~\ref{tr:high} choose conductor-one characters
of $F,F_*$ agreeing on grades $1-r$ through zero. This is
possible by $r<e_0$. On the extensions use their traces.
Let $K/F_a$ be totally ramified of degree $g$ with normal
closure of breaks strictly below $ar(1+1/p)$. Write
\[
 \begin{gathered}
       n=a r g,\qquad w=w_{K/F_a},\qquad U=n-w,\qquad
       u=\Psi_{K/F_a}(ar),\\
       0\le\delta<1/p,\qquad
       s_K=\Psi_{K/F_a}\big(ar(1+\delta)\big).
 \end{gathered}
\]
Suppose $G_{F_a}^{ar(1+\delta)+}$ fixes all embeddings of
$K$. Thus $s_K=U+n\delta$ by continuity. Write $K_*$
for the extension corresponding by \eqref{tr:id}.

\begin{proposition}[Transport of the inducing field]\label{tr:inducing}
Suppose
\begin{equation}\label{tr:stop}
      U>0,\qquad u<(1-p\delta)n,\qquad s_K<n-1 .
\end{equation}
The identification on the subgroup over $K$ through break
$s_K$ inclusive is induced by an isomorphism of triples of
length $M=\lfloor s_K\rfloor+1$. The trace characters on
$K,K_*$ correspond at this length after multiplying the
argument of one by a unit in $U_{K_*}^{U}$. In particular
the arithmetic local constants agree for corresponding
representations with breaks at most $s_K$ whose determinant
is trivial on $U_K^U$.
\end{proposition}
\begin{proof}
Let $E'=EF_a$ as before and put $H=KE'$. Its normal closure
over $F_a$ is in the strict upper bound $ar(1+1/p)$. Set
\[
   s_H=\Psi_{H/K}(s_K),\qquad
   R=\Psi_{H/E'}(2ar)=\Psi_{H/F_a}\big(ar(1+1/p)\big).
\]
Over $E'$ the comparison at length $2ar$ induces one on $H$
of length $R$. Here $R\le 2ar e(H/E')<v_H(p)$, so the
comparison can be written in digits. The semilinear
action of $\Gal(H/K)$
corresponds at that length. Indeed a lift of the action on
$E'$ is transported as a morphism to the conjugate extension,
with the extension precision described before
Lemma~\ref{tr:eps}. Its outer action on $\Gamma_H(R)$
is the transported one. By the normalizer assertion after
\eqref{tr:outer} this identifies the lift in the ground
quotient, so the fixed field is the one specified by
\eqref{tr:id}.

If $H=K$ truncate to $M$, since $R>s_K$ and $R$ is integral.
In the unramified case $R-s_K=n(1/p-\delta)>0$.
A prime of $K$ corresponds to a fixed class of primes in
$H_*$ to relative precision $R$. Expanding in any prime of
$K_*$ shows its residue digits are fixed by the residue action,
so we may use a prime of $K_*$ in this class. This gives the
asserted triple on $K$ by unramified extension and
\eqref{tr:outer}.

Otherwise $H/K$ is totally ramified cyclic of degree $p$.
Let $t$ be its break. Restriction of the character defining
$E'/F_a$ gives $t\le u$. We have
\[
  s_H=t+p(s_K-t),\qquad R=s_H+n(1-p\delta),\qquad R-t>s_H .
\]
Here the last strict inequality follows from \eqref{tr:stop}
and the middle equality uses the last linear segment.
Take matched primes $z,z_*$ of $H,H_*$ and put
$x=\Nr_{H/K}z$, and likewise for $x_*$. The generator of
$\Gal(H/K)$ is distinguished by its first displacement.
Lemma~\ref{tr:weight} gives the series of $x$ and $x_*$
in $z,z_*$ to relative precision
\[
                       (p-2)t+R>p s_K .
\]
Only absolute precision strictly greater than $p(1+s_K)$
is needed. This is available since $v_H(p)\ge pn$ and
$s_K<n-1$.

Use the digit identification in $x,x_*$ at length $M\le n$.
Under it the lifted Eisenstein polynomial of $z$ over $K$,
evaluated at $z_*$, has valuation strictly greater than
$p(1+s_K)$. Indeed all the nonleading coefficients have
positive $x$-valuation. The error from the prime has the
precision just proved and the discarded coefficients have
valuation at least $p(M+1)$. The same estimate on coefficients
holds after substituting $z_*+z_*^{1+t}V$ and comparing
with the polynomial on the other side of the identification.
Divide by $z_*^{p(1+t)}$. The reduction has $p$ distinct
roots given by the initial displacements, including zero.
The value at zero has valuation greater than $p(s_K-t)$.
Hensel lifting at zero therefore gives a root differing from
$z_*$ by an element of valuation greater than $1+s_H$.
Thus the induced comparison on $H$ agrees with the old
one at length $\lfloor s_H\rfloor+1$, with the same
generator. Indeed its first displacement survives since
$t\le s_K\le s_H$, including equality.

More explicitly, choose $s_K<c<M$ so close to $s_K$
that $\Psi_{H/K}(c)<\lfloor s_H\rfloor+1\le R$.
The two identifications then agree up to inner automorphism
on $\Gamma_H(\Psi_{H/K}(c))$ and agree on $\Gal(H/K)$.
Consequently \eqref{tr:outer} gives agreement on
$\Gamma_K(c)$, which includes the entire break $s_K$.
The same reasoning applies in the unramified case and
after any unramified extension.

It remains to compare the trace characters. Their conductor
ideals have exponent $1-w$. We first match the $U$ digits
starting at $1-n$. With the specified primes of $K,K_*$
all the coefficients of positive degree in
$\Nr_{K/F_a}(1+Zx)$ agree modulo $\mathfrak p_{F_a}^{ar+1}$.
In fact every character on $F_a^\times/U_{F_a}^{ar+1}$
corresponds by Proposition~\ref{tr:high}. Its restriction
has break at most $u\le s_K$, so corresponds by the
identification just proved, also after unramified extension.
This gives equality of the norms at every residue lift $Z$
to the stated precision. Over a sufficiently large residue
field interpolate on distinct lifts. All positive coefficients
are in the positive ideal and digit arithmetic there agrees
through grade $ar$. Newton's identities then give the same
precision on $\Tr_{K/F_a}(x^j)$ for every $j\ge1$, without
division.

The polynomial of $x$ now determines the expression of
$\pi_a$ in $x$ to relative precision $n$. Indeed the
constant coefficient is a prime of $F_a$. As a power
series equation in $\pi_a$ the derivative is a unit, and
the errors from the positive coefficients have valuation
at least $g(ar+1)=n+g$ in $K$. The terms start in degree
$g$ and $v_K(p)>n$, so residue carries start beyond the
required precision. Consequently
\[
                   \pi_a^{-ar}[\lambda]x^j,\qquad
                    1\le j\le U,\quad \lambda\in k_{F_a},
\]
give corresponding representatives of the successive digits
starting at $1-n$. To evaluate their traces first use the
positive power traces just computed. Only grades $1-ar$
through zero on $F_a$ occur modulo the additive kernel.
After the tame trace only exponents divisible by $a$ survive.
These give grades $1-r$ through zero with the same residue
multipliers and residue trace on the two sides. Thus the
characters agree on this entire subquotient.

A character corresponding on the full $M$ digits can now
differ from the trace character by a change of scale in
$U_{K_*}^{U}$, by the duality of the additive ideals.
The determinant is carried by the triple on
$K^\times/U_K^M$, with $U\le M$, so it is trivial on
the corresponding scale correction under the stated
hypothesis. Lemma~\ref{tr:eps} and the determinant rule
for change of scale prove the last assertion.
\end{proof}

\section{Bounded tensors at a reference of smaller degree}
\label{tw:sec}

In mixed characteristic suppose the comparison is known through
degree $m/p$, and the existence assertion in degree $m$ has
been proved on all bases. We use the resulting assignments,
including the comparisons of one wild class. Here $D\mid m/p$,
$D>1$, and $T$ has degree $D$. Put $A=A_T$, $B=B_T$,
$e_0=v_F(p)$ and suppose
\[
         v_T\le e_0,\qquad 0<2H<B.
\]

\begin{definition}[Columns]
We consider $X$ with $d_X\mid m$ and $a_T(X)<H$, using
the scaled condition over every finite tame extension.
Write $d_X=lD$, as the smaller degrees are excluded by
the definition of $B$. We call the members with $l=1$
the columns.
\end{definition}

Theorem~\ref{proj:main} applies with
$\widehat W=C_F(T)$, by \S\ref{rk:sec}, since the pair
with $T$ is already known.

\begin{lemma}[The central character and the adjoint conductor]
For $X$ as above one has
\begin{equation}\label{tw:center}
 \Sw_F\big(\det X/(\det T)^l\big)<H/D,\qquad
                  A_X=A\quad(l=1).
\end{equation}
\end{lemma}
\begin{proof}
The first character is the restriction to embedded
ground units and primes of the central character on the
residual field. Its break there is less than $H$ by the
lower comparison in degree $l$, since the determinant
of the residual Weil representation has break at most
its slope. The second equality follows from \eqref{proj:S}.
These assertions hold on all the testing fields in their
own units.
\end{proof}

\subsection{The choice of a bound}
The following estimates will also give room for the smaller
tests of the transported reference. Write $J=J_T$.
For a fixed finite set of orders in the open interval we
may decrease $H$ slightly to have $H\ne J(e_0)$. Choose
$r<e_0$ sufficiently close to $e_0$, making the initial
tame change of Proposition~\ref{tr:high}. We use the
original units, so on a further tame field $F_a$ the
ramification index $a$ includes this initial change. Put
\[
 \begin{gathered}
 z=\max\{r,v_T,(A+H)/D^2\},\qquad
 \delta=z/r-1,\qquad \theta=1-p\delta,\qquad x=H/(Dr).
 \end{gathered}
\]
Since $J(e_0)\ge e_0$ and $2H<(D+1)e_0$ by
\eqref{rk:bounds}, we can arrange
\begin{equation}\label{tw:room}
       H<(D+1)r/2,\quad x<3/5,\quad
       \delta<(D-1)/(2D^2),\quad z+H/D^2<r(1+1/p).
\end{equation}
Indeed only the third term in the maximum can have a limit
greater than $e_0$, and then its excess is
$(H-J(e_0))/D^2<(D-1)e_0/(2D^2)$. The last assertion
follows by addition, using $D\ge p$.

\begin{lemma}[Comparison of bounded representations]\label{tw:modules}
Over the fixed preparation and each further tame extension,
there is a totally wild $T_*$ of degree $D$ on the side of
equal characteristic and a bijection $X\mapsto X_*$ on
the indicated sets, using $T_*$ as reference. It preserves
degrees and transports the tensors $X\otimes Y^\vee$ by
\eqref{tr:id}. It commutes with tame extension and tame
twists. The last cut for $T_*$ is at least $2H$ in
original units.
\end{lemma}
\begin{proof}
We have $J(z)\ge H$. Thus the modules $X\otimes T^\vee$
and the algebra $\End T$ have breaks at most $z$,
by Lemma~\ref{ram:metric} and scalarity above $z$.
Transport the algebra with its Galois action. The action
has finite image since a power of Frobenius acts by a
scalar on $T$. Choose a linear lift of this projective
action on the absolute group of the Laurent series field.
Indeed the central extension by the kernel of
$\mathrm{SL}_D(\C)\to\mathrm{PGL}_D(\C)$
has obstruction in $H^2(G_{F_*},\mu_D(\C))$ with
trivial action. This vanishes by the Artin--Schreier
sequence and the normal basis theorem for a factor of
order $p$, and then by a filtration for $D$. Here one
takes continuous cohomology and the inverse image of the
finite projective image in $\mathrm{SL}_D$ is finite.
The lift $T_*$ is irreducible on wild inertia since the fixed
endomorphisms there are just scalars. There is no imposed
upper bound on the breaks of the lift itself. Use its
restrictions on the tame fields.

Contract a transported right module over the full matrix
algebra with this lift. Explicitly, if $M_X$ denotes the
transport of $\Hom(T,X)$, put
\[
                  X_*=M_X\otimes_{\End T_*}T_*.
\]
The evaluation isomorphisms identify
$M_X\otimes_{\End T_*} M_Y^\vee$ with $\Hom(Y_*,X_*)$,
so all the indicated tensors correspond. Indeed these
contractions already give $\Hom(Y,X)$ on the original
side, where both factors have the same scalar action
above $z$ in original units. Taking $Y=X$ proves wild
irreducibility as for $T_*$. Taking $Y=T$ gives
preservation of the orders. Restriction and tame
translation commute with the contraction. The inverse uses $T$ in the same way, since
$J_{T_*}=J_T$ and $v_{T_*}=v_T$ in the same units.

To justify also the cut, a smaller test for $T_*$ at
order $<2H$ would have tensor with $T_*^\vee$ of breaks
at most $\max\{z,(A+2H)/D^2\}$ in original units.
This follows as above, including when the two entries
disagree above $z$. This maximum is strictly below the
comparison bound by \eqref{tw:room}. Applying the inverse
construction to this module gives a smaller test of the
same order for $T$, a contradiction. The argument applies
on each tame field.
\end{proof}

\subsection{Bounds from the commutant}
Use $J_V$ also for a semisimple representation $V$ of any
degree, with the same integral of commutant dimensions.

\begin{lemma}[The commutant integral under restriction]\label{tw:J}
For a totally ramified $K/F$ of degree $g$ one has
\[
      J_{V|_{W_K}}(\Psi_{K/F}(c))\le gJ_V(c).
\]
If $V$ of degree $d$ has all slopes $\le c$ after a character
twist, then $J_V(c)\ge dc$. Finally, for totally wild $V$,
with $\beta=1-1/p$, one has
\begin{equation}\label{tw:min}
     \beta\min_\chi\Sw(V\chi)/d\le A_V/d^2 .
\end{equation}
\end{lemma}
\begin{proof}
For $L=G_F^u$, $L'=L\cap G_K$, the commutant dimension
for $L'$ is at most $[L:L']$ times that for $L$, by
summing squared absolute values of the character in a
finite quotient. The derivative preceding \eqref{tr:last}
gives the first assertion.

For a totally wild $V$ of slope $\le c$ use induction on
$d$. A primitive test $W$ of degree $b$ has slope at most
$c$, since a higher slope would make $S(V,W)$ divisible by
$d$. Thus \eqref{wit:adj} gives
\[
     A_V\le(d/b-1)dbc+(d/b)b(b-1)c=d(d-1)c .
\]
The assertion begins with a line. This proves the second
bound for such $V$. For general $V$ remove the twist and
take a finite tame extension stabilizing all the irreducible
wild constituents. Extend each as in \S\ref{count:low}
and apply the bound with the scaled index. Their individual
commutants are contained as a direct sum in the full
commutant, giving the assertion after division by the tame
ramification index.

Write $\tau_V$ for the minimum in \eqref{tw:min} without
$\beta$ and put $\alpha_V=A_V/d^2$. The minimum exists
by integrality. For the same primitive test put
$y=S(V,W)/(db)$. Then
$\alpha_V=(1-b/d)y+(b/d)\alpha_W$. If $y\ge\tau_V$ this
suffices. Otherwise $\tau_W=\tau_V$ by
Lemma~\ref{ram:metric} applied to the minimizing lines,
and $y\ge\alpha_W$ by the same lemma. Induction gives
\eqref{tw:min}, starting with the zero minimum on a line.
\end{proof}

\subsection{Choice of an inducing field}
We use three ranges, with $r$ sufficiently close to $e_0$
as before.
\begin{enumerate}
\item\label{tw:low} If $v_T<e_0$ and $H<J(e_0)$, then
$z=r$.
\item\label{tw:end} If $v_T=e_0$ and $H<J(e_0)$, then
$z=e_0$ and $\delta$ can be made arbitrarily small.
\item\label{tw:high} If $H>J(e_0)$, then $z=(A+H)/D^2$
and $J(z)=H$.
\end{enumerate}
For the second range choose $0<b<e_0$ such that $T$ is
irreducible on $G_F^b$, and $0<b_0<b$ with $Db_0<H$.
We can require
\begin{equation}\label{tw:tiny}
             p^2\delta r/(p-1)<b_0 .
\end{equation}

\begin{lemma}[Small self twists]
In case \textup{\ref{tw:end}} a column on any testing field has no
self twist of positive break at most $ab_0$.
\end{lemma}
\begin{proof}
In the
line case of \eqref{proj:tensor} twisting by such a $\chi$
multiplies the residual character by $\chi\circ\Nr_{E/F_a}$
for the reference field $E$ over that testing field. On
the earlier group $J_*$ the determinant increments have
valuation at least $\lceil aB/(2D)\rceil$, by expanding
the determinant of a chain increment. Thus the twist is
trivial there. On the field shifts it is the indicated
norm character. Its break is at most $aDb_0<aH$, since
the norm takes a principal increment of depth $i$ to
one of depth at least $\lceil i/D\rceil$. A fixed column
forces this multiplier to be trivial by injectivity, hence
fixes the reference too. By \eqref{inv:twist} and
uniqueness in degree $D$ this gives a self twist of $T$
trivial at $G_{F_a}^{ab}$.
Its intertwiner would be scalar by irreducibility on that
group, contradicting the nontriviality of $\chi$.
\end{proof}

\begin{lemma}[Choice of the inducing tower]\label{tw:tower}
After further tame preparation of degree prime to $p$ there
is a tower of totally ramified cyclic extensions of degree
$p$ with composite $K/F_a$ and a totally wild $P$ such that
\[
              X=\Ind_{W_K}^{W_{F_a}}P,\quad g=[K:F_a]>1,
              \qquad u<\theta n .
\]
Here and below $X$ also denotes its restriction after the
preparation and we use the notation of \eqref{tr:stop}.
The normal closure has breaks at most $az$ and
\begin{equation}\label{tw:est}
     u\ge\theta n/p,\qquad
     0\le u-U\le(p-1)n\delta/p,\qquad
     s_K=U+n\delta<n-1 .
\end{equation}
In cases \ref{tw:low} and \ref{tw:end} a column stops at
the first step.
\end{lemma}
\begin{proof}
Make a joint Sylow preparation as in \S\ref{line:sec}.
Use a monomial presentation of $X$ in this group. A
chain of subgroups of index $p$ from the stabilizer of
the inducing line to the full group gives the asserted
cyclic steps. Wild inertia is transitive on the inducing
lines by irreducibility, so each extension is totally
ramified and every intermediate inducing block is totally
wild. Above $az$ the action on $X$ is scalar by its
agreement with $T$ there. It therefore fixes each line
and all intermediate cosets. This gives the normal closure
bound also if a step has break exactly the current image
of $az$.

Stop at the first strict inequality $u<\theta n$, initially
having $u=ar$. A step at or above the current image of $ar$
does not increase that image and so stops, as $\theta>1/p$.
In case \ref{tw:low} any positive first break suffices.
In case \ref{tw:end} the first break of a column exceeds
$ab_0$, since the cyclic character is a self twist. The
subgroup formula and \eqref{tw:tiny} again give a strict
stop.

Suppose a line were reached without stopping. Then each
step was below the current image of $ar$ and $U=u$.
In case \ref{tw:high} the restriction of $T$ to $K$
twisted by the inverse of this line has all breaks at
most $s_K$, because the line occurs in the restriction
of $X$. Thus Lemma~\ref{tw:J} gives
\[
             D(\theta+\delta)n\le D s_K
                  \le gaJ(z)=gaH=Dnx .
\]
But $\theta+\delta>x$. For $D>p$ this follows from
$\theta>9/10$, and for $D=p$ from
$\theta>(p+1)/(2p)>x$ by \eqref{tw:room}.

In case \ref{tw:end}, until the last break of the
permutation representation the derivative of
$\Psi_{K/F_a}$ is at most $g/p$. Indeed every nontrivial
orbit size is divisible by $p$ and all orbit sizes are
equal. The length of this initial interval truncated at
$ar$ is at most
\[
              \frac{n-u}{g(1-1/p)}
                \le \frac{ap^2\delta r}{p-1}<ab_0.
\]
Hence $G_{F_a}^{ab}$ fixes every inducing line. Since
$a_T(X)<aJ(e_0)$, the restrictions at $ae_0$ have a
common constituent. It is a character invariant by
$G_{F_a}^{ab}$ from one of these lines. Its isotypic
space in $T$ must be all of $T$ by irreducibility at $ab$.
This contradicts the nonscalar action at its last projective
break $ae_0$.

Thus the strict stop occurs. At the preceding field the
image $v$ of $ar$ was at least $\theta n/p$, and $u\ge v$.
For last cyclic break $c$ we have $c\le v+n\delta/p$ by
the last linear segment there. Hence
$u-U=(p-1)\max(0,c-v)$, proving the first two estimates.
Since $w=n-U>p\delta n$ and $w\ge p-1$, we obtain
$n-s_K=w-n\delta>(1-1/p)w>1$.
\end{proof}

\subsection{The determinant at the stopping field}

\begin{lemma}[Strict bounds at the stopping field]
In all three cases the following strict inequalities hold:
\begin{equation}\label{tw:kill}
       pU>s_K,\qquad U+v_K(p)>s_K,\qquad
                          \Psi_{K/F_a}(arx)<U .
\end{equation}
\end{lemma}
\begin{proof}
For the first, $U/n\ge(\theta-(p-1)\delta)/p$ by
\eqref{tw:est}, and
$(p-1)(1-(2p-1)\delta)>p\delta$ even at
$\delta=(p-1)/(2p^2)$. The second follows from
$v_K(p)>n$. For the third, convexity gives an upper
bound $xu$. If $D\ge p^2$, then
$(u-U)/u\le(p-1)\delta/\theta<1-x$, as desired.
This suffices also for $D=p$ when $u=U$. Otherwise the
last break exceeds $v$ and $u=v$. The last cyclic
step leaves the change of numbering through $arx$
unchanged. On the preceding field the derivative bound
in the proof of Lemma~\ref{tw:tower}, followed by the
final slope $g/p$, gives
\[
  \Psi_{K/F_a}(arx)
       \le \max\{nx/p^2,\ v-(1-x)n/p\}.
\]
The first term applies if the final segment starts beyond
$arx$, the second otherwise. Both are strictly below $U$,
since $v\ge\theta n/p$ and
\[
      (p-1)\delta<\min\{1-x,\theta-x/p\}
\]
by \eqref{tw:room} at $D=p$. This proves \eqref{tw:kill}.
In particular a character of break $\le s_K$ has $p$-th
power trivial on $U_K^U$ by the binomial formula.
\end{proof}

Take another member $Y$ of degree $kD$. If one entry is
a column use it as $X$, reversing the arguments by duality
if necessary. Put $V=P\otimes Y_K^\vee$, with subscripts
denoting restriction. Then
\begin{equation}\label{tw:det}
 \det V=
      \det(P\otimes T_K^\vee)^k
       \left((\det Y/(\det T)^k)|_{W_K}\right)^{-\dim P}.
\end{equation}
The second character is trivial at $U$ by \eqref{tw:center}
and \eqref{tw:kill}. The first inner determinant has break
at most $s_K$ since the two actions are scalar with the
same character above that break. Thus the only further
case needed is a column $X$, of degree $D$.

\begin{lemma}[The determinant of a column]\label{tw:column}
For a column $X$ one has
$\det(P\otimes T_K^\vee)|_{U_K^U}=1$.
\end{lemma}
\begin{proof}
Write $K_i$ for the successive fields, $g_i=p^i$,
$P_i$ for their inducing blocks, $P_0=X$. Telescoping
the determinants gives
\[
 \det(P\otimes T_K^\vee)=
 \left((\det X/\det T)|_{W_K}\right)^{D/g}
 \prod_{i\ge1}
 \left(\left.
 \frac{(\det P_i)^p}{(\det P_{i-1})|_{W_{K_i}}}
                              \right|_{W_K}\right)^{Dg_{i-1}/g},
\]
where the product ends at $K$. The first factor is trivial
at $U$ as in \eqref{tw:det}. Each ratio after restriction
has break at most $s_K$, since it is a product of quotients
by conjugates which agree on the common scalar above this
break. If $g<D$ all its exponents are divisible by $p$,
so \eqref{tw:kill} suffices. If $g=D$ the exponent for
$i=1$ is one.

When $D=p$ the one cyclic step has break $c>par\delta$.
This is immediate in case \ref{tw:low}, and follows from
\eqref{tw:tiny} in case \ref{tw:end}. In case \ref{tw:high}
the $p-1$ nontrivial powers of the cyclic character occur
in $\End X$ along with the trivial line. Thus
\[
          (p-1)(az-c)\le J_X(az)-az=a(H-z),
\]
where \eqref{tw:center} gives the equality. Consequently
$c>ar/2>par\delta$ by \eqref{tw:room}. Writing $P=\xi$
and taking a generator $\sigma$ of $\Gal(K/F_a)$, the
character $\xi^\sigma/\xi$ has break at most $s_K$.
On $U_K^U$ it is invariant by $\sigma$, since
$U+c>s_K$, and has exponent dividing $p$ by
\eqref{tw:kill}. Hence the cyclic ratio is its
$-p(p-1)/2$ power there, which is trivial.

Suppose finally that $g=D\ge p^2$. We are in case
\ref{tw:high}, by Lemma~\ref{tw:tower}. A bound on the
last cyclic displacement would not control the term with
$i=1$. Instead make a common twist of $X,T$ minimizing the
slope of $X$, and twist the inducing line $\xi$ by restriction.
The desired determinant and the relative center do not
change. With $N=\Sw_K\xi$ after this twist we have
\[
    N+w=\Sw_{F_a}X\le
      \frac{aA}{D\beta}=\frac{aD}{\beta}(z-H/D^2)
\]
by \eqref{tw:min} and $A_X=aA$. Since $T_K\xi^{-1}$
has slopes at most $s_K$, Lemma~\ref{tw:J} gives
$D s_K\le gaH$. Subtracting $w=n(1+\delta)-s_K$ yields
\[
     \frac Nn\le \frac{s_K}{n}+
             \frac{1+\delta}{p-1}-\frac{x}{D\beta}
                 \le x+\frac{1+\delta}{p-1}<\frac34 .
\]

By \eqref{tw:est} we have
$DU/n\ge D(\theta-(p-1)\delta)/p>1$ and
$U/u\ge 1-(p-1)\delta/\theta>3/4$.
Thus $\xi^D$ is trivial at $U$, since the $D$-th power of a
unit there has depth at least $\min(DU,U+v_K(p))$.
On principal units the new determinant of $X$ is the
restriction of $\xi$ to embedded ground units by transfer.
Its break is below $3ar/4$, and the same is true of the
new determinant of $T$ by \eqref{tw:center}. Its restriction
to $W_K$ has break at most $3u/4<U$ by convexity. This
proves triviality of $\xi^D/(\det T)|_{W_K}$ as required.
\end{proof}

\subsection{Arithmetic local constants}

\begin{proposition}[Comparison of the arithmetic constants]\label{tw:eps}
For $X,Y$ as above with distinct wild restrictions, the
arithmetic pair factors agree with those of $X_*,Y_*$
for the comparison characters of Proposition~\ref{tr:inducing}.
This holds over every tame testing field of the prepared base,
including all tame translations of either entry.
\end{proposition}
\begin{proof}
Put $Z=X\otimes Y^\vee$. By Lemma~\ref{tw:modules} its
transport is $Z_*=X_*\otimes Y_*^\vee$, with the same
breaks. Both have no inertia invariants. The possible
reversal before \eqref{tw:det} causes no difficulty.
We may use the inverse additive characters on both fields
and apply the functional equation with the duals.
After the Sylow preparation we have $Z=\Ind_{W_K}^{W_{F_a}}V$ with
$V=P\otimes Y_K^\vee$. The module comparison identifies
this induction with the corresponding induction for $Z_*$,
since the permutation representation on the embeddings
and $V$ on the subgroup are trivial on the group strictly
above $az$. No individual transport of $P$ is required.
By \eqref{tw:det} and Lemma~\ref{tw:column} the determinant
condition of Proposition~\ref{tr:inducing} holds. This
gives equality on $K$ with the trace characters. The induction
constants of each odd cyclic step are one, by pairing
opposite characters in the permutation representation and
using their trivial values at $-1$. This gives equality
on the prepared field. The same proof applies to any
tame translate, since the scalar restrictions and the
determinant bounds on principal units are unchanged.

To remove this additional preparation compare all tame
variations there. They identify the two arguments $P_Z$
by \eqref{ret:actual}, since the initial of an embedded
element is preserved by the corresponding tame equations
and inclusion on valuation and residue classes is injective.
The same equation shows that the quotient of central
values raised to the preparation degree has order dividing
four, by self-duality of the two permutation representations.
On the other hand \eqref{ret:primaryformula} shows that
the quotient itself has $p$-power order. Indeed modulo
$p$-power roots the determinant expression there is
$\det Z(P_Z)^{-1/(d_Xd_Y)}$. The prime-to-$p$ part on
units and the value on a prime modulo $p$-power roots
correspond by Proposition~\ref{tr:high}. Indeed extend
the restriction of $\det Z$ to principal units trivially
on a prime and residue lifts. This character has finite
$p$-power order, as does its transport, and the remaining
factor is tame. Thus we need the digit assertion of that
proposition only for the tame factor. The normalized Gaussians
correspond by the residue and prime identifications.
As the preparation degree is prime to $p$, the quotient
is one. This proves the proposition.
\end{proof}

\section{Recovery of truncated fields from the Tate factors}
\label{isom:sec}

We give a version valid both in the comparison of
\S\ref{tw:sec} and for two fields over the same ground
field with no bound imposed by absolute ramification.

\begin{definition}[Comparison of shifts]
At length $h$ a comparison of shifts will mean an
isomorphism of the groups of nonzero elements modulo
$U^h$, preserving valuation and induced by an isomorphism
of triples of length $h$. On units it is induced by the
ring map, and the image of a prime is specified through
relative precision $h$. Equivalently these multiplicative
identifications are additive modulo the minimum valuation
of the summands plus $h$, as one sees by factoring out
the corresponding power of a prime.
\end{definition}

\subsection{Characters of bounded conductor}
Let $M/F$ and $N/F'$ be totally ramified of the same degree
$D$ a power of $p$, $D>1$. Fix a common identification of
residue fields and of the initial classes of ground primes.
Use on $M,N$ additive characters of conductor exponent $1-A$
with $A\in\mathbb Z$. Take all corresponding tame changes
of the ground fields, with their residue extensions and
tame prime equations, and on the composite fields use the
trace characters.

\begin{definition}[The family of character maps]
Fix $H>0$. On each such pair,
with ground ramification index $a$, consider a bijection
\[
    f:\{x\text{ a character of }M_a^\times:\Sw x<aH\}
       \longrightarrow
       \{y\text{ a character of }N_a^\times:\Sw y<aH\}.
\]
Here $M_a,N_a$ denote the composites, with the residue
extensions understood. Suppose that $f(1)=1$, that $f$
preserves the Tate factors of every quotient, and that
the bijections commute with tame extension, transport of
the fields and multiplication by corresponding tame
characters. For the latter correspondence use the tame
characters pulled back by norm from the grounds, including
all unramified characters.
\end{definition}

\begin{theorem}[Recovery from Tate factors]\label{isom:fixed}
For the family $f$ above, assume one of the following conditions.
\begin{enumerate}
\item $F=F'$ with identical ground coordinates in mixed
characteristic and $f(x)$ and $x$ have the same restrictions
to the ground multiplicative group on every field.
\item $H\le\min\{v_M(p),v_N(p)\}$, using infinity in equal
characteristic, and $f$ carries characters of $p$-power
order to characters of $p$-power order.
\end{enumerate}
Then there is a unique comparison of shifts
$\phi:N\longrightarrow M$ through length $\lceil H\rceil$
giving $f(x)=x\circ\phi$. It identifies the additive
characters on the corresponding quotient of length
$\lceil H\rceil$ ending at the conductor ideal. In
the first case it fixes the ground shifts at this precision.
Its induced tame comparisons through length $\lceil aH\rceil$
give all the indicated bijections and additive identifications.
\end{theorem}

\begin{proof}
The residue norm on a totally ramified field of degree $D$
is the $D$-th power, an automorphism on residue units, and
the norm of a prime has valuation one. Thus all tame
characters occur in the hypothesis. The induced map on
initials fixes the residue units and is uniquely specified
on a prime. It identifies the embedded initials of the
ground fields, by applying the norm to embedded elements
and using the $D$-th power again. In the first case a
character of $p$-power order has image of $p$-power order.
Indeed this holds on embedded ground elements, on principal
units and on residue lifts. A prime to the $D$-th power
is a ground prime times a unit. These arguments also
apply on all tame extensions. Equality of the factors
preserves the Swan conductor of each quotient by the
exponent and Euler factor. The new conductor exponents
of the additive characters are $1-aA$ by the tame different.

\subsection{Comparisons below half the bound}
In one pair of fields put $b=\lceil aH/2\rceil$. We first
show that $f$ is multiplicative on the characters of Swan
conductor $<b$. Recall the following immediate calculation
in the Tate sum. For a character $z$ of Swan conductor $t>0$
its stationary argument $Z$ has valuation $n_t=-aA-t$
and is defined by
\[
        z(1+y)=\Psi(Zy)\qquad(v(y)>t/2),
\]
where $\Psi$ denotes the additive character. Twisting by
$u$ of Swan conductor $i<t/2$ multiplies the central
value by $u(Z)^{-1}$. Indeed average on
$U^{\lfloor t/2\rfloor+1}$ in the sum. The surviving
arguments lie in $Z U^{\lceil t/2\rceil}$. The same value
of $u$ is obtained for $z/x$ if $\Sw x+i<t$ and
$\Sw x<t$, since the two prescriptions agree on the
subgroup of depth $t-i$.

Take $x,u$ of orders below $b$, where order in this proof
means Swan conductor. We may make a further totally
ramified tame change of residue degree one and arbitrarily
large index. Scale all the orders and continue to use $a$
for the total index. Choose two consecutive integers $t$
below $aH$ and above
$\max\{2i,i+\Sw x\}$. Compare the pairs of arguments
$(z,xu),(z,x)$ and $(z,u),(z,1)$, for every $z$ of order
$t$. The two ratios agree by the preceding calculation.
On the target side $f(xu)/f(x)$ has order $i$, so the
same calculation gives
\[
          (f(xu)/f(x))(Z')=f(u)(Z')
\]
for the stationary arguments $Z'$ of $f(z)$. By
surjectivity these fill the shells of valuations $n_t$,
since the indicated unit prescription extends to a
character. The two consecutive shells determine the whole
character. On removing the refinement the only discrepancy
could be in the kernel of norm pullback. We may first
remove tame and unramified factors so the discrepancy has
$p$-power order. The kernel is killed by the tame degree
here, prime to $p$. This proves the assertion.

Whenever we have multiplicativity through orders $<h$,
duality gives a valuation preserving multiplicative
isomorphism $\phi$ modulo $U^h$. Indeed the valuation
is specified by unramified characters, and evaluations
on the remaining finite group give the unit part by
finite duality. We show that it is additive to this
precision. Use corresponding primes. On the shell of
valuation $-aA-j$, $0\le j<h$, the unit Fourier
coefficients of the additive characters at characters of
conductor $j+1$ agree by their Tate sums. For $j>0$ the
coefficients at smaller conductors vanish by summation
over the last unit digit. For $j=0$ the omitted trivial
coefficient agrees by the sum of a nontrivial residue
character on the nonzero residues. Higher coefficients
vanish by invariance. Fourier inversion therefore identifies
the additive characters on the entire length-$h$ quotient.
Extend $\phi$ by zero on zero in the truncated integer
rings, using multiplicativity to define it at all valuations.
For $x,y$ in the source ring multiply the proposed addition
identity by the images of all elements of valuation $-aA-h+1$
and evaluate the additive character. It holds by the
identification just proved, also for summands in the
conductor ideal. The units span the integer ring additively,
so additive duality gives the identity modulo the ideal of
exponent $h$. This proves the assertion on the triples,
including the prime. In case (i) the ground restriction
condition identifies every embedded ground shift by
character separation.

\subsection{Two successive orders}
Take a field with $b\ge4$, and fix an integer $v<aH$ with
$p\nmid n_v$. We prove the result for the characters of
order at most $v$ on this field. Starting with $h=b$ suppose
we have the comparison at length $h$, and $h\le v$.
Temporarily extend it to length $t+1$ where
$t=\min(v,h+1)$, using any lift of the image of a prime.
In case (ii) this is possible by residue expansions since
$t+1$ does not exceed either absolute ramification index.
In case (i), for a prime $\pi$ of $N_a$ and a lift $\pi'$
of its image let $P$ be its Eisenstein polynomial over
the ground field. We have
\[
                         v_{M_a}P(\pi')\ge D+h .
\]
Indeed the addition rule modulo the minimum input valuation
plus $h$ applies to the polynomial relation, since ground
shifts agree. Substitution over the ground therefore gives
a ring map to length $h+2$, surjective by the residue and
prime images, hence an isomorphism. With the same prime
on shifts it extends the old comparison. This construction
allows carries. We require the embedded ground shifts to
agree only to the old precision for the moment.

Write in these provisional coordinates $E_x=f(x)/x$.
The transported additive character in the Tate sums is a
change of scale by some $c\in U^h$ by the agreement through
length $h$ and additive duality. The $E_x$ have $p$-power
order by removing tame factors as before. We claim
\begin{equation}\label{isom:error}
           \Sw E_x\le s-h\qquad (h\le s=\Sw x\le t).
\end{equation}
Indeed compare with all characters of order $<h$.
The change of scale gives the same multiplier for each
such test. Integrate first on $U^h$ in the Tate sums.
A coset at an argument $Z$ survives exactly when it gives
the linear prescription on this subgroup, since $2h>s$.
The surviving cosets form a single translate of
$U^{s-h+1}/U^h$. Fourier inversion by all unit characters
modulo $U^h$ identifies the supports and gives proportional
values there. In particular the two linear prescriptions
on $U^h$ agree, since a surviving coset gives both.
Thus $E_x$ is trivial on $U^h$. After the common scale
multiplier has been removed, the values on the surviving
cosets differ by evaluation of $E_x^{-1}$. Taking ratios
therefore shows triviality on $U^{s-h+1}$, giving
\eqref{isom:error}.

For every $x$ of order at most $h$, $E_x$ is therefore
unramified, since a $p$-power character is trivial on residue
units. Put $P(x)=E_x(\pi)$ in the provisional coordinates.
If $p\nmid n_h$, comparing $x$ with the trivial character
gives
\[
                         P(x)^{n_h}=x(c).
\]
Both sides are one at lower orders. Hence $P$ is an additive
character of the last digit of $x$ by invertibility of the
$n_h$-th power on $p$-power roots.

If $p\mid n_h$, we have $t=h+1$ by the choice of $v$.
Fix a character $y$ of order $h+1$. Compare $x/y,1/y$
with $f(x)/f(y),1/f(y)$ respectively. The errors
$E_x/E_y,1/E_y$ have order at most one, strictly below
$(h+1)/2$, and kill $c$. The variation rule gives
\[
           P(x)^{n_{h+1}}\,E_y^{-1}(Z_{x/y}/Z_{1/y})=x(c).
\]
Here on units of depth $h$ the linear prescriptions for
$x$ and $1/y$ add. Their arguments have valuations at
least $n_h$ and exactly $n_{h+1}$ respectively.
Consequently the quotient of the two displayed arguments
belongs to $U^1$ and its class modulo $U^2$ is linear
in the grade-$h$ digit of $x$. As $E_y$ is trivial on
$U^2$, the second factor is an additive character of that
digit. Now $p\nmid n_{h+1}$, giving the same conclusion
for $P$.

By perfect residue duality change $\pi'$ by a unit of
grade $h$ giving precisely $P(x)$ under $x$ for all such
$x$. This leaves the map on units unchanged modulo $U^{h+1}$,
since the prime has changed only in absolute grade $h+1$.
It now induces $f$ through order $h$. The shell inversion
above recovers the additive window through length $h+1$
and, in case (i), the ground shifts are again identified.
This proves the induction.

It follows that $f$ is multiplicative on its entire domain
on every field. Indeed take any two characters, pull them
to a totally ramified tame extension of sufficiently large
index, and take $v$ above both pulled orders with
$p\nmid n_v$. Apply the result there and remove the
refinement as in the first step. This proves multiplicativity
before any comparison between the choices of prime images
on different fields. Applying shell inversion with
$h=\lceil aH\rceil$ now gives a unique comparison on
each field separately.

\subsection{Compatibility of the prime images}
For any inclusion of testing fields the comparisons commute
with norm on the shifts to the precision on the smaller
field. Indeed this is dual to the stipulated compatibility
with pullback, and the norm takes the deeper kernel to
the smaller kernel by the tame norm bound. They also
commute with field automorphisms by uniqueness.

First take a totally ramified cyclic tame extension of
degree $e$ on a testing field. The image of an embedded
prime is invariant. In coordinates using an $e$-th root
of a residue multiple of the original prime, only relative
degrees divisible by $e$ occur in its expansion, by tame
inertia. Thus it is an embedded shift through the prescribed
precision. The norm rule identifies its $e$-th power with
the $e$-th power of the old image to length $\lceil aH\rceil$
on the smaller field. The two initials already agree by the
ground norm convention. The $e$-th power is injective on
principal units. Hence the image of the old prime agrees
to relative precision $\lceil eaH\rceil$ on the extension,
and the new prime image is forced by its $e$-th power
and initial. This is the induced comparison of triples
for a tame extension, at the indicated truncation.

Next take an unramified extension of arbitrary degree.
The image of an embedded prime is again invariant, so its
digits lie in the smaller residue field. Suppose its first
difference from the old image is at relative grade
$1\le j<aH$. Choose a totally ramified cyclic tame extension
of degree $e$ large enough that $ej+1<eaH$, after a
preliminary unramified extension of degree prime to $p$
if necessary. Such preliminary extensions already respect
the prime images by the norm rule and the prime-to-$p$
power on principal units. We can take for $e$ the order of
the multiplicative group of the enlarged residue field,
which is unbounded. The preliminary enlargement can also
be taken disjoint from the specified unramified extension.

Use the total extension on both unramified fields with the
same root prime $w$, adjoining the root of a residue multiple
of the old prime. Such a choice is available by a tame
ground extension since $(D,e)=1$. By the totally ramified
case the two images of $w$ differ first at relative grade
$ej$, with coefficient the original difference divided by
$e$. Evaluate unramified norm compatibility on
$1+[\lambda]w$. One may compare on the larger unramified
field with the unramified extension of the smaller
substitution, which commutes with norm by multiplying
the Frobenius conjugates. The difference on this unit
at absolute grade $ej+1$ is the nonzero relative coefficient
times $\lambda$ in the corresponding residue coordinates.
On norm it gives the trace of this product, zero for all
$\lambda$ by compatibility. This contradicts residue trace
duality, including when the unramified degree is divisible
by $p$. Thus the substitutions agree also on the primes.

Finally a totally ramified tame extension becomes cyclic
after unramified enlargement. The preceding two conclusions
therefore apply to every inclusion, since unramified
extension is injective on the truncated shifts. The
induced comparison on an extension uses the same residue
coordinates, with the root image fixed by the corresponding
ground initial. This proves the theorem.
\end{proof}

\section{Comparison below half the last depth by change of characteristic}
\label{bc:sec}

\begin{theorem}[Comparison below the last half]\label{bc:half}
In mixed characteristic let the comparison be known through
degree $m/p$ and suppose that $\mathcal R_F(X)$ is nonempty
for all $X$ of degree $m$, simultaneously over all fields.
Let $T$ have degree $D>1$ dividing $m/p$, with
$v_T\le v_F(p)$. For $X,Y$ of degree $m$ with
\[
              a_T(X),a_T(Y)<B_T/2
\]
the assignments of Proposition~\ref{inv:bij} give equality
in \eqref{intro:eps}.
\end{theorem}
\begin{proof}
It suffices to treat different wild restrictions. Take $H$
strictly between the larger order and $B_T/2$ as in
\S\ref{tw:sec}. Pass to the initial totally tame preparation
there and fix its additive characters. We work simultaneously
on all the further tame extensions. To simplify the notation
in this section absorb the initial ramification index into
the units on the prepared base. In particular $a$ now denotes
the ramification index over that base. Use the identifications
of Lemma~\ref{tw:modules}, and write $M,N$ for the fields
in the two split presentations of the references, in mixed
and equal characteristic respectively. The additive characters
on these fields are those given by \eqref{proj:add}, of
conductor exponent $1-A$, and their traces. Theorem~\ref{proj:main}
applies on both sides, with the union of all strictly smaller
bounds if $B_{T_*}=2H$.

For any member $Z$ of the family of \S\ref{tw:sec} of
degree $lD$ take the assigned representation and apply the
inverse of Theorem~\ref{proj:main}. Write $R(Z)$ for the
Weil representation corresponding to the result over $M$
by the lower correspondence in degree $l$. Define
$R_*(Z_*)$ over $N$ in the same way. This only uses degrees
$l\le m/D\le m/p$ on the two fields. The slope of each
returned representation is less than $H$. In this proof
the pair with the reference identifies the interval,
including the reference itself by its common-class
comparison. All these operations commute with the specified
tame changes. For $l<m/D$ they have inverses onto the
respective intervals by the lower correspondences and
Theorem~\ref{proj:main}.

\subsection{Columns}
For a column write $R(Z)=x$ and $R_*(Z_*)=f(x)$. This
gives a bijection on the two sets of characters of order
$<H$ fixing the trivial character. In fact all four maps
used here have inverses in this degree. For columns with
distinct wild classes Proposition~\ref{tw:eps}, the two
degree-$D$ comparisons and \eqref{proj:eps} give equality
of the Tate factors of the quotients.

For one wild class the arithmetic tensor is a tame twist
of $\End Z$. The calculation of Proposition~\ref{tw:eps}
through the equality on the Sylow preparation applies
unchanged. Indeed the determinant calculation did not
require distinct classes, and the comparison on the
stopping field preserves the inertia invariants and the
action of Frobenius. Remove the scalar line on that
preparation. Its tame twists correspond by the matching
ground initials and the Tate sum. The remainder is positive
by wild irreducibility. Its argument of tame variation
therefore corresponds before preparation by \eqref{res:incl}
and injectivity. Its untwisted central value is one on
both sides by Lemma~\ref{diag:sign} and oddness of $D$.
This gives the arithmetic equality for every such twist,
including the scalar line and the spectral exponents.
The two degree-$D$ comparisons and projection now prove
the required quotient equality also in this case.

All tame characters of the projection fields come from
ground tame characters by norm. Thus the multiplication
rule in Theorem~\ref{isom:fixed} holds by tame translation
of the modules. The compatibility with inclusions and
isomorphisms of the tame fields follows from transport
of the references, using the compatible prime equations
in the proof of Proposition~\ref{tr:high}. For $x$ of $p$-power order
the determinant of $Z\otimes T^\vee$ has $p$-power order,
since it is the $D$-th power of the restriction of $x$
by \eqref{proj:center}. Its transport is the analogous
power for $f(x)$. Totality and the $p$-power degree imply
that $f(x)$ itself has $p$-power order, as in the proof
of Theorem~\ref{isom:fixed}. Since $H<Dv_F(p)$, case (ii)
of that theorem gives a comparison of triples
\[
                 \phi:N\longrightarrow M
                     \quad\text{of length }\lceil H\rceil ,
\]
including the additive characters and the prime images,
inducing all the character correspondences. Denote the
resulting transport on Weil representations of slopes
$<H$ from $M$ to $N$ by $\phi^*$. The induced comparisons
under tame extension are understood with the scaled
cutoff. The subgroup and truncation rules of
\S\ref{tr:sec} allow us to use them simultaneously on
all finite tame extensions of $M$, by \S\ref{ram:tests}.

\subsection{Return by smaller tests}
We claim
\begin{equation}\label{bc:mate}
                       R_*(Z_*)=\phi^*R(Z)
\end{equation}
for every indicated member on every such extension.
We have proved the assertion for $l=1$. Induct on $l$
simultaneously on the extensions. Take any totally wild
test of degree $j\mid l/p$ of slope below the scaled bound
over that extension of $M$. Its inverse by the construction
of $R$ is a member $V$ of degree $Dj\le m/p$. The
induction hypothesis gives \eqref{bc:mate} for $V$.
Here $Dj<lD$, hence these ground tests are strict even
at $lD=m$. The factors for $R(Z),R(V)$ are the arithmetic factors
for $Z,V$, by the lower comparison over $M$, projection
and the strict comparison over the ground field. The same
assertion in equal characteristic holds for the starred
entries by Theorem~\ref{et:table}. Proposition~\ref{tw:eps}
identifies the two ground factors. All slopes of the
residual tensor are below the scaled bound, so
Lemma~\ref{tr:eps} identifies its factor with that for
the two transported residual entries. Transporting back
to $M$ and using Theorem~\ref{rec:bounded} proves
\eqref{bc:mate}. The use of every tame extension in that
theorem includes the possible unramified extension of
degree $p$.

In the pair $X,Y$ both relative degrees are now $m/D$.
Their residual comparison over $M$ is available, including
equal degrees, since $m/D\le m/p$. Thus
\eqref{proj:eps} expresses the desired split factor as
the arithmetic one for $R(X),R(Y)$. Apply
Lemma~\ref{tr:eps} and \eqref{bc:mate} to these two
entries. In equal characteristic the resulting factor
is the arithmetic one for $X_*,Y_*$ by projection and
Theorem~\ref{et:table}. Proposition~\ref{tw:eps} gives
precisely the arithmetic factor for $X,Y$.

This proves the result after the initial preparation,
including all tame twists there. Restore the trace of the
original additive character by the center identities.
The arguments of variation agree over the original field
by \eqref{ret:actual} and injectivity. By the same formula
the quotient of central factors is killed by the degree
of this preparation, prime to $p$. It is one by
Theorem~\ref{ret:primary}. This proves the theorem.
\end{proof}

\section{Projection and a cyclic extension}\label{cyc:sec}

The comparison in this section uses the strict comparisons at
the next degree. The point is to find the field on which
restriction is given by the norm even on the uniformizer. The
order of a projected character alone does not determine this
operation.

\subsection{The range and the hypotheses}
Assume $p\ge11$. Use the cyclic extension and notation
of \S\ref{ram:cyclic}, with $D>1$ and both $T,T'$ totally wild.
Use split partners of $T,T'$ of degree $D$ and fix the two
presentations of Theorem~\ref{proj:main}. Denote their fields by
$E/F,J/K$ and their last proper depths by $B_E,B_J$, in the
respective field units. Put
\[
 d=S_F(T,T\epsilon)-A_T,\qquad h>d,\qquad
                          h'=ph-(p-1)d .
\]
Thus $d$ denotes the distance called $r$ in \S\ref{ram:cyclic}.
We require
\begin{equation}\label{cyc:range}
                 2h<B_E,\qquad 2h'+(p-1)d<B_J .
\end{equation}
Use the following hypotheses throughout the section.
\begin{enumerate}
\item The correspondence with all pairs, centers, inverse
and tame compatibilities is given through degree $D$ over
all fields in use. In particular it is given through $p$
over the projected fields.
\item For totally wild inputs of degree $pD$ arising by
induction in the proof below, we have split partners with
the correct centers and pair comparisons against degree
$D$. We require these assertions also on every finite tame
extension of the ground field. For the inductions in
\eqref{cyc:column} the strict tests include the tests of
the lifted partner on all these fields.
\end{enumerate}
Here the comparisons include the spectral parameter. All
fields of definition, chosen references and characters are
transported on a change of the ground field. All depths
including $d,h,h'$ scale by its ramification index.
By \S\ref{ram:tests} this provides every finite tame extension
of each of $E$ and $J$. In particular one must allow residue
degrees divisible by $p$.

\begin{definition}[Additive characters]
For $\psi_F$ of conductor one put $\psi_K=\psi_F\circ\Tr_{K/F}$,
and take $b_K$ such that $\psi_K^0=\psi_K(b_K\,\cdot\,)$
has conductor one. Use $\psi_F,\psi_K^0$ for the presentations
and write
\begin{equation}\label{cyc:scale}
 \Psi_E=\psi_F\circ\ell_E,\qquad
 \Psi_J(z)=\psi_K^0\big(\ell_J(b_K^{-D}z)\big).
\end{equation}
\end{definition}

\begin{lemma}[Change of scale]
For projected pairs the scale $b_K^{-1}$ becomes $b_K^{-D}$.
The conductors of $\Psi_E$ and $\Psi_J$ are $1-A_T$ and
$1-pA_T-(p-1)d$, respectively.
\end{lemma}
\begin{proof}
For a pair of projected degrees $i,j$ the determinant
in the change of scale by $b_K^{-1}$ has exponents $Dj,-Di$
on the two centers. In \eqref{proj:center} the reference factors
cancel. The resulting character and the power of the absolute
value are exactly those for the projected pair at $b_K^{-D}$,
since $[J:K]=D$. The conductors of $\Psi_E,\Psi_J$ are respectively
\[
  1-A_T,\qquad
  1-A_{T'}-D^2(p-1)b=1-pA_T-(p-1)d
\]
by \eqref{proj:add} and Lemma~\ref{ram:blocks}. These conventions
use the whole trace character at each step.
\end{proof}

Write $T[x]$ for the arithmetic entry corresponding to the
lift of a character $x$ of $E^\times$ with $\Sw x<h$.
Similarly write $T'[\xi]$ for $\Sw\xi<h'$. One can use
$\Sw x=0$ for a tame or unramified character. Denote the
character obtained by $RT[x]$ by $F_0(x)$, so that
\begin{equation}\label{cyc:action}
                     RT[x]=T'[F_0(x)] .
\end{equation}
This definition is justified below.

\begin{definition}[Precision of a comparison]
A comparison of shifts
$U\colon L\to J$ through grade $a\ge0$ is a valuation preserving
isomorphism of multiplicative groups modulo units of grade
$>a$, respecting addition in the following sense. On the quotient
of the ideal of exponent $i$ by the elements of valuation
$>i+a$ it induces an additive isomorphism for every integer $i$.
This is the isomorphism of truncated triples of length
$\lfloor a\rfloor+1$ with its maps on the tensor powers of the
module. For additive characters of conductor $c$ require agreement
on the ideal of exponent $c-1-\lfloor a\rfloor$. All assertions
on an open range mean through each strictly smaller cutoff.
A displacement on a nonzero element is measured relative to
its valuation.
\end{definition}

\begin{theorem}[Cyclic restriction after projection]\label{cyc:main}
The map $F_0$ is a homomorphism with kernel of order $p$.
Let $L/E$ be the extension cut out by this kernel. It is
totally ramified cyclic of degree $p$, of break $d$.
There are comparisons of shifts
\[
                 U\colon L\longrightarrow J
                   \qquad\text{below }h'
\]
fixing $F$, carrying $\Psi_L=\Psi_E\circ\Tr_{L/E}$ to $\Psi_J$
and satisfying
\begin{equation}\label{cyc:norm}
                F_0(x)\circ U=x\circ\Nr_{L/E}
                          \qquad(\Sw x<h).
\end{equation}
They can be taken compatibly on the tame extensions. Up to
$\Gal(L/E)$ they are unique on this range in such a system.
In particular the norm of $U^{-1}z$ agrees with $\Nr_{K/F}z$
below $h$ for $z\in K^\times$.
\end{theorem}

The proof will use two identities for Tate factors. We first
derive them from actual pairs. Then we recover the additive and
multiplicative identifications from these identities.

\subsection{The high test and the two identities}

\begin{lemma}[The kernel of restriction]
The rule \eqref{cyc:action} defines a homomorphism. Its kernel
consists of the $p$ labels of $T\epsilon^i$ and cuts out a
totally ramified cyclic extension $L/E$ of break $d$.
The extension commutes with tame base change.
\end{lemma}
\begin{proof}
By Lemma~\ref{ram:blocks}, the constituents of $RT[x]$ have order
$<h'$ at $T'$ after unramified extension if necessary. Every
totally wild member of this set of degree dividing $D$ has
degree $D$ by Theorem~\ref{proj:main} and hypothesis (i).
Thus $RT[x]$ is totally wild and \eqref{cyc:action} is defined.
It commutes with unramified translations with unchanged prime
value. In fact these translations on the label field are
unramified translations from the base by total ramification
and Theorem~\ref{proj:main}. Also
\begin{equation}\label{cyc:center}
              F_0(x)(z)=x(\Nr_{K/F}z)\qquad(z\in K^\times)
\end{equation}
by \eqref{proj:center} applied to the two ratios of determinants.

We recall the variation used with the high test. For a depth
$s<B_E$ above $2\Sw x$ and an opponent of order $s$ at $T$,
variation from $T$ to $T[x]$ in the second position multiplies
the split factor by
\[
                     x\big((-1)^m G(\Gamma)\big)
\]
where $G$ is the opponent's monic of degree $m$ and $\Gamma$
is the reference coefficient. Indeed take the reference with
no further changes after the last proper depth, as in the
proof of Theorem~\ref{proj:main}. The character $x$ simply
multiplies its field scalar, being trivial on the weak part
at that depth. This follows also by taking the one-dimensional
residual action in \eqref{proj:tensor}. The same reference
coefficients can be used in the comparison at $s$. The
opponent agrees above $s$, with a different symbol at $s$,
by Proposition~\ref{split:list} with this prescribed reference
and the calculation at the end of \S\ref{proj:sec}. The
variation is trivial on the groups of degree at least $s/2$.
More precisely its extension to the normalizer is one on
the earlier weak part of \eqref{split:rec}, and multiplier
by $x$ on the field. Thus \eqref{pair:strict} and
\eqref{pair:center} are unchanged at separation and above,
even though the reference character on shallower field
units may have changed. The individual upper unipotent
intersection is unchanged as well. Indeed a nonzero initial
increment below $B_E/2$ in the weak group would be an
invertible graded field multiplier, impossible on a
nilpotent increment. Hence the same compact groups,
centered operators and Whittaker rows give the calculation
of \S\ref{pair:sec}. Only the second field character in
\eqref{pair:central} changes, giving the formula. On the $K$ side the argument
acquires the extra multiplier $b_K^m$ by additive covariance.

On a sufficiently fine tame extension choose an odd integral
depth $t$ with
\begin{equation}\label{cyc:high}
 2h'+(p-1)d<t<\min\{B_J,pB_E-(p-1)d\},\qquad p\nmid t-d .
\end{equation}
Such a choice follows from \eqref{cyc:range}, since the lower
bound is $2ph-(p-1)d$. Over $K$ take degree $D$ tests $P$
having monic $f'-H$, where $f'$ is the reference monic and
$H$ ranges over polynomials of degree $<D$ with
$v_J(H(\Gamma'))=-A_{T'}-t$. Here $\Gamma'$ is the reference
coefficient. Every such polynomial gives a step of multiplier
one at depth $t$ by the powers norm of \S\ref{split:prescribed}.
The strict rule admits an extension by Lemma~\ref{split:half},
and we use hypothesis (i) to take its arithmetic inverse.

The induction $IP$ has order $s=(t+(p-1)d)/p>d$ by
\eqref{ram:mean}. If it has several wild types then all have
order $s$ after the possible unramified extension by the proof
of Lemma~\ref{ram:blocks}. Each has degree $D$, contradicting
nonintegrality of $s$. Thus the induction is totally wild.
It satisfies $2h<s<B_E$. Divide the second identity of
\eqref{ram:adj} for $(P,T[x])$ by its instance at $x=1$.
By the two variations just proved, evaluation of $F_0(x)$
on $b_K^D H(\Gamma')$ is evaluation of $x$ on a shift
independent of $x$. The defect of multiplicativity is therefore
trivial on this entire shell. The shell has valuation congruent
to $d-t$ modulo $p$. Its quotients give all units, and its
valuation together with $D=v_J(\varpi_K)$ generates the
integers. By \eqref{cyc:center} the defect is trivial.

For descent we can make the tame extension have degree prime
to $p$. Compatibility gives triviality after norm pullback.
In particular the defect on the old field is killed by that
degree. It has $p$-power order, since it kills $K^\times$ by
\eqref{cyc:center} and $J/K$ is totally ramified of $p$-power
degree. This proves multiplicativity on every base.
By Clifford theory the fiber above $1$ consists exactly of
the labels of $T\epsilon^i$. They are distinct by purity
of $T'$ and the nonidentity labels have Swan conductor $d$.
Let $\delta$ generate the resulting subgroup. This proves
the assertions on the kernel and on $L$ by local reciprocity.
The kernel on a tame extension is generated by the norm lift
of $\delta$, as its restriction on wild inertia is still
nontrivial. Thus the new cyclic field is the scalar extension
of $L$.
\end{proof}

Fix a generator $\delta$ of the kernel.
Write $N=\Nr_{L/E}$ and denote the Tate factor by
$\gamma(\lambda,\Psi)$. The trace character $\Psi_L$ has
the same conductor as $\Psi_J$, by the different formula.

\begin{lemma}[The two Tate identities]
If $\Sw x<h$, then $F_0(x)$ and $x\circ N$ have the same Tate
factor for $\Psi_J$ and $\Psi_L$, respectively. For each $\xi$
on $J^\times$ of Swan conductor $n=d+C<h'$ with $C>0$ prime
to $p$, there is an inducing character $\eta_\xi$ of $L^\times$,
unique up to conjugacy, such that
\[
 \gamma(\xi/F_0(x),\Psi_J)=\gamma(\eta_\xi/(x\circ N),\Psi_L).
\]
Multiplying $\xi$ by $F_0(y)$ translates this orbit by $y\circ N$
whenever $\Sw y<h$ and $\Sw F_0(y)<n$.
\end{lemma}
\begin{proof}
For all $\Sw x<h$ we have
\begin{equation}\label{cyc:first}
               \gamma(F_0(x),\Psi_J)=\gamma(x\circ N,\Psi_L).
\end{equation}
In fact the comparison of $RT[x]$ with $RT$ over $K$ gives
the product of the comparisons of $T[x]$ with $T\epsilon^i$
by \eqref{ram:adj}. Theorem~\ref{proj:main} gives the product
over $\delta^i$, which is the right side by cyclic induction.
Here the labels of $T\epsilon^i$ occur as a set. No indexing
of them by a chosen generator is required.

For a character $\xi$ on $J$ of Swan conductor
\begin{equation}\label{cyc:generic}
        n=d+C<h',\qquad C>0,\qquad p\nmid C ,
\end{equation}
the same nonintegrality argument proves $IT'[\xi]$ totally
wild, of order $t=d+C/p<h$ at $T$. Project its split image
and take the inverse in degree $p$ over $E$, obtaining
$\tau_\xi$ of slope $t$. The comparison with $T[x]$ gives
\begin{equation}\label{cyc:column}
 \gamma(\xi/F_0(x),\Psi_J)
     =\gamma_E(\tau_\xi\otimes x^\vee,\Psi_E)
                       \qquad(\Sw x<h).
\end{equation}
The projected determinant on $F^\times$ is
\begin{equation}\label{cyc:det}
                       \det\tau_\xi(z)=\xi(z).
\end{equation}
Indeed $IT'$ is the sum of the $T\epsilon^i$, with determinant
$(\det T)^p$, and the determinant quotient of the inductions
is the restriction of $\xi$ to $F^\times$, by transfer.

Replace $x$ by $x\delta$ on every tame testing field in
\eqref{cyc:column}, lifting $\delta$ by norm. These fields
supply all tame extensions of $E$. Theorem~\ref{rec:bounded}
gives $\tau_\xi\delta=\tau_\xi$. Hence
$\tau_\xi=\Ind_{L/E}\eta_\xi$ for a character of $L^\times$,
unique up to conjugacy. Indeed restriction to the subgroup
of index $p$ has endomorphism space of dimension $p$ by
reciprocity, and Clifford theory gives $p$ conjugate lines.
Their Swan conductor is $n$ by cyclic induction. We obtain
\begin{equation}\label{cyc:second}
 \gamma(\xi/F_0(x),\Psi_J)
         =\gamma(\eta_\xi/(x\circ N),\Psi_L).
\end{equation}
If $\Sw F_0(y)<n$ and $\Sw y<h$, the same tests with
$x/y$ give
\begin{equation}\label{cyc:translate}
       [\eta_{\xi F_0(y)}]=[\eta_\xi(y\circ N)] ,
\end{equation}
where brackets denote a conjugacy orbit. This follows from
the same recognition theorem by twisting $\tau_\xi$ by $y$.
The statements persist on every tame extension, since
$p\nmid C$ persists and induction commutes with tame restriction
here by the single double coset formula. In particular the
new $\tau_\xi$ for a norm lift of $\xi$ can be taken to be
the restriction of the old one. Indeed the lift of the old split
partner has the required tests by (ii). Thus
\eqref{cyc:column} on every further tame extension and
Theorem~\ref{rec:bounded} identify the restricted projected
entry even if separate partners were chosen. These arguments use
no comparison of two inductions of degree $pD$.
\end{proof}

\subsection{An estimate using only one testing field}
We need a quantitative observation for the continuation of
\eqref{cyc:norm}. No agreement after an additional tame
extension will be assumed in this observation.

\begin{lemma}[A bound from one testing field]\label{cyc:short}
Let $V_1,V_2$ be totally wild of degree $p$ over $E$, of
the same Swan conductor $N_0=pt$ prime to $p$, and suppose
$|k_E|>p$. Suppose the factors of $V_i\otimes x$ divided
by those of $V_i$ agree for all characters $x$ of Swan
conductor at most $v_0<t$, with $v_0$ integral.
Put $\delta_0=t-v_0$. Suppose
\[
 p^2\delta_0\le H<N_0/2,\qquad
 t/2+(p-1)\delta_0<W<\min(2t/3,v_0)
\]
with $W$ integral. Then
\[
                S_E(V_1,V_2)-(p-1)N_0<H .
\]
\end{lemma}
\begin{proof}
The common change of additive character cancels in the
comparison of ratios, so take $\psi$ of conductor one.
Use the two corresponding minimal split presentations and
\eqref{ld:ratio}. We first arrange that for each coefficient
$B$ and its field character $\lambda$ we have
\begin{equation}\label{cyc:quadratic}
 \lambda(1+y)=\psi\big(\tr(B(y-y^2/2))\big)
                           \qquad(\nu(y)>t/3)
\end{equation}
in ground units. Here $\tr$ is matrix trace.
Use chain units temporarily, so $\nu(B)=-N_0$.
Starting with the strict half, descend through the integers
$N_0/3<j\le N_0/2$. Since $3j>N_0$, the discrepancy on the
field grade $j$ is additive. The matrix trace pairing extends
it as $y\mapsto\psi(\tr(Zy))$ with $Z$ of shift
at least $-j$. Indeed the graded matrix pairing at opposite
shifts is perfect on the individual matrix coordinates.
Replace $B$ by $B+Z$. This still generates a totally ramified
field of degree $p$, since its initial has degree prime to
$p$ in chain units. More explicitly the powers through $p-1$
on a vector of valuation zero have distinct degrees modulo
$p$ and give the split basis. Every nonzero combination acts
by its least shift with invertible initial, so the generated
algebra is a field. Matched field elements of degree $l$
differ by shift at least $l+N_0-j$, by telescoping powers.
For $l>0$ this preserves the simple group, and the old
strict character still has the deep matrix rule for $B+Z$.
For $l\ge j$ the change $y\mapsto y'$ in the field argument
contributes $\psi(\tr(B(y'-y)))$, since the
difference has shift at least $N_0$. This is precisely the
extra term in the new quadratic formula in addition to the
correction by $Z$. Every omitted term has positive shift
under the trace. This proves \eqref{cyc:quadratic}, with
the linear adjustment at the closed half included.

Return to ground units. Choose $c$ of valuation $-v_0$ and
an $x$ having quadratic coefficient $c$ on degrees $>v_0/3$.
For any $y$ of Swan conductor at most $W$ choose a quadratic
coefficient $a$ on degrees $>W/3$, of valuation at least
$-W$. These choices are possible because $z-z^2/2$ identifies
multiplication with addition on the indicated quotients,
by the cubic bound, and characters extend from the subgroup.
Use $c\pm a$ for $xy^{\pm1}$. For each presentation put
$P(c)=\det(B+c)$, $Z=a(B+c)^{-1}$. In the ratio of
\eqref{ld:ratio} at $xy$ and $xy^{-1}$ the field and $x$
factors give additive phases
\[
    -2\tr(BZ),\qquad -2c\tr(Z)
\]
respectively. Indeed $Z$ has shift $\ge t-W>t/3$, and
expanding $\det(1\pm Z)$ to degree two gives the second
formula, since all cubic terms disappear. With the phase
$2pa$ their sum is zero. The remaining factor is
$y(P(c))^{-2}$ since $2(t-W)>W$.
Comparison thus gives
\[
                    y(P_1(c)/P_2(c))^2=1 .
\]
The quotient is principal, by multiplying $x$ by all tame
characters without changing $c$ in \eqref{ld:ratio}.
Consequently its relative difference from $1$ has valuation
$>W$, since $p$ is odd. Interpolate $P_1-P_2$ of degree
at most $p-1$ at $p$ arguments of valuation $-v_0$ and
distinct nonzero initials. Its weight with variable of
valuation $-t$ is greater than
\[
              -pt+W-(p-1)\delta_0>-pt+t/2 .
\]

Identify the powers bases. As in the proof of
Lemma~\ref{sep:class}, the difference of coefficients,
supported in the last column, has shift $>-t/2$. The
simple groups agree, and the two characters agree on
the deep matrix group. We can use $B_1$ for both, with
their actual restrictions to the first field. In particular
a field increment of degree $t/2$, if present, changes
by shift $>t$, so both restrictions obey the same formula
there. Their quotient $\phi$ is trivial on field units of
degree at least $t/2$. By \eqref{ld:ratio} in this common
presentation
\[
             \phi(1+c/B_1)=1\qquad (v_E(c)\ge-v_0).
\]
For integral $c$ this follows already from the half bound.

In field units, for each integer $H\le j\le N_0/2$ choose
$1\le l\le p$ with $lN_0\equiv j\bmod p$. Write
$j=\sum_{i=1}^l j_i$ with
$j_i\equiv N_0\bmod p$ and $j_i\ge p\delta_0=N_0-pv_0$.
This is possible since $j\ge p^2\delta_0$. Take $q_i=c_i/B_1$
of degrees $j_i$. The product
\begin{equation}\label{cyc:difference}
         \prod_{S\subset\{1,\ldots,l\}}
          \left(1-\sum_{i\in S}q_i\right)^{(-1)^{l-|S|}}
\end{equation}
is killed by $\phi$ and has leading increment
$-(l-1)!\prod_i q_i$ of degree $j$. All monomials missing
a variable disappear. The coefficient follows, for example,
by a formal logarithm over the rationals, since the product
has integral coefficients and no term of smaller total degree.
It is nonzero in the residue field even at $l=p$. Varying one
initial and descending in $j$ gives $\Sw\phi<H$.
The last proper depth is $N_0$ in field units, so
Theorem~\ref{proj:main} with a bound between $\Sw\phi$ and
$N_0/2$ gives the assertion by hypothesis (i). The adjoint
Swan conductor here is $(p-1)N_0$ by \eqref{proj:add} with
last monomial $B_1^{p-1}$.
\end{proof}

\subsection{Starting with the low characters}
Put $\beta_x=x\circ N$ and let $c_*$ be the common additive conductor on $L,J$.

\begin{lemma}[Comparison below the break]
There is a unique comparison $U$ through grade $d-1$ carrying
$F_0(x)$ to $\beta_x$ for $\Sw x<d$. It fixes $F$ and
identifies the two additive characters to this precision.
\end{lemma}
\begin{proof}
For $v=\Sw x>d$ the Swan conductors of $F_0(x)$ and $\beta_x$ are both
$d+p(v-d)$ by the cyclic ramification rule and
\eqref{cyc:first}. For $v<d$ both are $v$. At $v=d$ they
are equal and at most $d$. One may also use
\eqref{ram:sum} for both computations. On characters of Swan
conductor $<d$ both maps are isomorphisms onto all such
characters. Indeed they are injective, induce the same
isomorphism on the unramified subgroups and the remaining
quotients have equal finite orders by the common residue field.

Duality gives an isomorphism $U$ of shifts modulo $U^d$
carrying $F_0(x)$ to $\beta_x$ in this range. Here $U^i$
denotes the principal units of grade at least $i$ on the
field in question. To see the duality explicitly, unramified
characters give the valuation. The finite unit duals match,
and the ratio of prime evaluations on the two sides is
evaluation at a unit class by finite duality. This determines
the image of a prime. The map preserves each unit filtration
by the order calculation.

For $1\le j\le d$ the Tate sums of unit characters of conductor
exponent $j$ compare the Fourier coefficients of
\[
      w\longmapsto\Psi_L(\pi^{c_*-j}w),\qquad
      w\longmapsto\Psi_J(U(\pi^{c_*-j}w))
\]
on units modulo $U^j$, where $\pi$ is a prime on $L$.
Indeed choose matching prime values and use \eqref{cyc:first}.
For lower conductors both Fourier coefficients vanish by
summing on the last grade when $j>1$. For $j=1$ the trivial
sums both equal $-1$ in counting measure. Fourier inversion
gives equality on every shell. Applying this to
$\pi^{c_*-d}$ times each of $z,z',z+z'$ in the integer ring
multiplied by arbitrary units proves additivity modulo the
ideal of exponent $d$, by additive duality. Units span the
integer ring additively. Translating by powers of $\pi$
gives exactly our convention on shifts. On $F^\times$ the
map is the identity to this precision. In fact
\eqref{cyc:center} gives $N(U^{-1}z)=z^p$ modulo $U_E^d$
there and $N$ is injective on the low shift quotient, by
the character isomorphism just proved. In particular the
residue identification is the identity.
\end{proof}

\begin{lemma}[Initial lifts]
Write $P$ for the common valuation of $p$ on $L$ and $J$,
with $P=\infty$ in equal characteristic. Then $P\ge (p-1)d$,
and the comparison lifts by substitution of digits below $2d$.
\end{lemma}
\begin{proof}
In mixed characteristic $P=p v_E(p)$. The character $\delta$ of order $p$

has conductor $d$, and all units of grade $>p v_E(p)/(p-1)$
are $p$-th powers by the unit filtration, or the logarithm
on grades $>v_E(p)/(p-1)$. We may lift the map arbitrarily
on a prime through any working precision $<2d$, using
Teichm\"uller digits. Carries have grade at least $P$.
\end{proof}

\begin{lemma}[Lifting a comparison]\label{cyc:carry}
If a comparison through grade $m_0$ fixes $p$ to that relative
precision in mixed characteristic, an arbitrary lift of its
prime image, with the same residue identification, gives a
comparison through any $m_2<m_0+P$ by substitution of digits.
\end{lemma}
\begin{proof}
For a sum of digits at one place, the difference from the
residue digit is a sum of terms $[a_i]p^i$ with $i\ge1$
in the maximal unramified ring. Their coefficients correspond
under the residue identification. Replace $p$ in these terms
by the source prime expansion. Evaluating this expansion on
the target has relative error above $m_0$, so every such
replacement has absolute error above $m_2$ relative to that
place. All new terms start at strictly higher places. Induction
on the number of remaining places therefore proves addition,
starting at any common lower valuation. Products reduce to
sums of products of digits. Bijectivity follows on successive
grades and inversion follows from multiplication.
\end{proof}

\begin{lemma}[The first error]
Below $\min(2d,h')$, one can choose the image of a uniformizer
so that \eqref{cyc:norm} holds for $\Sw x\le d$. At larger
conductors the discrepancy has exponent dividing $p$ and
satisfies \eqref{cyc:firsterror}.
\end{lemma}
\begin{proof}
On any current lift of $U$ through the working precision,
additive duality on the truncated ideal gives
\[
                     \Psi_J(Uz)=\Psi_L(uz),\qquad u\in U_L^d .
\]
The unit assertion follows from the original comparison
through grade $d-1$. Whenever $F_0(x)\circ U=\beta_x$ on
the working range, \eqref{cyc:first} gives $\beta_x(u)=1$.
Put
\[
                   E_x=(F_0(x)\circ U)/\beta_x .
\]
For $v=\Sw x>d$ write $a=p(v-d)$ and assign $a=0$ to
$v=d$. Initially take $d+a<\min(2d,h')$. Then
\begin{equation}\label{cyc:firsterror}
                     \Sw E_x\le a,\qquad E_x^p=1 .
\end{equation}
For the first bound when $\Sw\beta_x=d+a$, use
\eqref{cyc:first} with all twists below $d$. The change by
$u$ contributes a fixed scalar independent of these twists.
Lemma~\ref{ram:tate} with testing bound $d-1$ still holds
for proportional factors, by its proof, and yields the bound.
For the second, note that
\begin{equation}\label{cyc:power}
                 \Sw(x^p)\le\max(v/p,v-v_E(p),0)
\end{equation}
by taking $p$-th powers of units. Here this is $<d$.
When $\Sw\beta_x<d$ the equality $E_x=1$ follows by
surjectivity below $d$ and equality of kernels.

At $a=0$ the only remaining errors are unramified. Their
prime values give an additive functional of the top character
of $\beta_x$ at $d$, since a quotient losing that grade is
already exact. Change the image of $\pi$ by first substituting
$\pi(1+\alpha\pi^d)$ in the source digits. On a prime the
change evaluates the top character on $1+\alpha\pi^d$.
Every functional on the subspace of top characters extends
to the whole residue space, so we can kill all these errors.
The low agreement persists. Recompute $u$ after this and
every subsequent change.
\end{proof}

\subsection{Successive changes of prime}

\begin{lemma}[Successive corrections]
On sufficiently fine tame extensions the norm identity
\eqref{cyc:norm} holds through any prescribed output grade
below $\min(2d,h')$.
\end{lemma}
\begin{proof}
Work first on one sufficiently fine tame extension in integral
grades. Fix a positive multiple $A$ of $p$ with
$d+A+p<\min(2d,h')$. We will improve the assertions
\begin{equation}\label{cyc:invariant}
 \begin{aligned}
       E_x&=1 &&(0\le a\le k),\\
       \Sw E_x&\le a-k &&(k<a\le A)
 \end{aligned}
\end{equation}
from $k$ to $k+1$ as long as $A-k>10p^3$. We retain the
match for $\Sw x<d$ throughout. The case $k=0$ has just
been proved. The initial bound and the exponent assertion
of \eqref{cyc:firsterror} continue to hold.

Take a column \eqref{cyc:generic} with $k<C<A+p$, and put
\[
                 \alpha=\xi\circ U,\quad \eta=\eta_\xi,
                            \quad e=\alpha/\eta .
\]
By \eqref{cyc:second} with the low twists and
Lemma~\ref{ram:tate}, $\Sw e\le C$. Choose $z$ representing
$\eta$ on $U_L^d$ in the rule
$\eta(1+w)=\Psi_L(zw)$. It represents $\alpha$ there too.
The valuation of $z$ is $c_*-1-d-C$, and its leading residue
$z_*$ can be prescribed arbitrarily nonzero by varying $\xi$.
For $0\le a<C$ choose $z_x$ representing $\beta_x$ on
the same group, allowing zero when $\Sw\beta_x<d$. These
coefficients add under multiplication modulo the annihilator,
since $2d>d+C$. For $a>0$ the ratio $z_x/z$ has grade
$C-a$ and the leading coefficient of $z_x$ ranges over
all nonzero residues. Indeed on that grade every quotient
of exact order retains its predicted order, and the graded
cardinalities agree.

Compare \eqref{cyc:second} at $x$ and at $1$. We obtain
\begin{equation}\label{cyc:variation}
        e(1-z_x/z)=E_x(z-z_x)\,\beta_x(u)^{-1}.
\end{equation}
In detail the two corrections to $\eta/\beta_x$ are the
change of additive scale by $u$ and the character $e/E_x$
below the ordinary half. The latter evaluates inversely at
$z-z_x$. This follows by summing the Tate integral first
on $U_L^d$, which restricts the argument to that coset
modulo relative grades $>C$. Both errors kill $u$. Dividing
by the instance at $1$ gives the identity.

At $a=0$ the right side is one. The image of $\beta_x$
on grade $d$ has codimension one over $\mathbb F_p$ by
the kernel and the low isomorphism. Hence at most $p$
possible top characters of $e$ on grade $C$ remain.
The $p$ conjugates of $\eta$ give distinct such values.
In fact a nonidentity automorphism with first displacement
$\sigma\pi/\pi=1+\lambda\pi^d+\cdots$ changes the unit
$1+w\pi^C$ in grade $d+C$ by $C\lambda\bar w$, with $w$
a residue lift. The displacement on each deeper unit is
strictly higher. Thus all conjugate quotients have Swan
conductor $C$, since $p\nmid C$. These choices of $\eta$
leave $z$ unchanged on $U_L^d$. Choose the unique conjugate
with $e$ trivial on grade $C$.

For $1\le l\le p$ take positive $\delta_i<C$ with
$\delta_i\equiv C\bmod p$, put $a_i=C-\delta_i$, and take
inputs $x_i$ of these indices. They satisfy $0<a_i\le A$.
Put $q_i=z_{x_i}/z$. Multiply \eqref{cyc:variation} over
the subset products of the $x_i$ with signs as in
\eqref{cyc:difference}. The left argument has leading
increment $-(l-1)!\prod_i q_i$ at $j=\sum_i\delta_i$.
For $l\ge2$, the evaluations at $z$ and $u$ cancel on the
right by multiplicativity in $x$. The factor with $E_{x_i}$
has argument
\begin{equation}\label{cyc:other}
 \prod_{S\subset\{1,\ldots,l\}\setminus\{i\}}
        \left(1-q_i-\sum_{s\in S}q_s\right)^{(-1)^{l-1-|S|}} .
\end{equation}
Its leading increment is $-(l-2)!\prod_{s\ne i}q_s$
in grade $j-\delta_i$. Indeed divide each factor by
$1-q_i$ and use the same product calculation. Subset
products of smaller Swan conductor cause no ambiguity
since we have used addition of the coefficients through
relative grade $C$.

Every $p^2\le j<C$ admits such a decomposition. Choose
$1\le l\le p$ with $lC\equiv j\bmod p$, start with $l$
least positive residues and distribute the remaining
multiples of $p$. The initial of the left argument ranges
over the grade by varying one input. Put $J_0=C-k$.
For $j>J_0$ the right side is one since
$j-\delta_i>a_i-k$. For $l=1$ this follows from $a_1<k$
and $\beta_{x_1}(u)=1$. Descending from grade $C$ proves
\begin{equation}\label{cyc:e}
              \Sw e\le J_0\qquad(J_0\ge p^2).
\end{equation}
Also $e^p$ kills every grade $\ge p^2$. Indeed each right side
is a $p$-th root of unity, including when $l=1$, since
$x_1^p$ is already matched. Use descending generation once
more. Hence when $p\mid J_0$ and $J_0\ge p^3$ the character
$e$ kills grade $J_0$ itself. Every initial in this grade is
a $p$-th power from grade $J_0/p$ because $J_0<P$.

We now improve \eqref{cyc:invariant}. If $p\mid k$, all
positive candidate top grades $a-k$ of $E_x$ are divisible
by $p$. The same power calculation, using $E_x^p=1$ on
all units, kills these grades. Otherwise put $j_0$ equal
to the least positive residue of $-k$ modulo $p$. Index
the candidate grades by
\[
           j=j_0,j_0+p,\ldots,A-k,\qquad a=k+j .
\]
The restriction of $E_x$ to grade $j$ depends only on the
leading residue $a_*$ of $z_x$, by \eqref{cyc:invariant}
at lower indices. Fix a nontrivial character of $\mathbb F_p$
and use the absolute trace on the residue field. Denote
the coefficient of this restriction by $B_j(a_*)$, so on
$1+w\pi^j$ the phase in $\mathbb F_p$ is the trace of
$B_j(a_*)\bar w$. The functions $B_j$ are additive.

Choose two indices $j_1,j_2$ with
\[
     p^2\le J_0=j_1+j_2<A-k+p,\qquad C=k+J_0 .
\]
Here $C\equiv-k\ne0\bmod p$. Take
$\delta_1=j_2,\delta_2=j_1$. By \eqref{cyc:e} the left
side of the mixed identity for the fixed column depends only
on the product of the leading residues $a_{1*}a_{2*}$.
The right side has phase the absolute trace of
\[
       -\frac{B_{j_1}(a_{1*})a_{2*}
                    +B_{j_2}(a_{2*})a_{1*}}{z_*}.
\]
Compare two decompositions of a fixed product for this
column, and vary $z_*$ afterwards. The numerator is
independent of the decomposition and of the two indices
of given sum. Hence $B_j(a_*)=b_j a_*$. Indeed the sum
of the two quotient functions $B_j(x)/x$ depends only
on the product of the arguments. Subtraction of their values
at one gives a homomorphism of the residue multiplicative
group to its additive group, necessarily zero.

All indices occur in such pairs. Moreover the $b_j$ form
an arithmetic progression
\begin{equation}\label{cyc:affine}
                       b_{j_0+ip}=b_*+i b' .
\end{equation}
To see this, $b_j+b_{j'}$ depends only on $j+j'$ on the
indicated interval. Thus the forward differences at $j,j'$
are equal if $j+j'+p$ belongs to that interval. Each
$j\ge p^2$ with a forward difference can use $j'=j_0$,
since $j_0<p$. For $j<p^2$ use an index between $2p^2$
and $3p^2$, which can itself be paired with $j_0$. The
same choices without the forward step include the last index.

Choose two successive multiples $J_0$ of $p$ between $2p^3$
and $3p^3$. Now $C=k+J_0\equiv k\ne0\bmod p$. Take $p$
positive $\delta_i\equiv k\bmod p$ summing to $J_0$.
The indices $j_i=J_0-\delta_i$ are allowed. At this grade
the left side is one by the power calculation following
\eqref{cyc:e}. The right side has phase the trace of
\[
        -(p-2)!\frac{\prod_i a_{i*}}{z_*^{p-1}}
                                     \sum_i b_{j_i}.
\]
Varying an initial gives $\sum_i b_{j_i}=0$. By
\eqref{cyc:affine} and $\sum j_i=(p-1)J_0$, this says
$((p-1)J_0/p-j_0)b'=0$. The two choices give $b'=0$.

Precompose the comparison on digits by
\[
                         \pi\longmapsto\pi(1+\rho\pi^{d+k}).
\]
On the grade $j=a-k$ the change of $1+w\pi^j$ has initial
$j\bar\rho\bar w$ in grade $d+a$. The corresponding top
character of $F_0(x)\circ U$ is that of $\beta_x$. Its
coefficient is $a_*$ times the fixed residue multiplier of
$\Psi_L$ on grade $c_*-1$. All the $j$ have the same
nonzero residue modulo $p$, so one $\rho$ kills the common
$b_*$. Higher grades are unchanged and no earlier exact prime
value is affected since $p\nmid k$.

If $a=k+1$ occurs, its remaining errors are unramified of
$p$-power order. They have exponent dividing $p$ and depend
only on the top character, by the exact agreement at lower
indices. Kill their prime values by a second substitution at
grade $d+a$, using residue duality as at $a=0$. On a larger
index $a'$ this has zero initial effect on grade $a'-a$
since $p\mid a'-a$. This finishes the improvement.

Consequently on sufficiently fine tame extensions
\eqref{cyc:norm} holds through any prescribed grade below
$\min(2d,h')$. Indeed choose $A$ in the intervening gap
leaving more than $10p^3$ integral grades beyond the desired
last index. The assertion at this point concerns the norm
identity, with a possible additive mismatch $u$.
\end{proof}

\subsection{Descent and the additive character}
We give the descent for an arbitrary endpoint $M$, $d<M\le h'$.
Suppose the norm identity has been reached on all strict
ranges below $M$ on sufficiently fine extensions, including
over each prescribed starting field. That is, at a working
grade $m$ between $d$ and $M$, use all $x$ through grade
$d+(m-d)/p$ and shifts through $m$. We permit an arbitrarily
small strict loss in these bounds. First work with tame Galois
extensions of degrees prime to $p$. For example one can use
arbitrarily large ramification indices powers of two and
residue degrees powers of two containing the required roots
of unity. Finite lists of such Galois extensions, also with
other degrees prime to $p$, admit common refinements of degree
prime to $p$.

We record uniqueness in a form that also applies to a square.

\begin{lemma}[Uniqueness from the norm]
Suppose $P_1/M_1$ is a totally ramified Galois extension of
degree $q_1$ a power of $p$, with all breaks $<s$. Consider
two comparisons from $P_1$ to the same field through
$\Psi_{P_1/M_1}(s)$, where here $\Psi_{P_1/M_1}$ is the
Herbrand function changing upper indices to the subgroup.
Assume equal residue maps and equality of the two resulting
norms to $M_1$ through grade $s$. The latter assertion uses
the two inverse comparisons on a common argument. On a
sufficiently fine extension the comparisons agree up to
$\Gal(P_1/M_1)$ through any specified strictly smaller
precision.
\end{lemma}
\begin{proof}
Let $V$ be the resulting automorphism on shifts
of $P_1$ and take a prime $\pi$ with image represented by
$\pi'$. Since $V$ fixes residue lifts by their prime-to-$p$
torsion, for every such lift $a$ the norms of $1+a\pi'$
and $1+a\pi$ agree through grade $s$. Interpolate at $q_1+1$
distinct residues, enlarging the residue field in the
preparation. The conjugate elementary symmetric coefficients
agree through absolute grade $s$, so the minimal polynomial
$f$ of $\pi$ satisfies $v_{P_1}(f(\pi'))>q_1s$.
Take a closest conjugate $\sigma\pi$, and set
$t=v_{P_1}(\pi'-\sigma\pi)-1$. Unless the two elements
coincide we have
\[
 v_{P_1}(f(\pi'))=
 q_1+\sum_{\rho\in\Gal(P_1/M_1)}
       \min\{t,v_{P_1}(\rho\pi-\pi)-1\}
 =q_1+q_1\varphi_{P_1/M_1}(t).
\]
At ties this follows from maximality of the chosen distance,
and the last equality is the lower ramification formula.
Thus $t>\Psi_{P_1/M_1}(s-1)$ on a fine extension. The loss
is at most $q_1$ integral grades. Expansion in the prime gives
the assertion on all shifts. This argument uses the norm on
the indicated quotient, which is well defined by the
subgroup rule applied to characters, or by the norm filtration.
\end{proof}

\begin{lemma}[Descent of the comparison]
Under the hypothesis at the start of this subsection the
comparisons below $M$ descend compatibly along tame Galois
extensions of degree prime to $p$. They fix $F$ and identify
the additive characters below $M$.
\end{lemma}
\begin{proof}
For $L/E$ the comparison of norms follows immediately by
testing \eqref{cyc:norm} at every $x$ in the given range.
On a fine tame Galois extension as above, conjugating a
solution by the group of the extension again gives a solution.
The cyclic extension $L/E$ has been obtained by base change,
so the Galois group of the preparation acts trivially on
the group of cyclic translations. Through a slightly smaller
precision above $d$ the translations act freely, by the
first displacement on a prime. Uniqueness just proved gives
an action by translations on this orbit. It is trivial by
the prime-to-$p$ degree. Thus on old arguments the shift
classes are invariant. Averaging representatives preserves
the required relative precision and gives descent, also for
the inverse. Valuations and additive precision on the old
arguments scale by the ramification index.

For an old $x$ the norm identity on old arguments initially
gives equality to the power of the extension degree. It holds
already on the low range by the canonical comparison there,
which descends by the same argument or by the uniqueness
of the low unit duality. In detail, on residue lifts the
old map is the identity. On an old prime its leading image
is fixed by the ground comparison modulo principal units,
since a ground prime has valuation $pD$ and this power
is invertible on the residue multiplicative group.
This proves the identity for tame characters. A general
$x$ is a product of a tame character with a character of
$p$-power order. For the second factor the equality to
the prime-to-$p$ power suffices by multiplicativity.
This proves the descended norm identity and hence the
whole canonical low comparison.

One may take compatible choices on these extensions. At any
fixed precision the choices of images of a prime and the
residue map form a finite set. For any finite list of fields
and strictly interior precisions one can descend from a single
sufficiently fine common extension, starting at a slightly
larger precision. The finite intersection property gives
compatible choices. They commute with the norms and traces
on these extensions at the available precision by multiplication
and addition over embeddings, with the absolute precision
convention for sums. In particular the lift of
$\alpha=\xi\circ U$ is the composition of the lifted $\xi$
with the new comparison.

We next prove on this system that
\begin{equation}\label{cyc:orbit}
                 [\eta_\xi]=[\xi\circ U]
            \qquad(d<n<M,\quad p\nmid n-d).
\end{equation}
Set $\alpha=\xi\circ U$ and compare
$V=\Ind_{L/E}\alpha$ with $\tau_\xi$. The former has Swan
conductor $pt=pd+C$ and is totally wild by the nonintegral
order argument. By \eqref{cyc:second}, for all $x$ in the
matched range the two factors against $x^\vee$ have constant
ratio. Indeed the sole discrepancy is the evaluation of
$\alpha$ at $u$, since $\beta_x(u)=1$. The range here is
chosen with strict surplus beyond $n$ in $L$ units. This
argument holds on each extension of the system, possibly with
a new constant. Apply Lemma~\ref{cyc:short} at arbitrarily
large tame ramification indices $a$ to these proportional
functions, using $v_0=\lfloor at\rfloor$, $H=p^2$ in the
new integral grades. The interval for $W$ is nonempty
and contains an integer for large $a$. Both Swan conductors
in the conclusion scale by $a$. The nonnegative difference
before scaling must therefore be zero. By
Lemma~\ref{ram:metric} the two representations differ by
a tame character of $E^\times$, by Schur's lemma on wild
inertia.

The two determinants agree on residue lifts of $F^\times$
by \eqref{cyc:det} and transfer, since $U$ fixes these lifts.
Thus the character is unramified, as its $p$-th power is
trivial on the common residue field. On a sufficiently fine
extension take two consecutive integral orders above $at$
in the available interval. The exponents of unramified
variation there differ by $p$ and are both divisible by $p$,
since the two twisted Swan conductors are $p$ times the
orders and the additive correction is a multiple of $p$.
Constancy of the ratio implies that the prime value on
this extension has $p$-th power one, and the constant is one.
At the trivial test the exponent is prime to $p$, so that
prime value is one. The ground value has $p$-power order
because on a ground prime the determinant quotient is
evaluation of $\xi$ on a principal unit, by the agreement
of $U$ on $F^\times$ below $d$. Its $pD$-th power thus has
$p$-power order. The residue degree in the preparation is
prime to $p$, proving the ground equality. Clifford theory
gives \eqref{cyc:orbit}.

Now \eqref{cyc:second} at $x=1$ gives $\alpha(u)=1$ for all
$\xi$ at each such $n$. Also \eqref{cyc:det} and transfer
give $\xi(Uz)=\xi(z)$ for $z\in F^\times$ at that same
order. These characters separate shifts through $n$.
Indeed any character of smaller or equal order is a quotient
of two of exact order $n$, by avoiding at most two leading
residues. On sufficiently fine extensions these $n$ can be
taken above any prescribed interior precision. Thus $U$
fixes the ground shifts and respects the additive characters
throughout the range. The latter conclusion descends also
on the additive ideals, since the trace on old arguments
multiplies by the prime-to-$p$ degree, and the characters
there have $p$-power order. In particular, in mixed
characteristic $U$ fixes $p$ through every strict old
precision. This last statement has been obtained without
using a lift beyond the present endpoint.
\end{proof}

\subsection{Continuation beyond twice the break}

\begin{lemma}[Continuation]
On the same systems of tame extensions the comparison
extends to every precision below $h'$.
\end{lemma}
\begin{proof}
Assume the preceding construction has reached an endpoint
$M>3d/2$ with $M<h'$, first taking $M<2d$. We show how
to enlarge it. Work on a sufficiently fine extension and
use integral grades. Take $C_0$ a multiple of $p$ with
$d/2\le C_0<M-d$, and a positive multiple $\Delta$ of $2p$.
Put
\[
              A=C_0+\Delta,\qquad H=p(\Delta+4p).
\]
We impose
\begin{equation}\label{cyc:step}
 \begin{gathered}
 \Delta/2>10p^3,\quad 100H<d,\quad
 M<d+C_0+\Delta/2,\quad d+A+p<h',\\
 m_0<d+C_0-H,\qquad d+A+p<m_0+P
 \end{gathered}
\end{equation}
for an old precision $m_0>d$. These choices are possible
by taking a small positive step in the original units,
then $d+C_0$ just below $M$ and $m_0$ just below $d+C_0-H$,
with sufficient refinement. We may take
$\Delta<p v_E(p)$ with strict margin. Start with a map
exact through $d+C_0$. By the ground comparison just proved
and Lemma~\ref{cyc:carry} one may lift the prime image
through $d+A+p$. All prime changes below are above $m_0$
and the same lemma applies after each change.

For a column of \eqref{cyc:generic} with
\[
                       C_0-H<C<A+p
\]
compare the two inductions from $\alpha=\xi\circ U$ and
$\eta=\eta_\xi$ as before. Their factors are proportional
through the testing order
\[
             v_0=\min\{\lfloor d+C/p\rfloor,d+C_0/p\}
\]
by the old norm identity alone. Lemma~\ref{cyc:short} applies
on this field. Indeed $\delta_0=d+C/p-v_0\le\Delta/p+2$,
so $p^2\delta_0\le H$, and the interval for $W$ contains
an integer by \eqref{cyc:step}. It follows that there is
a unique conjugate of $\eta$ with
\begin{equation}\label{cyc:close}
                        \Sw(\alpha/\eta)<H .
\end{equation}
In detail the pair Swan conductor minus the adjoint one,
by Mackey and cyclic induction, is
\[
        \sum_{\sigma\in\Gal(L/E)}
                  \Sw(\alpha/\eta^\sigma)-(p-1)C .
\]
The distinct conjugates have mutual distances $C>H$ by
the displacement calculation. If no term has order $<C$
the difference is at least $C$. Otherwise exactly one
term does, giving the assertion.

For $C_0<a=p(\Sw x-d)\le A$, we have $E_x^p=1$ by
\eqref{cyc:power}, since both bounds for $\Sw(x^p)$ lie
in the old range by \eqref{cyc:step}. Choose $C=a+1$.
Apply \eqref{cyc:close} to $\xi$ and $\xi F_0(x)$.
By \eqref{cyc:translate}, modulo characters of Swan conductor
$<H$, the error $E_x$ is $\alpha^\sigma/\alpha$ for some
$\sigma$. On grade $C$ a nonidentity conjugation gives
the top character of $\alpha$ multiplied by $C$ times
the first displacement of $\sigma$. The nonzero displacements
are one $\mathbb F_p^\times$-orbit. Take two choices of
$\xi$ with $\mathbb F_p$-independent top coefficients,
possible since $|k_E|>p$ on the preparation. The same
$E_x$ must serve both. We conclude
\begin{equation}\label{cyc:inverror}
                            \Sw E_x<H .
\end{equation}

Resume \eqref{cyc:invariant} with $k=C_0-H$ using
\eqref{cyc:inverror}, and continue to $k=C_0+\Delta/2$.
We detail the precision checks, since now $d+C$ need
not be below $2d$. As long as the old comparisons through
$C_0$ persist, \eqref{cyc:close} and \eqref{cyc:inverror}
hold for the current lift. In \eqref{cyc:variation} take
coefficients on the strict half of $n=d+C$, namely on
$U_L^{\lfloor n/2\rfloor+1}$. They add under products
there and determine their ratios to $z$ through grade
$H$, since $n>100H$. Summation over this subgroup in
the Tate formula restricts the argument to its prescribed
coset through at least $H$. Both errors have Swan conductor
$<H$ and kill $u\in U_L^d$. Thus the variation identity
still holds. When a smaller input is invisible on that
subgroup use zero for its coefficient.

If $J_0=C-k\le H$, descent in \eqref{cyc:e} and the
power calculation need only start at grade $H$.
All positive gains used through this grade are $<C$, and
powers are taken only through $H<P$. For $J_0>H$ the
required left side at that grade is already trivial by
\eqref{cyc:close}. For the right side, each active variable
has $\delta_i\le J_0\le H+\Delta+p<2H$, so its leading
coefficient is defined on the strict half. For the argument
\eqref{cyc:other} the required initial has grade
$J_0-\delta_i$. If this exceeds $H$ then the top coefficient
$B_{j_i}$ is zero anyway. Otherwise all variables entering
that initial have degree at most $H$. Thus both the
two-variable and $p$-variable identities apply with precisely
the same coefficients, including when $J_0>H$.

For $k<C_0$ each common correction is zero. When $p\nmid k$
there is an index $k<a\le C_0$ with zero error, forcing
the common coefficient to vanish, and the prime corrections
through $C_0$ are zero. When $p\mid k$ there is no first
correction. Thereafter the substitutions preserve exactness
through $C_0$ as in the original induction. This justifies
the use of \eqref{cyc:close} and \eqref{cyc:inverror} at
each step. We have reached the larger endpoint. Descent
and the additive and ground comparisons apply anew. For
each fixed target $<h'$ the step in original units can
be kept positive and fixed sufficiently small compared
with $d$ and the margin to $h'$, taking $d+C_0$ within
$\Delta/4$ of $M$. Refining to absorb integer rounding
therefore requires only finitely many stages. This proves
the assertions up to $h'$ on the systems of tame Galois
extensions of degree prime to $p$ over any starting field.
\end{proof}

\subsection{Compatibility with all tame extensions}
\begin{proof}[Proof of Theorem~\ref{cyc:main}]
Take the comparison over $F$ just obtained, with the
compatible choices on the above system. Extend it to an
arbitrary tame field $F_1/F$ by the same residue identification
and by fixing $F_1$. We explain why this prescription makes
sense on shifts. First extend the residue field in the
unramified part, keeping a matched prime. The digit rules
are compatible there. In mixed characteristic this follows
from the carry proof of Lemma~\ref{cyc:carry}, using
agreement on $p$ at the old precision. Then write the
totally tame part using $w^a=[b]\pi_F$ over that unramified
base. The ground prime is already matched. The powers
$1,w,\ldots,w^{a-1}$ split the valuations on both sides,
since $a$ is prime to $pD$. Thus transporting coefficients
and fixing $w$ preserves addition with the stated absolute
precision and multiplication by the relation for $w$.
The precision scales by $a$. The map is unique with these
requirements and commutes with embeddings, as seen in
a tame normal closure. In particular it respects norms
and traces with the indicated precision. On the previous
system this prescription gives the old compatible choice
by its agreement on ground shifts.

Compare this extension $U_1$ with the comparison $U_2$
constructed independently over $F_1$. We may first make
a common fine Galois extension of degree prime to $p$
over $F$, taking its compositum with $F_1$ on the other
side. Over $F_1$ the additional degree is still prime to
$p$. We may therefore suppose that on the first base
two consecutive integral orders $n,n-1$ with
$p\nmid(n-d)(n-1-d)$ lie above the required precision
and below $h'$. Write $a$ for the remaining tame
ramification index. For every $\xi$ at either order
the norm lift composed with $U_1$ is the lift of the old
inducing character by \eqref{cyc:orbit}. Its composition
with $U_2$ is conjugate to it by the same identity on the
new field. Here the projected degree-$p$ entry is the
restriction of the old one by Theorem~\ref{proj:main}
and tame compatibility. We compare only the lifts of the
old characters in this argument.

Consider the resulting automorphism of shifts of the
enlarged $L$, taking the first comparison to the second.
It fixes residues and the initial of a prime, the latter
because a new ground prime is fixed and has valuation $pD$.
If the first displacement on a prime has grade $i<ad$,
choose $m=n$ or $n-1$ with $p\nmid am-i$. On the units
$1+w\pi^{am-i}$ with residue lifts $w$, the displacement
runs through the whole grade $am$ by the binomial formula.
The lifted character has Swan conductor $am$, whereas each
conjugate quotient has Swan conductor $am-ad$. This is
impossible. At $i=ad$ use $m=n$. Comparison on the same
units forces the displacement coefficient to equal that
of a cyclic conjugation by perfect residue duality, since
$p\nmid a(n-d)$. Remove this conjugation. Once $i>ad$,
each of the indicated characters must be fixed, since any
other conjugate differs in grade $am-ad$. The same consecutive
order argument excludes $i<a(n-1)$. This proves agreement
up to one conjugation through every required precision.
It descends on old arguments since the extra extension
was chosen on the two compatible systems and the cyclic
group restricts isomorphically. Thus $U_1$ itself satisfies
the norm identity and the additive comparison everywhere,
also for new characters. Uniqueness on the compatible
systems follows from the norm uniqueness argument above.
The last assertion of Theorem~\ref{cyc:main} follows by
testing \eqref{cyc:center} at all $x$.
\end{proof}

\subsection{Higher relative degrees}
Return to a degree bound $m=DM_0$ with $M_0>1$ a power
of $p$. Assume now that we have the full correspondences
through $m/p$, and mutually inverse assignments through $m$
with centers and tame compatibility, and with all comparisons
in unequal degrees through $m$. This is the stage after
inversion in the induction on degree. For the higher
operations the inverse assignments are used only on the
two projected sets. In establishing the line operation,
hypothesis (ii) of Theorem~\ref{cyc:main} also uses the
strict rows at the exterior orders in \eqref{cyc:high}.
Indeed the induced tests there have order $>2h$.
These rows are supplied here since $pD\le m$.

\begin{corollary}[Induction and restriction in higher degrees]\label{cyc:higher}
Under these hypotheses and \eqref{cyc:range}, projection
followed by the inverse correspondence over $E$ and $J$
identifies $I$ with induction from $L/E$ through output
degree $m$, and $R$ with restriction to $L/E$ through
degree $m/p$. The identification over $J$ uses
Theorem~\ref{cyc:main}. The last restriction holds also
at a specified input of degree $m$ under the additional
equal-degree comparisons of Proposition~\ref{ram:order}.
\end{corollary}
\begin{proof}
Take the maps of Proposition~\ref{ram:order} by projecting
the assigned split entries. Indeed the comparison with the
reference is known throughout, and the relative degrees
are at most $M_0\le m/p$. Thus Theorem~\ref{proj:main}
gives the required bijections including degree divisibility.
It gives \eqref{ram:target} for all pairs in these sets,
since the projected degrees use the full lower correspondence.
In particular the preservation of arithmetic factors on
these maps in unequal degrees and at equal degrees through
$m/p$ follows from the hypotheses.

To pass from $J$ to $L$, use the comparison of triples of
length $\lceil h'\rceil$ in \S\ref{tr:sec}. This length
requires agreement only through $\lceil h'\rceil-1<h'$.
It identifies the representations of slopes $<h'$,
respecting tensor products, Frobenius, Euler factors and
the trace additive characters for the local constants
by Lemma~\ref{tr:eps}. On a tame extension of ramification
index $a$ the required length $\lceil ah'\rceil$ is at most
$a\lceil h'\rceil$. The extension by the residue field and
the powers basis above gives the identification on the
subgroup by the functoriality in \S\ref{tr:sec}. This
checks the tame tests also over $L$ by \S\ref{ram:tests}.
The relative degree-one identity is \eqref{cyc:norm}.
Theorem~\ref{rec:bounded} gives the recognition hypothesis.
Now Proposition~\ref{ram:order} gives the result, first
induction at each relative degree and then restriction.
More explicitly, to identify an induction of relative
degree $n$ one tests it against degrees dividing $n/p$,
whose restrictions are already known. If the induction
splits, comparison on its summands needs equal degrees
at most $Dn/p$. To identify restriction in degree $Dn$,
the test of relative degree $n/p$ can itself induce to
a totally wild entry of degree $Dn$. It is in this
direction that the equal comparisons in degree $Dn$
may be needed. The proof treats the sums and the transitive unramified
orbits by their Euler factors, including in relative degree
$p$. In particular the extra hypothesis at $m$ enters
only on the restriction side.
\end{proof}

\begin{corollary}[Open endpoints]
If $d<h$ and the
two upper bounds in \eqref{cyc:range} hold weakly, the
same conclusions on the open intervals follow provided
the hypotheses hold for every slightly smaller bound.
\end{corollary}
\begin{proof}
Replace $h$ by $h_1$ with $d<h_1<h$, and $h'$
by $ph_1-(p-1)d$. The kernel already consists of the
same $p$ labels. The shift comparisons on overlapping
intervals agree up to the cyclic group by uniqueness
on the tame systems. Along an increasing sequence of
such bounds choose that conjugation successively to
preserve the preceding comparison. Each prescribed
precision below the endpoint, also on each tame field,
is attained this way. All operations on a fixed finite
list in the open sets take place in one smaller interval.
This argument does not give the operations on its
missing endpoint.
\end{proof}

\subsection{Two cyclic extensions}

\begin{definition}[The two inducing fields]
Let $K_i/F$, $i=1,2$, be distinct totally ramified
cyclic extensions of degree $p$, with defining characters
$\epsilon_i$. Write $K_{12}=K_1K_2$. Assume the restrictions
$T_i,T_{12}$ of $T$ to these fields are totally wild.
Use fixed presentations at each vertex, writing $J_i,J_{12}$
for the respective label fields. We use literal restriction
in this paragraph. Common twists can equally be removed
provided one restores the same references and coordinates
at each common vertex. At an unramified extension use the
tame lift of the presentation along that path. We compare
the two resulting presentations below.
\end{definition}

Assume the hypotheses of Theorem~\ref{cyc:main} on both steps
from $F$ at $h$, with distances $d_i$ and new bounds
$h_i=ph-(p-1)d_i$. On the step from $K_i$ to $K_{12}$ use
the same hypotheses at $h_i$ if it is ramified. It suffices
on each of these steps to have the conclusion on shifts,
including the full norm identity on lines, tame compatibility
and the stated inverse in degree $D$. Use the additive
characters from the ground by trace, with \eqref{cyc:scale}
on the projected side. If the incoming character on a step
has a further base scale, take that scale to the power $D$
on both projected fields. This is compatible with the shift
comparison since it fixes the base of that step.

\begin{proposition}[Two cyclic extensions]\label{cyc:square}
Let $L_i/E$ be the cyclic extensions obtained on the first
two steps. They are distinct. Their compositum $L_{12}/E$
has the same residue degree as $K_{12}/F$. Upon identifying
the fields of the two further steps, the composite comparisons
\[
                        L_{12}\longrightarrow J_{12}
\]
agree up to one element of $\Gal(L_{12}/E)$ through every
strictly smaller cutoff than $\Psi_{L_{12}/E}(h)$.
They identify the trace characters on the corresponding
additive ideals. With the hypotheses of
Corollary~\ref{cyc:higher} this compatibility holds on all
relative degrees in the stated ranges.
\end{proposition}
\begin{proof}
Let $\delta_i$ denote the label of $T\epsilon_i$. On the
side of $J_i$ the label of $T_i(\epsilon_j|_{K_i})$ for
$j\ne i$ pulls back to $\delta_j\circ\Nr_{L_i/E}$ by
\eqref{cyc:norm}. Suppose first $K_{12}/F$ totally
ramified. This label cannot be tame. In fact every tame
label on $J_i$ is a tame twist from $K_i$, since the
residue norm is the $D$-th power and the prime valuation
maps onto the integers. By tame compatibility a tame label
would give $T_i$ a nontrivial self twist on wild inertia
trivial on the wild inertia of $K_{12}$. The intertwiner
would be scalar there by total wildness of $T_{12}$, a
contradiction. Thus $\delta_1,\delta_2$ are independent
on units. The degree of $L_{12}/E$ is $p^2$ and it is
totally ramified. Every character of its quotient has
Swan conductor $<h$. Over $L_i$ the further cyclic
character is precisely the pullback above, and has break
strictly below $h_i$.

We spell out how the comparison on the first step lifts
to this further cyclic extension. For a comparison over
two fields through grades below $s$ and a corresponding
cyclic character of break $b_1<s$, take length
$l=\lceil s\rceil$. The extension identification of
\S\ref{tr:sec} gives length $pl-(p-1)b_1$ on the two
cyclic fields. It carries the norm pullbacks by reciprocity,
and the trace characters by the trace calculation in the
proof of Lemma~\ref{tr:eps}, including the change of
scale by matched primes. Equivalently, choose a lifted
Eisenstein polynomial first and compare multiplication
on the powers bases through length $pl$. In an element
of valuation $v$ each matrix entry in position $(i,j)$
has base valuation at least $(v+j-i)/p$ and error at
least this bound plus $l$. This follows by monic reduction,
since every replacement of the $p$-th power costs at least
$p$ in field units. The offsets cancel in determinant
terms, giving the norm to relative precision $l$. For
incoming additive conductor $c$, the trace conductor is
$c'=pc-(p-1)(b_1+1)$ and
\[
             c'-(pl-(p-1)b_1)=p(c-l)-(p-1).
\]
For $v\ge p(c-l)-(p-1)$ the diagonal entries have
valuation at least $\lceil v/p\rceil\ge c-l$ and
correspond modulo the ideal of exponent $c$. Their
sum therefore gives the trace comparison on the
whole required ideal. The shorter length
$pl-(p-1)b_1$ suffices for the pulled back characters.
This procedure may be used on every tame extension,
by functoriality on the subgroup, up to conjugation.

The two composites now have the same endpoint
$\Psi_{L_{12}/E}(h)$ by transitivity of upper numbering.
For every $x$ of Swan conductor $<h$, the label of
$T[x]|_{K_{12}}$ pulls back under either composite to
$x\circ\Nr_{L_{12}/E}$. Indeed both intermediate labels
have the required bound and the final coordinates are
fixed. Thus the two norms to $E$ agree below $h$.
The uniqueness argument by interpolation in the proof
of Theorem~\ref{cyc:main} applies on fine extensions
and gives the result up to a single conjugation. The
group on any such extension restricts isomorphically to
the original group. The lift of the first comparison
at the shorter length is compatible with further tame
extension up to the cyclic group of the second step.
This ambiguity too lies in $\Gal(L_{12}/E)$, so the
conclusion holds on the original field. For a full
compatible system one can use the same conjugation by
taking common refinements, or the finite intersection
property in this finite group.

If $K_{12}/K_i$ is unramified, then $\epsilon_j|_{K_i}$
is a nontrivial unramified character of order $p$.
Its label is the corresponding unramified character by
totality and tame compatibility. Thus $L_{12}/L_i$ is
unramified of degree $p$ and $L_1,L_2$ are distinct.
Also $\delta_j$ differs from a power of $\delta_i$
by an unramified character. Indeed an unramified
character over $L_i$ is pulled back from $E$ by norm.
Thus $d_1=d_2$ and $h_1=h_2$. Let $F_0'$ be the
degree-$p$ unramified subfield of $K_{12}/F$. Over
$F_0'$ the two first steps become the same cyclic
step. The reference field over $F_0'$ is $EF_0'$,
unramified of degree $p$ over $E$, and both cyclic
fields over $EF_0'$ are $L_{12}$.

We justify the identification of the two targets
$J_{12}^{(i)}=J_iK_{12}$ of the lifted comparisons.
They come from presentations of the same actual split
entry over $K_{12}$ by tame compatibility. Their
projected additive characters, using the common
physical trace scale as in \eqref{cyc:scale}, have
the same conductor by $d_1=d_2$. On every tame
extension match the line labels below $h_1$ by
projecting the very same split columns of degree $D$.
This is a bijection fixing the trivial line, by
\eqref{proj:ball}. It preserves quotient Tate factors
and ground restrictions by \eqref{proj:eps} and
\eqref{proj:center}, with the indicated change of
scale. It respects tame twists, extension and transport
by Theorem~\ref{proj:main}. Thus Theorem~\ref{isom:fixed}
gives a comparison of shifts between the two targets
below $h_1$, preserving the additive characters.
Use (i) in mixed characteristic and (ii) in equal
characteristic. Indeed a label with ground restriction
of $p$-power order has $p$-power order, by totality
of $p$-power degree and the pro-$p$ principal units.
The comparison fixes ground shifts in either case,
by testing their images against all the lines.

After this identification the two lifted comparisons
give the same pullback of every line from $EF_0'$ by
the actual restriction of columns over $F_0'$.
Norm uniqueness on the tame systems over $F_0'$
therefore gives equality up to $\Gal(L_{12}/EF_0')$.
No cancellation of a power of residue degree $p$
is involved.

For higher degrees in this identification, project
the same split entries and apply the lower inverse
on each of the two target fields. Transport between
them by the triples just obtained. In relative degree
$n>1$ the two results agree by Theorem~\ref{rec:bounded}
with tests of degrees dividing $n/p$. Indeed these
test labels already correspond by induction from
degree one, and their factors against the given labels
agree by \eqref{proj:eps} and Lemma~\ref{tr:eps} on
all tame extensions. All relative degrees used are
at most $m/D\le m/p$. This proves the identification
without any further physical comparison in degree $m$.
Together with Corollary~\ref{cyc:higher} this proves
the last assertion in both cases.
\end{proof}

Let $X_i=\Ind_{K_i/F}P_i$ be totally wild
of degree $m$, with $P_i$ in the indicated sets.
Write $V_i$ for the images of $P_i$ over $L_i$.

\begin{corollary}[Pairs of inductions]
Under the hypotheses of Corollary~\ref{cyc:higher} on the
four steps, the arithmetic and prescribed split pair factors
of $X_1,X_2$ agree.
\end{corollary}
\begin{proof}
Under the hypotheses of Corollary~\ref{cyc:higher} on
the steps just used, the image of $X_i$ is
$\Ind_{L_i/E}V_i$. The double coset space on each side
has one element. Hence the arithmetic pair factor of
$X_1,X_2$ equals that of the two restrictions of $P_i$
over $K_{12}$ with trace character. These restrictions
are identified over $L_{12}$ by the lower operations
through physical degree $m/p$, with their factors given
by the completed comparisons at those degrees. A common
choice of the final comparison may conjugate one $V_i$,
which leaves its induction unchanged. Inducing the pair
over $E$ gives precisely the projected pair of the two
$X_i$, hence the prescribed split factor by
Theorem~\ref{proj:main}. For a common inducing field use
all the conjugates in Mackey's formula as in the proof
of Proposition~\ref{ram:conditional}. This use of the
square makes no preliminary restriction assertion for
an arbitrary input of degree $m$.
\end{proof}

\needspace{11\baselineskip}
\part{Construction against all smaller tests}
\section{A nonscalar common restriction in mixed characteristic}
\label{ns:sec}

We keep $p\ge11$. Assume the full correspondence through
degree $m/p$ over the required bases, including equal pairs,
centers, twists, duals and actual tame lifts. For the equal
comparison at $m$ we shall in addition use the completed
strict rows at $m$, with their uniqueness and tame transport.
Write hats for entries on the split side. Let $X$ have
degree $m$, and let $T$ of degree $D\mid m/p$ be a primitive
test. Put $q=m/D$, $s=s(X,T)$ and $g=a_T(X)$. Suppose that
the common normalized restriction on $G_F^{s+}$ is nonscalar.
Here and below comparisons refer to the second entry in the
dual position. We allow finite order normalizations since
the unramified variation will be retained. The strict row
is proved in Proposition~\ref{ns:strict}. For the equal
comparison the additional input on truncated fields will
be Theorem~\ref{isom:fixed}, applied only in the case of
identical ground coordinates.

\subsection{The common cyclic step}

For a reference $R$, let $B_R$ be the minimum order $a_R$ on
smaller ranks, with $B_R=\infty$ for a line.
We write $l=a_T$ and, for an inducing reference $U$, $j=a_U$.
Use $C$ for the common order $j(U^\sigma)$ of its nontrivial
conjugates, whose independence of $\sigma$ we prove below.

\begin{lemma}[Simultaneous induction]\label{ns:step}
After a finite tame extension of degree prime to $p$ there
is a totally ramified cyclic extension $K/F$ of degree $p$
and break $k$, with
\[
       X=\Ind_{W_K}^{W_F} P,\qquad T=\Ind_{W_K}^{W_F} U,
       \qquad \dim U=r=D/p,\quad \dim P=qr=m/p .
\]
Both inducing representations are totally wild.
The nontrivial conjugates of $U$ have a common order $C$
at $U$, and the identities \eqref{ns:orders} hold.
Induction identifies the sets of order $<C$ at $U$ and $T$, with the order unchanged and
degree multiplied by $p$. For $H<C$, every constituent on
restricting a test with $l\ge H$ has $j\ge H$, including
constituents on an unramified orbit field.
\end{lemma}
\begin{proof}
In the notation above the identities to be proved are
\begin{equation}\label{ns:orders}
 \begin{aligned}
       A_T&=pA_U+(p-1)C+pr^2(p-1)k,\\
       g&=j(P),\qquad 0<g<\min(C,B_U,B_T),\\
       qg&=S_F(X,T)-qA_T=S_K(P,U)-qA_U,\qquad p\nmid qg .
 \end{aligned}
\end{equation}
Pass to a finite joint quotient after unramified normalization
and take the inverse image of a Sylow $p$-subgroup. The
corresponding extension is tame of degree prime to $p$,
since the subgroup contains the normal wild image. This
allows a nontrivial unramified $p$-part. Keep the same
letters for the new data, scaling the orders. Let $v>s$
be the last nonscalar index of the common restriction.
The projective image of $G_F^v/G_F^{v+}$ is an elementary
abelian group, with the same kernel for both representations
by equality of the normalized characters. A nonzero fixed
vector for the prepared group exists by orbit counting.
Lift it to $a\in G_F^v$. Conjugation of $X(a)$ multiplies
it by a character $\chi$, the same for $T(a)$ since the
commutators are in $G_F^{s+}$ and act by the same scalar.
The character has order $p$ since $a^p\in G_F^{v+}$, and
is nontrivial on wild inertia by Schur's lemma. As
$G_F^{v+}$ acts by scalars it lies in the kernel. Thus
the field $K$ has break $k\le v$, and $\chi(a)=1$.

The $p$ eigenblocks for $a$ are permuted transitively by
wild inertia and are irreducible on $P_K$, since a proper
submodule and its translates would give a proper submodule
on $P_F$. Take matching eigenvalues for $P,U$. For two
different eigenvalues both the mixed tensor and the analogous
tensor between the two blocks of $T$ have sole break
$\psi_{K/F}(v)$, with $\psi_{K/F}$ the inverse Herbrand
function. Indeed $a$ distinguishes the blocks there and
above it the restrictions are common scalars. Matching
blocks have the same normalized restriction above
$\psi_{K/F}(s)$, by taking the common eigenspace on
$G_F^{s+}\cap W_K$. There is no intertwiner at that index.
If $\chi$ kills $G_F^s$, such a map would extend by zero
on the other blocks. Otherwise its translates by the
cyclic quotient would give an intertwiner on their sum.
Both contradict the definition of $s$. This proof uses
neither multiplicity one on $G_F^{s+}$ nor a transitive
orbit of distinct lines there.

Lemma~\ref{ram:metric} gives $0<j(P)<C$. Mackey and Swan
induction now give the two conductor identities in
\eqref{ns:orders}. For any totally wild $Y$ of degree $d_Y$ the
same calculation gives
\[
       l(Y)=\frac{pr}{d_Y}S_K(Y|_{W_K},U)-pA_U-(p-1)C .
\]
If the restriction stays totally wild, invariance under
conjugation forces its order at least $C$. Otherwise take
its $p$ constituents $W_i$ as in Lemma~\ref{ram:blocks}.
Then $l(Y)=\sum_i j(W_i)-(p-1)C$. A term below $C$ is
unique and the others equal $C$ by conjugacy and the
ultrametric. In that case the close constituent is fixed
by Frobenius over $K$, so the unramified orbit alternative
is impossible. Conversely the conjugates of any $V$ with
$j(V)<C$ are distinct even on wild inertia. Its induction
is totally wild, of order $j(V)$. This proves the assertions
for the two sets and the exterior bound.

For $R=U,T$ with degree $d_R>1$ take a primitive smaller
test $W_R$ of degree $b$ by Theorem~\ref{cop:all}. No
smaller test can be strictly closer, since strict inequality
would force its normalized pair conductor against $W_R$
to have denominator $bd_R$ by Lemma~\ref{ram:metric}.
Thus $B_R=a_R(W_R)$ is integral. If $g>B_R$, strict
separation gives the source Swan against $W_R$ as the
source Swan against $R$ times $b/d_R$, contrary to
integrality. Equality is excluded by the denominator $q$
of $g$. The same argument forces divisibility by $d_R$
of the degree of every entry of order $<B_R$. All the
assertions persist under tame extension with scaled indices,
since primitivity persists and $K$ is disjoint from the
tame closure.
\end{proof}

\begin{lemma}[Fixed presentations]
The last proper cut of $\widehat R$ is $B_R$. Below that
cut one may use a common realization of the reference,
with weight $-A_R$, and prescribe the presentation against
each exterior column separately.
\end{lemma}
\begin{proof}
On the split side this $B_R$ is the last proper cut of
$\widehat R$. A primitive comparison must first
differ after attaining the smaller degree, by the argument
at the start of \S\ref{ssep:sec}. The smaller degree then
changes to the full degree in one step, since the reduced
denominator is their quotient. The same argument identifies
the primitive attachments of the inducing entries. All
orders below $B_R$ use one fixed realization of $\widehat R$.
In choosing it, absorb the final changes of unchanged degree
into the last proper monic. Its primitive initial is preserved,
and the strict and divided rules at the proper cut follow
by telescoping \eqref{split:strictchange} and
Proposition~\ref{split:centered}. In the notation of
\S\ref{intp:sec} its weight $W$ is $-A_R$ by the recursion
for the adjoint in \S\ref{pair:adj} and the lower comparison.

We spell out the use of prescribed choices. Fill the other
paths around this fixed one by Proposition~\ref{split:list}.
A continuing entry of the same degree at order $v<B_R$
can be presented as one change there. Indeed all subsequent
steps have unchanged degree. Combine their low changes,
which have strictly higher weights, and use the actual
field character on the final multiplier. At the first
separation the strict rule telescopes and a later change
paired with a square at that half is invisible. A primitive
entry of relative degree $q$ likewise has one binomial
initial at $g$ and only changes of unchanged degree thereafter.
One may prescribe \eqref{intp:quadratic} by the last column
correction in \S\ref{intp:spec}. For an exterior column
fill the unused paths around the fixed reference first.
The resulting presentation works against any one change
strictly inside the first difference, since neither the
first different symbol nor its strict and divided rules
change. An order-$t$ variation with $2t$ below the critical
cut transports to the same order in that presentation by
Lemma~\ref{split:variations}. Below half the pair separation
its response is therefore the character of the opposing
monic by \eqref{pair:central}, including for a nonunit
argument. In these statements one exterior column can be
aligned at a time.
\end{proof}

\begin{definition}[Coordinates and scales]
Use $G,f$ for the monics of $\widehat U,\widehat T$ and
write $\nu=rv_K,Dv_F$ respectively. These units agree on ground
elements. When $r=1$, translate on the lower side by
$U^{-1}$ and use $G$ equal to the variable. Restore $U$
before induction. In particular the $\sigma$-column then
carries the factor $U^\sigma/U$. Take $\psi_K$ of conductor
one and write $\psi_F\circ\Tr_{K/F}=\psi_K(b\,\cdot)$.
We have $v_K b=(p-1)k$. Write $\Delta(V,W)$ in the indicated
field for the central value of the pair with second entry
dualized. For $V,W$ inducing two entries, we use throughout
\begin{equation}\label{ns:mackey}
 \Delta_F(\Ind V,\Ind W)
   =\prod_{\sigma\in\Gal(K/F)}
        \Delta_K(V,W^\sigma,\psi_K(b\,\cdot))
\end{equation}
by \eqref{ram:adj}. This includes the identity term with
the same scale as every other term.
\end{definition}

\subsection{A monic and its center at the primitive parameter}

\begin{lemma}[Specialization of the center]
The monic obtained by deforming $\widehat P$ and inducing
its factors admits a field scalar at the primitive origin
with the prescribed deep values and center $\det X$.
\end{lemma}
\begin{proof}
Choose
\[
   g/2<\beta_1<\beta_0<\beta<\min(C,B_U,B_T)/2,
        \quad a<T_1<T_2<g-\beta,\qquad \theta=g-\beta_1 ,
\]
with $a$ sufficiently near $g/2$ to satisfy
\eqref{intp:theta} at both references. Use spread $\rho$
small compared with all strict margins, also after
multiplication by any of the fixed ranks. On a tame grid
choose $v_1<\cdots<v_q$ of mean $g$, $|v_i-g|<\rho$,
in the lower low field lattice. This is possible by
rounding $q-1$ distinct real values first and using
$qg\in\mathbb Z$ for the last one. A dyadic grid has a
normal closure of degree prime to $p$, since its roots
of unity require only a residue extension of $2$-power
degree. Use unramified enlargements of degree prime to
$p$ for the parameters.

Let $P_0$ be the monic of $\widehat P$ calibrated above
$a$. Put
\begin{equation}\label{ns:polygon}
      P_z=P_0+\sum_{i=1}^{q-1}[z_i]H_iG^i,\qquad
        \nu(H_i(\widehat U))=-\sum_{j>i}(A_U+v_j).
\end{equation}
Here evaluation at $\widehat U$ means evaluation at its
coefficient, each $H_i$ is a scalar times one low monomial
and $[z_i]$ is the Teichm\"uller lift. Take the scalars
to be powers of a compatible root of a prime times fixed
units. The parameters are independent. At a generic point
all are nonzero. The intermediate terms have negative
relative weights at $g$, since each final segment has
mean $>g$. They dominate the old intermediate terms.
At $v_i$ the two active powers are $i-1,i$. Thus $P_z$
has $q$ factors of degree $r$ of the indicated distinct
orders. Indeed solve modulo $G+E_i$ at order $v_i$. After
removing the smaller active power the initial equation
has simple nonzero root in the graded low field. Changing
the next digit of $E_i$ changes the next residual digit
by that derivative up to sign, since a low carry has
additional gain $B_U-v_i$. Successive lifting gives exact
factors, distinct by order and exhausting the degree.
The same construction with a repeated origin will be
specified below.

Give these factors actual characters by the fixed filtration
construction after Lemma~\ref{intp:product}, imposing the
given value of $\widehat P$ at zero. Write $V_z$ for the
list of their arithmetic preimages, $V_0=P$. Each generic
factor induces purely by Lemma~\ref{ns:step} at rank $D$.
Let $F_z$ be the product of the monics of the actual upper
mates of these inductions, in the single-change presentations
over $f$ with \eqref{intp:quadratic} above $v_i-\beta$.
At this point the upper product is defined only generically.
Each of its $q$ factors has order $v_i$.

To recover the coefficients take the detecting test of
\eqref{intp:denom}, with $j>\beta$ and with the additional
loss $q\rho$ allowed there. Let $Z,Z_x$ be the arithmetic
preimages of the upper test and its field variation of
order $t<\beta$. Both have order $j$ and are induced from
$W,W_x$ at that order by Lemma~\ref{ns:step}. On the upper
side their mutual order is $t$ by the degree-one case of
Theorem~\ref{proj:main} at the test itself, since $2t<B_T$.
These entries have adjoint conductor $A_T$ by the unchanged
last degree. In \eqref{ns:mackey} the $p-1$ conjugate orders
are $C$, so the lower mutual order is also $t$. The same
degree-one result at $W$ identifies $W_x$ in the fixed
field of $W$ by a scalar change of order $t$. For $r=1$
this assertion is just division of lines.

Compare the change of the test against $V_z$ divided by
the change at a fixed generic $z^o$. The scale changes cancel
by equal total degrees. On the matched lower side use the
actual edit of Lemma~\ref{intp:odd} for the changing column,
without assuming the two lower changes are inverse. In
detail take no edit below half of the least separation,
and otherwise represent the variation on increments from
$\min_i v_i-t$ by the terminal pairing. This is possible
since $2(\min_i v_i-t)>t$ and works at every separation
here, including at zero. If $H_x,H$ are the edited and
original test monics, $H_x/H-1$ has component degree at
least $\min_i v_i-t>T_2$. This remains true with strict
surplus on the product basis. The denominator is invertible
by the strict gap between $j$ and the $v_i$. At a repeated
origin use triangular multiplication in powers of the
repeated monic. The inverse series then has at most $q-1$
strictly triangular insertions, and the diagonal errors
gain strictly. The source response is covered by
Lemma~\ref{intp:product}. On the two test fields the ratio
of product monics is principal by the same constant initial
in \eqref{ns:polygon}. Every other conjugate comparison is
covered separately by Corollary~\ref{intp:polynomial},
using an interval below $\min(C,B_U)$ and above the cluster
of orders. In particular that corollary applies also to
earlier departures. This proves the required bounded-degree
assertion including the origin.

Tame changes of the upper test give principal evaluated
ratios of the upper products. Indeed the matched lower
response cancels by the constant initial and the other
responses cancel by strict separation at $C$ and equal
total degree. All tame changes here can also be seen by
moving a ground tame character, since the norm on the
residue classes is a power of $p$ and the residue degree
of each parameter field is one. Thus \eqref{intp:oddformula}
and the recovery argument following
Corollary~\ref{intp:polynomial} give a monic at zero through
relative gain $\beta_0$. In comparing two such families
the full lower data at zero are identical, so the cross
ratios of the known responses are one at joint zero.
Conjugation of the chosen parameters acts by residue
Frobenius and fixed multipliers and fixes zero. Hence the
recovery and descent there give a single class on the
original grid independent of the spread. Taking $q\rho$
smaller than the original positive spacing gives a primitive
binomial initial since $p\nmid qg$. Choose a full monic
$F_0$ in this class. By the factor correction of
\S\ref{intp:spec} we can impose this exact value and take
bounded-degree product representatives, retaining the actual
generic entries and their prescriptions above
$\theta-\kappa$ for some $\kappa>0$ fixed before the spread.

On ground increments of degree $>\theta$ the lower grade
is the same, hence $>T_2$. The products of the two determinant
prescriptions have bounded-degree primary digits by
Lemma~\ref{intp:product}. They agree generically by induction
of determinants, with trivial cyclic sign. Hence they agree
at zero by Lemma~\ref{intp:digits} and return of prime-to-$p$
degree. Extend the prescription on the upper field of $F_0$
with center $\det X$ by abelian character extension. The
intersection with ground elements is exactly the ground
unit range just checked. This gives an actual centered
entry by \S\ref{split:prescribed}.
\end{proof}

\subsection{The interior and a first family of exterior probes}

\begin{lemma}[A common scalar correction]
For interior tests and degree-$D$ probes just above $g$,
one correction of this scalar reduces every discrepancy to
$r_0^{d(Z)}$ without changing the center or the deep values.
\end{lemma}
\begin{proof}
Take all tests $Z$ over tame $L/F$ of degree $b_ZD\le m/p$
and $l(Z)<g$, including $T$, and the degree-$D$ probes
in an interval immediately above $g$ below
$\min(C,B_T,B_U)$. The divisibility in
Lemma~\ref{ns:step} covers all interior ranks. One may
include the interior tests of rank $m$ when their split
entries and strict rows are available. In that case their
orders are known against $T$ and their lower matched blocks
still have degree $m/p$. By Lemma~\ref{ns:step} every such
test is induced from $W$ at the same order. The presentations
of the fixed tests on the two sides are chosen separately.

At an interior test the upper monic product evaluated on
the test coefficient has constant low initial. On the source
the test monic has leading $f^{b_Z}$. At an exterior probe
the leading terms are respectively the leading power and
a low term. Thus the oriented resultant at zero has the
same initial, including valuation, as for the generic
product of equal total rank. This follows either by taking
the norm on the test side or by taking the graded determinant
on the source slots. On the lower side the matched term
has the same constancy with $G$ in place of $f$. Each
nonidentity term has the initial of the corresponding
comparison at $U$ with the source multiplicity, by
\eqref{split:loss} and strict separation. Take the spread
less than the gaps for the given finite list. The generic
comparisons with all tame variations identify the aggregate
representatives, with the trace scale in \eqref{ns:mackey},
and hence identify them at zero by inclusion. Thus the
spectral exponents agree and there are no Euler factors.
The centers and Theorem~\ref{ret:primary} leave a primary
constant to determine.

Use $d(Z)=b_Z[L:F]$ on the interior, zero on the exterior,
and take the normed arguments and $R_Z$ of
Corollary~\ref{intp:last}. We verify \eqref{intp:kernel}.
In a relation of total $d$ zero with upper argument a ground
scalar times a unit of grade $>\theta$, use
\eqref{intp:correct} with exterior probes on a common grid.
The hypotheses on the moving side hold by construction.
The ground factor has the prescribed aggregate determinant
on the lower side, computed by the fixed filtration and
induction of determinants. On the matched lower comparisons
the same total power of $G$ cancels. Indeed for an interior
test divide its monic by $G^{b_Z}$ first. The error has
positive grade by the fixed gap and stays positive in the
filtration at $h=g+2\rho$ for small $\rho$. Inversion of
$G$ uses the monic relation and its fixed constant initial.
For an exterior probe remove the full low coefficient before
expansion. Its remaining error has the fixed separation gain.
The low coefficient itself is evaluated using its prime
power, residue and a positive increment on the chosen
filtration. The added ratios have equal orders in numerator
and denominator and leave no varying prime power. These
are precisely the lower arguments covered by the character
extension after Lemma~\ref{intp:product}. The nonidentity
terms are covered by Corollary~\ref{intp:polynomial} for
each conjugate. Both scales and all trace terms have
bounded-degree digits after normalization, and the fixed
opponents see principal ratios by the initial calculations.

For several tame testing fields use all the components of
$L\otimes_F F'$ on making a common extension $F'/F$ of
degree prime to $p$. The varying field characters see the
products of conjugate arguments by \eqref{split:norm}.
At zero the product of the discrepancies is the original
discrepancy to $[F':F]$ by \eqref{ret:actual}, since the
component degrees over $L$ sum to this number. This uses
no return by the degree of a normal closure. Thus all
hypotheses for \eqref{intp:kernel} hold. The generators of
Lemma~\ref{intp:generators} use interior tests, and the
exterior valuation generator is available by the two
congruences in \S\ref{intp:sec}. By
Corollary~\ref{intp:last} one can make a single correction
of the upper scalar, retaining its center and prescription,
after which the remaining discrepancies are $r_0^{d(Z)}$.
\end{proof}

We must show $r_0^q=1$.

\subsection{A second list of inductions}\label{ns:two}

\begin{lemma}[Comparison of two lists]
The remaining scalar satisfies $r_0^q=1$. For two
distinct primitive initials at $g$ the pair comparison
holds after the final correction.
\end{lemma}
\begin{proof}
Choose a small $\eta>0$ on a tame grid of degree prime to
$p$ with an actual single change $V_*$ of order $g-\eta$
over $U$ and monic $P_*$. Write $Y_*=\Ind V_*$, of monic
$F_*$ on the split side. Use the same prescriptions with
strict surplus. In addition to \eqref{ns:polygon} take
\[
                   Q_z=P_*^q+P_z-P_0 .
\]
Choose the spread of $v_i$ much smaller than $\eta$. The
orders for $Q_z$ are $v_1-q\eta,v_2,\ldots,v_q$. Indeed
the low constant of $P_*^q$ has weight $-q(A_U+g-\eta)$,
and in its intermediate powers the binomial coefficients
are divisible by $p$, with low carries gaining $B_U-g$.
The same simple-root proof applies to the new polygon.
Use $\rho$ now as an upper bound on all deviations from
$g$, including $q\eta$. Call the corresponding upper
product $L_z$. At zero use the actual repeated $F_*^q$.
It has the required evaluated values there by the recovery
argument with the known induction repeated $q$ times.
All actual characters at that origin are the diagonal
ones. We will also use this argument for $Q_0$ a second
primitive monic with distinct low constant initial and
$Q_z=Q_0+P_z-P_0$.

The difference $P_z-Q_z$ has a fixed low term of weight
$-q(A_U+g)$, and the positive powers have strictly higher
weight by a uniform gap. For the repeated case use the
binomial calculation just given and the strict intermediate
weights of $P_0$. On the upper side we claim that a fixed
low polynomial $D_0$ of weight $-q(A_T+g)$ satisfies
\begin{equation}\label{ns:fixed}
             w_g(F_z-L_z-D_0)>-q(A_T+g)+a_0
\end{equation}
with some $a_0>0$ independent of sufficiently small spread.
For two primitive origins we use distinct upper initials.
This follows already from the lower distinct initials:
the oriented norm arguments against $U$ distinguish their
residues since the low degree is a power of $p$ and the
residue field is perfect. The other conjugates at $C$ have
the same aggregate initial. Hence comparison against $T$
distinguishes the upper residues as well, by
\eqref{ns:mackey} and tame variation.

We give the variation argument for \eqref{ns:fixed}. At a
column of order $j=g+d$, with $d>0$ small and fixed before
the spread, take a further denominator greater than $q$
over the product grid. Take $qd$ smaller than all relevant
half margins and the gap $\min(C,B_U,B_T)-g$. At the
matched lower column $P_z/Q_z$ has gain at least $qd$
over one by the fixed difference and the dominating
leading power. Hence lower variations of order $t<qd$
are invisible on this quotient. The other conjugate
responses cancel as well. In fact the changed conjugate
column is exterior at $C$ and is a scalar variation in
its fixed presentation by the degree-one case of
Theorem~\ref{proj:main}. Use the fixed column argument
following Lemma~\ref{ns:step} against $U$ and an inner
single change of order $v_i$. By \eqref{split:loss} the
ratio of its monic to $G$ there has gain at least
\[
                         \min(C,B_U)-g-\rho .
\]
Thus the change of the comparison equals the change
against $U$ itself, including the scale by equality of
ranks. This uses only the fixed earlier presentation for
one inner change at a time. The same proof for a line
uses division at order $C$, with its translation retained.

By upper variations $F_z/L_z$ therefore has gain at least
$qd$ on this test. In the expansion of the difference at
$g$ the term of power $f^i$ has relative weight at least
$id$, by the distinct weight cosets of the test. For the
constant term compare two parameters in each family at
$j=g-d_1$ with another small fixed $d_1>0$ and the same
denominator condition. Only positive powers of $G$ vary,
so the gain below is $\ge d_1-O_q(\rho)$. Variations of
order $<d_1/2$ give the same uniform bound $d_1/2$ on
the upper evaluated ratio for small spread. Thus each
low constant block is fixed to positive gain, as seen by
projection onto power zero. These bounds pass to zero by
Lemma~\ref{intp:digits}. At zero the two weights differ
by $q\eta$ in the repeated case, and the two initials are
distinct in the primitive case. Take their full difference
at zero for $D_0$. This proves \eqref{ns:fixed}.

For later use we check the actual separated formula when
two generic factors have equal order $v_i$ and the same
initial. Evaluating the product difference and dividing
out all other factors gives their relative gain
\[
                        \lambda_i=\sum_{j<i}(v_i-v_j).
\]
Indeed the other weights are $-A_R-\max(v_i,v_j)$ at the
reference $R$ in question. When $i>1$ the smaller first
order on the repeated side leaves this formula unchanged.
The gain for $i>1$ is positive and $O_q(\rho)$. The first
factors have different orders in the repeated case and
disjoint initials in the primitive case. This applies on
both sides by \eqref{ns:fixed} and its lower counterpart.

For an equal order $t=v_i$ put $s'=t-\lambda_i$.
The companions $A,A'$ differ by a last column of order
$s'$ since the difference polynomial has degree below
the field degree and its weight is attained. With common
reference $\Gamma$ and last cut $B$, a field increment
$x$ for $A'$ of grade $I\ge s'/2$ has commutator with
$A$ of grade at least $I-s'$. Approximate in the field
of $A$ and write $1+x=(1+h)(1+y)$ with
$\nu(y)\ge I+t-s'>t/2$. Indeed for a single change the
critical bound is at least $t$. For $\Gamma$ the common
commutator bound is $I-t$, so the successive projection
errors have grades $\ge I+B_j-t>B_j/2$, since $s'+B>2t$.
Thus apply the prescribed rule on $h$ and the strict
one on $y$. Combining them gives
\[
          \theta_A(1+x)=\theta_\Gamma(1+x)
              \psi(\tr((A-\Gamma)(x-x^2/2))).
\]
To check the mixed half term, $3I>t$ and $2\nu(y)>t$.
The trace of $A[h,y]$ vanishes by commutation with $h$.
Replace $y$ in the other bracket by a $\Gamma$-linear
approximation with error of grade $\ge I+B-t>I+t-s'$.
Its trace in the bracket vanishes by cyclicity and the error
has strictly positive grade after pairing. Dividing the rule
for $A'$ now gives the divided rule over $A$ at $s'/2$.
On the deeper common generators the linear rules subtract,
and on repetitions use the determinant and strict shears.
The relative symbol is nonzero by the last-coordinate
pairing. Thus \eqref{pair:central} uses these very monics
and their actual scalars at the closer separation.

We next normalize both opposing arguments in the upper
product calculation. For an argument with fixed low term
$D_*$ up to a uniform positive gain, exterior ratios of
degree $D$ realize $1/D_*$ to some positive gain. Indeed
take $(f-H_1)/(f-H_2)$ in a fixed short exterior interval.
For scalar $H_i$ the allowed valuations include consecutive
ground grades on a fine grid, and their ratios realize any
scalar valuation and residue by multiplication. Choose a
scalar $a'$ making $a'D_*$ of weight near zero, and take
$H_2=H_1a'D_*$ with both orders in the interval. Combining
with the scalar ratios gives the desired low inverse.
The errors have a fixed positive bound by separation.
Apply \eqref{intp:correct} from that bound to a precision
strictly above $g/2$, allowing the change of basis loss.
This gives signed lists $S_z,T_z$ of net degree zero with
\begin{equation}\label{ns:adjust}
                L_z S_z\bmod F_z,\qquad
                F_z T_z\bmod L_z
\end{equation}
both one to this precision. Here we use also the list
letters for their monic products. Take $D_*=-D_0,D_0$
respectively. Only fixed exterior tests are used with
bounded-degree exponent digits. The initial scalar ratios
are fixed and subsequent ratios have equal orders. At
the repeated origin the triangular basis argument of
Lemma~\ref{intp:product} gives the required precision.

Compare the product of the three pairs
\begin{equation}\label{ns:cross}
      (X_z,Y_z),\qquad (X_z,S_z),\qquad (T_z,Y_z),
\end{equation}
where $X_z,Y_z$ denote the two induced lists. Divide by
the same calculation at a fixed generic point using the
same adjusting lists. On the upper side both moving
arguments are prescribed by \eqref{ns:adjust}. The other
arguments are evaluations on fixed probes of principal
ratios by the common leading powers. The fixed generic
entries see only ratios of valuation zero in the terms
with varying exponents. On the matched lower pair the
whole arguments $Q_z\bmod P_z$ and $P_z\bmod Q_z$ have
fixed low terms with positive errors in the fixed
filtration. Indeed the uniform gap for the positive powers
was chosen before the spread. The lower product characters
and center shifts are thus covered by the extension after
Lemma~\ref{intp:product}. For the added exterior terms use
the separated probes. Every remaining term of
\eqref{ns:mackey} is covered by
Corollary~\ref{intp:polynomial}, in two independent
variables before restricting to the diagonal for the cross
pair. The additive terms are traces on the product slots.
Thus the whole normalized primary comparison has
bounded-degree digits. It holds generically by the full
table through $D$, and hence at zero.

At zero all adjusting tests are exterior. Remove them by
the comparisons already proved and those for $Y_*$. In
the repeated case the remaining discrepancy is $r_0^{qe_*}$
where $e_*$ is the total preparation degree, prime to $p$.
For the test $Y_*$ itself use a fresh spread smaller than
$\eta$ in the interior calculation. The monic at the
primitive origin was proved independent of this choice.
Consequently $r_0^q=1$, as required in
\eqref{intp:remaining}. Make the last scalar correction.
For two distinct primitive initials the same computation
gives the primary comparison without the repetition power.
The oriented representatives specialize by the fixed
nonzero low difference and the common graded determinant,
with nonidentity terms fixed by separation. Tame variation
and the matched centers give the full comparison by
Theorem~\ref{ret:primary}.
\end{proof}

\begin{proposition}[Strict rows and different initials]\label{ns:strict}
With the full lower table as above, the nonscalar case gives
the strict row \eqref{inv:test}. After the strict rows at
$m$ are completed, it also gives the comparison with an
opponent $Y$ of degree $m$ if $l(Y)\ne g$ or if the matched
primitive initials at $g$ are different.
\end{proposition}
\begin{proof}
By Corollary~\ref{wit:separate} a smaller opponent cannot
have order $g$. For $l(Y)>g$ choose
\[
            g<I<J<\min(l(Y),C,B_T,B_U)
\]
within the available upper probe range. The order statements
of Lemma~\ref{ns:step} put all the restricted opponents above
$I$, with the matched upper probes at $j\in J$ and the
remaining orders $C$. The lower probes of degree $r$ in
$I$ induce purely at degree $D$ with unchanged order.
Their comparisons with the opponent and the upper probes
are available. Conversely for a degree-$D$ upper probe
the close inverse is available by the lower table and
Lemma~\ref{ns:step}. All the conditions of the third
application of Proposition~\ref{intp:reverse} now hold.
In particular the exact sum of multiplicities is $q$.
This proves the primary comparison, including at earlier
departures. The exponent and representative on the lower
side are those against $U$ with multiplicity $q$, by
strict separation on every constituent. On the split side
they are those against $\widehat T$ with multiplicity $q$
by \eqref{split:loss}. Equation \eqref{ram:adj} and the
known comparison with $T$ identify them. Apply
Theorem~\ref{ret:primary} to restore the full value.

This gives the strict row on the Sylow preparation and all
of its tame tests. Return it by Corollary~\ref{ssep:prepared}.
For clarity, in the strict construction the columns
$Z,Y$ on the original field have degrees at most $m/p$,
the generic inductions have degree $D\le m/p$, and the
special inducing block $P$ has degree $m/p$. Thus even
a restriction of unchanged degree there calls only on
the full lower table. If an interior column has degree
$m$ in the second stage, its matched block still has
degree $m/p$ and its comparisons on the original field
against the generic inductions are strict. For exterior
columns of degree $m$ a restriction remaining of degree
$m$ is used only against $P$ and the lower probes, by
strict rows. A transitive orbit is evaluated over its
unramified orbit field in degree $m/p$ before inducing
the factor. For $l(Y)<g$ include $Y$
in the interior relations. This gives the same entry by
strict uniqueness. For $l(Y)=g$ take the matched block
of $Y$ by Lemma~\ref{ns:step}. Both entries now have
the primitive monics constructed above by strict uniqueness.
The distinct-initial case is the two-primitive calculation
in \S\ref{ns:two}. In the equal comparison one returns
the factors by \eqref{ret:actual} and
Theorem~\ref{ret:primary} on the preparation of degree
prime to $p$.
\end{proof}

\subsection{Low characters at a common initial}\label{ns:open}

From here on the strict rows through $m$ are completed,
as are the pairs on one wild class by
Proposition~\ref{diag:comparison}. Take $Y$ of degree
$m$ and $l(Y)=g$. Write $Y=\Ind Q$ with $j(Q)=g$
as above. For $X,Y$ in different classes put
\begin{equation}\label{ns:lambda}
    s_1=\frac{S_K(P,Q)-A_P}{q}
        =\frac{S_F(X,Y)-A_X}{q},\qquad \lambda=g-s_1 .
\end{equation}
The equality follows by subtraction in \eqref{ns:mackey},
since the nonidentity terms have order $C$. The primitive
adjoints are
\[
   A_P=q^2A_U+q(q-1)g,\qquad A_X=q^2A_T+q(q-1)g
\]
by \eqref{wit:adj}. The last proper cuts are $qg$ in
integral units on the two primitive fields. We first treat
$s_1<g/2$. We give the required comparison of additive
characters, including the contribution of the nonidentity
conjugates.

\begin{definition}[Fields and labels]
Let $M_i,N_i$ be the fields of the monics $P_i,F_i$ of a
generic factor $V_i$ in \eqref{ns:polygon} and its induction
$X_i$. Write $\beta_i,\alpha_i$ for their coefficients.
At the primitive origin write $M,N$ for the fields of
$P_0,F_0$ and $\beta,\alpha$ for their coefficients. Each
pair of fields is totally ramified over the same $F$, of
degree $D$ on a generic factor and $m$ at zero. Use the
reference units throughout, so that integral valuations on
$M,N$ are divided by $q$. The symbol $\beta$ for the
primitive coefficient in this calculation is independent
of the earlier precision parameter. Choose a precision
$s_1<H<g/2$, leaving room for several strict intermediate
precisions. For a label $\xi$ on the coefficient field of
a lower entry $V$ of degree $kr$, let $V[\xi]$ mean the
arithmetic preimage obtained by changing its field scalar
on the same monic, in the range $\Sw(\xi)<kH$.
\end{definition}

For relative degree one Theorem~\ref{proj:main} does
give this very label. Indeed in \eqref{proj:tensor} the
second factor on the fixed normalizer is then the residual
character on the field and one on the earlier weak group.
It agrees on the uniformizer by \eqref{proj:prime}.
One may keep the original monic since the variation
vanishes above and at the critical half. For a line over
the ground use the ordinary character quotient. In particular
$Q=P[\chi]$ for a label of order $qs_1$.

\begin{definition}[Shift of a pair]
For a second close lower entry $W$ of degree $hr$ define
a shift $d(V,W)$ by
\begin{equation}\label{ns:d}
 \xi(d(V,W))=\xi(b)^{phr}
  \prod_{\sigma\ne1}
   \frac{\Delta_K(V[\xi],W^\sigma,\psi_K)}
        {\Delta_K(V,W^\sigma,\psi_K)} .
\end{equation}
We include $W=U$ and products of close entries, multiplying
shifts in the second argument. The exponent $phr$ includes
the change of scale in the identity term of
\eqref{ns:mackey}. We first justify the definition for a
fixed entry and then give the precision on products.
\end{definition}

\begin{lemma}[Existence and transport of the shifts]
The identity \eqref{ns:d} defines a shift of weight
$h(A_T-A_U)$ to the precision detected by the labels.
The shifts are compatible with tame extension.
\end{lemma}
\begin{proof}
At any one nonidentity comparison the two labels act below
the separation half and the critical halves, since the
separating order in reference units is at least
$\min(C,B_U)>g$. For a primitive with last cut $qg$ its
label acts below $qg/2$. In an aligned presentation the
variation is the inverse character on the opposing monic
and the two variations are independent. Indeed take unchanged
monics and divide \eqref{pair:central}. This remains a
character of the label in the original presentation.
The transport between two fixed realizations is the
restriction of the same character of the normalizer as
in Lemma~\ref{split:variations}, hence a homomorphism
preserving the order, also on the uniformizer. Evaluation
is therefore on a shift, determined through the indicated
precision by character separation. More explicitly, first
determine the valuation and residue by tame characters.
Every tame label here comes from a ground tame character
by norm, since the parameter field is totally ramified of
$p$-power degree. The nonidentity representatives are the
representatives for $(U,U^\sigma)$ to power $kh$ by strict
separation. The low lift of the initial of $d(U,U)^h$ has
the correct norm initial on $V$, by taking the graded
determinant on its $k$ low blocks. Its weight is
\begin{equation}\label{ns:weight}
           h\big(pr^2v_K b+(p-1)(A_U+C)\big)=h(A_T-A_U).
\end{equation}
After dividing by this initial use ordinary duality on
principal units. This proves the assertion for arbitrary
labels. It also treats an earlier departure with changed
alignment and the translated line.

We check the compatibility of the shifts needed for a
comparison on \emph{all} tame fields. In \eqref{ns:d} keep
the prescribed presentation of the first entry fixed.
For each $\sigma\ne1$ separately use
Proposition~\ref{split:list} to present the second entry
around this first one, and denote its monic by $H_\sigma$.
For a first coefficient $\beta_V$ we may take
\[
           d(V,W)=b^{phr}
                  \prod_{\sigma\ne1}H_\sigma(\beta_V)^{-1}
\]
to the label precision. This follows by changing just the
first scalar in \eqref{pair:central}. In the translated
case use the actual translated second entry, with the
conjugate quotient retained. All these presentations
extend by scalars, by the proof of
Corollary~\ref{pair:residue}, and all the strict bounds on
label orders scale by the tame ramification index. Hence
the very same element represents the shift on the new
field, for every allowed new label there. Moreover the
last coefficient extends by scalars and the trace characters
compose, so the shifted additive character on the new field
is the trace pullback of the old one. This argument requires
no division by the residue degree.
\end{proof}

\begin{lemma}[Comparison on a generic factor]
On labels of order $<H$ induction is pullback by a
comparison of shifts $\phi_i:N_i\to M_i$ fixing the ground
shifts. It satisfies \eqref{ns:window} and \eqref{ns:column}.
\end{lemma}
\begin{proof}
For a generic $V_i$, induction identifies its ball of labels
of order $<H$ with that at $X_i$. Indeed these changes
keep the orders $v_i$, since $v_i>H$, and the mutual orders
agree by subtraction in \eqref{ns:mackey}. The converse
follows by Lemma~\ref{ns:step}. Write $\xi'$ for the
corresponding upper label. For any two such labels we have
\begin{equation}\label{ns:tate}
 \gamma_{N_i}(\xi'/\eta',\psi_F\ell_{F_i})
   =\gamma_{M_i}(\xi/\eta,
               \psi_K\ell_{P_i}(d(V_i,V_i)\,\cdot)).
\end{equation}
Here $\ell$ extracts the last coefficient of the indicated
monic. Apply \eqref{proj:eps} to the identity summand and
on the upper side. Divide by the known diagonal comparison.
The nonidentity changes separate into one multiplier for
each label. Setting the labels equal shows that these are
inverse multipliers by the diagonal comparison for the
changed entry, whose additive character on the fixed monic
is unchanged. Equation \eqref{ns:d} now gives
\eqref{ns:tate}, with the spectral exponent by
\eqref{ns:weight}. The map preserves the trivial label,
commutes with tame twists, actual tame lifts and ground
transport by the lower table, the norm formula for the
field labels and base change of the inducing subgroup,
and satisfies $\xi'|_{F^\times}=\xi|_{F^\times}$
by determinant induction. All assertions hold on the tame
test fields. Thus Theorem~\ref{isom:fixed} applies over $F$. Write $\phi_i:N_i\to M_i$
for the resulting comparison of shifts, with
$\xi'=\xi\circ\phi_i$. It is multiplicative to the indicated
relative precision, additive modulo the minimum input
weight plus that precision and fixes ground shifts. At
any strictly interior precision $H'<H$ it gives
\begin{equation}\label{ns:window}
 \psi_F\ell_{F_i}(x)=
   \psi_K\ell_{P_i}(d(V_i,V_i)\phi_i(x)),
              \qquad \nu(x)\ge-A_T-H'.
\end{equation}
For a single change $Z=\Ind W$ of different order near
$g$, or $Z=T$, compare the variation of $V_i$ against
this column before and after induction. It is below the
matched separation half. Writing $F_Z,P_W$ for the two
actual monics gives
\begin{equation}\label{ns:column}
             \phi_i(F_Z(\alpha_i))
                    \equiv P_W(\beta_i)/d(V_i,W)
\end{equation}
through the label precision. In particular this holds for
$W=V_j$, $j\ne i$, keeping its own shift $d(V_i,V_j)$.
\end{proof}

\subsection{The shifts in product coordinates}

Let $d_z(W)$ denote a representative in the algebra of
$P_z$ having the indicated component values $d(V_i,W)$,
using $d(P,W)$ at zero. For $W$ allow the product from a
second family with parameter $w$ independent of $z$, with
a primitive origin, or a fixed close single change including $U$.

\begin{lemma}[Dependence on the parameters]
After removal of the
fixed low initial, the shifts $d_z(W)$ have bounded-degree
digits at every relative precision $<H$ with room for the
basis losses, including at the primitive origin.
\end{lemma}
\begin{proof}
Fix $w$ first. Choose a low representative $\pi$ of a
prime of the reference field. Extend each principal label
of the required depth to a primary character trivial on
residue lifts and on $\pi$ evaluated in the field of $V$.
In relative degree $k$ this last shift has integral
valuation $k$, so a $k$-th root suffices for the value on
a prime. The exponents required are uniformly bounded
since $k\le q$. Consider all the signed pairs
$V[\xi]-V$ for these choices over the finite parameter
set, using the conductor-one scale. Every relation on an
interval of full degree-$r$ probes between $g+2\rho$ and
$\min(C,B_U)$ has signed degree zero. Proposition
\ref{intp:propagation}(ii) inserts every $W^\sigma$ for
$\sigma\ne1$. The finite duality proof of
Corollary~\ref{intp:polynomial} therefore expresses the
product of these ratios as one integral product of probe
ratios for all $z,V,\xi$. The ratios are primary by the
unchanged residue action. At each probe they are evaluations
of the chosen label on its inverse monic. Normalize that
argument and the scale $b^{phr}$ by their low prime powers
and residue lifts. The chosen extensions see no change.
Multiply the resulting principal product by the fixed
initial in \eqref{ns:weight}, represented by a power of
$\pi$ times a residue lift. This reads all the shifts
through the required precision. In the fixed filtration at
$g+2\rho$ every normalized probe has positive gain. Thus
the product has bounded-degree digits in $z$, regardless
of the length and integer multiplicities.

Fix $z$ instead and use the trace scale, leaving one
$\xi(b)^{hr}$ outside the nonidentity product. Reverse the
comparisons and move $\sigma^{-1}$ to the fixed entries.
Both are exterior at $C$ to the second family.
Corollary~\ref{intp:polynomial} gives bounded-degree digits
in $w$ after division at a fixed parameter. The removed
values are of bounded primary order by the shift calculation
just proved. Decode on principal units and return to the
product basis, with loss $O_q(\rho)$ as in
Lemma~\ref{intp:product}. At the primitive origin use its
split basis. Thus these are the same digits to any fixed
strictly smaller precision after reducing $\rho$. The
tensor product assertion in Lemma~\ref{intp:digits} proves
the claim jointly, including $w=z$. This calculation uses
a field at the first origin. Evaluation on the diagonal of
a repeated algebra would lose its nilpotent directions.
\end{proof}

\subsection{The additive character at the primitive origin}

Put
\[
 \begin{aligned}
 a_T^*&=A_T+g,\quad a_U^*=A_U+g,\qquad
 L_T=A_X/q,\quad L_U=A_P/q,\\
 u_z&=f\bmod F_z,\quad v_z=(G\bmod P_z)/d_z(U),\quad
                     D_z=d_z(V_z).
 \end{aligned}
\]
The last product uses the diagonal of the preceding
two-variable calculation. Its weight is $q(A_T-A_U)$.
The inverse of $d_z(U)$ uses its low initial and a positive
geometric correction. Take successive intermediate precisions
$H>H_1>H_2>H_3>s_1$ and take the spread small compared with
all the gaps. At zero $u=u_0,v=v_0$ have weight $-a_T^*$
and integral valuation prime to $p$. Since $m$ is a power
of $p$, their first $m$ powers are split $F$-bases of $N,M$.
Define the additive valuation isometry
\[
                I:N\longrightarrow M,\qquad u^j\longmapsto v^j
                                   \quad(0\le j<m).
\]

\begin{lemma}[Specialization of the additive character]
The isometry $I$ is multiplicative through relative precision
$H_3$ and carries the additive characters as in \eqref{ns:add}.
It may be chosen over the original ground field.
\end{lemma}
\begin{proof}
Let $R_z$ be the characteristic polynomial over the ground
field of multiplication by $u_z$. Its coefficient in degree
$m-j$ has weight at least $-j(a_T^*+\rho)$ and bounded-degree
digits. By \eqref{ns:column} with $Z=T$, $\phi_i$ carries
the $i$-th value of $u_z$ to that of $v_z$. Applying its
addition and multiplication rules to $R_z(u_z)=0$ shows
\[
              \nu(R_z(v_z))\ge-ma_T^*+H_1-O_m(\rho)
\]
on each generic component. In this calculation one takes
the minimum weight before any cancellation. The bound with
$H_2$ in place of $H_1-O_m(\rho)$ holds in product slots
and thus at zero by Lemma~\ref{intp:digits}. At zero the
coefficient bounds improve to $-ja_T^*$. In reducing
products of basis powers by $R_0$ each substitution respects
those weights, and the corresponding substitution on $v$
has error of relative grade at least $H_2$. Hence
\[
          \nu(I(xy)-I(x)I(y))>\nu(x)+\nu(y)+H_3 .
\]

We claim
\begin{equation}\label{ns:add}
          \psi_F\ell_{F_0}(x)=
             \psi_K\ell_{P_0}(d(P,P) I(x)),
                    \qquad \nu(x)\ge-L_T-H_3 .
\end{equation}
For $x_z=c u_z^j$ with $c\in F^\times$ and
$\nu(c)-ja_T^*\ge-L_T-H_3$, set $F_{\ne i}=\prod_{h\ne i}F_h$
and similarly $P_{\ne i}$. On each generic factor
\[
       \nu(F_{\ne i}(\alpha_i))=-(q-1)a_T^*+O_q(\rho).
\]
Thus $x_z(\alpha_i)/F_{\ne i}(\alpha_i)$ has weight
$\ge-A_T-H_3-O_m(\rho)$ and \eqref{ns:window} applies.
By \eqref{ns:column} its image multiplied by $d(V_i,V_i)$
agrees with
\[
            \frac{D_z(\beta_i)c\,v_z(\beta_i)^j}
                              {P_{\ne i}(\beta_i)}
\]
to relative precision exceeding $H_3+O_m(\rho)$, by our
choice of the gaps. The complementary factors supply all
$d(V_i,V_h)$ for $h\ne i$, and the additive window supplies
the diagonal factor. The weight is at least
$-A_U-H_3-O_m(\rho)$, so the additive characters agree.

For coprime monics the last-coefficient functional of their
product is the sum of the last-coefficient functionals on
the factors after division by the complementary products.
Indeed multiply those reduced remainders by the complementary
monics and sum, then take the top coefficient. Hence
\[
           \psi_F\ell_{F_z}(c u_z^j)
                   =\psi_K\ell_{P_z}(D_z c\,v_z^j).
\]
After summation both sides have bounded-degree exponent
digits, so the equality holds at zero. The split basis
proves \eqref{ns:add}. On prime-to-$p$ Galois grids the
shifts at the origin are fixed to the required precision
by label separation in \eqref{ns:d}. Average representatives
to this precision. Their initial is unchanged. Their
agreement with the original shifts follows also by applying
\eqref{ret:actual} to the ratios for lifted labels and
using \eqref{split:norm}, cancelling the grid degree on
primary values and using the norm initial for tame labels.
Thus $I$ can be taken over the original base and extended
linearly on the grids. The additive assertion descends
by trace and cancellation of the prime-to-$p$ degree.
\end{proof}

\begin{proposition}[Low characters]\label{ns:low}
Under the completed strict rows through $m$ the full
comparison holds for $s_1<g/2$ in \eqref{ns:lambda}.
\end{proposition}
\begin{proof}
We still have to identify the actual label of $\widehat Y$.
In the construction choose $a>s_1$ and the precisions near
half so that there is
\[
       g/2<\beta_*<
       \min(g-s_1,\beta_1,B_T/2,B_U/2,C/2,2g/3),
\]
where $\beta_1$ is the precision defining $\theta$ there.
The lower label $\chi$ preserves the prescription above $a$.
Use a test just inside $g$ and all field variations of order
$t<\beta_*$. In the matched calculation against $P$ the
moved test quotient has gain at least $g-t>s_1$ as in the
recovery of \eqref{ns:polygon}. Thus the extra character
$\chi$ has trivial response. At the conjugates both changes
are below the separating half and their critical halves.
They are independent by the argument for \eqref{ns:d}.
The normalized responses for $X,Y$ therefore agree, including
tame changes. Apply their strict comparisons and
Lemma~\ref{intp:odd} on the upper side. With a detecting
denominator as in \eqref{intp:denom} the two primitive
monics agree to relative gain strictly greater than $g/2$.
The last column change is strictly below half, so the two
upper entries can use $F_0$ with the ratio of their scalars
a label $\chi'$ of relative order $<g/2$. This uses the
common divided prescription also at an attained endpoint.

Take $Z=T$ or an interior single change with $F_Z=f-\delta$
for a scalar $\delta$ on a test grid, of order just below
$g$. Choose the spread smaller than that gap. At each
generic component \eqref{ns:column} and additivity on
ground shifts give $v_z-\delta\equiv(P_W\bmod P_z)/d_z(W)$.
Use the product coordinates and bounded-degree specialization
to obtain
\[
              I(u-\delta)\equiv P_W(\beta)/d(P,W)
\]
through precision $H_3$. Here $\delta=0$ for $T$.
The actual strict comparisons of $Y$ and $X$ with these
tests at zero and \eqref{ns:d} now give
$\chi'(u-\delta)=\chi(I(u-\delta))$. Indeed both label
changes are below half the matched separation. This includes
the value on the nonunit at $\delta=0$.

Take the finitely many generators of
Lemma~\ref{intp:generators} through the whole open half.
The linear extension of $I$ commutes with the norms to
the precision required by $\chi$, by multiplicativity and
Galois equivariance. The upper character is taken on the
exact norms, regardless of its initially unknown order.
This proves equality on all principal units. On ground
elements use the centers and induction of determinants.
The valuation of $u$ and that of a ground prime generate
$\mathbb Z$, and the residue units come from the ground.
Thus $\chi'=\chi\circ I$ on all shifts.

For the pair in the order $Y,X$ the upper projected factor
is the Tate factor of $\chi'$ for $\psi_F\ell_{F_0}$.
Dividing by the known diagonal at $X$, the lower comparison
and \eqref{ns:mackey} give the Tate factor of $\chi$ for
$\psi_K\ell_{P_0}(d(P,P)\,\cdot)$ as in \eqref{ns:tate}.
The two additive conductors are $1-A_X$ in integral field
units. For a positive label the shell of the Tate integral
has weight $-L_T-s_1$, within \eqref{ns:add}. The additive
valuation isometry preserves the normalized measures, so
the two shell sums and the spectral exponents agree.
The tame case is the common-class comparison. Reverse by
the functional equation and return by \eqref{ret:actual}.
\end{proof}

\subsection{The actual character of a moving product}
\label{ns:read}

We turn to $g/2\le s_1<g$, so $0<\lambda\le g/2$.
We use the upper \emph{actual} character on a larger range
than its original prescription. Write
\[
    \mathcal R_z=F'[X]/F_z,\qquad h=g+2\rho,\qquad
    \mathcal F_u=\{H:w_h(H)\ge u,\ \deg H<qD\}
\]
on the fixed deformation grid $F'$. Use the corresponding
notation below. For the next assertion take a primitive origin.

\begin{lemma}[Values of the actual field character]
On $1+\mathcal F_{0+}$ the product $\Lambda_z$
of the upper field scalars has bounded-degree digits on
bounded-degree arguments, including the actual value at
zero.
\end{lemma}
\begin{proof}
Take a ratio of exterior probes of the same order
$j>h$ below $\min(C,B_U,B_T)$ with the same low initial,
on a further fixed grid if necessary. Denote its monic
ratio by $E$. The value of $\Lambda_z$ on its normed
argument is principal-character valued. Compare the two
probes against the upper list, divided by the same comparison
at a fixed generic parameter. This comparison is known
also at zero by the strict row. The varying character
contributes the inverse of the desired value divided by
its value at that parameter. The latter has bounded primary
order on the principal arguments. The probe characters see
principal ratios of monic products at their coefficients,
with fixed invertible denominator. Traces and signed ranks
give the same bounds as before. On the lower side use
\eqref{ns:mackey}. At the matched test a low initial
dominates $G$ with gain $j-h>0$ in the \emph{fixed}
filtration. Thus the lower product character constructed
after Lemma~\ref{intp:product} applies, also after norm.
Use Corollary~\ref{intp:polynomial} for every other term.
This proves the assertion on the ratios uniformly for
the indicated tests.

Let $\delta$ be the least positive slot grade on the fixed
grid. On a further grid of degree $d$ prime to $p$ take
a scalar of weight $-A_T-h-\epsilon$ with
$0<4q\epsilon<\delta$. Apply \eqref{intp:correct} at $h$
to $d^{-1}L f^j$ of any positive grade $u$ on the old
grid. In this multiplicative filtration the linear tail
starts at $u+(q-j)\epsilon$ and the products of two or
more changes start at $2(u-j\epsilon)>u$. There is no
basis loss here. Thus the product of the ratios satisfies
\[
             \Nr E=1+L f^j\bmod\mathcal F_{u+}
\]
since each embedding gives the same first change. Use a
residue basis in every slot through a cutoff above the
character conductors and divide successively by these
generators. Lemma~\ref{intp:digits} proves the assertion
on all of $1+\mathcal F_{0+}$. Importantly the basis used
for the divisions remains on the original grid.
\end{proof}

\subsection{Changing the second monic at the new separating half}
\label{ns:edit}

We give the split calculation on either side. Use $A$ for
the reference adjoint, $B$ for its last cut, $\Gamma$ for
its repeated coefficient and $f$ for its monic in the units
of that side. Empty preceding slots are allowed. Let two
monics of relative degree $r'$ at $t$ have the same primitive
initial, allowing $r'=1$. Use $C_1,C_2$ for their companions
and $\lambda_1,\lambda_2$ for their actual scalars. Suppose
the difference polynomial has weight $w-u$ with
\[
          w=-r'A-(r'-1)t,\qquad t=g+O_q(\rho),
                  \qquad u=s_1+O_q(\rho).
\]
At zero take $r'=q,t=g,u=s_1$ and generically $r'=1$
for each paired factor. These are orders of columns so far.

\begin{lemma}[Relative prescription]
For a threshold $a$ sufficiently close to $s_1/2$ from
below, \eqref{ns:relative} defines a character on increments
of degree at least $a$. It agrees with the second scalar
above a threshold $\theta_0<g/2$.
\end{lemma}
\begin{proof}
The weight $w$ of the terminal slot and attainment in the
split basis show that $\nu(C_2-C_1)=-u$, with nonzero
symbol by the terminal pairing. We shall determine the
actual separation by correcting the second presentation.

Choose $\theta_0<g/2$ sufficiently close to half so both
characters have \eqref{intp:quadratic} above $\theta_0$,
and
\[
 3\theta_0>g,\qquad 2\theta_0+B>2g,\qquad
                   \theta_0+\lambda>g/2 .
\]
Choose $a<s_1/2$ sufficiently near that half, with
\begin{equation}\label{ns:margin}
 \begin{gathered}
 g/5<a<\theta_0,\qquad 2a>\theta_0,\qquad 3a>s_1,\qquad
 2(a+\lambda)>g,\\
          2a+\lambda>s_1,\qquad 2a+B>g+s_1 .
 \end{gathered}
\end{equation}
The inequalities are strict at $a=s_1/2$ for suitable
$\theta_0$, including when $s_1=g/2$. Reduce $\rho$ after
these choices. Put $L_2(x)=x-x^2/2$. On the second field,
for $\nu(x)\ge a$ consider the character
\begin{equation}\label{ns:relative}
 \Lambda_{2|1}(1+x)=\theta_{C_1}(1+x)
         \psi(\tr((C_2-C_1)L_2(x))).
\end{equation}
The character of $C_1$ here includes its actual shallow
field action. To check membership take $I=\nu(x)$ and
approximate by a $C_1$-linear multiplier $y$ agreeing
on the starting vector. The power estimates in
Lemma~\ref{intp:frame} give
\begin{equation}\label{ns:match}
   \nu(y)\ge I,\quad \nu(x-y)\ge I+t-u,\quad
                  \nu([\Gamma,x-y])\ge I-u .
\end{equation}
For the last assertion use $[C_1,x-y]=[C_1,x]$ and
$\nu(C_1-\Gamma)\ge-t$. At relative degree one the actual
critical bound is at least $t$. Write
$V=(x-y)(1+y)^{-1}$. It has degree at least $I+t-u>t/2$,
with the same commutator bound, and the earlier projection
errors have degrees $\ge I+B_j-u>B_j/2$. Hence $1+V$
is in the common strict part. The relative factor in
\eqref{ns:relative} is multiplicative by commutation in
the second field and $3I>u$.

For any such $y$ satisfying \eqref{ns:match} the formula
becomes
\begin{equation}\label{ns:divide}
 \begin{aligned}
 \frac{\Lambda_{2|1}(1+x)}{\lambda_1(1+y)}
    &=\theta_\Gamma((1+x)(1+y)^{-1})\\
    &\quad{}\cdot\psi\big(\tr(
        (C_2-\Gamma)L_2(x)-(C_1-\Gamma)L_2(y))\big).
 \end{aligned}
\end{equation}
In fact replace $V$ by $L_2(x)-L_2(y)$ against $C_1-\Gamma$.
The terms containing $(x-y)^2$ or
$(x-y)y^2(1+y)^{-1}$ disappear since $2(I+t-u)>t$
and $3I>u$. The remaining half bracket has trace zero
against $C_1$ by commutation with $y$. Against $\Gamma$
replace $x-y$ in the bracket by its $\Gamma$-linear
approximation. Its trace is zero and the error has grade
at least $2I+B-u-t>0$. This proves \eqref{ns:divide}.
Above $\theta_0$ we can use the individual prescriptions
on both fields, which show that the discrepancy
\[
        \delta_i(1+x)=\lambda_2(1+x)/\Lambda_{2|1}(1+x)
\]
is trivial. Indeed $3I>t$ and $2I+B>2t$ there. The index
$i$ denotes the paired component.
\end{proof}

Suppose the two products $F,L$ have bounded-degree digits
and difference of relative gain $\lambda$ at $g$, with
a fixed leading low term times a power of $f$, and all
other terms of strictly higher weight by a uniform margin.
Use the paired orders $t_i,u_i$ above. We will verify them
from the monics separately on each side. Let $C_1,C_2$
now denote the two product companions and $Z_1,Z_2$ the
evaluation maps into their direct sums. For the same slot
vector $H\in\mathcal F_a$ let $y=H(C_1)$ and $x=H(C_2)$.

\begin{lemma}[The corrected monics]
One can correct the second presentation so that the
divided rule holds at the new separating half. The central
formula \eqref{pair:central} then applies with the actual
scalars, and the paired Swan conductor is given by \eqref{ns:sw}.
\end{lemma}
\begin{proof}
Up to $O_q(\rho)$ losses the bounds are
\begin{equation}\label{ns:diff}
 \begin{aligned}
 \nu(x-y)&\ge a+\lambda,&
 \nu([\Gamma,x-y])&\ge a+\lambda-g,\\
 \nu(Z_2-Z_1)&\ge\lambda,&
 \nu([\Gamma,Z_2-Z_1])&\ge\lambda-g .
 \end{aligned}
\end{equation}
The first row holds on the direct sums also. Indeed the
two coefficients differ by degree $\ge-s_1-O_q(\rho)$ on
each presentation. Telescope each slot, obtaining additional
gain $B-s_1$ on low monomials and $g-s_1$ on $f$. For the
maps evaluate these same basis vectors on the two lists.
The commutators follow from $[C_1,x-y]=[C_1-C_2,x]$ and
subtraction in the two intertwining identities for $Z_i$.

In \eqref{ns:divide} the product of the right sides equals
the expression on the product basis. To prove this, project
$Z_1,Z_2,y,x$ by the flags of Lemma~\ref{intp:frame}, before
conjugating separately. Linearity and \eqref{ns:diff}
give the same mixed difference bounds with additional
gain $\lambda$ on the differences. The identity for
inverse differences preserves these estimates. Start the
successive divisions of Lemma~\ref{ssep:projection} on
\[
                 S(v)=(1+vx)(1+vy)^{-1}
\]
and on its version after the two conjugations. Each term
of the increment contains a difference. The coefficient
of degree $l\ge1$ in the $j$-th successive remainder minus
one therefore has degree at least
\[
                      l(a-c\rho)+\lambda+B_j-g
\]
for a fixed $c$, by vanishing when any flag from $j$ to the
last is zero. These estimates give strict membership and
permit the logarithm through degree two since
$2(a+\lambda+B_j-g)>B_j$ and $3a+\lambda>g$ with surplus.
At each first zero the two determinants agree as series by
the separate field-linear conjugations of numerator and
denominator. Their weighted logarithmic traces also agree.
At ones replace the two logarithm degrees of $S$ in trace
against $\Gamma$ by $L_2(x)-L_2(y)$. The half bracket
vanishes by the same projection estimate as in
\eqref{ns:divide}, using \eqref{ns:diff}. Adding the
explicit relative trace leaves
$\tr(C_2 L_2(x)-C_1 L_2(y))$, invariant
under the separate conjugations. This proves the product
formula. Consequently the product discrepancy on
$1+\mathcal F_a$ has bounded-degree digits by the known
actual characters, using \S\ref{ns:read} over $F$ and the
fixed filtration over $K$. Only the quotient in
\eqref{ns:divide} was evaluated on $\theta_\Gamma$ at
these lower grades.

In the algebra modulo $L$ take the filtration at
$h=g+2\rho$ and let $\ell$ extract the last ordinary
coefficient. Its terminal monomial has weight
$w_*=-qA-(q-1)h$. The graded algebra is the low graded
field with $f^q=0$, since every reduction of that power
strictly gains at $h$. Thus
$(E,x)\mapsto\ell(Ex\bmod L)$ pairs grades $w_*-I$ and
$I$ perfectly, by pairing blocks $j,q-1-j$ with the low
terminal pairing. This includes coincident grades. As
$2a>\theta_0$, the discrepancy is additive in the increment
on the range in question. Descend from $\theta_0$ through
$a$, evaluating the residual character on fixed basis lifts
at each grade. Use the fixed inverse of the graded pairing
with the residue trace, subtract the resulting character
and continue. This gives a polynomial $E$ of degree below
$\deg L$, with bounded-degree digits, satisfying
\begin{equation}\label{ns:solve}
 E\in\mathcal F_{w_*-\theta_0},\qquad
     \prod_i\delta_i(1+x_i)=\psi(\ell(Ex\bmod L))
                       \quad(x\in\mathcal F_a).
\end{equation}
The number of grades is fixed before residue enlargement.

Replace $L$ by $\widetilde L=L-E$. Its relative change
at $h$ has gain $\ge h-\theta_0$, hence at $g$ has gain
$>g/2$ for small spread, strictly greater than $\lambda$
even at equality $\lambda=g/2$. The factor correction of
\S\ref{intp:spec} gives $\widetilde L_i=L_i-e_i$, with
actual last column changes $D_i$ of orders
$\kappa_i\le\theta_0+O_q(\rho)<t_i/2$. The sign in $L-E$
adds the column of $E$ in the companion. The same entry
and its original action on the new multipliers are retained.
The prescriptions survive above any fixed intermediate
threshold between $\theta_0$ and $g/2$. The leading difference
is unchanged. Moreover
\[
 \ell\left(x\sum_i e_i\prod_{j\ne i}L_j\bmod L\right)
                   =\sum_i\tr(D_i x_i),
\]
by reducing $e_i x$ modulo $L_i$ before multiplying by
the complementary monic. The error in replacing the sum
inside $\ell$ by $E$ has relative gain
$\ge 2(g-\theta_0)-O_q(\rho)>h$ since it uses two edits.
It is invisible in \eqref{ns:solve}. At zero one can make
this calculation directly for the single primitive field,
using $h>g$ arbitrarily near $g$.

Finally for a new second-field multiplier $x'$ of grade
$I\ge u_i/2$ and matched old multiplier $x$ put
$1+y=(1+x')(1+x)^{-1}$. Then
$\nu(y)\ge I+t_i-\kappa_i$ and
$\nu([\Gamma,y])\ge I-\kappa_i$ by the last column estimate.
The quotient is in the deep strict part by the earlier
bounds $I+B_j-\kappa_i>B_j/2$. The old actual scalar
changes on this quotient by the old strict value. Dividing
by the first strict value leaves the linear correction
against $C_2-C_1$. Thus the ratio of the new and old
discrepancies is
\[
 \psi\tr\left(
 (C_2-C_1)(y-L_2(x')+L_2(x))-D_iL_2(x')\right)
                    =\psi\tr(-D_i x).
\]
Indeed the bracket has degree $\ge2I+t_i-\kappa_i>u_i$,
and the two other discarded bounds are $2I-\kappa_i>0$
and $I+t_i-2\kappa_i>0$. The tuple with $x$ in this component
and zero elsewhere belongs to $\mathcal F_a$ by the inverse
basis bound, as $a<s_1/2$ with a fixed gap. Consequently
\eqref{ns:solve} kills the individual discrepancy, including
at equality $I=u_i/2$.

This proves the required divided rule over the first
coefficient. Above the old half the linear corrections
subtract. Use \eqref{ns:match} in both directions for
the equality of the groups above the new half, and use
field lifts on its radical. At the old half the common
initial is unchanged. The repeated determinant and shear
actions give the same assertions on the sums. Therefore
\eqref{pair:central} applies with the corrected monics and
the actual scalar on each new shift. The paired Swan is
\begin{equation}\label{ns:sw}
              r'(-w+u)=(r')^2(A+t)-r'(t-u).
\end{equation}
The argument for one fixed primitive pair uses the same
proof without any parameter dependence.
\end{proof}

\subsection{The leading power on both sides}

\begin{lemma}[The leading power]
For $g/2\le s_1<g$, the difference of the primitive
monics has relative gain $\lambda$ on each side.
The same exponent $b$ determines the gains of the individual
generic factors by \eqref{ns:individual}.
\end{lemma}
\begin{proof}
Take the actual lower primitive monics $P_0,Q_0$ in the
previous calibrations. Their relative difference gain at
$g$ equals $\lambda$ when $g/2\le s_1<g$. Indeed gain zero
gives the distinct-initial case, with $s_1=g$. Gain strictly
greater than $g/2$ allows the second monic to be changed
to the first, with scalar quotient of relative order
$<g/2$ by the common divided prescription. This contradicts
the lower comparison and Theorem~\ref{proj:main}. In the
remaining range apply the single-pair calculation of
\S\ref{ns:edit} with the observed gain in place of
$\lambda$. Equation \eqref{ns:sw} and the lower comparison
give the assertion. The leading term at $g$ is a single
low monomial times $G^b$, $0\le b<q$, by the split basis
and the denominator of $g$. Here $b$ is an integer exponent,
distinct from the trace scale of \eqref{ns:d}.

Take $Q_z=Q_0+P_z-P_0$, so the difference is fixed.
The generic orders on both lists are $v_i$. Dividing by
the other factors at the $i$-th root as in \S\ref{ns:two}
gives relative gain
\begin{equation}\label{ns:individual}
     \lambda_i=\lambda+b(g-v_i)+\sum_{j<i}(v_i-v_j)>0 .
\end{equation}
Indeed changing radius from $g$ to $v_i$ changes the weight
of the leading term by $b(g-v_i)$ and the complementary
factors have the exact weights used there. The lower
calculation of \S\ref{ns:edit} now gives the actual paired
orders $u_i=v_i-\lambda_i=s_1+O_q(\rho)$. Use the original
calibrated monics in what follows. The edits just made
proved the orders of the entries.

Choose
\[
             g/2<H_c<\min(C/2,B_U/2,B_T/2,2g/3)
\]
sufficiently near half, with the recovery precisions
$\beta_1,\beta_0,\beta$ all above $H_c$ and prescriptions
available below $g-H_c$. Use two tests on each side of
$g$ at distances $d_-,d_+$ and at strictly smaller
distances. Choose their ranges before the spread, imposing
the extra denominator of \eqref{intp:denom} for separation
of the powers, and
\[
 L_-=\lambda+b d_-<H_c,\qquad
 L_+=\lambda+(q-b)d_+<H_c,\qquad
            2q\max(d_-,d_+)<\min(C,B_U)-g .
\]
Keep the leading term of the lower difference strictly
dominant at these radii. The gains of the two lower ratios
at these tests are $L_-,L_+$ respectively, by comparison
with the leading low term or leading power of the
denominator. The leading digits are fixed.

We check the response on a column $Z=\Ind W$ of degree $D$
at any of these orders $j$. Through label orders $<H_c$
the two balls at $Z,W$ correspond by a group isomorphism
preserving the orders and inverse changes. Indeed repeat
the proof of \eqref{ns:tate} and apply Theorem~\ref{isom:fixed} on this
single column. The two reference orders remain fixed since
$H_c<j$. In the quotient calculation the nonidentity pairs
have order $C$, and $2H_c<\min(C,B_T,B_U)$. This argument
does not require \eqref{ns:column} against a test of a
different nearby order at the larger precision.

For each conjugate column use the first inner factor of
the $i$-th pair as reference and its mate as a single
change of order $u_i$ over it. Both are at $C$ from the
conjugate. Align the fixed exterior column for this pair.
The gain of the opposing monic ratio there is at least
\[
          \min(C,B_U)-u_i
             =\lambda+\min(C,B_U)-g-O_q(\rho)>L_\pm
\]
by \eqref{split:loss}. Thus through $L_\pm$ the changed
conjugate column gives the same response against the two
factors. It is read on its unchanged field by the half
bounds and Lemma~\ref{split:variations}. This argument is
made separately at each index and conjugate. It imposes
no inequality between $\lambda$ and $C-g$.

On the upper and matched lower pairs use opposite variations
as in Lemma~\ref{intp:odd}, now with the separation
$\max(j,v_i)$. For $j>v_i$ the same proof uses the actual
source weight $-A_R-v_i$ on its slots. In the notation of
that proof $E$ dominates $Y$ in $Y+E$, and the numerator
on the column has invertible initial given by the leading
power at $-E$. Carries on the source gain $B_R-v_i>B_R-j$,
those on the column gain $B_R-j$, and each variation gains
$j-t$ at variation order $t$. The determinant and trace
identities are therefore unchanged with $j$ for the separation.
The cubic and preceding-cut inequalities hold by the strict
margins in the choice of $H_c$, then of the distances.

Tame variations first give principal upper ratios, since
the lower ratios are principal. The opposite variations
now test the squares of the two corresponding character
values, with the same orientation, by the group isomorphism
on the column. The conjugate double ratios were shown to
be one. Since $p$ is odd, character separation through the
attained grades $L_\pm$ gives the identical gains over $F$.
The leading digits are constant as well, by comparing the
ratios for any two generic parameters. The grades are
available since the lower ratios attain them on the column
grid and the isomorphism preserves the filtration.

For the relative weight $e_i$ at $g$ of the block of $f^i$
in the upper difference $F_z-L_z$ we obtain
\[
             e_i+i d_-\ge L_-,\qquad
                  e_i+(q-i)d_+\ge L_+ .
\]
The first inequality gives $e_i>\lambda$ if $i<b$, and
the second if $i>b$, with fixed surplus. At the two
closer tests all those inequalities against the detected
weights are strict. Hence $e_b=\lambda$ and its leading
digit is the fixed one read at the test, using the split
low basis and the fixed initial of the denominator.
The bounds and the leading digit pass to zero by
Lemma~\ref{intp:digits}. This proves the leading difference
assertion over $F$. In particular \eqref{ns:individual}
holds for the upper monics as well and the hypotheses of
\S\ref{ns:edit} are verified there.
\end{proof}

\subsection{The comparison at and beyond half}

\begin{theorem}[The nonscalar case]\label{ns:equal}
In the nonscalar case above, with strict matching through
$m$, its diagonal comparison and the full lower table,
the comparison holds against every entry of degree $m$.
\end{theorem}
\begin{proof}
By Propositions~\ref{ns:strict} and \ref{ns:low} only
$g/2\le s_1<g$ remains. Indeed $s_1\le g$ by the
ultrametric, and equality is the distinct-initial case
by \eqref{pair:in} on the lower table. Apply
\S\ref{ns:edit} to the two products on each side, retaining
the first monics. By \eqref{ns:sw} at zero the upper
Swan exponent is $q^2(A_T+g)-q\lambda$, exactly that
in \eqref{ns:lambda}. Each paired presentation now uses
the actual characters.

In the cross comparison subtract $b$ copies of the
reference from each list, cancelling the fixed
reference-reference pair before taking primary quotients.
On the moving upper fields the opposing arguments become
\[
        (\widetilde L_z-F_z)/f^b\bmod F_z,\qquad
        (F_z-\widetilde L_z)/f^b\bmod\widetilde L_z .
\]
Both have fixed low initial with uniform positive error
since the edit gained strictly more than $\lambda$ and
the other powers have the two-test surplus. For $f^{-1}$
use the monic relation and invert the fixed low constant
as in the interior calculation. Use the two adjustments
of \eqref{ns:adjust} to put these arguments strictly above
half. The upper product characters are then prescribed,
also on the edited entries. At the fixed references the
monic arguments still have fixed constant initial.

On the matched lower pair first keep the same subtractions
using $G^b$. Both resulting arguments again have fixed
low initial and uniform positive error. Apply the exterior
adjustment of \S\ref{ns:two} also on this lower field,
multiplying and dividing by the two additional comparisons
with the same trace scale. In the numerator both moving
characters are now read on prescribed units by
Lemma~\ref{intp:product}. Fixed probes see edited products
with fixed initials. In the denominator use the original
unedited entries and Corollary~\ref{intp:polynomial}.
This is legitimate since the edits have kept the actual
entries. It avoids any need to extend an arbitrary shallow
character on the new product. Read likewise the restricted
upper exterior adjustments using the original lower
entries. The remaining nonidentity terms of
\eqref{ns:mackey}, including those against the subtracted
references, are exterior. For the moving cross term apply
the two-variable version of Corollary~\ref{intp:polynomial}
before passing to the diagonal.

Divide the resulting calculation by the one at a fixed
generic parameter on the same adjusting lists. The initial
low normalizations are fixed before the varying changes,
which use equal-order ratios. Thus no uncontrolled prime
power occurs at the fixed parameter. The traces on both
products and all scale terms have bounded-degree normalized
digits, as in \eqref{ns:cross}. At generic parameters the
upper comparisons use only ranks through $D$, and all
lower comparisons have ranks at most $m/p$. The normalized
primary equality therefore holds at zero. Every extra
comparison there is strict or an already known fixed term.
Removing them gives the primary comparison of the single
pair without a repetition exponent.

Finally consider the unadjusted oriented resultants.
The norm of the leading low digit is unchanged in passing
from the $q$ generic factors to the primitive origin by
the common graded low basis. The power $b$ gives the
corresponding power of the reference resultant, fixed in
initial by the constant block. The lower matched resultant
has the identical constancy on its side, and every
nonidentity term uses strict separation at $C$. Signs
and trace scale are unchanged by the aggregate ranks.
The generic tame comparison thus gives equality of the
representatives at zero by inclusion. Apply
Theorem~\ref{ret:primary} with the matched centers and
return by \eqref{ret:actual}. Throughout this proof the
comparison at the new rank was used only on strict tests
and on the diagonal.
\end{proof}

\section{The construction with a nonlinear preceding test}
\label{ds:sec}

Assume the mixed characteristic induction hypothesis through
$m/p$ of \S\ref{rk:sec}, including all the fields used in
the construction. Suppose $X,T,W$ are as in
Lemma~\ref{rk:scalar} with
\[
     d_X=m=qD,\qquad d_T=D>1,\qquad d_W=e,\qquad Q=D/e .
\]
Thus $T$ is a primitive test for $X$ and $W$ one for $T$.
Use $g=a_T(X)$, $B=B_T$ and $s=s(X,T)$. The common
restriction above $s$ is scalar. We are concerned with
$e>1$, but state the first construction also for $e=1$.
All orders are in the units of the respective reference
fields. We retain original units under extension except
in integral congruences.

\begin{definition}[Data for the cyclic step]
On a tame preparation of degree prime to $p$ take a cyclic
inducing step of degree $p$. In the notation of
\S\ref{ram:cyclic} write
\[
 X=IC,\qquad V=RT,\qquad G=P_{\widehat V},\quad f=P_{\widehat T},
 \qquad A=B_V,\qquad c=a_T(T\epsilon).
\]
A hat denotes a split partner, $P$ its prescribed monic.
Translation by $\mu$ on $K$ is allowed in these definitions.
Take the two references with no changes after the last proper
step as in \S\ref{proj:sec}. We assume
\begin{equation}\label{ds:data}
 \begin{gathered}
  0<c<g<\ell\le B,\qquad A=p\ell-(p-1)c,\qquad
  a_V(C)=v=pg-(p-1)c<A,\\
  d_C=nD,\qquad n=q/p,\qquad
  p\nmid c,\qquad p\nmid qg .
 \end{gathered}
\end{equation}
Here $V,C$ are totally wild. For $n>1$ one has
$p\nmid nv$ as well. Put $\rho(t)=\max(t,pt-(p-1)c)$.
\end{definition}

\subsection{Nearby tests}

\begin{lemma}[Restriction near the reference]
Below $\ell$ restriction takes order $j$ to order at most
$\rho(j)$ on each constituent, with equality for $j>c$.
A degree-$D$ test remains totally wild. Near $g$ its
twist distance is $c$.
\end{lemma}
\begin{proof}
Every constituent of $RY$ for $a_T(Y)<\ell$ has order
at most $\rho(a_T(Y))$ at $V$, with equality if
$a_T(Y)>c$, by \eqref{ram:sum}. This holds over the
unramified orbit field if necessary. Such orders are below
$A$, hence all component ranks are divisible by $D$, by
the primitive test for $V$ and Lemma~\ref{ram:metric}.
In particular a test of degree $D$ remains totally wild.
The same conclusion on degree divisibility holds before
restriction for $a_T(Y)<B$. At a degree-$D$ test
$Z$ of order $j$ near $g$, both adjoints satisfy
$A_Z=A_T$, $A_{RZ}=A_V$. Indeed the two split presentations
make changes of degree ratio one after the references,
which leave the last coefficient weights unchanged.
By the adjoint identity in Lemma~\ref{ram:blocks} the
twist distance of $Z$ is $c$. Consequently a variation
of mutual order $t$ between two such tests gives mutual
order at most $\rho(t)$ on restriction.
\end{proof}

\begin{lemma}[Induction near the reference]
A lower test $U$ of degree $D$ and order $w$ near $v$ with
$p\nmid w-c$ induces purely in degree $pD$ at order
\begin{equation}\label{ds:ind}
                     u=(w+(p-1)c)/p .
\end{equation}
\end{lemma}
\begin{proof}
Otherwise all the degree-$D$ constituents on the
unramified preparation have the same order $u>c$ by
\eqref{ram:mean}, impossible by integrality. Also
$p\nmid S_F(IU,T)$, and $u<B$. Thus if $q>p$ this induction
has an actual partner in the lower table, with one proper
change of multiplicity $p$ at $u$ over $\widehat T$. Here
and below a single change includes any further edits of
unchanged degree, by the argument of \S\ref{proj:sec}.
On the lower side every degree-$D$ test of order $w$ admits
a single edit over $\widehat V$. These presentations use
Proposition~\ref{split:list} with the respective fixed
prefix. We use the prescription \eqref{intp:quadratic},
dividing at the closed half and allowing the preparation
of actual characters described before Lemma~\ref{intp:odd}.
The last proper cut of a degree-$D$ test here is unchanged.
Thus for variations strictly below half that cut, the full
group of field characters in the specified range acts at
a fixed coefficient, by Theorem~\ref{proj:main} and
Lemma~\ref{split:variations}.
\end{proof}

\subsection{Inductions in the known degrees}

Suppose $q>p$. We give the construction on this same step.
In particular the argument applies to either preceding
degree of $V$ with the actual cut in \eqref{ds:data}.
The two changes in order $t\mapsto pt-(p-1)c$ and
\eqref{ds:ind} will allow the detection in
\S\ref{intp:spec}. We give the details of the second list,
since multiplying all the conjugate comparisons on the
lower side would lose a factor $p$ in the exponent.

\begin{lemma}[A centered candidate]
For $q>p$ the deformations of the inducing representation
give a monic at the primitive origin whose prescribed scalar
extends with center $\det X$.
\end{lemma}
\begin{proof}
Choose
\begin{equation}\label{ds:halves}
  g/2<\beta_1<\beta_0<\beta<B/2,\qquad
       \rho(\beta)<v/2<p(g-\beta),\qquad \theta=g-\beta_1 .
\end{equation}
They exist close to $g/2$ since $v>g$ and $c>0$.
Impose also \eqref{intp:theta} for $g-\beta$ and, on
the lower side, choose the corresponding strict margins
arbitrarily close to $v/2$. In particular take a threshold
$a<v/2$ for \eqref{intp:quadratic} on the actual lower
source and in the extension of product characters following
Lemma~\ref{intp:product}. It can be chosen slightly smaller
than all the other thresholds used below at $v$.

Write $P_0$ for the calibrated monic of $\widehat C$,
a primitive change of multiplicity $n$ over $G$ at $v$.
On an arbitrarily fine dyadic tame extension, choose distinct
\[
     v_1<\cdots<v_n,\qquad |v_i-v|<\delta,\qquad
     \sum_i v_i=nv,\qquad v_i\not\equiv0,c\pmod p .
\]
For the last condition use the current grid. Choose the
orders first as distinct real numbers of the given mean,
then round, using the last two residues to meet the sum.
Indeed any two subsets of $\mathbb F_p$ of size $>p/2$
have full sumset. We may exclude $nv,nv+c$ as well on
the first order. All subsequent strict inequalities are
arranged before taking the final spread $\delta$, on
each fixed finite list of tests. Take low monomials $H_i$
of weights $-\sum_{l>i}(A_V+v_l)$ and put
\begin{equation}\label{ds:polygon}
         P_z=P_0+J_z,\qquad J_z=\sum_{0<i<n}[z_i]H_iG^i .
\end{equation}
Here $z_i$ range independently on unramified extensions of
large degree prime to $p$. The scalars in $H_i$ may use a
compatible root of a ground prime. As for \eqref{ns:polygon},
at parameters with every coordinate nonzero the polygon
has consecutive sides of width one. At order $v_i$ its
two initial powers are $i-1,i$, so the nonzero solution
for the symbol of $G$ is simple. The low carries in each
correction cost the additional $A-v_i>0$. Lifting successive
digits therefore gives a product of $n$ monics of degree
$D$ with orders $v_i$. The construction after
Lemma~\ref{intp:product} equips them with actual characters
having the required bounded-degree product values, prescribing
$\widehat C$ at zero. Denote the list of arithmetic inverses
by $C_z$, and its inductions by $X_z$. The partners of all
the generic inductions are known since $pD\le m/p$.
Their product monic $F_z$ has $n$ factors of relative
degree $p$ at distinct orders $u_i$ given by
\eqref{ds:ind}, with $\sum_i p u_i=qg$.

We apply the recovery of \S\ref{intp:spec} at the upper
reference. Use a detecting order $j<g$ as in
\eqref{intp:denom} just below the cluster, with
\[
               j>\max(c,\beta),\qquad
               j'=pj-(p-1)c>2\rho(\beta).
\]
For a test $Z$ at $j$ the restrictions of the two opposite
field variations of order $t<\beta$ are changes on the
fixed presentation of $RZ$ of orders at most
$\rho(t)<j'/2$ by the order calculation above. On that
side their ordinary responses divided by those for a fixed
generic list $C_{z^o}$ are evaluations on
$P_z/P_{z^o}$ at the fixed test coefficient, by
\eqref{pair:central}. Both changes are below the separating
halves. The two variations can be taken separately, without
assuming they are inverse changes after restriction.
The ratio is principal with bounded-degree digits since
only the positive powers of $G$ vary and the test is
strictly interior. The trace scale cancels by equality
of the total ranks. For tame variations the response
quotient is one, so the evaluated upper ratio is principal
too. Thus Lemma~\ref{intp:odd} and the recovery following
Corollary~\ref{intp:polynomial} apply. The result is
independent of the lower scalar extensions even if a
single factor is varied, since none of them entered
these response quotients.

At joint zero of two sufficiently small deformations the
lower ratio is one. Conjugation under the preparation acts
by Frobenius and fixed residue multipliers on the parameters,
fixing zero. Use the joint comparison and descent of
\S\ref{intp:spec}, with $q\delta$ less than the positive
spacing of the original grid at $g$. The resulting class
of upper monics through gains $<\beta_0$ has the primitive
binomial initial since $p\nmid qg$. Choose an exact
representative $F_0$ there. We can take bounded-degree
product representatives with this value at zero, keeping
all actual generic factors by the last-column correction
there. Their prescription holds above $\theta-\kappa$
for some $\kappa>0$. These assertions persist for scalar
variations on individual lower factors since the recovered
class did not change.

For a ground unit of degree $>\theta$ the lower degree
is $>p\theta>v/2$. Both determinant prescriptions are
therefore available with surplus. At generic parameters
they agree after restoring the line $\mu$ by determinant
induction, including its trivial odd sign. By
Lemmas~\ref{intp:product} and \ref{intp:digits} they
agree at zero, descending by the prime-to-$p$ preparation
degree. Hence the upper prescription above $\theta$
extends with center $\det X$ by character extension on
the field of $F_0$, giving an actual candidate
$\widehat X_0$.
\end{proof}

\subsection{A character correction and its remaining value}

\begin{lemma}[Interior tests and exterior probes]
After a single change of scalar the discrepancies at
all interior tests and degree-$D$ probes just above $g$
are powers $r_0^{d(Z)}$ of the same scalar.
\end{lemma}
\begin{proof}
Use all interior tests $Z$ of order $j<g$ and degree
$b_ZD\le m/p$ and all degree-$D$ probes slightly above
$g$ below $\ell$, with their variations, on arbitrary tame
fields. Use $d(Z)$ and the normed arguments of
Corollary~\ref{intp:last}. We verify \eqref{intp:kernel}.
An interior test has total restricted degree $b_ZD$
and every component over $V$ has order $<v$ and degree
divisible by $D$. For an exterior probe the restriction is
one column of order $j'>v$. In the first case the leading
test argument on the upper product is $f^{b_Z}$ and on
the lower product it is $G^{b_Z}$, including all components.
In the second case both leading arguments are low.
In the reverse direction the evaluated source products
on each fixed test have fixed initial, by the constant
low block for interior tests and the leading power for
exterior tests. In particular the oriented resultant
initials and spectral exponents are constant through zero
on both sides, including the trace scale. The generic
tame variations identify the representatives, also at zero
by inclusion as in \eqref{ret:actual}. The centers then
leave a primary factor by Theorem~\ref{ret:primary}.

For a finite signed relation in \eqref{intp:kernel}, clear
the ground factor by the determinant and apply
\eqref{intp:correct} using exterior probes. The initial
upper product after the net $f$ exponent cancels is a low
homogeneous element. Evaluation at zero identifies this
low element with the specified ground initial, since low
initials inject into the primitive graded field. The
correction therefore applies before evaluation and its
digits vanish at zero. On the lower product the net $G$
exponent also cancels. Divide each interior monic by
its leading power first. For exterior monics divide by
their leading low term. These give positive errors for
the fixed filtration at $v+2\delta$ after decreasing
the spread below the finite separation gaps. The added
ratios have equal orders before and after restriction.
Their shifts are thus covered by the extension of
Lemma~\ref{intp:product}, including residues and the
fixed powers of a low prime. For clarity, removal of a
fixed low term of negative degree here uses its inverse
in the low field and correction of the positive carry.
Inversion of $G$ at an interior argument uses the fixed
low constant block, as in \S\ref{intp:spec}. The fixed
tests see only principal ratios. Trace terms add on the
product matrices and the scale factors are determinant
values at fixed ground shifts. All required exponent
digits thus have bounded degree. The generic comparison
is precisely \eqref{ram:adj} with the known factors of
ranks at most $m/p$ on both sides.

For a test field with a residue degree divisible by $p$
use the full tensor product with the common preparation,
taking norms and traces over all its factors. On a
transitive unramified orbit take the induction of a member
as in Proposition~\ref{ram:order}. The monic arguments
on the source are normed before evaluation. The product
of the discrepancies at zero is the original one to the
power of the preparation degree by \eqref{ret:actual},
since the component degrees over the test field sum
to this number. Thus only the prime-to-$p$ degree of
the preparation is removed. Lemma~\ref{intp:digits}
and the specialization argument for \eqref{intp:kernel}
give the required relation. Corollary~\ref{intp:last}
now supplies a correction with remaining discrepancies
$r_0^{d(Z)}$. As in \eqref{intp:remaining}, we must still
prove $r_0^q=1$.
\end{proof}

\subsection{A second list and the conjugate monics}

\begin{lemma}[A second deformation]
One can choose a second list specializing to a repeated
interior test so that the upper products have fixed leading
difference \eqref{ds:low}. Each conjugate product on the lower
side has bounded-degree digits, including at the origin.
\end{lemma}
\begin{proof}
Take an interior single change $C_*$ of degree $D$ on
the lower side, with monic $P_*$ of order $v_*=v-\eta$
in the allowed congruences. Its induction $Y_*=IC_*$
has known monic $F_*$ at $u_*=g-\eta/p$. All these
choices use a tame preparation of degree prime to $p$.
Use the same parameters as in \eqref{ds:polygon} and put
\[
                       Q_z=P_*^n+J_z .
\]
First fix the half margins, then take $n\eta$ as small
as needed and finally $\delta$ small compared with $\eta$.
Use $\varrho$ for a common bound on the spreads including
$n\eta$. The low block of $P_*^n$ has relative gain
$n\eta$ at $v$. All intermediate blocks have positive
gain bounded below independently of small $\eta$, since
the internal binomial coefficients are multiples of $p$
and the low carries gain at least $A-v$. The new orders
are $v_1-n\eta,v_2,\ldots,v_n$. The first is admissible
by the two further exclusions in choosing $v_1$, since
$n\eta=nv-nv_*$. Write $E_z$ for the second lower list,
$Y_z=IE_z$ for its inductions and $L_z$ for the product
of their upper monics. The same recovery, now with
the mean orders $v_*,u_*$, permits exact value $F_*^n$
at zero by comparing there with the known repetition.
At a repeated origin we use the triangular calculation
in Lemma~\ref{intp:product}.

The difference $P_z-Q_z$ agrees with a fixed low term of
weight $-n(A_V+v)$ up to a uniform positive relative gain.
There is similarly a fixed low $D_0$ with
\begin{equation}\label{ds:low}
 \nu(D_0)=-q(A_T+g),\qquad
         w_g(F_z-L_z-D_0)>-q(A_T+g)+a_0
\end{equation}
for some fixed $a_0>0$. Indeed use the argument of
\eqref{ns:fixed} at a test of order $g+d$ with the
additional denominator, taking $0<qd<\min(c,g/2)$ fixed
before the spreads. On the lower test $P_z/Q_z$ has
gain at least $npd=qd$ over one. Every upper variation
of order $<qd$ hence kills $F_z/L_z$ at this test,
since the restricted mutual order is no greater. It
follows that the positive power $f^i$ in the difference
has gain at least $id$ at $g$. Within each family use
also $g-d_1$ with $d_1>0$ small and fixed. The lower
gain is at least $pd_1-O_n(\varrho)$ since only the
positive powers of $G$ vary. A fixed positive upper
variation bound below $\min(c,pd_1/2,(g-d_1)/2)$
therefore shows that each upper constant block is fixed
through a uniform positive precision. Both estimates pass
to zero by Lemma~\ref{intp:digits}. Taking the difference
of the low blocks at zero, of relative weights $0,n\eta$,
proves \eqref{ds:low}.

For $\sigma\in\Gal(K/F)$ put
$\tau_\sigma H=(\mu H)^\sigma/\mu$. We require a product
monic $Q_z^\sigma$ for $\tau_\sigma E_z$ in the fixed
slots of $V$, separately for each $\sigma$. We verify
bounded degree of its digits, including the prescribed
value at zero. Take
\[
              v/2<b_1<b_0<b<\min(2v/3,A/2)
\]
so close to $v/2$ that the original prescription on $E_z$
holds from a threshold $a_2<v-b$ and that all the
inequalities of \eqref{intp:theta} hold. In the extension
after Lemma~\ref{intp:product} choose $T_2=a_2$.
Use a lower detector $Z$ of order $j$ just below the
entire cluster, $j>b$, with the extra denominator of
\eqref{intp:denom} for relative degree $n$. Compare
$\tau_\sigma E_z$ at the variations $Z_x$ for $\Sw x<b$.
These comparisons equal those of $E_z$ at
$\tau_{\sigma^{-1}}Z_x$ for the trace additive character.
The change of scale cancels in the double quotient by
variation and a fixed generic parameter.

Put $Y=\tau_{\sigma^{-1}}Z$. The moved tests have order
$j$ at $V$ and mutual order $\Sw x=t$ at $Y$ by
invariance of $V$ and the lower comparisons. They can
therefore be written as field variations of order $t$
on $Y$ by Theorem~\ref{proj:main}. For each variation
use the single edit of order at most $t$ in the proof
of Lemma~\ref{intp:odd}. It may be zero below all
separating halves. Otherwise represent the variation
on increments of degree at least $v_{\min}-t$ by the
last-column pairing, where $v_{\min}$ is the least
order in the second cluster including the repeated
origin. This is additive since $2(v_{\min}-t)>t$.
The same edit works at every larger separation by
restriction of the pairing. The moved monic divided by
the original one at the varying product has gain at
least $v_{\min}-t$, hence its character is prescribed.
The inverse of the original argument is read by removing
the leading $G$, as the test lies strictly below the
cluster. At the repeated value use the triangular basis
with powers of $P_*$ and low slots. In a product of
increments at most $n-1$ strictly triangular factors can
occur, and the diagonal gains are strictly positive.
This gives a common truncation in the inverse series.

At the two fixed test coefficients the quotients of
$Q_z$ by the fixed generic polynomial are principal,
with bounded-degree digits. Thus the double quotient
has bounded-degree primary digits including at zero.
Tame variations give one, since on the moved side they
still have order zero and the argument ratio is principal.
Taking the opposite variations of $Z$ now gives the
recovery of \S\ref{intp:spec} for $Q_z^\sigma$. We can
keep its full prescribed value at zero, by the actual
comparison there, and its generic factors have the
prescription above $v-b_1$. Moreover the double quotients
were unchanged by varying any input scalar by a character
of order $<\lambda$ where
\[
                       a_2<\lambda<v_{\min}-b .
\]
Indeed it kills the moved monic ratio. Hence the very
same conjugate product monics may be used in these
variations and the conjugate factors keep their output
prescriptions. We shrink $\lambda$ within the indicated
interval if necessary to remain below all the lower
separating halves used next. All these bounds have
surplus independent of sufficiently small spreads.
\end{proof}

\subsection{The two moving arguments}

\begin{lemma}[Cancellation of the remaining scalar]
Comparison against the second list gives $r_0^q=1$.
Hence the centered candidate admits the final correction.
\end{lemma}
\begin{proof}
The nonidentity conjugate of a factor of order $w$ at $V$
has mutual order $w-c$ with it. Indeed all such mutual
orders are the same by the ultrametric and cyclicity.
Write this common order as $d'$. The adjoint of its
induction is
\[
             p^2A_T+p(p-1)u
           = pA_V+(p-1)d'+pD^2(p-1)k ,
\]
by \eqref{rk:rec} and Mackey, with $k$ the break of $K/F$.
Using the adjoint of $V$ gives $d'=p(u-c)=w-c$.
It follows that corresponding monic factors before and
after conjugation agree through a fixed positive gain.
Indeed unequal initials would give order $w$. If their
positive gain $\lambda'$ were sufficiently small and
$<c$, the calculation of the closer separation after
\eqref{ns:fixed} would give order $w-\lambda'>w-c$.
The required bounds there are strict at $\lambda'=0$,
since the two prescriptions extend below $w/2$ with a
fixed margin. Therefore $P_z-Q_z^\sigma$ still has the
original fixed low term up to uniform positive relative
gain, by multiplication, costing at most $O_n(\varrho)$.
This applies also at the repeated origin.

In the upper and lower product comparisons the first
factors have distinct orders. At an equal order $t_i$
of two corresponding factors for $i>1$, of relative degree
$r=p$ above or $r=1$ below, the gain is
\[
                         r\sum_{j<i}(t_i-t_j).
\]
Here $t_i$ are the original first-list orders. Evaluate
the difference with fixed low term at a root of the
first-list factor and divide by the remaining opposing
factors, each of weight $-r(A_R+\max(t_i,t_j))$, where
$R$ denotes the corresponding reference. This gives
the formula since the second first order has only
decreased. The gain is positive and $O_q(\varrho)$.
Thus the calculation after \eqref{ns:fixed} applies to
these very monics, using $A$ or $B$ for the preceding
cut and the individual prescribed characters with their
fixed margins. At zero use ordinary strict separation.
There are no Euler factors.

Use the fixed low normalizations of \S\ref{ns:two} and
\eqref{intp:correct} on both sides. We obtain signed
exterior test lists $S_z,T_z$ on $F$ and $R_{\sigma,z}$
on $K$, each of net degree zero, such that
\begin{equation}\label{ds:normalize}
  L_z S_z\bmod F_z,\qquad F_z T_z\bmod L_z,\qquad
                     P_z R_{\sigma,z}\bmod Q_z^\sigma
\end{equation}
are one to precisions strictly above the respective
halves. In these expressions use the corresponding
monic products. Recall that a fixed low multiplier is
removed first by ratios of scalar changes at exterior
orders and then by a ratio of two low changes after
adjusting its valuation into the interval. The exponents
in this normalization are fixed. The remaining ratios
have equal orders and bounded-degree exponent digits.
Only fixed tests occur and all may be taken in the
neighborhoods above the two orders. The same bounds
hold on the triangular representatives at zero.

Compare the product of the pairs
$(X_z,Y_z),(X_z,S_z),(T_z,Y_z)$ with its split analogue.
The arithmetic side is
\begin{equation}\label{ds:cross}
 \gamma_K(C_z,R S_z)\,\gamma_K(R T_z,E_z)
 \prod_\sigma
  \frac{\gamma_K(C_z+R_{\sigma,z},\tau_\sigma E_z)}
       {\gamma_K(\tau_{\sigma^{-1}}R_{\sigma,z},E_z)} .
\end{equation}
Here the notation for a test list refers to its arithmetic
realization. Indeed the added pairs cancel separately by
conjugation, with the trace character. The remainder is
Mackey and \eqref{ram:adj}. By \eqref{ds:normalize} both
upper variable field arguments are prescribed and the
same holds for each variable conjugate in the numerator.
For the latter assertion remove its central scale first.

To make this removal explicit use
$\psi_K^0=\psi_K(b_K\,\cdot\,)$ of conductor one for the
lower calculation, with $\psi_K=\psi_F\circ\Tr_{K/F}$.
Write $P(H)$ for a lower list's monic product and $m'=m/p$.
The two remaining variable arguments, evaluated respectively
on $C_z,E_z$, are up to signs
\begin{equation}\label{ds:lowerargs}
 \begin{aligned}
  B_z&=b_K^m P(R S_z)\prod_\sigma Q_z^\sigma,\\
  D_z&=(\Nr_{K/F}b_K)^{m'}P(R T_z)
                   \prod_\sigma P(\tau_{\sigma^{-1}}R_{\sigma,z})^{-1}.
 \end{aligned}
\end{equation}
Indeed the first-side character occurs inversely. For
the second use
\[
 \prod_\sigma \det(\tau_\sigma E_z)(b_K)
 =\det E_z(\Nr_{K/F}b_K)
       \left(\frac{\mu(\Nr_{K/F}b_K)}{\mu(b_K)^p}\right)^{m'} .
\]
The parenthesis is independent of $z$. The ranks in
the test ratios are zero, and change of a fixed test
determinant to a conjugate uses units, since conjugation
preserves valuations. The base signs agree under odd
induction and have trivial primary part.

At a generic parameter vary the field scalar of any
individual original lower factor by an arbitrary character
of order $<\lambda$. Keep the upper products and the
separate conjugate products fixed, as proved above.
The prescribed values on \eqref{ds:normalize} are
unchanged, and so are all fixed-test arguments. The only
changes remaining are the variation or its inverse on
\eqref{ds:lowerargs}. Since the comparisons are known for
every such variation, both arguments have valuation zero
on each factor and are one through every grade $<\lambda$.
Here one can first vary by arbitrary unramified characters
of finite $p$-power order to get valuation zero exactly,
then by tame characters for the initial and by principal
characters for the positive grades. At the residue sign
the exponent in the variable second argument is $pm'=m$
on both sides. Thus these conclusions also hold with
the signs removed as in \eqref{ds:lowerargs}.

We justify specialization in these two arguments. In the
first, each $Q_z^\sigma$ reduced modulo $P_z$ has a fixed
low term to positive precision. All test factors are
exterior and have low initials, including each restriction
and moved test. Use a low representative of a prime of
the field of $V$ and residue lifts to remove all those
initials separately. Their weights are integral on the
chosen grid. The removed prime powers cancel exactly,
by the zero valuations just proved. The only varying
exponents are on ratios of equal orders, so the same
cancellation holds at zero. Residue evaluations are
irrelevant to the primary part. In the normalized product
the increments have a fixed positive gain in the product
filtration for small spread. The corresponding inverse
series and digit powers truncate uniformly by
Lemma~\ref{intp:product} and its triangular calculation.
The components of the product are one through grades
$<\lambda$, so in the product basis the increment has
grade at least $\lambda-O_n(\varrho)$ by that lemma.
These vanishings through a fixed slightly smaller grade
above $a_2$ pass to zero by Lemma~\ref{intp:digits}.
Consequently the original prescribed product character
computes these values also at zero.

Divide the three comparisons by those for a fixed generic
parameter with the same adjusting lists at the same
exponents. The fixed generic characters see constant
valuation in each comparison with a moving list of tests,
since the variable ratios have equal opposing orders.
Every fixed test sees principal quotients of the varying
products by the leading powers. This also holds separately
for each conjugate product. All additive terms are traces
on the product matrices or on fixed tests. Thus the
primary quotient has bounded-degree exponent digits by
Lemmas~\ref{intp:digits} and \ref{intp:product}, including
at the repeated origin. The spectral weights of the cross
comparisons are constant by the fixed low differences,
and the homogeneous factors have trivial primary parts.
At generic parameters the comparisons hold by the full
lower table, including degree $pD$ against $pD$. Hence
the primary quotient is one at zero as well.

At zero remove all exterior comparisons by the correction
already made and the known comparison for $Y_*$. This
leaves the primary discrepancy against $Y_*$ raised
to $n$. But $Y_*$ is an interior test of relative degree
$p$ over a preparation of degree $h_*$ prime to $p$.
Use a fresh spread smaller than $\eta$ in the interior
calculation, with the same monic at zero by joint recovery.
The result is $r_0^{p h_* n}=1$, hence $r_0^q=1$.
Corollary~\ref{intp:last} gives the last character change
on the single primitive entry. Neither $p$ nor $n$ was
canceled.
\end{proof}

\begin{proposition}[Relative degree greater than the residue characteristic]\label{ds:higher}
Under \eqref{ds:data}, if $q>p$, then
$\mathcal R_F(X)\ne\varnothing$.
\end{proposition}
\begin{proof}
We have obtained all interior tests and an interval of
exterior probes. An arbitrary remaining test has order
$L>g$ by primitivity. Choose $g<I<J<\min(L,\ell)$
in that exterior interval. Apply the first calculation
following Proposition~\ref{intp:reverse}. Its lower probes
have orders $w$ in $pI-(p-1)c$, in the two allowed slots
$2c,3c\bmod p$ since $A\equiv c\bmod p$. They induce
purely by \eqref{ds:ind}. The signed multiplicity required
there is $q/p$, giving signed total degree zero above for
the insertion at every earlier departure. Thus the primary
comparison holds. The tame representative and exponent
agree by strict separation, being those against the
reference with multiplicity $q$. Indeed on the split side
use \eqref{split:loss}, and on the lower side all restricted
constituents have order $pL-(p-1)c>v$ by
\eqref{ram:sum}. Compare there first with $V$ with
multiplicity $n$ and then use the $p$ twists of $T$ by
\eqref{ram:adj}, all with identical initial by $L>c$.
For the initial on the lower side one may use
\eqref{split:loss} on each constituent and the completed
table through $m/p$, including on the orbit field. Apply
Theorem~\ref{ret:primary} and return from the preparation
by Corollary~\ref{ssep:prepared}.
\end{proof}

\section{Continuation for a test of degree \texorpdfstring{$m/p$}{m/p}}
\label{ds:cont}

Suppose henceforth $q=p$. Then on the lower side $C$
is of degree $D$. We give first the arguments involving
an interval of already established strict comparisons.
We specify at the end how the interval is started. In
particular no induction on a dense set of orders will
be used.

\begin{definition}[Available orders]
We call an order $u$ with $g\le u<\ell$ \emph{available}
if for every degree-$D$ single change $P$ of
order $v_u=pu-(p-1)c$ at $V$ with $p\nmid pu$ in the
current grid, $IP$ has a centered split partner with
all the smaller comparisons on the testing fields.
Include all the changes after tame preparations, with
arbitrary allowed characters. In fact we may work with
the separable and unramified extensions in the proof
of Lemma~\ref{intp:digits} and all the tame testing
fields over each one.
\end{definition}

\begin{lemma}[Uniqueness at an available order]
The comparison of $IP$ with $T$ is scalar primitive.
At an available order the partner of $IP$ is unique and
commutes with tame lifting.
\end{lemma}
\begin{proof}
The normalized Swan for $P,V$
is $s'_u=s'+(v_u-v)/D^2$, where $s'=ps-(p-1)k$
for the step of break $k$. Since $V$ is scalar from
$s'$ on, the tensor has a single break there or
above it. To see this at equality as well, below that
bound for the Swan the tensor would agree above
$s'$, and at equality it has the sole break $s'$.
Indeed if the scalar of $V$ on this group occurs at all on
$P$ it occurs throughout. The full denominator and
induction now give the assertion. In particular the
upper split partner has its primitive presentation at
$u$ with reference $\widehat T$. Only the comparison
with this reference and its lower tests is needed to
give this presentation, by \S\ref{rk:sec} and
Proposition~\ref{split:list}. The prescribed presentations
and their transports on the further preparations can
be used for its strict comparisons.

For each available induction its partner is unique, also
on each of these fields. Indeed the table in degree $D$
supplies every split test in Theorem~\ref{ssep:main} on
every further tame extension, and the test at $T$ is
primitive. A tame lift still has this property since the
ramification index is prime to $p$. The transported or
lifted partner satisfies the required comparisons by
transitivity on the testing fields, hence it is the partner
there. This uses neither surjectivity in degree $pD$ nor a
comparison of two arithmetic entries of that degree.
\end{proof}

We sometimes write $v$ for $v_u$ in calculations at $u$,
using $v_g$ at the original order. Let
\[
       \mathcal L_u(t)=\max\{t,pt-p(p-1)(u-c)\}.
\]
Measure upper monic weights in $D$-units. We work on
an open interval satisfying
\begin{equation}\label{ds:det}
 \begin{gathered}
 u/2<\beta_1<\beta<\min(2u/3,B/2),\qquad
 v/2<t_0<\min(2v/3,A/2),\\
                     \rho(\beta)+t_0<v .
 \end{gathered}
\end{equation}

\subsection{The variations of an available induction}
Write $P$ also for its split monic and $F_P$ for the
upper monic, with coefficient fields $I,E$ respectively.
Use their integral grades, so an upper monic gain $a$
has grade $pa$ in $E$, and the two grades agree on
the base field.

\begin{lemma}[Compatible prescriptions]
At an available induction the divided prescriptions at
the two orders can be chosen compatibly before variation.
\end{lemma}
\begin{proof}
Make the prescriptions
\eqref{intp:quadratic} from thresholds strictly below
$v-t_0,u-\beta$ respectively. At the lower order use
the one-column rule. In particular a field variation
of order below $A/2$ at $P$ can be made with this
fixed coefficient as a variation at its preceding
proper cut. At the later separation, the proof of
Lemma~\ref{intp:odd} gives an edit when necessary.
The prescriptions at both orders are compatible by
\eqref{ns:divide}, since for the edit of order $a$ at a
single column the projection on the earlier field
leaves an error of grade at least $I_0+B-a$ on an
increment of grade $I_0$. Use $A$ in place of $B$
below. In particular a correction over a nearer
single column at a strictly smaller order adds to
the old one at the original half. On the square
at equality, the strictly smaller change is invisible.
The common prescriptions are made before the
variations. In uses of \eqref{ds:det} take $\beta$
close enough to half for \eqref{intp:theta}. For the
lower variation up to $t_0$ the corresponding inequalities
are exactly $3(v-t_0)>v$ and $A>2t_0$.
\end{proof}

\begin{lemma}[Variation of the inducing character]
A variation $P_x$ by $x$, $\Sw x=t<t_0$, induces a
variation of the field character on the same $E$ by
$\lambda_x$, with
\begin{equation}\label{ds:bound}
 \lambda_x|_{F^\times}=x|_{F^\times},\qquad
 \Sw\lambda_x\le\mathcal L_u(t),\qquad
                \Sw\lambda_x\le p(u-\beta_1)<pu/2 .
\end{equation}
\end{lemma}
\begin{proof}
To prove the last bound take an exterior column at
$j>u$ arbitrarily near $u$ with extra denominator
$>p$. For opposite variations of order below $\beta$
its restriction changes on a fixed field with order
$\le\rho(\beta)<v/2$. This ordinary response is
unchanged on replacing $P$ by $P_x$. Indeed if an
edit of order $t$ is needed for $P_x$ the monic ratio
on the restricted column has gain at least
$pj-(p-1)c-t>\rho(\beta)$. The opposite response above
therefore gives equality of the upper monics through
gain $<\beta$ at the detector, including the initial
by tame variation. In the recovery following
Corollary~\ref{intp:polynomial} one may take such an
exterior column, since the shifts at the two evaluations
are then led by the change of the column and by the
top power respectively. The proof of
Lemma~\ref{intp:odd} uses $j$ for the larger order,
the carry gain $B-j$ and the insertion gain $j-t'$
for a variation of order $t'$. All inequalities persist.
The loss in reading the $p$ slots at $u$ is at most
$p(j-u)$. Hence one may take the same monic, with
prescription above $u-\beta_1$, proving the last
bound. The first assertion follows by determinant
induction.

For an integral grade $s>\mathcal L_u(t)$ still to be
tested, use \eqref{intp:correct} at $u$ with gap
$\varepsilon$ so small that
\[
     r=u-s/p+p\varepsilon<u,\qquad \rho(r)<v-t .
\]
Indeed $\rho(u-s/p)<v-t$ is precisely the first
inequality on $s$. Each ratio uses a pair of exterior
monics at $j=u+\varepsilon$ differing by a change of
order at most $r$. Choose the second test over the
first at that order, preserving the monic at $j$ by
the one-sided calculation just given. The two restrictions
have mutual order $r'\le\rho(r)$. If $t<(pj-(p-1)c)/2$,
use the ordinary variation at $P$, taking the second
restricted column over the first at $r'$. The ratio
at $P$ has gain at least $pj-(p-1)c-r'>t$.
Otherwise $r'<(pj-(p-1)c)/2$, and the ordinary
variation of the restricted column is unchanged on
editing $P$. Thus $\lambda_x$ kills every such ratio.
The initial generators in \eqref{intp:correct} give
all of grade $s$ after norm to the original grid.
Descending on $s$ proves \eqref{ds:bound}.

For upper test monics $f+L,f+H$ choose $H$ at
$j>u$ near $u$ and $L$ low of weight $\ge-A_T-j$,
including zero. Write $G+L',G+H'$ for their normalized
restrictions in the corresponding prescriptions and use
$C_E,C_I$ for the two source coefficients. Put
\[
    A_L=\frac{(f+L)(C_E)}{(f+H)(C_E)},\qquad
    B_L=\frac{(G+L')(C_I)}{(G+H')(C_I)} .
\]
Both have integral grade $p(j-\max(u,j_L))$, where
$j_L$ is the upper order. In particular the shifts
are nonzero, by the congruence on $pu$. Put
\[
     \Lambda_x=\lambda_x/(\lambda_x\lambda_{x^{-1}})^{1/2}.
\]
Use the unique root trivial on the base, since that
quotient modulo a deep unit group is a $p$-group.
By ordinary variation above and opposite variation
below we have
\begin{equation}\label{ds:odd}
                         \Lambda_x(A_L)=x(B_L).
\end{equation}
Indeed the calculation gives the squares. For tame and
unramified changes the ordinary calculation gives the
identity before squaring. Divide out a tame character
with the given prime and residue values. The remaining
upper quotient has $p$-power order by its restriction
to the base and \eqref{ds:bound}. This proves the
assertion. For a column of much smaller order the
lower calculation still uses $v$, with the fixed
exterior power or constant initial as appropriate.
In the last-column proof all inverses have the bounds
of the larger separation and terms involving the
smaller change have positive additional gain.
\end{proof}

\begin{lemma}[Duality and interpolation]
The odd part of the character variation is pullback
by a multiplicative map $\Phi$ preserving valuations and
fixing the ground shifts. Its values on the column arguments
extend with bounded-degree digits across the vanishing of
the leading digit.
\end{lemma}
\begin{proof}
The right side is multiplicative in $x$. Consequently
so is $\Lambda_x$, since the defect kills the center,
the ratios generating the units by \eqref{intp:correct}
on fine grids, and $A_0$ of grade prime to $p$.
Norm transport here commutes with the unique square
root. Unramified changes have unchanged prime value
by the same argument. Thus there is a multiplicative
map
\[
      \Phi:E^\times\longrightarrow I^\times/U_I^{\ge t_0},
      \qquad \Lambda_x=x\circ\Phi,\quad \Phi(A_L)=B_L .
\]
It preserves valuations, fixes ground shifts, and on
principal units has input cutoff $H_*=\mathcal L_u(t_0)$.
For units the identity on residue is forced by the
ground shifts.

We explain a compatibility needed in interpolation.
Keep the two reference presentations on extending
constants. The lower variations lift by norm and so do
the upper ones. Indeed induction commutes with this
extension, the available partners are unique as above,
and on the fixed presentations Theorem~\ref{proj:main}
with $R=1$ identifies each variation uniquely and
commutes with lifting. The cutoffs are strict by
\eqref{ds:det} and \eqref{ds:bound}. The normalized
square roots commute with this operation as well.
Thus for a residue extension of degree $h$ prime to
$p$, the map $\Phi'$ there agrees with $\Phi$ on old
principal units. In detail, $\Phi'(a)$ for such a unit
$a$ is fixed modulo the cutoff by equivariance under
transport, so it has a representative $a'$ on the old
field by taking digits. For each old $x$ we have
\[
          x(a')^h=\Lambda_x(a)^h=x(\Phi(a))^h .
\]
Separation and invertibility of $h$ on the finite
principal quotient give the assertion. Together with
the ground shifts this permits proving identities on
units over arbitrarily large constant fields and
descending them. One starts separately over each
testing field, with no restriction on its residue
degree over the original base.

If a slightly higher order $u_+>j$ is also available,
use $T$ as denominator there. The image of
$1+L(C_{E_+})/f(C_{E_+})$ is
$1+L'(C_{I_+})/G(C_{I_+})$. The input is principal
on the whole ball, so the output has bounded-degree
digits there by Lemma~\ref{intp:digits}, also where
the leading digit of $L$ vanishes. In detail, express a
principal unit by digits on $1+[a_i]\pi^s$, for a
residue basis $a_i$ and the finitely many positive
grades below the cutoff. Successive removal of digits
and evaluation on their images use products in which
only a bounded number of positive increments survive.
The number of basis elements is immaterial. Reading
the low coefficients of $L'$ at the higher row gives
$B_L$ to absolute precision $b_0<t_0$ throughout,
provided $b_0<t_+-(v_{u_+}-v)$, with $t_+$ the cutoff
there. Choose the gaps after the strict margins. The
two readings use the same restricted monic by prescribing
slightly beyond both uses. This proves the bounded-degree
extension from the locus of units with fixed denominator,
without division by the leading digit of $L$.
\end{proof}

\subsection{Linearity on deep increments}
\label{ds:linear}

Under these hypotheses choose a positive ground scalar
grade $a_*$ as small as desired by refining the grid.

\begin{lemma}[Linearity of the variation]
The map
\begin{equation}\label{ds:linear1}
       B_1\longmapsto\Phi(1+B_1)-1
\end{equation}
is additive and ground linear on increments of grade
at least $\kappa$, through grades $<b_1$, if
\begin{equation}\label{ds:linear2}
           b_1<b_0-a_*-H_*/p .
\end{equation}
Here $\kappa>0$ is arbitrary, the exterior gaps being
chosen still smaller.
\end{lemma}
\begin{proof}
Give $f(C_E)$ grade $\omega$ in $E$, and choose low
$H_0,H_1$ of grades $\omega-h_0,\omega-h$, respectively,
where $0<h_0<h$, $ph<\kappa$, and $(p-1)h$ is smaller
than the low carry gain. Write $D_*=H_0/(f+H_0)$ and
\[
     \mathcal I=\mathfrak p_F+\{B_1\in E:\nu_E(B_1)\ge\kappa\}.
\]
For any letters $B_i\in\mathcal I$ the digits of
\begin{equation}\label{ds:letters}
       \Phi\big(1+([x]-1)D_*+\sum [t_i]B_i\big),\qquad x\ne0,
\end{equation}
have extensions of uniformly bounded degree in the
residue variables. Split the sum into $s+B'$, $s$ a
positive ground scalar, and factor out $1+s$. This
replaces $[x]$ by $x'=([x]+s)/(1+s)$ and $B'$ by
$B''=B'/(1+s)$. Take $p-1$ shifts $H_i=\lambda_iH_1$
with distinct nonzero residues for the $\lambda_i$,
$\lambda_1=1$. Set $H'_0=x'H_0$, $H'_i=H_i$ otherwise.

Solve to the input precision for low $E_i$ in
\[
    \prod_{i=0}^{p-1}(f+H'_i+E_i)
      =\prod_{i=0}^{p-1}(f+H'_i)+B''\prod_{i=0}^{p-1}(f+H_i).
\]
Give $f$ weight $\omega-h$ temporarily. This minimum
loses at most $(p-1)h$ from the true grade and respects
products since the primitive top relation has coefficients
of grades $\ge(p-i)\omega$ at exponent $i$, and the
whole error of a low product including its slot power
retains positive extra gain. Reducing each remaining
single lift times a power by induction on the exponent
gives the claim. Measured from $p(\omega-h)$ the error
has gain at least $\kappa-(p-1)h>h$. In slot units
scaled by $H_1$, the initial columns for correction are
$\prod_{j\ne i}(X+\bar\lambda_j)$ with $\lambda_0=0$.
They are independent by evaluation at the $p$ negatives.
An error of gain $r$ thus uses corrections of grades
$\ge\omega-h+r$. Subsequent errors gain by the least
of $h-h_0$, the remaining strict carry gain and the
original positive bound. This gives bounded-degree
solutions. On division by the fixed product the first
factor has the extension just proved at $h_0$, and
the others are principal ratios. This proves
\eqref{ds:letters}.

On the other hand its argument equals
\[
 [x]\left(1+([x]^{-1}-1)(1-D_*)+\sum [t_i/x]B_i\right).
\]
Each output digit is therefore also $x$ times a
bounded-degree function in $1/x,t_i/x$, taking digits
by residue lifts. In the two reduced residue polynomials
over a field of size $P=p^l$, corresponding monomials
must have the same $t_i$-exponents $a_i$, and their
other exponents satisfy
\[
                a+\sum a_i+a'\equiv1\pmod{P-1}.
\]
All exponent sums have bounded total base-$p$ digit
weight since additive coordinates use only powers of
$p$ and carrying decreases this weight. Thus no ambiguity
between exponents zero and $P-1$ remains for large $l$.
The sum can only be $1$ or $P$, because
$1+j(P-1)$ for bounded $j\ge2$ has unbounded digit
weight. In the second case the lowest occupied place
must be within bounded distance of $l$, since every
carry costs $p-1$. Divide these exponents by $P$,
using inverse Frobenius. At $x=1$ we obtain for some
fixed $p$-power $M$ an ordinary polynomial of total
degree at most $M$ in the $[t_i]$ representing
\begin{equation}\label{ds:pol}
                      \Phi(1+\sum [t_i]^M B_i)
\end{equation}
to the output precision. Indeed clear all denominators
and include a further factor $p^J$ in $M$. Lift a
residue digit by summing the monomial $p^J$-th roots
and raising the sum to $p^J$. For large fixed $J$ the
lift is exact to the required precision. These degree
bounds are uniform for all lists on a fixed grid.

Write $C_r(B)$ for the coefficient of $t^r$ on one
letter, $0<r\le M$, suppressing brackets. For a scalar
$s$ of grade $a_*$ let $l_*=\lceil H_*/a_*\rceil$.
Write $G_r(z)$ for this coefficient with $B$ replaced
by $\sum_{i<l_*}z^{iM}s^i B$. By \eqref{ds:pol} its
degree is at most $r(l_*-1)$. Multiplication of the
input by $1-z^M s$ leaves $1-z^M s+t^M B$ through
the cutoff. Thus $(1-z^M s)G_r$ has degree at most
$M-r$ by the two-letter formula. These identities
hold as polynomials by interpolation on residue lifts.
It follows that $[z^{iM}]G_r=s^i C_r(B)$, and taking
$i=\lfloor r(l_*-1)/M\rfloor+1$ gives
\[
          \nu_I(C_r(B))\ge b_0-a_*-rH_*/M.
\]
Hence exponents $0<r\le M/p$ vanish through
\eqref{ds:linear2}.

Take the least positive exponent $r$ surviving on any
letter at the desired precision, if one exists. No
smaller positive total degree occurs for any list,
by putting $t_i=u_i t$ and interpolating in the $u_i$.
In the product of $1+t^M B$ and $1+t^M B'$ the cross
letter $BB'$ thus contributes nothing at $r$. Hence
$C_r$ is additive and
$C_r([z]^M B)=[z]^r C_r(B)$. At the least nonzero
output grade the carry from replacing a sum of residue
lifts by its lift vanishes, since it is $p$ times an
integral scalar and the additive map there is killed by
$p$. Thus the power $r$ is additive on the residue
field, hence a power of $p$. Only $M$ remains.
Evaluating at one gives additivity and linearity
over residue lifts. Multiplication by $1+s$ for
a positive ground scalar gives linearity also for
$s$ by subtracting the two linear terms. This proves
\eqref{ds:linear1}.
\end{proof}

\subsection{Two directions at a split orbit}
\label{ds:directions}

\begin{lemma}[Linearity from two directions]
The linearity assertion also holds when
\[
                      b_1<t_0-c .
\]
Here $b_1>v/2$ and $b_0$ is sufficiently close to $t_0$.

\end{lemma}
\begin{proof}
We prove the needed vanishing on a generating set, retaining the total
degree assertion \eqref{ds:pol}.

Choose an arbitrarily small grade $h$ with low $H$
of grade $\nu_E(f)+h$, and $p$ distinct nonzero
residue lifts $a_i$. Take $ph$ smaller than the
carry gain and choose the $\kappa$ used for
\eqref{ds:pol} below $h$. Use the subgroup generated
additively by $\mathfrak p_F$, grades $\ge ph$ and
$L/f^j$ with $L$ low, $1\le j<p$ and grade $\ge jh$.
It is closed under multiplication by the carry bound.
It is generated additively to any precision by the
ground ideal and
\begin{equation}\label{ds:frac}
             L/(f+a_iH),\qquad \nu_E(L/f)\ge h .
\end{equation}
Indeed expand in $H/f$ and combine over integral
ground scalars to isolate each of the first $p$ terms
by Vandermonde inversion. This gives each desired
initial of grade $\ge ph$ since the $p$ powers cover
the slot cosets, and the remaining shallower terms
are obtained modulo that subgroup by division in the
low field. Take the upper test changes of order
$u-h/p$ throughout, expressing a numerator of higher
gain by the difference of two of exact gain $h$
when checking the least, additive coefficient.

Write $a=f+a_iH$ for this test monic, $G'$ for its
restriction, with reference entries $T',V'$. Keep their
actual presentations on all the following tests. Their
twist and restriction bounds are unchanged. On principal
units the odd part of the restricted variations at $T'$,
of orders $t<\beta$, is a group of characters having
orders $\le c$ or $pt-(p-1)c$ for $t>c$. For the group
assertion compare two inducing entries
$G'+\Pi_i$ at $v$ with the same initial, against the
opposite variations at $T'$. The ordinary lower response
of their ratio gives evaluation of the odd part on
$\Pi_1/\Pi_2$ at $V'$. By the upper opposite response
this is evaluation of the original character on one
fixed principal ratio, using also tame detection and
oddness. These lower ratios exhaust the principal units
by taking low representatives. For the order use the
two variations against each other. Their mutual order
is $t$ for $t>0$, and restriction gives the stated
orders by \eqref{ram:sum}. Taking the square root on
principal units preserves them.

Choose a grade $r_0$ just above $c$, below $b_0-b_1$,
outside $c\bmod p$ on the current grid. The character
group just obtained has no element of order $r_0$.
Thus its annihilator contains a unit $d_0$ of exact
gain $r_0$ over one. In fact the images on the groups at
$r_0$ and strictly above have equal cardinality, hence
the annihilator surjects onto the graded quotient.
We make this choice anew over each large constant
field. It is fixed as the residue parameter varies
there, so the degree bounds in that parameter are
uniform without any lifting condition on $d_0$.
Choose $\Pi_2/\Pi_1=d_0$ on $G'$ and take the two
families
\[
                 P_{i,z}=G'+[z]\Pi_i,\quad i=1,2 .
\]
At nonzero $z$ their upper partners have monics
$F_{i,z}$ of order $u$. Exterior recovery as in
\eqref{ds:bound} gives bounded-degree representatives
with value at zero the known product $R'$ of the
twists of $T'$. Indeed on restriction the ratio to
$G'$ has fixed leading power at this detector and
specializes to one. The monics at $z=1$ have the same
remainder modulo $a$ to the recovery precision by
the annihilator and opposite variation. On replacing
one by $[z]$ this remainder is multiplied by $[z]^p$,
by the determinant of the restricted variation. Thus
we may take
\[
       F_{i,z}=[z]^p D_*+a J_{i,z},\qquad J_{i,0}=R'/a
\]
with common low $D_*$ of weight $-p(A_T+u)$.
The remainder and tail edits use the surplus between
$\beta_1$ and the recovery precision. The congruence
after multiplication uses no residue division. At zero
$a$ is a factor of $R'$.

Take a common column $a+[z]^p L$ with restriction
monic $Q_z$ and use the fixed detector $P$ also.
We may omit a bounded number of residues for initial
cancellations. In the quotient by $F_{i,z}$ the ratio
to $a$ is $1-LJ_{i,z}/D_*$ at units. This latter
expression has positive gain in the ordinary slots
at $u$, and at zero has the same value in the same
quotient for both directions. Apply \eqref{intp:correct}
to make it one through grade $p(u-\beta_1)$ in $E$,
using the same exterior pairs, basis and rule for
successive removal in the two calculations. This
covers the input cutoff $H_*$, since $\rho(\beta)<v-t_0$
gives $H_*<p(u-\beta)$. Keeping the larger precision
will also cover the last bound in \eqref{ds:bound}
by itself. At zero this is a
formal operation on $R'$, and the correction digits
are identical. Indeed the inverse of the low element
uses the positive carry, and the exterior denominators
have a strictly dominant low term even in these slots.
Write $\mathcal V_{i,z}$ for the corresponding product
of restricted ratios on $P_{i,z}$. It is principal,
with bounded-degree digits and common value at zero.
By \eqref{ds:odd} the corrected signed ratio below is
one through grades $<b_0$. Hence at units
\begin{equation}\label{ds:twod}
 Q_z-G'=[z] C_i(z),\qquad
 C_i(z)=\operatorname{rem}_{P_{i,z}}
             \big(\Pi_i(1-\mathcal V_{i,z}^{-1})\big)
\end{equation}
to that relative precision from $-A_V-v$.
Equality of the two $C_i$ specializes by
Lemma~\ref{intp:digits}. Since
$\Pi_2/\Pi_1=d_0$ on $G'$, both vanish at zero
through $b_0-r_0$.

Evaluate on the fixed detector and substitute
$z=t^{M/p}$. By \eqref{ds:odd}, the polynomial
\[
       [t]^{-M/p}\big(\Phi(1+[t]^M L/a)-1\big)
\]
on nonzero residues has bounded-degree digits with
value zero at zero through $b_1$, by \eqref{ds:twod}
divided by $[z]$. A negative exponent $-j$ in this
Laurent polynomial reduces to $P-1-j$ of unbounded
digit weight. Thus there are no negative terms in
the first output grade. The constant also vanishes
by the value at zero. Subtract the positive terms
at that grade with fixed lifts, and repeat through
the required precision. Omitted residues cause no
change if we clear the fixed negative powers first and
apply Lemma~\ref{intp:digits}, multiplying by affine
functions to isolate any one of finitely many omissions.
This proves the vanishing of exponents $\le M/p$
on \eqref{ds:frac}. The least-coefficient argument
after \eqref{ds:pol} and additive generation now give
\eqref{ds:linear1} on the indicated subgroup.
All orders and further gaps in this argument can
be made uniform on sufficiently small neighborhoods
with the strict inequalities retained.
\end{proof}

\subsection{A comparison of the corrected product}
\label{ds:sum}
Suppose $V$ has preceding degree $N=D/p$ and write
$B_*$ for its preceding test's cut in $D$-units over
$K$.
Keep \eqref{ds:det}, with $t_0$ sufficiently close to
$v/2$. Assume
\begin{equation}\label{ds:two}
     v/2+c<b_2,\quad \rho(\beta)<I_0<v-b_2,\quad
                      3I_0>A,\quad 2I_0+B_*>2A .
\end{equation}

\begin{lemma}[Improved precision]
Under \eqref{ds:two} the map \eqref{ds:linear1} is
additive and ground linear through grades $<b_1$
for $v/2<b_1<\min(b_0,b_2-c)$.
\end{lemma}
\begin{proof}
In fact one may prove \eqref{ds:twod} through $b_2$
at the nonzero parameters before specializing its
two right sides. The final evaluation on the fixed
detector uses the old precision $b_0$ only, giving
every $b_1<\min(b_0,b_2-r_0)$ with $r_0$ close to
$c$. More precisely, choose $v/2<b_1<\min(b_0,b_2-c)$,
then $c<r_0<b_2-b_1$ outside $c\bmod p$ on the refined
grid. This replaces the earlier bound $r_0<b_0-b_1$.
We can still take $r_0<b_0$, since \eqref{ds:two}
implies $c<v/6$. The bound on the loss $r_0$ is
used only in cancellation of $d_0-1$ at zero.

Here are details, since using fixed-field variations
at or beyond $A/2$ in \eqref{ds:bound} would not
be justified. Align all the lower monics over the
preceding degree $N$ with repeated coefficient
$\Gamma$ and prescription above $I_0$ in the
$D$-units. Their primitive order over this test is
$A$ and their initial is common. In the uses below
the separations $s_j$ are $v$ or just above it.
At either half of such a separation the calculation
of \eqref{ns:divide} has
\[
     s_j/2>I_0,\qquad 3s_j/2>A,\qquad s_j+B_*>2A .
\]
In particular projection to the nearer field at
increment grade $l\ge s_j/2$ leaves an error of grade
$\ge l+A-s_j>A/2$, and projection to $\Gamma$
one of grade $\ge l+B_*-A>B_*/2$. These strict
estimates persist down to just below $v-t_0$ by taking
$t_0$ close to the half. Hence the difference of the
two prescribed actions gives also the required
nearer prescription. To read the claimed difference
orders, a gain within these margins over the common
initial gives precisely the closer separation by
\eqref{ns:divide} and the nonzero last-column symbol.
A strictly larger gain than the one corresponding to
a known separation is excluded by inserting an
intermediate edit of slightly larger gain and using
the ultrametric. These arguments apply before the
two directions are formed. In particular choose their
source monics with the prescription over $\Gamma$
from the outset. Fix also the same such representatives
of $Q_z,G'$ and of all the restricted correcting tests
in both directions. In \eqref{ds:twod} the two left
sides then agree at each admissible nonzero parameter.
Only the right sides need be specialized through $b_2$.
These involve the fixed correcting monics with the
bounded-degree correction digits, and the two
remainders at zero use $G'$ and the same corrections.
No polynomial dependence of the extra digits of $Q_z$
is required.

Use $P=P_{i,z}$ at a nonzero parameter, $C$ its
coefficient, and let $Q_j$ with multiplicities $n_j$
be the corrected signed list of total multiplicity
zero below. Set $S=\prod Q_j(C)^{n_j}$, so
$\nu(S-1)\ge b_0>I_0$. Change the last column to
$C_\lambda=C+\lambda U$ for $\lambda=\pm1$ with
$U$ of order $t<b_2$. The monic changes to
$P_\lambda=P+\lambda E_1$. Give these entries the
prescription above $I_0$ over $\Gamma$. Their inducing
order $v$ persists, and the upper coefficient can
remain fixed. Indeed the ordinary restricted variations at
the exterior detector have order $\le\rho(\beta)<v-t$,
so the proof of \eqref{ds:bound} applies to the
monic ratios there. In particular each upper scalar
changes by a character of order at most $p(u-\beta_1)$,
which kills the corrected argument by the precision
just imposed. There is no need here for the sharper
bound $\mathcal L_u(t)$ or for a fixed-field variation
on the lower source. Thus the two upper comparisons
on the corrected list agree. The additive scales for
the sources cancel by signed degree and those for
the other members upon taking the ratio.

The quotient of the lower comparisons for the two
signs is, up to orientation,
\begin{equation}\label{ds:deriv}
                  \psi_K^0\tr(2U(S-1)).
\end{equation}
We verify the calculation. Use the multiplication
matrices on the common frame, writing
$S_\lambda=\prod Q_j(C_\lambda)^{n_j}$,
$L_\lambda=S_\lambda S^{-1}$ and
$J_{j,\lambda}=(P_\lambda/P)(C_j)$ on the other
fields. Make the formal substitutions of
Lemma~\ref{intp:frame}, retaining $\lambda$ as a
variable, and use $Q_j-P_\lambda$ and its negative
before taking inverses. Their initials in the primitive
basis at $A$ are invertible also with the earlier
parameters zero. Each insertion has gain at least
$z=v-t>I_0$, since explicit differences cost
$s_j-t$ and the changed rule of multiplication costs
$A-t$. The coefficient of degree $i>0$ thus has grade
$\ge iz$ with the extra gains for the preceding
parameters of that lemma. In particular $S_\lambda$
is in the prescription range. At each corner with an
earlier parameter zero the identity of resultants for
$P_\lambda,Q_j$ divided by that for $P,Q_j$ says
$\det L_\lambda=\prod(\det J_{j,\lambda})^{n_j}$
over the indicated preceding field. This cancels
the earlier determinant characters exactly.

In the remaining trace for the source take the
difference of
$\tr((C_\lambda-\Gamma)L_2(S_\lambda-1))$
and its value at zero, where $L_2(X)=X-X^2/2$.
Terms of degree at least three vanish by $3I_0>A$
and $2I_0>t$, the latter since $t<b_2<v-I_0$ and
$v<A$. The even term drops out at the signs.
The derivative is
$\tr(U(S-1)+(C-\Gamma)\dot L)$.
Indeed the only extra bracket is
$[\dot L,S-1]/2$, whose trace against $C$ is zero.
To project $\dot L$ over $\Gamma$, differentiate
$[C_\lambda,S_\lambda]=0$. This gives
\[
 [C,\dot L]=-[U,S]S^{-1},\qquad
 \nu([\Gamma,\dot L])\ge\min(z-A,b_0-t)=z-A ,
\]
using $\nu(C-\Gamma)\ge-A$ and $b_0+A>v$.
Thus the error of linear projection has grade
$\ge z+B_*-A$ by \eqref{split:crit}, and is zero
for scalar $\Gamma$. The projected bracket has trace
zero against $\Gamma$. Since $[\Gamma,S-1]$ has grade
$\ge I_0-A$, the trace error is invisible by
\eqref{ds:two}. The weighted earlier derivatives
telescope as in Lemma~\ref{intp:odd}, leaving besides
the first term
\[
       \tr(C\dot L)
                   -\sum n_j\tr(C_j\dot J_j)
                     = D\tr(U)\sum n_j=0 .
\]
Indeed at roots $\alpha,\xi$ the contribution is
$(\alpha-\xi)\dot\alpha/(\alpha-\xi)$, and a basis
commutator has zero trace against the commuting
coefficient. This proves \eqref{ds:deriv}. Perfect
last-column pairing now gives $\nu(S-1)\ge b_2$.
Use the full normed list on further grids, or perform
the calculation there and descend the tested
congruences. This proves the asserted improvement.
\end{proof}

\subsection{A moving family}
\label{ds:family}
We give a common specialization argument, recording
the parts that also apply when the interval of
available orders is first constructed. In this
subsection suppose that $u>g$ is available with
a neighborhood, and $e_0=u-g$ is the grade of a
ground scalar $y_0$ in upper $D$-units. The interval
is to contain the exterior probes and detectors just
to the right of $u$. Suppose that one of the preceding
criteria gives $b_1>v/2$ with strict room for small
changes in order. Take a width $\sigma>e_0$ and
detectors at $u_*>u+\sigma$ and slightly higher,
all in the interval. We may take the widths and
$e_0$ as small as necessary within the strict margins.
Use
\[
     y=y_0+[z],\qquad \Pi=(P_C-G)/y_0,\qquad P_y=G+y\Pi ,
\]
where $P_C$ denotes the calibrated monic of $\widehat C$.
Thus $\Pi$ has weight $-A_V-v$ and the orders are
$v$ on units and $v_g$ at $z=0$. Choose the lower
character with given special value by the product
construction after Lemma~\ref{intp:product}. At units
the upper order is $u$.

\begin{lemma}[Restriction of the moving column]
For every degree-$D$ column of order $j<g+\sigma$,
the linear deformation $f+yL$ admits a restriction monic
linear in $y$, as in \eqref{ds:divide}.
\end{lemma}
\begin{proof}
Take each actual degree-$D$ column $Y$ of order
$j<g+\sigma$ over $T$, including $T$. Choose its
monic $f+y_0L$ and move it by $f_y=f+yL$, choosing
the character by the same one-column construction
with its given special value. The order is $j+e_0$
at units for $L\ne0$. At the larger half the smaller
special edit gives the strict value including the
divided correction, so this choice is possible.
At order zero keep the given variation on $f$.
Then we can take the restriction monic in the form
\begin{equation}\label{ds:divide}
       Q_y=G+yC_L,\qquad C_L=(P_{RY}-G)/y_0 .
\end{equation}
In fact at the detector $u_*$ use \eqref{ds:odd}
with denominator $T$ and the linearity of
\eqref{ds:linear1} on $L(C_{E_*})/f(C_{E_*})$,
whose grade is $>p(u_*-u-\sigma)$. The small
grades in the generation were chosen below this
bound. Evaluate both at $y_0$ and $y$ and read the
low slots, losing at most $v_{u_*}-v+pe_0$ in
precision from $-A_V-v$. Thus one may take a
precision $b'$ after loss with
\[
       b'>(v+p\sigma)/2,\qquad v-b'<\theta_K<v_g/2
\]
and with room for the corresponding prescriptions.
These choices include the small orders at the twist
break. Indeed $c<v/2$ under any of the three criteria
in Proposition~\ref{ds:strip}. For the first use
$t_0-\mathcal L_u(t_0)/p\le(p-1)(u-c)$, for the
second use $t_0<2v/3$, and for the last use
\eqref{ds:two}. Take $\theta_K>c+pe_0$ by reducing
$e_0$ within the margins. If $j\le c$, the actual
restricted orders at zero and at units are bounded
by $c$ and $c+pe_0$ respectively. Thus at the final
prescription above $\theta_K$ both can be put on
$G$ by Theorem~\ref{proj:main} and one may use
$C_L=0$ there. Retain the original calibrated columns
in the higher detector calculation. This requires
no equality in the order rule at the break.
In general the high correction
to \eqref{ds:divide} has order $<\theta_K$. If it is not below half the old change,
that half is below $\theta_K$. Realize the smaller
correction over the old coefficient, and keep the
original entry by the fixed-field variation of
Theorem~\ref{proj:main} since the order is $<A/2$.
The extra scalar has order $<\theta_K$, and the
one-sided calculation before \eqref{ds:bound}
gives the required prescription. We no longer impose
the higher detector precision on the edited monic.
For later motions with bounded-degree $L_y$ at a
small fixed positive gain the same proof gives
$G+yC_y$ with bounded-degree $C_y$. We apply the fixed
linear map, read and truncate the slots within the
same margins and add a constant high correction to
give the exact quotient at zero. At the special
point the gain of $C_L$ from $-A_V-v$ is positive
for $j<g$ and $p(g-j)$ for $j>g$, by the original
restriction orders. Take $C_L=0$ for $T$.
\end{proof}

\subsection{The divided coefficients}
\label{ds:divided}

\begin{lemma}[Division by the moving parameter]
The upper product admits the expansion \eqref{ds:div}
with bounded-degree digits. Its prescription at the
special point extends with center $\det X$.
\end{lemma}
\begin{proof}
Write $w=A_T+u$. The upper products $F_y$, here
single primitive monics at units, are recovered by
the exterior procedure at \eqref{ds:bound}, comparing
with the twist product of $T$. The lower ratio at
the exterior column has fixed leading power also at
zero. Thus there is an upper coefficient class at
zero independent of the deformations giving this
same $P_C$, by the joint recovery in \S\ref{intp:spec}.
This includes descent and further refinements. We
can take
\begin{equation}\label{ds:div}
 \begin{gathered}
    F_y=f^p+\sum_{i=0}^{p-1}y^{p-i}D_{i,y} f^i,\qquad D_{0,y}=D_0,\\
    \nu(D_0)=-pw,\qquad
                  \nu(D_{i,y})>-(p-i)w\quad(0<i<p),
 \end{gathered}
\end{equation}
where all low coefficients have bounded-degree digits.

Indeed use $p$ columns $f_b=f+ybL$ with distinct
lifts $b$ including zero, and $\nu(L)=-w+\nu_0$
for sufficiently small $\nu_0>0$. Write $Q_b=G+yC_b$
as above with $C_b$ of positive gain or zero. Take
the auxiliary inducing monic
\[
                      P_b^*=Q_b+\Pi-C_b .
\]
It is at $v$ everywhere, so its independently
available upper monic $F_b^*$ is recovered with
bounded-degree digits even at zero. At units
$P_y=yP_b^*+(1-y)Q_b$. Compare the two inductions
against the very same column $f_b$ using opposite
variations through the upper recovery precision.
Below the variation is ordinary and sees the scalar
$y$ on the ratio. Since its restriction to the base
on $y$ is evaluation on $y^p$, we get
\[
          F_y\bmod f_b=y^p(F_b^*\bmod f_b)
\]
through a precision strictly above half, including
tame detection. Solve
\[
         \sum_{i<p} D_{i,y}(-bL)^i
                  =F_b^*-(-bL)^p\pmod{f_b}
\]
to that precision. Charge slot $i$ the additional
$i\nu_0$ in its gain. The initial matrix is Vandermonde
with low column multipliers, since low carries gain
$B-u$. This gives bounded-degree solutions with loss
at most $(p-1)\nu_0$. After multiplication by
$y^{p-i}$ the identities specialize by
Lemma~\ref{intp:digits}. Restoring any chosen exact
tails of the recovered value at zero costs at most
$pe_0$ more in the divided coefficients. Fix all
these losses within the surplus for high edits.
Use the constant solution in the row $b=0$,
adjusting by the constant high correction there too.
The weight bounds in \eqref{ds:div} follow on units
by primitivity and at zero by specialization, the
zero-th low term having its nonzero constant initial.
Thus the value at zero, denoted by $F_0$, has the
primitive binomial at $g$. This proof of primitivity
uses only the available auxiliary rows at $u$.

Use the slots in $f$ at $u$ on all the products.
At zero their minimum differs from the true grade
by at most $(p-1)e_0$. Choose a threshold
$\vartheta<u/2$ with $\theta_g=\vartheta+(p-1)e_0<g/2$
and surplus for the prescriptions. The formula
\eqref{intp:quadratic} on increments of true grade
$>\theta_g$ gives the same result on both frames since
the multiplication matrices coincide and the common
character on the earlier group is the same by block
elimination, with identical diagonal values. On
ground increments of these grades $p\theta_g>v/2$
can be imposed. Thus by determinant induction and
specialization as for Proposition~\ref{ds:higher}
this prescription extends to a candidate with center
$\det X$.
\end{proof}

\subsection{Correction without taking a root}
\label{ds:kernel}

\begin{lemma}[Correction of the scalar]
One can impose the required pair comparisons on this
candidate by changing its scalar without altering the
center or the prescribed deep values.
\end{lemma}
\begin{proof}
Use $q_y=f/y$ as a coordinate, so the only rules are
$f=yq_y$ and $q_y^p=-\sum_{i<p}D_{i,y}q_y^i$. No
varying residue inverse is required. The low minimum
with $q_y$ of grade $-w$ is the true grade at every
parameter and the graded field is fixed. The arguments
on the two sources after removing the scalar $y$
are respectively
\[
                    q_y+L,\qquad C_L-\Pi .
\]
On the two opposing columns after removing $y^p,y$
they are
\begin{equation}\label{ds:opposing}
       \sum_{i=0}^p D_{i,y}(-L)^i\bmod f_y,\qquad
                  \Pi-C_L\bmod Q_y,\qquad D_{p,y}=1 .
\end{equation}
Their initials are fixed. In the first expression
$D_0$ leads for interior columns and $(-L)^p$ for
exterior ones. These assertions persist with varying
$L_y,C_y$ of fixed positive gain in the extra interior
ratios below. The removed scalar contributions agree
term by term, including the nonunit $y_0$, since
\[
    (\det IP_y)(y)=(\det P_y)(y)\mu(y)^D,\qquad
    (\det RY_y)(y)=(\det Y_y)(y^p)\mu(y)^{-D}.
\]
The first member's character is taken inversely.
For tame and unramified twists of the test the removed
norms on both sides are $y^{pD}$. Thus comparison
at units gives the same representatives and spectral
powers at zero. We may use Theorem~\ref{ret:primary}.

Take an arbitrary finite signed list on the testing
fields. Suppose the product $U$ of normed upper
source arguments at zero belongs to
$bU^{>\theta_g}$ for a ground scalar $b$. Write $n$
for the signed number of columns including field
degrees, and set
\[
       b^\flat=b/y_0^n,\qquad
       K_y=\prod N(q_y+L)^{n_Y}/b^\flat .
\]
The norm uses all embeddings. Thus $K_y$ is principal
by the fixed initials and $K_{y_0}=U/b$. Write
$K_{y_0}=1+D(f)$ in the original slots and keep
$1+D(yq_y)$ throughout. It lies in the prescribed
range. To the list adjoin $p$ pairs of opposite
sign so as to have
\begin{equation}\label{ds:solve}
       \frac{K_y}{1+D(yq_y)}
             \prod_{i=1}^p\frac{q_y+R_i+E_i}{q_y+R_i}=1
\end{equation}
to the required precision, with every $E_i$ zero
at the special point.

We give the estimates allowing also the following
slight weakening of \eqref{ds:div} used later.
Allow $\nu(D_0)=-pw-\varepsilon$ and
$\nu(D_{i,y})\ge-(p-i)w-\varepsilon$ for $0<i<p$,
with $\varepsilon\ge0$ arbitrarily small. Give $q_y$
grade $-w-\varepsilon$. Multiplication respects this
minimum, with carry gain at least $B-u-\varepsilon$.
The inverse of $q_y$ from the top relation uses
the fixed low initial of $D_0$ and has grade at least
$w-(p-1)\varepsilon$. Hence the negative powers
$-1,\ldots,-p$ give the reversed basis upon multiplying
by $q_y^p$, with loss $O_p(\varepsilon)$. Suppose
the initial error has fixed positive gain $m_0$.
Use $R_i=b_iR$ with $b_i$ lifts of distinct nonzero
residues, $\nu(R)=-w+h$ and
\[
           p^2\varepsilon\ll h\ll\min(m_0,B-u)/p .
\]
For an error of gain $r\ge m_0$ write its coordinates
in the negative basis. In $\sum E_i/(q_y+R_i)$
equate the first $p$ powers by Vandermonde inversion
over the low field, dividing slot $-j-1$ by $R^j$.
The corrections have grades at least
$-w+r-(p-1)h-O_p(\varepsilon)$. The omitted tail
gains $h-O_p(\varepsilon)$ over $r$, low products
have the additional carry gain, and quadratic errors
have grade at least $2r-2(p-1)h-O_p(\varepsilon)$.
With previous corrections in the denominators their
extra terms still gain at least
$m_0-ph-O_p(\varepsilon)$. Thus every step improves
by at least $h/2$. This gives bounded-degree solutions
by a finite number of corrections, preserving the
zero value. Use monics $f+y(R_i+E_i),f+yR_i$, with
identical characters at zero. Their restrictions
are taken after solving \eqref{ds:solve}.

For the original case $\varepsilon=0$ this computes
the whole normalized upper character by its determinant
on $b^\flat$ and prescription on $1+D(f)$. Both
have bounded-degree primary ratios to a fixed unit
parameter, by determinant induction and the chosen
lower character. The lower source and upper opposing
characters are given by the same product construction.
For the lower opposing character take fixed probes
$G+J$ of orders $v_J>v+p\sigma$, in the available
interval with $p\nmid v_J-c$. Their comparisons
against $Y_y$ give its restricted character on
$J-y C_L$ modulo $Q_y$. The fixed characters see
principal ratios by their leading powers, and the
moving upper character sees the fixed low initial
of the upper primitive monic. Fixed scales below
use the upper determinant on a norm and the fixed
line. Thus the primary ratios have bounded-degree
digits. To use these evaluations on $\Pi-C_L$,
adjust valuation by fixed ratios at consecutive
permitted orders and the residue by fixed lifts.
For a positive low digit $D'$ use the ratio with
$J+\operatorname{rem}_G(JD')$ against $J$. It gives
increment initial $D'$ by the exterior gap and
positive carry. Successive removal to the prescribed
range uses bounded-degree digits of exponents only
on equal-order ratios. This proves the assertion
also for the added pairs.

As in \eqref{ds:cross} take ratios to a fixed
generic parameter for each normalized comparison,
including the new pairs. The remaining traces are
on the monic matrices. All primary ratios have
bounded-degree digits, so equality on the nonzero
residue parameters gives equality at zero. The pairs
cancel there. On mixed testing fields use the same
component convention as in Proposition~\ref{ds:higher},
with each opposing evaluation taken once over its own
field. In particular $n$ need not vanish. This proves
that the required primary values define one character
on the subgroup generated by the normed arguments
modulo the center and $U^{>\theta_g}$. Extend on
this finite abelian quotient. The resulting actual
candidate has all the comparisons under consideration.
\end{proof}

\begin{proposition}[Continuation across a boundary]\label{ds:strip}
At a boundary of an available interval one may continue
to the left, including the boundary if admissible, if
\eqref{ds:det} holds with one of
\[
       t_0-\mathcal L_u(t_0)/p>v/2,\qquad
       t_0-c>v/2,\qquad \eqref{ds:two}
\]
at the boundary. In the last case use the stated
preceding degree and cut.
\end{proposition}
\begin{proof}
The inequalities persist on a neighborhood with
fixed surplus. Choose the detectors, exterior orders
and small losses within this surplus. For a target
sufficiently close on the left take $u$ just inside
the interval, with the increment $e_0$ a scalar grade
by prime-to-$p$ refinement. The construction applies
with $\sigma>e_0$ small and all higher probes in the
available interval. Thus it gives all degree-$D$
comparisons below $g+\sigma$ for this target. For
a remaining opponent of order $L$ choose intervals
$u<I<J<g+\sigma\le L$ in the available range. Use
the exterior calculation following
Proposition~\ref{intp:reverse}, first case with $q=p$.
Indeed the lower slots $2c,3c\bmod p$ induce at the
available orders by \eqref{ds:ind}. The signed
multiplicity one gives zero signed upper degree,
including for $L\ge B$. The spectral and tame check
is that of Proposition~\ref{ds:higher}. All choices
of positive surplus precede fixing the target grid.
The finer gaps used for a finite relation, followed
by unramified enlargement, impose no additional bound
on the width. This proves the proposition.
\end{proof}

\subsection{Starting the interval on a separated step}
\label{ds:start}
Suppose $e>1$ and $Qr>c$, where $r=a_W(W\epsilon)$.
By Proposition~\ref{path:step} write
\begin{equation}\label{ds:first}
 \begin{gathered}
     d=B-Qr,\quad \ell=d+c,\quad a=d+c/p,\quad
     A=pa,\quad b=d+Qr/p,\quad N=D/p,\\
     Z\text{ a primitive test of }V,\quad d_Z=N,\quad
                 Y_0=IZ,\quad B_Z\ge b .
 \end{gathered}
\end{equation}
Here $V$ and $Z$ use the translation by $\mu$.

\begin{lemma}[Orders at the separated step]
The reference $Y_0$ has order $\ell$ at $T$, with
$B_{Y_0}=B$ and $A_{Y_0}=A_T$. The nonidentity
conjugates of $Z$ all have order $d$ at $Z$.
\end{lemma}
\begin{proof}
For $N=e$ use the cut of the continuing member
on the equal-degree branch. For $N>e$ equality
holds in $B_Z\ge b$. Write $G_0,f_0$ for the
monics of $Z,Y_0$. We have $a_T(Y_0)=\ell$,
$B_{Y_0}=B$, $A_{Y_0}=A_T$. The nonidentity
conjugate orders of $Z$ are all $d$, by Mackey
and the adjoint identity in the second calculation
following Proposition~\ref{intp:reverse}. In fact
subtract the two equalities there at $u_v=\ell$,
$v=a$ to obtain this distance. The following
order rules will be used repeatedly.
\begin{enumerate}
\item A single column $U$ of degree $N$ at $t>d$
near $a$ induces purely at $j=pt-(p-1)d$ over $Y_0$.
Indeed all conjugate comparisons have order $t$.
Any splitting gives a constituent of order $<B$
and degree $<D$, impossible by degree divisibility.
Then $A_{IU}=A_T$, so the conjugate orders of $U$
are $d$ too.
\item A degree-$D$ column $Y$ of order $j$ over $Y_0$
near $\ell$, with $p\nmid j-d$, restricts purely at
$t=(j+(p-1)d)/p$ over $Z$. All the orders equal
$t>d$, and the denominator excludes a degree-$N$
constituent. This is a primitive change of multiplicity
$p$. By \eqref{rk:rec} and the restriction identity
the twist distance on $Y$ is $j-d$.
\end{enumerate}
\end{proof}

\begin{lemma}[Availability near the right endpoint]\label{ds:end}
Under \eqref{ds:first}, suppose $a<4d/3$. Then all
admissible orders sufficiently near $\ell$ on the
left are available.
\end{lemma}
\begin{proof}
Put $\delta=\ell-g$, $\Delta=p\delta=A-v_g$.
Use fixed strict margins at $\ell,a$ before imposing
smallness on $\Delta$. We give the details of the
two directions of recovery and of the character
normalization. The upper and lower reference orders
now refer to $Y_0,Z$. The two primitive entries
$C,V$ over $Z$ have the same initial, as their
mutual order is below $A$. Use the common calibration
over $Z$ with strict room below $a/2$, keeping
$P_C,G$ there. In this frame
\begin{equation}\label{ds:gain}
            w_a(P_C-G)=-p(A_Z+a)+\delta .
\end{equation}
Indeed the relative comparison at the small loss
$\Delta$ uses \eqref{ns:divide}, and a smaller order
of the monic difference is excluded by an intermediate
edit as in \S\ref{ds:sum}. The same calculation applies
to single columns over $Y_0$ with small loss.
In particular the monics of the twists $T\epsilon^i$
agree with $f$ to a uniform positive gain, since
their mutual order is $c<\ell$. In \eqref{ds:gain}
the attaining power $G_0^s$ is unique with $0<s<p$,
since $p\nmid\Delta$ on the original grid.

First take any lower product deformation at $a$ with
simple sides as in \eqref{ds:polygon} in the $G_0$
basis of length $p$. Its generic components have
degree $N$, hence their inductions are known. The
upper product is recovered in powers of $f_0$ at
$\ell$ using a degree-$D$ exterior detector at
$j>\ell$ very close with extra denominator $>p$ and
$p\nmid j-d$. Use
\[
 \ell/2<\beta_1<\beta<\min(B/2,A/2),\qquad
             \max(\beta,p\beta-(p-1)c)<A/2 .
\]
Both margins are strict close to $\ell/2$. The
restricted variations are ordinary by the order
rules above. The lower argument ratio at the
detector, comparing with $G$, is principal with
bounded-degree digits by its leading power. Thus
the exterior recovery of \S\ref{ds:divided} works
in this frame relative to the known twist product
of $T$. It gives a common upper monic class at
$P_C$, also jointly for different deformations,
to precision strictly above $\beta_1$. The upper
orders at generic parameters are those of the
first rule above. The fixed determinant check and
the high edits of \S\ref{intp:spec} apply. In
particular all these upper products can be kept
on varying the lower characters individually
through any fixed order just below $a/2$.

For the reverse recovery take a fixed $U$ at $t$
just below or above $a$, $M$ the field of $IU$
and $I$ that of $U$. Their grades agree on $F$.
Take
\[
                a/2<t_0<\min(2d/3,b/2)
\]
close to $a/2$. Each fixed-field variation $x$
on $I$ of order $<t_0$ induces a variation $F_U(x)$
on $M$ of the same order, also for every quotient.
Indeed the nonidentity orders stay at $d$ in
Mackey. The ground restrictions agree. To prove
multiplicativity use upper columns at $j$ just
below $B$ with $p\nmid j-d$, taking $j$ and
$(j+(p-1)d)/p$ above $2t_0$. The two order rules
hold here too by the same proof, since $B=pb-(p-1)d$.
The ordinary response shows that the defect kills
all shifts on that shell, up to one fixed sign
and scale. More precisely, the upper response on
the monic evaluation itself equals the lower
ordinary response times a fixed evaluation in
$x$, with the trace scale included below. The low
edits exhaust the entire shell at $IU$ and its
valuation $-A_T-j$ is prime to $D$. Together with
the center this gives multiplicativity, descending
from finer grids by norm. The resulting map is an
isomorphism on the character groups by preservation
of orders, ground restrictions on residues and
the unramified prime value. Use equal cardinalities
at each finite cutoff modulo unramified characters.

Its multiplicative dual $S_U:M^\times\to
I^\times/U_I^{\ge t_0}$ is additive on integral
elements through this precision. To see this,
compare the self-pairs with the first member
varied, using Mackey. The quotient of normalized
Tate factors of $F_U(x)$ and $x$ is, apart from
a fixed evaluation, the product
\[
      H(x)=\prod_{\sigma\ne1}
           \frac{\gamma_K(U_x,\tau_\sigma U)}
                {\gamma_K(U,\tau_\sigma U)} .
\]
This is Theorem~\ref{proj:main} on the two fixed
families with the trace scale restored. Apply the
functional equation to the ratio of the two Tate
factors, with complementary complex arguments. The
values at $-1$ agree by the ground restriction, and
the fixed evaluation inverts. Since $F_U$ is
multiplicative, this gives $H(x^{-1})=H(x)^{-1}$
for the product, which is independent of the spectral
variable since each nonidentity separation stays at $d$.
At each nonidentity
factor apply Lemma~\ref{intp:odd} taking $U$ as
the varying column with zero inner change and
the other column aligned over $U$ at $d$. The
bounds are $3(d-t_0)>d$, $2(d-t_0)+b>2d$.
The two leading terms are the nonzero difference
and its negative and the old inner correction is
zero, so the same proof applies. Thus
$H(x)/H(x^{-1})=x(D_*)^2$ for a fixed shift $D_*$.
For tame and unramified changes the equality
$H(x)=x(D_*)$ already holds. For principal changes
the initials of the unequal symbols and the centers
modulo primary values are unchanged by the edit of
order $<d$. Hence the remaining quotient is primary
and oddness proves the equality. The ratio of Tate
factors is therefore a character, trivial on
unramified changes. Absorb its fixed unit in one
additive argument. Fourier inversion on each unit
quotient at conductor $j$ now identifies the
additive characters on the shell of valuation
$1-j$ in conductor-one normalization. The omitted
transforms vanish for $j>1$, and the trivial sums
agree at one. Applying the identities after every
unit multiplication to $x,y,x+y$ proves additivity,
as in Theorem~\ref{isom:fixed}. Thus $S_U$ fixes
ground shifts and gives a comparison through the
indicated precision. This proof only required
ordinary variations on the high shell.

At such a detector and its induction we may now
use opposite variations through $t_0$ on both sides
against columns at the two nearby levels. Indeed
the induced changes are exactly inverse and all the
strict inequalities persist. Dividing two columns
of the same order, their normalized monic arguments
are carried to each other by $S_U$, by tame
variation and oddness. This reads the restriction
monics at a detector just above the cluster with
extra denominator $>p$, with bounded-degree digits
on any family with bounded-degree upper monics.
Use the strictly dominant leading power at this
exterior detector. We next explain how the reading
works for smaller arguments also.

Take a further upper order $j_+>\ell$ a little
above all columns in use, $p\nmid j_+-d$. Normalize
at a detector $t<a$ just below the cluster by one
fixed column at $j_+$ and its restriction. For
all low shifts of that same order the arguments
are units and the preceding identity applies.
The identity extends to the smaller shifts through
absolute precision by adding to the monic a residue
multiple of that fixed dominant low shift. At every
nonzero parameter use the identity for units. On
the lower side use the exterior reading just given,
with its still higher detector. It reads through
the desired precision also at zero by the actual
comparison there. On the upper side the ring map
has bounded-degree digits even at nonunits by
addition and the fixed image of a prime. This gives
the identity at zero. We can take all losses in
the two coefficient readings inside the room above
$a/2$, since they are bounded by $p$ times the
detector gaps in lower units. In reading linear
differences one can project on the original
coefficient subspace on a further grid by retaining
the slot cosets, a linear projection with the
same loss.

Now set
\[
     e_0=\delta+\varepsilon/p,\quad
     y=y_0+[z],\quad \nu(y_0)=e_0,\quad
     \Pi=(P_C-G)/y_0,\quad P_y=G+y\Pi ,
\]
with $\varepsilon>0$ as small as necessary after
fixing each finite list. Here and below $\nu(y_0)$
is the upper $D$-grade, equal to its lower $N$-grade.
Such scalar grades are obtained by fine tame
extension. The leading power $s$ in \eqref{ds:gain}
gives at units two sides of lengths $s,p-s$ and
orders
\[
                a-\varepsilon/(ps),\qquad
                a+\varepsilon/(p(p-s)).
\]
The nonzero residual roots are simple, and split
on bounded further tame and residue extensions
of degree prime to $p$ since both lengths are
$<p$. The same lifting as for \eqref{ds:polygon}
applies. At an equal order within a side the
symbols are distinct, also after a nonidentity
translation because $d$ is smaller. By Mackey
the upper symbols there are distinct too. Thus
in the high edits and product calculations the
loss of separation tends to zero with the spread.
In particular $\varepsilon$ need not be chosen
before a finite list.

Move each actual test $f+y_0L$ by $f+yL$ as
before. Here we use the following columns.
\begin{enumerate}
\item All columns of order $j<g$ over $T$,
including $T$, in ratios to $T$.
\item The columns of order $g<j<\ell$ over $T$
and the columns at $\ell$ with different initial
from $T$ over $Y_0$.
\item $Y_0$ and columns over $Y_0$ of order
$j_0<\ell$ sufficiently close, $p\nmid j_0-d$.
\end{enumerate}
In the last group $j=\ell$ over $T$. For the first
group, except $T$, $L$ has fixed positive gain
at $\ell$. For the last two groups it has gain
$-\lambda=\ell-j-e_0<0$. Take $\varepsilon$ still
smaller than the fixed distances to $g$. The upper
motions are at order $\ell$ over $Y_0$ in the
first case and $\ell+\lambda$ in the latter two
at units. Use the upper scalar choice in
\S\ref{ds:family} over $Y_0$ at the larger order,
with its given special scalar. All these orders
are strictly below $B$.

If $p\mid\ell+\lambda-d$ in the current grid,
allow $L_y=L+[w']L'$ in the latter two groups,
$w'$ a second residue parameter zero at the special
point, with $L'$ of gain $-\lambda+\eta$,
$0<\eta<(j-g)/2$, $p\nmid\eta$. Otherwise put
$L_y=L$. For each unit parameter at most one
residue $w'$ must be discarded. Indeed distinct
motions differ at order $j'=\ell+\lambda-\eta$
by the small-gain calculation. Exclude an entry
at order strictly less than $j'$ from any induction
of degree $D$ from degree $N$, also after unramified
change. Two such approximants would have mutual
order $j'>d$, impossible by the first order rule
and Mackey since $p\nmid j'-d$. Thus every retained
restriction is pure, of order $t'=a+\lambda/p$
over $Z$. It has a closest smaller test $Z'$ of
degree $N$ at an order between $t'-\eta/p$ and $t'$.
Indeed by Lemma~\ref{rk:cut} a primitive test
attains the minimum, its degree is divisible by
$N$ by the order $t'<b$ and the preceding cut of
$Z$, and inducing it gives the lower bound by
nonexclusion. When $t'$ is nonintegral take $Z$
itself. Otherwise $Z'$ is at $t'$ over $Z$ by the
denominator of the primitive order.

Use the primitive monic over $Z'$ also in the
$Z$-slots. Indeed subtracting the two relative
actions as in \eqref{ns:divide} is legitimate here since
on an increment of grade $I$ close to $a/2$,
projection over $Z'$ leaves an error of grade
$\ge I+b-t$ with $t$ the larger nearby order under
consideration. This is above both halves and the
mixed trace has error of grade $\ge2I+b-2t>0$.
On repetitions, determinant on the projected field
matrix gives the same quadratic trace, since the
diagonal pivots through degree two are
$H_{jj}-\sum_{i<j}H_{ji}H_{ij}$ for $1+H$. The
triangular substitution of the two degree-$N$ monics
has loss tending to zero with the gaps from $a$.
Thus the prescriptions compose, also for the
exterior decoder. In comparing with the lower
moving factors of orders near $a$ below $t'$,
use $Z'$ as reference at separation $t'$. The
relative symbols of the factor and the primitive
entry are the negative of the witness change and
zero. At the supported half keep the divided term
for the subtracted witness change. Only changes
of strictly smaller order disappear there. At
$Y_0$ itself take the product of the $p$ conjugates
of $Z$ as the restricted monic. These have orders
at most $d<a$, so the exterior reading and the
prescribed product action apply directly. This
verifies the cases used in extending the detector
identity to smaller arguments.

Subtracting the identity at $T$ from the identity
at $f+yL_y$ gives, by linearity of $S_U$ and
the low coefficient read,
\[
                     Q_y=G+yC_y
\]
with bounded-degree $C_y$, fixing the exact special
quotient by a constant high correction as for
\eqref{ds:divide}. There is no division by a varying
residue since the linear map is applied to $L_y$ over
the fixed normalizing argument. Restoration at zero
costs at most $e_0$ more. In the first group $C_y$
has positive gain at $a$ (or is zero). At the
special point use $a_V(RY)<v_g$ and
\eqref{ds:gain} with the intermediate-edit argument,
and then the same constant linear read on units.
For the other two groups it has gain $-\lambda$
with fixed low initial. Indeed $Q_Y-G$ has gain
$\ell-j$ at $a$, and the attaining exponent is zero
by its integral grade. For $Y_0$ and the columns
below $\ell$ over $Y_0$ use the top power of the
restricted monic and the low initial of $G$.
The extra parameter preserves the initial since
the ring map loses at most one arbitrarily small
ground scalar grade on an integral input by factoring
off ground scalars, and projection loses at most
$p(a-t)$ in the low slots. Take their sum below
$\eta$. At $a+\lambda/p$ the other powers of
$C_y$ still have strictly higher weight than the
low one at units, because the primitive initial
over $Z$, or the $p$-th power of the witness change,
has only the two endpoints in the graded ring.
The same coefficient bounds persist by specialization.
The strict gaps needed for any one finite list may
be taken before the spread. Indeed for the constant read
the original powers have strictly positive margin
at the special order after rescaling, or one may
read the following opposing ratio by the bound on
$\Pi$ alone.

Apply now the proof of \eqref{ds:div} with $u=\ell$,
$w=A_T+\ell$. For the $p$ auxiliary columns take
gain $\nu_0$ fixed before $\varepsilon$. Here
$P_b^*=Q_b+\Pi-C_b$ splits at the same two sides,
since $C_b$ has positive gain. Use these known
inductions in place of the available entries.
The common column in the two comparisons is at
$\ell$ with restriction at $a$. Each source factor
is at a strictly different order. The opposite
formula above still computes the quotient of
evaluations of the product, since on either side of
$\ell$ the larger separation is used, the edited
column is the same, and all threefold and earlier
carry inequalities hold uniformly. The restricted
variations are ordinary. In making these comparisons
the monics of the columns have already undergone
their high edits. Hence the same determinant
calculation and Vandermonde solve give the divided
formula with
\[
       \nu(D_0)=-pw-\varepsilon,\qquad
       \nu(D_{i,y})\ge-(p-i)w-\varepsilon .
\]
Indeed the total excess of orders above $\ell$ is
$\varepsilon$, and at $T$ the factors below $\ell$
have order $\ell$ over $T$. The losses $(p-1)\nu_0$
and $pe_0$ lie in the fixed surplus.

It follows at once that the common monic $F_0$
has the primitive binomial at $g$. In fact the
low term has weight $-p(A_T+g)$ and the $i$-th
term at $g$ has gain at least $-i\varepsilon/p$.
The recovered class is independent of the spread
by comparing on a common exterior detector, with
the same lower value $P_C$ at zero. Take
$\varepsilon$ arbitrarily small before fixing the
tails. Thus no negative gain is possible and no
intermediate tie is possible on the descended grid
by $p\nmid pg$. This also gives the fixed determinant
prescription as in \S\ref{ds:divided}. To pass from
the $f_0$-slots at $\ell$ to the $f$-slots there,
both triangular conversions preserve the filtration,
with commutator bounds from the two companions over
the same repeated reference. At the true cut use
the additional loss $(p-1)\delta$ as before. For
the repeated $T$ on the true slots the projection
error against the final change at $g$ has grade
$\ge I+\delta$ and the mixed trace error over
$Y_0$ is $\ge2I+B-2\ell>0$ in the range used.
Thus \eqref{ns:divide} gives precisely the final
prescription, including the divided value. The
ground comparison uses the same grade on $F$ in
the upper $D$ and lower $N$ units and
$\ell/2>a/2$.

We make one simultaneous correction on this field.
In addition to the three groups allow fixed exterior
columns at $j_0>\ell$ near $\ell$, $p\nmid j_0-d$,
with no motion. At a test in the first group always
subtract $T$ over the same field. In the second and
third groups use the individual tests, including
$Y_0$. Consider any finite relation modulo the center
and the deep prescription as in \S\ref{ds:kernel}.
Remove the scalars $y$ as there, counting only moving
tests in $n$. In the divided slots the first group's
argument is $(q_y+L)/q_y$, principal with a fixed
positive margin. In the other two groups $q_y+L_y$
has dominant fixed low term. This holds also for
the unmoved exterior columns, since $f=yq_y$ there.
Thus after division by $b^\flat$ the initial is
one with uniform positive gain, by its value in
the true field at zero and injectivity of the low
initials. In particular no $q_y$ power remains to
be inverted at a varying leading symbol. The scalar
$y_0$ used in the normalization may depend on the
spread, but it cancels in the ratios of the low
terms to $b^\flat$. Use \eqref{ds:solve} with its
small spread allowance, taking $h$ after the finite
list and $\varepsilon$ still smaller. On generic
products the resulting prescribed argument is read
in the ordinary slots since $y$ is then a unit.
At zero it is the given deep argument. All variable
corrections use first-group pairs and thus cancel
at zero.

For precision on the lower side, after the scalar
removal the first-group argument is $1-C_y/\Pi$.
Invert its one leading power $G_0^s$ by the fixed
low endpoint in $P_y$, using order just above the
spread and a loss $O_p(\varepsilon)$, as in
\eqref{ds:solve}. The other arguments are dominated
by their fixed low terms. All have bounded-degree
digits after fixed normalization. The upper
prescription, including $b^\flat$, is known in
the adjusted product. Move its determinant value
on $b^\flat$ to the lower source by induction, so
the lower character is evaluated on the product
divided by $b^\flat$. The fixed line factor is
retained. The trace scale on that source also
amounts to a fixed shift since the net test degree
is fixed. Vary each individual lower character
through a cutoff just below $a/2$, above the
prescribing threshold. The same upper products
and correcting pairs work. Consequently the whole
normalized lower argument, with these fixed scales,
is one up to this cutoff by the variation test
for \eqref{ds:lowerargs}. This removes even the
valuation of the argument when $n\ne0$. In
product slots the loss is $O_p(\varepsilon)$,
so the required deep congruence specializes and
the prescribed values compute this product also
at zero.

The upper opposing arguments are read by
\eqref{ds:opposing}. For the lower opposing characters
we give the details for the change in number of
slots. The argument is $\Pi-C_y$. In the first
group remove the leading power $G_0^s$ by the
known comparison with $Z$ inducing to $Y_0$. The
upper test has order $\ell$ there with fixed low
initial on the reference field. The remaining low
multiplier is removed by fixed ratios as after
\eqref{ds:normalize}. In the other groups use the
frame at $a+\lambda/p$ with its low initial of
$C_y$. Indeed $\Pi$ has relative gain at least
$(\lambda-\varepsilon)/p$ there since the largest
power is $p-1$. In the case of a closer witness,
the other powers of $C_y$ have positive gain in
this frame as established above. Use exterior
degree-$N$ ratios just above the frame in
\eqref{intp:correct}, with gap less than the
positive gain divided by $4p$. This calculation
uses only low carries and monic reduction in the
$p$ slots, including at the special point. It
does not invert $G_0$ on the column of changing
height. At the special point a positive grade
here is still positive in the smaller frame.
The final removal through a precision above half
allows the fixed frame losses. At $Y_0$ the
prescribed action at zero is the triangular one
on the $p$ conjugates, with no inverse separation
required. Each fixed ratio is read by the known
comparison with its induction, since the fixed tests see
principal quotients and the moving upper character
sees a dominant fixed low term. The same argument
as after \eqref{ds:solve} therefore gives bounded-degree
primary ratios for the opposing characters. On fixed
unmoved tests only the top powers enter.

It follows just as in \S\ref{ds:kernel} that every
such relation holds at zero. When present, remove
the omissions first in the variables $w'$ and
then specialize in $z$. The spectral and tame
parts follow by the same fixed opposing initials
and the norm of the removed scalars. In particular
one character correction gives all these comparisons
with only the first group still in ratios to $T$.
By using $Y_0$ as a moving column we avoid assuming a prescribed value on the
shift $f_0$ in the ordinary slots at $\ell$.

It remains to fix the value at $T$. Its $p$ twists
have the same primary discrepancy, as they are
interior and restrict to $V$. We show that the
product of these discrepancies is one. Repeat
\eqref{ds:polygon} on the two lists
\[
            P_z=P_C+J_z,\qquad Q_z=G+J_z
\]
in powers of $G_0$, with $p$ distinct orders of
mean $a$. Denote the upper products by $F_z,L_z$.
At zero $L_0$ is the product of the twist monics
by exterior recovery. Each conjugated $Q_z^\sigma$
can be taken with bounded-degree digits and value
$G$ at zero. In the conjugate calculation following
\eqref{ds:low} take a detector just below $a$ but
above $d$. Its translates still have this order,
and have the same fixed variation bounds since
the conjugate reference has order $d$. Thus the
calculation there, including invariance under
the individual lower variations, applies with
degree $N$ and preceding cut at least $b$. The
generic conjugate orders $d$ give a uniform positive
gain of agreement, by the argument preceding
\eqref{ds:normalize}. Therefore $P_z-Q_z^\sigma$
has, for every $\sigma$, the same initial as
$P_C-G$, a fixed low term times $G_0^s$ with
gain $\delta$. Choose the spread after all these
positive margins.

We verify the corresponding initial for $F_z-L_z$.
At two testing orders $j$ on either side of $\ell$
use the extra denominator and $p\nmid j-d$,
with gaps small relative to the fixed leading
margin of \eqref{ds:gain} but larger than the
spread. The gain of $P_z/Q_z$ at the restriction
in integral lower $D$-units is
\[
       I(j)=
       \begin{cases}
          \Delta+(p-s)(j-\ell)&j>\ell,\\
          \Delta+s(\ell-j)&j<\ell .
       \end{cases}
\]
This follows by dominance of the top power or low
endpoint. Take $I(j)<\min(j-d,j/2)$ with surplus.
Through a slightly larger cutoff the restricted
ordinary variations at that test give all characters
on principal units since the mutual orders of variations
are preserved below the twist distance by
\eqref{ram:sum}, and the two finite groups have
equal sizes. Thus the upper ratio has precisely
this gain too. Reading the two minima gives
\[
         w_j(F_z-L_z)=-p(A_T+\ell)+\Delta-s(j-\ell).
\]
In fact the $s$-block attains at $\ell$ and every
other block has strictly higher weight by at least
$|i-s|\min|j-\ell|$. Indeed one may take the two tests
throughout small open intervals, so the attaining
slope is $-s$. At the exterior test the lower ratios
at different parameters agree to a strictly higher
precision, since their denominators have the same
leading power with fixed margin. By the same
ordinary variation and the extra denominator the
$s$-block above is fixed through a positive extra
gain. Its assertions at zero follow by specialization.

For corresponding factors of either list of order
$t_i$, division by the other factors shows that
the difference has gain
\[
          \alpha-s(t_i-t)+\sum_{j<i}(t_i-t_j)
\]
where $(t,\alpha)=(a,\delta)$ or $(\ell,\Delta)$.
These are positive small losses for sufficiently
small spread. Thus \eqref{ns:divide} gives the actual
separated presentations including the supported
halves. Run \eqref{ds:normalize}--\eqref{ds:lowerargs}
with the following initial removal. In each upper
adjusting list take $s$ negative copies of $Y_0$
balanced by $s$ fixed exterior tests. In each lower
list take $s$ negative copies of $Z$ balanced in
the same way. This removes the powers $f_0^s,G_0^s$
in the three quotients. In the first argument of
\eqref{ds:lowerargs} the $p$ conjugates of $Z$ from
each $RY_0$ contribute the inverse top powers,
canceling $G_0^{ps}$, since their orders are
$\le d$. In the second the inverse translated
lists give the opposite cancellation. The remaining
initials are low, and on the added fixed interior
tests the moving products have fixed low initials.
All the variation cutoffs in the proof of
\eqref{ds:lowerargs} can be taken below the least
separating half, by the order of choices of
$\Delta$ and the spread. The triangular calculation
at zero on $L_0$ is by successive products of its
monics, as in Lemma~\ref{intp:product}. Therefore
the same specialization proves the product identity,
since the fixed exterior tests and $Y_0$ have
already been compared. The adjusting exterior
tests above may all be taken with $p\nmid j-d$ if we
choose neighboring allowed orders for the low
normalizations and use allowed gaps in
\eqref{intp:correct}.

Since $f$ on the primitive field has integral
valuation $-p(A_T+g)$ prime to $p$, an unramified
correction of order dividing $p$ now fixes its
value. It preserves the other groups of absolute
comparisons by their valuations divisible by $p$,
and all the ratios. The value at $T$ transports
by the forward degree identity on every testing
field. This gives the entire level $\ell$ over
$Y_0$ and the indicated two intervals about it.
The second calculation after
Proposition~\ref{intp:reverse} gives all other
comparisons, using $j_0\not\equiv d$ on the
degree-$D$ columns, which suffices for the full
variations on the intervals. For the representative
away from the level use strict separation, comparing
first with $V$ in the exterior direction or with
the common initial over $Z$ in the interior direction.
More explicitly the known induction of $V$ has
the twist product above. The quotients with it
on these tests have principal initial on both sides
since the same respective initial is retained
at $\ell,a$. For earlier departures use the
unchanged preceding symbols and equal total ranks
as in Proposition~\ref{ds:higher}. This proves
the lemma.
\end{proof}

\subsection{First marks and change of step}
\label{ds:change}

We give the arithmetic which locates the available
intervals. Write
\[
       v_*=\max(v_X,v_T),\qquad b_0=pD^2(s-v_*),
                   \qquad T_b=(p-1)b/(p-2).
\]

\begin{lemma}[First marks and the break of a step]
The first mark of $X\otimes T^\vee$ is $b_0$.
A cyclic step of break $k$ has $b_0\le c\le J_T(k)$ and $k\le v_*$.
\end{lemma}
\begin{proof}
The first mark (least break of a nonidentity wild
self twist) of $X\otimes T^\vee$ is $b_0$, by
Proposition~\ref{rf:algebra}. Those of both factors
are at least $b_0$. We make the following convention
on obtaining actual cyclic steps. On a finite
preparation with wild image contained in a Sylow
$p$-group, any nonzero stable subgroup of order-$p$
wild self twists, including the identity, contains a
nonzero fixed vector. Its intertwiner line is stable
by wild irreducibility, and conjugation on it gives
an actual self twist of order $p$, since the $p$-th
power of an intertwiner is scalar. The preparation
has degree prime to $p$. We use stable subspaces
themselves, checking any extra distance condition
on the chosen vector.

If a step has break $k$, then
\[
            b_0\le c\le J_T(k),\qquad v_*\ge k .
\]
Indeed the twist distance on $T$ is the integral of
the lost intertwining dimension. At an index with
an intertwiner it is zero there by Clifford theory,
and otherwise the full dimension $e_T(x)$ is lost.
Through $b_0$ a twisted intertwiner together with
that on $X$ would give a nonscalar commutant of the
tensor. This proves the bounds on $c$. The step
character is trivial beyond the projective break
of $X$. At a break $k$ outside the jumps of the
adjoint of a given entry $U$, its distance on $U$
is $J_U(k)$ by the same argument as in the proof
of Proposition~\ref{pf:rec}.
\end{proof}

\begin{lemma}[Return from a low displacement]
Suppose the inductions obtained by a single sufficiently
small admissible displacement of $C$ have strict partners
for every nonzero residue parameter. Then so does $X$.
\end{lemma}
\begin{proof}
Replace $C$ by a
single low edit $P$ over $C$ of order $v_g-a_0$,
where $0<a_0<b_0$ can be chosen arbitrarily small
on a tame grid, with $p\nmid D^2s'-a_0$. On the
monic take the edit times $[z]$. For $z\ne0$ this
gives $S(C,P)=D^2s'-a_0$ by the close comparison
\eqref{ns:divide}, and preserves $a_V(P)=v_g$.
If all the displaced $IP$ with $z\ne0$ have full
strict partners, so does $X$. Indeed give the lower
entries the prescribed one-column characters with
the original value at zero. Use the exterior recovery
at $g$ of \S\ref{ds:divided}, with the order constant.
The recovered initial is fixed even at zero since
at the detector test of order $j>g$ close enough
we can read past $p(j-g)$, and the lower argument
ratios differ from one in grade at least
$p(j-g)+a_0$. Variations of orders $<c$ retain
their orders below. Thus the upper constant
initial is fixed, and all other intermediate terms
have strict gain by the primitive congruence.
Use the same center specialization. Include every
given smaller test in each finite relation at the
centered candidate. Its order differs from $g$ and
the orders of its restricted constituents differ
from $v_g$ by \eqref{ram:sum}. Thus the opposing
evaluations have fixed initial and the quotients
at fixed tests are principal, including at earlier
departures by the common earlier symbols. In the
case of different slopes the fixed standard factors
have unchanged powers. Every normalized product
on the upper single field has initial one by its
value at zero, with no condition on the exponent
of $f$. Use Lemma~\ref{intp:generators} and the
single-field conclusion after \eqref{intp:kernel}.
Below, positive increments and the fixed shifts
use the one-column character construction. Thus
the specialized relation is unpowered for all
these tests. Character extension and the fixed
tame initials as in \S\ref{ds:kernel} prove the
return rule.
\end{proof}

\begin{lemma}[A separated step]
If $Qr\ge 5c$ and $v_g>10c$, all admissible
orders in $[g,\ell)$ are available.
\end{lemma}
\begin{proof}
Suppose first $Qr\ge5c$ and $v_g>10c$. Then
$B_*-A\ge Qr-c>4c$ by \eqref{ds:first} and the
congruence on $c$. The endpoint interval follows
from Lemma~\ref{ds:end} since $A>10c$ implies
$a<4d/3$. At every $u\in[g,\ell)$ one has
$\rho(u/2)<v/2-c$ for $v=v_u$, by substitution.
If $A-v>2c$, take $t_0$ just above $v/2+c$.
Otherwise use \eqref{ds:two} with $I_0$ just
below $v/2-c$ and $b_2$ just above $v/2+c$, since
$3(v/2-c)>A$ and $B_*-A>A-v+2c$.
Taking the infimum of the left endpoints of
available intervals ending at $\ell$, apply
Proposition~\ref{ds:strip} at this infimum if it
exceeds $g$, a contradiction. The same argument
at $g$ includes it. This establishes all such
separated steps independently.
\end{proof}

Let $b>0$ be a lower bound on the original first
tensor mark, and let $n$ be the degree of the
primitive test $Z$ of $V$, with $\rho_0=D/n$.

\begin{lemma}[Availability on either path]
On either path an admissible order $u\ge g$ is available
under
\begin{equation}\label{ds:independent}
           (A-v_u)/(\rho_0-1)<b,\qquad
                pu>(p+9)(A-v_u)/(\rho_0-1) .
\end{equation}
\end{lemma}
\begin{proof}
Take an inducing entry $P$ at this order
and set $Y=IP$, $w=\max(v_P,v_V)$,
$\lambda=D^2(s'_u-w)$. With $y$ the scalar
disagreement of $V,Z$, we have
\begin{equation}\label{ds:lambda}
            (\rho_0-1)\lambda\le
            \rho_0 J_Z(\lambda)-\lambda\le A-v_u .
\end{equation}

Both entries meet $Z$ at $y>s'_u$. Through their
tensor's first mark $\lambda$ both commutants are
scalar. Thus the two involutions against $Z$ agree
there by \eqref{rf:prod}. Write $H$ for this common
function. We have
\[
 J_V(H(\lambda))=J_V(y)-\rho_0J_Z(\lambda),\qquad
 J_V(w)=J_V(y)-(A-v_u)-\lambda .
\]
If $H(\lambda)<w$, just below $\lambda$ both
tensors against $Z$ have the matrices at $w$ in
their commutants by \eqref{rf:dual}. Cancel the
common conjugation scalar on $Z$. The matrices
at $w$ on $P\otimes V^\vee$ would all be scalar,
which is impossible. This proves \eqref{ds:lambda}.
In particular on the original step
\begin{equation}\label{ds:deltabound}
             A-v_g\ge(\rho_0-1)b_0
\end{equation}
since both projective breaks there are bounded by
$\Psi_{K/F}(v_*)$.

Under \eqref{ds:independent} one has
$\lambda<b$, so $w=v_P>\Psi_{K/F}(v_*)\ge v_V,k$.
Here equality holds on the right of
\eqref{ds:lambda}. Indeed if $H(\lambda)>w$, just above
$\lambda$ the reflected span against $Z$ could not
contain the first intertwiner on $P$ tensored with
the identity. In particular $\lambda$ and $v_P$
are fixed for all such entries at this order.
Also $v_Y=\Psi_{K/F}^{-1}(v_P)$. Were it larger,
a nonscalar matrix there would act by scalars on
each block and give a self twist trivial on the
kernel. Its break would be $pD^2(s_u-v_Y)<\lambda<k$
by the first mark of $Y\otimes T^\vee$, impossible.

Apply the return rule on this same step to $P,Y$
with loss $a_0<\lambda$, obtaining $P_1,Y_1$.
Then $P,P_1$ have common projective break $v_P$
and their tensor with one dual has sole break
$s'_u-a_0/D^2>v_P$, first mark $\lambda-a_0$.
Use the group of conjugation characters of the
matrices of $Y_1$ on the group at $v_Y$. Each
nonidentity character has break $\lambda$ by
$v_Y>v_T$ and \eqref{rf:dual}. Such matrices
are nonscalar on the inducing block since
$\lambda<k$. The corresponding matrix of $Y$
at the same element is also nonscalar there, for
otherwise the quotient of the conjugation
characters on the kernel would have break
$\lambda$ instead of $\lambda-a_0$. Thus for
every such nonidentity character $\chi_1$ we have
\[
                    \chi_1=\chi\,\epsilon^i\nu
\]
where $\chi$ comes from $Y$ and $\nu$ has break
$\lambda-a_0$. Indeed below $k$ the quotient of
the kernel by its intersection with the group
at $k$ is the full quotient by that group, with
unchanged earlier indices. This extends the
quotient character. Choose $a_0$ so that
$\lambda-a_0$ avoids the adjoint jumps of $W$
and $J_W(\lambda-a_0)$ avoids the finitely many
old distances of $\chi\epsilon^i$. These form a
fixed finite set on wild inertia. The ultrametric
then gives distance at least $\lambda-a_0$ on $W$,
whereas on $T$ the distance is $\lambda$ since
$\lambda<b$. We can therefore use a fixed nonzero
vector in the whole indicated group. On its new
step $Qr_1>5\lambda$ for small losses since $Q\ge p$,
and $pu-(p-1)\lambda>10\lambda$. The separated-step
argument just given applies to each displacement.
Returning proves \eqref{ds:independent} without
requiring a fixed vector in a quotient to lift.
\end{proof}

\begin{proposition}[Availability from the first mark]\label{ds:mark}
Suppose $c<4b/3$ with $0<b\le b_0$. Given
availability under \eqref{ds:independent}, the
fixed step gives the strict row if $g>T_c$.
The same conclusion at an admissible $u> T_c$,
$u\ge g$, holds for every induction at $u$,
using the bound $b$ for the original tensor.
\end{proposition}
\begin{proof}
Take the infimum as before. On the segment above
the target, $v=v_u>2(p-1)c/(p-2)$. If $v>10c$
and $A-v>2c$, use the second criterion of
Proposition~\ref{ds:strip}. For $v>10c$ and
$A-v\le2c$ both inequalities of
\eqref{ds:independent} hold with surplus since
$\rho_0\ge p$. If $v\le10c$ and $A-v>v/(p-1)$
take $t_0$ just above $pv/(2(p-1))$. This is below
$2v/3,A/2,v-c$, and $\rho(u/2)<(p-2)v/(2(p-1))$
by substitution. Thus $\mathcal L_u(t_0)=t_0$ and
the first criterion applies. For $A-v\le v/(p-1)$
in this range use \eqref{ds:independent} since
$10c/(p-1)^2<b$ and $p+9<(p-1)^2$.
All margins are open at the dividing points.
The independent range supplies the starting interval
and applies to the entire families, irrespective of
any new earlier self twists. This proves both
assertions, including the left endpoint.
\end{proof}

We now choose the step, including for the later low
range. Let $k_X,\eta$ be the first marks of $X,T$.
Put $H_1=H_{T\otimes W^\vee}$, $t=H_1(v_*)$,
$\tau=\max(b_0,t)$, $P=J_W$, and
\[
     \gamma=J_T(v_*)=g-b_0/p,\qquad
                         B=\gamma+QP(t).
\]

\begin{proposition}[Choice of step]
One may either choose a step satisfying \eqref{ds:chosen}
or make displacements satisfying \eqref{ds:movedmark}.
In particular the strict comparison holds for $g>T_{b_0}$.
\end{proposition}
\begin{proof}
Then $\tau\le\eta$ by \eqref{pf:initial} and
$H_1(b_0)\ge\tau$. Indeed $b_0\le v_*$ and
$H_1(b_0)<b_0$ is impossible since on an intervening
reflected interval $e_T=1$ would give both ratios
$e_T/(Qe_W)$ strictly below one, although their
product is one by \eqref{rf:prod}. In particular
\begin{equation}\label{ds:reflection}
                 B\ge (Q+1)b_0 .
\end{equation}

If $k_X=b_0$, use a least step. Otherwise, if
$v_X=v_*$, use a fixed nonidentity conjugation
character of $X$ on the last projective group.
Its break $k$ satisfies $k\le v_*$, and its
distance on $T$ is at most $J_T(b_0)=b_0$ since
the quotient with the conjugation character on
$T$ at that element has break at most $b_0$ by
\eqref{rf:dual} on $X\otimes T^\vee$. Moreover
on $W$ the onset $m_1$ of its twisted intertwiners
satisfies $m_1\le\tau$. Indeed at noncritical points
just above $\tau$ the matrix at $v_*$ on
$T\otimes W^\vee$ commutes with the testing group,
and the conjugation characters on $X,T$ agree on
it. On the least step at $b_0$ we also have
$m_1\le\tau$. Thus in both cases
\begin{equation}\label{ds:chosen}
             c=b_0,\qquad k\le v_*,\qquad m_1\le\tau .
\end{equation}
This choice allows $k>b_0$ and avoids specifying
a lift of a direction on an inducing block.

It remains to consider $v_X<v_*$ and $b_0<k_X$.
Here $\eta=b_0$ by the last projective character
of $T$ alone, and $t\le b_0$. Take a least step
$k=k_X$. We have $v_*>k$ by
Proposition~\ref{rf:algebra} at the tensor fixed
point and $b_0<k$. Set $\Psi=\Psi_{K/F}$.
Then $v_C<\Psi(v_*)=v_V$. On a single displacement
as above $Y=IP$ satisfies $v_Y\le v_*$. Indeed if
it were larger, the first tensor mark
$j=pD^2(s-v_Y)<b_0$ would come from $Y$ alone,
with character nontrivial on the kernel since
$j<k$. Hence $v_P=\Psi(v_Y)>v_C$. At this index
$P,C$ have no common constituent, as $C$ is scalar.
Their disagreement cannot equal $v_P$ because the
full denominator would imply scalarity there.
Thus their tensor has first mark $j-a_0$ from
$P$ alone. It extends below $k$ to a self twist
of $Y$, impossible. Consequently $P,C$ have sole
break $s'-a_0/D^2$ above $\Psi(v_*)$.

Write $H=H_{C\otimes V^\vee}$. By
Corollary~\ref{rf:system}, $H(b_0)=\Psi(v_*)$,
and through and just above $b_0$ we have
\[
      E_{C\otimes V^\vee}(x)=1\otimes E_{V^\vee}(x),
                       \qquad J_V(x)=D^2(s'-H(x))
\]
by \eqref{rf:dual} since $C$ is scalar at $H(x)$.
Put $h=b_0+a_0/(e_V(b_0+)-1)$ so
$J_V(h)=h+a_0$, $H(h)>v_C$, $h<k$.
If $\lambda$ is the first mark of $P\otimes C^\vee$
then $D^2(s'-\max(v_P,v_C))=\lambda+a_0$.
Through $\lambda$ the two involutions against $V$
coincide by \eqref{rf:prod}. If $\lambda>h$,
$D^2(s'-H(\lambda))>\lambda+a_0$ by the strict
increase just above $h$ and monotonicity of the
difference thereafter. The commutant argument
of \eqref{ds:lambda} excludes this. Thus
$v_P\ge H(h)>v_C$. If $\lambda<h$, $H(\lambda)>v_P$
and the opposite span could not contain the first
intertwiner of $P$ tensored with the identity.
Thus $\lambda=h$. The first twists of $P$ at
this index extend to $Y$ and form a stable subgroup,
so one obtains an actual step at $h$. Avoid the
finitely many adjoint jumps of $T,W$ in choosing
$a_0$, also retaining the prime-to-$p$ Swan. This
gives
\begin{equation}\label{ds:movedmark}
     c_Y=J_T(h)\longrightarrow b_0,\qquad
     r_Y=J_W(h)\longrightarrow P(b_0),\qquad
                   \limsup d_Y\le\gamma .
\end{equation}
The first tensor mark of $Y,T$ is at least $b_0$.

Consequently if $g>T_{b_0}$, use
Proposition~\ref{ds:mark} directly under
\eqref{ds:chosen} or on the displacements of
\eqref{ds:movedmark} followed by the return rule.
This ends the high range.
\end{proof}

\section{The two comparisons at small order}
\label{ds:short}

Keep $q=p$ and use \eqref{ds:chosen} or
\eqref{ds:movedmark}, with $g\le T_{b_0}$.
In the latter case work on the displaced entry and
write $c,k,g$ for its data. We only need the bounds
with strict surplus, so may take the displacement
sufficiently small. In either case $g\le T_c$.
We first give an argument which uses only the two
fields of $T,V$ and the strict comparisons already
constructed above $T_c$.

\subsection{One field for comparing the norms}
\label{ds:fixed}
Suppose that
\begin{equation}\label{ds:long}
                 \ell>(1+17/12)c,\qquad
                          B>(p+1/2)c .
\end{equation}

\begin{lemma}[A common restriction map]
Under \eqref{ds:long} one can choose $h>T_c$ so that restriction on labels commutes with multiplication
by characters of Swan conductor $<h$.
Its kernel below $h$ has order $p$ and cuts out a cyclic
extension of break $c$.
\end{lemma}
\begin{proof}
These conditions include the second alternative
of Proposition~\ref{path:step}, by \eqref{ds:reflection},
and the first alternative with $d>17c/12$.
Use $M,J$ for the fields of $f,G$ and $\Psi_M,\Psi_J$
for the characters of \eqref{cyc:scale}. Take
$h>T_c$, $h'=ph-(p-1)c$ and an interval of
available orders $u$ with $v=pu-(p-1)c$ satisfying
\begin{equation}\label{ds:windows}
 \begin{gathered}
   u+h<\ell,\quad 2u<B,\quad 2v<A,\qquad
   h<6u/7,\quad h'<2v/3,\\
   \max(v/2,ph'/(p-1))<t_0<\min(2v/3,v-c,A/2),\\
              u/2<\beta_1<\beta<\min(c,2u/3).
 \end{gathered}
\end{equation}
Indeed take $h$ near $T_c$ and $u$ just above $7h/6$.
At the limits in units of $c$,
\[
 h'=\frac{2(p-1)}{p-2},\quad
 v=\frac{(p-1)(p+12)}{6(p-2)},\quad
 u+h\le65/27<1+17/12 .
\]
In particular $2v<17p/12+1$ and
$2p/(p-2)<\min(2v/3,v-1)$. The choices satisfy
\eqref{ds:det} and $\mathcal L_u(t_0)=t_0$.
The strict comparisons at these orders are supplied
by Proposition~\ref{ds:mark}.

For a character $y$ of $M^\times$ of order $j$ at
most a little above $u$, write
\[
                 RT[y]=V[R_0(y)] .
\]
This uses Theorem~\ref{proj:main} at both references
and the order bound in \S\ref{ds:sec}, since
$\rho(j)<A/2$. We claim
\begin{equation}\label{ds:commonR}
          R_0(yx)=R_0(y)R_0(x)\qquad(\Sw x<h).
\end{equation}
Here and below we include $y=1$. When $j<h$ the
assertion gives multiplicativity on that subgroup.

To prove this, take available inductions arbitrarily
near $\ell$ from below, at orders $u_+$ with
$v_+=pu_+-(p-1)c$. Use the whole shell $G+\Pi_+$
and write $F_+$ for their upper monics. One has
\[
          u_+-j>h,\qquad v_+-\rho(j)>h',
              \qquad u_+>2h,\quad v_+>2h' .
\]
These follow from \eqref{ds:windows}, shrinking the
interval about $u$ as needed. Present $T[y]$ by a
single change $f+L$ and its restriction by $G+L'$.
A character $x$ acts here by multiplication of the
column scalar, transported by low representatives.
Indeed in \eqref{proj:monic} the residual line is
multiplied by $x$, and \eqref{proj:prime} gives this
action under transport through the gain $B-j$
(and likewise $A-\rho(j)$ below). This uses only the
strict comparison at the larger separation. Even if
$x$ alters the prescription at $j$, we keep the
coefficient for comparing at $u_+$. There its variation
is trivial on the weak part, as in the calculation
preceding \eqref{cyc:high}. For a comparison using
$F_+$ and one using another such monic, take the
quotient of these variations. The result above is
independent of $y$. In fact in evaluating $F_+$ at
the new column the terms of positive $f$-degree
gain at least $u_+-j$, and transport of low
coefficients loses no precision below $B-j$.
The corresponding gains below are $v_+-\rho(j)$ and
$A-\rho(j)$. Thus for
$R_0(yx)/R_0(y)$ the ratios of the arguments below
are exactly the ratios of the $\Pi_+$ on $J$, as
at $y=1$. They give all units and, using consecutive
$v_+$ avoiding $c$ modulo $p$, a prime. This proves
\eqref{ds:commonR} on fine grids and hence on every
grid by the descent following \eqref{cyc:high}.
The center on $K^\times$ is \eqref{cyc:center}.
By the same Clifford argument the kernel on $\Sw x<h$
is generated by a character $\delta$ of order $p$
and Swan conductor $c$, and \eqref{cyc:first} holds
for $L/M$ cut out by $\delta$.
\end{proof}

Fix now just one induction from $P=G+\Pi$ at $v$,
with upper monic $F_P$ at $u$. In \eqref{proj:monic}
let $L_P/M$ be the degree-$p$ field of the projected
entry with last variable $q_P$, corresponding to $f$
above. At $P$ the last variable is $-\Pi$ read on $J$.
The changes from the two actual fields to $L_P,J$ cost
at least $p(B-u),A-v$ respectively by
\eqref{proj:precision}, both strictly above $h'$.

\begin{lemma}[The logarithmic prescription]
The projected columns may be prescribed by
\eqref{ds:longlog}, with a common choice for each
column throughout the interval of inductions.
\end{lemma}
\begin{proof}
For the comparison put
$\mathcal L(z)=\sum_{i=1}^{p-1}(-1)^{i-1}z^i/i$.
On a single minimal coefficient $C_1$ of order $s_1$
over a field with character $\Lambda$ of conductor one
use the prescription
\begin{equation}\label{ds:longlog}
  \lambda(1+z)=\Lambda(\tr(C_1\mathcal L(z)))
                                  \qquad(\nu(z)>s_1/p)
\end{equation}
in ground units. For a line choose its coefficient
in this fashion. The truncated logarithm adds to
the stated precision, and the inverse exponential
has the same denominators invertible. For degree $p$
the proof of \eqref{cyc:quadratic} applies with
this polynomial. At the grade $i$ under correction
the change of multiplier has grade $\ge s_1$,
so only the linear term in that change can contribute.
All terms of degree $\ge p$ in the original increment
are invisible. This also proves tame compatibility
by the determinant logarithm on products of conjugates.

Take these choices for the projected upper induction,
the opposing lines $y$ and the lines below. For
example if $u_M$ is the last monomial of
\eqref{proj:add}, the coefficient above in conductor-one
coordinates is $q_P/u_M$, and that of the line of
monic $f+L$ is $-L/u_M$. The analogous pair below
is $-\Pi/u_J,-L'/u_J$. They have the quadratic
prescriptions of \eqref{ds:odd} in the ranges used
there. Indeed on matching multipliers of positive
grade $i$ the ratio to the projected operator in
\eqref{proj:prime} has grade at least $i+B-s_1$
for an upper order $s_1$ here. This lies in the
earlier strict part since $B>2s_1$. After removal
of the earlier action the remaining trace is
\eqref{proj:column}, including on the square.
Replacing a matched power in this trace costs at
least $B-s_1>s_1$. The same argument uses $A$
on the other side. Thus the quadratic rules may
be read in either field on $3i>s_1$. In the
bounded-degree argument of \S\ref{ds:linear} the
low polynomials $L$ still range over entire shells since
every indicated coefficient of a line admits
\eqref{ds:longlog}, and its scalar extends from that
group. The choices for a given column can be kept
for every induction in the interval.
\end{proof}

\subsection{The comparison on shifts}

\begin{lemma}[Comparison on shifts]
There is a comparison of shifts $r_P:L_P\to J$
fixing $F$ through precision strictly above $h'$.
It carries restriction to the norm on the column
arguments as in \eqref{ds:norm}.
\end{lemma}
\begin{proof}
By \eqref{ds:odd} and \S\ref{ds:linear} there is
a comparison of shifts
\begin{equation}\label{ds:ident}
                 r_P:L_P\longrightarrow J
\end{equation}
fixing $F$ through a precision strictly above $h'$.
We spell out the passage from the ideal calculation.
Take $b_0$ in \eqref{ds:linear2} just below $t_0$
and $H_*=t_0$, so $b_1$ can exceed $h'$ by
\eqref{ds:windows}. On the high ideal
$A_0(z)=\Phi(1+z)-1$ preserves lower bounds on grades,
by \eqref{ds:bound} since $\mathcal L_u(t)=t$
through $t_0$. It is additive and ground linear
by \eqref{ds:linear1}, and is multiplicative by
expanding $A_0(z+w+zw)$. It fixes the positive
ground scalars there. Take a positive ground grade
$\delta_1$ small compared with the surplus, with
the entire ideal from that grade in this domain,
and a ground scalar $s_1$ of grade $\delta_1$.
On integral elements take $A_0(s_1 z)/s_1$.
Multiplying back by $s_1^2$ proves multiplicativity
through $b_1-2\delta_1$, and this extension agrees
with $A_0$ on the ideal. It carries units to units
by the inverse identity and a prime to a prime by
taking the $pD$-th power, equal to a ground prime
times a unit. The grade of a ground prime in original
units is arbitrarily small on a sufficiently fine
grid. Successive digits now give bijectivity.
Use powers of the image prime to extend to shifts,
factoring out a common power before addition.
This costs at most the grade of a ground prime to
keep the map fixed on the ground. The two comparisons
of powers just given yield \eqref{ds:ident} with
strict surplus.

Take actual columns $f+L$ at $j<u$ with $p(u-j)$
above the ideal threshold but smaller than the
surplus. Dividing \eqref{ds:odd} by the identity
for the original column gives
\begin{equation}\label{ds:arg}
        r_P(L/q_P)=-L'/\Pi,\qquad
                   r_P(1+L/q_P)=1-L'/\Pi
\end{equation}
through relative precision above $h'$. Here the
first equality uses the loss $p(u-j)$ on passing
to relative precision. Use also a second induction
at a slightly higher detector order. Common shells
below both give the same inclusion $\iota$ of $M$
by ratios, since one shell gives all units and two
consecutive shells give a prime. In particular
$r_P(q_P)/(-\Pi)=\iota(L)/L'$ is independent of
this choice. Apply the second induction to the
intervening shell just above $u$. This proves
\eqref{ds:arg} on that shell too. In the sum there
the term of negative valuation dominates.

We next show
\begin{equation}\label{ds:norm}
   (R_0(x)\circ r_P)(1+L/q_P)
       =(x\circ\Nr_{L_P/M})(1+L/q_P)
                                 \qquad (\Sw x<h).
\end{equation}
Since the two separations are below the respective
halves we can do the entire variation on the
projected fields. This will allow the larger range
\eqref{ds:long}. At the column of $y$ compare
the factor against $yx^i$ with that against $y$,
in the dual position, for $i=0,\ldots,p-1$.
The projected lower variation is by $R_0(x)^i$
by \eqref{ds:commonR}. Choose integral weights
with moments in degrees $0,\ldots,p-1$ all zero
except the first, which is prime to $p$. These
exist by the Vandermonde determinant. Use the same
weights on both sides and also at $y=1$.

Here is the calculation. In conductor-one coordinates
let $C_1$ be the coefficient of the fixed entry of
degree $m_1=p$ or $1$, $Y$ that of the line $y$
or $R_0(y)$, and $H$ that of $x$ or $R_0(x)$.
Write $Z_1=H(C_1-Y)^{-1}$. In the upper field
$\nu(Z_1)\ge\max(u,j)-h$ and in the lower field
$\nu(Z_1)\ge\max(v,\rho(j))-h'$. In particular
$p\nu(Z_1)$ exceeds the larger order. Use $Y+iH$
for the varied line, and use zero for a tame
coefficient. The change of the determinant argument
in \eqref{pair:central} is $\det(1-iZ_1)$.
The old scalar and line give the additive terms
\[
    -\tr(C_1\mathcal L(-iZ_1))
       +Y\tr\mathcal L(-iZ_1)-m_1 iH .
\]
The linear term vanishes and all nonlinear terms
are removed by the weights. For the varying character
on the changed determinant the additional phase
$iH\tr\mathcal L(-iZ_1)$ starts in
degree two, with the term of degree $p$ invisible
since $(p-1)\nu(Z_1)$ exceeds its order.
These formulas use \eqref{ds:longlog}, the determinant
identity for the logarithm modulo degree $p$, and
the fact that $j\ne u$. Thus the initial and
valuation do not change, also on the exterior shell.
What remains is evaluation of the varying character
on $\det(C_1-Y)$ to the first moment, with the fixed
additive scale. Divide by the result at $y=1$.
The ratios of determinants are
$\Nr_{L_P/M}(1+L/q_P)$ and $1-L'/\Pi$.
For tame and unramified variations the ordinary
formula gives the unpowered equality already.
After removing such a character the comparison
has $p$-power order by multiplicativity and the
center identity. This proves \eqref{ds:norm} by
\eqref{ds:arg}.
\end{proof}

\subsection{Generation and return}

\begin{proposition}[The strict row on a long interval]
Under \eqref{ds:long}, the strict comparison holds
for $X$.
\end{proposition}
\begin{proof}
Choose the induction on a sufficiently fine
intermediate grid with $pu\equiv1\bmod p$ in
its integral grades. Use the entire shell at
$p(u-j)=1$ and also one just above $u$. On a
further grid keep the old induction and take the
ideal threshold and scalar losses smaller than
these gaps. A sufficiently large unramified
extension is made already on the intermediate
grid. The old monics and the line prescriptions
transport as above. In \eqref{ds:arg} one old
prime $L_0/q_P$ maps to the old prime $-L'_0/\Pi$
through the working precision. Hence by residue
expansion the comparison restricts to the
intermediate fields, with its inverse. The
calculation for \eqref{ds:norm} can be made there
directly on these old monics.

Put $Z_1=L_0/q_P$. The shifts $1+aZ_1$ for units
$a$ of $M$ generate principal units through every
finite precision. Indeed for grade $i\ge1$ take
$1\le n\le p$ with $i\equiv n\bmod p$ and take $n$
parameters in $M$ of $L_P$-grades $0,\ldots,0,i-n$.
Take the alternating product of $1+aZ_1$ with
$a$ a background unit plus the sums of parameters
over subsets. Choose the background so all these
$a$ are units. By \eqref{cyc:difference} the
initial of the product after subtracting one is
$(-1)^{n-1}(n-1)!$ times the product of the
parameters times $Z_1^n$. This gives the entire
grade. Thus we can use the full precision of
$x\circ\Nr_{L_P/M}$ before knowing the different
of this field. The characters agree on $F^\times$
by \eqref{cyc:center} and the ground identity.
The exterior shell supplies a valuation prime
to $pD$, completing generation. It follows that
\eqref{ds:norm} holds on the full group of shifts.
In particular $\delta$ kills the norm group, so
$L_P=L$ by reciprocity and the degree. Thus
\[
               R_0(x)\circ r_P=x\circ\Nr_{L/M}
                                 \qquad(\Sw x<h)
\]
and the right side has conductor in the asserted
range by the cyclic break.

For clarity we give the precise part of
\S\ref{cyc:sec} needed to finish this argument.
Uniqueness on strict subintervals up to cyclic
conjugation follows from the norm calculation
preceding \eqref{cyc:orbit}. The loss of at most
$p$ integral grades fits inside the strict surplus.
Thus the same prime-to-$p$ Galois descent gives
a compatible comparison $U:L\to J$ on those
extensions. One may choose the intermediate grids
with indices powers of two and arbitrary sufficiently
large unramified part of degree a power of two.
The congruence on $pu$ was imposed on the order
chosen on the grid, not on the grid index. The
cyclic field descends since the kernel is generated
by the transported $\delta$. On the additive window
the two characters have the same conductor exponent
$1-pA_T-(p-1)c$ by \eqref{cyc:scale}. Write the
transport of $\Psi_J$ as $\Psi_L(z_0\,\cdot)$.
By \eqref{cyc:first}, $(x\circ\Nr_{L/M})(z_0)=1$
for all the indicated $x$.

Use every character $\xi$ on $J$ of order $n$ with
\[
       pT_c-(p-1)c<n<h',\qquad p\nmid n-c .
\]
The corresponding induction is available by
Proposition~\ref{ds:mark}. Projection gives
\eqref{cyc:column} and \eqref{cyc:det} with
$E=M$, $F_0=R_0$. By the norm identity the
factors of the projected entry and of
$\Ind_{W_L}^{W_M}(\xi\circ U)$ against all these
lines $x$ are proportional, with constant given
by the value at $z_0$ or its inverse. The proof of
\eqref{cyc:orbit} applies without any generic order
below this interval. In detail Lemma~\ref{cyc:short}
on arbitrarily large indices identifies the wild
classes, the determinants agree on the residue
lifts, and two consecutive line orders above
$(n+(p-1)c)/p$ and below $h$ give constant one.
The exponent at the trivial line then removes
the remaining unramified twist. Varying $\xi$
through the whole shell makes the additive
characters agree through $n$. Lastly use two
consecutive such $n$ beyond any required interior
precision. The comparison of the lifted old
orbits at the end of the proof of
Theorem~\ref{cyc:main} identifies the comparison
on every tame testing field, including residue
degrees divisible by $p$. Its hypotheses here are
the ground identity, the two orbit identities
for the lifted old entries, and the common cyclic
break $c$. This obtains both the norm and additive
identities below $h'$ on all those fields.

Write $C=V[\xi_C]$, with $\Sw\xi_C=v_g<h'$.
Use the degree-$p$ partner over $M$ of
$\Ind_{W_L}^{W_M}(\xi_C\circ U)$ and lift it
over $\widehat T$ by Theorem~\ref{proj:main}.
The Swan conductor over $M$ is
$v_g+(p-1)c=pg$, prime to $p$, giving total
wildness. The center on $F^\times$ is
$(\det T)^p\xi_C|_{F^\times}=\det X$ by transfer.
For $T[x]$ with $\Sw x<h$, the full comparison
is the equality of the Tate factors of
$\xi_C/R_0(x)$ and
$(\xi_C\circ U)/(x\circ\Nr_{L/M})$ by the two
identifications just proved, followed by odd
cyclic induction. These are all smaller tests
of order $<h$ by degree divisibility. For the
rest apply the last paragraph of the proof of
Proposition~\ref{ds:strip}, with the two intervals
between $T_c$ and $h$. This proves the strict
row under \eqref{ds:long}.
\end{proof}

\subsection{The preceding coefficient fields}
\label{ds:preceding}

\begin{lemma}[Bounds on the earlier fields]
In the first alternative of \eqref{ds:first}, suppose
$d\le 17c/12$. Then \eqref{ds:shortbound} holds in
units with $c=1$. For $2a<b$ the ordinary comparison
\eqref{fs:comparison} applies over the earlier fields.
\end{lemma}
\begin{proof}
It remains to treat the first alternative
\eqref{ds:first} with $d\le17c/12$. We shall use
the elementary calculation of \S\ref{fs:lines}
below, and specify the changes needed when the
field there is replaced by a projected field.
In particular the calculation involves only the
first variation of a substitution on that field.
The reason for the choice of six in
\eqref{ds:windows} is to remove higher terms
from the change at the preceding cut. In fact on
the part with $Q=p$ the inequality $3a\ge2b$
would imply $(p+2)d\ge(2p-1)c$ by
\eqref{ds:reflection}, up to arbitrarily small
loss. This is strictly inside \eqref{ds:long}.
Thus even when a fourth degree term in that
change could be visible, the calculation
\eqref{ds:longlog} already gives the answer
without changing coordinates at the preceding
cut. In the part treated here two substitutions
will have gain greater than the full working
order. We check below the separate inequalities
for the derivative and determinant on this
smaller range.

Use units in which $c=1$ for inequalities. In
\eqref{ds:movedmark} the inequalities involving
the first marks or the functions of $T,W$ may
first be taken at the limit and used with arbitrarily
small loss. Write $\gamma,\tau,t$ as in
\S\ref{ds:change}, for the original entry.
We have
\begin{equation}\label{ds:shortbound}
 \begin{gathered}
  1-1/p\le d\le17/12,\qquad
  Qr=B-d\ge Q+1-d,\quad
  \gamma\le1+2/(p(p-2)),\\
                 H_1(\tau)\ge\tau,\qquad
       P(\tau)\le B/Q,\qquad r\le e\tau\le e\gamma .
 \end{gathered}
\end{equation}
Indeed $p(\ell-g)\ge(p-1)b_0$ by
\eqref{ds:deltabound}, and \eqref{ds:reflection}
gives the second inequality. For $\tau=t$ use
$H_1(t)=v_*\ge\tau$ by \eqref{pf:initial},
and for $\tau=b_0$ use the argument preceding
\eqref{ds:reflection}. The bound on $P(\tau)$
follows by \eqref{rf:prod}. Up to $\tau$ the
commutant on $T\otimes W^\vee$ is commutative by
\eqref{rf:dual}. Thus $e_W\le e$ there, and
$m_1\le\tau$ gives the last bound. For the displaced
steps use $r\to P(b_0)$ and $k\to b_0$.

Take $w>a$ sufficiently close to $a$ and put
$l=pw-(p-1)d$. We have
\[
       2l<B,\qquad 2v_g<A,\qquad
               v_I(p)=v_M(p)=Dv_F(p)>B/2
\]
where $I/K$ and $M/F$ are the coefficient fields
at $Z$ and $Y_0$ respectively. In fact $l$ tends
to $d+1$, $v_g\le 2(p-1)/(p-2)$ and $A=pd+1$.
The cyclic break bound gives $Dv_F(p)\ge(p-1)Nk$,
and $B\le D\gamma+17/12$ with $k\ge1$ at the limit.

If $2a<b$, require $2w<b$. This includes $Q\ge p^2$,
since $Qr/p>d+2/p$ then. In this case the ordinary
comparison in \S\ref{fs:sec} for $N>1$ applies.
Indeed its only order hypotheses are
\eqref{fs:orders}, the two halves and availability
of the upper shell just below $B$ with restricted
orders just below $b$. Here $B_Z\ge b$ and the
order rules after \eqref{ds:first} apply throughout
$d<t'<b$, not just near $a$. For $t'\le d$ the
induction has order at most $d$ by the upper
bound on the conjugate comparisons. In both
cases each constituent has degree divisible by $D$
since its order is below $B$. To see the latter
also if the induction splits on wild inertia,
the restricted blocks of $Y_0$ are the conjugates
of $\mu Z$. On restriction of the induced tensor,
each block comparison has the same upper bound
and $\epsilon Y_0=Y_0$. Equivalently the wild
constituents of a split induction are permuted by
the cyclic twists and by Frobenius, both preserving
the order at $Y_0$. Thus all the inductions of
degree-$N$ columns in this range are totally wild,
and their adjoint Swan conductor is $A_T$.
This gives conjugate distances $d$ for every such
column by the adjoint formula. The proof of
\eqref{fs:comparison} in the ordinary case therefore
applies with these $I,M$. We give the common
conclusion below.
\end{proof}

\subsection{A bound on the actual cut}

\begin{lemma}[The cut at the preceding reference]
Suppose $2a\ge b$, so $Q=p$, $N=e$. Then
\begin{equation}\label{ds:earlier}
                         B_Z>2b .
\end{equation}
\end{lemma}
\begin{proof}
Here $G_1=B/p=r+d/p$. By \eqref{ds:shortbound}
we can use the strict bounds
\[
        0.96<r\le d+2/p<1.61,\qquad
                      G_1<1.75,\qquad b<3.04.
\]
Indeed $1-5/(12p)>0.96$. We still prove all
bounds with strict surplus at a limiting displacement.
Write $W_2$ for a primitive test of $W$,
$n=e/d_{W_2}$, $B_1=B_W$, $M_1=B_1-G_1$.
Use
\[
 H_2=H_{W\otimes W_2^\vee},\quad F_2=H_2\circ H_1,
 \quad V_2=nJ_{W_2},\qquad \kappa=K_W
\]
where $\kappa$ is the first mark of $W$.
Write $m_2$ for the onset of the twist
intertwiners on $W_2$, $r_2=J_{W_2}(m_2)$.
From the iteration in \S\ref{path:sec} and
\eqref{rf:prod} we have
\begin{align}
 (B_Z-b)/p&=M_1-\max(0,nr_2-r),\label{ds:actual}\\
 P(H_2(z))&=B_1-V_2(z),\qquad
       V_2(F_2(z))=M_1+J_T(z)/p .\nonumber
\end{align}
In fact $Z$ has the same first smaller test as
$W|_{W_K}/\mu$ by their equal degrees at the
scalar disagreement. The cut for this restriction
is $p(B_1-\max(0,nr_2-r))-(p-1)r$ and
$b=pG_1-(p-1)r$.

One has
\[
                   m_2\le\max(m_1,F_2(k)).
\]
For a noncritical point $z$ above this maximum
but below $k$, take $k_1>k$ sufficiently close
that $F_2(k_1)<z$. The intertwiner on $W$ at $z$
lies in $E_W(k_1)$. Projecting \eqref{rf:dual}
for $T\otimes W^\vee$ to the second factor, and
using transpose and inversion, places this space
in the span of the $W(h_1)$ at group index
$H_1(k_1)$. The matrices
$W(h_1)\otimes W_2^\vee(h_1)$ commute with the
group at $z$ by \eqref{rf:dual}. Thus each pair of
matrices on $W,W_2$ transforms by the same character
there. Projection to the given character produces
a nonzero intertwiner on $W_2$. This proves the
bound. In the limiting displacement one may also
use $m_2=m_1=k$ off the adjoint jumps.
Since $k\le v_*$ on the chosen step we obtain
\begin{equation}\label{ds:actualmin}
 (B_Z-b)/p\ge\min\{M_1,\ P(H_2(m_1))+r-G_1,\
                                      r-\gamma/p\}.
\end{equation}

We give a short reflection argument for the middle
term. If $\kappa\ge\tau$, $e_W=1$ up to $\tau$
and $H_2(\tau)\ge\tau$ by \eqref{rf:prod}.
Otherwise $P(\tau)\ge\kappa+p(\tau-\kappa)$,
so
\[
            \kappa\ge (p\tau-G_1)/(p-1)>0.92 .
\]
We claim $H_2(\tau)\ge\kappa$ in this case.
Otherwise $H_1(z)\ge\tau$ through $\tau$ gives
$F_2(z)<\kappa$ throughout $[\kappa,\tau]$.
At every jump $z$ of $e_W$ there with $z<\tau$,
projecting as above from a point just after $z$
shows that $E_W(z+)$ is spanned inside the sum
of the character spaces for conjugation by the
group at $z$, with the same characters occurring
on invertible matrices on $W_2$. More explicitly
the spanning matrices $W(h_1)$ and $W_2(h_1)$
are eigenvectors under this group with common
characters. Keep only the characters trivial
just after $z$. Each retained character has an
invertible representative on either side, so its
multiplicity is the dimension of the invariant
space, by multiplication by this representative.
Thus
\[
            e_W(z+)/e_W(z)\le e_{W_2}(z+)/e_{W_2}(z).
\]
Starting with $e_W(\kappa)=1$ gives
$e_W\le e_{W_2}$ up to $\tau$. But
$e_W/(n e_{W_2})$ has product one at two points
exchanged by $H_2$, by differentiating
\eqref{rf:prod} and using involutivity. A nonempty
interval $(H_2(\tau),\tau)$ is therefore impossible.
This proves the claim.

Put $\kappa_0=\min(\tau,\kappa)>0.92$. We have
$P(H_2(m_1))\ge\kappa_0$. Also
$H_2(\kappa_0)\ge\kappa_0$ gives
$B_1\ge(n+1)\kappa_0$. In \eqref{ds:actualmin}
the three bounds are consequently at least
\[
        (p+1)\kappa_0-G_1,\qquad
                 \kappa_0-d/p,\qquad r-\gamma/p
\]
respectively. All exceed $b/p$. This proves
\eqref{ds:earlier}, also under sufficiently small
displacement by continuity of the bounds in
\eqref{ds:actual}.
\end{proof}

\subsection{Conjugation on the projected field}

Continue with $2a\ge b$. We use \eqref{ds:earlier}
to project at $Z$ for the entire open range below $b$.
In this paragraph a conjugate on the lower side
means
\[
                P\longmapsto \mu^{-1}(\mu P)^\sigma
\]
for a generator $\sigma$ of $\Gal(K/F)$, using
pullback on multiplicative arguments. Use the
additive character
\[
 \Psi_I=\psi_K^0\ell_I(b_K^{-N}\,\cdot)
                 =\Lambda_I(\zeta_I\,\cdot),\qquad
         v_I(\zeta_I)=A_Z+N^2(p-1)k ,
\]
where $\Lambda_I$ has conductor one. The scale
is obtained as in \eqref{cyc:scale}. Denote the
label of the conjugate of $Z$ by $\delta_0$.

\begin{lemma}[Conjugation on labels]
Its order is $d$. The effect on any label $x$
of order $<b$ is
\begin{equation}\label{ds:aut}
                         x\longmapsto\delta_0(x\circ S)
\end{equation}
for an automorphism $S$ of shifts on $I$ below $b$,
respecting $\Psi_I$ on this window and acting by
$\sigma$ on $K$ there. In particular it fixes $F$.
\end{lemma}
\begin{proof}
The action preserves the ball since $d<b$.
On dividing by $\delta_0$ we have a bijection
fixing one, preserving all the Tate factors of
quotients by Theorem~\ref{proj:main}. The latter
uses the invariance of $\psi_F\circ\Tr_{K/F}$
and the cancellation of $\mu$. The bijection
commutes with tame lifts, transport and multiplication
by tame characters since $\sigma$ fixes ground
initials, also after extension from $F$. Its
restriction on characters to $K^\times$ is
pullback by $\sigma$ by determinants. Thus it
preserves $p$-power order, using totality and the
$p$-power degree. All tame extensions of $K$
are included by \S\ref{ram:tests}. Theorem~\ref{isom:fixed}
applies by (ii), since $v_I(p)\ge(p-1)Nk>2b$.
Duality gives the asserted ground restriction.

Write $S\pi/\pi=1+\lambda$ for a prime $\pi$ of $I$.
We have
\begin{equation}\label{ds:displ}
                           v_I(\lambda)\ge b-d=r
\end{equation}
at the available precision. In fact all the
induced degree-$N$ columns below $b$ have conjugate
distance $d$ as proved above. Hence $(x\circ S)/x$
has order at most $d$ for every $x$ there.
Consequently $S$ fixes all principal units above
$d$ through the precision below $b$. On a fine
tame grid apply this to $1+\pi_1^i$ with $\pi_1$
a new prime and $i$ prime to $p$ just above the
scaled $d$. The initial of the prime is fixed
since $S$ fixes the ground and the degree is a
power of $p$. The first change on that unit has
grade $i$ plus the first displacement of the
prime if visible. The asserted bound follows
on refining, since taking tame roots preserves
the first relative displacement in original
units. The same proof works over every testing
field.
\end{proof}

\begin{lemma}[Conjugation of the projected pairs]
For $2a\ge b$ replacing $x$ by $\delta_0(x\circ S)$ preserves
the $\gamma$-factor of the projected pair with $P_\xi$. The truncated substitution suffices for
the determinant and Tate factor comparisons in
\S\ref{fs:lines}.
\end{lemma}
\begin{proof}
Take $w>a$ close enough to $a$ that
\eqref{fs:room} below holds with $r$ in place
of the displacement bound $k$ there, and $I$ in
place of $K$. In fact at $a=d+1/p$ the needed
strict inequalities follow from
\[
          d+5/p<2r,\qquad d+2<(p-1)r,\qquad
                      d>2/p .
\]
For the first use $17/12+5/11<1.92$. We also
have $w<3d/2$ and the upper half already proved.
Thus $b=d+r$, $B=d+pr$, and the substitution of
\S\ref{fs:lines} can be used with the following
precise interpretations.

\begin{enumerate}
\item In \eqref{fs:euler}--\eqref{fs:translation}
use $S,\delta_0,\Lambda_I$ and the lower bound
$r$ of \eqref{ds:displ}. The Euler derivative
uses Laurent digits of $\pi$ on $I$.
The formula for $S$ is through the smaller of
the available precision and relative grade
$2r$, sufficient since $2w-d<\min(b,2r)$.
Indeed expansion of $(1+\lambda)^i$ at every
digit gives the indicated linear term and this
error, and one may lift $\lambda$ arbitrarily
from the comparison. In the correction the
loss beyond the grade of this error is at most
$2w-d$. Thus the correction on $F^\times$ is
one directly since $S$ fixes these shifts.
This also proves independence of the lift of
$\lambda$ and compatibility on the tame grids.
Formula \eqref{fs:translation} now follows by
the same cancellation of the mixed term with
$x(Sz/z)$. In particular the translated character
has order $p$ since the operation in
\eqref{ds:aut} has order $p$.
Use $\Ind(\mu Z_x)$ for the induced column at
the relabeled argument $\bar x$.

\item Use $\Psi_I,\zeta_I$ in the calculation of
Lemma~\ref{fs:hom}. For a column $Y_\xi$ at $Y_0$
of order $j>d$, $p\nmid j-d$, $j<B$, project
$RY_\xi$ at $Z$ and take the arithmetic inverse
in degree $p$ on $I$. Write $P_\xi$ for this
projected entry here. Its order is
$s_0=d+(j-d)/p<b$. For every line $x$ on $I$
below $b$,
\begin{equation}\label{ds:column}
 \gamma_I(P_\xi,x,\Psi_I)
       =\gamma_I(P_\xi,\delta_0(x\circ S),\Psi_I)
\end{equation}
by conjugation of the original pair, since
$RY_\xi$ is fixed by that operation. This is
the conjugation identity needed in \eqref{fs:det}.

To check its use with a truncated $S$, write $H$
for the coefficient of $\delta_0$ and
$\alpha=\zeta_I/S^{-1}\zeta_I$.
On coefficients of lines the rule is
$Y\mapsto\alpha S^{-1}Y$, since
$\Lambda_I(Sz)=\Lambda_I(\alpha z)$ on the
necessary window. This follows by applying the
additive identity for $\Psi_I$ after multiplication
by $S^{-1}(\zeta_I)^{-1}$. In \eqref{ds:column}
move $\delta_0$ to the first entry on the right.
For tests $y=x\circ S$, one therefore compares
$P_\xi\delta_0^{-1}$ against $y$ with $P_\xi$
against $y\circ S^{-1}$. The argument of linear
variation in \eqref{fs:det} on the first side
is the signed monic $J(Y+H)$, with the common
scale $\zeta_I^{-p}$. On the second side it is
the signed monic at $S(Y/\alpha)$ with that scale,
pulled back by $S^{-1}$. This gives exactly
$\alpha^p J^{S^{-1}}(Y/\alpha)$ after removal
of the scale. The weighted calculation only
evaluates $S$ on shifts with relative precision
$<s_0$, since the test orders are strictly below
$s_0$ and every determinant attains its weight.
Thus \eqref{fs:det} through its stated range
requires no field automorphism lifting $S$.
In particular \eqref{fs:derivative} holds on
the high shell near $b$ because $2w-d<(p-1)b/p$.
The high probe comparison is \eqref{proj:eps}
over $I$ with the displayed scale. This proves
the asserted homomorphism by the rest of
Lemma~\ref{fs:hom}.

\item For the columns of orders $d<j<l$, $p\nmid j-d$,
use the same $P_\xi$, and for the source use the
projection of $C$ at $Z$, of slope $a$. The gain
\eqref{fs:gain} for the columns follows from
\eqref{fs:det} just proved. For the source one
can use the projected monic of $V$ since
$S(C,V)=A_V+v_g$ and
$A_V=p^2 A_Z+(p-1)A$ by \eqref{rk:rec}.
Its order of change in the projected field of
degree $p$ is $v_g<A/2$ by \eqref{proj:S}.
This is precisely the common monic case in the
proof of \eqref{fs:gain}. The change
\eqref{fs:change} and both comparisons of
\eqref{fs:comparison} now take place over $I$
with these projected entries. All product errors
there are measured from the least input grade
and use only $2(b-w)>w$ and the gains
\eqref{fs:gain}. In particular they apply at
a common symbol after taking the difference of
the monics. The scalar on $I^\times$ of each
changed degree-$p$ entry is unchanged, including
on $\zeta_I$. Thus by \eqref{proj:center} the
determinant on $K^\times$ of the changed entry
for $RY_\xi$ is still $\det(RY_\xi)/(\det Z)^p$,
and similarly for $C$. For the Mackey calculation
of \eqref{fs:tate} apply \eqref{proj:eps} at $Z$
to the pairs of lines in \eqref{ds:aut}. The
sum of the linear and quadratic terms vanishes
as there, now with $\zeta_I$ in place of $\zeta$.
\end{enumerate}
\end{proof}

\subsection{The common conclusion over the two earlier fields}

\begin{proposition}[The strict row on a short interval]
Under \eqref{ds:first} with $d\le17c/12$ the
strict comparison holds for $X$.
\end{proposition}
\begin{proof}
Thus in both cases of \S\ref{ds:preceding} we have
the two identities \eqref{fs:tate} and
\eqref{fs:column} below, with $\Psi_I$ as above.
In the ordinary case use the original projected
entries, in the other case their changes by
\eqref{fs:change}. To specify the dependence on
the next section, only the calculations beginning
at \S\ref{fs:lines} enter here. They are independent
of the high comparison at a line and of the result
of the present section. The needed hypotheses for
\eqref{fs:shift} are the high shell, the kernel
of order $p$ at $d$, the generic columns
$d<j<l$ with $p\nmid j-d$, the two identities
on all grids, and the common upper bound $l$
below both absolute ramification indices.
The last holds because $l<B/2<v_I(p)=v_M(p)$.
The additive characters have exponents $1-A_T$
on $M$ and on the cyclic field $L/I$ of the
kernel by
\[
          A_T=p(A_Z+N^2(p-1)k)+(p-1)d .
\]
We therefore obtain \eqref{fs:shift} and
\eqref{fs:ground}, including their prime and
ground conventions.

For clarity, take $\xi_T$ to be the label of $T$
at $Y_0$ and $\tau_C$ the resulting entry of
degree $p$ over $I$. By \eqref{fs:comparison}
at $T$, the representation
$\Omega=\tau_C|_{W_L}(\xi_T\circ U)^{-1}$
has Swan conductor
\[
             (p-1)A+v_g-p(p-1)d=pg .
\]
As in the argument following \eqref{fs:ground},
if there were $p$ conjugate lines on wild inertia
one distance from $\xi_T\circ U$ would exceed $c$.
They would all equal that distance since the
nonidentity conjugate distances of this last line
are $c$. This contradicts the denominator of $g$.
Consequently transfer to $M$ by the indicated
comparison of triples gives an actual degree-$p$
entry $\Omega_M$. Lift the partner of
$\Omega_M\xi_T$ over $\widehat Y_0$. Its center
at $z\in F^\times$ equals
\[
             (\det Y_0(z))^p\,\det C(z)\det Z(z)^{-p}
                        =\det X(z)
\]
by \eqref{fs:ground} and the projected determinant.
Projection, \eqref{fs:comparison}, cyclic induction
and Lemma~\ref{tr:eps} give the required factors
against all $Y_\xi$ at the generic orders. This
includes the full shell at $\ell$, since
$\ell-d=c$. For every other order use the second
calculation after Proposition~\ref{intp:reverse},
as following \eqref{fs:ground}. Its hypotheses
were checked after \eqref{ds:first} and in
\S\ref{ds:preceding}. In particular the two
lower slots use the actual cut $B_Z$ in the
valuation congruence. The upper slots $2B,3B$
avoid $d$ modulo $p$ since $B\equiv d$ and
$p\nmid B$. For the outer test the split
presentation agrees with $T$ through the departure
at $\ell$, by \eqref{proj:monic}. Thus the
comparison of the exponent and tame argument is
the one against $T$ to power $p$, as on the
arithmetic side. Theorem~\ref{ret:primary}
completes the comparison.
\end{proof}

\begin{theorem}[A nonlinear preceding test]\label{ds:strict}
Assume the mixed characteristic induction hypothesis
through $m/p$. If the primitive test $T$ for $X$
has degree $D>1$, the common restriction above
$s(X,T)$ is scalar, and the preceding primitive
test $W$ has degree $e>1$, then
$\mathcal R_F(X)\ne\varnothing$.
\end{theorem}
\begin{proof}
For $q>p$ apply Proposition~\ref{ds:higher}
with Proposition~\ref{path:step}. For $q=p$
the construction through \S\ref{ds:change}
gives the assertion above $T_{b_0}$. At the
remaining orders use \eqref{ds:long} or the
two preceding fields. On a displaced step use
these results for each nonzero displacement,
then the return rule of \S\ref{ds:change}.
In every case remove the preparation by
Corollary~\ref{ssep:prepared}. No equal-degree
comparison at $m$ enters the argument.
\end{proof}

\section{A line before the scalar test}\label{fs:sec}

We keep the induction hypothesis of \S\ref{rk:sec}. Suppose
the common restriction for $X,T$ is scalar, $D=d_T>1$,
and a primitive test for $T$ is a line. Divide by this line.
In the notation of Lemma~\ref{rk:cut} and
\eqref{rk:chain} we have
\[
        B=\Sw T,\quad t=B/D,\qquad
        A_T=(D-1)B,\qquad g=D^2s-A_T<B .
\]
We give the specialization of the cyclic construction to this
case. In the short range for $D=p$ the smaller coefficient
field is just the cyclic field. We shall calculate the change
of characters on that field, including the value on a prime.

\subsection{The two references}
Choose a cyclic step of $X$ after preparation. We use $k$ for
its break, $K$ for its field, $R=(p-1)k$ and
$c=S(T\epsilon,T)-A_T$. In the first alternative of
Proposition~\ref{path:step} put
\begin{equation}\label{fs:data}
 \begin{gathered}
 N=D/p,\qquad d=B-Dk,\qquad b=d+Nk,\qquad
 \ell=d+c,\qquad a=d+c/p,\\
 V=T|_{W_K}/\mu,\qquad X=\Ind_{W_K}^{W_F}(\mu C),\\
 A=B_V=pa,\qquad v=a_V(C)=pg-(p-1)c .
 \end{gathered}
\end{equation}

\begin{lemma}[The two references]
In the line case the first alternative of
Proposition~\ref{path:step} applies and gives \eqref{fs:data}.
For $q>p$ the strict row follows.
\end{lemma}
\begin{proof}
The twist distance of the line is $k$ and the second
alternative is impossible by rank. In particular $0<c<Dk$,
$0<c<g<\ell<B$, $p\nmid c$, and $d>0$ since $k<s<t$.
For $N>1$ take $\mu=1$ and let $Z$ be a primitive test of
$V$ as there. For $N=1$ take $\mu$ equal to the line test
before dividing and put $Z=1$. Write
\[
                    Y_0=\Ind_{W_K}^{W_F}(\mu Z).
\]
It has the primitive comparison with $T$ at $\ell$,
slope $B/D$, adjoint $A_T$ and last cut $B$.
Moreover $\mu Z$ has slope $pt-R=b/N$. Thus
$A_Z=(N-1)b$, and $B_Z=b$ for $N>1$ since $p\nmid b$
in this case. For $N=1$ its cut is infinite. By subtracting
the adjoints in \eqref{ram:adj} all nonidentity conjugate
orders at $\mu Z$ are $d$. They are equal by the
ultrametric on a cyclic orbit of prime order.

We detail the rank checks on the two sets of probes.
At $T,V$ all conditions of \eqref{ds:data} hold with
the displayed $A,v$. In particular when $q>p$ the
generic inductions have degree $pD\le m/p$, and the
congruences of the last two low slots at $V$ are
$2c,3c$ modulo $p$ on the working grid. Even for $N=1$
this reference $V$ has degree $p$. Thus Proposition~\ref{ds:higher} gives the strict row for $q>p$.
\end{proof}

\begin{lemma}[Orders of induced changes]
Suppose now $q=p$. At $Y_0,Z$ the two orders correspond by
\begin{equation}\label{fs:orders}
           j=pw-(p-1)d,\qquad d<w<b .
\end{equation}
\end{lemma}
\begin{proof}
A degree-$N$ change at $w$ from $Z$, multiplied by
$\mu$, has order $w$ at all conjugates of $\mu Z$. It has
slope $b/N$, also when $N=1$, since its change has strictly
smaller slope in that case. Its induction has sole slope
$B/D$ by the subgroup formula, giving purity by its
denominator. Its adjoint is $A_T$, so the conjugate distances
below remain $d$. Equivalently, for a line, conjugating a
change of order $w$ gives a quotient of order at most
$\max(0,w-k)<d$. Conversely the weighted mean of the orders
at $Z$ on restricting and dividing by $\mu$ is given by
\eqref{fs:orders}, by the second rank calculation after
Proposition~\ref{intp:reverse}. If one exceeds $d$ they
all equal that mean. For degree $D$ and $p\nmid j-d$
there can be no splitting, since the order at degree $N$
would be nonintegral. This includes a putative orbit over
an unramified extension. For all these calculations
\[
             A_T+j=p(A_Z+N^2R+w).
\]
In particular the restricted degree-$D$ probe for generic
$j$ is primitive over $Z$.

Every opponent of order $<B$ at $Y_0$ has rank divisible
by $D$, by comparison with the line. Below $b$ use the
same argument at $Z$ when $N>1$, and all degrees are
allowed for $N=1$. The two probe congruences at $Y_0$
are $2B,3B$ and those at $Z$ for $N>1$ are $2b,3b$.
For $N=1$ take an ordinary line of any allowed order $w$
with $p\nmid R+w$, using the constant from the additive
scale in the exterior line calculation of
Proposition~\ref{intp:propagation}. Thus for propagation
in the second rank calculation of
Proposition~\ref{intp:reverse} the probes below induce
at $D$, and on the side needing the prime adjustment
only the valuation congruence is divided by $p$. These
facts apply also to the degree-$N$ factors of a split
polygon about $a$, including repetitions at the special
parameter. At a line use the variable for the reference
monic and the scalar field for its low slots. There are
no low carries, the terminal functional is the identity,
and the full translation $\mu^\sigma/\mu$ must be used
on a conjugate column.
\end{proof}

\subsection{The first mark}

Write $v_P$ for the last projective break of an entry $P$,
put $v_*=\max(v_X,v_T)$ and let
\[
        b_0=pD^2(s-v_*),\qquad T_z=(p-1)z/(p-2).
\]

\begin{lemma}[The first mark]
The first mark of $X\otimes T^\vee$ is $b_0$.
For every cyclic step of $X$ we have $b_0\le c\le J_T(k)$.
\end{lemma}
\begin{proof}
Thus $b_0$ is the first mark of $X\otimes T^\vee$ by
Proposition~\ref{rf:algebra} and its proof. Write $k$
for a least mark of $X$ and $\eta$ for that of $T$.
Both are at least $b_0$ since a self twist of either is
one of the tensor. These least directions give actual
steps on the Sylow preparation. Indeed in the finite
wild quotient the order-$p$ character space of least
self twists with zero adjoined is stable under the
prepared group, hence has a fixed nonzero vector. Its
intertwiner line is invariant, and conjugation on that
line gives the required extension of order $p$ since
the $p$-th power of the intertwiner is scalar.

For any cyclic step of $X$ of break $k$ we have
\begin{equation}\label{fs:mark}
             b_0\le c\le J_T(k).
\end{equation}
The upper bound follows by integrating the dimension
of the commutant lost by twisting. Through $b_0$ the
tensor and both factors are irreducible. A twisted
intertwiner on $T$ there would give, with the self
intertwiner on $X$, a nonscalar endomorphism of the
tensor. Thus the lost dimension is one throughout
this interval.
\end{proof}

For the high range we shall use Proposition~\ref{ds:strip}
at a fixed step. Here are the arithmetic checks for the
independent rows that start this continuation. At a higher
order $u\ge g$ write $w=pu-(p-1)c<A$ and $\Delta=A-w$.
Use a primitive congruence $p\nmid w-c$ and let $P$ be
any degree-$D$ inverse at order $w$ over $V$. Put
$Y=\Ind(\mu P)$, $s_u=s+(u-g)/D^2$, $s'_u=ps_u-R$.

\begin{lemma}[Changing the inducing step]
The comparison of $Y$ with $T$ is scalar primitive.
If $b_1$ is a lower bound for the original first tensor mark,
$\Delta<(p-1)b_1$ and $pu>(p+9)\Delta/(p-1)$, the new step satisfies
the rank and preceding-cut requirements of the separated
case, including in degree $p^2$.
\end{lemma}
\begin{proof}
For the original step the restriction of the tensor is
scalar on the group at $s'_u$, with both factors scalar
there in the original comparison. As the last projective
break of $V$ is strictly below $s'_u$, the condition
$S(P,V)=D^2s'_u$ implies a sole break $s'_u$. Indeed,
at the last projective break of $V$ or beyond, a common
scalar would force all of $P$ to agree there. Equivalently,
above $v_V$ the tensor is a sum of the twists of $P$
by the same invariant scalar, and its invariant space
is zero or full. The full denominator then gives purity
and scalarity at the break. Induction gives the primitive
scalar pair $Y,T$ at $s_u$. Both $P,V$ meet $Z$ at the
same higher disagreement $y$, with primitive scalar
comparisons.

Suppose $b_1$ bounds the original first tensor mark from
below. The two sufficient inequalities for an independent
order used here are
\begin{equation}\label{fs:independent}
       \Delta/(p-1)<b_1,\qquad
                      pu>(p+9)\Delta/(p-1).
\end{equation}
We verify the required new step without any condition on
a preceding nonlinear test. Put
\[
        v_2=\max(v_P,v_V),\qquad
        \lambda=D^2(s'_u-v_2).
\]
Then
\begin{equation}\label{fs:reflected}
                      pJ_Z(\lambda)-\lambda\le\Delta .
\end{equation}
In fact the two commutants on $P,V$ are scalar through
$\lambda$ by the first mark of $P\otimes V^\vee$.
The involutions for their comparisons with $Z$ coincide
there by \eqref{rf:prod}. Denote the common function by
$H$. Then
\[
 J_V(H(\lambda))=J_V(y)-pJ_Z(\lambda),\quad
 J_V(v_2)=J_V(y)-\Delta-\lambda.
\]
If $H(\lambda)<v_2$, take a noncritical index just below
$\lambda$. By \eqref{rf:dual} the matrices at $v_2$ on
both tensors with $Z^\vee$ commute with that testing
group. Cancelling the scalar of conjugation on the $Z$
factor would make every matrix there on $P\otimes V^\vee$
scalar, a contradiction. This proves \eqref{fs:reflected}.

It follows that $\lambda<b_1$, and hence
$v_2=v_P>pv_*-R\ge\max(v_V,k)$. Also
$v_Y=(v_P+R)/p$. Indeed if it were larger, a nonscalar
matrix at $v_Y$ would act by scalars on each block.
Its conjugation character would be trivial on the
cyclic kernel and nontrivial of break
$pD^2(s_u-v_Y)<\lambda<k$ by the first mark of
$Y\otimes T^\vee$. This is impossible. In particular
$v_Y>v_T$ and the first tensor mark $\lambda$ is
attained on $Y$ itself. Take an actual step of $Y$ at
this mark by the fixed-vector argument above. The distance
on $T$ is exactly $\lambda$ by \eqref{fs:mark} since
$\lambda<\eta$. On the line it is also $\lambda$.

Consequently on this new step the rank ratio times the
distance on the line is $D\lambda>5\lambda$ and
$pu-(p-1)\lambda>10\lambda$. The preceding cut above
$B_{T|K}$, in the same units on the new step, has surplus
at least $(D-1)\lambda$ by \eqref{fs:data}, or is
infinite at $N=1$. Here and below $K$ in an assertion
about a new step denotes its own cyclic field. The
order used to start the interval satisfies $a<4d/3$ on
this new step, since $A=pd+\lambda>10\lambda$. Thus
Lemma~\ref{ds:end} applies with the following interpretation
of its hypotheses. The condition $e>1$ in
\S\ref{ds:start} is used in supplying \eqref{ds:first}
and its two order rules. For a line these are exactly
\eqref{fs:data}--\eqref{fs:orders}, with $Q=D$ and
$r=\lambda$. The only inductions
needed in starting that argument, from probes on the
preceding reference, have degree $D$ by
\eqref{fs:orders}. The character and test calculation
there uses no cut above $b$ when $N=1$. The varying
rank-one character has its usual scalar argument,
the character of a sum is computed by the product of
the scalars, and on a $p$-slot deformation the graded
algebra before the last relation is the polynomial
algebra over the ground graded field. In the calculation
with the opposite changes at the conjugate distance $d$
use the line instance of Lemma~\ref{intp:odd}, with the
trace scale left in the linear term. Indeed the base
coefficient is then zero. For a change of order $t<t_0$
the two edits have opposite coefficients on increments
of order $\ge d-t$. In the quotient, the quadratic
corrections at the two shifted coefficients agree,
since $3(d-t)>d$. The zeroth and linear terms give
precisely evaluation on the fixed shift to the second
power as in \eqref{intp:oddformula}. This works also
for $t\ge d/2$. Thus the rank and preceding-cut
assertions required for \eqref{fs:independent} hold
also in degree $p^2$.
\end{proof}

\subsection{Choice of the initial step}\label{fs:continuation}

\begin{lemma}[Continuation on a fixed step]
Suppose the first tensor mark is at least $b_1$,
$c<4b_1/3$ and $g>T_c$. The conclusion of
Proposition~\ref{ds:mark} holds with a preceding line.
\end{lemma}
\begin{proof}
The separated-step argument of
\S\ref{ds:change} applies on the new step with
$c=\lambda$, $Qr=D\lambda$ and $pu-(p-1)\lambda>10\lambda$.
In particular the preceding test required for
\eqref{ds:two} has the correct degree $N$ and surplus
$B_*-A>4\lambda$, as verified above. This proves
availability under \eqref{fs:independent}. On a line
the extra displacement to avoid jumps of $W$ in the
proof of \eqref{ds:independent} is unnecessary, since
every direction at $\lambda$ has that distance on
the line.

Return to any fixed step with first tensor mark
at least $b_1$. Proposition~\ref{ds:mark} now applies
for $c<4b_1/3$ and $g>T_c$. Indeed the inequalities
in \eqref{ds:independent} for $\rho_0=p$ are exactly
\eqref{fs:independent}. No preceding cut on this
fixed step enters the proof of Proposition~\ref{ds:mark}.
\end{proof}

\begin{lemma}[The least step]
Suppose $g>T_{b_0}$. The least step gives the comparison
directly if $k=b_0$. If $k>b_0$, the comparison holds
after every sufficiently small admissible nonzero
displacement at the original disagreement.
\end{lemma}
\begin{proof}
We recall how to reach the small distance required on
the initial step in this application of continuation.
When $k=b_0$ simply take the least step, since $c=b_0$
by \eqref{fs:mark}. Suppose $b_0<k$. Then $v_*>k$,
since $k$ is at most the fixed point of the tensor
involution by the argument after
Proposition~\ref{rf:algebra}. On the least step take the
single lower displacement used in \S\ref{ds:sec}.
For clarity its arithmetic data are
\[
       Y=\Ind(\mu P),\qquad
       S(C,P)=D^2s'-a_0,\quad
       s'=ps-R,\qquad 0<a_0<b_0 .
\]
The right side is to be prime to $p$ in integral grades,
with $a_0$ arbitrarily small. The displacement is a lower
change at order $v-a_0$ over $C$. It retains the order
$v$ at $V$, since the lower adjoints of $C,V$ agree by
the common predecessor $Z$. Thus $Y,T$ again have the
primitive scalar disagreement $s$.

We have $v_Y\le v_*$. Indeed if $v_Y>v_*$ the first
tensor mark $j=pD^2(s-v_Y)<b_0$ of $Y,T$ comes from
$Y$ alone. Its character is nontrivial on the cyclic
kernel since $j<k$. A matrix on the last projective group
with that conjugation character is therefore nonscalar
on the inducing block, and $v_P=pv_Y-R>v_C$. Here the
characters at the last group have exactly the first
break by \eqref{rf:dual} and irreducibility through
that break. Now $P,C$ have no common constituent at
$v_P$ since $C$ is scalar there. Above that point
both are scalar. Equality of their sole break with
$v_P$ would imply a tensor of full denominator,
necessarily scalar at that break, a contradiction.
The first tensor mark on $P,C$ is consequently $j-a_0$.
It comes from $P$ alone and extends with that break
to a self twist of $Y$, impossible. For this extension,
a character of break $<k$ on the kernel factors through
its quotient by the group at $k$ intersected with the
kernel. This quotient is the quotient of the full group
by the group at $k$, with the same earlier numbering.
The self twist then follows by induction.

It follows that $P,C$ have sole break $s'-a_0/D^2$
strictly above $pv_*-R$. If $v_C=pv_*-R$, choose a
matrix at $v_*$ nonscalar on $C$, and denote the
conjugation characters on $X,Y,T$ by
$\chi_X,\chi_Y,\chi_T$. On the kernel $\chi_Y/\chi_X$
has break $b_0-a_0$. Thus
$\chi_Y=\nu\chi_X\epsilon^i$ with $\nu$ of that break,
by the preceding extension argument. It is nontrivial
since $\chi_X\epsilon^i$ is trivial or has break at least
$k$. On the full group $\chi_Y/\chi_T$ has break at most
$b_0$ by \eqref{rf:dual} on the tensor of $Y,T$, whose
first mark is at least $b_0$. Hence the distance of this
step on $T$ is at most $J_T(b_0)=b_0$. In taking an
actual character, take a fixed nonzero vector in the
group of such order-$p$ self twists of $Y$ of distance
at most $b_0$. This is a subgroup by the ultrametric
and is invariant on the Sylow preparation.

If $v_C<pv_*-R$, put $H=H_{C\otimes V^\vee}$. By
Corollary~\ref{rf:system}, $H(b_0)=pv_*-R=v_V$.
Just to the right of $b_0$ the group at $H(x)$ acts
by scalars on $C$. Thus by \eqref{rf:dual}
\[
 E_{C\otimes V^\vee}(x)=1\otimes E_{V^\vee}(x),\qquad
                   J_V(x)=D^2(s'-H(x)).
\]
Put $e_0=e_V(b_0+)>1$ and $h=b_0+a_0/(e_0-1)$.
For small loss $h<k$ and $H(h)>v_C$. The first mark
$\lambda$ of $P\otimes C^\vee$ satisfies
\[
   D^2(s'-\max(v_P,v_C))=a_0+\lambda .
\]
Through $\lambda$ the two tensor involutions against
$V^\vee$ coincide by \eqref{rf:prod}. If $\lambda>h$,
then $D^2(s'-H(\lambda))>\lambda+a_0$ by the strict
increase of $J_V(x)-x$ just to the right of $h$ and
monotonicity of $J_{C\otimes V^\vee}(x)-x$ thereafter.
Cancelling the common conjugation scalar as in
\eqref{fs:reflected} is impossible. Hence $\lambda\le h$
and $v_P\ge H(h)>v_C$. If $\lambda<h$, then
$H(\lambda)>v_P$. Just above $\lambda$ the reflected
span for $P,V$ could not contain the first intertwiner
of $P$ tensored with the identity. Thus $\lambda=h$.
The resulting twist extends from the kernel, giving
a step of $Y$ of distance at most $J_T(h)$. Again the
order-$p$ twists satisfying the bound form an invariant
subgroup.

In both cases the displaced first mark is at least $b_0$,
and the chosen distance $c_Y$ is at most $b_0+o(1)$.
The earlier distance at the line is the actual step break,
at least $b_0$. If $g>T_{b_0}$ we have $c_Y<4b_0/3$
and $g>T_{c_Y}$ with strict margins. Apply
\S\ref{fs:continuation} with $b_1=b_0$ to these steps.
This gives the comparisons for all the nonzero
displacements at the unchanged disagreement, on their
testing fields and with all allowed lower characters.
\end{proof}

\subsection{Specialization at fixed disagreement}\label{fs:fixed}

\begin{proposition}[Return to the original entry]
For $g>T_{b_0}$ the strict comparisons hold for a
single centered partner of $X$.
\end{proposition}
\begin{proof}
Here is the return to $X$ on the original least step.
It is only needed for $b_0<k$. We give the interior
detector version of the return rule of \S\ref{ds:change},
to include explicitly the case of a line over $K$. In the lower
degree-$D$ slots at $V$ choose
\[
             P_z=P_C+[z]H,\qquad
               w_v(H)=-A_V-v+a_0,\qquad \deg H<D .
\]
Use a low monomial on a fine dyadic grid, with $a_0$
as small as required above and $p\nmid D^2s'-a_0$ on
that grid. Such choices exist by the distinct low
weight classes. Let $z$ range over residues on large
unramified extensions of degree prime to $p$. For
$z\ne0$ the order at $C$ is $v-a_0$, by monic
division on $C$ with adjacent constant initial.
Indeed the low monomial attains its weight on $C$,
and the strict carry gap in reduction over $V$ is
$A-v>0$. The relative prescription over $C$ uses
\eqref{ns:divide} down to $(v-a_0)/2$ with the
divided rule at equality. It agrees with the previous
prescription at $v$ by the same formula. This gives
the displacement above by the lower inverse and pair
comparisons.

Choose actual lower characters with bounded-degree
primary ratios on arguments of fixed valuation and
initial. On the prescribed grades this follows by
the one-column case of Lemma~\ref{intp:product} and
the fixed strict group calculation of
Lemma~\ref{intp:digits}. Use a slot uniformizer with
fixed initial. To descend a unit grade $i$, take
lifts $1+[r]\pi_z^i$ of a residue basis. On each
take a $p$-th root of the already prescribed value
on its $p$-th power, multiplying by a constant
$p$-th root of unity to give the original character
at zero. This gives an extension since the quotient
is elementary abelian. Selection of the roots on a
bounded primary group has bounded degree on digits.
Successive division gives the same bound for evaluation,
by Lemma~\ref{intp:digits}. Keep the value at the
chosen prime and on residue roots of unity equal to
the original ones. Thus the character at zero is the
one of $C$, including its shallow action.

Take \eqref{ds:halves} and a detecting order $j<g$ as
in \eqref{intp:denom} with extra denominator $>p$,
\[
             j>\max(c,\beta),\qquad
                      pj-(p-1)c>2\rho(\beta).
\]
For every degree-$D$ test there the adjoint and
restriction calculation of \S\ref{ds:sec} applies.
In particular each of the two variations of order
$<\beta$ restricts on a fixed presentation below
the lower separating half. The ordinary response,
divided by that at $z=1$, is evaluation on $P_z/P_1$
at the fixed restricted test, up to orientation.
This ratio is principal with bounded-degree digits
since the change has positive gain $a_0$. The
opposite variations are used separately below.
Tame variations give principal ratios above. Thus
Lemma~\ref{intp:odd} and the recovery after
\eqref{intp:denom} give the degree-$pD$ monic to
precision $\beta_0$ at zero, with independence
under joint recovery since both lower monics equal
$P_C$ there. Descend and retain bounded-degree
representatives as there. The initial is primitive
by $p\nmid pg$, since the low leading coefficient is
fixed by the tame comparisons. The prescriptions above
$\theta=g-\beta_1$ have the desired center on that
subgroup. Indeed on ground units of these grades the
lower grades exceed $p\theta>v/2$. Specialize determinant
induction, restoring $\mu$, by Lemma~\ref{intp:digits}.
We may therefore extend the prescription with center.

To verify a relation, take any finite signed list of
actual smaller opponents over the testing fields.
Their orders differ from $g$, and every restricted
component differs from $v$ by \eqref{ram:sum}. At
each separation present the pair up to that slot.
For an inner opponent the larger initial is fixed
on the moving column. For an outer one it is fixed
on the opponent. At an earlier separation the strict
rules persist, since an edit of strictly smaller order
does not affect a square at the separating half.
Consequently each of the two monic arguments has
constant valuation and initial, including at a
departure preceding the last proper test. For
disjoint initial symbols or unequal slopes use the
same leading monomial calculation at the top.
The exponents and oriented representatives thus
agree at zero by comparison at $1$, with the trace
scale unchanged. Theorem~\ref{ret:primary} reduces
the question to the primary part.

Suppose the product of the normed upper arguments
at zero belongs to $b' U^{>\theta}$ for a ground
scalar $b'$. No condition on the signed sum of the
degrees is imposed. Remove $b'$ by the determinant
at every parameter. The remaining upper argument
is principal in the common primitive graded field.
At each $z$ correct all grades through $\theta$
using signed interior ratios of
Lemma~\ref{intp:generators}. The correcting digits
have bounded degree by successive division and
are zero at zero. Evaluate the corrected comparison
at $z$ divided by that at $1$, using exactly the
same list including the correcting exponents at
both points. The upper source value at $z$ is now
prescribed. At $1$ all varying exponents occur on
principal ratios. On the lower moving source even
the uncorrected arguments have fixed valuation
and initial. Each added ratio is principal also
below, since its factors compare with the reference
at a strictly interior order after restriction.
The fixed prime and residue values thus cancel in
the quotient, and the remaining values have bounded
degree by the character choice above. On each fixed
opponent one reads principal monic ratios, and the
trace terms use the fixed monic matrices. All these
operations have bounded degree by
Lemma~\ref{intp:digits}. The same holds on mixed
testing fields by taking all tensor components
with their norm maps. On returning from a
prime-to-$p$ extension the sum of the component
degrees in \eqref{ret:actual} is prime to $p$.

The equality for nonzero $z$ now holds at zero.
There the added list is empty and the comparison
at $1$ is known, proving the relation on the original
list. Thus the required primary correction defines
a character on the subgroup of the finite quotient
by the center and the prescribed units generated
by all the normed arguments. Extend it on this
quotient. This proves all strict comparisons for
the same actual candidate.
\end{proof}

\subsection{A bound at the complementary orders}

\begin{lemma}[The complementary range]
For $g\le T_{b_0}$ normalize $b_0=1$. At the least step
$0<d\le 1+2(D+1)/(p(p-2))$ and $0<v\le 2(p-1)/(p-2)$.
If $D=p$, one can choose $w>a$ satisfying \eqref{fs:room}.
\end{lemma}
\begin{proof}
Now $g\le T_{b_0}$. Take a least step of $X$, and normalize
$b_0=1$ just for the inequalities. Put
\[
       \gamma=J_T(v_*)=g-1/p,\qquad
                   G=1+2/(p(p-2)).
\]
We have $1\le k\le v_*\le\gamma\le G$ and
$1\le c\le\gamma$ by \eqref{fs:mark}.
Reflection for $T$ itself gives
\[
            B=J_T(v_T)+D\eta,\qquad
            D+1\le B\le (D+1)\gamma .
\]
The first formula follows also from $v_T=t-\eta/D$
and $A_T=(D-1)B$. Therefore
\begin{equation}\label{fs:small}
  0<d\le 1+\frac{2(D+1)}{p(p-2)},\qquad
             0<v\le 2(p-1)/(p-2).
\end{equation}
For $D\ge p^2$ this gives $d+2c/p<Nk$, hence $2a<b$.
Indeed after division by $N$ the upper bound for the
left side is at most $(1+2G/p)/p+2(1+p^{-2})/(p-2)<1$.
Also $2\ell<B$. The ratio of the twist distance on the
preceding entry to its degree now equals $k$. We use
\[
     b/2<Nk,\quad B<(p+1)Nk,\quad
      v_I(p)=Dv_F(p)\ge(p-1)Nk>B/2 ,
\]
where $I/K$ is the field of the degree-$N$ reference.
These follow from $d+2c/p<Nk$ and the cyclic break
bound. The earlier cut of $Z$ is exactly $b$.
For the higher testing shell take $j$ just below $B$,
with $p\nmid j-d$, so that the lower order in
\eqref{fs:orders} approaches $b$ from below. This
allows all the ordinary variations through a strict
range above $a$. Thus no strict decrease at an earlier
nonlinear test is needed.

For $D=p$ we have
\[
  1-2/(p-2)\le d\le 1+2(p+1)/(p(p-2)),\qquad
              b=d+k,\quad B=d+pk .
\]
In particular $2\ell<B$ and $2v<A$. Fix $w>a$
sufficiently close to $a$ to have
\begin{equation}\label{fs:room}
 \begin{gathered}
  3w<2b,\quad w<2k,\quad 2w-b<\min(k,d),\quad
  b+d>5w/2,\qquad 2(pw-(p-1)d)<B,\\
          2w-d<\min(2k,(p-1)b/p),\qquad
                     v_K(p)\ge(p-1)k>2b .
 \end{gathered}
\end{equation}
For example at $w=a$ the strict middle inequality of
the first line concerning $5w/2$ reduces to
$d+5c/p<2k$, and the second line uses
$d+2c<p-1$ for its bound with $(p-1)b/p$.
Both follow from $d\le 1+24/99$, $c\le1+2/99$,
$k\ge1$. We can also require $w<3d/2$ and
$pw-(p-1)d<v_K(p)$. We verify the calculation over
the line directly. This will avoid extending any
assertion about an earlier nonlinear coefficient
to a coefficient of degree one.
\end{proof}

\subsection{The line operation when both ranks are \texorpdfstring{$p$}{p} on the kernel}
\label{fs:lines}

In this subsection and the next assume $D=p$, $m=p^2$.
Use $M$ for the split coefficient field of $Y_0$ and
$\Psi_M=\psi_F\ell_M$ as in \eqref{proj:add}. On $K$
put
\[
       \Psi=\psi_F\circ\Tr_{K/F}=\Lambda(\zeta\,\cdot),
                 \qquad v_K(\zeta)=R ,
\]
where $\Lambda$ has conductor one. Use $\Lambda$ for
the monics over $K$. Set $l=pw-(p-1)d$. All the
calculations apply on the tame extensions, with the
corresponding traces.

\begin{lemma}[The action on a uniformizer]
On $K$ and its tame grids, the Euler derivation gives
the first-order action \eqref{fs:euler} of a generator
of $\Gal(K/F)$.
\end{lemma}
\begin{proof}
Fix a prime $\pi$ of $K$. Through relative grades $<2b$
use Laurent digits with the Euler derivation $\partial$
in $\pi$, since $v_K(p)>2b$. Indeed a carry has extra
grade $v_K(p)$, so applying $i$ on the digit of $\pi^i$
gives the product rule and addition to absolute precision
from the minimum input grade. Extend this operation on
a tame grid by taking derivative zero on residue lifts
and dividing the Euler derivation by the tame index on
a root of $\pi$ times a residue lift. This agrees on
overlaps by the power rule and invertibility of the index.

Use pullback on arguments for conjugation by $\sigma$,
a generator of $\Gal(K/F)$. Put
\[
    \sigma(\pi)/\pi=1+\lambda,\qquad
     \delta_0=\mu^\sigma/\mu,\qquad
           \mathcal D=(\lambda/H)\partial ,
\]
where $H$ is a coefficient of $\delta_0$ of valuation
$-d$ for $\Lambda$. Take it on grades $>d/p$ with
the logarithm $\mathcal L$ through degree $p-1$.
Indeed this polynomial identifies the product law
with addition modulo grades $>d$ there. Thus
$\mathcal D$ gains $k+d=b$. The binomial expansion gives
\begin{equation}\label{fs:euler}
 \frac{\sigma u}{u}\equiv 1+\lambda\frac{\partial u}{u}
        \pmod{\mathfrak p_K^{\,2k}}
                      \qquad(u\in K^\times).
\end{equation}
The same formula with the indicated extension of $\partial$
works on the tame grids by extracting the prime-to-$p$
root.
\end{proof}

Choose $j_*$ between $w/2$ and $\min(b-w,k,d)$.
For a character $x$ of Swan conductor $<w$ let $X_0$ be
its coefficient on grades $>j_*$, so
$x(1+z)=\Lambda(X_0 z)$ there. Write
\begin{equation}\label{fs:relabel}
     \bar x=x\beta_x,\qquad
     \beta_x(u)=\Lambda\left(-\frac{X_0^2}{2}
                               \frac{\mathcal D u}{u}\right).
\end{equation}

\begin{lemma}[Translation of the line labels]
The change $x\mapsto\bar x$ preserves distances and
restriction to $F^\times$, commutes with tame lifting
and converts conjugation into translation by a character
of order $p$ and Swan conductor $d$.
\end{lemma}
\begin{proof}
This is independent of invisible digits since
$w+j_*<b$. The derivative rule makes $\beta_x$ a
character, trivial above $2w-b<j_*$, of exponent
dividing $p$. The map is bijective by division by
this same correction. For a difference of order $t_0$
the correction ratio is trivial above $w+t_0-b$,
including on the prime when this number is negative,
so distances are unchanged. On $F^\times$ the correction
is one. Indeed for $z\in F^\times$ choose $z_1\in K^\times$
such that $z/\Nr_{K/F}z_1$ belongs to $U_F^k$, by the
character of break $k$ and reciprocity. Then $z/z_1^p$
belongs to $U_K^k$ by \eqref{fs:euler}, and $2w-b<k$.
The corrections commute with tame norm pullback by the
logarithmic derivative of the product of conjugates
and the trace on $\Lambda$.

In these coordinates the conjugate of $\mu x$ divided
by $\mu$ has label
\begin{equation}\label{fs:translation}
                        \delta\bar x,\qquad
                     \delta=\overline{\delta_0}.
\end{equation}
Indeed $x^\sigma/x$ evaluates on $u$ by
$\Lambda(X_0\lambda\,\partial u/u)$ and has order
$\le\max(0,w-k)<j_*$. The high coefficient of
$\delta_0x^\sigma$ is $H+X_0$ in the required quotient.
The mixed term in \eqref{fs:relabel} cancels the
displayed variation. Thus $\delta$ has order $p$
and Swan conductor $d$.
\end{proof}

Let $F_0(\bar x)$ be the label on $M$ of $\Ind(\mu x)$
at $Y_0$ by Theorem~\ref{proj:main}. This is defined
since all conjugate distances are $d$, and the resulting
order is $\le d$ for $\Sw x\le d$ and $p\Sw x-(p-1)d$
above. These orders are $<l<B/2$. Determinants give
\begin{equation}\label{fs:center}
                  F_0(\bar x)(z)=\bar x(z)
                                   \quad(z\in F^\times).
\end{equation}

\begin{lemma}[The kernel on line labels]\label{fs:hom}
The map $F_0$ is a homomorphism with kernel generated by
$\delta$.
\end{lemma}
\begin{proof}
Take a probe of order $j$ over $Y_0$ just below $B$
with $p\nmid j-d$ on a fine grid. Put
$T'=(j+(p-1)d)/p$. Thus $T'$ is just below $b$.
Use the full shell of single changes with arbitrary
low polynomial as in the proof of \eqref{cyc:high}.
In particular $j>2l$. Let $P$ be the arithmetic
restriction of this probe divided by $\mu$. It has
degree $p$, Swan $pT'$ prime to $p$, and
$P^\sigma=P\delta_0^{-1}$. We shall use the following
determinant consequence also for probes at other depths.

For such a degree-$p$ entry $P$ of slope $s_0>d$,
write $J(Z)=Z^p+j_1Z^{p-1}+\cdots+j_p$ for its minimal
split monic, and $B_1$ for the coefficient. Use the
prescription
\[
      \lambda_1(1+y)=
        \Lambda(\tr(B_1\mathcal L(y)))
                                         \quad(\nu(y)>s_0/p)
\]
in $K$ units. To obtain it, descend in field grades from
the closed half as in the proof of
\eqref{cyc:quadratic}. At $s_0/p<i\le s_0/2$ the
discrepancy on grade $i$ is additive by the
logarithmic product rule and the prescription already
made on higher grades. An adjustment of order $i$
changes a field increment of grade $i$ by grade at least
$s_0$, so its first variation cancels the strict value
on the quotient. The remaining correction is the trace
pairing of the added column with the original increment.
Each term with another increment is invisible. The perfect
terminal pairing gives the next digit, since $pi>s_0$.
The rule persists under tame norm pullback by the
determinant logarithm.

Set $\alpha=\zeta/\sigma^{-1}\zeta$. We claim
\begin{equation}\label{fs:det}
   J(Z+H)\equiv
         \alpha^p J^{\sigma^{-1}}(Z/\alpha)
          \quad\text{to every relative grade }<(p-1)s_0/p
\end{equation}
at weight $-s_0$ for $Z$ and $-ps_0$ for the monic.
Here the automorphism on the right acts on coefficients.
These are two calibrated presentations of the same
entry. For the twist use $B_1-H$, with scalar twisted
by $\delta_0^{-1}$ on the determinant. The logarithm of
the determinant is the trace of the logarithm on the
indicated grades, giving the prescription including
the square. The strict actions change by that same
determinant character. For the conjugate use the identity
$\Lambda(\sigma z)=\Lambda(\alpha z)$.

To see the precision, for either calibrated field
with monic $J_1$ take a line of order $W<(p-1)s_0/p$
with coefficient $h_1$ for $\mathcal L$, and another
of order $v_0$ with $W<v_0<s_0$ and coefficient $z_1$.
Use the logarithmic prescriptions on grades $>s_0/p$.
There the polynomial is additive for the unit law
modulo grades $>s_0$ and its linear initial makes it
bijective on this quotient. Every line of order at most
$W$ is obtained by allowing coefficients of valuation
$\ge-W$ and arbitrary extensions of the resulting
prescriptions of order at most $W$. A coefficient
invisible on this group may be taken zero. Similarly
we can prescribe any $z_1$ of valuation $-v_0$ for
$v_0$ sufficiently close to $s_0$.
Vary the second line by the $i$-th power of the first
in the dual position, for $0\le i<p$. If $B_2$ denotes
the field coefficient and $y_1$ the varying line, the
ratio to the value at zero is
\[
 y_1(-J_1(z_1))^i
 \Lambda\left(-\sum_{j'=2}^{p-1}
  \frac{i^{j'}h_1^{j'}}{j'(j'-1)}
       \tr((B_2-z_1)^{1-j'})\right).
\]
Indeed use \eqref{ld:ratio} with the inverse lines.
For $Z_1=h_1/(B_2-z_1)$ the inverse field scalar and
the change on the determinant give
$\tr((B_2-z_1-ih_1)
\sum_{j'=1}^{p-1}(iZ_1)^{j'}/j')-pih_1$.
The linear term cancels and $p(s_0-W)>s_0$ makes
the discarded terms invisible. Choose integral weights
with moments zero in degrees $0,2,\ldots,p-1$ and
first moment prime to $p$ by the Vandermonde determinant.
Indeed the determinant on $0,\ldots,p-1$ is a unit at
$p$, so one can solve with first moment one and then
clear denominators prime to $p$. The ratio of the two determinants
is principal, since the conjugate and translate preserve
the initial. It is killed by the first moment multiple
of every such $y_1$. These test the full principal
quotient through $W$ since that quotient is a $p$-group.
This proves agreement through $W$ at $z_1$. Interpolate at $p$ choices with distinct
nonzero initials as in Lemma~\ref{cyc:short}. The loss
is at most $(p-1)(s_0-v_0)$. Refining the tame grid
gives \eqref{fs:det}.

Take $s_0=T'$ in \eqref{fs:det}. At the constant term
the terms with $H^i$, $i\ge2$, gain at least
$2(T'-d)>2w-d$, by \eqref{fs:room} and $T'$ near $b$.
Also $\alpha^p-1$ has grade $>2w-d$.
By \eqref{fs:euler} with the inverse automorphism,
\begin{equation}\label{fs:derivative}
             v_K\left(\frac{j_{p-1}+\mathcal D j_p}{j_p}\right)
                              >2w .
\end{equation}
Indeed the linear contribution on the right of
\eqref{fs:det} is $-\lambda\partial j_p$ and the error
has relative grade $\ge2k>2w-d$.

Now compare $P$ with $x$ divided by the trivial test,
using $\Psi$. Take $X_0$ completed to a coefficient on
the weak half of $x$. Formula \eqref{ld:ratio} gives
\[
    x(-\zeta^{-p}j_p)\,
       \Lambda\left(\frac{X_0^2 j_{p-1}}{2j_p}\right)
                       =\bar x(-\zeta^{-p}j_p).
\]
In fact on the determinant $J(X_0)/j_p$ only the
linear change contributes, since $2(T'-w)>w$.
On the field the inverse value on $1-X_0/B_1$ uses
the quadratic logarithm since $3(T'-w)>T'$, and
$\tr(B_1^{-1})=-j_{p-1}/j_p$.
The linear trace cancels the additive term. The equality
is \eqref{fs:derivative} and \eqref{fs:relabel}.
On the upper probe the same variation is evaluation
of $F_0(\bar x)$ on the low shell by \eqref{pair:central}.
Thus its multiplicative defect kills all units. The shell
valuation is prime to $p$ by the congruence on $j$, and
the defect kills the ground prime by \eqref{fs:center}.
This proves multiplicativity, descending as in the proof
of \eqref{cyc:high}. The kernel now follows from
\eqref{fs:translation} and cyclic Clifford theory.
\end{proof}

\subsection{The primitive columns on the cyclic field}

For a label $\xi$ on $M$ of Swan conductor $j$ write
$Y_\xi$ for its entry at $Y_0$ and $P_\xi=Y_\xi|_{W_K}/\mu$.
Take
\[
               d<j<l,\qquad p\nmid j-d,\qquad
                     s_0=d+(j-d)/p .
\]
In particular $P_\xi$ has degree $p$ and slope $s_0$,
and the family includes $V$, by taking the label of $T$.

\begin{lemma}[The first two coefficients]
For every minimal monic $J$ of $P_\xi$ we have
\begin{equation}\label{fs:gain}
         v_K(j_i)+is_0>2w-b\qquad (i=1,2).
\end{equation}
\end{lemma}
\begin{proof}
To see this take a calibrated choice and compare
coefficients of $Z^{p-2},Z^{p-3}$ in \eqref{fs:det}
through relative grade $s_0/2$. Conjugation and
multiplication by $\alpha$ have additional gain
$k>s_0/2$. The terms from the leading power carry $p$.
The first equation, using $(p-1)Hj_1$, gives gain at least
$s_0/2-(s_0-d)$ on $j_1$. Its term with $H^2$ in the
second equation has gain $>s_0/2$. The term $(p-2)Hj_2$
gives the same result on $j_2$. Now $d-s_0/2>2w-b$
by \eqref{fs:room}. The gain persists on returning to
a presentation before calibration since the additional
edits have relative gain at least $s_0/2$.
It holds also for $C$, using the fixed monic of $V$.
Indeed $2v<A$ allows this choice by
Theorem~\ref{proj:main}. If using another monic for
the same entry, its polynomial agrees through every
strictly smaller gain than $s_0/2$. This follows by
testing with lines of order $v_0<s_0$ and varying their
field scalar below $v_0/2$ in \eqref{pair:central}.
The determinant ratio is principal by tame variation,
and interpolation as in \eqref{fs:det} with $v_0$
approaching $s_0$ gives the assertion.
\end{proof}

We change variables simultaneously on these degree-$p$
presentations and on the lines. On coefficients only let
$\mathcal D$ act as above. For the monic $J$ and all
expressions $S$ on it put
\begin{equation}\label{fs:change}
 \begin{aligned}
  S^\sharp&=S+(Z/2)\mathcal D S,\qquad
    J^\dagger=J^\sharp/L_J,\qquad
    L_J=1+\mathcal D j_1/2,\\
  \lambda^\dagger(S^\sharp\bmod J^\dagger)
                 &=\lambda(S\bmod J),
 \end{aligned}
\end{equation}
where $\lambda$ here is the full field scalar, independent
of the notation in \eqref{fs:euler}. A line of coefficient
$X_0$ uses $J=Z-X_0$. A tame line uses zero coefficient.
We verify the assertion on shifts and the comparisons
of the resulting entries.

\begin{lemma}[Change of variables]
The substitution \eqref{fs:change} transports the shifts
and scalar characters of the degree-$p$ presentations
and the lines.
\end{lemma}
\begin{proof}
For a degree-$p$ monic give $Z$ weight $-s_0$.
The substitution gains $b-s_0$ and two substitutions
gain $2(b-s_0)>w$. The product rule therefore holds
through relative grade $w$ on the reduced basis.
Indeed unreduced products have each term bounded by
the sum of the input grades, and a multiple of $J$
maps to a multiple of $J^\dagger$ with error above
that bound plus $w$. The basis is split on each side
by the unchanged primitive initial. It follows that
this is a bijective comparison of multiplicative shifts
with absolute addition, inducing the identity on
initials. The indicated character is defined since the
original scalar is trivial on units above $s_0$.
In the weak and strict prescriptions the field
multipliers of grade $i\ge s_0/2$ change by at least
$i+b-s_0>s_0$ and the coefficients gain $b-s_0$.
Thus the prescribed action holds, including at equality.
The same argument gives the line rule. Its new scalar
is exactly $\bar x$ of \eqref{fs:relabel}, since on
$u+X_0^\dagger\mathcal D u/2$, where
$X_0^\dagger=X_0/(1-\mathcal D X_0/2)$, the added
principal unit has grade $>j_*$. Taking $X_0$ of the
line's actual half prescription does not change the
correction.

There is no change on the center of any indicated
degree-$p$ entry. On $u\in K^\times$ the quotient of
the new scalar by the old one is
\[
   \Lambda\left(-\frac{j_1^2-2j_2}{2}
                          \frac{\mathcal D u}{u}\right)=1.
\]
In fact the change of argument is in the strict part,
with trace given by the square of the coefficient,
and the equality follows from \eqref{fs:gain}.
Thus the changes of additive character by $\zeta$
also agree in these comparisons, since the line correction
is raised to the power $p$ in a comparison with a
degree-$p$ entry.
\end{proof}

For a column or the source let $\tau$ denote the
arithmetic inverse of the changed degree-$p$ entry.

\begin{lemma}[The two pair comparisons]
We have
\begin{equation}\label{fs:comparison}
 \begin{aligned}
 \gamma_K(P_\xi,x,\Psi)&=\gamma_K(\tau_\xi,\bar x,\Psi),\\
 \gamma_K(C,P_\xi,\Psi)&=\gamma_K(\tau_C,\tau_\xi,\Psi).
 \end{aligned}
\end{equation}
The first identity holds likewise with $C$ in place
of $P_\xi$. As throughout the second position is dualized.
\end{lemma}
\begin{proof}
We give the checks on the presentations since loss of
precision at a common leading term would affect the second
assertion.

First use \eqref{pair:central} for a degree-$p$ monic
$J$ and an opposing monic $Q$, of degree $e=1$ or $p$.
At distinct orders or disjoint initials the opposing
expressions attain their weights. Substitution thus gives
exactly the prescribed evaluations on $Q^\sharp,J^\sharp$
through the needed precision. At the same order $s_0$
and a common symbol use $Q-J$ and $J-Q$, respectively,
before substituting. Each has degree $<p$, so its
weight is attained on the powers basis and the same
argument applies at that weight. In the two evaluations
the actual monics have been divided by $L_Q,L_J$.
For degree $p$, $L_J-1$ has grade $>w$ by
\eqref{fs:gain}. The change of the trace of its
coefficient is invisible as well, since the new first
coefficient is $(j_1+\mathcal D j_2/2)/L_J$.
For $Q$ a line the value of $L_Q$ on the degree-$p$
field is one under the scalar, since its increment has
grade at least $b-w>w/2$ and its linear trace pairs
with $-j_1$. The trace of the line itself occurs with
multiplier $p$. The oriented norms have unchanged
initial and valuation, so the homogeneous factors
and exponents are unchanged.

For completeness, at a common primitive initial take
the separated presentations given by
Proposition~\ref{split:list}. Write $t_1<s_0$ for
the actual subsequent comparison order in $K$ units,
and use the case $t_1\ge s_0/2$ first. The two original
monics can then be taken with a last column difference
of order $t_1$ and the relative divided prescription
at that order. Indeed use the aligned change at the
separation and absorb the subsequent changes of degree
ratio one as in \S\ref{proj:sec}. The weight of the
difference is $-ps_0+s_0-t_1$. To include the leading
units, write $Q$ for the second monic and $q_1$ for
its first coefficient. Then
\[
 Q^\dagger-J^\dagger
       =\frac{(Q-J)^\sharp}{L_Q}
                     +\frac{L_J-L_Q}{L_Q}J^\dagger ,
 \qquad v_K(L_J-L_Q)\ge b-t_1 ,
\]
since $v_K(j_1-q_1)\ge-t_1$. Thus the change of
the difference gains $b-s_0$ and the relative column
still has order $t_1$.
For matched field increments $y,x$ at grade $i\ge t_1/2$
take the same polynomial in the first and second
coefficient respectively. Their difference has grade
at least $i+s_0-t_1$. The quotient $(1+x)/(1+y)$
is strict at $s_0$ if $i+s_0-t_1>s_0/2$, as holds
here. On the two substituted fields the individual
increments change by at least $i+b-s_0$ and the change
of their difference has grade at least
$i+b-s_0+s_0-t_1$. To check the latter bound, in a
product of two powers telescope the two changes of
the last column, retaining in their difference the
extra gain $s_0-t_1$. In the added term in
\eqref{fs:change} this gain is required only on the
changed powers. Thus the trace of the strict quotient
against the first coefficient is unchanged since
$i+b-t_1>s_0$, and the divided trace against the
relative column is unchanged since $i+b-s_0>t_1$.
The absolute prescriptions already proved above give
the strict rules at the earlier depth. This proves
the relative rule on the corresponding field
multipliers, with the same nonzero symbol and the
same centered pairing. Hence the separated formula
applies to these actual monics after substitution.

If $t_1<s_0/2$ use a common monic by
Theorem~\ref{proj:main}. The quotient label is
transported by \eqref{fs:change}. The last-coordinate
additive character agrees on its Tate shell since
$b-s_0>t_1$, by the powers bounds and \eqref{proj:add}.
The common scale factor on the two determinants is
unchanged by the center calculation. This proves the
second equality also for the common class. These
arguments first give the line identities for each
choice of presentations. Those identities determine
the same $\tau$ for every choice by
Theorem~\ref{rec:bounded} through the open bound $w$.
They also give compatibility with tame lifts. Indeed
the substituted monics and scalars lift by the extended
derivative, the product over embeddings and trace, and
the original choices can be transported by the lower
table. All tame extensions of $K$ occur by
\S\ref{ram:tests}. We may therefore use the aligned
choices separately for each pair. This proves
\eqref{fs:comparison}.
\end{proof}

\subsection{The ordinary calculation for \texorpdfstring{$N>1$}{N greater than one}}

We give the corresponding setup for $N>1$ in the short
range. Write $M$ for the split coefficient field at
$Y_0$, $I$ for that at $Z$. Take $w>a$ with $2w<b$
and $l=pw-(p-1)d<B/2$. Let $\Lambda$ be a character
of conductor one on $K$ and
$\Psi=\psi_F\circ\Tr_{K/F}=\Lambda(\zeta\,\cdot)$
as above. Use
\[
         \Psi_I=\Lambda\ell_I(\zeta^N\,\cdot),
                  \qquad \Psi_M=\psi_F\ell_M .
\]

\begin{lemma}[The ordinary comparison]
For $N>1$ the identities \eqref{fs:comparison} hold
over $I$ with $Z_z,z$ in place of $x,\bar x$.
For $P=P_\xi,C$ the projected determinant restricts
to $\det P/(\det Z)^p$ on $K^\times$.
\end{lemma}
\begin{proof}
Thus $\Psi_I$ has conductor $1-A_Z-N^2R$.
The power of $\zeta$ in this formula gives the entire
change of scale for any pair projected at $Z$.
Indeed for relative degrees $i,j$ the two center
changes have exponents $Nj,-Ni$ and the two copies
of the reference center cancel by \eqref{proj:center}.

For a character $z$ on $I$ of Swan conductor $<w$ take
the degree-$N$ inverse $Z_z$ on the fixed reference at
$Z$ by Theorem~\ref{proj:main}. Let $F_0(z)$ be the
label at $Y_0$ of $\Ind(\mu Z_z)$. This lies below $l$
by the conjugate calculation of \eqref{fs:orders}, also
for orders $\le d$, and \eqref{fs:center} holds by
determinants with $z$ in place of $\bar x$. It is a
homomorphism by the high test in the proof of
\eqref{cyc:high}. In detail take the full shell at
$j$ just below $B$ with $p\nmid j-d$, so $j>2l$ and
the order of its restriction at $Z$ is above $2w$
and below $b$. By \eqref{pair:central} the variation
of the comparison on the lower side is evaluation of
$z$ on a fixed shift, including the fixed scale.
At the reference $Y_0$ it is evaluation of $F_0(z)$ on the full shell.
This proves multiplicativity on all units and on a
prime by \eqref{fs:center} and the valuation prime to
$p$. The kernel consists of the $p$ labels obtained
from the conjugates of $\mu Z$ by dividing by $\mu$,
which are in range since $d<w$. Denote a generator by
$\delta$, of Swan conductor $d$.

Use $Y_\xi$ and $P_\xi$ as before, with $d<j<l$
and $p\nmid j-d$. By \eqref{fs:orders} and
Theorem~\ref{proj:main}, $P_\xi$ projects over $Z$
to a degree-$p$ entry of slope $s_0=d+(j-d)/p<w$.
Use the rank-$p$ inverse on $I$ and write $\tau_\xi$
for it. The order of $C$ at $Z$ is $a$, by comparison
with $V$, so the same projection defines $\tau_C$.
Thus \eqref{fs:comparison} holds with $Z_z,z$ in
place of $x,\bar x$ and with the right hand factors
over $I$ for $\Psi_I$. For $P=P_\xi,C$ the projected
determinant on $K^\times$ is $\det P/(\det Z)^p$.
\end{proof}

\subsection{The comparison of shifts in the other direction}

Combine the two cases, with $I=K$ and $\Psi_I=\Psi$
when $N=1$.

Let $L/I$ be the cyclic extension defined by $\delta$,
write $N_L=\Nr_{L/I}$ and
$\Psi_L=\Psi_I\circ\Tr_{L/I}$.

\begin{lemma}[The Tate identities in the reverse direction]
The Tate factor of $F_0(z)$ is the Tate factor of
$z\circ N_L$ for $\Sw z<w$. For each primitive column
the factor and determinant satisfy \eqref{fs:column}.
\end{lemma}
\begin{proof}
The conductors of $\Psi_M,\Psi_L$ are both $1-A_T$, since
$A_T=p(A_Z+N^2R)+(p-1)d$. For every character $z$ of $I^\times$
of Swan conductor $<w$ we have
\begin{equation}\label{fs:tate}
     \gamma_M(F_0(z),\Psi_M)=
                          \gamma_L(z\circ N_L,\Psi_L).
\end{equation}
For $N>1$ this follows by comparing $\Ind(\mu Z_z)$
with $Y_0$, using the projection at $Z$ against the
$p$ kernel labels and cyclic induction from $L/I$.
For $N=1$ apply Mackey to the comparison at $Y_0$ with
first argument the induction of $\mu x$, $z=\bar x$.
By \eqref{fs:translation} the $p$ lower lines have
labels $z\delta^i$. The ratio of the Tate factor of
a line and its relabeling is the evaluation of its
correction on the stationary coefficient for $\Psi$.
If $Z_0$ is the coefficient for $\Lambda$ this value is
\[
    \Lambda\left(-\tfrac12 Z_0\mathcal D Z_0
               +\tfrac12 Z_0^2\mathcal D\zeta/\zeta\right).
\]
In fact the correction for order $t_0$ has order at
most $2t_0-b<t_0/2$. It is trivial when $2t_0<b$.
Thus this is just the change of scalar below half,
with argument $Z_0/\zeta$, also when a nonunit is
required. For a tame line take the expression to be
one. One can use $X_0+iH$ throughout since changes in
the invisible digits do not affect either term.
The product is one by the sums of $1,i,i^2$ modulo
$p$ and $v_K(p)>2b$. Cyclic induction now gives
\eqref{fs:tate}, including the exponents and any Euler
factors.

By \eqref{fs:comparison}, induction of the pair with
$Y_\xi$ gives
\begin{equation}\label{fs:column}
   \gamma_M(\xi/F_0(z),\Psi_M)
          =\gamma_I(\tau_\xi,z,\Psi_I),\qquad
     \det\tau_\xi(u)=\xi(u^p)\quad(u\in F^\times).
\end{equation}
For the second equality use the determinant formula on
$K^\times$ and $\det Y_0=(\mu^N\det Z)|_{F^\times}$.
The identities hold on every tame extension. Substitution
of $z\delta$ and Theorem~\ref{rec:bounded} give the
self twist by $\delta$, so
$\tau_\xi=\Ind_{W_L}^{W_I}\eta_\xi$ for an orbit of
lines of Swan conductor $j$. Hence
\eqref{fs:column} gives exactly \eqref{cyc:second}
with $E=I$, $J=M$ and input and output bounds $w,l$.
The translation identity \eqref{cyc:translate} follows
by the same recognition, since $F_0$ is multiplicative.
\end{proof}

\begin{lemma}[Comparison of the two fields]
There is a comparison $U:L\to M$ below $l$ satisfying
\eqref{fs:shift}. In particular $U$ acts on ground shifts
by the $p$-th power map.
\end{lemma}
\begin{proof}
We detail the application of the comparison argument
in \S\ref{cyc:sec} after these identities. It gives
a comparison on shifts
\begin{equation}\label{fs:shift}
 \begin{gathered}
 U:L\longrightarrow M\quad\text{below }l,\qquad
      F_0(z)\circ U=z\circ N_L,\qquad
       [\eta_\xi]=[\xi\circ U],\\
 U(u)=u^p\quad(u\in F^\times),\qquad
                       \Psi_M\circ U=\Psi_L
 \end{gathered}
\end{equation}
with the additive equality on the conductor window
as there. Here the ground comparison and the two
absolute ramification indices are different from the
ones in Theorem~\ref{cyc:main}.

First the order rules and the common kernel give the
same duality below $d$ from \eqref{fs:tate}. In fact
the maps $z\mapsto F_0(z)$ and $z\mapsto z\circ N_L$
are injective in this range since the nonidentity
kernel elements have break $d$. Both preserve the
unramified prime value and the finite quotients by
unramified characters on each of the three fields
have the same size at every cutoff, by total
ramification. This proves surjectivity here. For
$u\in F^\times$ in the source $L$ we have
\[
 F_0(z)(U(u))=z(N_Lu)=z(u^p)=F_0(z)(u^p)
\]
by \eqref{fs:center}. Thus $U(u)=u^p$ at this low
precision, giving in particular the Frobenius map on
residue lifts. This respects valuations since
$v_L(u)=pD v_F(u)=v_M(u^p)$. The Tate Fourier
inversion applies with these residue coordinates.
All working precisions are strictly below both
$v_M(p)$ and $v_L(p)$, by \eqref{fs:room}. Thus the
prime lifting before \eqref{cyc:firsterror} and in
\eqref{cyc:step} uses only digit substitution with
this residue map. No comparison of the two values of
$p$ is required. The power estimate \eqref{cyc:power}
uses $E=I$, and the mixed product estimates are on
$L$ with $v_L(p)=p v_I(p)$. In particular all binomial
terms involving $p$ discarded there are still invisible.
The equations \eqref{cyc:firsterror}, \eqref{cyc:variation}
and \eqref{cyc:other} depend only on the two Tate identities,
ordinary stationary variation, and Lemma~\ref{cyc:short}
on $I$. Thus the same successive prime changes give the
norm identification through the initial interval below
$\min(2d,l)$. The step \eqref{cyc:step} uses the same
primitive indices $j-d$ and advances this comparison
through each strict bound below $l$.

For the descent between steps, uniqueness up to cyclic
translation uses the elementary symmetric functions of
norms as in the proof of \eqref{cyc:orbit}. The initial
of a prime is determined by the low ground comparison
since its power $pD$ occurs on the ground in $L$ and
this power is invertible on residue units. Thus the same
prime-to-$p$ descent gives the low comparison and
compatibility on those grids. In proving \eqref{cyc:orbit}
replace the determinant identity there by
\eqref{fs:column}. Both determinants on a residue lift
$u$ are now $\xi(u^p)$ and their ratio on a ground
prime still has $p$-power order. The two consecutive
exterior orders and the test at zero therefore remove
the tame twist exactly as there. The additive mismatch
is killed by the generic $\xi$ and their quotients,
and these tests also give $U(u)=u^p$ to the increased
precision. This proves the descent needed at each step.

Finally on a tame extension given after residue extension
by $w_0^e=[a_0]\pi_F$ use $w_0\mapsto w_0^p$.
The images of the powers through $e-1$ have distinct
valuation classes, since $p\nmid e$, and the relation
agrees by the ground comparison. Hence the resulting
comparison is compatible with multiplication and
absolute addition, and commutes with embeddings and
their traces and norms. As in the last paragraph of
the proof of Theorem~\ref{cyc:main}, compare with an
independent construction using the lifts of old generic
characters at two consecutive orders. The initial of
a prime agrees since both maps carry the new ground
to its $p$-th powers. A displacement of grade $i$
strictly below the new cyclic break is excluded by
testing the grade obtained by subtracting $i$ from
one of those two lifted orders, choosing the difference
prime to $p$. At the cyclic break this identifies the
leading change with a cyclic translation. After removing
it the same two orders exclude a displacement below the
required precision. This proves \eqref{fs:shift} on
all tame grids. In particular \eqref{fs:center} gives
\begin{equation}\label{fs:ground}
                 N_L(U^{-1}u)=u\quad(u\in F^\times)
                         \quad\text{below }w .
\end{equation}
\end{proof}

\subsection{The strict row in the short range}

\begin{proposition}[The strict row in the short range]
If $g\le T_{b_0}$, the strict comparisons hold
for a single centered partner of $X$.
\end{proposition}
\begin{proof}
Let $\xi_T$ be the label of $T$ at $Y_0$ and put
\[
          \Omega=(\tau_C|_{W_L})(\xi_T\circ U)^{-1}.
\]
The second comparison of \eqref{fs:comparison} at $T$
and Swan induction give
\[
       \Sw_L\Omega=(p-1)A+v-p(p-1)d
                         =(p-1)c+v=pg .
\]
Indeed $S(C,V)=A_V+v$ and
$A_V=p^2A_Z+(p-1)A$ by Lemma~\ref{rk:cut}.
Thus the relative Swan on $I$ is $(p-1)A+v$ by
\eqref{proj:S} if $N>1$, and directly if $N=1$. If $\tau_C$ split
on wild inertia of $L$, the $p$ blocks would be
conjugate lines. The nonidentity distances of
$\xi_T\circ U$ are $c$ by the adjoint formula for
$\tau_{\xi_T}$, whose adjoint Swan is $(p-1)A$.
One block must have distance $>c$ since $g>c$.
Thus all would have this same distance by conjugation,
contrary to $p\nmid pg$ by integrality on the orbit
field. Consequently $\Omega$ is totally wild of
degree $p$.

Transfer $\Omega$ to $M$ by \eqref{fs:shift}, obtaining
$\Omega_M$. Use length $\lceil h\rceil$ for $h<l$
strictly beyond $g,\ell$ and the two nearby intervals.
Over a tame extension of ramification index $e$ use
length $\lceil eh\rceil\le e\lceil h\rceil$.
The comparison on that extension is the induced one.
Indeed $w_0^p$ generates the same tame extension as $w_0$.
For the identification of triples one may multiply a
power of $w_0$ by a power of a prime of $L$ to get a
prime of the tame extension, by $(e,pD)=1$. Its $e$-th
power is then a prime of $L$ and the image prime above
$M$ satisfies the corresponding equation through the
specified length. This is the powers construction of
\S\ref{tr:sec} with zero wild different. This is
the transfer of truncated triples of \S\ref{tr:sec},
with the additive ideal comparison of
Lemma~\ref{tr:eps}. Equivalently use the primitive
powers of its degree-$p$ presentation at slope $g$.
The monic relation, all products and valuations agree
through the same relative precision, since reduction in
those powers respects weights. The strict and divided
prescriptions use additive arguments of grade at least
$-g$ after conductor-one normalization. The field
character, including the prime, transfers since it
is trivial above $g$ in ground units. Each line test
below the precision has order different from $g$
on the testing grids, and the opposing monics attain
their weights, so the transported prescriptions give
the same full comparison.

Take the degree-$p$ split partner of $\Omega_M\xi_T$
and lift it over $\widehat Y_0$ by
Theorem~\ref{proj:main}, using $\ell<l<B/2$.
Its order at $T$ is $g$. Its center on $u\in F^\times$
is the required one, since
\[
 \begin{aligned}
 \det\Omega_M(u)
   &=\det\tau_C(N_L(U^{-1}u))\,\xi_T(u)^{-p}\\
   &=\det C(u)(\det Z(u))^{-p}\xi_T(u)^{-p}.
 \end{aligned}
\]
Here $\det\tau_C$ has order at most $a<w$, so
\eqref{fs:ground} applies. The lift multiplies the
determinant of $\Omega_M\xi_T$ by $(\det Y_0)^p$,
giving $\det X$.

For the probes $Y_\xi$ at $\ell$ and in the two
nearby congruence families, these same operations give
\[
 \begin{aligned}
  \gamma_F(X,Y_\xi,\psi_F)
    &=\gamma_K(C,P_\xi,\Psi)
       =\gamma_I(\tau_C,\tau_\xi,\Psi_I)\\
    &=\gamma_L(\Omega,(\xi/\xi_T)\circ U,\Psi_L)
       =\gamma_M(\Omega_M,\xi/\xi_T,\Psi_M).
 \end{aligned}
\]
The last member is exactly the split factor of this
one lift. All probes at $\ell$ have $p\nmid\ell-d$.
Apply the second rank calculation of
Proposition~\ref{intp:reverse} with \eqref{fs:orders}
to insert any other smaller opponent. For this application
the lift can be presented over $Y_0$ with the first
change $\xi_T$ of degree ratio one at $\ell$, and
then the primitive change at $g$, by the actual projection
in \eqref{proj:monic}. Both depths are below $B/2$.
An opponent at a different order first differs from
this list exactly where it differs from $T$. Thus the
exponent and oriented representative are those against
$T$ to power $p$ on both sides, by strict separation,
including at earlier departures. Apply
Theorem~\ref{ret:primary} to restore the full value.
\end{proof}

\begin{theorem}[A preceding line]\label{fs:strict}
Under the mixed characteristic lower table through $m/p$
and the construction results of
\S\S\ref{ds:sec}, \ref{ds:cont} as specialized above,
if the
scalar primitive test $T$ of degree $D>1$ has a line
as its primitive preceding test, then
$\mathcal R_F(X)\ne\varnothing$.
\end{theorem}
\begin{proof}
The reduction at \eqref{fs:data} gives the case $q>p$.
For $q=p$ the high range uses \eqref{fs:independent}
and the fixed-step continuation. In the remaining
range \eqref{fs:small} gives the ordinary construction
for $D\ge p^2$ and the change of variables of
\S\ref{fs:lines} for $D=p$, with the same final
comparison of shifts and projection.
Return by Corollary~\ref{ssep:prepared} and restore the
line by transfer to the smaller opponent and its norm
lifts. All uses of a full table in these arguments,
including those in the two directions at $D=p$, have
degrees at most $m/p$.
\end{proof}

\needspace{11\baselineskip}
\part{Pairs with a common character test and pairs at different orders}
\section{Two entries admitting a common character test}
\label{lp:sec}

In this section $p\ge11$ and the characteristic is zero.
Suppose the assignment, with its inverse, centers, naturality
and all pair comparisons, is given through degree $m/p$
on the fields in use. At degree $m$ use the standard
comparisons of Theorem~\ref{ld:line}, including their tame
versions. Write $\pi_X$ for the split entry attached to $X$.
We compare $X_1\otimes X_2^\vee$ with
$\pi_{X_1}\times\pi_{X_2}^\vee$. By a common twist we can
suppose that $X_1$ has Swan conductor $N$ prime to $p$.
By Theorem~\ref{sl:main} it suffices to treat common slope
$s=N/m$. The lower comparisons, including those on wild
extensions, will be used only within the stated degree bound.

We reduce to pairs of Swan conductor prime to $p$
in a range specified below and prove two criteria for
finishing the comparison.
In the second criterion the witness will be used beyond the
half of its critical depth. We prove the required transport of individual entries
within these ranges and list the remaining tests
at the end of the section.

\subsection{Recognition using the interior}

\begin{lemma}[Interior tests]\label{lp:interior}
Let $E/W$ be totally ramified of $p$-power degree, and
let $Y,Z$ be totally wild of degree $q>1$ a power of $p$
over $E$, with common slope $t$ and $qt$ prime to $p$.
Suppose their determinants agree on $W^\times$. Fix an
additive character on $E$. Suppose the standard factors
of $Y,Z$ agree against all inverse character twists of
Swan conductor strictly less than $t$, including the
trivial twist. Require this also with the trace character
and scaled bound on every tame extension of $E$.
Then $Y\simeq Z$. The same holds on the split side.
\end{lemma}
\begin{proof}
Use Theorem~\ref{ld:line} in the arithmetic assertion.
Divide each comparison by that at the trivial twist.
A change to conductor one has the same effect on the two
quotients, by the determinant formula. Formula
\eqref{ld:ratio} and Lemma~\ref{sep:class} with $h=1$
therefore give conjugate simple characters. Indeed the
test orders of that lemma approach the given level from
below and no center occurs in \eqref{ld:ratio}.
Lemma~\ref{split:torsor} leaves a tame twist $\nu$.
On $W^\times$ we have $\nu^q=1$. The residue fields agree,
so $\nu$ is unramified and its prime value has order dividing
$q[E:W]$. At the original additive character the trivial
test kills its power of exponent congruent to $\pm qt$
modulo $q$, by unramified variation. This proves $\nu=1$.
For the arithmetic assertion use injectivity in
Theorem~\ref{ld:line}.
\end{proof}

\subsection{The case of distinct initial coefficients}

\begin{proposition}[Different initials]\label{lp:zero}
For two entries of common degree $m$ and common slope
$s=N/m$ with $p\nmid N$, suppose
$S_F(X_1,X_2)=m^2s$. Then the full comparison holds.
Only the character tests at this degree are needed.
\end{proposition}
\begin{proof}
Use the undualized convention of \S\ref{sl:sec}, with
$V=X_1$ and $W=X_2^\vee$. Take a common Sylow preparation
and the two minimum inducing fields as there. Use $I,T$
in decreasing order of their permutation breaks and
denote the two coefficients by $\beta,\gamma$ respectively.
Retain $v=v_F$, and in the relative calculation
\eqref{sl:cut}--\eqref{sl:qtrace} take $t=s$ and both
individual slopes equal to $s$. We explain the two
changes needed at equality of the slopes. In particular
we will use no expansion requiring a positive difference
of slopes.

Both coefficients generate their fields by the denominator.
For either of the two fields use the actual scalar
$\xi/\kappa$ of \eqref{line:field} with the sharpened
indices of \eqref{sl:single}. Indeed the sharper subset
estimate there gives \eqref{sl:adj} and all estimates
of \eqref{line:est} persist. In the construction of
Lemma~\ref{line:correction} use the smaller $M_i$ and
the corresponding adjoints $\rho_i$. The support and
root arguments hold at this precision, and the proof
of Theorem~\ref{line:prepared} applies by
Lemma~\ref{sl:root}. Thus these are the two actual
split entries by Theorem~\ref{ld:line}.

On every factor $J$ of $I\otimes_F T$ the sum
$\beta+\gamma$ has valuation $-s$. Indeed the norm
estimates giving \eqref{sl:productrule} use
$x,x'\le t$ and $u_T\le u_I$ and so apply at equality.
On increments of grade at least $C=s-r_J$ they give
the linear term with coefficient $\beta+\gamma$,
since $v(Z_J)>-s$. If the initial sum vanished,
the inducing character on $J$ would be trivial at
that grade. Its induced Swan conductor would be
strictly less than $[J:F]s$ by the different formula,
and no other factor can exceed its corresponding
bound. This contradicts the hypothesis. Thus the two
split initials are distinct in second-dual orientation
and \eqref{pair:central} applies.

The stationary computation of Lemma~\ref{sl:tensor}
through \eqref{sl:productrule} now gives the field
evaluations of the inducing characters and additive
characters at $\beta+\gamma$, and the extra phase
\begin{equation}\label{lp:extra}
            \prod_J \psi_J\big(-Z_J^2/(2(\beta+\gamma))\big),
       \qquad \psi_J=\psi_F\Tr_{J/F}.
\end{equation}
For the homogeneous factors choose a scalar of $F$
in the square class of the initial sum in all these
fields. This is possible since $\gamma/\beta$ has
the same initial on every component, a residue of
the ground field. Indeed its $m$-th power has that
property and residue Frobenius is bijective. Thus
$\beta+\gamma$ is a fixed ground unit times $\beta$
modulo principal units, and $I/F$ is total of odd
degree. Use a representative of this scalar class
of arbitrarily negative valuation, exactly as in
\eqref{sl:constant}. This time calibrate
$\sum_J\Ind_{J/F}1-m^2\mathbf1$ of dimension zero
and trivial determinant, since the tensor permutation
action has odd order. The calibration gives the Gaussian
over $F$ raised to $m^2$, with argument the norm of
$\beta+\gamma$ on the whole algebra, since this norm
is in the chosen square class. The partial norms and
traces give exactly the two arguments and the additive
term of \eqref{pair:central}. It remains to show that
\eqref{lp:extra} is
\begin{equation}\label{lp:corrections}
     \kappa_I\!\left(\prod_{\gamma'}(\beta+\gamma')\right)
     \kappa_T\!\left(\prod_{\beta'}(\beta'+\gamma)\right),
\end{equation}
where primes denote the full lists of conjugates.

For a pair of indices $i\ge k\ge p$ as in
\eqref{sl:margin} put $j=1+i/k<i$. In the rest of
this proof all precisions refer to base valuations even
in the formulas of \S\ref{line:sec}. Take a scalar
$C_*\in F$ with the initial of $(\beta+\gamma)^m$
on every factor. The following finite expression
approximates $1/(\beta+\gamma)$ to arbitrarily high
relative precision simultaneously on all components:
\[
 P_*(\beta,\gamma)=
 \frac{(\beta+\gamma)^{m-1}}{C_*}
       \sum_{\nu=0}^a
           \left(1-\frac{(\beta+\gamma)^m}{C_*}\right)^\nu
           =\sum_{h,l} c_{hl}\beta^h\gamma^l .
\]
Indeed the ratio in the geometric series has positive
valuation. Each expanded term has valuation $\ge s$.
Use this expression in \eqref{lp:extra} with precision
larger than every loss in \eqref{sl:loss}. For each
term the margin of \eqref{sl:margin} with
$c=c_{hl}\beta^h$, $z=\gamma^{j+il}$ is nonnegative.
The two roots $q_i(\gamma)q_k(\gamma)\gamma^l$
may be replaced by $q_i(\gamma^{j+il})$ by
\eqref{sl:loss}. Apply Proposition~\ref{sl:trace}
through the tower to $T$. The term for $i,k$ now
has character $\psi_I$ and exponent
\begin{equation}\label{lp:descended}
   -\frac{\rho_i\rho_k}{1+\delta_{ik}}
       \sum_{h,l}c_{hl}\beta^h
                     q_i(\Tr_{T/F}\gamma^{j+il}).
\end{equation}
Here the omission convention is that of
\eqref{sl:retain} at $I/F$. This calculation uses only
finite sums and allows margin zero on every term.
If $N_{ik}<0$ the term is invisible. An omitted
index has this property by \eqref{sl:loss}, whose
first bound follows by substitution even for an
omitted index. When $N_{ik}\ge0$ the indices occur
also in the individual calculation since
$\ell(C_0)\le L_*$ at $I/F$.

We verify the projection giving exactly the first
correction in \eqref{lp:corrections}. Put
$H(U)=\prod_{\gamma'}(U+\gamma')$. In the residue
series for $I$ of \eqref{line:t}, through degree
$N_{ik}$, one has
\[
 t(H(\beta))=-\beta H'(\beta)/H(\beta)
      =\sum_{\gamma'}\frac{\gamma'}{\beta+\gamma'}-m .
\]
Here $t(\cdot)$ denotes the normalized Euler derivative
in that formula. Indeed the coefficients of $H$ are
ground scalars and $t(\beta)=-1$ by
Lemma~\ref{line:support}. Every summand in $H(\beta)$
has valuation at least $-ms$ and there is no initial
cancellation in the sum. Thus logarithmic differentiation
at this precision is valid. The projection of this
last display satisfies
\begin{equation}\label{lp:project}
 (-1)^{j-1}\beta^{j-i}P_{i,j}(t(H(\beta)))
      \simeq \sum_{\gamma'}
                  \frac{(\gamma')^j}{(\beta+\gamma')^i}
\end{equation}
through gain $N_{ik}$ over weight $(i-j)s$.
To see this write the numerator of
$\gamma'/(\beta+\gamma')$ over $(\beta+\gamma')^i$
as $\gamma'(\beta+\gamma')^{i-1}$. Replace the inverse
denominator by $P_*(\beta,\gamma')^i$, and in this
power keep only the pure terms, since $v(p)>N_{ik}$.
After summing over $\gamma'$ the coefficients are
ground scalars. Thus in the numerator precisely the
term of degree $i-j$ in $\beta$ survives the projection
to exponents $Nj$ modulo $i$ in integral field grades.
Its coefficient is $\binom{i-1}{j-1}\equiv(-1)^{j-1}$
modulo $p$. This gives \eqref{lp:project}. The use
of scalar support here is through the precision in
\eqref{line:loss}, with $N$ the individual Swan conductor.

Taking the $i$-th power of the sum in
\eqref{lp:descended} gives the right side of
\eqref{lp:project} to this same precision. Indeed the
pure terms give the sum against $P_*(\beta,\gamma')^i$
by the root property of \eqref{sl:rhoroot} and
\eqref{sl:room}, and mixed terms have additional
valuation at least $v(p)$. By \eqref{line:proj}
and \eqref{line:loss} this identifies the term of
$\kappa_I$, with its sign and diagonal multiplier.
For the other field apply the very same projection
to its individual correction, exchanging $\beta,\gamma$.
Every term on the right of the analogue of
\eqref{lp:project} gains $r_I$ from the trace of a
power of $\beta$. This exceeds the loss
$N_{ik}\le2u_T/p$ on $T$ as proved at the end of
Proposition~\ref{sl:complete}. Thus the second
correction is one. This proves \eqref{lp:corrections},
including when the two permutation breaks agree.

The argument works on all tame extensions and with
tame variations, repeating the minimum presentations
on the required Sylow preparations if necessary.
Equivalently use the very same fields after tame
extension, since the displacement bounds and all
orbit estimates scale. Return by
Theorem~\ref{ret:primary}, Proposition~\ref{ret:base}
and Lemma~\ref{inv:return}.
\end{proof}

\subsection{The first ramification group of an inducing tower}

Use a finite joint preparation as in \S\ref{wit:sec}.
Write $\Gamma^z$ for the upper groups. A totally wild
entry $X$ of degree $m>1$ and Swan conductor $ms$ prime
to $p$ has a first mark $k_X$. By this we mean the least
break of a nontrivial self twist in the prepared group.

\begin{lemma}[The first mark]
If $v_X$ is its last projective break, then
\begin{equation}\label{lp:first}
 k_X=m(s-v_X),\qquad m(s-k_X)\ge k_X .
\end{equation}
\end{lemma}
\begin{proof}
Apply the calculation of Lemma~\ref{wit:tensor}
through the proof of irreducibility on $\Gamma^{k_X}$,
using Theorem~\ref{cop:all}. That calculation uses only
the single entry up to this point. The matrices of
$\Gamma^{v_X}$ give by conjugation all self twists trivial
on $\Gamma^{k_X+}$, by Lemma~\ref{res:first} and its
proof. This group, called the first space here, is a
nonzero elementary abelian group. Consequently $X$ becomes
reducible just above $k_X$. All these assertions concern
wild inertia, so they persist on a further tame
preparation with the usual dilation.
\end{proof}

Suppose now
\[
 \begin{gathered}
 m=pb\ge p^2,\quad k=k_{X_1}\le J=k_{X_2},\quad
 R=m(s-k),\quad R_2=m(s-J),\\
 e=(m^2s-S_F(X_1,X_2))/m,\qquad 0<e<k.
 \end{gathered}
\]
The tensor has sole break $z=s-e/m$. Indeed this is its
mean, above both last projective indices. Apply the
observation following Lemma~\ref{ram:metric}.

\begin{lemma}[Directions at the first mark]\label{lp:directions}
Assume $p\nmid S_F(X_1,X_2)$ and put $c=m(k-e)$.
Then $0<c\le k$ and $p\nmid c$.
If $c<k$, then $J=k$ and the first spaces are uniquely
identified by restriction above $c$. Corresponding
nonidentity characters differ by a character of exact
break $c$. If $c=k=J$, the restrictions of the two
first spaces to $\Gamma^k$ are independent.
If $J>k$, then $c=k$ and $X_1$ is induced from a
line over a totally ramified elementary abelian extension
of degree $m$ of single break $k$ on the preparation.
In this case $X_1$ has no self twist of break strictly
between $k$ and $s-k/m$.
\end{lemma}
\begin{proof}
The full denominator of $z$ implies wild irreducibility
of the tensor. Its last projective index is $s-k/m$,
since a scalar tensor has scalar factors. Its first
mark by \eqref{lp:first} is therefore $c$. It inherits
the self twists of both factors, and
$c\equiv S_F(X_1,X_2)\pmod p$. If $J>k$, a last
nonscalar matrix on $X_1$ gives the same conjugation
character on the tensor, proving $c=k$.

For $J=k$, take $h\in\Gamma^{s-k/m}$. The quotient of
the two conjugation characters is trivial if both matrices
are scalar and has break $c$ otherwise. When $c<k$ the
two first characters therefore agree above $c$, and every
nontrivial first character occurs this way. Restriction
above $c$ is injective on each first space. For $c=k$
a common nontrivial restriction at $k$ gives intertwiners
on the two factors whose tensor commutes with $\Gamma^k$.
This contradicts irreducibility of the tensor there.

It remains to prove the tower assertion for $J>k$.
At cumulative degree $q=1,p,\ldots,m$ write $P_q$ for
a block of the first entry, $Q_q$ for the restriction of
the second and $a_q=k+q(s-k)$. We prove inductively
that the first mark of $P_q$ at $q<m$ is $k$. Select a
cyclic step of that break using a first intertwiner. The
group at $k$ permutes its eigenspaces transitively and
the intersection with the step subgroup acts irreducibly
on each. Otherwise the translates of a proper invariant
subspace would give a proper subrepresentation on the
group at $k$. This intersection is the group at $k$ over
the new base.

Thus at any stage reached, $P_q$ of degree $m/q>1$
has slope $a_q$, Swan conductor prime to $p$, and first
mark $j\ge k$. The restriction $Q_q$ is irreducible with
first mark $k+q(J-k)$ and last index $a_q-qJ/m$, by
the subgroup formula above $k$. The tensor has sole
break $a_q-qe/m$, of denominator $m^2/q$, by restriction
of the scalar disagreement. Applying \eqref{lp:first}
to this tensor and using the self twists of both factors
gives
\[
 k+m(\min(j,J)-k)\le\min\{j,k+q(J-k)\}.
\]
Since $q<m$, this forces $j=k$. This proves the induction.
A self twist of the excluded break $h$ would at stage $q$
have break $k+q(h-k)$ strictly below the last projective
index $a_q-qk/m$. Its intertwiner commutes with the
matrix realizing the first inducing twist and so induces
a self intertwiner on the chosen eigenspace. Iteration
would give a nontrivial self twist of a line.

Finally $\Gamma^{k+}$ lies in every step subgroup and
is normal, and $\Gamma^k$ acts transitively on the
final labels by the successive steps. Its permutation
image is central of exponent $p$. A transitive abelian
permutation group is regular and is its own centralizer.
This proves the elementary abelian assertion.
\end{proof}

We will use the following numerical consequence of the
bound for changing the last coefficients. Write
$k_1=k,k_2=J$, $R_1=R$, and
\[
              a_i=ps-(p-1)k_i=k_i+R_i/b.
\]
Consider the region
\begin{equation}\label{lp:outside}
            (p-3+2/b)J+(1+1/m)e\ge(p-2)s .
\end{equation}

\begin{lemma}[The complementary half]
Under \eqref{lp:outside} one has $2e>a_2$.
\end{lemma}
\begin{proof}
If $2e\le a_2$, substitution of
$J\le(ps-2e)/(p-1)$ and $b\ge p$ bounds the left side
by $(p-2)s+(-1+4/p+1/m)e<(p-2)s$. In particular, when
moving the entry with larger first mark, it is $a_2$
which gives the available half. If a resulting test with
pair Swan conductor prime to $p$ and deficit below both
new marks retains the original inducing twist of break
$J$, its new mark $j$ cannot be less than $k$. Otherwise
$ j<J<s-j/m$ by $R_2\ge J$, contradicting
Lemma~\ref{lp:directions} applied to the moved pair.
\end{proof}

\subsection{A common witness on the compositum}

Henceforth put $b=pd$ with $d\ge p$ a power of $p$.
Assume the hypotheses of Lemma~\ref{lp:directions}
and \eqref{lp:outside}. Choose two cyclic steps $K_i/F$
of degree $p$ from the first spaces, matching the characters
when $c<k$. They are distinct. Put
\[
  X_i=\Ind_{K_i/F} C_i,\qquad W=K_1 K_2,\qquad
  V_i=C_i|_{W_W},
\]
where subscripts on induction indicate the extension of fields.

\begin{lemma}[Breaks over the compositum]
The breaks of $W/K_i$ are $c,c$ if $J=k$ and
$k+p(J-k),k$ if $J>k$. In the notation
of \eqref{lp:orders}, the values $u,\rho$ are independent
of $i$, and $n,A$ are prime to $p$.
\end{lemma}
\begin{proof}
The breaks $c_i$ of $W/K_i$ are given by
\[
 (c_1,c_2)=
 \begin{cases}
 (c,c)&(J=k),\\
 (k+p(J-k),k)&(J>k).
 \end{cases}
\]
Indeed restrict the quotient of the two step characters
when $c<k$ and use the subgroup theorem. At $c=k=J$
use independence on the group at $k$. For $k<J$ apply
the two affine changes of numbering. Define
\begin{equation}\label{lp:orders}
 \begin{gathered}
 u=pa_i-(p-1)c_i,\qquad n=du,\qquad
 \ell=(b-1)c,\qquad A=pn-\ell,\qquad t=A/p,\\
 r_i=d(u-c_i),\qquad l_i=ba_i-\ell,\qquad
 l_i=pt-(p-1)r_i,\qquad
 \rho=p l_i-(p-1)R_i.
 \end{gathered}
\end{equation}
The quantities $u,\rho$ are independent of $i$.
Here $n$ is integral prime to $p$, since
$n=R+bk-d(p-1)c$ for equal marks and
$n=R_2+b(J-k)+dk$ otherwise. We have
$r_i<t$, $l_i>R_i$ and $p\nmid A$.
\end{proof}

\begin{proposition}[A common witness]\label{lp:witness}
Both $V_i$ are totally wild of slope $u$ and
\begin{equation}\label{lp:swans}
 \begin{aligned}
 A_{V_i}&=(b-1)(bu-(p-1)c),\\
 S_W(V_1,V_2)&=b^2u-me .
 \end{aligned}
\end{equation}
There exists a totally wild $T$ over $W$ of degree $d$
and Swan conductor $n$ satisfying
\begin{equation}\label{lp:pairT}
          S_W(V_i,T)=bn-\ell.
\end{equation}
The representations $C_i^0=\Ind_{W/K_i}T$ and
$X_0=\Ind_{W/F}T$ are totally wild of Swan conductors
$ba_i,N$, respectively, and
\begin{equation}\label{lp:low}
        S_{K_i}(C_i,C_i^0)= A_{C_i^0}+l_i .
\end{equation}
\end{proposition}
\begin{proof}
The block $C_i$ is irreducible through $k_i$ by the
eigenspace argument of Lemma~\ref{lp:directions}. It has
Swan conductor $ba_i$ prime to $p$. When $c_i\le k_i$
restriction preserves irreducibility since the subgroup
contains the groups strictly above $c_i$ if $c_i<k_i$.
For equality, necessarily $c_i=k_i=c=k=J$. Here
the tensor is irreducible on $\Gamma^k$. A restriction
of the step character from the opposite factor cannot
stabilize the selected eigenspace over $\Gamma^k\cap
\Gal(\overline F/K_i)$. Indeed by induction to
$\Gamma^k$ it would stabilize $X_i$ there, contradicting
irreducibility of the tensor as in
Lemma~\ref{lp:directions}. Clifford theory gives
irreducibility on the intersection with the second
step as well. Thus in these cases the nonconstant
adjoint constituents have no invariants through $c_i$
on either side of restriction. For $c_i<k_i$ this
also follows by irreducibility just above $c_i$.
Their Swan after restriction is
\[
       p(b-1)ba_i-(p-1)c_i(b^2-1)
              =(b-1)(bu-(p-1)c)
\]
by \eqref{wit:C} and the subgroup theorem.

In the remaining case $i=1,k<J$, the block $C_1$ is
induced from a line of order $R+k$ over an elementary
abelian extension of degree $b$ and single break $k$,
by the tower in Lemma~\ref{lp:directions}. Each nontrivial
translate differs from that line by a character of
order at most $R$, by the displacement of units under
an automorphism of break $k$. The sum of these orders
is $(b-1)R$ by induction of conductors in the adjoint
and \eqref{wit:C}. All are therefore $R$. As $R>k$,
the positive breaks of $\End C_1$ are $k,a_1-k/b$
of multiplicities $b-1,b(b-1)$, respectively, by
the subgroup theorem on the nontrivial induced quotients.
Now $k<c_1<a_1-k/b$ since $R_2>k$. A self twist of
break $c_1$ is impossible. Thus $V_1$ is totally wild.
Restriction leaves the first break and takes the second
to $u-k/d$, proving the formula in this case too.
The pair formula follows by restriction of the sole
scalar disagreement above $J$ through the two steps.

Take a smaller witness for $V_1$ by Theorem~\ref{cop:all}.
Its slope must be $u$, since a different slope would
give pair Swan conductor divisible by $p$. The denominator
$d$ of $u$ forces its degree to be $d$. Now
$A_T=(d-1)n$ and \eqref{wit:adj} gives \eqref{lp:pairT}
for $i=1$. Since $me=mk-c>p(b-1)c$ the normalized
Swan conductor of the pair $V_1,V_2$ is strictly
smaller. Lemma~\ref{ram:metric} gives \eqref{lp:pairT}
also for $i=2$.

The inductions have the indicated Swan conductors by
the different formula and are totally wild by the
full denominator of their slopes. Finally projection
of the tensor through the induction gives
\[
 S_{K_i}(C_i,C_i^0)=bn-\ell+bd(p-1)c_i=b^2a_i-\ell ,
\]
which proves \eqref{lp:low}.
\end{proof}

\subsection{One cyclic induction on a minimal stratum}

We give a calculation to be applied twice. All the letters
inside it are local to this subsection. Let $K/F$ be cyclic
totally ramified of degree $p$, of break $k$, and take
$\psi_F$ of conductor one. Write $\psi_{\rm tr}=\psi_F\Tr_{K/F}$.
We have $p v_F(p)\ge(p-1)k$ by the cyclic break bound.

\begin{lemma}[The character dual to the norm]
There is $q$ of valuation $-(p-1)k$ in $K$ such that
$\psi_{\rm tr}(qy)=\psi_F(\Nr_{K/F}y)$ for $v_Ky>-(p-1)k/p$. The same choice works on
tame extensions with trace characters.
\end{lemma}
\begin{proof}
Choose $q\in K$ such that
\begin{equation}\label{lp:dual}
 \psi_{\rm tr}(q y)=\psi_F(\Nr_{K/F} y)
                 \qquad(v_K y>-(p-1)k/p).
\end{equation}
It exists by additive duality. In the norm of a sum every
mixed orbit is a free orbit giving a trace, of strictly
positive $F$-valuation here by the trace ideal formula.
On residue units the resulting additive character is nonzero
on the residue field, hence $v_K q=-(p-1)k$. The same $q$
works on tame extensions with trace characters. Apply
\eqref{lp:dual} to the tame trace, expanding its norm in
a tame normal closure disjoint from $K$. The mixed orbits
again give traces of strictly positive valuation.
\end{proof}

\begin{lemma}[Approximate roots]
There is a valuation-preserving digit map $j$ such that
$v_K(j(x)^p/x-1)\ge(p-1)k$ for $x\ne0$. It is unique through relative errors
of valuation at least $(p-1)k/p$ and respects sums and
products to that precision.
\end{lemma}
\begin{proof}
Put $\psi_K=\psi_{\rm tr}(D\,\cdot)$ with
$v_K D=-(p-1)k$. Let $j:F\longrightarrow K$ preserve
normalized valuation and satisfy
\begin{equation}\label{lp:root}
              v_K(j(x)^p/x-1)\ge(p-1)k\qquad(x\ne0).
\end{equation}
To construct it use a prime of $K$, its norm on $F$, and
inverse Frobenius on residue digits. Indeed the norm of
any $y\ne0$ agrees with $y^p$ through relative error of
valuation at least $(p-1)k$ in $K$, by the expansion
in powers of $\sigma-1$ in Lemma~\ref{tr:weight}.
The remaining binomial terms cost at least $v_K(p)$.
Conversely any two such roots agree to relative valuation
at least $(p-1)k/p$, by the binomial theorem. At this
last precision $j$ respects products and sums, taking
the minimum input valuation as origin for sums, and
$j(\Nr_{K/F}y)$ agrees with $y$. All these assertions
follow on taking $p$-th powers and hold compatibly under
embeddings and tame extension, with scaled bounds.
We use the digit choice to give bijections on valuation
quotients.
\end{proof}

\begin{lemma}[The coefficient after restriction]
For $s>k$, set $a=ps-(p-1)k$. An inverse line test
with coefficient $x$ of order $<s$ has, after restriction
to $K$, coefficient
\begin{equation}\label{lp:rest}
                    x'=(x+qj(x))/D
\end{equation}
above $a/p$ for the logarithm
$\mathcal L(Y)=\sum_{i=1}^{p-1}(-1)^{i+1}Y^i/i$,
if the original prescription is given above $s/p$.
\end{lemma}
\begin{proof}
For $v_K y=I>a/p$ the norm increment has
$F$-valuation at least $\min(I,(I+(p-1)k)/p)>s/p$.
In the logarithm of the norm, terms of degree $<p$
in the conjugates of $y$ give the trace of the logarithm.
Among the remaining terms the free orbits cost at least
$I+(p-1)k/p>s$ in $F$ by the trace bound. For the fixed
monomials expand each power of the norm increment by
ordered lists of nonempty subsets. Unless the list
itself is fixed its contribution to a fixed monomial
is divisible by $p$ and is invisible by
$v_F(p)+I>s$. The fixed lists give
$\mathcal L(\Nr_{K/F} y)$. In this term one can replace
$x$ by $\Nr_{K/F}j(x)$, since $-s+(p-1)k/p+I>0$.
Apply \eqref{lp:dual} to $j(x)y^i$ term by term.
Division by the prime-to-$p$ denominators is legitimate
on the $p$-primary values by uniqueness of these roots.
This proves \eqref{lp:rest}. For tests given only on
their strict halves the same formula holds above $g$
if
\begin{equation}\label{lp:cut}
              a/2<g<k,\qquad s-g<(p-1)k/p.
\end{equation}
In fact at $I>g$ all intermediate terms of the norm
other than the trace have valuation $>s$, and the
linear and norm terms have valuation $>s/2$.
\end{proof}

Let $C$ have degree $b>1$ a power of $p$ over $K$ with
Swan conductor $ba$ prime to $p$. Let $X=\Ind_{K/F}C$,
of degree $m=pb$ and Swan conductor $N=ms$ prime to $p$.
Write $M,\alpha$ for minimal coefficients of their actual
split partners on $\psi_K,\psi_F$, of monics $Q,P$,
and $B=K[M],E=F[\alpha]$. Take
\[
 \begin{gathered}
 R=b(a-k),\quad H=b(a-g),\qquad h=m(s-g)=pH-(p-1)R,\\
 f(S)=S^p+q S-D M,\quad L=B[\theta],\quad f(\theta)=0,\\
 \mathcal J:E\longrightarrow L,\qquad
       \sum_{i<m}x_i\alpha^i\longmapsto\sum_{i<m}j(x_i)\theta^i .
 \end{gathered}
\]
Here $\theta$ has $B$-valuation $-N/p$ by the Newton
polygon, so $[L:B]=p$, and $v_L(\theta)=-N$.
We use shifts through grade $h$ to mean that addition
and multiplication hold with error strictly above $h$
relative to the minimum and product valuations respectively.

\begin{lemma}[Cyclic induction]\label{lp:cyclic}
Under \eqref{lp:cut}, $L/B$ is cyclic totally ramified
of break $R$. The map $\mathcal J$ identifies shifts
through $h$, compatibly with tame norms. Its inverse
on $K^\times$ agrees with $\Nr_{K/F}$ through this
precision. For $v_E y\ge-(m-1)N-h$ one has
\begin{equation}\label{lp:add}
 \psi_K\ell_Q\big(D^{-b}\Tr_{L/B}\mathcal J y\big)
                           =\psi_F\ell_P(y).
\end{equation}
Write $C[x_0]$ for the entry obtained by projection
with a line $x_0/B$ of Swan conductor $<H$ and lower
inversion. The split partner of $\Ind_{K/F}C[x_0]$
is the lift at $\pi_X$ of
\begin{equation}\label{lp:label}
                (x_0\circ\Nr_{L/B})\circ\mathcal J .
\end{equation}
Only the standard factors are required at degree $m$.
\end{lemma}

\begin{proof}
First $-q$ is a $(p-1)$-st power in $K$. Indeed normalize
the residue character to the absolute trace by a residue
scalar. Formula \eqref{res:cyc} gives this assertion for
the multiplier making $\psi_{\rm tr}$ normalized.
Replacing the residue functional $y\mapsto\psi_F(y)$ by
$y\mapsto\psi_F(y^p)$ multiplies the normalizing factor
by a $(p-1)$-st power of a residue unit, since the
two scalars differ by inverse Frobenius. Hensel's lemma
gives the assertion for $q$. Write $w^{p-1}=-q$.
In $L$ one has
\[
        v_L(w/\theta)=R,\qquad v_L(p)-(p-1)R>h
\]
by $R<bk$ and the cyclic break bound. In
$f(\theta+wY)/w^p$ the mixed terms hence have positive
valuation, and the reduction is $Y^p-Y$. All roots
belong to $L$, with distinct displacements of relative
grade $R$ from $\theta$ for the other roots. A prime
obtained from a power of $\theta$ times a $B$-scalar
has the same displacement, proving the break.

We claim the following estimate, with $K$-valuation
on coefficients and weight $-s$ for $S$.
\begin{equation}\label{lp:polynomial}
 {\rm wt}\big(P^j(S)-D^b Q((S^p+qS)/D)\big)>-N+s-g .
\end{equation}
Here a superscript on a polynomial applies the indicated
map to its coefficients. Fix
\[
              s-g<\beta<\min(s/2,a-g,(p-1)k/p).
\]
On tame extensions take line tests of coefficients $x$
whose orders approach $s$ from below. Vary such a line
by arbitrary characters of order $\le\beta$ in the original
units. These remain of the same order on restriction since
$\beta<k$. The original tests restrict with orders tending
to $a$. Thus the variations do not change the strict-half
coefficients on either field. By \eqref{pair:central}
or \eqref{ld:ratio} their responses are the evaluations
on the two stationary norms. Induction with the trace
character gives, by character separation,
\[
       P(x)\equiv
       \Nr_{K/F}\big(D^b Q(x')\big)
               \pmod{\text{relative grade }>\beta}
\]
on grids with integral scaled $\beta$, taking $\beta$
of denominator prime to $p$. Indeed both signed norms
have sign $-1$, and changing the lower additive character
from $\psi_K$ to $\psi_{\rm tr}$ inserts $D^b$.
The error in using \eqref{lp:rest} instead of an ordinary
coefficient has gain at least $a-g>\beta$ relative to
$M$. Apply $j$, using \eqref{lp:root} and the precision
on sums. This proves the desired estimate at $S=j(x)$,
even with $\beta$ in place of $s-g$ as a lower bound
for the gain. The leading terms cancel, and powers of
degrees $<m$ have distinct weights modulo $\mathbb Z$
at $-s$. Passage to the limit proves \eqref{lp:polynomial}.

The powers through $m-1$ of $\theta$ have distinct
valuations modulo $m$ over $K$. Thus the map on the
successive quotients is bijective. Reduction of products
in these powers is nondecreasing for the weight. Equation
\eqref{lp:polynomial} evaluated at $\theta$ gives the
relation for $\alpha$ to relative precision $>h$.
This proves the assertion on shifts. The inverse on $K$
follows from $j(\Nr y)\simeq y$ at the stated precision.
For tame norms form the product over the embeddings in
a common tame normal closure. The maps commute with the
embeddings through the same precision, which is preserved
in a product of any length.

For \eqref{lp:add} use $\Tr_{L/B}=\ell_f(f'(\theta)\,\cdot)$
and replace $f'(\theta)$ by $q$ at a gain $>h$.
In the basis $\theta^r(DM)^l$, $r<p,l<b$, the two last
coordinates followed by $D^{-b}q$ and $\psi_K$ pick out
the top slot with value $\psi_{\rm tr}(q\,\cdot)$.
Its grade is $-(m-1)N$, and the valuations are distinct
modulo $m$. This also justifies discarding the derivative
error throughout the indicated range. The basis is unit
triangular in powers of $\theta$ since $DM=\theta^p+q\theta$.
On the highest power use
$\psi_{\rm tr}(q j(x))=\psi_F(x)$ by \eqref{lp:dual}
and \eqref{lp:root} for $v_F x\ge-h/m$. This proves
\eqref{lp:add} with conductor exponent $1-(m-1)N$.

For clarity we construct the candidate partner directly.
The character in \eqref{lp:label} has Swan conductor
$<h<N/2$ by the cyclic restriction formula. It gives
a lift at $\pi_X$ by Theorem~\ref{proj:main}. On $F^\times$
its restriction is $x_0|_{F^\times}$ by
\eqref{lp:root}, since $H/b=a-g<k$ and the error
there has relative grade at least $(p-1)k$ in $K$.
Thus the centers agree by induction. The actual induction
has slope $s$ and is totally wild by the full denominator,
since varying $C$ below its half retains slope $a$.
Against a line test with coefficient $x$ of order $<s$,
the ratio of its standard factor to that of $X$ is
$x_0(D(M-x'))^{-1}$ by the lower comparison, the
change to the trace scale and \eqref{pair:central}.
The candidate gives the same ratio. In fact
\[
          \Nr_{L/B}(\theta-j(x))=DM-j(x)^p-q j(x)
\]
agrees with $D(M-x')$ to gain $>H$ in $B$, by
\eqref{lp:rest} and \eqref{lp:root}. Here one may
slightly decrease $g$ in the strict bound \eqref{lp:cut}
when applying \eqref{lp:rest}. There is no leading
cancellation. For a test of order zero take $x=0$.
All ratios hold on the tame extensions by the norm
compatibility proved above. Lemma~\ref{lp:interior} now
identifies the candidate. In particular there is no need
to assume an upper pair Swan conductor in order to place
the two inductions on one exact monic.
\end{proof}

\subsection{The two orders of cyclic induction}

\begin{lemma}[Realization of the two steps]
The two steps of Proposition~\ref{lp:witness}
can be realized simultaneously after a tame extension
of degree prime to $p$, with totally ramified compositum.
\end{lemma}
\begin{proof}
Return to \eqref{lp:orders}. The arithmetic arguments
about marks can be made on wild inertia alone. To realize
the two steps for the comparison, it suffices to pass
to a tame extension of degree prime to $p$. Indeed in
a joint finite quotient take the field fixed by a
Sylow $p$-subgroup as in \S\ref{line:sec}. Choose
nonzero fixed vectors on the first spaces under its
action, using the equivariance of the identification
in Lemma~\ref{lp:directions} when $c<k$. Such vectors
exist since a $p$-group acts on a nonzero space in
characteristic $p$. The characters on wild inertia
extend to characters of order $p$ on the Weil group
here. Kill the kernel of the joint finite quotient
on inertia, where the remaining inertia image is a
$p$-group, and choose the value on a Frobenius lift.
An intertwining matrix on wild inertia is thereby a
self intertwiner for a suitable such extension. Indeed
its line is invariant, and the $p$-th power of the
matrix is scalar. This choice realizes the steps of
Proposition~\ref{lp:witness}. Their compositum is
totally ramified since the characters are independent
on wild inertia. When computing breaks one can still
restrict to the original wild group. In particular
the further elementary abelian tower in the unequal case
is used only to compute the breaks of the adjoint.
\end{proof}

We distinguish the two ranges
\begin{equation}\label{lp:ranges}
 \begin{array}{ll}
 {\rm (i)}&2t<n,\\
 {\rm (ii)}&2t\ge n,\quad k=J,\quad (p-2)k\le pc .
 \end{array}
\end{equation}
In both we retain \eqref{lp:outside}. We give the
estimates explicitly to indicate the interval available
when $p\ge11$.

\begin{lemma}[The two ranges]\label{lp:numbers}
All tests with $c=k$ are in \textup{(i)}.
In both ranges put $g=(1-1/b)c-\epsilon/d$ for
sufficiently small $\epsilon>0$. Then
\begin{equation}\label{lp:g}
 \begin{gathered}
 g>\max(a_1/2,u/p),\quad
 s-g<a_i-g<(p-1)c_i/p,\quad
 s-g<(p-1)k/p,\\
 H_i=b(a_i-g)=l_i+p\epsilon<\min(ba_i/2,bk_i),
 \qquad
 h=m(s-g)=\rho+p^2\epsilon<N/2.
 \end{gathered}
\end{equation}
In \textup{(i)} one also has $g>u/2$.
In \textup{(ii)} write $r=r_i$, $a=a_i$, $l=l_i$,
$G=n-t=(d-1/p)c$, $v=pR-(p-2)c$ and
$h_0=\max(n/p,t-G)$. Then
\begin{equation}\label{lp:v}
 \begin{gathered}
 2(1-1/b)c\le u<4c,\qquad r\ge(d-2/p)c,\qquad
 t=r+c/p,\quad l=r+c,\\
 G>n/p,\qquad h_0<(p-1)r/p,\qquad
 0<v/p<\min(n/p,t/2,t-h_0,G,l/2).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
When $c=k$, $e=(1-1/m)k$ and \eqref{lp:outside} becomes
\[
 (p-2)R_2+(1-2/b)(R-R_2)\le(2p-1/m)k.
\]
Hence
\[
 R\le b(u-k)=R+(p-1)R_2
   \le p(2p-1/m)k/(p-2)<(b-2)k,
\]
using $p(1-2/b)>p-2$ and $b\ge p^2$. Thus
$u<2(1-1/b)k$, equivalent here to \textup{(i)}.
This bound gives $g>u/2\ge a_1/2$ in \textup{(i)}
since $u>a_i$. For $k=J$ one has
\[
 n=bk+R-d(p-1)c,\qquad
                 (p-2)R\le(2p+1)k-(1+1/m)c .
\]
In \textup{(i)} the bound on $u=c+p(k-c)+R/d$ implies
$k<(1+1/p)c$. In \textup{(ii)} use
$R<(2p+1)k/(p-2)$ and $k\le pc/(p-2)$ to obtain
$u<4c$ and $a_1<1.3c$. Thus $g>u/p$ in both
ranges. For unequal marks in \textup{(i)} one has
$a_1<k+(b-2)k/b$ and $s<k+k/p$. These bounds
and $a_i-u/p=(p-1)c_i/p$ give \eqref{lp:g}.
In particular $a_i-g<k_i$ follows from $a_i<2k_i$
and $g>a_i/2$.

For \textup{(ii)} the first line of \eqref{lp:v} follows
by substitution. We have $G>n/p$, $n/p\le2t/p$, and
$G>(r+c)/p$ since $r=d(u-c)<3dc$. These imply
$h_0<(p-1)r/p$. It suffices now to prove $v<n$.
Equivalently,
\[
              (p-1)R<(d+p-2)c+b(k-c).
\]
If $k/c\ge1+3/(4p)$ use $R<(2p+1)k/(p-2)$.
At $k/c=1+3/(4p)$ the right side divided by $c$ is
at least $11p/4-2$, greater than
$(p-1)(2p+1)(1+3/(4p))/(p-2)$ for $p\ge11$,
and its slope in $k/c$ is greater. Otherwise use
\[
 b(k-c)\ge(d-2/p)c-R,\qquad
 R/c<(2p+1)(1+3/(4p))/(p-2)<3-2/p-2/p^2 .
\]
The first inequality is $2t\ge n$.
This proves the desired strict bound. The other upper
bounds follow since $t\ge n/2$, $G>n/p$ and $l>t$.
\end{proof}

\begin{definition}[Scales and coefficient fields]
Fix $\psi_F$ of conductor one and take $d_i$ on $K_i$
as $q$ in \eqref{lp:dual} for $K_i/F$. Choose $d_W\in W$
with $v_W d_W=-p(p-1)k_i-(p-1)c_i$, independent of $i$,
and set
\[
 \begin{gathered}
 \psi_i=\psi_F\Tr_{K_i/F}(d_i\,\cdot),\qquad
 \Psi_W=\psi_F\Tr_{W/F}(d_W\,\cdot),\qquad b_i=d_W/d_i .
 \end{gathered}
\]
Let $q_i$ be as in \eqref{lp:dual} on $W/K_i$ for
$\psi_i$. Use $j_i:F\to K_i$, $j_i':K_i\to W$
as in \eqref{lp:root}, and put $h_i=j_i'(d_i)$,
$y_i=j_i'j_i$. For $T,C_i^0,X_0$ choose minimal
coefficients $z,M_i,\alpha$ of monics $Q,Q_i,P$
on the respective conductor-one scales. Set
\[
 \begin{gathered}
 E=W[z],\quad E_i=K_i[M_i],\quad B_0=F[\alpha],
 \qquad \Psi_E=\Psi_W\ell_Q,\\
 D_i=E[\theta_i],\qquad \theta_i^p+q_i\theta_i=b_i z .
 \end{gathered}
\]
By \eqref{lp:low} and Theorem~\ref{proj:main} the lower
partners of $C_i$ at $\pi_{C_i^0}$ have labels $\xi_i$
on $E_i$ of Swan conductor $l_i$. Use the maps
\[
  J'_i:E_i\longrightarrow D_i,\qquad
  \sum_{j<b}w_j M_i^j\longmapsto\sum_{j<b}j'_i(w_j)\theta_i^j.
\]
In range \textup{(i)} Lemma~\ref{lp:cyclic} applies
directly to this step with lower bound $g$ on increments,
$H=d(u-g)=t+\epsilon$ and upper cutoff $H_i$.
In \textup{(ii)} we initially require the presentations to satisfy
\begin{equation}\label{lp:literal}
   M_i=b_i z,\quad E_i=E
   \quad\text{as fields over }K_i,\qquad
   Q_i(S)=\prod_{\sigma\in\Gal(W/K_i)}
                   \big(b_i^dQ(S/b_i)\big)^\sigma .
\end{equation}
\end{definition}

\begin{lemma}[The lower shifts]\label{lp:lowshift}
In both ranges $D_i/E$ is cyclic of degree $p$ and
break $r_i$. The shifts $J'_i$ identify products, sums
and tame norms through $H_i$ and satisfy \eqref{lp:add}
at the low step, with multiplier $b_i^{-d}$.
Their inverses on $W^\times$ agree with $\Nr_{W/K_i}$
through this precision.
\end{lemma}
\begin{proof}
In \textup{(ii)} the proof of Lemma~\ref{lp:cyclic}
for the field and the shifts requires only the analogue
of \eqref{lp:polynomial}, the digit precision
$(p-1)c/p>a-g$ and $v_{D_i}(p)-(p-1)r>H_i$.
The latter follows from $v_W(p)\ge p(p-1)k$ and
$r<H_i<b(p-1)c/p$. At weight $-a$ on $W$
put $F_i(S)=b_i^dQ(S/b_i)$. In \eqref{lp:literal}
each mixed choice of indices is in a free orbit.
After summation the trace gains at least $(p-1)c/p$
in $K_i$-units over the common weight, by the trace
ideal bound. The constant choices give norms of the
individual coefficients. Applying $j'_i$ therefore
gives $F_i(S^p)$ through gain $>a-g$. Replacing
$S^p$ by $S^p+q_i S$ costs a gain
$(p-1)(a-c)>a-g$ since $(p-2)r>c$.
This proves the needed polynomial estimate. The proof
of \eqref{lp:add} uses only \eqref{lp:dual} on the
last coefficient and the derivative precision just
checked. No projection of $V_i$ at $T$ is used here.
\end{proof}

Put $\widetilde\xi_i=\xi_i\circ(J'_i)^{-1}$ and
$Y_i=\Ind_{D_i/E}\widetilde\xi_i$. These are totally
wild of slope $t$, since their Swan conductor
$l_i+(p-1)r_i=A$ is prime to $p$.

\subsection{Comparison of the two equations}

Use $W$-valuations extended to the algebraic closure.
Put $H_i^*=h_i^p b_i$ and take the two equations over $E$
\[
 G_i(S)=(S^p+h_i S)^p+q_i h_i^{p-1}(S^p+h_i S)-H_i^*z .
\]
At weight $-s$ the constant and leading terms have
weight $-p^2s$ and every other term has greater weight.
Thus each root has degree $p^2$ over $E$ by $p\nmid ms$.

\begin{lemma}[Comparison of the roots]\label{lp:roots}
The roots $Z_i$ can be chosen in one field $\Omega$
so that
\[
 \begin{gathered}
 v_W(Z_2/Z_1-1)\ge s-u/p,\qquad
 \theta_i=(Z_i^p+h_i Z_i)/h_i,\\
 \Omega=E[Z_i]=D_1D_2,\qquad
 [\Omega:D_i]=p .
 \end{gathered}
\]
The break of $\Omega/D_i$ is $R_i$.
\end{lemma}
\begin{proof}
Set $J_0=(p-1)u/p$. We claim
\begin{equation}\label{lp:alignment}
                {\rm wt}(G_1-G_2)\ge -p^2s+J_0.
\end{equation}
Indeed $u/p<c\le\min(k_i,c_i)$, so
$v_W(H_i^*/d_W-1)\ge(p-1)c_i>J_0$ by
\eqref{lp:root}. Take a line with polynomial coefficient
$x$ above $s/p$ of order tending to $s$ from below on
the tame extensions. Such a prescription is possible
since the logarithm through degree $p-1$ is additive
modulo terms of degree $\ge p$ on these increments.
Apply \eqref{lp:rest} twice. The coefficient on $W$
above $u/p$ is
\[
     (x_i^*+q_i j'_i(x_i^*))/b_i,\qquad
                   x_i^*=(x+d_i j_i(x))/d_i .
\]
Here $u>a_i$, and the second norm on increments $I>u/p$
has grade at least $\min(I,(I+(p-1)c_i)/p)>a_i/p$.
The two answers agree modulo valuation $\ge-u/p$ by
duality since the logarithm maps the ideal onto itself.

After multiplication by $H_i^*$ and subtraction of
$H_i^* z$ this gives $G_i(y_i(x))$ modulo valuation
$\ge-p^2s+J_0$. In the $p$-th power use
$y_i(x)^p\simeq j_i(x)$ and $h_i^p\simeq d_i$ at
relative precision $(p-1)c_i$ and
$j_i(x)^p\simeq x$ at precision $p(p-1)k_i$.
In the term with $q_i$ the digit error costs
$(p-1)c_i/p$ in addition to the gain $(p-1)(a_i-c_i)$,
whose sum is $J_0$. All binomial errors cost at least
$v_W(p)$. Also $y_i(x)^{p^2}$ agrees with $x$ to
relative valuation at least $p(p-1)c$, so one may
use a common argument to relative valuation at least
$(p-1)c/p$. This suffices for the powers divisible
by $p$ and for the linear term since
$u-s+(p-1)c/p\ge J_0+\min_i(a_i-s)>J_0$.
For unequal marks this estimate uses $c_2=c$.
Only the nonconstant parts need comparison, and their
coefficients are in $W$. The remaining powers have
distinct fractional weights at $-s$ since $m\ge p^3$.
Taking the limit proves \eqref{lp:alignment}.

At a root $Z_1$ the linear term in a relative increment
for $G_2$ has gain $u-s$ over $-p^2s$. At increment
grade $\tau=s-u/p$ it strictly dominates all higher
terms. Indeed the terms of degree $p$ have initial gain
at least $\min(p(p-1)(s-k_2),(p-1)(a_2-c_2))$,
and
\[
      \tau>\max\{s-c_2,s-k_2,(u-s)/(p^2-1)\}.
\]
For the last inequality use $u<4c\le4s$. Terms arising
with a multiple of $p$ have greater valuation by the
cyclic bound. Since $\tau+u-s=J_0$, successive linear
corrections in $E[Z_1]$ yield $Z_2$ with the stated
precision. The two fields $E[Z_i]$ coincide by degree.

We check that the two subfields are distinct. When $k<J$
their breaks $r_i$ differ. For $k=J$ write $\delta=k-c$,
so $0\le\delta\le2k/p$ by \eqref{lp:ranges} and the
bounds in Lemma~\ref{lp:numbers}. We prove
\begin{equation}\label{lp:adjsep}
                         v_W(h_2/h_1-1)=\delta .
\end{equation}
Approximate a prime $\pi_1$ of $K_1$ maximally in $W$
by $\pi_2\in K_2$. The grade $a_0$ of the difference
is prime to $p$, since an initial of grade divisible
by $p$ could be removed in $K_2$. A generator of
$\Gal(W/K_2)$ has break $c$ and restricts to a
generator on $K_1$ of break $k$. Thus
$a_0+c=p(k+1)$ by displacement on a grade prime to $p$.
In particular $\pi_2$ is a prime. Every conjugate of
$\pi_1$ has this same distance from $\pi_2$. For their
prime monics the difference therefore has exact relative
gain $pk-c$ at weight one in $K_i$-grades, by evaluation
at $\pi_2$ and the distinct classes modulo $p$.
Identification in the prime powers respects products
to that relative valuation and, on inclusion in $W$,
changes elements by relative valuation at least $pk-c$.

On elements of $K_i$-grade $\ge-\delta$ the two
characters $\psi_i$ agree under this identification.
Indeed use \eqref{lp:dual}. Norms of matched elements
agree to relative $F$-valuation at least $(pk-c)/p$
by the resultant in the prime polynomial, since each
term has weight at least $p$ times the input valuation.
Here $(pk-c)/p>\delta$. To detect the difference of
$d_i^{-1}$, pair them with elements of $K_i$-grade
$\ge-(pk-c)$ via these characters. The products have
grade $\ge-\delta$ and multiplicative errors have
strictly positive grade. This compares exactly the
trace characters for the two prime bases. They agree
above this last bound by Newton's identities for the
power sums through degree $p-1$. At equality take
$t_0\pi_i^j$ with $t_0\in F$, $1\le j<p$, $j\equiv c
\bmod p$. The prime monic difference has exact gain
$pk-c$ on the coefficient of degree $p-j$ by the
distinct weight classes. Its multiplier in the Newton
sum is $-j$, a unit, and nonlinear differences have
greater gain since the proper nonconstant coefficients
have positive gain. Varying the residue of $t_0$ detects
the difference. Duality gives exact grade $pk-c$ for
the difference of the inverses. The relative grade is
therefore $\delta$. Upon inclusion in $W$ this becomes
$p\delta$ since $pk-c>p\delta$. Taking approximate
$p$-th roots as in \eqref{lp:root} proves
\eqref{lp:adjsep}, since $(p-1)c>p\delta$.

Now $\theta_1-(h_2/h_1)\theta_2$ has valuation
$-s+\delta$. The initial term is $(1-h_2/h_1)Z_1$,
and errors have valuations at least $-s+\tau$ and
$-a_1+p\tau$, strictly higher since $\tau>s-c$
and $a_1-s=(p-1)(s-k)$. The denominator is $m$
in $W$-grades. This proves $\Omega=D_1D_2$ also for
equal marks. Over $D_i$ the equation of $Z_i$ is
$S^p+h_i S-h_i\theta_i=0$. The derivative argument
of Lemma~\ref{lp:cyclic}, or the displacements of its
roots, gives break $R_i$ since its linear term gains
$(p-1)R_i$ in $\Omega$-grades.
\end{proof}

\begin{proposition}[The upper shifts]\label{lp:upper}
Under the assumptions of Lemma~\ref{lp:lowshift} the
split factor for $X_1,X_2$ equals
\begin{equation}\label{lp:answer}
        \gamma_E(Y_1\otimes Y_2^\vee,
                    \Psi_E(d_W^{-d}\,\cdot)).
\end{equation}
Here and below the complex parameter is suppressed.
The arithmetic factor for $X_1,X_2$ equals
\begin{equation}\label{lp:task}
        \gamma_W(V_1\otimes V_2^\vee,
                    \Psi_W(d_W^{-1}\,\cdot)).
\end{equation}
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lp:cyclic} at the two high steps to
$C_i^0$ and its label $\xi_i$. We get labels $\Phi_i$
at $\pi_{X_0}$ of Swan conductor $<h$ on $B_0$. We
compare the two high shifts with
\[
 \mathcal J_i:B_0\longrightarrow\Omega,\qquad
        \sum_{j<m}x_j\alpha^j\longmapsto\sum_{j<m}y_i(x_j) Z_i^j .
\]
Over $E_i$ the intermediate root $T_i$ of the high
shift satisfies $T_i^p+d_i T_i=d_i M_i$. Map this
relative power basis to that in $Z_i$, with coefficients
carried by $J'_i$. It respects shifts through $h$.
Indeed $pH_i>h$, and the relation maps to
$Z_i^p+h_i Z_i=h_i\theta_i$ through that precision.
The powers have distinct valuations modulo $p$ in the
relative fields, so reduction of products suffices.
The resulting composition agrees with $\mathcal J_i$
through $h$. By Lemma~\ref{lp:roots} both $\mathcal J_i$
agree there since $s-u/p>s-g=h/m$ and
$(p-1)c/p>s-g$.

We also require the relative norm to precision $l_i$
in $D_i$-grades. Express it as the resultant in the
relative monic of degree $p$. For an element of
valuation $j$ in the top field, every term has
valuation at least $pj$ in top units by homogeneity
of the determinant in the weighted basis. Changing
the coefficients by $J'_i$ costs more than $pH_i$
in those units in the evaluation of this resultant.
Dividing valuations by $p$ proves the desired precision,
including for primes. Since
$\widetilde\xi_i\circ\Nr_{\Omega/D_i}$ has Swan conductor
$p l_i-(p-1)R_i=\rho<h$, \eqref{lp:label} yields
\begin{equation}\label{lp:highlabel}
       \Phi_i=(\widetilde\xi_i\circ\Nr_{\Omega/D_i})
                                        \circ\mathcal J_i .
\end{equation}

For $v_{B_0} y\ge-(m-1)N-h$ one has
\begin{equation}\label{lp:hightrace}
    \Psi_E(d_W^{-d}\Tr_{\Omega/E}\mathcal J_i y)
                    =\psi_F\ell_P(y).
\end{equation}
Indeed $z^l Z_i^j$ for $l<d,j<p^2$ is triangular
in the powers of $Z_i$ over $W$, with leading
coefficient $(H_i^*)^{-l}$ at degree $p^2l+j$.
Hence $\ell_Q\ell_{G_i}$ picks the top coefficient
in those powers with multiplier $(H_i^*)^{d-1}$.
The trace gives net multiplier
$d_W^{-d}(H_i^*)^{d-1}G_i'(Z_i)$.
It agrees with $q_i/b_i$ to relative $W$-grade
$>s-g$ since $H_i^*/d_W$ gains $(p-1)c_i$ and
terms of the derivative containing $p$ gain at least
$v_W(p)-(u-s)>s-g$. This multiplier is a unit.
The distinct valuations of the powers modulo $m$
justify discarding the error on the whole indicated
ideal. At the top coefficient $x_{m-1}$ of valuation
$\ge-h/m$ one gets
$\Psi_W(b_i^{-1} q_i y_i(x_{m-1}))=\psi_F(x_{m-1})$
by \eqref{lp:dual} and \eqref{lp:root} twice.
This proves \eqref{lp:hightrace}.

Apply Theorem~\ref{proj:main} at $\pi_{X_0}$, then
\eqref{lp:highlabel} and \eqref{lp:hightrace}. The
result is the Tate factor of the quotient of the two
norm pullbacks in \eqref{lp:highlabel} on $\Omega$
with character $\Psi_E(d_W^{-d}\Tr_{\Omega/E}\,\cdot)$.
Indeed for a ramified character the contributing shell
is contained in the ideal of \eqref{lp:hightrace}.
The maps give bijections on the residue quotients,
preserving measures by equal residue cardinalities and
the conductor exponents. For an unramified character
one has the same prime value and conductor exponent,
which also gives the Euler factors. Since the two
fields have compositum of degree $p^2$, there is one
double coset and the tensor on $E$ is the induction
of this quotient from $\Omega$. The induction constants
are one, by pairing the nontrivial characters of each
odd cyclic quotient with their inverses. This proves
\eqref{lp:answer}. The same double coset calculation on
$K_1,K_2$ gives \eqref{lp:task}.
\end{proof}

\subsection{Below the half of the common witness}

\begin{theorem}[Comparison below half]\label{lp:below}
Under the lower comparison hypotheses of this section
suppose $m=p^2d$, $d\ge p$, $0<e<k$,
$p\nmid S_F(X_1,X_2)$ and \eqref{lp:outside}.
If $2t<n$ the full comparison holds. In particular this
includes all unequal first marks and the boundary $c=k$
under these hypotheses.
\end{theorem}
\begin{proof}
On the preparation of Proposition~\ref{lp:upper}, take
the projection at $\pi_T$ with cutoff $t+\epsilon<n/2$.
By \eqref{lp:pairT} the split partners of $V_i$ have
projections of rank $p$ and Swan conductor $A$ since
$S_W(V_i,T)-p A_T=pn-\ell$. Use lower inversion to
write these projections as the partners of $U_i/E$.
For a line $x/E$ of order $<t$ let $T[x]$ be the entry
given by the lift of $x$ at $\pi_T$. By
Lemma~\ref{lp:cyclic} at the lower step the induction
of $T[x]$ to $K_i$ has label $(x\circ\Nr_{D_i/E})
\circ J'_i$ at $\pi_{C_i^0}$. Thus
\begin{align*}
 &\gamma_E(U_i/x,\Psi_E(b_i^{-d}\,\cdot))\\
 &\quad=\gamma_W(V_i\otimes T[x]^\vee,\Psi_W(b_i^{-1}\,\cdot))\\
 &\quad=\gamma_{K_i}(C_i\otimes(\Ind_{W/K_i}T[x])^\vee,\psi_i)\\
 &\quad=\gamma_{D_i}(\widetilde\xi_i/(x\circ\Nr_{D_i/E}),
                        \Psi_E(b_i^{-d}\Tr_{D_i/E}\,\cdot))\\
 &\quad=\gamma_E(Y_i/x,\Psi_E(b_i^{-d}\,\cdot)).
\end{align*}
The first equality follows by projection and the
smaller comparisons, using \eqref{proj:center} to change
the additive scale. The determinant at $w\in W^\times$
is $(\det U_i)^d/x^b$ there, and $pd^2=bd$ accounts for
the absolute value. The third equality uses projection
at $\pi_{C_i^0}$ and the additive identification of
Lemma~\ref{lp:lowshift}. The other two equalities are
induction.

The determinants of $U_i,Y_i$ agree on $W^\times$.
Indeed
\[
 \det Y_i|_{W^\times}
 =(\det C_i/\det C_i^0)\circ\Nr_{W/K_i}
 =\det V_i/(\det T)^p
 =\det U_i|_{W^\times}.
\]
Use the inverse assertion of Lemma~\ref{lp:lowshift},
the trivial permutation determinant, and
$v_W(\Nr_{W/K_i}w/w^p-1)\ge(p-1)c_i>u$.
The last inequality suffices since $\Sw(\det T)\le u$.
Now Lemma~\ref{lp:interior} gives $U_i\simeq Y_i$.
The required tests over $E$ are available from the
tame tests over $W$, by the equivalence of tame extension
categories in \S\ref{ram:tests}.

Projection at $\pi_T$ on the pair $V_1,V_2$ identifies
\eqref{lp:task} with \eqref{lp:answer}. The determinant
ratio to power $b$ on $W$ is the ratio on $E$ to
power $p$ at the $d$-th power of the argument, and
$b^2=p^2d^2$. This proves the comparison on the
preparation. All calculations apply also on further
tame extensions and with tame twists, which leave the
marks and breaks unchanged in common units. Theorem
\ref{ld:line} preserves distinctness of the classes.
Return by Proposition~\ref{ret:base},
Theorem~\ref{ret:primary} and Lemma~\ref{inv:return}.
Arbitrary scales follow by equality of the centers.
\end{proof}

\subsection{Prescribing the smaller tests beyond the half}

Work now in range \textup{(ii)} of \eqref{lp:ranges}.
The inequalities in \eqref{lp:v}, in particular
$r\ge(d-2/p)c$, allow a simpler
induction of the test than in the general cyclic problem.

\begin{lemma}[Calibration of probes]\label{lp:cal}
One can choose the minimal presentation of $\pi_T$
so that, writing $\lambda$ for the full field scalar,
\begin{equation}\label{lp:log}
  \lambda(1+Y)=\Psi_W\Tr_{E/W}(z\mathcal L(Y))
                          \qquad(v_E Y>n/p).
\end{equation}
Then the embeddings of $E/W$ form one orbit through
upper index $c$. The same transitivity holds for
$E'=W[z']$ of monic $Q'=Q+L$ where $\deg L<d$ and
\[
                     v_E L(z)>-dn+G .
\]
For any such monic take a full scalar $\lambda'$ with
the corresponding prescription \eqref{lp:log}. The
induction of the resulting arithmetic entry $T'$ to
$K_i$ has actual split presentation $b_i z',\lambda'$
on the very same field. This includes \eqref{lp:literal}.
\end{lemma}
\begin{proof}
First we detail the choice in \eqref{lp:log}. Start
with an actual one-step minimal presentation as in
\S\ref{ld:sec}. The rule holds through the closed half,
including its quadratic term. At each successive integral
grade $I<n/2$, $pI>n$, change the last column by a
matrix $D$ of shift $\ge-I$ in field units, giving
$z_1=z+D$. The gain $n-I>n/2$ preserves the strict
and weak groups and the centered normalization. Indeed
corresponding reduced powers differ by this gain, so
the field groups agree modulo the strict matrix group
and the two traces agree on the strict matrix group.
At the half the change in \eqref{split:op} is invisible.
Retain the same action and take its actual new field
scalar. For power increments $Y_1,Y$ of grade $\ge I$
in the two fields the difference has shift $\ge n$.
Thus on $1+Y_1$ the retained strict character equals
\[
 \lambda(1+Y)
   \Psi_W\big(\tr(z(Y_1-Y)(1+Y)^{-1})\big).
\]
The ratio to the desired prescription changes from the
old ratio by $\Psi_W(-\tr(DY))$.
Indeed under the trace the first variation of
$\mathcal L$ at $Y$ is multiplication by $(1+Y)^{-1}$
to the needed accuracy since $Y$ commutes with $z$.
Two insertions and all omitted terms have positive
shift after multiplication by $z$. The ratio on grade
$I$ is additive, as $pI>n$, and the last column against
the field increments gives the perfect last-coefficient
pairing. Choose $D$ to remove it. This proves the
rule by descending induction. Tame transport preserves
it by the norm product and truncation in degrees $\ge p$.

The first mark of $T$ is at least $c$. To see this
let $j_i\ge k$ be the first mark of $C_i$. The last
projective index of $V_i$ is $u-j_i/d$ by restriction
above $c$. The normalized value in \eqref{lp:pairT}
is $u-c/d+c/(bd)$, strictly beyond that index.
The tensor has this sole break by
Lemma~\ref{ram:metric} and the observation after it.
In particular $U=V_i\otimes T^\vee$ is totally wild,
since the reduced denominator of this break is $bd$
by $p\nmid c$. Suppose the first mark of $T$ were
$j<c$. Its last projective index $u-j/d$ would
strictly exceed that of $V_i$, hence would also be that
of $U$. A nonscalar last matrix of $T$ therefore
gives the inverse conjugation character on a nonscalar
last matrix of $U$. By the first-space calculation
following \eqref{lp:first}, this character has break
$j$ and realizes the first mark of $U$. But applying
\eqref{lp:first} to $U$ gives
\[
 j=bd\big((u-c/d+c/(bd))-(u-j/d)\big)=b(j-c)+c .
\]
This forces $j=c$, a contradiction.

Suppose the first loss of transitivity of the embeddings
of $E$ occurs just above $j<c$. After a tame extension
we may work in a totally ramified finite $p$-group
quotient. There exists an order-$p$ character $\epsilon$
of break $j$ trivial on the stabilizer and on the group
just above $j$. Indeed the product of these subgroups
is proper and lies in a maximal subgroup, and the group
at $j$ is transitive. In particular
$\epsilon\circ\Nr_{E/W}=1$. We show that $\pi_T$
and its twist by $\epsilon$ have identical interior
standards on all further tame fields. Use a line
coefficient $x$ of order $<u$ and add a coefficient
$e_0$ of $\epsilon$ in the same orientation. The norm
argument changes by the norm of $1+y$ with
$y=e_0/(z+x)$ of grade $B=n-dj>r$. The elementary
symmetric functions of its conjugates satisfy
\begin{equation}\label{lp:elem}
   d v_W(s_h(y))\ge hB+(d-p^{v_p(h)})j,\qquad 1\le h\le d .
\end{equation}
Indeed in the orbit proof of Lemma~\ref{line:orbit}
integrate only through $j$. A subset of size $h$
has orbit of size at least $d/p^{v_p(h)}$ under
each of these transitive $p$-groups, by counting
incidences. The trace from its stabilizer field gives
the displayed gain. In particular the trace term has
grade at least $n-j>n/2$ and every higher term has
grade $>n$ since $B>2j$. Also $B>n/p$ by
\eqref{lp:v} and $2B>B+j$. The trace against $z$
vanishes on increments above $B+j$ by the same
transitivity. The rule \eqref{lp:log} at $1+y$
therefore uses only its linear term. In
\eqref{ld:ratio} the two changes from the field
character and the line norm now have combined exponent
$-\Tr_{E/W}((z+x)y)=-d e_0$, canceling the trace
term. The extra $\epsilon$ on the norm is trivial.
If the two line coefficients cancel, the same computation
applies. Indeed the sum is still a coefficient on
grades above $u/2$, so its difference from any
ordinary coefficient has order at most $u/2$.
Choose the two initial coefficients by the logarithmic
rule above $u/p$. This gives the stricter bound $u/p$
for the change to a logarithmic coefficient of the
product, so the cancellation in the proof of
\eqref{ld:ratio} applies.
This proves equality, also at zero. The centers agree
since $\epsilon^d=1$. Lemma~\ref{lp:interior} and
Theorem~\ref{ld:line} contradict the first mark of $T$.

Transitivity through $c$ implies that the relative
distances of conjugates of $z$ have grades at least
$c$ in $E$-units. Indeed apply the coset calculation
\eqref{cop:coset} to a prime. Until the first loss of
transitivity every coset contains $|I_j|/d$ elements of
the lower ramification group $I_j$. A coset missed just
after that loss realizes the minimum, giving the upper
index of the loss. This works also with an unramified
part by working over the maximal unramified field.
A prime given by a power of $z$ times a ground element
has the same displacements since $p\nmid n$.
In $Q(z(1+X))$ the coefficient of $X^j$, $1\le j<d$,
has gain at least $(d-j)c$ over $-dn$ by the root
product. These bounds hold term by term in the original
powers of $z$, whose positive powers through $d$ have
distinct weight classes. The monic $Q'$ retains them
since $G>(d-1)c$. Its root has valuation $-n$ in
degree-$d$ units by the Newton polygon. Expansion
about that root gives the same lower bound $c$ on
all relative distances. The coset calculation in
reverse proves transitivity.

Finally let $\gamma=b_i z'$, of valuation $-ba$
in $E'$. Its order is prime to $p$, so $K_i[\gamma]=E'$.
The scalar $\lambda'$ is admissible on this field for
$\gamma$ since the two trace prescriptions coincide
and $ba/2>n/p$. Its restriction to $K_i^\times$ is
the determinant of the induction by transfer. Use
Lemma~\ref{lp:interior} to compare this candidate on
line twists. We give the central value calculation,
since agreement on principal variations would not
suffice here.

Take a twist of coefficient $x$ on $\psi_i$ of order
$<a$ with the logarithmic prescription above $a/p$.
All interior twists permit such a coefficient by
logarithmic duality, taking $x=0$ at order zero.
On $\Psi_W$ its restriction has coefficient
$(x+\delta)/b_i$, $\delta=q_i j'_i(x)$, above $u/p$
by \eqref{lp:rest}. Put $H=\gamma+x$ and $y=\delta/H$.
Then $v_{E'}y\ge L_0=(1-1/p)r$.
In \eqref{lp:elem} use $L_0,c$ in place of $B,j$.
This gives the norm increment above $n/2$ with
only the trace term surviving through $n$. Indeed
$2L_0>r+c$ and
\[
     h(L_0-c)>r \qquad (h\ge2)
\]
by $r\ge(d-2/p)c$. The trace threshold for $z'$
is at most $r+c$ by transitivity. Thus only the
linear term of \eqref{lp:log} is needed at $y$.
In \eqref{pair:central} the lower field argument
after restoring the trace scale is $H+\delta$,
and the upper argument is $H$. The change of the
field scalar and of the line on the norm gives
the inverse of the additive character at
\[
   \Tr_{E'/W}\big((\gamma+x+\delta)y/b_i\big)
                       \equiv d\delta/b_i
                            \pmod{\ker\Psi_W}.
\]
Here $\delta y/b_i$ has grade at least $2L_0-n$
and is invisible by transitivity. This cancels the
difference of the additive terms exactly.

For the Gaussian compare the lower norm argument
$P'$ on $W$ with $\Nr_{W/K_i}(b_i^d P')$ on $K_i$
modulo principal units. The valuations have the same
parity. For even valuation, normalize $\psi_i$ on
residues to the absolute trace, or retain its common
residue scalar. By \eqref{res:cyc} the multiplier
$b_i$ is a residue scalar $a_0$ times a negative square
in initial degree, where the residue character on $W$
is that on $K_i$ scaled by $a_0$. Residue norms act
by Frobenius and preserve square classes. The two
one-dimensional Gaussians therefore differ by the
quadratic character of $-1$. Raising the upper one
to $pd$ and the lower one to $d$ cancels this sign,
since the square of either Gauss sum is the quadratic
character of $-1$ and $p$ is odd. For odd valuation
both are one. The Swan exponents agree by induction
and the odd cyclic induction constant is one. This
proves the asserted standard identity on all the
required tame fields and finishes the proof.
\end{proof}

\subsection{The common character of two induced tests}

Call the entries $T'$ of Lemma~\ref{lp:cal} probes.

\begin{lemma}[Labels of the induced probes]
Each induction of a probe has a label of order at most
$l$ at $\pi_{C_i^0}$.
\end{lemma}
\begin{proof}
The two inductions have labels $\Phi_i'$ at
$\pi_{C_i^0}$ of order at most $l$. Indeed the product
monics of $b_i z$ and $b_i z'$ over $K_i$ agree to gain
$>\ell$ in the integral grades of degree $b$. To check
this evaluate the new monic at $b_i z$. Each conjugate
factor has gain $>G/d$ in $W$-grades, since conjugation
changes coefficients with gain at least $c>G/d$.
The product gives gain $>pG=\ell$ in the common field,
and the lower powers of $b_i z$ have distinct grades
modulo $b$. Here $\ell=ba-l>ba/2$. In the two companion
matrices the difference therefore has shift $>-l$.
As in Lemma~\ref{lp:cal}, the strict matrix group,
the field group modulo that group, and the centered
operators at the half are the same. For a power
increment of grade $I\ge l$ the two multiplication
matrices differ by shift $>I+\ell\ge ba$. The
prescriptions \eqref{lp:log} on these increments agree
after matching the powers. The additional strict
matrix increment is invisible by this same bound.
This proves the assertion on the order of the label.
\end{proof}

\begin{proposition}[The character of an induced probe]\label{lp:probes}
There is a common character $x/E$ of order $<t$ with
\begin{equation}\label{lp:commonline}
       \Phi_i'=(x\circ\Nr_{D_i/E})\circ J'_i .
\end{equation}
It has coefficient $-L(z)$ for $\Psi_E$ above $h_0$
in the logarithmic rule. All characters of order $<t$
occur. At fixed $Q'$ a change of $\lambda'$ by $y$ of
order $\le n/p$ changes $x$ by the character $y_E$
transported on powers $z'\mapsto z$. The assertions
hold on all the testing fields. Moreover
\begin{equation}\label{lp:individual}
 \gamma_W(V_i\otimes T'^\vee,\Psi_W)
                       =\gamma_E(Y_i/x,\Psi_E).
\end{equation}
\end{proposition}
\begin{proof}
Give $S$ weight $-n$ and use $d v_W$ on coefficients.
For a rational function write $\mathcal B$ for the
coefficient of $S^{-1}$ in the expansion outside the
circle of this weight minus that just inside. One
can take the two Gauss valuations arbitrarily close
to the given weight. By partial fractions this difference
is the sum of the residues on the circle. In particular
$\mathcal B(f/Q)=\ell_Q(f(z))$ if $f$ has no poles
there, and derivatives have zero difference. A term
of weight $>-n$ has invisible coefficient under $\Psi_W$.

For a rational function $f$ with a unique initial term
in numerator and denominator set
\begin{equation}\label{lp:expression}
 \mathcal A_L(f)=
 \frac{\lambda'(f(z'))}{\lambda(f(z))}
 \Psi_W\mathcal B\left(S\mathcal L(L/Q)\frac{f'}f\right).
\end{equation}
This is multiplicative on the representatives. If
$f=1+Y$ and $Y$ has weight $I>h_0$, then
\begin{equation}\label{lp:prescr}
            \mathcal A_L(f)=\Psi_E(-L(z)\mathcal L(Y(z))).
\end{equation}
In fact the scalar quotient is the character of the
difference of the traces of $S\mathcal L(Y)$ by
\eqref{lp:log}. Use $\mathcal B$ with the difference
of the two monic logarithmic derivatives. This difference
may be replaced by $(\mathcal L(L/Q))'$ since $pG>n$.
Integration by parts cancels the term with
$S Y'/(1+Y)$ in \eqref{lp:expression}, using
$p I+G>n$. In the remaining term it suffices to keep
$L/Q$ since $I+2G>n$. This gives \eqref{lp:prescr}.
For two probes whose monic increments differ with
gain at least $n-j$, $j<t$, the same argument gives
coefficient $-(L_1-L_2)(z)$ on the quotient for
\begin{equation}\label{lp:diff}
                    I>\max(n/p,j-G).
\end{equation}
Indeed the nonlinear difference gains at least $n-j+G$.

For $w\in K_i$ of positive order $<a$, or $w=0$, let
$w^*=(w+q_i j'_i(w))/b_i$. Then
\begin{equation}\label{lp:generator}
       \Phi_i'(b_i z-w)=\mathcal A_L\big(b_i(S-w^*)\big).
\end{equation}
To see this use the ratio of the two standard factors
of the inductions at an inverse line with coefficient
$w$. The ratio is $\Phi_i'(b_i z-w)^{-1}$ by
\eqref{pair:central}. Compute instead by induction,
using \eqref{lp:rest} for the restricted coefficient.
The field evaluations on inverting the ratio give
the scalar quotient in \eqref{lp:expression}, including
$b_i$ from the trace scale. The determinant arguments
differ by $1+L(w^*)/Q(w^*)$, of grade $>G/d>u/p$
over $W$. Thus the inverse norm contribution has
exponent $-w^*\mathcal L(L(w^*)/Q(w^*))$. The inverse
trace contribution is the coefficient of $S^{d-1}$
in $L$. These are exactly the negative inner residue
and the outer coefficient in \eqref{lp:expression}.
The Gaussian is unchanged. The use of $w^*$ here is
legitimate on the whole comparison half since its
polynomial rule holds above $u/p$. On $K_i^\times$
we have $\Phi_i'=\lambda'/\lambda$ by transfer.

Choose $x_0/E$ with coefficient $-L(z)$ above $h_0$.
It exists by extension of the character on these units,
since $p h_0\ge n>t$, and has order $<t$. Put
\[
       \chi_i=\frac{\Phi_i'\circ(J'_i)^{-1}}
                              {x_0\circ\Nr_{D_i/E}} .
\]
Both factors have order at most $l$ by the cyclic
restriction formula. We claim $\Sw\chi_i\le h_0$.
For \eqref{lp:generator} the norm of $\theta_i-j'_i(w)$
agrees with $b_i(z-w^*)$ to gain $>t$ in $E$-units
by \eqref{lp:root} and $d(p-1)c>t$. When
$w/(b_i z)$ has grade $I>0$, the correction from this
argument to $w^*/z$ has grade at least
$(I+(p-1)r)/p>h_0$.

Here is the generation argument including orders
divisible by $p$. Suppose $\chi_i\circ J'_i$ has order
$I_0>h_0$. Choose $1\le j\le b$ with
$jba\equiv I_0\bmod b$, and $A_0\in K_i$ so that
$1+A_0/(b_i z)^j$ is a detecting unit at that grade.
On a finer tame grid of degree prime to $p$ choose
$A_1,\ldots,A_{j-1}$ so that
\[
 F(U)=1+\sum_{\nu=1}^{j-1}A_\nu U^\nu+A_0 U^j,
                  \qquad F_0(U)=F(U)-A_0 U^j
\]
have successive valuation differences strictly increasing
and near $v_{K_i}(A_0)/j$. Use equally spaced perturbations
of sum zero. Both polynomials split into linear factors
$1-w U$ by lifting the length-one edges. All $w$ have
order strictly between $0$ and $a$ since
$0<I_0\le l<ba$. The grid may come from the ground
field by \S\ref{ram:tests}. At $U=1/(b_i z)$ the
quotient $F/F_0$ has the same detecting initial,
still detected since the lifted value on the original
element is raised to a degree prime to $p$.
By \eqref{lp:generator} divided by its value at zero,
each factor becomes $1-w^*/S$ for \eqref{lp:expression}.
This substitution changes every factor by weight $>h_0$.
Consequently the transformed quotient still differs
from one by weight $>h_0$, even if the separate factors
do not. By \eqref{lp:prescr} its value is the $x_0$
value on the corresponding norm. This contradicts
detection and proves the bound. The same proof for the
quotient of two probes uses \eqref{lp:diff} with its
smaller cutoff.

Below $r$ the norm from $D_i$ induces an isomorphism
on multiplicative groups modulo units of grade $>h_0$.
Indeed valuations of primes are unchanged, and on
every unit grade up to this bound the full product
gives Frobenius, all other terms being deeper by the
cyclic trace bound. Thus $\chi_i=y_i^0\circ\Nr_{D_i/E}$
for unique $y_i^0$ of order $\le h_0$. This identification
commutes with tame norms.

We check $y_1^0=y_2^0$. Given $w_1$, match $d_1w_1$
to $d_2w_2$ by the prime identification of
Lemma~\ref{lp:roots}. The change in $W$ has relative
grade at least $pk-c$, and the corrections in $w_i^*/S$
have weight $>h_0$. Hence the quotient of $1-w_i^*/S$
differs from one by weight $>h_0$. By \eqref{lp:prescr}
the two evaluations of $\mathcal A_L/x_0$ coincide,
where $x_0$ is evaluated at $z$. The pullback of
$y_1^0/y_2^0$ by $\Nr_{D_1/E}$ therefore kills all
$1-j'_1(w_1)/\theta_1$. The preceding generation
argument and the low norm isomorphism give equality
on principal units. On $K_i^\times$ the corresponding
$y_i^0$ equals $(\lambda'/\lambda)/x_0$ since
$j'_i(w)^p$ agrees with $w$ to gain $>t$. This gives
the residue units and a common ground prime. At $b_i z$
the value is $\mathcal A_L(b_i S)/x_0(b_i z)$.
The unit $b_2/b_1=d_1/d_2$ can be approximated in
$K_1$ to relative $W$-grade at least $pk-c$ by
the same prime identification. Thus $y_1^0$ still
agrees with $\mathcal A_L/x_0$ on that unit by
\eqref{lp:prescr}. This gives agreement at $b_2 z$.
The valuations of a ground prime and $b_2 z$ in $E$
are $m,-ba$, which are coprime. This proves equality
on the full group.

Take $x=x_0 y_i^0$. This gives \eqref{lp:commonline}
and its prescription. For the quotient of two probes
one obtains the prescription of \eqref{lp:diff} by
using that cutoff in the divided calculation. It is
the actual quotient since both prescriptions agree
above $h_0$ and descent below $r$ is unique.
A variation $y$ at fixed monic of order $\le n/p$
gives exactly $y_E$ by \eqref{lp:generator}, including
on the prime and the scalars. Indeed the identification
of powers is multiplicative to this order since $G>n/p$.
Use generation once more and the low norm isomorphism.
All $x$ occur. To realize a change of order $j<t$,
$j>n/p$, represent its logarithmic coefficient above
$\max(n/p,j-G)$ by $-\Delta L(z)$ with gain at least
$n-j$ over $-dn$, by last-coefficient duality.
Change $L$ by $\Delta L$, extending the scalar
prescription arbitrarily. By \eqref{lp:diff} the
unrealized change has order at most $\max(n/p,j-G)$.
Iterating leaves a fixed-monic variation.

Finally with scales $b_i^{-1}$ and $b_i^{-d}$ the
identity \eqref{lp:individual} follows from induction,
projection at $\pi_{C_i^0}$, \eqref{lp:commonline}
and Lemma~\ref{lp:lowshift}, as in the proof of
Theorem~\ref{lp:below}. For the change of scale,
\[
 \det Y_i|_{W^\times}=\det V_i/(\det T)^p,\qquad
       x^p|_{W^\times}=(\det T'/\det T)^p .
\]
Use \eqref{lp:commonline} and the inverse shift on
$W^\times$, since both determinants of degree $d$
have order at most $u<(p-1)c$ and the norm agrees
with the $p$-th power to this relative valuation.
The determinants to compare on $W^\times$ are thus
$(\det V_i)^d/(\det T')^b$ and $(\det Y_i)^d/x^b$,
which agree since $b=pd$. This proves
\eqref{lp:individual} with the stated scales.
\end{proof}

\subsection{Recovering the last monic by variation of the scalar}

The following argument uses \emph{any} presentation of
$V_1$ obtained by prescribing the preceding test $T$
in the split list. In particular one need not identify
the coefficient field of $V_1$ by restriction of a
specified coefficient for $C_1$.

\begin{theorem}[Comparison above half]\label{lp:above}
Under the lower comparison hypotheses of this section,
suppose $m=p^2d$, $d\ge p$, $0<e<k$,
$p\nmid S_F(X_1,X_2)$ and \eqref{lp:outside}. In
range \textup{(ii)} of \eqref{lp:ranges} the full
comparison holds.
\end{theorem}
\begin{proof}
We work on the same preparation as in
Theorem~\ref{lp:below}. In Proposition~\ref{split:list}
prescribe the one-step monic $Q$ and character of
Lemma~\ref{lp:cal} for $T$, followed by identity steps.
Use the presentation of $\pi_{V_1}$ in this list,
with coefficient $\beta$, monic $f$ and field
$B=W[\beta]$. Since $S_W(V_1,T)=bn-\ell$ is prime
to $p$, the calculation preceding \eqref{ssep:monic}
applies. In units of $d v_W$ the first differing
depth is $t=(bn-\ell)/p-(d-1)n$. The last proper
depth of $V_1$ in its field units is $A=pt$. In
particular
\[
       v_B\beta=-pn,\qquad v_B Q(\beta)=-bn+\ell .
\]
The $b$ powers $\beta^i Q(\beta)^j$, $i<d,j<p$,
have valuations distinct modulo $b$. The top slot
has grade $-(b-1)(pn-(p-1)c)=-A_{V_1}$.
By \eqref{lp:swans} the pair order at $V_1$ is
$S_W(V_1,V_2)-A_{V_1}=v$. Since $0<v<A/2$, apply
Theorem~\ref{proj:main} at $\pi_{V_1}$. Write $\Lambda$
for the inverse of the resulting label of $\pi_{V_2}$.
Thus $\Sw\Lambda=v$ and
$\Lambda|_{W^\times}=\det V_1/\det V_2$. We have
\begin{align}
 \gamma_W(V_1\otimes V_2^\vee,\Psi_W(w\,\cdot))
     &=\gamma_B(\Lambda,\Psi_W\ell_f(w^b\,\cdot)),
                                      \label{lp:Vpair}\\
 \frac{\gamma_W(V_1\otimes T'^\vee,\Psi_W)}
      {\gamma_W(V_2\otimes T'^\vee,\Psi_W)}
     &=\Lambda(Q'(\beta))^{-1} .       \label{lp:ratio}
\end{align}
Here $w\in W^\times$, and the first equality uses the
center formula and the absolute value in rank $b^2$.

For \eqref{lp:ratio} put $t'=-v_E L(z)-(d-1)n<t$
when $L\ne0$. If $t'>2n/p$, use $Q'$ as a same-degree
successor of $Q$ at $t'$. Its scalar is prescribed
through that half by \eqref{lp:log}. To verify the
successor rule directly, corresponding power increments
$Y,Z$ in $E',E$ of grade $I\ge t'/2$ differ as
matrices by shift $\ge I+n-t'>n/2$. Expand the
logarithm inside the trace. Its linear variation
against $z$ is $(Y-Z)(1+Z)^{-1}$ since $Z$ commutes
with $z$. Two insertions have positive grade after
multiplication by $z$ since $2I+2(n-t')>n$.
The omitted tail has positive grade since $pI>n$.
With $z'-z$ of shift $\ge-t'$ only $Y-Y^2/2$ remains.
This is precisely the strict and closed-half rule
of Lemma~\ref{split:half}, with the new half in the
radical. Hence \eqref{pair:central} applies at the
separation $t$ with this actual $Q'$. On the first
block the only change from $V_1$ to $V_2$ is the
full scalar multiplied by $\Lambda^{-1}$, trivial
at the separating half. This proves \eqref{lp:ratio}.
For $t'\le2n/p$ the same deep change of powers as at
the beginning of the preceding subsection puts $T'$
on $Q$ with a scalar change of order $\le2n/p$,
using \eqref{lp:log} on increments of grade $>2n/p$.
This order is $<t/2$. Moreover
$v_B(L(\beta)/Q(\beta))=p(t-t')>v$ by
\eqref{lp:v}. Thus the formula with $Q$ gives that
with $Q'$. At $L=0$ the assertion is immediate.

Take a minimal coefficient of $\pi_{Y_1}$ on a
conductor-one character $\Psi_E(a_*\,\cdot)$, where
$v_E a_*=-(d-1)n$, and multiply that coefficient by
$a_*$ to obtain $M$ on the $\Psi_E$ scale. Put
$P=\min_E M$, $B'=E[M]$. Then
\[
     v_{B'} M=-bn+\ell,\qquad
     \mathcal I:B'\longrightarrow B,\qquad
        z^i M^j\longmapsto \beta^i Q(\beta)^j
                       \quad(0\le i<d,\ 0\le j<p)
\]
defines a $W$-linear isometry. We prove that it respects
products to relative precision $>v$. Write
\[
 f(S)=Q(S)^p+\sum_{j<p}F_j(S)Q(S)^j,\quad \deg F_j<d,\qquad
 P_0(U)=U^p+\sum_{j<p} F_j(z)U^j .
\]
At weight $-bn+\ell$ for $U$ in $B'$-grades every term
of $P_0$ has weight at least that of $U^p$. Indeed
this follows at $\beta$ from $f(\beta)=0$ and the
distinct weights of the lower slots, and the initial
constant has exactly this weight. We claim
\begin{equation}\label{lp:monic}
            {\rm wt}(P-P_0)>p(-bn+\ell)+v .
\end{equation}

Choose $j_*$ strictly between $v/p$ and the minimum
in \eqref{lp:v}. Take $t'<t$ arbitrarily close to
$t$ on progressively finer tame fields, and realize
it by $L$ of the required weight in $E$. We can
assume $j_*<t'/2$. In \eqref{lp:individual} for
$i=1$ vary the scalar of $T'$ by any character $y$
of order $\le j_*$, including the tame and unramified
variations. On the left \eqref{pair:central} gives
the response $y(-f(z'))$ since $b$ is odd. On the
right the variation is $y_E$ by
Proposition~\ref{lp:probes}. The response there is
\[
                            y_E(-P(-L(z))) .
\]
Indeed the coefficient of $x$ on the $\Psi_E$ scale
agrees with $-L(z)$ to relative gain at least
$\min(t/2,t-h_0)>j_*$ measured at order $(d-1)n+t$.
For a probe sufficiently close to $t$, $x$ has
order $t'$, so the variation preserves its strict-half
coefficient. The determinant in changing from conductor
one restores the norm in $M$ with its displayed scale.
The sign is again negative since $p$ is odd.

Now $Q(z')=-L(z')$. Thus $f(z')$ transfers to
$P_0(-L(z))$ through relative grade $j_*$ in $E$.
The sole leading term is the constant and the power
identification has precision $n-t'>j_*$ by reduction
modulo $Q,Q'$. Character separation gives agreement
of the two evaluations of $P,P_0$ through $j_*$.
If \eqref{lp:monic} failed, a term of the difference
at the weight of $M$ would have gain $\le v$.
The lower powers have distinct weights modulo $p$
there since $p\nmid A$, so the minimum is unique.
At sufficiently close $t'<t$ the same term would
give gain $<p j_*$ in the evaluation in $B'$-grades.
This contradicts agreement through $j_*$. The argument
uses the original monics on all the grids, by tame
transport of the prescribed presentations.

In reducing products in the basis of $\mathcal I$,
the relation for $z$ has error $Q(\beta)$ of gain
$\ell=pG>v$. For $M^p$ the relation $P_0$ holds
exactly on the images of the coefficient slots by
$f(\beta)=0$, and \eqref{lp:monic} bounds the cost
of replacing it by $P$. Every reduction preserves the
lower bound on weight. By distinct weights this proves
\[
 v_B(\mathcal I(xy)-\mathcal I(x)\mathcal I(y))
                         >v_{B'}x+v_{B'}y+v .
\]
The same argument on tame extensions gives compatibility
with norms by the product over embeddings. The additive characters satisfy the exact identity
\[
                 \Psi_W\ell_f(\mathcal I y)=\Psi_E\ell_P(y).
\]
Both sides use just the coefficient of $z^{d-1}M^{p-1}$
by triangularity and monicity.

Put $\rho_0=\Lambda\circ\mathcal I$. This is a character
of Swan conductor $v$. Take $Y_2'$ by lifting
$\rho_0^{-1}$ at $\pi_{Y_1}$ and applying the lower
inverse in degree $p$. This is possible since $v<A/2$.
For every $x$ of order $<t$ use a probe in
Proposition~\ref{lp:probes}. In the common action the
standard ratio is
\[
 \frac{\gamma_E(Y_1/x,\Psi_E)}
      {\gamma_E(Y_2'/x,\Psi_E)}
 =\rho_0(M+L(z))^{-1}
 =\Lambda(Q(\beta)+L(\beta))^{-1}.
\]
Indeed the error of an ordinary coefficient for $x$
relative to $-L(z)$ at the weight of $M$ has gain
at least $\min(t/2,t-h_0)>v/p$ in $E$. The field
grade multiplies this by $p$. This also covers tests
of order zero. The determinant change from conductor
one restores the factor $a_*$ in the argument.
By \eqref{lp:ratio} and \eqref{lp:individual} we
obtain the same expression with $Y_2$ in place of
$Y_2'$. On $W^\times$ the two centers agree since
$\rho_0|_{W^\times}=\det V_1/\det V_2$ and the
factor $(\det T)^p$ cancels in the center identities
of Proposition~\ref{lp:probes}. Apply
Lemma~\ref{lp:interior} to get $Y_2'=Y_2$.

The pair on $E$ at $\Psi_E$ therefore has Tate
factor on $B'$ of character $\rho_0$ at
$\Psi_E\ell_P$. For the scale check, at conductor
one the multiplier on this functional is $a_*^p$,
one factor from the additive character and $p-1$
from taking the top coefficient in powers of $M/a_*$.
The determinant rule for returning to $\Psi_E$
cancels it. The further multiplier in \eqref{lp:answer}
is $d_W^{-dp}=d_W^{-b}$ on $B'$. The exact additive
identity and the isometry $\mathcal I$ identify this
Tate factor with \eqref{lp:Vpair} for $w=d_W^{-1}$,
including prime values, measures and spectral parameter.
This proves equality of \eqref{lp:answer} and
\eqref{lp:task}. Return as in Theorem~\ref{lp:below}.
\end{proof}

\subsection{Moving the column with the larger first mark}

We return to $m=pb\ge p^2$ and allow the original pair
Swan conductor to be divisible by $p$. In this subsection
write $X=X_2$, $Y=X_1$, so that $k_Y=k\le J=k_X$.
Keep $0<e<k$ and suppose $2e>a=ps-(p-1)J$.

\begin{definition}[Variation at the larger mark]
Take a cyclic step $K/F$ of $X$ at $J$ on the Sylow
preparation, $X=\Ind_{K/F}C$. Use the notation of
Lemma~\ref{lp:cyclic} with step break $J$, thus
\[
 R=b(a-J),\qquad L_0=b(a-e),\qquad
 R<L_0<H<\min(ba/2,bJ).
\]
Take $H$ sufficiently close to $L_0$ and $g=a-H/b$.
Then \eqref{lp:cut} holds since $a<2J$ and
$s-g<s/2<(p-1)J/p$. In particular $h=pH-(p-1)R<N/2$.
Write
\[
 X_x=\Ind_{K/F} C[x],\qquad
 \Phi(x)=(x\circ\Nr_{L/B})\circ\mathcal J,\qquad
 \Psi_B=\psi_K\ell_Q(D^{-b}\,\cdot),\quad
 \Psi_L=\Psi_B\Tr_{L/B},
\]
for a character $x/B$ of order $<H$. These inductions
have split partners with the indicated labels at $\pi_X$
by Lemma~\ref{lp:cyclic}.
\end{definition}

\begin{proposition}[Variation at the larger mark]\label{lp:move}
Suppose $p\mid S_F(Y,X)$. In case $Y|_{W_K}$ is
totally wild, assume its strict comparisons
against degree $b$, with center and tame compatibility.
If $Y|_{W_K}$ is reducible
on wild inertia, the comparison holds on the prepared
base. Otherwise it suffices to know the comparisons for
a family of pairs $Y,X_x$ on the tame extensions of this
base, of the same degree and common slope, with pair
Swan conductors prime to $p$ and deficits $e'>e$ in
common units. In any such pair with deficit strictly
below both marks, the smaller mark is still $k$.
\end{proposition}
\begin{proof}
The sole scalar disagreement at $s-e/m$ is above $J$
since $R\ge J>e$. Its restriction has break $a-e/b$.
In the reducible case of Lemma~\ref{ram:blocks}, after
an unramified extension of degree $p$ if necessary,
write the restriction as the sum of the $p$ blocks
$Z_j$. Each has
\[
                   S_K(Z_j,C)=b^2a-be=A_C+L_0
\]
on that field. By the smaller comparisons and projection
at $\pi_C$ write $Z_j=C[\xi_j]$ with the $\xi_j$
of order $L_0$. Every block induces to the same $Y$
on the base in question by Clifford theory. Their
labels $\Phi(\xi_j)$ are consequently identical.
Thus the $\xi_j$ are the full set of translates of
$\xi_1$ by the characters of $\Gal(L/B)$, since
the blocks are distinct and the kernel of norm pullback
is this group of order $p$.

If the blocks are already defined over $K$, the arithmetic
factor is the product of the Tate factors of $\xi_j$
at $\Psi_B$ by induction, the smaller comparisons and
projection. This product equals the factor of
$\xi_1\circ\Nr_{L/B}$ at $\Psi_L$, by the tensor
identity. By \eqref{lp:add} it is the split factor at
$\pi_X$. Here and below the multiplier $D^{-b}$
accounts for the scale on $K$ by \eqref{proj:center}.

Otherwise use primes to denote unramified extensions
of degree $p$. We have $Y|_{W_K}=\Ind_{K'/K} Z_1$,
and the arithmetic factor is the single Tate factor of
$\xi_1$ on $B'$ with the trace of $\Psi_B$.
On the split side $\pi_Y$ belongs to the family at
$\pi_X$ already over $F$. Indeed it does so over $F'$
with label $\Phi(\xi_1)$, and the pair Swan conductor
does not change under unramified lift by
Proposition~\ref{ret:base} and the inclusion of the
variation arguments. Thus Theorem~\ref{proj:main}
gives a label over $E$. Transport it by $\mathcal J^{-1}$
to a character $\beta$ of $L^\times$. By compatibility
with unramified lift its pullback to $L'$ equals
$\xi_1\circ\Nr_{L'/B'}$. Hence
\[
                     \Ind_{L/B}\beta\simeq\Ind_{B'/B}\xi_1 .
\]
In fact restriction of the left side to $B'$ is the
sum of the $\xi_j$, which form a single Frobenius
orbit since the labels were taken at a reference
defined over $K$. Frobenius reciprocity gives the
isomorphism. Odd unramified and cyclic inductions
both have induction constant one. This proves the
comparison including the original prime value.

Suppose now $Z=Y|_{W_K}$ is totally wild. Since
$S_K(Z,C)=bm(a-e/b)=p A_C+pL_0$, projection at
$\pi_C$ gives a partner of degree $p$ and slope $L_0$
over $B$, say that of $\tau$ by lower inversion.
Only a strict comparison at degree $m$ is needed
to see the projection and to obtain the following
identity. Here we assume that the partner of $Z$
and its smaller comparisons are available over $K$,
including on the required tame extensions.
\begin{align}
 \gamma_F(Y\otimes X_x^\vee,\psi_F)
       &=\gamma_B(\tau/x,\Psi_B),\label{lp:movear}\\
 S_F(Y,X_x)&=A_X+\Sw(\tau/x)-(p-1)R .\label{lp:moveS}
\end{align}
In fact the left side of \eqref{lp:movear} is the
comparison of $Z,C[x]$ with the trace character.
The projection formula and
$\det Z=(\det C)^p\det\tau|_{K^\times}$ give the
indicated scale. For \eqref{lp:moveS} use
$p A_C+mb(p-1)J+(p-1)R=A_X$.
The strict comparison just invoked follows here
also directly from Corollary~\ref{sl:witness} whenever
$Z$ has a line witness. In the general case it is the strict comparison assumed
in the proposition.

By Theorem~\ref{cop:all} over $B$ choose a character
$\lambda$ of order $\le L_0$ such that $\tau/\lambda$
has Swan conductor $pt_0$ prime to $p$. We have
$t_0<L_0$ since $pL_0$ is divisible by $p$ by
\eqref{lp:moveS} at the trivial character and
$A_X\equiv-R\bmod p$. In particular $\Sw\lambda=L_0$.
For every $y/B$ of order $<t_0$ use $x=\lambda y$.
Then
\[
   S_F(Y,X_x)=A_X+n_0,\quad
   n_0=pt_0-(p-1)R<h,\qquad e'=J-p(t_0-R)/m>e .
\]
The pair Swan conductor is prime to $p$.
Also $n_0>0$, since $Y$ and $X_x$ have different
wild restrictions by restriction to $K$, and the
strict inequality follows from Lemma~\ref{ram:metric}.
Every $X_x$ retains the self twist of break $J$.
The assertion on the smaller mark now follows from
Lemma~\ref{lp:directions} as observed after
\eqref{lp:outside}.

Assume the comparisons for these tests. That for $y=1$
places $\pi_Y$ in the projection at $\pi_X$ with
cutoff $h$ by Corollary~\ref{pair:tree}, since
$\pi_{X_\lambda}$ already belongs to this family.
Divide its label by $\Phi(\lambda)$ and transfer
by $\mathcal J^{-1}$ to a character $\beta$ on $L$
of Swan conductor $n_0$. By \eqref{lp:add} and
\eqref{lp:movear} the required tests imply
\[
   \gamma_B((\Ind_{L/B}\beta)/y,\Psi_B)
                    =\gamma_B((\tau/\lambda)/y,\Psi_B)
                            \qquad(\Sw y<t_0).
\]
The induction is totally wild of Swan conductor
$n_0+(p-1)R=pt_0$. The determinants agree on
$K^\times$. Indeed on this group
\[
 \beta=(\det Y/\det X_\lambda)\circ\Nr_{K/F}
                              =(\det\tau)/\lambda^p .
\]
The first equality uses the inverse shift on $K$.
For the second, $\det X_\lambda=\det C[\lambda]|_{F^\times}$
and $\det C[\lambda]$ has order at most $a<2J$.
Thus on a norm it equals its value on the $p$-th
power by the norm estimate before \eqref{lp:root}.
The restriction of $\lambda^p$ in the last display
is precisely the determinant of the twisting character
on the rank-$p$ entry.
Lemma~\ref{lp:interior} now identifies the two entries
over $B$. Twisting back by $\lambda$, using induction
and transferring by \eqref{lp:add}, gives the comparison
for $Y,X$. This argument does not require a prior
identification of the inducing direction of $\tau$.
\end{proof}

\subsection{A common step at the smaller first mark}

\begin{proposition}[A common step]\label{lp:near}
Assume the smaller comparisons, the strict comparisons
at $m$ and naturality. Let $X,Y$ be of common coprime
slope $s$ as above and suppose $k=k_X\le k_Y$,
$e\ge k$ and $a=ps-(p-1)k<2k$. Then the full comparison
holds.
\end{proposition}
\begin{proof}
Take a first cyclic step of $X$ of break $k$ on the
Sylow preparation and repeat the notation of
Proposition~\ref{lp:move}, now with $J=k$,
$R=b(a-k)$ and
\[
                  R<H<\min(ba/2,bk).
\]
Lemma~\ref{lp:cyclic} again applies. Write
$Z=Y|_{W_K}$. Induction of conductors gives
\[
           S_K(Z,C)=p A_C+p b(a-e)\le p(A_C+R).
\]
For every label $x$ of order $<H$ the block $C[x]$
has distance $R$ from each of its nonidentity
conjugates, in the sense
\begin{equation}\label{lp:orbit}
        S_K(C[x],C[x]^\sigma)=A_C+R\qquad(\sigma\ne1).
\end{equation}
Indeed the induced entry has degree $m$, slope $s$
and Swan conductor prime to $p$. Use the calculation
in Lemma~\ref{wit:tensor} at its step of break $k$.
The proof only uses that this is an inducing step,
and the nonidentity distances agree by the cyclic
action and Lemma~\ref{ram:metric}.

If $Z$ were totally wild, projection would give
$\tau/B$ of rank $p$ and slope at most $R$.
By Theorem~\ref{cop:all} take $x/B$ of order at
most $R$ with $\Sw(\tau/x)$ prime to $p$. Thus
$\Sw(\tau/x)<pR$. By projection the normalized distance
of $Z$ to $C[x]$ is strictly smaller than
$(A_C+R)/b^2$. The same holds for every conjugate
by invariance of $Z$. This contradicts
\eqref{lp:orbit} by the ultrametric.

Otherwise split $Z$ into its $p$ blocks after an
unramified extension if necessary. At least one
has pair Swan conductor $\le A_C+R$ against $C$,
by averaging. All the others have the same bound
by \eqref{lp:orbit} at $x=1$ and the ultrametric.
Thus all are in the projection with cutoff $H$.
The argument of the reducible case of
Proposition~\ref{lp:move} now applies without change.
Indeed the common upper label only used that the
blocks induce to the same entry and have orders $<H$,
and the unramified orbit argument required the same
bound. For a common wild class use
Proposition~\ref{diag:comparison}. This proves the
assertion also on return.
\end{proof}

\subsection{A range in degree \texorpdfstring{$p^2$}{p squared}}

The preceding proof admits a version in which the
common witness is a line. There is a correction to
the field scalar of its induction. The calculation of
the common character can still be made on the original
line.

\begin{proposition}[Degree $p^2$]\label{lp:square}
Suppose $m=p^2$, $0<e<k=J$, $p\nmid S_F(X_1,X_2)$
and $c=m(k-e)$. Under the lower comparison hypotheses
the full comparison holds if
\begin{equation}\label{lp:smallR}
             pc\ge(p-2)k,\qquad R<(2-3/p)c .
\end{equation}
\end{proposition}
\begin{proof}
Use \eqref{lp:orders} with $d=1$, $b=p$ and
$c_i=c$. Thus
\[
 \begin{gathered}
 a=k+R/p,\quad r=R+p(k-c),\quad n=u=r+c,\quad
 G=(1-1/p)c,\quad l=u,\\
 t=r+c/p=u-G,\qquad A=pt,\qquad v=pR-(p-2)c .
 \end{gathered}
\]
We have $c\le r<5c$, $u<6c$ and
\[
       0<v/p<\min(G,t/2),\qquad
         G>u/p,\qquad t-G<(p-1)r/p .
\]
Indeed the two bounds on $v/p$ follow by
\eqref{lp:smallR} and $r\ge R$. The last inequality
is $r<(p-2)c$. The proof of \eqref{lp:swans} goes
through for the two degree-$p$ blocks. The witness for
$V_1$ is now a line $T$ and \eqref{wit:adj} gives
$S_W(V_1,T)=A$. Its order is $u$ since $t<u$.
The normalized Swan conductor of $V_1,V_2$ is
strictly smaller, so $S_W(V_2,T)=A$. We obtain
\eqref{lp:low} by the same induction. This only needs $p\nmid A$.

Choose $j_*$ with
\[
      \max(v/p,u/p)<j_*<\min(G,t/2).
\]
On $E=W$ write $Q=S-z$ for a coefficient of $T$
on $\Psi_W$ chosen with the logarithm rule above
$j_*$. Use $Q'=S-z'$ with $v_W(z'-z)>-t$ and any
line $T'$ having coefficient $z'$ on this same
range. Such lines exist since $pj_*>u$. We have
$u\ge2c$. On $W/K_i$ use
Theorem~\ref{line:prepared} directly, since the
cyclic step satisfies \eqref{line:bounds} and
\[
            \ell(u)=\min(u/2,(1-1/p)r)\ge G>j_* ,
\]
where $\ell(u)$ is the cutoff of \eqref{line:depth}
for this step. The character $T'$ satisfies its required
quadratic rule there since $3\ell(u)>u$. Thus the
monic of the induction is that of $b_i z'$ and its
full scalar is $T'/\kappa_i'$. We emphasize that
$\kappa_i'$ is retained. Its order is at most $u$,
since the only index is $p$ and
\[
 M_p\le u+(p-1)c-p\ell(u)\le u .
\]
The same holds for $T$. Consequently the proof at the
start of Proposition~\ref{lp:probes} places the two
inductions on the same exact monic with label of
order at most $u$. On grades $>u$ the field corrections
are trivial, which suffices for this assertion.

We check the transport. For
$g=(1-1/p)c-\epsilon$ with small $\epsilon>0$ one
has $g>\max(a/2,u/p)$ and $a-g<(p-1)c/p$,
since $u<6c$ and $p\ge11$. Thus \eqref{lp:g} holds.
The proof of Lemma~\ref{lp:lowshift} applies using
$(p-2)r>c$ and $u<(p-1)c$. The calculations of
Lemma~\ref{lp:roots} and Proposition~\ref{lp:upper}
apply as well. In \eqref{lp:alignment} the powers
remaining after cancellation have degrees $<p^2=m$,
still with distinct weights. The root threshold follows
from $u<6c$, and the separation of the adjoints from
$k-c\le2k/p$. The top-coefficient identity now has
only the term of degree zero in $z$. We get
\eqref{lp:answer} and \eqref{lp:task}.

Apply Proposition~\ref{lp:probes} with $j_*$ replacing
$n/p$ in the cutoff for the prescribed scalar and
$h_0=\max(j_*,t-G)$. We detail why the corrections do
not affect this calculation. The identity
\eqref{lp:generator} compares the two actual standard
factors by inducing directly from $T$ and $T'$.
Its right side therefore takes $\lambda=T,\lambda'=T'$.
On $K_i^\times$ the two corrections are trivial by
Lemma~\ref{line:correction}. Thus the generator and
center identities remain unchanged. The proof of
\eqref{lp:prescr} uses $pG>u$, $p j_*>u$ and
$I+2G>u$ when $I>h_0$. The smaller cutoff for
the quotient is now $\max(j_*,j-G)$ in
\eqref{lp:diff}. Generation and descent use
$h_0<(p-1)r/p$ and $g>u/p$. Fixed-monic variations
through $j_*$ use $G>j_*$. The scale calculation uses
$u<(p-1)c$, so \eqref{lp:individual} holds for all
$x$ of order $<t$.

Finally use the proof of Theorem~\ref{lp:above}
with this cutoff. The first entry can be presented
by a scalar $z$ followed by the degree-$p$ coefficient
of $V_1/T$ at depth $t$. Thus $\beta-z$ has order
$A$ on $B$, and the slots are its powers through
$p-1$. For the ratio \eqref{lp:ratio} twist both
entries by $T^{-1}$. The probe line $T'/T$ has coefficient
$z'-z$ on grades above $j_*<t/2$. This suffices on
the comparison half in \eqref{ld:ratio} since the
change to a coefficient chosen on its own strict
half costs at most $\max(j_*,t'/2)$ in order, where
$t'<t$ is the order of $T'/T$. The change is invisible
on $\Lambda$ since $v/p<t/2$. In recovering the monic
use a scalar variation below $j_*$ and above $v/p$,
choosing $t'$ sufficiently close to $t$. The inequalities
$G>j_*$ and $t-h_0>j_*$ give the required precision.
Now $P_0(U)=f(U+z)$ and the resulting power isometry
has no reduction in $z$ to check. The argument with
$\rho_0$, the center on $W^\times$ and the additive
character applies with $E=W$ and $a_*=1$. This proves
the comparison on the preparation, and hence on return.
\end{proof}

\subsection{Scope of the reduction}

\begin{corollary}[Reduction of the comparison]\label{lp:reduction}
Suppose the comparison is established through degree $m/p$
and the strict comparisons and naturality through degree
$m$ on all the bases in use. At the common coprime slope
$s$ and degree $m\ge p^2$ it suffices to establish the
following cases for different classes, including on
the tame extensions.
\begin{enumerate}
\item The deficit is at least the smaller first mark $k$
and $ps-(p-1)k\ge 2k$.
\item One has $0<e<k$ and
$(p-3+2/b)J+(1+1/m)e<(p-2)s$.
\item The Swan conductor of the pair is prime to $p$,
$0<e<k$, and \eqref{lp:outside} holds. In degree
$p^2$ omit those with equal marks satisfying
\eqref{lp:smallR}. In degree $m\ge p^3$
retain only $k=J$, $0<c=m(k-e)<(p-2)k/p$.
\end{enumerate}
\end{corollary}
\begin{proof}
At zero deficit apply Proposition~\ref{lp:zero}.
If $e\ge k$, use the first case or
Proposition~\ref{lp:near}.
For a pair of positive deficit outside the first two
cases we have $2e>a_2$.
If its pair Swan conductor is divisible by $p$ use
Proposition~\ref{lp:move}, returning from the preparation
as in Theorem~\ref{lp:below}. It remains to handle
pairs with Swan conductor prime to $p$, possibly with
new marks. Apply the first two cases or
Proposition~\ref{lp:near} to the new pair if applicable. Otherwise at degree at least $p^3$
use Lemma~\ref{lp:numbers} and
Theorems~\ref{lp:below} and~\ref{lp:above}. For $p^2$
use Proposition~\ref{lp:square}. This leaves
exactly the asserted list of sufficient tests.
\end{proof}

The next sections treat the first two cases and the
residual tests in the third. In degree $p^2$, Proposition~\ref{lp:move} reduces the
tests and Proposition~\ref{lp:square} handles a portion of them. The margins in the two arguments with the common witness
are different, as seen in \eqref{lp:v} and \eqref{lp:smallR}.

\section{Comparison through a first cyclic step}
\label{lf:sec}

Keep the hypotheses and notation of
Corollary~\ref{lp:reduction}. We first give a direct
argument in the whole first case. The reason for using
two methods at $a=2k$ is that the orbit of the inducing
representation has order $b(a-k)$ at a single member.
On one side the orbit lies below the critical half.
On the other side we can calculate with the original
monics of all distant members.

\subsection{Absolute prescriptions and separation}

\begin{definition}[Absolute prescriptions]
For this subsection use ground units. Write $D$ for a
power of $p$, $D>1$, and $t>0$, $Dt$ an integer prime
to $p$. For a minimal presentation of this slope write
$z,Q,E,\lambda$ for its coefficient, monic, field and
full field scalar. Recall the polynomial $\mathcal L$
of \eqref{lp:rest}. Say the logarithmic prescription
holds above $\theta$ if
\begin{equation}\label{lf:log}
 \lambda(1+Y)=\psi_F\Tr_{E/F}(z\mathcal L(Y))
                                  \qquad (v_F Y>\theta).
\end{equation}
Every such representation admits a presentation
satisfying \eqref{lf:log} above $t/p$. This is the
descending argument at the beginning of the proof
of Lemma~\ref{lp:cal}, which uses only minimality.
These prescriptions through $t/p$ are preserved by
tame transport. For smaller cutoffs we will use only
prescriptions coming from trace on a field lower in
a specified tower.

For monics $Q,Q'$ as here put
\[
 g=Dt+v_F Q'(z)
\]
where $Q'$ denotes the second monic, not a derivative.
This is the minimum gain of the change of coefficients
at weight $-t$ as $Q'-Q$ has degree $<D$ and the power
weights are distinct modulo $\mathbb Z$. It is nonnegative
and symmetric, allowing infinity.
\end{definition}

\begin{lemma}[Gain in the prescription]\label{lf:gain}
Suppose both presentations satisfy \eqref{lf:log}
above $\theta\ge0$. If $t-g>2\theta$, then
\eqref{pair:central} holds on these very presentations
and $S=D^2t-Dg$.
Conversely, if $\theta\ge t/p$ and
$(S-D(D-1)t)/D>2\theta$, then $t-g>2\theta$.
\end{lemma}
\begin{proof}
At zero gain the initials are distinct and the first
step gives the assertion. At positive gain put
$u=t-g$. The second monic is a same-degree successor
at $u$ with nonzero symbol. To verify the scalar
condition take corresponding power increments $Y',Y$
of grade $I\ge u/2$. Their difference has shift
$\ge I+g>t/2$. In the trace against $z$ the difference
of logarithms is the trace of
$(Y'-Y)(1+Y)^{-1}$. Indeed two insertions cost
$2(I+g)>t$. A single insertion can be moved by
cyclicity, since $Y$ commutes with $z$, and the omitted
tail costs $pI+g>t$. Against $z'-z$, of shift $-u$,
only $Y'-Y'^2/2$ is required. This proves the
strict and closed-half rules of Lemma~\ref{split:half}
as in the verification of \eqref{lp:ratio}. The
nonzero terminal symbol follows from the perfect pairing
of the changed last column with the power increments
at grade $u$. Hence the two presentations can be used
together, and \eqref{pair:args} gives the stated exponent.

For the converse, if $g\ge t-2\theta$, insert a third
monic of gain $g_0$ from the first, where
\[
  0\le t-(S-D(D-1)t)/D < g_0 < t-2\theta .
\]
Use a sufficiently fine tame grid. The left inequality
follows from the first separation at depth at most $t$,
and $S$ scales by Proposition~\ref{ret:base}.
A single lower coefficient realizes $g_0$ by the distinct
power weights. The monic is still minimal. A scalar with
the required prescription exists since at grades
$>\theta$ all logarithm terms of degree $\ge p$ have
grade $>t$. Extend the character of these units to the
whole field, with the centered rule at the half. Both
gains from this third monic are $g_0$. By the first part
their two exponents are strictly below $S$, contradicting
Corollary~\ref{pair:tree}.
\end{proof}

\subsection{Retaining a lower presentation}

Take $X=\Ind_{K/F}C$ of degree $m=pb$ at a first cyclic
step of break $k$, $a=ps-(p-1)k$, $R=b(a-k)$. Thus
$C$ is of degree $b$ and slope $a$ with $ba$ prime
to $p$. As in \S\ref{lp:sec} the first mark of $C$
is at least $k$ by irreducibility at $k$.
Suppose
\begin{equation}\label{lf:large}
                           a\ge2k .
\end{equation}
Take $\psi_K=\psi_F\Tr_{K/F}(D_0\,\cdot)$ of conductor
one with $v_KD_0=-(p-1)k$. Use a presentation
$M,Q,B,\lambda$ of $\pi_C$ satisfying \eqref{lf:log}
above $a/p$ in $K$ units.

\begin{lemma}[Retention of the lower presentation]\label{lf:retain}
The embeddings of $B/K$ form a single orbit through
upper index $k$. On $\psi_F$ an actual presentation
of $\pi_X$ is
\[
 \alpha=D_0M,\quad
 P=\prod_{\sigma\in\Gal(K/F)} U^\sigma,\quad
 U(S)=D_0^b Q(S/D_0),\quad B,\quad \lambda .
\]
Moreover if $\lambda$ is multiplied by a character
of $B^\times$ of order $\le 2ba/p$, then the induced
representation corresponding to this change has
the very same presentation with this multiplication
of the upper scalar.
\end{lemma}
\begin{proof}
Apply the transitivity argument of Lemma~\ref{lp:cal}
to $B/K$, now with
\[
                 d=b,\quad n=ba,\quad c=k,\quad r=R .
\]
For precision, if the first loss were above $j<k$,
the character $\epsilon$ constructed there would have
trivial norm pullback, and the field increment in the
standard comparison has grade $B_0=ba-bj>R$. Thus
$B_0>2j$, $B_0>ba/p$, and $ba-j>ba/2$.
Formula~\eqref{lp:elem} kills every norm term beyond
the trace through grade $ba$, since
$h(B_0-j)>B_0$ for $h\ge2$. The trace threshold
for $M$ is at most $B_0+j$ by transitivity through $j$.
Consequently only the linear term is needed in
\eqref{lf:log}, and the cancellation on all interior
tests proved in Lemma~\ref{lp:cal} makes $\epsilon$
a self twist. This contradicts the first mark.

Now $F[\alpha]=B$ because $v_B\alpha=-ms$ is prime
to $p$. The field prescription at the upper closed
half follows by trace from the lower prescription,
since $ms\ge ba$ and $2ba/p<ba/2$. For the asserted
identity on standards use the last calculation of
Lemma~\ref{lp:cal} with $b_i=D_0$, $W=K$ and ground
field $F$. Its only further bounds are
\[
  L_0=(1-1/p)R>2ba/p,\quad 2L_0>R+k,\quad
                               2(L_0-k)>R ,
\]
by \eqref{lf:large} and $b\ge p$. Indeed the correction
from \eqref{lp:rest} divided by $\alpha+x$ has
$B$-grade at least $L_0$. In its norm only the trace
contributes through grade $ba$ by \eqref{lp:elem}.
The trace against $M$ is trivial above $R+k$.
The same linear cancellation therefore holds also
after the allowed multiplication of $\lambda$.
This proves the central identity, including the
Gaussian calculation there, and the determinants
agree by transfer. All these assertions hold with
scaled data after tame extension. Lemma~\ref{lp:interior}
gives the claimed identification.
\end{proof}

\subsection{A common direction}

\begin{theorem}[A common direction]\label{lf:common}
Suppose $X_+,X_-$ at the same coprime slope $s$ have,
on a Sylow preparation, cyclic inducing steps of first
break $k$ given by characters of order $p$ with the
same nonzero restriction to wild inertia. Under
\eqref{lf:large} the full comparison holds with no
condition on the deficit.
\end{theorem}
\begin{proof}
Work on that preparation. We can assume distinct
wild classes by Proposition~\ref{diag:comparison}.
First let the characters agree. Use the common step
$K/F$ and the notation of Lemma~\ref{lf:retain} with
subscripts $+,-$. Work with one multiplier $D_0$.
For a generator $\sigma$ of $\Gal(K/F)$ put
\[
 \begin{gathered}
 A_C=(b-1)ba,\quad r=a-k,\quad
 d_i=\big(S_K(C_+,C_-^{\sigma^i})-A_C\big)/b
                      \qquad(0\le i<p),\\
 l=S_F(X_+,X_-)-(m-1)ms
          =b\left(\sum_i d_i-(p-1)r\right).
 \end{gathered}
\]
The last equality is subtraction of the minus
diagonal in Mackey induction, using \eqref{lp:orbit}.
By Lemma~\ref{ram:metric} either every $d_i\ge r$
or exactly one is smaller, the others equaling $r$.
Here $r\ge a/2$.

Suppose first every $d_i>2a/p$. The monics of the
two entries in each lower pair, on the $\psi_K$ scale,
are
\[
      Q_+(S),\qquad D_0^{-b}U_-^{\sigma^i}(D_0 S).
\]
The transported character satisfies \eqref{lf:log}
by the change of scale. Lemma~\ref{lf:gain} and the
smaller comparison give gain $g_i=a-d_i$ on these
actual presentations. Evaluation at $\alpha_+$ gives
the gain $h$ of $P_--P_+$ in $F$ units,
\[
       h=p^{-1}\sum_i g_i,\qquad
       p(s-h)=\sum_i d_i-(p-1)r=l/b .
\]
In either case of the ultrametric $p(s-h)>2a/p$.
Both upper scalars have prescription \eqref{lf:log}
above $a/p^2$ in $F$ units by the lower prescription
and trace. Thus Lemma~\ref{lf:gain} applies directly
on the two original presentations, giving the same exponent.

On changing the lower additive scale to
$\psi_F\Tr_{K/F}$, the factors $D_0^{-b}$ in both
arguments of \eqref{pair:args} cancel the determinants
of the scale change. The arguments left are
$U_-^{\sigma^i}(\alpha_+)$ and
$(-1)^b U_+^{\sigma^{-i}}(\alpha_-)$ after transporting
the second field back. Their products are precisely
$P_-(\alpha_+)$ and $(-1)^mP_+(\alpha_-)$.
The additive exponent in the product is
$m\Tr_{B_+/F}\alpha_+-m\Tr_{B_-/F}\alpha_-$ by
trace transitivity. All induction constants are one
at the center by inverse pairing. We have shown
equality up to fourth roots of unity coming from
the homogeneous factors. These factors are unchanged
under tame twists. The identity of the scalar
arguments under all tame twists gives equality of
the tame representatives. Theorem~\ref{ret:primary}
therefore makes the remaining quotient one.

Next suppose $d_0\le2a/p$ after reindexing. Then
$l=bd_0>0$. Use projection at $\pi_{C_-}$ with a
cutoff just above $l$ and below $ba/2$. We may write
$C_+=C_-[\eta]$ with $\Sw\eta=l$, so on
$M=M_-$ the actual scalar is $\lambda_-\eta$.
Lemma~\ref{lf:retain} puts $\pi_{X_+}$ at $\pi_{X_-}$
with the same label. Write $P=P_-$, $Q=Q_-$,
$U=U_-$ and $\alpha=\alpha_-$. For the identity
summand in Mackey compare with the minus diagonal
by Theorem~\ref{proj:main}. The quotient of the two
gamma factors on the trace scale is
\[
       \frac{\gamma_B(\eta,\Psi)}
            {\gamma_B(1,\Psi)},\qquad
       \Psi=\psi_K\ell_Q(D_0^{-b}\,\cdot),
\]
where $\ell_Q$ is the last coefficient in the powers
of $M$. The scale follows by \eqref{proj:center}.
For $i\ne0$ the diagonal calculation just made at
$d_i=r$ uses the two original conjugate presentations.
At that separation the change by $\eta$ is trivial
even at the closed half, since $l\le2ba/p<br/2$.
Thus each of these quotients is
$\eta(U^{\sigma^i}(\alpha))^{-1}$ by \eqref{pair:central}
and the same scale change.

Put $Z=\prod_{i\ne0}U^{\sigma^i}(\alpha)$. By partial
fractions the last coefficient for $P$ is
\[
             \ell_P(y)=\Tr_{K/F}
                     \big(D_0^{1-b}\ell_Q(y/Z)\big).
\]
Indeed the derivative of $P$ at $\alpha$ is $Z$
times $D_0^{b-1}$ times the derivative of $Q$ at
$M$, and the last coefficient is the trace after
division by the derivative. Hence
$\psi_F\ell_P=\Psi(Z^{-1}\,\cdot)$. The product
quotient is precisely the quotient from upper
projection, including the Euler factors and the
uniformizer value. Restore the minus diagonal by
Proposition~\ref{diag:comparison}. This completes
the common-step case.

If the two characters are different their quotient
is unramified of order $p$. Write $K_\pm$ for the
steps, $W=K_+K_-$, and $F'$ for the degree-$p$
unramified extension in $W$. Then $W=K_\pm F'$,
and $W/F'$ is cyclic of break $k$. In the preceding
notation calculated over $F'$ all $d_i$ agree, since
$\Gal(W/K_+)$ fixes the plus restriction and permutes
the other conjugates transitively. Hence all are
$\ge r$ and the exponent and upper presentation
calculations apply, using independently chosen
$D_\pm$ on the two steps. Unramified extension does
not change the arithmetic exponents or the monic
gains.

On $F$ there is just one double coset and the tensor
is induced from the single pair of restrictions over
$W$. Use the character $\psi_F\Tr_{W/F}(D_+\,\cdot)$.
Its two monics are $D_+^{-b}U_\pm(D_+S)$, and
the two scalars are the norm pullbacks from $B_\pm$
to $B_\pm W$. The logarithmic rules follow by the
norm product since $pI>a$ on the prescribed units.
Use Lemma~\ref{lf:gain} for this one pair. On restoring
the trace scale the scalar arguments are
$U_-(\alpha_+),(-1)^bU_+(\alpha_-)$.
Their norms to the original fields are
$P_-(\alpha_+),(-1)^mP_+(\alpha_-)$, since each
$\Gal(W/K_\pm)$ restricts onto the other group.
The additive exponents coincide since
$\Tr_{B_\pm W/F}\alpha_\pm=p\Tr_{B_\pm/F}\alpha_\pm$.
The comparison follows as before by tame variation
and Theorem~\ref{ret:primary}. In particular there is
no extraction of a $p$-th root on return from $F'$.

The calculations persist on further tame fields with
the scaled data. Return from the Sylow preparation by
Proposition~\ref{ret:base}, Theorem~\ref{ret:primary}
and Lemma~\ref{inv:return}.
\end{proof}

\begin{corollary}[Nearby marks]\label{lf:near}
The comparison holds for $e\ge k$.
\end{corollary}
\begin{proof}
By Proposition~\ref{lp:near} suppose $a\ge2k$.
At $v=s-k/m$ the first representation $X$ has
$J_X(v)=m(s-k)$. Indeed $J_X(s)=ms$ and the
integrand is $m^2$ above $v$. As $a_X(Y)=m(s-e)$,
Lemma~\ref{ram:metric} gives identical scalar actions
above $v$. For $t\in\Gamma^v$ and $z$ in wild inertia,
$[z,t]\in\Gamma^{v+}$ since wild inertia acts trivially
on the positive ramification grades. Thus $X(t),Y(t)$
give the same conjugation character on wild inertia.
This character is trivial just when the relevant
operator is scalar, by irreducibility. Consequently
the two last projective indices and the two first
marks coincide. The first spaces are identified by
\eqref{lp:first} and its proof. Choose a nonzero
fixed vector on this space on the Sylow preparation
as in \S\ref{lp:sec}. Its two intertwining lines
supply the required inducing characters.
Theorem~\ref{lf:common} applies.
\end{proof}

\subsection{Changing one inducing coefficient}

We next suppose that $0<e<\min(k_1,k_2)$ and put
$u=s-e/m$. We give the specialization argument with
just one side varying. For this argument $k$ denotes
the mark of the varying side, whether smaller or larger.
Use $X=\Ind_{K/F}C$, $Y$ fixed, and the notation
$M,Q,B,\lambda,a,D_0$ for this step as above, but
without \eqref{lf:large}. The lower presentation
may be any minimal one. Choose
\[
 e<\eta<k,\qquad
 Q_z(S)=Q(S)+[z]v_1 S,\qquad v_K(v_1)=-(b-1)a+\eta .
\]
Here $z$ varies over the residue field and brackets
denote the multiplicative lift, with zero at zero.
Gains $\eta$ of this form are dense on tame grids
of degree prime to $p$. In integral grades there
$p\nmid b\eta$ since $p\nmid ba$. We may also arrange
$b(a-\eta)$ odd, by using a specified parity for
$v_K(v_1)$.

\begin{lemma}[Varying one entry]
One may prescribe characters for the $Q_z$ with the
original value at zero and bounded-degree primary digits.
The induced entries $X_z$ remain totally wild and the
pair with $Y$ retains its sole break $u$.
\end{lemma}
\begin{proof}
Take $M_z$ of monic $Q_z$ and keep the relative
prescription of Lemma~\ref{split:half} at
$a-\eta$, including at zero. Extend to the full
field scalars $\lambda_z$ with the original value
at zero. Require bounded-degree digits in the sense
of Lemma~\ref{intp:digits} on the varying principal
units, and fixed values on a fixed power expression
for a prime and on residue lifts, on each unramified
enlargement. These choices are possible. On prescribed
units the old strict character in \eqref{split:square}
is evaluated in fixed matrices and the remaining
calculation is a trace in bounded size, so apply
Lemma~\ref{intp:digits} and the extension argument
following it. One may first prescribe a longer
logarithmic rule whenever compatible, with the same
bounded-degree property. In taking ratios on arguments
of fixed valuation and initial it suffices that the
ratios of the prime values have bounded-degree primary
digits and the residue values are fixed.

Use lower inversion to obtain $C_z$ and put
$X_z=\Ind_{K/F}C_z$. These are totally wild of the
indicated degrees. Indeed the lower entry is scalar
trivial above $a$, and the induction has slope $s$
by restriction above $k$ and the subgroup rule. Its
full denominator forces wild irreducibility.
For $z\ne0$ the lower pair has
\[
               S_K(C_z,C)=b^2a-b\eta .
\]
This follows by the separated rule at $a-\eta$
and the smaller comparison. Also $u>k$ by
\eqref{lp:first}, and $C$ is scalar at $a-e/b$
because its first mark is at least $k$. Therefore
$C_z$ agrees with $C$ at this group by
Lemma~\ref{ram:metric}, since $a-\eta/b<a-e/b$.
The same holds on the conjugates. In particular
$X_z$ retains the scalar at $u$ and above,
$k_{X_z}>e$, and $X_z\otimes Y^\vee$ has sole
break $u$.
\end{proof}

\begin{lemma}[Specialization of one coefficient]\label{lf:special}
With the preceding choices, if the comparison with
$Y$ holds for all $z\ne0$ on arbitrarily large
unramified extensions of degree prime to $p$, including
tame twists, it holds at zero. This assertion uses
the smaller comparisons and the strict comparisons
at degree $m$ over the step fields.
\end{lemma}
\begin{proof}
We can normalize the fixed entries to finite order
of determinant by unramified twists. In all bounded
degree arguments the grid and precisions are fixed
before increasing the residue dimension.

First calculate the arithmetic values against $Y$.
Use Mackey with $Y|_{W_K}$. For a totally wild block
$Z$ of dimension $D$ there, including a block over
the unramified orbit field, we have
\[
 S_K(C,Z)=bD(a-e/b),\qquad
                 b S_K(C,Z)/D-A_C=b(a-e).
\]
Indeed the scalar disagreement at $u$ restricts to
$a-e/b$. These comparisons are given by the smaller
or strict hypotheses. Prescribe the original $C$
with its exact coefficient and identity steps in
Proposition~\ref{split:list}. In this list $Z$ departs
at $a-e$ in $K$ units by Corollary~\ref{pair:tree}.
Every $C_z$ still has zero change at this separation.
Its actual monic and scalar can thus be used against
the same $Z$. To see the evaluation directly, on the
fixed field $Q$ at the opposing coefficient has
valuation $-ba+e$, whereas the added term has
valuation $-ba+\eta$. In the other direction expand
the opposing monic in powers of $Q$. The constant
block is the unique initial upon substituting $M_z$
because $Q(M_z)$ has strictly higher grade than at
the separation. Indeed at weight $-ba+e$ the graded
polynomial has nonzero constant by the nonzero
relative symbol, and all its terms have at least
the weight of this constant. At zero use $Q(M)=0$.
Consequently the two arguments have fixed initial
and the needed ratios are principal. This calculation
uses no minimal presentation of $Z$ past its departure.

The induction constants and scale factors are fixed
except for evaluations of the varying center on a
fixed ground argument. Those evaluations satisfy
the same bounds. In the unramified orbit case apply
the argument on the orbit field to a single comparison,
using norm pullback of $\lambda_z$, as in the proof of
Proposition~\ref{lp:move}. Thus the tame representatives
are constant in $z$ and the arithmetic central values
divided by that at zero are primary with bounded-degree
digits. Here and below constancy of the representative
means constancy in $F^\times/U_F^1$. The same argument
for every interior standard test uses just
\eqref{ld:ratio} on the inducing field. The restricted
test is interior since its order is at most
$\max(j,pj-(p-1)k)<a$ for $j<s$. The untwisted test
also has bounded-degree ratios by \eqref{pair:central},
including the determinant for a change of scale.
All these assertions on standards hold on further
fixed tame grids, uniformly in the test coefficients
in the indicated intervals.

We detail the recovery of the upper presentations.
Use minimal monics $P_z$, coefficients $A_z$ and
scalars $\Lambda_z$ of $\pi_{X_z}$ with
\eqref{lf:log} above $s/p$. No boundedness in $z$
is assumed yet. At a line test $\chi$ of order $j<s$
near $s$ write $x$ for its coefficient, with plus
orientation as in \eqref{ld:ratio}. Take a variation
$\xi$ of order $w<(1-1/p)s$, $w<j$, with coefficient
$v$ on the logarithmic range above $s/p$. Take zero
if the character is trivial there. Put
\[
 D_*=\operatorname{lcm}(1,\ldots,p-1),\quad
 N_i=(-1)^{i-1}\binom{p-1}{i}D_*/i,\quad W=A_z+x .
\]
Then
\begin{equation}\label{lf:diff}
 \prod_{i=1}^{p-1}
 \left(\frac{\Delta_F(\pi_{X_z}\times\chi\xi^i)}
              {\Delta_F(\pi_{X_z}\times\chi)}\right)^{N_i}
                  =\xi(\Nr W)^{-D_*}.
\end{equation}
For the proof use $x+iv$ and $y=v/W$ in
\eqref{ld:ratio}. Choose $x$ also by the logarithmic
prescription above $s/p$, possible by duality since
all terms of degree $\ge p$ have grade $>s$.
On $1+iy$ the field scalar times the line on its norm
therefore uses $W\mathcal L(iy)$ inside the trace.
Its linear term cancels the additive change.
The extra character $\xi^i$ on this norm needs only
terms through degree $p-2$, since
$(p-1)(s-w)>w$. Apart from $\xi(\Nr W)^{-i}$,
the terms left inside the additive character thus
have degrees $2,\ldots,p-1$ in $i$. The moment sums
with weights $N_i$ are zero for these degrees and
$D_*$ in degree one, by the binomial identity.
This proves \eqref{lf:diff}.

The quotient of the evaluations $\Nr(A_z+x)$ and
$\Nr(A_0+x)$ is principal by the ordinary tame tests
and the lower monic calculation. We have the following
two consequences.
\begin{enumerate}
\item For every fixed $\beta<(1-1/p)s$ the upper
monic digits of gain $<\beta$ at $-s$ have bounded
degree. Use \eqref{lf:diff} through a slightly larger
order. Standard comparison gives bounded-degree
digits of the responses. Since $p\nmid D_*$ we can
decode the principal quotient by Lemma~\ref{intp:digits}.
Choose $j$ just below $s$ on a further grid with
denominator $>m$ relative to the parameter grid,
and take $v_Fx=-j$. The powers through $m-1$
are in distinct weight cosets on that grid. On
multiplying back by the fixed evaluation, successive
subtraction recovers the coefficient digits of
$P_z-P_0$, losing at most $(m-1)(s-j)$, as in
\S\ref{intp:spec}. This is as small as desired.
\item The gain of $P_z-P_0$ is at least
$\min(\eta,(1-1/p)s)$. Indeed for $w<\eta$ the
variation on $K$ has order $\le w$ since $\eta<k$.
Write $x'$ for an ordinary coefficient of the
restricted main test, and $v'$ for that of the
variation. We use $j$ so near $s$ that the first
order $pj-(p-1)k$ exceeds $w$. Use $x'+iv'$ in
the lower standard formula. In the ratio at $z$
to zero the variation kills the norm quotient
by gain $\ge\eta$. The quotient of this norm ratio
by the one at $x'$ has gain $\ge\eta+a-w>a$
by polynomial subtraction, so the main test also
gives no change. The two field increments
$iv'/(M_z+x')$ and $iv'/(M+x')$ have shifts at
least $a-w>a-\eta$ and differ by shift at least
$a-w+\eta>a$ by the resolvent identity.
Formula~\eqref{split:strictchange} gives identical
values on them, since the relative correction has
order $a-\eta$. The additive changes and determinant
changes cancel. Thus each response in \eqref{lf:diff}
is identical at $z$ and zero. Decode as above and
let $j$ tend to $s$.
\end{enumerate}

First suppose $e\le s/2$. Take
\[
               (s+e)/2<\beta<(1-1/p)s .
\]
Keep the recovered digits of gain $<\beta$ and
complete the remaining digits by those at zero.
These exact monics still represent the given entries,
with the actual field scalars, by a deep last-column
change of gain $\ge\beta>s/2$. The prescription
\eqref{lf:log} survives above $\theta=s-\beta$:
the corresponding increments of grade $I>\theta$
differ by shift $\ge I+\beta>s$ and the column
change is invisible there. In particular the new
monics agree with $P_0$ to gain $>e$.

Here is a way to read all remaining scalar values
without changing the opposing monic. On the units
$1+x/A_z$ with $v_F x>-s$, their ratios to the
corresponding values at zero have bounded-degree
digits by \eqref{ld:ratio} and the lower standard
comparisons. For $v_F x\ge0$ this follows from
the strict prescription, and otherwise use any
line with coefficient $x$. The norms in this
calculation are now known to full precision.
The same holds after fixed tame extensions with
trace characters. Apply Lemma~\ref{intp:generators}
at the trivial line with $u=A_z$, $w=ms$.
The construction of a signed product realizing
each unit grade uses only the fixed initial of
$A_z$ and chosen ground coefficients. Its norm has
the required initial and bounded-degree digits on
the original grid. One takes grids and residue
extensions of degree prime to $p$ for this generation.
By descending from the highest unit grade, evaluation
on this set of products gives bounded-degree values
on the entire principal group. Explicitly, take
products with initials forming an additive basis at
each grade and use the successive divisions in
Lemma~\ref{intp:digits}. The number of grades and
degrees of the needed ramified extensions are
bounded independently of the residue dimension.
There is no varying inversion of a residue initial.
On residue lifts and a base prime use the center,
which is the restriction of the lower determinant
by transfer, and on $A_z$ the untwisted standard
test. Since $\gcd(m,ms)=1$ these values cover a
prime. Thus all ratios on arguments of fixed
valuation and initial are primary of bounded degree.

Calibrate a monic of $\pi_Y$ above $s/p$.
At nonzero parameters the known exponents and
Lemma~\ref{lf:gain} force gain exactly $e$ from it
to $P_z$, since $s-e>2\theta$. That leading difference
persists at zero. Consequently \eqref{pair:central}
applies throughout on these presentations. The
arguments have fixed initial and bounded-degree
digits by evaluation of the difference polynomial.
This gives a constant tame representative and
primary central ratios of bounded degree also
on the upper split side.

Now suppose $e>s/2$. By (ii) all upper entries can
be placed on $A=A_0$ by a deep edit as above.
Write $E=F[A]$ and $\nu_z$ for the resulting scalar
ratio to the entry at zero. The strict rule and
the centered half give $\Sw\nu_z<ms/2$.
Its values have bounded-degree ratios by the very
same standard tests and generation just proved,
now on a fixed field. We claim
\begin{equation}\label{lf:detected}
                         \Sw\nu_z\le m(s-\eta).
\end{equation}
For $s/2<w<\eta$ and $j$ sufficiently near $s$
repeat the lower calculation in (ii) with one
variation. The proof there did not use $w<(1-1/p)s$.
Using \eqref{ld:ratio} on the common coefficient field
therefore gives
\[
             \nu_z(1+v/(A+x))=1,\qquad
                        v_F v=-w,\quad v_F x=-j .
\]
Suppose the top nontrivial grade in $F$ units is
$r>s-\eta$, so $r<s/2$. Choose $1\le i\le m$ and
$c_0\in F$ with $v_F c_0+is=r$ giving a nontrivial
value on $1+c_0/A^i$. On a finer tame grid of
degree prime to $p$ take $v_F x=-s+\delta$ for
arbitrarily small $\delta>0$, and put $v=c_0/(-x)^{i-1}$.
Then $w=s-r+(i-1)\delta$ is admissible and
$2(s-w)>r$. Choose $i$ units $t_l$ with distinct
residues and units $b_l$ solving
$\sum_l b_l t_l^d=\mathbf1_{d=i-1}$ for $0\le d<i$,
by Vandermonde inversion. Multiply the detected units
with $b_l v,t_l x$ in place of $v,x$. All products
of two increments have grade $>r$. The resolvent
series gives $1+c_0/A^i$ through $r$ since all later
terms have higher grade. This contradicts the
nontrivial value after norm transport and proves
\eqref{lf:detected}.

A single generic comparison now puts $\pi_Y$ in
the projection at $\pi_X$ with cutoff just above
$l=m(s-e)$ and below $ms/2$, by
Corollary~\ref{pair:tree} and Theorem~\ref{proj:main}.
Let $\mu$ be its label. Then $\nu_z/\mu$ has order
$l$ and a fixed leading functional at every parameter
including zero by \eqref{lf:detected}. The Tate
calculation on this fixed field has bounded-degree
central ratios and constant tame argument. Indeed
the coefficients on the closed half can be lifted
by additive duality in successive grades from the
linear and divided-square rule. Their initials are
fixed and the successive corrections are read by
linear functionals of the character digits, as in
Lemma~\ref{intp:digits}. Evaluate the stationary
formula with these coefficients. The half sum
depends only on the common initial and the varying
character is evaluated on arguments of fixed
valuation and initial. This proves the assertions
also in this case.

Finally, on each sufficiently large enlargement
the tame representatives coincide, by constancy and
generic equality. Theorem~\ref{ret:primary} leaves
a primary quotient. This quotient is one off zero
and its exponent digits have bounded degree on the
whole residue space. To bound the exponent one
may normalize the two families at a fixed nonzero
point, where equality is known. Lemma~\ref{intp:digits}
forces equality at zero. The exponents agree by the
fixed leading data, and wild distinctness by
Theorem~\ref{ld:line} gives trivial Euler factors.
Return using \eqref{ret:actual} and prime-to-$p$
degree as in Lemma~\ref{inv:return}.
\end{proof}

\subsection{Calibrating through a given index}

We use the normalized wild different
\[
   \Omega(L/H)=
   \frac{v_L(\mathfrak D_{L/H})-e(L/H)+1}{e(L/H)} .
\]
This is the integral of the codimension of invariants
in the permutation action on the embeddings divided
by their number. This follows by applying induction
of conductors to the trivial character. It is also
the gain in the trace ideal inequality in $H$ units.
In a tower we add the gains after conversion to
common units.

\begin{lemma}[Calibration]\label{lf:cal}
Suppose $C$ has degree $b$, slope $a$ as above and
first mark at least $k$. If
\begin{equation}\label{lf:margin}
                R=b(a-k)>\frac p{p-1}k ,
\end{equation}
there is a presentation $M,Q,B,\lambda$ transitive
through $k$ with the logarithmic rule above
$(R+k)/p$ in $B$ units.
\end{lemma}
\begin{proof}
Use the descent of Lemma~\ref{lp:cal} initially
to grades $>ba/p$. Write $n=ba$ and suppose the
rule holds above the integral grade $i\ge R$.
If the first loss is just above $j<k$, we claim
$B_j=n-bj\le i$. Otherwise run the self twist
test of that lemma at $j$. The trace threshold
against $M$ is at most $B_j+j<2B_j$, so the scalar
rule is linear on grades $\ge B_j$, also with
tame norm transport since all nonlinear terms cost
at least $2B_j$. In \eqref{lp:elem} every term of
degree $h\ge2$ has grade strictly greater than $n$.
Indeed
\[
      (h-1)B_j>p^{v_p(h)}j
\]
by \eqref{lf:margin}, using $h/(h-1)\le p/(p-1)$
for $h\ge p$. The trace term is of grade at least
$n-j>n/2$. The cancellation in Lemma~\ref{lp:cal}
again gives a self twist against the first mark.
This proves the claim. The same exclusion applies
as soon as the prescription holds on all grades
$>R$, including when it was already obtained there
initially.

If the loss occurs later, the trace threshold is
at most $R+k$. Otherwise it is at most $i+j$ by the
claim. Thus at each remaining grade $i>R$ we have
$pi$ above the trace threshold. In the column
adjustment of Lemma~\ref{lp:cal}, this inequality
suffices for multiplicativity at $i$ because the
omitted terms are in the field. In comparing two
prescriptions every change of a multiplication
matrix gains $n-i$. Terms of degree at least two
with such a change are therefore already invisible
by matrix shift. This proves the rule through all
grades $>R$ and gives transitivity through $k$.
For grades $i\le R$ with $pi>R+k$ every edit has
gain $n-i\ge bk$. It preserves the transitivity:
the coefficients of positive powers $X^h$ in the
normalized relation at $M(1+X)$ have lower bounds
$(b-h)k$, term by term by the distinct power weights,
as in Lemma~\ref{lp:cal}. These bounds persist.
Continue the same descent, obtaining the assertion.
\end{proof}

\begin{lemma}[A step of the tower]\label{lf:towerstep}
Let $K/H$ be cyclic totally ramified of degree $p$
and break $h$. Put $a_0=pt-(p-1)h$, where $t>h$.
Take a lower entry of degree $d$ over $K$ and
slope $a_0$, with $da_0$ prime to $p$, allowing
a line. Suppose the lower field $L/K$ is transitive
through $h$ and its scalar satisfies the logarithmic
rule above $(a_0-\omega)/p$ in $K$ units where
$\omega=\Omega(L/K)$. If
\begin{equation}\label{lf:step}
                       (p-2)d(t-h)>h ,
\end{equation}
its induction has the scaled coefficient and unchanged
field and scalar of Lemma~\ref{lf:retain}.
\end{lemma}
\begin{proof}
Ordering by slope above the step and the full
denominator again give wild irreducibility.
In the notation of Lemma~\ref{lf:retain} let the
coefficient on $K$ be $M$, on $H$ be $D_0M$.
The field has degree $pd$ over $H$ by valuation.
For a line take $M$ to be the coefficient in its
given logarithmic prescription. The upper rule on
the closed half holds by trace, since $a_0/p<t$
and, more precisely, $2(a_0-\omega)/p<pt$ in $K$
units. In the standard calculation using
\eqref{lp:rest}, the shift from $D_0M+x$ to
$D_0M+x+\delta$ has relative $K$-grade at least
\[
               c=a_0-t=(p-1)(t-h).
\]
By transitivity $\omega\ge(1-1/d)h$. Thus
$2c+\omega>a_0$ by \eqref{lf:step}, so the
logarithmic prescription is linear here.
The trace of the shift has grade at least
$c+\omega>t$ and $>a_0/2$. In the norm every
elementary term of degree $r\ge2$ is invisible
through grade $a_0$. Indeed the bound from
\eqref{lp:elem} in $K$ units is
\[
                 rc+(1-p^{v_p(r)}/d)h .
\]
For $p\nmid r$ use $2c+(1-1/d)h>a_0$.
For $P=p^{v_p(r)}\ge p$ the excess is at least
\[
        \big(P(p-1)-p\big)(t-h)-Ph/d>0
\]
by \eqref{lf:step}. The linear cancellation and
the Gaussian and determinant calculation are now
exactly those at the end of Lemma~\ref{lp:cal}.
For $d=1$ the lower formula is the ordinary Tate
stationary evaluation with argument
$M+(x+\delta)/D_0$, valid also on the closed half
by the assumed prescription and \eqref{lp:rest}.
In all degrees Lemma~\ref{lp:interior} gives the
identification, with the same calculation on tame
extensions since the trace gain kills the omitted
terms in norm transport.
\end{proof}

\subsection{The terminal fields}

We prove the second case of Corollary~\ref{lp:reduction}.
Write $k_i$ for the two first marks, $J=\max k_i$,
and suppose
\begin{equation}\label{lf:inside}
 0<e<\min k_i,\qquad
         (p-3+2/b)J+(1+1/m)e<(p-2)s .
\end{equation}

\begin{lemma}[Reduction of the first marks]
Under \eqref{lf:inside} one may reduce to
$k_i\le be/(b-1)$ up to arbitrarily small errors
without increasing the bound on $J$.
\end{lemma}
\begin{proof}
Put $E_0=be/(b-1)$. We first reduce to
$k_i\le E_0$ up to arbitrarily small positive errors,
without increasing the bound on $J$.

Indeed if $k>E_0$ on one side, make the change of
Lemma~\ref{lf:special} with $\eta$ just above $e$,
so $j_*=b\eta/(b-1)<k$. The first mark $j$ of
$C_z$ at $z\ne0$ is $j_*$. To prove this, its tensor
with $C^\vee$ has sole break $a-\eta/b$ by
Lemma~\ref{ram:metric} and the scalarity of $C$
at that index. It is wildly irreducible by the
full denominator $b^2$. If $j'$ is the first mark
of $C$, the first mark of the tensor is
$b(\min(j,j')-\eta)$ by \eqref{lp:first}.
It inherits both sets of self twists, so
$\min(j,j')\le j_*$. As $j'\ge k>j_*$, only
$C_z$ contributes the last nonscalar matrices.
Their conjugation characters give the same first
mark on the tensor as on $C_z$. This proves $j=j_*$.

The last projective index $a-j_*/b$ of $C_z$
is above $k$ since $b(a-k)\ge k$. Thus
$k_{X_z}\le j_*$ by the subgroup rule and
\eqref{lp:first}. If it were smaller, a last
nonscalar matrix of $X_z$ would occur strictly
above $s-j_*/m>k$. It preserves each inducing
block and intertwines with a character of break
$k_{X_z}<k$. Restricting to the block gives an
invertible intertwiner with the same nonzero break,
contrary to the first mark of $C_z$. This proves
the reduction by Lemma~\ref{lf:special}, first
on one side and then on the other.
\end{proof}

\begin{lemma}[The final change of coefficient]
For either reduced mark one can choose a final gain
$\eta$ arbitrarily near $e$ from above so that the
new field remains transitive through $k$ and the
logarithmic prescription is preserved.
\end{lemma}
\begin{proof}
For either reduced mark $k$ put $a=ps-(p-1)k$,
$R=b(a-k)$ and $D_k=e-(1-1/b)k$. The inequalities
we need have strict slack. In particular
\begin{equation}\label{lf:ineq}
       (p-2)(s-k)>D_k+k/b+e/m,\qquad
                 R>\frac p{p-1}k .
\end{equation}
The first is \eqref{lf:inside} at $k$. The second
follows on multiplying by $pb/(p-2)$ and using
$D_k\ge0$ up to the arbitrarily small error.
All uses of this convention below are for continuous
inequalities with positive slack at the indicated
limits. The first edits are chosen within that slack
before choosing the final grids.

Choose the final gain $\eta$ just above $e$, with
\[
      e<\eta<k,\qquad (1-1/b)k<\eta,\qquad
              p(a-\eta)>2(a-(1-p/b)k).
\]
The last inequality at $\eta=e$ has excess
$p((p-2)(s-k)-D_k-k/b)>0$. Use Lemma~\ref{lf:cal}
on $C$. Write $\omega_0=\Omega(B/K)$ and choose
$\eta$ avoiding the tie $\eta=\omega_0$.
For the nonzero changes the normalized different
is
\begin{equation}\label{lf:omega}
         \omega=\min(\omega_0,\eta)\ge(1-1/b)k .
\end{equation}
Indeed the derivative of the monic at its root
has valuation $-(b-1)a+\omega_0$ in $K$ units.
For this formula each factor in the derivative
contributes $-a$ plus the displacement of a prime,
by using a prime given by a monomial in $M$ with
exponent prime to $p$. The sum of the displacements
is the wild different by the ordinary derivative
formula at a prime. The derivative terms have
distinct weight classes, so the new derivative
gain is as asserted. Moreover the edited field
remains transitive through $k$. In the positive
coefficients of the expansion about the new root
the new term affects only degree one, with gain
$b\eta>(b-1)k$ in field units. Apply the displacement
criterion of Lemma~\ref{lp:cal}.

Before making this change strengthen the prescription
at zero to grades above $(a-\omega)/p$ in $K$ units.
Every extra edit has gain $>k$ since
$pR>R+k$, and thus preserves transitivity and
the minimum defining $\omega$. The trace threshold
permits the descent exactly as in Lemma~\ref{lf:cal}.
On the nonzero parameters choose this same prescription.
It is compatible with the relative rule since
$p(a-\eta)>2(a-\omega)$, by \eqref{lf:omega}
and the choice of $\eta$. The comparison of the two
rules is the first calculation of Lemma~\ref{lf:gain}.
Consequently the choices satisfy Lemma~\ref{lf:special}
and bounded degree follows from monic reduction.
The choice of the gain can equivalently be made
on a preliminary tame grid with the initial
calibration transported to it. The finitely many
additional edits there do not affect the avoided tie.
\end{proof}

\begin{lemma}[Induction from the terminal field]
At a nonzero parameter the arithmetic entry is induced
from $\lambda_z$ on $B_z$ and the upper split entry has
coefficient $D_0M_z$ with the same scalar.
\end{lemma}
\begin{proof}
We verify that for each nonzero parameter the
arithmetic entry on the original base is induced
from the line $\lambda_z$ on the edited field $B_z$,
and the upper split entry has actual coefficient
$D_0M_z$ on $B_z$ with this same scalar. Use a
Sylow preparation for the field closure and its
conjugates. Take a tower of cyclic steps of degree $p$
starting with $K/F$, ending at $B_z$. After the
first step, choose the next step at the first loss
of transitivity on the remaining labels. It exists
by the maximal subgroup argument of Lemma~\ref{lp:cal}.
At each such break the group is still transitive
and its intersection with the step subgroup acts
transitively on the fiber, by transitivity on the
whole set. The same holds for the first step
by the transitivity proved on $B_z/K$ and the
subgroup rule.

Use $F$ units throughout this tower. Write
$\Omega_i$ for the cumulative normalized different
before step $i$, $h_i$ for its break divided by
the current ramification degree over $F$, and $d_i$
for the remaining degree after the step. Then
\[
 \Omega_{i+1}=\Omega_i+(1-1/p)h_i,\qquad
            h_{i+1}\ge h_i/p,\qquad d_{i+1}=d_i/p
\]
by the subgroup rule. Both $\Omega_i+h_i$ and
$h_i/d_i$ are nondecreasing. Hence all conditions
\eqref{lf:step}, in the form
$(p-2)(s-\Omega_i-h_i)>h_i/d_i$, follow from
the last one. At this last step the condition is
\[
       p(s-\Omega(B_z/F))>2(s-\Omega_{\rm prev}).
\]
It follows from $p(a-\eta)>2(a-(1-p/b)k)$ since
over $K$ the final different is at most $\eta$
and the penultimate field of degree $b/p$ is
transitive through $k$. This includes $b=p$.

Induce upwards starting with the line. At every
stage the normalized order in $F$ units is
$s-\Omega_i$. It exceeds $h_i$ and has full
denominator in the current integral units since
the subtracted different is integral there.
The logarithmic prescription at each application
of Lemma~\ref{lf:towerstep} is the one just chosen,
by trace transitivity. At $K$ use lower injectivity
to identify the resulting arithmetic representation
with $C_z$. The last application gives the promised
upper data. These identifications are needed on the
preparation only. The comparison there will return
before specializing.
\end{proof}

Write $B_i$ for the two terminal fields, $\alpha_i$
for their upper coefficients and $\lambda_i$ for
their lines. Use a joint preparation. Let
$\Omega_i=\Omega(B_i/F)$ and let $\lambda_i^*$
denote the last upper break of the permutation
action on the corresponding labels.

\begin{lemma}[The last permutation break]
Up to arbitrarily small errors the different is at least
$(1-1/m)k_i$, and the last permutation break is at most
$k_i+(\eta_i-(1-1/b)k_i)/(p-1)$.
\end{lemma}
\begin{proof}
With arbitrarily small errors from the gains we have
\begin{equation}\label{lf:last}
 \Omega_i\ge(1-1/m)k_i,\qquad
 \lambda_i^*\le k_i+\frac{\eta_i-(1-1/b)k_i}{p-1}.
\end{equation}
Indeed over $K_i$ transitivity through $k_i$ accounts
for $(1-1/b)k_i$ of the normalized different. At
later indices any nontrivial ramification action
on the labels has codimension fraction at least
$1-1/p$ by normality and transitivity of the full
group. Apply the subgroup rule through the first
step, and take all its conjugates.
\end{proof}

\subsection{The two norms on a compositum}

\begin{theorem}[The two norms]\label{lf:inner}
Under the comparison hypotheses of
Corollary~\ref{lp:reduction}, the full comparison
holds in \eqref{lf:inside}.
\end{theorem}
\begin{proof}
It remains to calculate on the terminal fields.
Take a compositum factor $L$ of $B_1\otimes_F B_2$,
using the embeddings given by that factor. Put
\[
 \Omega=\Omega(L/F),\quad \Lambda=\max_i\lambda_i^*,
                      \quad I=(u-\Omega)/2 .
\]
We show that for $v_F x\ge I$ each line on $B_i$
pulled to $L$ has value
\begin{equation}\label{lf:norm}
    \lambda_i(\Nr_{L/B_i}(1+x))
                     =\psi_F\Tr_{L/F}(\alpha_i\mathcal L(x)).
\end{equation}

Fix $i$ and let $j$ attain $\Lambda$, possibly $i$.
Put
\[
 C_i=(1-1/b)k_j+(1/b-1/m)\min(k_i,k_j).
\]
We first record the inequalities, allowing errors
arbitrarily small with the final gains. By
\eqref{lf:last} and $k_i,k_j>e$,
\[
 \begin{aligned}
  pe/m+(p-1)\Lambda-C_i
    &\le(p-3+2/b)k_j+(1+1/m)e+o(1)\\
    &<(p-2)s .
 \end{aligned}
\]
Here $o(1)$ is bounded by $\max_i(\eta_i-e)$.
Consequently
\begin{equation}\label{lf:orb}
        pu-(p-1)\Lambda+C_i>2s,\qquad
              p(u-\Lambda)>2(s-\Lambda).
\end{equation}
For the second bound use $C_i\le\Lambda$.
In particular $u>\Lambda\ge\Omega$. We also need
\[
        p^2(u-\Lambda)>2(s-\Omega_i),\qquad
                   p(s-e)>2(s-\Omega_i).
\]
Indeed \eqref{lf:ineq} at $k_j$ gives
$(p-2)(s-\Lambda)>e/b+e/m$ with strict slack,
by \eqref{lf:last} and $D_{k_j}\ge0$ up to
the small preliminary error. Also
$\Lambda\le E_0+o(1)$ and
$\Omega_i\ge(1-1/m)e$. Thus
\[
    s-\Omega_i\le s-\Lambda+e/(b-1)+e/m+o(1)
                     <p(s-\Lambda)
\]
using $b\ge p$, and the two assertions follow
from \eqref{lf:orb} and $(p-2)(s-e)>2e/m$.

On $B_i$ the logarithmic rule holds above
$(s-\Omega_i)/p$ by construction. The norm increment
has grade at least
$\min(I+\Omega-\Omega_i,pI)$ by trace ideals and
Newton's identities for degrees $<p$. This exceeds
$(s-\Omega_i)/p$ by the preceding inequalities:
for the first term use
$p(u-\Omega_i)>2(s-\Omega_i)$.
In $\mathcal L(\Nr(1+x)-1)-\Tr\mathcal L(x)$
all terms have degree at least $p$ in the formal
conjugates over $B_i$. Coefficients are integral.
Terms of degree $\ge p^2$ have grade $>s-\Omega_i$
by the same bounds.

For a monomial of degree in $[p,p^2)$ let $H$ be
its stabilizer in the group of the normal closure
over $B_i$ and let $T$ be the fixed field of $H$.
Write $\Omega_T=\Omega(T/F)$. Since a label of
positive exponent has $H$-orbit of size at most
$p$, some $T'/T$ of degree at most $p$ contains
a conjugate of $L$. Hence
\[
       \Omega\le\Omega(T'/F)
        \le\Omega_T+(1-1/p)(\Lambda-\Omega_T).
\]
For the upper bound a nontrivial step is cyclic.
Its break, divided by $e(T/F)$, is at most
$\Lambda-\Omega_T$ by the subgroup rule. Indeed
at the last index $\Lambda$ the inverse Herbrand
function for $T/F$ divided by the ramification
degree has value $\Lambda-\Omega_T$, by integration
of the permutation codimensions. An unramified step
adds zero.

Also $\Omega_T\ge C_i$. Through $\min(k_i,k_j)$
the codimension fraction for $T$ is at least
$1-1/m$ since $T$ contains $B_i$. If $k_j>k_i$,
through $k_j$ each ramification subgroup is
transitive on the $m$ labels of $B_j$. Its
intersection with $H$ has an orbit of size at
most $p$ on those labels by projecting the chosen
label of $L$. The index of that intersection in
the ramification subgroup is at least $m/p=b$.
By normality this gives codimension fraction at
least $1-1/b$ on all embeddings of $T$. Integration
gives the asserted bound.

The orbit sum is a trace from $T$ to $B_i$, even
when the values of distinct formal monomials agree.
It has grade at least $pI+\Omega_T-\Omega_i$, and
\[
   pI+\Omega_T
   \ge \frac{p(u-\Omega)}2+
             \frac{C_i+p\Omega-(p-1)\Lambda}{2}>s
\]
by \eqref{lf:orb}. Thus it is invisible after
multiplication by $\alpha_i$ and application of
the trace character. This proves \eqref{lf:norm}.

The tensor is the sum over the compositum factors
of inductions of the two pulled lines in quotient.
Each nonzero summand has sole break $u$. Induction
of conductors gives the line on $L$ order
$u-\Omega$ in $F$ units. Trace duality on its last
grade in \eqref{lf:norm} therefore yields
$v_F(\alpha_1-\alpha_2)=-u$. For clarity, on the
open half the logarithm polynomial is a bijection
of each ideal onto itself and, on the last grade,
is the identity modulo the next one. Triviality
above the last grade and nontriviality there give
the claimed exact valuation by the trace ideal.
At the closed half only the divided square survives,
since $3I>u-\Omega$. This is the complete Tate
stationary prescription at the coefficient difference.

Every pair of conjugate roots thus has relative
gain $s-u=e/m$. Evaluating the second monic at
the first root gives gain $e$. By
$p(s-e)>2(s-\Omega_i)$ the upper logarithmic
prescriptions suffice for Lemma~\ref{lf:gain}.
Apply \eqref{pair:central} to these actual
presentations. The partial norms of the stationary
arguments multiply to the second monic at the
first root and, in the other field, to $(-1)^m$
times the first monic at the second root. This is
the norm in the tensor product computed in the
two orders. The traces of the differences add to
$m\Tr_{B_1/F}\alpha_1-m\Tr_{B_2/F}\alpha_2$.
Induction constants are one at the center by
successive cyclic steps in the finite $p$-group,
including unramified steps. The exponents agree,
and equality of the tame arguments follows by the
same calculation on tame twists. The remaining
fourth roots of unity agree by
Theorem~\ref{ret:primary}.

Return from the field preparations as in
Theorem~\ref{lf:common}. Apply
Lemma~\ref{lf:special} successively in reverse order
of the changes. At each application the other
entry is fixed, and boundedness on that enlargement
uses the original fixed opponent for that application.
No choice of a field closure for a nonzero parameter
is needed at zero. All choices can be repeated after
a tame extension, and the centers restore arbitrary
additive scales.
\end{proof}

\section{Two first directions with a smaller difference}
\label{lf:directions}

We handle a further part of the last case in
Corollary~\ref{lp:reduction}. Suppose $b\ge p$,
$m=pb$, $p\nmid S_F(X_1,X_2)$, $0<e<k=J$,
and
\begin{equation}\label{lf:small}
 0<c=m(k-e)<(1-2/p)k,\qquad
            (p-2)R\le(2p+1)k-(1+1/m)c .
\end{equation}
The last inequality is \eqref{lp:outside}. In
particular $k\le R<3k$. Put $d=b/p$ and use
\eqref{lp:orders} with $k_i=k$, $c_i=c$,
$a_i=a$, $l_i=l$ and
\[
 \begin{gathered}
 N=ms=mk+R,\qquad u=pa-(p-1)c,\qquad n=du,\\
 \ell=(b-1)c,\quad A=pn-\ell,\quad t=A/p,\quad
                    v=pR-(p-2)c .
 \end{gathered}
\]

\begin{lemma}[Bounds in the equal-mark case]
The common witness and the two restricted entries
satisfy \eqref{lf:bounds}.
\end{lemma}
\begin{proof}
On the Sylow preparation take $K_i,C_i,W,V_i$
and $T$ as in Proposition~\ref{lp:witness}. The
two cyclic characters have quotient of break $c$
by Lemma~\ref{lp:directions}. The proof of
Proposition~\ref{lp:witness} applies for $d=1$ too,
since $t<u$ forces the witness line to have order
$u$ as in Proposition~\ref{lp:square}. We will use
\begin{equation}\label{lf:bounds}
 \begin{gathered}
 u>(3-2/p)a,\quad pn>3\ell,\quad
 l=ba-\ell>2ba/p,\quad t<l,\quad t>2n/3,\\
 L=R+k<v<A/2,\qquad
       S_W(V_1,V_2)=A_{V_1}+v,\qquad
              A_{V_1}=(b-1)pn-(p-1)\ell .
 \end{gathered}
\end{equation}
The first line follows by substitution, using
$l-t=(p-1)c/p$. The bound $v>L$ follows from
$c<k\le R$, and
\[
             A-2v=m(k-c)+(2p-3)c-pR>0 .
\]
Indeed the expression decreases in $c$, and already
at $m=p^2$, $c=(1-2/p)k$ the first two terms
sum to more than $3pk$ for $p\ge11$.
The pair equality is \eqref{lp:swans}.
\end{proof}

\subsection{Excluding premature loss at the boundary}

\begin{lemma}[The boundary of transitivity]\label{lf:early}
For $b>1$ in the smaller table,
Lemma~\ref{lf:cal} holds under $R\ge k$ in place
of \eqref{lf:margin}.
\end{lemma}
\begin{proof}
Only the exclusion of a first loss just above
$j<k$ with $B_j=n_0-bj>i$ needs modification.
Here $n_0=ba$. Use the notation of that proof,
$B=K[M]$, and put $B_*=B_j>j$ and
$s_0=\max(0,2j-B_*)<j$. On the prepared field
choose the order-$p$ character $\epsilon$ as there
and take an additive coefficient $e_0$ of order
$j$. Let
\[
 F_0(X)=\Nr_{B/K}(X+M)=\sum a_r X^r,\qquad
                  H(X)=X\sum_{h=2}^b e_0^h F_0^{[h]}(X),
\]
where brackets are Hasse derivatives.
For a standard twist $\chi$ of order $<a$ with
coefficient $x$ use $x+e_0$ for $\chi\epsilon$.
Use polynomial logarithmic coefficients above $a/p$
so that cancellation of leading coefficients is
allowed as in Lemma~\ref{lp:cal}. For $j\le a/p$ take the coefficient on the
logarithmic range above $j/p$, which also gives
the required rule above $a/p$. The norm increment of
$1+e_0/(M+x)$ is above $a/2$ in $K$ units, since
its trace has $B$-grade $\ge n_0-j$ and the
higher terms have grade $\ge n_0-s_0$ by
\eqref{lp:elem}. Its field value uses only the
linear term by $2B_*>B_*+j$. The trace cancels
as before, and $\epsilon$ on the norm is trivial.
The ratio at $\chi\epsilon$ to that at $\chi$
is therefore precisely
\[
                          \psi_K(-H(x)/F_0(x)).
\]

Give the variable weight $-n_0$ in $B$ units.
The polynomial $F_0^{[h]}$ has weight at least
$-(b-h)n_0+(b-h)j$. For $h\ge1$ sum over the
subsets of omitted roots. The stabilizer of such
a subset has index at least $b/p^{v_p(h)}$ in
each transitive ramification subgroup through $j$,
so coefficientwise trace gives the asserted bound.
It follows that $H$ has weight $\ge-bn_0-s_0$.
Set $\alpha=-M$ and $D_r(X)=\sum_{l>r} a_l X^{l-1-r}$
for $0\le r<b$. The $\alpha D_r(\alpha)$ form
a valuation basis of $B$ since the highest power
is the unique initial in each $D_r$.
Define a $K$-linear map $T_0:B\to K$ by
\[
       T_0(\alpha D_r(\alpha))=-[X^r]H(X).
\]
It loses at most $s_0$ grades and kills one since
$\alpha D_0(\alpha)=-a_0$. Define the linear
operator $\partial$ on powers of $\alpha$ of
degree $<b$ by $\partial\alpha^r=r\alpha^r$.
It obeys the product rule up to relative errors
of grade $>s_0$. Indeed the differentiated monic
relation has gain at least $(b-1)j$ by the
first derivative estimate, and all reductions
of products have nondecreasing weight.

Thus $\xi(y)=\psi_K(T_0(\partial y/y))$ is a
character of order in the Swan filtration at most
$s_0$, trivial on $K^\times$ and on $M$.
The divided difference
$F_0(x)/(x-\alpha)=\sum D_r(\alpha)x^r$
gives $\xi(M+x)=\psi_K(H(x)/F_0(x))$.
On tame extensions the same formula holds by
applying the approximate product rule to the
norm, extending the basis and using the trace
character. The chosen $e_0$ works on the scaled
test half by tame norm transport. Consequently
the presentation with scalar $\lambda\xi$
has precisely the standards of $C\epsilon$
on interior tests, with unchanged center.
Lemma~\ref{lp:interior} identifies it. Projection
at $\pi_C$ gives a pair order at most $s_0$
since $s_0<j<n_0/2$. But $a_C(C\epsilon)=j$:
the endomorphisms through $j$ and just above
are scalar by the first mark, while at $j$ no
scalar intertwines the nontrivial twist.
This contradicts the smaller comparison and proves
the exclusion. The subsequent descent uses only
$pi>i+k$ for $i>R$ and the transitivity through
$k$ already obtained.
\end{proof}

Use Lemma~\ref{lf:early} separately on $C_i$.
Take conductor-one scales
$\psi_i=\psi_F\Tr_{K_i/F}(d_i\,\cdot)$,
$\Psi_W=\psi_F\Tr_{W/F}(d_W\,\cdot)$ and
$b_i=d_W/d_i$ as after Lemma~\ref{lp:numbers}.
Write $M_i,B_i,\eta_i$ for the two calibrated
coefficients, fields and scalars, and put
\[
 \alpha_i=d_iM_i,\qquad R_i(S)=\min_{K_i}\alpha_i,\qquad
        P_i(S)=\prod_\sigma R_i^\sigma(S)
\]
where $\sigma$ runs through $\Gal(K_i/F)$.
In this section $R_i(S)$ denotes a polynomial.
We have $B_i=F[\alpha_i]$, $v_{B_i}\alpha_i=-N$.

\subsection{The two upper scalar changes}

\begin{lemma}[The upper scalar changes]\label{lf:correction}
The actual upper entries have presentations
$\alpha_i,B_i,\eta_i\mathcal C_i$ with
$\Sw\mathcal C_i<N/2$. Each $\mathcal C_i$
kills $F^\times$ and $\alpha_i$. For a standard
line test of coefficient $x$ of order $<s$,
let $\delta_i=d_i j_i(x)$ with $d_i$ chosen
as in \eqref{lp:dual}, and let
$y_i=\delta_i/(\alpha_i+x)$.
Write $s_j$ for elementary symmetric functions of
the $b$ conjugates over $K_i$. Then
\begin{equation}\label{lf:C}
 \mathcal C_i(\alpha_i+x)=\psi_F\Tr_{K_i/F}
  \left(
    \frac{\delta_i^2}{2}\Tr_{B_i/K_i}\frac1{\alpha_i+x}
      +(x+\delta_i)\sum_{j=p,p^2,\ldots,b}s_j(y_i)
  \right).
\end{equation}
This holds also with the corresponding tame transports.
\end{lemma}
\begin{proof}
First place the upper entries on these exact monics.
Take an actual minimal monic with prescription
above $s/p$. Vary tests near $s$ on the tame grids
by orders below $\beta$ slightly above $s/2$
and below $\min(k,a/2,(1-1/p)s)$.
In \eqref{lf:diff} the upper stationary norm is
read through every smaller precision, including
the initial by ordinary tame tests. The lower
variations have unchanged orders and use the
same stationary element by the strict half, so
induction reads the norm to $F$ of
$R_i(-x-\delta_i)$ with the common sign,
by \eqref{lp:rest} and the determinant change of
scale. Replacing this by $R_i(-x)$ after norm
costs relative gain $>\beta$. In fact in $B_i$
units $v_{B_i} y_i\ge L_0=(1-1/p)R$, and
\eqref{lp:elem} gives norm increment of grade
at least
\[
         \min(b L_0,L_0+(b-1)k)>ba/2 .
\]
For this inequality use $k\le R<3k$ and $b\ge p$.
The subsequent cyclic norm preserves at least
the minimum of this gain in $K_i$ units and $k$,
by the cyclic norm filtration. Decode as in the
proof of Lemma~\ref{lf:special}. Thus the actual
monic differs from $P_i$ by gain $>s/2$, permitting
the deep change to $P_i$. Both $\eta_i$ and the
actual upper scalar have the same closed-half rule
there by trace. The quotient $\mathcal C_i$ has
the indicated bound and kills $F^\times$ by transfer.

Compare standard factors with this actual upper
presentation. The Gaussian calculation at the end
of Lemma~\ref{lp:cal} still applies by the positive
norm gain. At $x=0$ it gives
$\mathcal C_i(\alpha_i)=1$. In general use
$3L_0>R+k$ and $L_0>(R+k)/p$ to evaluate $\eta_i$
on $1+y_i$ by its quadratic rule, and the restricted
line on the norm by its linear rule. The exponent
inside $\psi_F\Tr_{K_i/F}$ becomes
\[
 \Tr_{B_i/K_i}(\alpha_i(y_i-y_i^2/2))
               +(x+\delta_i)\sum_{j\ge1}s_j(y_i)-b\delta_i .
\]
Among $j\ge3$ only powers of $p$ can remain. Indeed
$jL_0>R+p^{v_p(j)}k$ for all other such $j$,
so use \eqref{lp:elem}. The trace square disappears
by the norm bound for the first term, and
$2s_2=(\Tr y_i)^2-\Tr(y_i^2)$. Substituting
$(\alpha_i+x)y_i=\delta_i$ gives \eqref{lf:C},
since the term with $\delta_i y_i^2$ has grade
above the trace threshold. The same arguments
use trace and norm after tame extension.
\end{proof}

\subsection{The actual presentations after restriction}

Use the witness $T/W$ above. Take its split presentation
$z,G$ with the logarithmic rule above $n/p$ in its
field units, or a line coefficient with this rule when
$d=1$.

\begin{lemma}[Transitivity of the witness field]
The field of the prescribed coefficient $z$ is
transitive through $c$.
\end{lemma}
\begin{proof}
For $d>1$ this follows from the first-mark argument
for $T$ and the exclusion test of Lemma~\ref{lp:cal}.
Indeed the last projective index of $V_i$ is at most
$u-k/d$ by restriction, while its normalized distance
to $T$ is $u-c/d+c/(bd)$. That tensor is totally
wild by the denominator. As in Lemma~\ref{lp:cal},
a first mark $j<c$ of $T$ would make its last
projective group supply the first mark of the tensor,
giving $j=b(j-c)+c$. Thus the first mark of $T$ is
at least $c$. Also $d(u-c)>n/p$ and $>2c$.
For $d=1$ the transitivity is automatic.
\end{proof}

Put
\[
       E_i=B_iW,\qquad \beta_i=M_i/b_i=\alpha_i/d_W,
       \qquad f_i(S)=\min_W\beta_i .
\]

\begin{lemma}[Ramification of the two composita]
The extensions $E_i/W$ are totally ramified of degree
$b$ and $E_i/B_i$ are totally ramified cyclic of degree
$p$ and break $c$.
\end{lemma}
\begin{proof}
Since $c<k$ the group just above $c$ over $K_i$ is
transitive on the $b$ labels of $B_i$. It already
fixes $W$. Thus $E_i/W$ is total of degree $b$
and $E_i/B_i$ cyclic total of degree $p$ and break
$c$, by the subgroup rule through this first
transitive interval. For the latter statement, at
each index through $c$ the stabilizer of a label
still maps onto the cyclic quotient since the
intersection with the kernel is transitive, and
the numbering for this stabilizer is unchanged.
\end{proof}

\begin{lemma}[The restricted presentations]\label{lf:restricted}
The actual split entry of $V_i$ is given by $z$
followed by $\beta_i$ of relative depth $A$ in
$E_i$ units, with full scalar
$\eta_i\circ\Nr_{E_i/B_i}$. In particular
\begin{equation}\label{lf:beta}
 v_{E_i}\beta_i=-pn,\qquad
                      v_{E_i}G(\beta_i)=-bn+\ell .
\end{equation}
\end{lemma}
\begin{proof}
Consider both $T$ and the probes $T'$ of degree $d$
whose split data are a change of $z$ of unchanged
degree at an order $j>t$ arbitrarily near $t$ in
$d v_W$ units. Use all variations of the field
scalar trivial above the half at odd integral
orders on the grids as in Theorem~\ref{ssep:main}.
Their monic $G'$ differs from $G$ by a polynomial
of degree $<d$ and gain $n-j$. The scalar on $z'$
has the logarithmic prescription above $j/2$.
Indeed $j/2>n/p$, so the comparison calculation
in Lemma~\ref{lf:gain} makes the absolute rule
there precisely the prescribed relative rule.
For a line take the ordinary character changes
of order $j$ with this coefficient.

The actual induction of either test to $K_i$ has
coefficient $b_i z'$ and unchanged scalar on
the original field. This follows from the standard
calculation of Lemma~\ref{lf:retain} without a
transitivity hypothesis in this range. In fact
the relative correction has grade at least
$d(u-a)>n/2$ by $u>2a$. Thus the scalar uses
only the linear rule, all norm terms beyond the
trace have grade $>n$, and the same calculation
applies for a line as in Lemma~\ref{lf:towerstep}.
For $T$ use $z'=z$ and its own prescription.

The measured Swan conductor against $C_i$ of
the induction of $T$ is $b^2a-\ell$ by
\eqref{lp:low}. Both minimal presentations have
the logarithmic rule above $ba/p$ in field units
and $l>2ba/p$. Lemma~\ref{lf:gain} gives gain
$\ell$ in those units. At $M_i$ the product of
the $p$ conjugates of $b_i^dG(S/b_i)$ therefore
has gain $p\ell$ in $E_i$ units. Pairwise differences
of the factors have gain at least $bc$ in those
units by the break $c$ of $W/K_i$. Since
$\ell<bc$ each factor has gain $\ell$. This
is \eqref{lf:beta}. For the probe the change at
$\beta_i$ has gain $p(n-j)<\ell$, so it determines
the gain in every factor. Hence the relative order
in the $K_i$ comparison is
\[
                        l+p(j-t)>j .
\]
This suffices for both prescriptions through the
separating half, again by Lemma~\ref{lf:gain}.

We verify that the proposed presentation exists.
Use the slots
\[
                     \beta_i^hG(\beta_i)^r,\qquad
                     0\le h<d,\quad 0\le r<p .
\]
Their weights are distinct modulo $b$ by $p\nmid n\ell$.
The relation for $G^p$ has all lower terms of weight
at least $p(-bn+\ell)$, with equality only in its
constant block by the weights. This is the proper
change of multiplier $p$ at depth $A$ over the
repeated coefficient $z$, as in \eqref{ssep:monic}.
For a line prefix this just uses the translated
variable $S-z$. The proposed field scalar has the
literal logarithmic rule against $\beta_i$ at all
grades $\ge A/2$. Indeed for $I\ge A/2$ the norm
increment to $B_i$ has grade at least
$\min(I,(I+(p-1)c)/p)>L/p$ there. All terms of
degree $\ge p$ in the norm logarithm error have
grade at least $I>L$, the trace threshold for
$M_i$. Use $A>pR+k>2L$.

To check the rule against the predecessor, let
$\tau$ be repeated multiplication by $z$ in the
slots. On its strict group at grades $I\ge A/2$
the predecessor value is
\[
       \Psi_W\big(\tr(\tau\mathcal L(Y))\big)
                      \qquad\text{on }1+Y .
\]
For a $\tau$-linear increment this is the determinant
rule. Its determinant increment on the preceding
field has grade at least $I/p>n/p$, and all omitted
terms in the determinant logarithm are invisible
since $pI>pn$. For the other generators use the
strict linear rule above $pn/2$. These two evaluations
multiply as asserted. Terms of degree at least three
are invisible by $3I>pn$, and the quadratic
commutator in the trace is zero when one increment
commutes with $\tau$, while two grades above $pn/2$
cost more than $pn$. This proves the formula on the
product by \eqref{split:rec}. The same proof is just
the determinant identity for a scalar predecessor.
Since $\beta_i-\tau$ has order $A$, the proposed
field prescription agrees with \eqref{split:square}.
On the common strict group above $A/2$ the new
character is accordingly
\begin{equation}\label{lf:matrix}
    1+Y\longmapsto
           \Psi_W\big(\tr(\beta_i\mathcal L(Y))\big).
\end{equation}
Its center is $\det V_i$ by restriction through the norm.

Compare the candidate against $T$ and every indicated
probe by \eqref{pair:central}. Over $K_i$ use the
already verified comparison with the induced probe.
The scalar arguments agree after taking the trace
scale, by computing the two norms in
\[
 W[z']\otimes_W E_i = W[z']\otimes_{K_i} B_i,\qquad
                  b_i(z'-\beta_i)=b_i z'-M_i .
\]
The powers of $b_i$ in the two norms are canceled
by the determinants of the change of additive scale.
The additive traces agree by the same identity
and transitivity. The exponents agree by the
separation just computed, or by taking the absolute
norm and adding $bd(p-1)c$ on induction. Thus
tame variation identifies the representatives and
Theorem~\ref{ret:primary} removes the fourth roots
of unity. These are therefore the actual comparisons
of $V_i$ on every indicated grid. For the separation
argument prescribe $T$ with the chosen $G$ and
subsequent identities in Proposition~\ref{split:list}.
The primitive exponent forces the two entries to
follow this same sequence strictly before $t$.
The proof of Theorem~\ref{ssep:main} now uses the
probes above $t$ just compared. These include both
monics of \eqref{ssep:two} since their perturbations
have identical initial, and include all variations
through the open half at the odd test orders. They
give \eqref{ssep:gain}, \eqref{ssep:two}
and the final generation there. The primitive test
fixes the last unramified scalar. This identifies
the candidate and proves the lemma.
\end{proof}

\subsection{Estimates with the common preceding monic}

We record a derivative estimate that applies also to
the comparison of the corrections. Use the slot
valuation at \eqref{lf:beta}, so that the last
basis vector has grade $-A_{V_1}$. For $H$ of
degree $<b$ write $I$ for its minimum slot weight.

\begin{lemma}[Hasse derivatives]
For every positive $j$
\begin{equation}\label{lf:Hasse}
          v_{E_i}\big(\beta_i^j H^{[j]}(\beta_i)\big)
                       \ge I-(pj-1)c .
\end{equation}
\end{lemma}
\begin{proof}
For the factor $G$ the normalized derivative
of order $q\ge1$ has weight at least
$-bn+(b-pq)c$. To see this first expand at the
root $z$. Relative displacements there have grade
at least $c$ by transitivity. Thus the bound on
the coefficient of $X^q$ in $G(z(1+X))$ holds
term by term by distinct power weights as in
Lemma~\ref{lp:cal}. Rescale by $p$ and evaluate
at $\beta_i$. The bound includes $q=d$ and is
immediate for a linear $G$. Hence each differentiated
$G$ factor costs at most $(pq-1)c$ compared with
its slot weight. Apply the Hasse product rule to
$S^hG^r$ and sum. There is no loss on the power
$S^h$. This proves \eqref{lf:Hasse}.

Identify the two slot bases and write $B=\beta_1$,
$B'=\beta_2$ for the multiplication matrices.
Their leading relative symbols coincide, since
different symbols at $A$ would give pair order $A$
instead of $v$ by \eqref{lf:bounds} and the smaller
table. Thus $Z=B'-B$ is a last column of order
$v'<A$, with order $-\infty$ allowed temporarily.
In particular
\begin{equation}\label{lf:column}
       v_{E_1} f_2(\beta_1)=-A_{V_1}-v' .
\end{equation}
For an increment $x=H(B)$ of grade $I$ and
$x'=H(B')$, $\Delta=x'-x$ has shift at least
$I+A-v'$. More precisely a term with $q$ insertions
of $Z$ has shift $\ge I+q(A-v')$. In fact every
insertion in an ordinary power gains $pn-v'$,
and every touched $G$ factor costs at most $\ell$
on passing from the slot to ordinary powers.
Consequently the slot identification $U:E_1\to E_2$
respects products up to relative grade $A-v'$,
also at arbitrary signed grades.
\end{proof}

\begin{lemma}[The logarithmic prescription]\label{lf:slotlog}
Take $2I\ge v'$, $I\ge v/2$.
On $1+y=(1+x')(1+x)^{-1}$ the common strict
rule of the first presentation applies, and
\begin{equation}\label{lf:slottrace}
   \Psi_W\tr(B\mathcal L(y))=
      \Psi_W\tr\big(B(\mathcal L(x')-\mathcal L(x))\big).
\end{equation}
\end{lemma}
\begin{proof}
We have $\deg y\ge I+A-v'>A/2$. Moreover
$[\tau,y]$ has grade $\ge I-v'$ since
$[B,x']=-[Z,x']$, $[B,x]=0$ and
$\tau-B$ has order $A$. By \eqref{split:crit}
the $\tau$-linear approximation thus holds up to
grade $I+pn-v'>pn/2$. This is the strict group
in \eqref{lf:matrix}, including for a line predecessor.

In the trace difference in \eqref{lf:slottrace}
terms with two or more changes cancel in degree
two and otherwise have grade at least
$3I+2(A-v')\ge2A-v'/2>pn$ before weighting by $B$,
using $pn>3\ell$. In the linear terms cyclically
move $x$ past $B$. The truncated derivative leaves
only the tail, up to sign,
\[
              \tr
                 (B\Delta x^{p-1}(1+x)^{-1}).
\]
Terms with two or more insertions in $\Delta$
are invisible since $pI+2(A-v')>pn$.
The term with one insertion cycles to
\[
             \tr
                    (Z B H'(B)x^{p-1}(1+x)^{-1})
\]
with ordinary derivative. This has positive grade
by \eqref{lf:Hasse}, since
$pI-v'-(p-1)c\ge(p-2)I-(p-1)c>0$.
Here $I\ge v/2>R$ and $pc<(p-2)k$.
\end{proof}

\begin{proposition}[Comparison on the common basis]\label{lf:trial}
We have $v'=v$. The formula \eqref{pair:central}
holds for the two actual presentations of
Lemma~\ref{lf:restricted} over $W$.
\end{proposition}
\begin{proof}
We first determine $v'$ without a norm comparison
at the half of $v$. If $v'\ge A/2$, then
$v'/2\ge A/4>L$, since $A>pR+k$.
Both full field rules are literal from $v'/2$
by the proof of Lemma~\ref{lf:restricted}, with
$I>L$ in place of $I\ge A/2$. Lemma~\ref{lf:slotlog}
therefore gives the relative rule
\eqref{split:square} on the second field, since
only the divided square against $Z$ is needed.
On the earlier strict group the rule is
\eqref{split:strictchange} by \eqref{lf:matrix}.
Thus this is a same-degree change at $v'$ with
nonzero symbol by last-column duality. The pair
order is $v'$ by \eqref{lf:column}, a contradiction.

Hence $v'<A/2$. The two strict groups agree and
the two characters agree on the predecessor group
above $A/2$. Indeed for every positive field grade
$I$ the change of increments has grade
$\ge I+A-v'>A/2$ with $\tau$-linear approximation
through $I+pn-v'>pn/2$ by the commutator calculation
above. Use the recursion in \eqref{ssep:strict}
in both directions. On the common strict group the
quotient is consequently given by a character on
the first field. Its order is $v$ in the following
precise sense. Rebase the second presentation on
the first coefficient, retaining its character.
The prescription there holds on the closed half,
since the column order is $<A/2$ and the matched
field quotient is strict there. Equivalently use
\eqref{lf:matrix} on the predecessor group and the
two literal field rules at $A/2$. This is the
deep change in \S\ref{intp:spec}. The new scalar
ratio is trivial from $A/2$ and gives the lift in
Theorem~\ref{proj:main}, by the rank-one construction
there. Its order is therefore $v$.

At $I\ge\max(v,v')$ the two original field rules
are literal, as $v>L$. On matched increments the
strict quotient calculation \eqref{lf:slottrace}
gives their relative character as
$\Psi_W(\tr(Zx'))$, trivial for $I>v'$
and nontrivial on the grade $v'$ if $v'\ge v$.
The latter assertion uses the perfect last-coordinate
pairing, and one can read the quotient on the first
field since the multiplier change is in the common
predecessor group. These facts force $v'=v$.

We now compare the two field rules at $I\ge v/2$
on the original presentations. For $I>L$ they
are literal. In the remaining interval
\[
       p(L-I)<2k,\qquad
           p(L-I)<\min((p-1)c,A-2I).
\]
Indeed $p(L-I)\le p(2k-(p-2)R+(p-2)c)/2$.
At $R=k$ and $c=(1-2/p)k$ the latter bound is
$2k<(p-1)c$, and its slope in $c$ exceeds $p-1$.
Also $A-2I>(p-2)R-k>2k$. For $x_i$ of grade $I$
write $y_i=\Nr_{E_i/B_i}x_i$. We obtain
\begin{align}
 (\eta_i\circ\Nr_{E_i/B_i})(1+x_i)
   &=\Psi_W\Tr_{E_i/W}(\beta_i\mathcal L(x_i))
                \cdot\psi_F\Tr_{B_i/F}(\alpha_i y_i).
                       \label{lf:error}
\end{align}
The norm increment has grade at least
$\min(I,(I+(p-1)c)/p)>L/p$ on $B_i$.
Free cyclic orbits of degree $\ge p$ in the
logarithm error have grade at least
$I+(p-1)c/p>L$. Fixed monomials of degree
$\ge2p$ cost $2I>L$. At degree $p$ the only
fixed monomial is the norm of $x_i$, with
coefficient one modulo $p$, by the ordered subset
argument of \eqref{lp:rest}. Multiples of $p$ here
are invisible by the high cyclic break bound.
This gives \eqref{lf:error} including the extra term.

Let $J:B_1\to B_2$ match the powers of $\alpha_i$
over $F$. We show the two extra terms agree for
$x_2=U x_1$. On $B_1$ the map $U$ agrees with $J$
up to relative $E_2$-grade $A-v$. In fact it takes
$\alpha_1$ to $\alpha_2$ and respects products to
this precision, with no loss in sums by the distinct
power weights. Also $\Nr x_i$ agrees with $x_i^p$
to relative $E_i$-grade $(p-1)c$ by the cyclic norm
estimate preceding \eqref{lp:root}. Hence
\[
       v_{B_2}(y_2-Jy_1)
          \ge I+\min((p-1)c,A-v)/p>L .
\]
By \eqref{lf:column} the gain at $\alpha_1$ of
$R_2$ over its monic weight in $E_1$ units is
\[
                 pn+(p-1)\ell-v=mk-c=me .
\]
Conjugation of the coefficients gains at least
$mk$ in these units by the break of $K_2/F$.
Taking the product gives gain $me$ at $\alpha_1$
of $P_2$ in $B_1$ units. Consequently $P_2-P_1$
has this same minimum coefficient gain. The integral
Newton identities for powers through $m$ now show
\[
        v_F\left(\Tr_{B_2/F}(\alpha_2 Jy_1)
                    -\Tr_{B_1/F}(\alpha_1 y_1)\right)
                        \ge (I-N+me)/m>0.
\]
Indeed each power summand of $y_1$ has grade $\ge I$,
and $I-R-c\ge((p-2)R-pc)/2>0$.
This proves cancellation of the extra factors.

Thus Lemma~\ref{lf:slotlog} gives
\eqref{split:square} through the required relative
half, with the two original full scalars. The
nonzero symbol and \eqref{split:strictchange}
give the separated formula as in the first trial.
\end{proof}

\subsection{Comparison of the corrections}

\begin{lemma}[Cancellation of the corrections]\label{lf:cancel}
The two characters in Lemma~\ref{lf:correction}
agree under the power identification $J$.
\end{lemma}
\begin{proof}
Since $P_2-P_1$ has coefficient gain $me>N/2$,
$J$ respects products up to that relative gain,
also under tame transport. Thus the character
comparison is defined. The two characters kill
the ground group and the respective $\alpha_i$.
It suffices by Lemma~\ref{intp:generators} to
compare \eqref{lf:C} on the tame grids for the
same $x$ of order strictly below $s$. We do this
without dividing a trace by a common ramification
degree.

Use the weight $w=(b/p)v_W$ so $w|_F=m v_F$
and $w|_{K_i}=b v_{K_i}$. Give $S$ weight $-N$.
Write $L_0=(1-1/p)R$ and
$\theta=(b/p)(p-1)(k-c)$. Then
\begin{equation}\label{lf:delta}
   w(\delta_i)\ge-N+L_0,\qquad
               w(\delta_1-\delta_2)\ge-N+L_0+\theta .
\end{equation}
For the second bound restrict the main character
from $K_i$ to $W$ on grades $>a$ in $W$ units.
By \eqref{lp:rest} it uses the logarithmic coefficient
$(x+\delta_i)/d_i$ over $K_i$ above $a/p$.
The norm increment exceeds $a/p$ there and
the norm logarithm error has grade $>a$.
The two resulting prescriptions agree by restriction,
so trace duality on $W$ gives
\[
        v_W(\delta_1-\delta_2)
               \ge-a-p(p-1)k-(p-1)c .
\]
Here the logarithm polynomial maps the ideal onto
itself. This is \eqref{lf:delta}.

The following comparison will be used for terms
$z_i\in K_i$:
\begin{equation}\label{lf:traces}
 \begin{gathered}
 w(z_i)\ge-b(p-1)k-q,\qquad
 w(z_1-z_2)>-b(p-1)k,\qquad q<b(k-c)\\
 \Longrightarrow\quad
        \psi_F\Tr_{K_1/F}z_1=\psi_F\Tr_{K_2/F}z_2 .
 \end{gathered}
\end{equation}
Take a prime $\pi_1$ of $K_1$ and approximate it
maximally by $\pi_2\in K_2$. The grade
$r=v_W(\pi_1-\pi_2)$ is prime to $p$, since any
initial of grade divisible by $p$ can be matched.
For a generator over $K_2$ the displacement of
the difference has grade $r+c=p(k+1)$ by
restriction to $K_1$. Thus $\pi_2$ is a prime.
All conjugates of $\pi_1$ have this same distance
from $\pi_2$. Evaluating their monic there shows
that the two prime monics differ to relative
gain $pk-c$ in $K_i$ units, by distinct weights.
Transfer $z_1$ to $z_1'$ by matching the first $p$
powers of the primes. Then
\[
             w(z_1'-z_1)\ge w(z_1)+(b/p)(pk-c)
                                      >-b(p-1)k .
\]
The trace ideal kills $z_1'-z_2$.
On the other hand the Newton identities in the
two prime monics give
\[
 p v_F(\Tr_{K_1/F}z_1-\Tr_{K_2/F}z_1')
                     \ge v_{K_1}z_1+pk-c>0 .
\]
This proves \eqref{lf:traces}, with primes chosen
afresh on the tame grids.

For the derivative comparison we can use
\eqref{lf:Hasse} on the difference of the very
monics obtained by restriction. Write $g_j$ for
the lower bound on the relative gain in
$R_1^{[j]}-R_2^{[j]}$ at weight $-(b-j)N$.
We may take
\begin{equation}\label{lf:gj}
 g_0=\frac{me-(p-1)\ell}{p},\qquad
             g_j=\frac{me-(pj-1)c}{p}=bk-jc
                    \quad(1\le j<b).
\end{equation}
In fact $f_i(S)=d_W^{-b}R_i(d_W S)$, and $f_1-f_2$
has slot weight $-bpn+me$ by \eqref{lf:column}.
Expansion of a slot in ordinary powers loses at
most $(p-1)\ell$ since at most $p-1$ copies of
$G$ occur. This gives $g_0$ after dividing the
$E_i$ grades by $p$ and rescaling. For positive $j$
the estimate \eqref{lf:Hasse} initially gives an
evaluation bound. To obtain a coefficient bound,
one must also check possible cancellations between
ordinary powers. We give that verification next.

Every proper nonconstant coefficient of $R_i$
has gain at least $(b-b/p)k$ in $w$ units by the
orbit estimate \eqref{lp:elem} through $k$.
Replace the nonconstant coefficients of $R_2$
by their transfers to $K_1$ using the matched primes
in \eqref{lf:traces}. The errors have gain at least
\[
           (b-b/p)k+(b/p)(pk-c)>bk
\]
even after taking an integral Hasse derivative
and restoring its weight. The constant coefficient
disappears in every positive derivative. Hence in
the evaluation of
$S^j(R_1-R_2)^{[j]}$ at $\alpha_1$ we may first
use a polynomial over $K_1$, to precision better
than $g_j$. Its powers of degrees $<b$ are in
distinct weight classes since $p\nmid N$. Thus
the evaluation bound from \eqref{lf:Hasse} applies
coefficient by coefficient. This proves \eqref{lf:gj}.

On each individual monic the derivative of order
$j=1,p,\ldots,b$ has gain at least $(b-j)k$ by
the subset argument omitting $j$ roots as in
Lemma~\ref{lf:early}. The denominator $R_i(-x)$
has its monic weight, since $x$ is interior.
Apart from a common minus sign, the first term
inside \eqref{lf:C} is
\[
           \frac{\delta_i^2}2\frac{R_i'(-x)}{R_i(-x)} .
\]
Its loss $q$ relative to $-b(p-1)k$ is at most
$R+k-2L_0=k-(p-2)R/p$. Its difference gains
at least
\[
             \min(\theta,g_0,g_1-(b-1)k)
\]
over that bound, strictly more than the loss
since $k-c>k-(p-2)R/p$.
For $j=p,p^2,\ldots,b$ the remaining terms,
again apart from common signs, are
\[
      (x+\delta_i)\delta_i^j
                 \frac{R_i^{[j]}(-x)}{R_i(-x)} .
\]
Their losses are at most
$R+j(k-L_0)\le(1+j/p)k$. For $j<b$ the
derivative difference gain $j(k-c)$ over its
individual bound strictly exceeds this loss,
by $k-c>2k/p$ and $j\ge p$. For $j=b$ the
derivative is one. In all cases both
$g_0$ and $b(k-c)$ exceed $(1+b/p)k$ by
\eqref{lf:small}. Also $\theta>(1+b/p)k$ for
$b\ge p^2$. For $b=p$ use the gain $L_0+\theta$
in the change of the first parenthesis, and
$\min(p\theta,w(p)+\theta)$ in the change of
the $p$-th power. Both exceed $2k$ since
$\theta>2(p-1)k/p$. This verifies
\eqref{lf:traces} for every term, proving the
lemma.
\end{proof}

\begin{theorem}[Comparison for matched directions]\label{lf:matched}
In the range \eqref{lf:small}, under the hypotheses
of Corollary~\ref{lp:reduction}, the full comparison
holds.
\end{theorem}
\begin{proof}
The gain of $P_2-P_1$ is $me$ in $B_i$ units
as proved in Proposition~\ref{lf:trial}. The
relative order is $N-me=R+c$. Both $\eta_i$
satisfy the absolute rule above $L/p$ in the
same units, by trace. This cutoff is strictly
below the relative half. The two correcting
characters agree on matched power expressions
by Lemma~\ref{lf:cancel}. The calculation of
Lemma~\ref{lf:gain} therefore gives the relative
rule on the upper presentations with the full
scalars. Indeed the field comparison there uses
only the quotient on matched increments and the
strict normalization of the first presentation.
In the separated formula the two scalar arguments
are the evaluations of the same difference
polynomial $P_2-P_1$ at the two coefficients,
since $m$ is odd. Thus the corrections also
cancel on these arguments, including the prime
values.

Over $W$ there is a single Mackey term. Use the
smaller table and Proposition~\ref{lf:trial}.
After restoring the trace scale the arguments
are $R_2(\alpha_1)$ and $(-1)^bR_1(\alpha_2)$
by the determinant rule. Their norms to $B_i$
are $P_2(\alpha_1)$ and $(-1)^mP_1(\alpha_2)$
since $\Gal(E_i/B_i)$ restricts onto the other
cyclic group. The additive terms agree by trace
transitivity, and the exponents agree by the
monic gain and definition of $e$. Induction
constants are one at the center and the argument
on tame twists gives equality of representatives.
Apply Theorem~\ref{ret:primary} and return as in
Theorem~\ref{lf:common}.
\end{proof}

\subsection{Equal marks in degree \texorpdfstring{$p^2$}{p squared}}

\begin{proposition}[Equal marks in degree $p^2$]\label{lf:eqsquare}
In the last case of Corollary~\ref{lp:reduction}
with degree $p^2$ and $k=J$, all pair comparisons
hold.
\end{proposition}
\begin{proof}
By Theorem~\ref{lf:matched} and
Proposition~\ref{lp:square} assume
\[
       (1-2/p)k\le c\le k,\qquad R\ge(2-3/p)c .
\]
Retain the upper bound on $R$ in \eqref{lf:small}.
Use the preceding notation with $b=p,d=1$.
We have $R>pk/(p-2)$ since
$(2-3/p)(1-2/p)>p/(p-2)$ for $p\ge11$.
Thus $u=R+pk-(p-1)c>2a$,
$l=u>2pa/p$ and $v>2(R+k)$. Also
$pn=pu>3(p-1)c=3\ell$, since equality would
force $pR=(2p-3)c$, impossible by $p\nmid c$.
Finally $v<A$ and $A>pR>4(R+k)$.
The proof of \eqref{lp:swans} at $c=k$ uses
independence on $\Gamma^k$. More directly the tensor
is irreducible there, and $\Gamma^k$ is transitive
on the $p^2$ blocks from $W$, so its stabilizer
acts irreducibly on the selected tensor block.
In particular each $V_i$ is irreducible at $k$
over $W$ as required.

Take $M_i$ by Lemma~\ref{lf:cal}. Since
$(p-2)R>pk$, the linear cancellation of
Lemma~\ref{lf:towerstep} applies at the upper step.
In detail its needed relative grade is
$d_0(a-s)=(1-1/p)R$ with $d_0=p$ in
integral field units. This exceeds $(R+k)/2$,
so the given prescription suffices. The upper
entries therefore have the scalars $\eta_i$ without
correction.

Apply Lemma~\ref{lf:restricted}. Its proof for a
linear $G=S-z$ uses $u>2a$, $pn>3\ell$ and
$l=u>2a$ in place of \eqref{lf:bounds}.
When $c=k$ verify the compositum degree after
computing the gain of the monic of $b_i z$ against
$M_i$. This computation on $K_i$ only uses the
line induction and gives $\ell$ in $B_i$ units.
The conjugates of $b_i z$ over $K_i$ have relative
distance $k/p$ in $K_i$ units, by its prime-to-$p$
order. The sum of the $p$ gains against $M_i$
is $\ell/p<k$, so all are $\ell/p^2$.
Hence the difference $M_i-b_i z$ has full
denominator $p^2$, giving total compositum degree
$p^2$ over $K_i$. Its displacement by a generator
over $B_i$ has relative grade $pk-\ell=k$ in
$E_i$ units. Its valuation is prime to $p$ so
this is the cyclic break. The rest of the
restriction calculation is unchanged.

Now $v$ may exceed $A/2$. If $v'\ge A/2$,
the first calculation of Proposition~\ref{lf:trial}
gives the separated formula and forces $v'=v$.
The estimates of Lemma~\ref{lf:slotlog} there use
$I\ge A/4>R+k$, so $(p-2)I>(p-1)c$.
If $v'<A/2$, rebasing gives a character of order
$<A/2$ as in that proposition, so $v<A/2$.
The top grade argument gives $v'=v$, and now
all grades from $v/2$ are above $R+k$.
Thus the literal rule applies throughout and
Lemma~\ref{lf:slotlog} gives the same conclusion.
The norm and trace product calculation of
Theorem~\ref{lf:matched} proves the assertion,
with no correction to compare.
\end{proof}

\section{The two different first marks in degree \texorpdfstring{$p^2$}{p squared}}
\label{lf:unequal}

It remains to consider the last case of
Corollary~\ref{lp:reduction} with
\[
 m=p^2,\qquad k<J=k+\Delta,\qquad
             c=k,\qquad e=(1-1/m)k .
\]
The last two conditions follow from
Lemma~\ref{lp:directions}, as does $p\nmid k$.
Keep the outside condition \eqref{lp:outside}.

\begin{definition}[Orders for unequal marks]
Write $R=R_1=m(s-k)$, $R_2=m(s-J)$, $N=ms$
and $a_i=k_i+R_i/p$. Take $K_i,W,C_i,V_i$
and a common line $T$ as in the proof of
Proposition~\ref{lp:witness}, with
$c_1=k+p\Delta$, $c_2=k$. As in
Proposition~\ref{lp:square} the argument applies
with $d=1$ since the minimizing line has order $u$.
Use the notation
\begin{equation}\label{lf:uneq}
 \begin{gathered}
 U=R+k,\quad q=k+m\Delta=U-R_2,\quad
 u=R_2+k+p\Delta,\quad G=(1-1/p)k,\quad \ell=pG,\\
 A=pu-\ell,\quad t=A/p=u-G,\quad v=pu-2\ell,\\
 l_1=U,\quad l_2=u,\quad r_i=u-c_i,\quad
               l_i=pa_i-\ell,\quad A=l_i+(p-1)r_i .
 \end{gathered}
\end{equation}
\end{definition}

\begin{lemma}[Consequences of the exterior bound]
In the unequal-mark case $2e>s$ and $2e>a_2$.
The twists $Z_i=V_i/T$ have Swan conductor $A$ and
$S_W(Z_1,Z_2)=(p-1)A+v$.
\end{lemma}
\begin{proof}
Thus $Z_i=V_i/T$ have Swan conductor $A$,
prime to $p$, and
$S_W(Z_1,Z_2)=(p-1)A+v$.
For later estimates put
\[
          x=R/k,\qquad y=R_2/k,\qquad
          w=(u-k)/k=(x+(p-1)y)/p .
\]
Then $x>y\ge J/k>1$, $a_2/k=1+w/p$, and
\eqref{lp:outside} gives
\[
       (p-2)w\le2p-1/p^2,\qquad
            1<w<2+5/p,\quad x<p+6 .
\]
In particular $2e>s$, $2e>a_2$.
\end{proof}

\subsection{Below the relative half}

\begin{proposition}[Comparison below the relative half]\label{lf:low}
The full comparison holds for $u<3G$.
\end{proposition}
\begin{proof}
We adapt Proposition~\ref{lp:square}. The two
orders $l_i$ are different. We first place the
two low inductions on the required monics without
any minimum assumption on an inducing field of a
line. Here $x+(p-1)y<2p-3$, so $x<p-2$.
Thus
\[
 \begin{gathered}
 a_i\le a_1<2G,\quad r_2>r_1=R_2>k,\quad
 l_i\le U<(p-1)k,\quad l_i<pa_i/2,\\
 v<A/2,\quad v/p=u-2G<\min(G,t/2).
 \end{gathered}
\]
Choose $\max(v/p,u/p)<j_*<\min(G,t/2)$.
Take the coefficient $z$ of $T$ on $\Psi_W$
and the probes $T'$ with coefficient $z'$ and
$v_W(z'-z)>-t$, all prescribed on grades $>j_*$
as in Proposition~\ref{lp:square}. Use the same
$d_i,d_W,b_i,q_i$ and digit maps as in
Lemma~\ref{lp:lowshift}.

For $C_i^0=\Ind_{W/K_i}T$ an actual coefficient
is $M_i=b_i z$ on $W$. To see this, on the $K_i$
side compare the actual monic with the monic of
$b_i z$ using \eqref{lf:diff} and standards
at orders approaching $a_i$ from below. Take
variations of order below $\beta$ just above
$a_i/2$ and below $\min(G,u/2,(1-1/p)a_i)$.
Their orders are unchanged on restriction since
$\beta<c_i$. The main test restricts with order
approaching $u$, and its coefficient at the
comparison half is $(h+q_i j_i'(h))/b_i$ by
\eqref{lp:rest} for coefficient $h$ on $K_i$.
For a line the half evaluation here just uses
the Tate stationary formula, since $j_*<u/2$.
With the trace scale restored the norm argument
is the norm of $b_i z+h+q_i j_i'(h)$. Omitting
the last summand costs relative $W$-grade at
least $u-a_i=(1-1/p)r_i>G$. Its norm to $K_i$
still gains $>\beta$ since $c_i>\beta$. Thus
the norm tests, including ordinary tame twists,
give gain $>a_i/2$ in the monics, by the decoding
in Lemma~\ref{lf:special}. The deep change puts
the actual entry on $M_i$. We keep its full scalar
as given by this change.

The induction of each $T'$ is a label $\Phi_i'$
at this same $C_i^0$, of order $<l_i$. Indeed
the order of $T'/T$ is $j<t$ since the prescriptions
apply above $j_*<t$. Each nonidentity conjugate
of $T$ differs from it at order $r_i=u-c_i$:
the displacement of units gives the upper bound
and the sum of the orders is $(p-1)r_i$ by the
adjoint Swan of $C_i^0$ and induction. Hence
Mackey subtraction bounds the relative order at
$C_i^0$ by
\[
                j+(p-1)\max(j,r_i)-(p-1)r_i<l_i .
\]
Use lower comparison and Theorem~\ref{proj:main}.
Likewise $C_i$ has label $\xi_i$ of order $l_i$ by
\eqref{lp:low}.

The low shifts of Lemma~\ref{lp:lowshift} now
apply with $H_i=l_i+p\epsilon$,
$g=G-\epsilon$ for small $\epsilon>0$. In fact
$(p-1)c_i>H_i$, $(p-1)r_i>H_i$ and
$v_{D_i}(p)-(p-1)r_i>H_i$. These are the digit,
equation and derivative inequalities used there
for the literal monic, since $a_i-g=H_i/p$.
At the high steps one has $g>a_i/2$, $g<k_i$
and $s-g<(p-1)k/p$. Hence Lemma~\ref{lp:cyclic}
applies there. The proof of Lemma~\ref{lp:roots}
works unchanged for the two equations: $u<3G$,
$u/p<k$, $s-u/p>s-g$ and $G>s-g$, and the
powers remaining in the difference have degree
$<p^2=m$ with distinct fractional weights.
The subfields are distinct since $r_1\ne r_2$.
Thus Proposition~\ref{lp:upper} gives
\eqref{lp:answer} and \eqref{lp:task}, with
$E=W$, $Y_i=\Ind_{D_i/W}\widetilde\xi_i$
and common upper cutoff
$h=R+pk+p^2\epsilon$.

We verify the only additional points in transferring
the probes. In Proposition~\ref{lp:probes} take the
linear monic $S-z$ and
$h_0=\max(j_*,t-G)=j_*$. The identity
\eqref{lp:generator} uses only the ratio of the
two actual standards on the common coefficient
$M_i$ and the two inductions directly from $T,T'$.
It therefore holds with $\lambda=T,\lambda'=T'$
whatever the scalar on $M_i$. The centers give
$\Phi_i'|_{K_i^\times}=(T'/T)|_{K_i^\times}$.
The logarithm estimates there hold by
$pG>u$, $p j_*>u$, $I+2G>u$ for $I>h_0$.
In the generation argument the respective upper
bounds are $l_i<pa_i$, and
$h_0<(p-1)r_i/p$, $(p-1)c_i>t$. To match the
two arguments, the prime approximation from
$K_2$ to $K_1$ has relative $W$-grade
$pJ-c_1=(p-1)k$ by the displacement proof of
\eqref{lf:traces}. Matching in the opposite
direction gives $pk-c_2=(p-1)k$ as well.
This is $>u$. In the generation step start
from side two. Thus $d_2 h_2'$ can be matched
by $d_1 h_1'$ for any coefficient $h_2'$ of
positive order $<a_2$, with $h_1'$ of positive
order $<a_1$. Indeed the matched order increases
by $(p-1)\Delta$ and $(p-1)k_i+a_i=ps$.
The quotient $b_2/b_1$ need not be a unit, but
it too is approximable by a $K_1$-scalar to
relative grade $(p-1)k$. The center identity on
$K_1^\times$ in that proof holds at every valuation.
This gives equality at $b_2 z$ by
\eqref{lp:prescr}, and its valuation $-pa_2$
is prime to $p$ as required. These checks give
\eqref{lp:commonline} with all characters $x_0$
of order $<t$ and \eqref{lp:individual}, since
$u<(p-1)k$ for the determinant calculation.

Finally apply the last part of the proof of
Proposition~\ref{lp:square}. It uses only the two
identities on probes just proved, the common
coefficient $z$, the order $v<A/2$, and
$v/p<j_*<\min(G,t/2)$. In particular the variation
reads the degree-$p$ monic of $Y_1$ through $v$
by \eqref{lp:monic}, with $P_0(S)=f(S+z)$.
The isometry identifies the relative character
and Lemma~\ref{lp:interior} identifies the second
entry. Thus \eqref{lp:answer} equals \eqref{lp:task}.
\end{proof}

\subsection{The first entry as an induction from a line}

\begin{lemma}[The high range]
Suppose $u\ge3G$.
Then $w\ge2-3/p$ and $x\ge w$ give
\[
 U>2a_1,\qquad u>2a_2,\qquad
       v/2>u\ge R_2+J,\quad A/3>u,\quad v>2t .
\]
\end{lemma}
\begin{proof}
$x>p/(p-2)$ and
$(p-2)u>2(p-1)k$, which give the first three
strict bounds. The others follow from
\eqref{lf:uneq}.
\end{proof}

We assume $u\ge3G$ for the rest of the argument.

\begin{lemma}[A line inducing the first entry]
After the Sylow preparation $X_1$ is induced from a
line $\chi$ on a field $H$ cyclic of degree $p$ and
break $k$ over $K_1$.
\end{lemma}
\begin{proof}
On the Sylow preparation write
\[
    X_1=\Ind_{H/F}\chi,\qquad K_1\subset H,\qquad
                       E_1=HK_2 .
\]
Here $H/K_1$ is cyclic of degree $p$ and break $k$.
Indeed Lemma~\ref{lp:directions} supplies the
first mark $k$ on the block, and the Sylow argument
preceding \eqref{lp:ranges} supplies a fixed direction
also over $K_1$. One may choose the joint finite
quotient at the start including the block data,
or use the action of the subgroup of the original
$p$-group on its first space. The wild permutation
image on the labels of $H/F$ is regular elementary
abelian of order $m$ and single break $k$.
We do not require $H/F$ to be Galois. In any
calculation of valuations of traces and norms
one can extend the coefficient field unramified
until the permutation image is the wild one.
Indeed the Sylow preparation has no remaining
tame inertia action on this finite set. The
embedding set is unchanged by this extension,
so trace and norm polynomials extend by scalars.
We will use this only for ideal estimates or
identities of sums, and take additive characters
over the original field.

Thus $E_1/W$ is cyclic of break $k$, $E_1/H$
cyclic of break $q$, and the wild permutation
action for $E_1/K_2$ is elementary abelian regular
of single break $k$. This follows by taking the
compositum of the single-break elementary abelian
extension with the independent cyclic direction
at $J>k$ and applying the subgroup rule.
\end{proof}

\begin{lemma}[The restricted coefficient]
On $E_1=HK_2$ the norm pullback of $\chi$ has
trace coefficient $\alpha+\delta$, where $w_*(\delta)=-pN+A-U$.
\end{lemma}
\begin{proof}
Choose $\alpha$ of valuation $-N$ on $H$ for
$\chi$ on the scale $\psi_F\Tr_{H/F}$ with the
logarithmic rule above $U/p$, possible since
$\Sw\chi=U$. On the second side put
\[
   K=K_2,\quad d=d_2,\quad
   \psi_K=\psi_F\Tr_{K/F}(d\,\cdot),\quad
   \beta=d M_2,\quad B_2=K[M_2],\quad E_2=B_2 W ,
\]
with $d$ the norm adjoint, and take $M_2,\eta_2$
for $C_2$ by Lemma~\ref{lf:early} with mark $J$.
Thus $\eta_2$ has the logarithmic rule above
$(R_2+J)/p$ in $B_2$ units. The upper coefficient
for $X_1$ is $\alpha$ with full scalar $\chi$.
Indeed apply the literal induction calculation
of Lemma~\ref{lf:towerstep} first to $H/K_1$
and then to $K_1/F$, by $(p-2)R>pk$ and
transitivity through $k$. The required normalized
different at the second application is
$(1-1/p)k$ on the remaining degree-$p$ field.
In case $(p-2)R_2>pJ$, the same upper calculation
for $X_2$ gives coefficient $\beta$ and scalar
$\eta_2$. In that application the correction
has grade at least $(1-1/p)R_2>(R_2+J)/2$
so that the given rule suffices.

Use $\Psi_W=\psi_F\Tr_{W/F}(d_W\,\cdot)$
as before. Write $w_*=p v_W$ on the algebraic
closure. It restricts to the normalized valuations
of $E_i$, and $w_*(d_W)=pu-pN$.
Take $z$ of order $u$ for $T$ on this scale
with logarithmic prescription above $u/p$.
By \eqref{lp:rest} on $E_1/H$ the restriction
$\chi'=\chi\circ\Nr_{E_1/H}$ has trace coefficient
$\widetilde\alpha=\alpha+\delta$, where
\begin{equation}\label{lf:shift}
 w_*(\delta)=-pN+g_0,\qquad
                         g_0=(p-1)R_2=A-U .
\end{equation}
In fact if $d_H$ is a conductor-one multiplier
on $H$, the correction is $d_H$ times the norm
adjoint for this step times the approximate root
of $\alpha/d_H$ in \eqref{lp:root}. The prescription
holds above $A/p=t$ in $E_1$.
\end{proof}

\begin{lemma}[The shifted coefficient]\label{lf:shifted}
For the permitted choices of the restricted coefficient
the monic evaluation has valuation $-p^2N+(m-1)k$.
Up to fourth roots of unity, the central value of the
arithmetic pair is given by \eqref{lf:args}, also
after tame twists.
\end{lemma}
\begin{proof}
One can use any representative $\widetilde\alpha$
of this prescription on grades $>u$ obtained by
a change of relative grade $\ge A-u$ at weight
$-pN$. Write $R_2^*(S)$ for the monic of $\beta$
over $K$ and $\widetilde R_1(S)$ for that of
$\widetilde\alpha$ over $W$. Then
\begin{equation}\label{lf:measured}
          w_*(R_2^*(\widetilde\alpha))
                          =-p^2 N+(m-1)k .
\end{equation}
The central value of the arithmetic pair is the
following product up to fourth roots of unity.
\begin{equation}\label{lf:args}
 \begin{aligned}
  &\chi'(R_2^*(\widetilde\alpha))^{-1}
       (\eta_2\circ\Nr_{E_2/B_2})(-\widetilde R_1(\beta))\\
  &\quad\cdot \psi_F\big(
        p\Tr_{E_1/F}\widetilde\alpha-p\Tr_{E_2/F}\beta\big).
 \end{aligned}
\end{equation}
This calculation gives the scalar arguments under
tame twists as well.

The line inducing $Z_1$ on $E_1/W$ is
$\chi'/(T\circ\Nr_{E_1/W})$ of order
$A-\ell=v$ by induction of conductors.
On grades $I>u$ its coefficient on the trace
scale to $W$ is $\widetilde\alpha/d_W-z$.
Indeed in restricting $T$ the norm increment
has grade $>u/p$ and the logarithm error has
grade $>u$. The allowed change of
$\widetilde\alpha$ is invisible since the trace
character from $F$ on $E_1$ is trivial above
$A-pN$ by the different. By trace duality the
coefficient has valuation $-A$, using $v/2>u$.
This is an actual minimal coefficient for $Z_1$,
with the indicated inducing line as full scalar,
by the literal induction proof in
Lemma~\ref{lf:towerstep}. Indeed $v>2t$ so the
stationary correction is strictly beyond $v/2$,
where the prescription is already available.

For $Z_2$ use the proof of Lemma~\ref{lf:restricted}
on this side with $G(S)=S-z$, and $c_2=k<J$.
The only needed inequalities for the induced line
tests and the monic evaluation are
$u>2a_2$, $l_2=u$ and $u>R_2+J$.
The strict comparison with $T$ gives gain
$\ell$ in $B_2$ units against the monic of
$b_2 z$, where here $b_2=d_W/d$.
The extension $E_2/W$ is total of degree $p$
by transitivity through $J$, and $E_2/B_2$
has break $k$. Thus the translated coefficient
$\beta/d_W-z$ has valuation $-A$ in $E_2$.
Its scalar is
$(\eta_2\circ\Nr_{E_2/B_2})/(T\circ\Nr_{E_2/W})$.
Both norm prescriptions hold on grades $I>u$
by the trace bounds just used. The identification
can be made directly with interior line tests
of $Z_2$ as well. For an order $<t$ add its
coefficient to $z$ and induce the resulting line.
The induced monic still has gain $\ell$ at $M_2$
since the change of $z$ gains $>u-t=G$.
Its scalar satisfies the relative prescription
at the separating half $u/2$ by $t<u$.
The two norm arguments agree after the scale
change by the tensor product identity in the
proof of Lemma~\ref{lf:restricted}. Thus
Lemma~\ref{lp:interior} identifies the entry.

Apply Lemma~\ref{lf:gain} over $W$ to $Z_1,Z_2$
with cutoff $u/p$ in $W$ units, allowed by
$v/2>u$ and $t<u$. Their translated monics have
gain $\ell$ in integral field grades. Undoing
the translation and rescaling gives
\eqref{lf:measured}, since
$-pA+\ell+p(pu-pN)=-p^2N+(p+1)\ell$.
The two values of $T$ cancel by the oriented
resultant in \eqref{pair:args}. The scale change
removes the powers of $d_W$ and gives precisely
\eqref{lf:args} by Mackey and the smaller table.
The homogeneous terms are unchanged under tame twists.
\end{proof}

\subsection{When the second induction is literal}

\begin{proposition}[Literal induction]\label{lf:noshift}
Suppose $u\ge3G$ and $(p-2)R_2>pJ$.
Then the full comparison holds.
\end{proposition}
\begin{proof}
Use the original representative in \eqref{lf:shift}.
All pairs of conjugates of $\widetilde\alpha,\beta$
over $W$ have difference of relative grade
$b_0=(m-1)k/p$ over $-pN$ in $w_*$ units.
Indeed the conjugates of $\beta$ differ from
each other to relative grade at least $pJ>b_0$
by the prime displacement criterion, so use
\eqref{lf:measured} and the sum of the $p$ gains.
Since $g_0>b_0$ these same contacts hold for
$\alpha,\beta$. Each coefficient conjugation on
$K/F$ gains at least $mJ>(m-1)k$. Taking their
product proves gain $me=(m-1)k$ between the two
upper monics, in integral field units. Both upper
logarithmic prescriptions apply through $U/2$.
Hence Lemma~\ref{lf:gain} gives the upper formula.
On taking the two partial norms it is precisely
\eqref{lf:args} with $\alpha$ replacing
$\widetilde\alpha$ and its monic replacing
$\widetilde R_1$. The exponents agree by the
measured gain. We show that this substitution
has trivial phase.

In the algebra $\mathcal A=E_1\otimes_W E_2$ put
\[
    z_0=\frac{\delta}{\alpha-\beta},\qquad
       1+Y_i=\Nr_{\mathcal A/E_i}(1+z_0),\qquad
                    D_0=g_0-\ell .
\]
Every component of $z_0$ has grade $g_0-b_0$.
The following identity controls all products of
degree at least $p$:
\[
          p(g_0-b_0)-A=p\big((p-2)R_2-pJ\big)>0 .
\]
The trace character to $F$ is trivial on grades
$>A-pN$ on both $E_i$. For the second this follows
from the different in the tower through $B_2$,
using transitivity through $J$.

For $1\le j<p$ the elementary function of degree
$j$ of $z_0$ over $E_1$ is
$\delta^j(R_2^*)^{[j]}(\alpha)/R_2^*(\alpha)$.
By the orbit estimate for derivatives its grade
is at least
\[
      jg_0+p(p-j)J-(m-1)k
       =D_0+p(p-1)\Delta+(j-1)(g_0-pJ)>U .
\]
The excess for $j=1$ is $(p-2)R_2-pJ$ and
$g_0>pJ$. Hence $w_*(Y_1)>U$ and the same
bound holds for $\Tr_{\mathcal A/E_1}(z_0^j)$
for $1\le j<p$ by Newton's identities.

For the other direction let $\sigma$ generate
$\Gal(E_1/W)$ and fix $\beta$ on the tensor product.
In each conjugate
$\sigma^i\delta/(\sigma^i\alpha-\beta)$ expand
$\sigma^i$ in powers of $\sigma-1$ with coefficients
$\binom{i}{r}$. An index $r$ gains $rk$ in the
numerator. In the denominator for $r\ge1$ it gains
$rpk-b_0\ge rk/p$ relative to the difference,
since $\alpha\in H$ and $\sigma$ acts on it by
the step of break $k$ over $K_1$. Expand the
reciprocal. Each term of total index $h$ gains
at least $hk/p$, with polynomial dependence of
degree at most $h$ on $i$. In an elementary
function of degree $1\le j<p$, summing over
distinct indices kills the terms of total index
$<p-1$ modulo $p$. Indeed use ordered indices,
divide by $j!$ and apply inclusion-exclusion on
coincidences. Every remaining power sum of degree
$<p-1$ is zero modulo $p$. The valuation of $p$
exceeds $\ell/p$. Hence each such elementary
function has grade at least
\[
       j(g_0-b_0)+\ell/p\ \ge D_0>R_2+J .
\]
The final inequality follows from $(p-2)R_2>pJ$.
This proves $w_*(Y_2)>R_2+J$.

The two scalar values on $1+Y_i$ now use their
logarithmic prescriptions against
$\widetilde\alpha$ and $\beta$ on the trace scale.
For the first this uses $U>t$, and for the second
the norm to $B_2$ has increment grade
$>(R_2+J)/p$ and logarithm error of grade
$>R_2+J$. Replace $\mathcal L(Y_i)$ by the trace
of $\mathcal L(z_0)$ to $E_i$: all omitted terms
have degree $\ge p$, hence grade $>A$ there.
Including the additive change leaves the character
of the trace to $F$ of
\[
       -(\alpha+\delta-\beta)\mathcal L(z_0)+\delta
          =\delta\big(1-(1+z_0)\mathcal L(z_0)/z_0\big).
\]
The parenthesis has zero constant and degree
at most $p-1$, so its trace to $E_1$ has grade
$>U$ by the power sum bounds above. Multiplication
by $\delta$ gives grade $>-pN+g_0+U=A-pN$.
Thus the change is trivial. The calculation on
tame twists and Theorem~\ref{ret:primary} finish
the proof on the preparation, and the usual
prime-to-$p$ return gives the assertion.
\end{proof}

\subsection{A root on the compositum}

It remains to suppose
\begin{equation}\label{lf:remaining}
               u\ge3G,\qquad (p-2)R_2\le pJ .
\end{equation}

\begin{lemma}[Bounds for the root calculation]
Under \eqref{lf:remaining} one has $U>2u$, $q>u$,
$2(p-1)q/p>U$ and $(p-1)(q-k)>U$, together with
\eqref{lf:errors}.
\end{lemma}
\begin{proof}
In fact $(p-1)y\le p+w$ and consequently
$x\ge(p-1)w-p$. At $w\ge2-3/p$ this implies
\[
              U>2u,\qquad q>u,\qquad
       2(p-1)q/p>U,\qquad (p-1)(q-k)>U .
\]
For the first inequality use
$(p-3)w-p-1>0$. For the last two use
$y\le(p+w)/(p-1)<3/2$ and $1+x>p-4$.
Also $U<(p+7)k$ gives
\begin{equation}\label{lf:errors}
 \begin{gathered}
 U<(m-p)k,\quad U/m<\min((p-1)J/p,(p-1)q/p),\\
            e+(1-1/p)k>a_2,\qquad
            e+pU/(2m)>a_2 .
 \end{gathered}
\end{equation}
Indeed $a_2/k=1+w/p$ and $p(a_2-e)=u-G$.
\end{proof}

Put $E=E_1$ and use the digit maps
$j:F\to K$ and $j_E:H\to E$ of \eqref{lp:root}.
Define
\[
 \theta=j_E(\alpha),\qquad g(S)=S^p+dS,\qquad
     P(S)=\min_K\theta,\qquad P_X(S)=\min_F\alpha .
\]
We have $v_E\theta=-N$ and $K[\theta]=E$.

\begin{lemma}[A root over the compositum]\label{lf:root}
In Lemma~\ref{lf:shifted} we may take
$\widetilde\alpha=g(\theta)$.
The map
\[
 \mathcal J:H\longrightarrow E,\qquad
       \sum_{i<m}a_i\alpha^i\longmapsto
                      \sum_{i<m}j(a_i)\theta^i
\]
identifies shifts through grade $U$, with tame norm
compatibility. For $v_H z_0\ge-(m-1)N-U$ one has
\[
          \psi_K\ell_P(\mathcal J z_0)=\psi_F\ell_{P_X}(z_0).
\]
\end{lemma}
\begin{proof}
First compare $g(\theta)$ and $\alpha+\delta$.
Replacing $\alpha$ by $\theta^p$ costs gain
$(p-1)q>A-u$. To handle the linear term take
$v_E z_0=I>u$ and write $T_0=\theta z_0$.
From the norm adjoint on $E/H$ and
\eqref{lf:shift} we obtain
\[
       \psi_F\Tr_{E/F}(\delta z_0)
                   =\psi_F\Tr_{H/F}\Nr_{E/H}T_0 .
\]
Indeed $I-U>-(p-1)q/p$, since
$(p-1)q/p>U-u$ by $q=k+m\Delta$.
In computing the first norm one can therefore
replace $d_H\Nr j_E(\alpha/d_H)$ by $\Nr\theta$,
the relative precision in $H$ being at least
$(p-1)q/p$. On the other hand
\[
         v_K\Tr_{E/K}T_0\ge(I-U)/m>-(p-1)J/p
\]
by transitivity through $k$. Hence
$\psi_F\Tr_{E/F}(d\theta z_0)=
\psi_F(\Nr_{K/F}\Tr_{E/K}T_0)$.

The difference between the two norm expressions
has positive $F$-valuation. Work on the
embedding sets after the unramified extension
described above, writing
$\mathcal A=\Gal(E/K)$ and
$\mathcal B=\langle\sigma\rangle=\Gal(E/H)$
there. The full group is their direct product.
In the expansion
\[
          \sum_{\tau\in\mathcal A^p}
                    \prod_{i=0}^{p-1}\sigma^i\tau_i(T_0)
\]
of the norm of the trace the constant tuples give
the trace of the norm. For the other tuples group
by translation and cyclic rotation. A free orbit
gives a trace with positive valuation by
$p(I-N)+p(m-1)k+(p-1)q=p(I-U)+(p-1)q>0$.
A nontrivial stabilizer injects into the rotation
group, so is generated by $\sigma\tau_*$ with
$1\ne\tau_*\in\mathcal A$. Its fixed field has
wild different $(p-1)k+(m-p)J$ in its own units.
Indeed the quotient has $p-1$ nontrivial characters
of break $k$, the others of break $J$. The
product from the tuple has grade $I-N$ there,
and adding the wild different gives $I-u>0$.
All orbit errors thus have positive valuation,
an estimate valid on the original base. Duality
in the trace character from $F$ gives relative
gain $\ge A-u$ for the change of representative,
proving the first assertion.

The two power bases of degree $m$ have distinct
weights modulo $m$. In $P_X^j$ and $P$ each
proper nonconstant term gains at least
$(m-m/p)k>U$ by transitivity through $k$ and
the subset bound. For the constants use
\[
     \Nr_{K/F}\Nr_{E/K}\theta=\Nr_{H/F}\Nr_{E/H}\theta .
\]
The inner norm on the right agrees with $\alpha$
to relative $H$-grade $(p-1)q/p>U/2>k$.
The two cyclic steps of break $k$ retain a gain
$>k$ by the cyclic norm filtration. On the left
$j$ recovers $\Nr_{E/K}\theta$ to relative
$K$-grade $(p-1)J/p>U/m$. This proves that
$P_X^j(\theta)$ vanishes through the required
relative precision, including the sign since
all degrees are odd. Power reduction and
\eqref{lp:root} give the asserted isometry on
successive quotients and the addition and
multiplication estimates. For norms take the
product over embeddings in a common tame closure.
For the additive formula the highest coefficient
of $z_0$ has valuation at least $-U/m$.
Apply \eqref{lp:dual} and the norm precision
of $j$ to this coefficient.
\end{proof}

Put
\[
  Q(S)=R_2^*(g(S)),\qquad G_0(S)=Q(S)-P(S),\qquad
              D=B_2[\nu],\quad g(\nu)=\beta .
\]

\begin{lemma}[Evaluation at the approximate root]
The extension $D/B_2$ is cyclic of break $R_2$,
and the difference $G_0$ has weight $-N+e$ at
$K$-weight $-s$.
\end{lemma}
\begin{proof}
Here $D/B_2$ is cyclic of break $R_2$ by the
field calculation of Lemma~\ref{lp:cyclic}
since $a_2/2<e<J$. The monic of $\nu$ over
$K$ is $Q$. By Lemmas~\ref{lf:shifted} and
\ref{lf:root},
\begin{equation}\label{lf:G}
 v_E G_0(\theta)=-mN+me=-(m-1)N-U .
\end{equation}
Since its degree is $<m$, $G_0$ has weight
$-N+e$ for $S$ of $K$-weight $-s$, with a
unique initial. Put $\eta'=\eta_2\circ\Nr_{D/B_2}$.
Then \eqref{lf:args} reduces to
\begin{equation}\label{lf:result}
              \chi'(G_0(\theta))^{-1}\eta'(G_0(\nu)).
\end{equation}
Indeed $G_0(\nu)=-P(\nu)$ and its norm to $B_2$
is the product of $g(\theta')-\beta$ over
conjugates $\theta'$ over $K$, by the resultant
and odd degree. This is the norm of the second
oriented argument in \eqref{lf:args} to $B_2$.
The additive term is trivial since
$v_F(p)>u/m$ by the cyclic break bound, so the
factor $p$ suffices on both traces via $W$.
\end{proof}

\subsection{A coefficient at infinity}

Write $\psi_{\rm tr}=\psi_F\Tr_{K/F}$.

\begin{lemma}[The coefficient at infinity]\label{lf:outer}
For $h\in K$ with $v_K h>-s$, including zero,
we have
\begin{align*}
  &\psi_{\rm tr}\left(\ell_P\left(\frac{gG_0}{S-h}\right)
                           +\frac{g(h)G_0(h)}{P(h)}\right)\\
  &\hspace{10mm}=\psi_F\left(\Tr_{H/F}\Nr_{E/H}(\theta-h)
                         -\Tr_{B_2/F}(\beta-g(h))\right).
\end{align*}
\end{lemma}
\begin{proof}
The expression in the first character is the
coefficient of $S^{-1}$ at infinity of
\[
                 \frac{g(S)}{S-h}\left(\frac{Q(S)}{P(S)}-1\right)
\]
by partial fractions. Let $e_i$ be the elementary
symmetric functions of the $m$ conjugates of
$\theta$ over $K$. For $1\le i<p$ their
$K$-valuations are at least $-is+(1-1/m)k$
since the corresponding subset orbits are free
in the regular elementary abelian action. This
bound applies also to $\theta-h$.
Through degree $p$ the reversed monic of $Q$ is
$1+pd S^{1-p}-(\Tr_{B_2/K}\beta)S^{-p}$
in powers of $S^{-1}$. In the reciprocal of
the reversed $P$ keep only
$1+\sum_{i=1}^p(-1)^{i-1}e_i S^{-i}$.
All omitted products in these degrees have at
least two factors of index $<p$. Their contribution
has $K$-valuation at least $-ps+2(1-1/m)k$,
invisible by $a_2<2e$. Terms with an explicit
factor $p$ die as well since $v_K(p)>a_2$.
Consequently the coefficient under $\psi_{\rm tr}$
is represented by
\[
           -\Tr_{B_2/K}\beta+d e_1+
                    \sum_{i=1}^p(-1)^{i-1} e_i h^{p-i}.
\]
The sum represents the elementary function of
degree $p$ of the $K$-conjugates of $T_0=\theta-h$,
by $\binom{m-i}{p-i}(-1)^{p-i}\equiv(-1)^{i-1}
\bmod p$ for $1\le i\le p$ and $p\mid\binom mp$.
The adjoint \eqref{lp:dual} changes the term
$d e_1$ to $\Nr_{K/F}\Tr_{E/K}T_0$ under
$\psi_F$, since the inner trace has grade at
least $-U/m$ and $dmh$ is invisible. The same
estimate kills $p g(h)$ under $\psi_{\rm tr}$.

Use the two groupings of the elementary function
of degree $p$ on all $mp$ labels of $T_0$.
With $\mathcal A,\mathcal B$ as in the proof of
Lemma~\ref{lf:root}, group first by the $p$ cosets
of $\mathcal A$. A single occupied coset gives
after summation the trace of the degree-$p$
elementary function just obtained. One choice in
each coset gives the norm of the trace. Every
other distribution has at least two nonzero
parts of size $<p$ and a free orbit under the
cyclic quotient. Its trace disappears by
$-ps+2e$ as above.

In the grouping by the $m$ cosets of $\mathcal B$
the contributions from a single occupied coset sum to
$\Tr_{H/F}\Nr_{E/H}T_0$. For any other distribution
with $a\ge2$ occupied cosets the product of
elementary functions has $H$-grade at least
$-N+a(p-1)q/p$ by the free subset orbits inside
each coset. A free distribution orbit gives the
additional trace gain $(m-1)k$, sufficient by
$2(p-1)q/p>U$. A nontrivial stabilizer has
order $p$ and the distribution is $p$ singleton
parts in one orbit by regularity. The trace from
the degree-$p$ fixed field gains $(m-p)k$ in
$H$ units, and $(p-1)(q-k)>U$ suffices.
All omitted orbit sums have positive valuation.
Thus the two groupings agree to the required
precision already before the unramified change
used for the valuation estimates. This proves
the lemma.
\end{proof}

\subsection{The character of the upper pair}

\begin{lemma}[The character of the upper pair]\label{lf:character}
For a rational function $f$ whose numerator and
denominator have single initial terms at weight
$-s$ in $K$ units, set
\begin{equation}\label{lf:label}
  \Lambda(f(\theta))=
      \frac{\chi'(f(\theta))}{\eta'(f(\nu))}
       \psi_{\rm tr}\left(-\ell_P\left(gG_0\frac{f'}f\right)\right) .
\end{equation}
This defines a character on $E^\times$ compatible
with tame transport. It has Swan conductor $U$
and for $v_E Y\ge U/2$ satisfies
\begin{equation}\label{lf:quadratic}
          \Lambda(1+Y)=
                 \psi_K\ell_P(G_0(\theta)(Y-Y^2/2)).
\end{equation}
\end{lemma}
\begin{proof}
Both field values in \eqref{lf:label} use the
logarithmic rule at grades $>u$ in their fields
with coefficients $g(\theta),g(\nu)$ on the trace
scale to $F$. For the first use Lemma~\ref{lf:root},
and for the second use $u>R_2+J$ and the norm to
$B_2$ as in Lemma~\ref{lf:shifted}.
If $f(\theta)=1$ write $f=1+P b$ with $b$
of weight $\ge N$ by weighted monic division.
Then $f(\nu)=1-G_0(\nu)b(\nu)$, an increment
of grade $\ge me>u$. In its logarithm all terms
beyond the first are invisible against $g$, by
$2e>a_2$. By the same bound the trace over $K$
of $gG_0 b$ can be computed at $\theta$ in place
of $\nu$. Indeed the two companion matrices
differ by relative gain $e$, also for evaluation
of inverses with a single initial. The new trace
is $\ell_P(gG_0 b P')$, canceling the last term
of \eqref{lf:label}. Thus the value does not depend
on the representative. Every nonzero element has a
power representative of degree $<m$ with one initial.
The formula is multiplicative by logarithmic
differentiation and transports by taking products
over embeddings in a tame closure.

Write $Y=Y(\theta)$ in this power basis and suppose
$v_EY=I\ge U/2>u$. In the ratio of field values
at $1+Y$ subtract the traces of $g\mathcal L(Y)$
on the two power spaces. The change of companion
matrix from $P$ to $Q$ is the column
$-G_0\otimes\ell_P$. Terms with two changes are
invisible by $2e>a_2$. The single change in the
difference of traces gives
$\ell_P(G_0(g\mathcal L(Y))')$ by cyclicity.
In the derivative of the logarithm replace
$\mathcal L(Y)'$ by $Y'/(1+Y)$. Indeed the
discarded term after applying $\ell_P$ has gain
at least $e+pI/m>a_2$ over weight $-ps$ by
\eqref{lf:errors}. Here the derivative gains $s$
and the last coefficient gains $(m-1)s$.
The term with $Y'$ cancels by \eqref{lf:label}.
In $g'=d+pS^{p-1}$ the second term disappears
by $v_K(p)>a_2$. Against $dG_0$ the terms of
degree at least three die by $3I>U$ and \eqref{lf:G},
proving \eqref{lf:quadratic}. The last-coordinate
pairing gives exact order $U$ by \eqref{lf:G}.
\end{proof}

\begin{proposition}[The upper pair in the high range]\label{lf:highpair}
The comparison holds in \eqref{lf:remaining}.
\end{proposition}
\begin{proof}
We construct the second upper split entry directly
at the first. Since $U<N/2$ by \eqref{lf:errors}
and $U<(p+7)k$, lift the inverse of
$\rho=\Lambda\circ\mathcal J$ at $\pi_{X_1}$ by
Theorem~\ref{proj:main}. Its center is $\det X_2$.
Indeed for $b\in F^\times$ the character
\eqref{lf:label} at $j(b)$ gives
\[
       \chi(\Nr_{K/F}j(b))\eta_2(j(b)^p)^{-1}
                              =\chi(b)\eta_2(b)^{-1}.
\]
The respective errors have relative grades at
least $m(p-1)J/p>U$ and $p(p-1)J>R_2+J$,
and transfer gives the assertion.

Take an inverse line test $\lambda_c$ of coefficient
$c$ and order $<s$ on the logarithmic range above
$s/p$, with $c=0$ for the untwisted test.
Write $h=j(c)$. Its restriction to $K$ has
coefficient $g(h)$ on the trace scale above
$a_2/p$, by \eqref{lp:rest} and the precision
of $h^p$. The two arithmetic standards are known
on $H$ and by induction from $C_2$ on $K$.
The quotient of their stationary norms, second
over first, is
\begin{equation}\label{lf:two}
   \Nr_{K/F}\big(Q(h)/P(h)\big)\,
          \Nr_{H/F}(1+B_c),\qquad
       1+B_c=\frac{\Nr_{E/H}(\theta-h)}{\alpha-c}.
\end{equation}
This follows by taking the norm of $\theta-h$
in the two orders. In fact $\Nr_{D/B_2}(\nu-h)
=\beta-g(h)$. The quotient $Q(h)/P(h)$ has
gain at least $e$ by \eqref{lf:G}, and
$v_H B_c\ge(p-1)q/p>U/2$ by the cyclic norm
estimate and the root approximations for
$\theta,h$, using $mJ>q$. Both norms in
\eqref{lf:two} therefore have principal ratio.

Up to a homogeneous fourth root of unity the
inverse of the ratio of the standard factors,
first over second, is
\begin{align*}
 &\frac{\chi(\alpha-c)}{\eta_2(\beta-g(h))}
  \lambda_c\big(\Nr_{K/F}(Q(h)/P(h))\Nr_{H/F}(1+B_c)\big)\\
 &\hspace{14mm}\cdot
 \psi_F\big(\Tr_{B_2/F}(\beta-g(h))-\Tr_{H/F}(\alpha-c)\big).
\end{align*}
This is \eqref{pair:central} and induction, with
the trace multiplier included in the two arguments
on $B_2$. The fourth root is constant for all
interior tests since their leading data are unchanged.
The first norm under $\lambda_c$ contributes
$\psi_{\rm tr}(g(h)G_0(h)/P(h))$ by $2e>a_2$.
The second contributes
$\psi_F\Tr_{H/F}(c B_c)$. To check the latter,
on the last cyclic step an increment of $H$-grade
$I>U/2$ satisfies $I>a_1$ and
$(I+(p-1)k)/p>s$ by $(p-2)R>pk$.
Thus the norm increment exceeds both $s$ and
$a_1/2$ in $K_1$ units. On the first step only
the trace contributes there, since the total norm
term has grade $>s$ and $2I_1+(p-1)k>ps$ for
$I_1>a_1/2$. On the last step
$2I+(p-1)k>pa_1$ and $I>a_1$ likewise leave
only its trace.
Finally
\[
       \chi'(\theta-h)=
        \chi(\alpha-c)\psi_F\Tr_{H/F}(\alpha B_c),\qquad
              \eta'(\nu-h)=\eta_2(\beta-g(h)).
\]
Substitution leaves the additive phase
\[
   \psi_{\rm tr}(g(h)G_0(h)/P(h))
   \psi_F\big(\Tr_{B_2/F}(\beta-g(h))
                    -\Tr_{H/F}\Nr_{E/H}(\theta-h)\big),
\]
which by Lemma~\ref{lf:outer} is precisely the
last factor of \eqref{lf:label} for $f=S-h$.
Thus the displayed inverse ratio is
$\rho(\alpha-c)$ up to that same fourth root,
using the precision of $\mathcal J$.

This is the standard response for the proposed
second entry relative to the first. The fourth
root is one: for the untwisted standard the
proposed entry and $X_2$ have the same center
and tame argument by \eqref{lf:two}, hence their
quotient is primary by Theorem~\ref{ret:primary}.
All calculations hold on the further tame grids.
Lemma~\ref{lp:interior} proves that this is
$\pi_{X_2}$.

By projection and the entire additive shell in
Lemma~\ref{lf:root}, the upper pair factor is
$\gamma_E(\Lambda,\psi_K\ell_P)$.
As in Proposition~\ref{lp:upper} the finite
quotients and measures agree, including the
prime value and conductor exponent. By
\eqref{lf:quadratic} its stationary argument
is $G_0(\theta)$. Evaluating \eqref{lf:label}
at $f=G_0$ gives \eqref{lf:result} times
\[
                    \psi_{\rm tr}\ell_P(gG_0'+dG_0)
\]
apart from the homogeneous factor. This additive
factor is one. Indeed $d(SG_0'+G_0)$ contributes
$m d$ times the top coefficient. In $S^pG_0'$
the direct term of degree $m-1$ has multiplier
$m-p$, divisible by $p$ as well. Both disappear
by the cyclic break bound. Reductions from higher
powers must use a proper nonconstant coefficient
of $P$ to reach degree $m-1$, since their degrees
are at most $m+p-2$. Such a coefficient gains
at least $(1-1/p)k$ by the subset bound through
$k$. Thus \eqref{lf:errors} makes all these
terms invisible. The Swan exponent is
$(m-1)N+U=m^2s-me$ on both sides, and tame
variation identifies the representatives. Apply
Theorem~\ref{ret:primary} and return from the
preparation as in Theorem~\ref{lf:common}.
\end{proof}

\begin{theorem}[Pairs with a common character test]\label{lf:complete}
Suppose the characteristic is zero, $p\ge11$,
and the lower comparisons through $m/p$ and the
strict comparisons through $m$, with naturality,
are available on the bases of
Corollary~\ref{lp:reduction}. At degree $m\ge p^2$
two entries admitting a common line twist to the
coprime slope $s$ have the full pair comparison,
including all tame tests.
\end{theorem}
\begin{proof}
Apply Corollary~\ref{lp:reduction}. Its first two
cases are Corollary~\ref{lf:near} and
Theorem~\ref{lf:inner}. In the last case for
$m\ge p^3$ the remaining range is
Theorem~\ref{lf:matched}. For $m=p^2$ use
Proposition~\ref{lf:eqsquare} for equal marks
and Propositions~\ref{lf:low}, \ref{lf:noshift}
and \ref{lf:highpair} for unequal marks.
Undo the common twist.
\end{proof}

\section{Comparison at different orders}\label{br:sec}

Throughout this section we assume the full assertion through
$m/p$, and the strict comparisons and their consequences in
\S\ref{rk:sec} through $m$, over the necessary bases. Write
$\widehat X$ for the corresponding split representation.
For equal degrees we compare the pair in the order $X,Y^\vee$.
All calculations of primary parts use finite order
normalizations.

\subsection{The information from a third representation}
We first record a rule which is useful also for earlier
departures from a scalar sequence. Write $P_{ij}$ for the
argument of inverse tame variation of $X_i\otimes X_j^\vee$
when the two wild classes differ. Use a normalized additive
character. Let $d_i=\dim X_i$ divide a common power $M$ of $p$.

\begin{lemma}[A difference of restrictions]\label{br:difference}
Suppose the restrictions to $G_F^{s+}$ divided by the
dimensions agree, for $s>0$. Put
\[
     b_{ij}=\operatorname{in}\big(P_{ij}^{M^2/(d_i d_j)}\big)
\]
when the normalized restrictions to $G_F^s$ differ, and
put $b_{ij}=0$ otherwise. The nonzero terms belong to a
single homogeneous component of $\operatorname{gr} F$, and
$b_{ij}+b_{jk}=b_{ik}$.
\end{lemma}
\begin{proof}
By \eqref{res:incl} we may pass to a common totally wild
finite preparation using the trace character and scaling
$s$. The graded inclusion is injective. In the resulting
finite group put $H=\Gamma^s$, $K=\Gamma^{s+}$ and
$Z_{ij}=X_i\otimes X_j^\vee$. Separate $U_{ij}=Z_{ij}^K$
from its complementary summand. After repetition
$M^2/(d_i d_j)$ times the complements have identical
restriction to $K$ without invariants. Thus their
representatives have common initial $B$ by
Lemma~\ref{res:positive}, using a group just beyond $s$
and taking $B=1$ for a zero complement.

Use additive notation on $(H/K)^\vee$. Fix one member
$X_0$ and let $A$ be the subgroup preserving $X_0|_H$ by
twisting. Choose a weight $\xi_i$ in $U_{i0}$, which is
nonzero by the common restriction. It identifies the
normalized restriction of $X_i$ to $H$ with that of $X_0$
twisted by $\xi_i$. Indeed a weight gives a nonzero
intertwiner, and all conjugates have the same weight since
$[\Gamma,H]\subset K$. Clifford theory gives the assertion
on the full restrictions. Thus the weights in $U_{ij}$ are
exactly $\xi_i-\xi_j+A$. They have a common multiplicity
after repetition, by the inner product on $H$. This
multiplicity $t_0$ is a power of $p$ since the dimension
of the repeated invariant space is a power of $p$, by
transitivity and equal multiplicities on $K$.

For a nonzero weight $\eta$ take the field fixed by $H$.
The character $\eta$ there has last group $H$ at the
transported index, by the subgroup rule. Its coefficient
on the last unit group has initial $c(\eta)$, using the
trace character. The map $c$ is additive and injective
into a single homogeneous component by reciprocity and
additive duality on that unit quotient. Put $c(0)=0$.
On every irreducible summand of weight $\eta$ the subgroup
$H$ acts by this scalar. Thus \eqref{res:scalar} applies
with this same field for all the summands. We obtain
\[
 b_{ij}= B\left(\prod_{\eta\in A}
           (c(\xi_i)-c(\xi_j)+c(\eta))\right)^{t_0}
\]
in the graded extension, including the zero case. The
polynomial $\prod_{\eta\in A}(Z+c(\eta))$ is additive.
Indeed adjoining a generator replaces $L(Z)$ by
$L(Z)^p-L(c(\eta_0))^{p-1}L(Z)$. Raising to $t_0$ preserves
additivity, proving the assertion.
\end{proof}

\begin{corollary}[Reduction using a third entry]\label{br:third}
Let $X,Y$ have different wild classes of degree $m$. If
a smaller test $T$ satisfies
\[
                 d(X,Y)\ge\max(d(X,T),d(Y,T)),
\]
then the pair Swan conductors and arguments of inverse
tame variation for $X,Y$ and their split partners agree.
It suffices to compare the primary central values.
\end{corollary}
\begin{proof}
By Lemma~\ref{ram:metric} the maximum is attained, and
$s(X,Y)$ is also the maximum of $s(X,T),s(Y,T)$.
Indeed in each comparison with one fixed member the
order increases strictly with the last disagreement.
Use $M=m$ in Lemma~\ref{br:difference} at this maximum.
We obtain the nonzero difference of the oriented initials
against $T$, raised individually to $m/d_T$, taking a
closer side as zero at this grade. The two inputs agree
on the split side by the strict comparisons. By
Corollary~\ref{pair:tree} the same difference determines
the separation there, including when both orders coincide.
This gives the valuation and the initial, hence the full
class modulo principal units. Apply Theorem~\ref{ret:primary}
and vary the scale and the unramified character.
\end{proof}

\subsection{The two applications of interpolation}

\begin{definition}[References for the cyclic step]
Let $T$ be a primitive test of $X$ with $D=d_T>1$,
$m=qD$, and suppose the common restriction is scalar.
Choose its preceding test $W$ of degree $e$ and use
\eqref{rk:chain}. Choose a cyclic induction after a
tame preparation of degree prime to $p$. For existence apply
the Sylow and eigenblock argument of Lemma~\ref{ns:step}
to $X$ alone at its last projective break. This gives a
character nontrivial on wild inertia and $p$ blocks
permuted transitively by it. For this section denote the
break of the step by $k$, its field by $K$, and put
\[
 \begin{gathered}
 R_0=(p-1)k,\qquad Q=D/e,\quad B=B_T,\quad
 c=a_T(T\epsilon),\quad r=a_W(W\epsilon),\\
 \ell=B-\max(0,Qr-c),\quad A=p\ell-(p-1)c,\quad
 v_0=pg-(p-1)c,\qquad g=a_T(X).
 \end{gathered}
\]
Use the operators of \S\ref{ram:cyclic}, allowing a common
line translation over $K$, and write $X=IC$, $V=RT$.
Then $a_V(C)=v_0$, $B_V=A$, and $0<c<g<\ell\le B$
by Proposition~\ref{path:step}. Write $Z$ for the
primitive test of $V$ given there, with the same translation. When $e=1$ divide first by
$W$ on the original field. Then $r=k$ and the second
rank $e/p$ in \eqref{path:ranks} is impossible. Thus
$c<Dk$, $\ell=B-Dk+c<B$ and $B=D\,s(T,W)$ is prime
to $p$. With $N=D/p$, the order of $Z$ against the
restricted line in the units of $Z$ is $B-NR_0$.
Indeed the disagreement is $px-R_0$, where $x=B/D$,
and for $N>1$ the cut is $N(px-R_0)$ by
Lemma~\ref{rk:cut}. For $N=1$ it is the line break
$px-R_0$ itself. These assertions compare the entries
after the same translation on $K$.
\end{definition}

\begin{proposition}[The exterior comparison]\label{br:exterior}
Let $Y$ have degree $m$, and put $l=a_T(Y)$. We have the
full comparison in each of the following cases.
\begin{enumerate}
\item $q>p$ and $l\ne g$.
\item $q=p$, $\ell<B$, and $L=a_{Y_0}(Y)\ne\ell$,
where $Y_0=IZ$ has degree $D$.
\end{enumerate}
In the second case $l=\max(L,\ell)>g$. In particular this
case includes $l>\ell$ when $\ell<B$.
\end{proposition}
\begin{proof}
It suffices by Corollary~\ref{br:third} with $T$ to make
the primary comparison, returning by
Proposition~\ref{ret:base}. The assertion about $l$ follows
from $A_{Y_0}=A_T$ and $a_T(Y_0)=\ell$ in the second case.
Indeed $Y_0$ continues the scalar of $T$ at $x$ and has
the same primitive comparison with $W$, by
Proposition~\ref{path:step} and \eqref{rk:rec}.

Use Proposition~\ref{intp:reverse}. We verify the
hypotheses on the intervals and the ranks. At each
reference use a prescribed presentation ending at its
last proper increase of degree, absorbing changes without
increase in the last coefficient as in \S\ref{proj:sec}.
Take the probes of \eqref{intp:probe} with their full
variations. For fixed opposing representations and their
restrictions use Proposition~\ref{split:list} with the same
prefix up to the first differing symbol. Orders against
a reference are known on the split side by strict or lower
comparisons. The gaps between the two intervals allow
the same opposing presentations throughout each insertion.
For a departure at an earlier symbol the other member
uses exactly the prescribed continuation there. Thus
\eqref{intp:strict} applies at the last common coefficient.
Orders below a cut imply degree divisibility by the
reference degree. Indeed comparison with a primitive
preceding test gives the same normalized Swan against it
as for the reference, with full denominator, by
Lemma~\ref{ram:metric}. At a line there is no divisibility
condition.

In (i) use the first calculation after
Proposition~\ref{intp:reverse}, with $u_0=g$ and orders
on either side taken in $(c,\ell)$. The order of any
restricted opponent at $V$ is $pl-(p-1)c$ for $l>c$,
at most $c$ otherwise, by \eqref{ram:sum}. The probes
of order $w$ near $v_0$ at $V$ induce in degree $pD$
at $u=(w+(p-1)c)/p$. The two available congruences are
$w\equiv2c,3c\bmod p$ since $A\equiv c\bmod p$.
Thus $p(A_T+u)$ is prime to $p$. Purity follows also
directly by taking $u$ so near $g$ that the normalized
Swan against $T$ exceeds both $k$ and the last projective
break of $T$. This is possible by scalarity at $s$ and
$k<s$. The tensor with $V^\vee$ has the sole corresponding
break by scalarity, and induction gives a single break
with full denominator. This checks the induced probes
even if $W$ is a line or the primitive test of $V$ skips
one degree in the sequence. In particular if $D=p$ and
$W$ is a line, use the last proper slot at $V$ after
translation by its line test $Z$ and restore that twist
before induction. The ranks are $D$ on $K$ and $pD$
on $F$, with $pD\le m/p$ precisely in the range $q>p$
under consideration.

In (ii) put
\[
     N=D/p,\qquad d=B-Qr,\qquad b=d+Qr/p,\qquad a=d+c/p .
\]
Here $d>0$ because $r\le J_W(k)<J_W(x)=B/Q$.
We have $d<a<b$, $\ell=d+c$ and $A=pa$.
The pair of $Z$ with $RW$ has scalar disagreement at
$x'=px-R_0$. By the two endpoint calculations in
Proposition~\ref{path:step},
\[
 J_Z(x')=b,\qquad A_Z=N^2x'-b,\qquad
               A_T=pA_Z+DN R_0+(p-1)d .
\]
Also $B_Z\ge b$. Indeed any smaller test continuing strictly
beyond $x'$ with smaller disagreement would have the same
normalized Swan against $RW$ as $Z$ does there, impossible
by the denominator $Ne$. This includes $N=e>1$ and
for $N=1$ there is nothing to prove. The nonidentity
conjugates of $\mu Z$ all have order $d$ at $\mu Z$ by
Mackey decomposition of the adjoint of $Y_0$, using their
equality by the cyclic ultrametric. Since $C$ continues
$V$ past its disagreement with $Z$, its order at $Z$ is
$A/p=a$.

Apply the second calculation after
Proposition~\ref{intp:reverse} at $Y_0,Z$, with $u_0=\ell$,
$d_0=d$, $a_0=a$. Take the lower intervals in $(d,b)$.
Every degree-$N$ probe there continues the scalar of $Z$
at $x'$ since its order is $<b$ and $Z$ is scalar there.
After restoring $\mu$ and inducing, it has the same
disagreement with $W$ as $Y_0$ has at $x$. The full
denominator $De$ forces purity. Its order at $Y_0$ is
$pw-(p-1)d$ for lower order $w$, since $w>d$.
For $N>1$ the two last slots give a unit among
$A_Z+N^2R_0+w$ as required. In particular if $e=1$ they
give the orders $2b,3b$ modulo $p$, since the preceding
comparison is with a line and $B_Z=b$.
For $N=1$ translate by the inducing line, so that
$Z=1$, $b=d+k$ and $0<c<pk$. For $d<w<d+k$ a varying
line of order $w$ changes its conjugate quotient by
a character of order at most $\max(0,w-k)<d$, by the
unit and prime estimates after Proposition~\ref{intp:reverse}.
The conjugate quotients of the restored line therefore
retain order $d$. Use the full interval of probes,
including two odd integral orders differing by two
on the refined grid. At least one satisfies
$p\nmid R_0+w$ and supplies the distinguished row in
the valuation adjustment. Both the uniformizer and
unit terms of the degree character in the exterior
line calculation of Proposition~\ref{intp:propagation}
are needed here.

More explicitly, in (ii) for an upper column $U_1$
of any degree $d_1$ with $L_1=a_{Y_0}(U_1)$, including
$U_1=Y$, the mean of the orders over $Z$ is
\[
 \frac{N}{d_1}S_K(RU_1,Z)-A_Z
     =\frac{A_T+L_1}{p}-N^2R_0-A_Z
     =a+\frac{L_1-\ell}{p}.
\]
If one order exceeds $d$, conjugacy and the distance $d$
give this mean on every constituent. Otherwise they are
all at most $d$. Consequently the lower intervals are
separated for both orderings. In the first ordering the
signed adjustment has $\sum n_w=p$. In the second, with
$D_w=A_Z+N^2R_0+w$ and $p\nmid D_*$ for the chosen row,
it has
\[
                 \sum n_wD_w=D_*(A_T+\ell)
\]
with source exponent $D_*$. Indeed the actual exponents
are $pD_w$ and $p(A_T+\ell)$. One takes the extra
unramified translate of order $p^{j+1}$ if $p^j$
kills the original chosen row, as in the proof of
Proposition~\ref{intp:reverse}.

In both (i) and (ii) the restriction of $Y$ is tested
only against entries of degree at most $m/p$, using the
strict rows on $K$ when the restriction is totally wild.
For a sum use the product and for a transitive orbit use
its whole factor over the unramified field, as in the
proof of Proposition~\ref{intp:reverse}. The columns over
$F$ have degree $D$ and all auxiliary inductions to $F$
are available against $Y$. When the final insertion on
$F$ is at or beyond $B$, the first ordering of the
intervals gives exact signed degree zero. In the other
ordering the division by $p$ in (ii) concerns only the
valuation congruence. This proves the proposition.
\end{proof}

\subsection{The remaining possibilities}

\begin{lemma}[Alternatives for the two references]
It suffices to compare entries at a common reference,
entries separated at an integral order, and the exterior
case $l\ge B$ with $\ell=B$.
\end{lemma}
\begin{proof}
If $l=g$, then $d(Y,T)=s$ and $T$ is scalar at $s$.
The observation after Lemma~\ref{ram:metric} gives the
single break $s$ for $Y\otimes T^\vee$. Its Swan conductor
equals that for $X,T$ and hence is prime to $p$. Thus
both representations have the same scalar primitive
disagreement with the same reference.

Suppose $l\ne g$, so we may take $q=p$. If $l<B$, then
$Y$ has the scalar of $T$ at $x$ and above. A primitive
test $T'$ of $Y$ continues that scalar, since using $T$
already gives normalized Swan $<x$. Hence $d_{T'}$ is
divisible by $D$ by comparison with $W$ at $x$, and so
equals $D$. It has the same primitive comparison with $W$,
giving $A_{T'}=A_T$ and $B_{T'}=B$. In the nonscalar case
for $Y,T'$ use Theorem~\ref{ns:equal}. Otherwise put
\[
         g'=a_{T'}(Y),\qquad h=S_F(T,T')-A_T .
\]
Then $g,g',h<B$, with $h$ integral and $g,g'$ of
denominator $p$ in integral units. If $h<\max(g,g')$,
take the reference of the smaller of $g,g'$ (either
in case of equality). The other representation still has
its prescribed primitive order there, by the ultrametric,
and that comparison is scalar since the two references
agree at the larger disagreement. Thus we have a single
reference and possibly different orders. If
$h>\max(g,g')$ then $l=h$ and the two references are
separated at this integral order. Finally if $l\ge B$
we may suppose $\ell=B$ by Proposition~\ref{br:exterior}.
We treat these alternatives in turn.
\end{proof}

\subsection{A change of the smaller order}\label{br:raise}
Suppose now $q=p$. In what follows assume the comparison
whenever two degree-$m$ representations admit scalar primitive
comparison at the same order with the same smaller reference,
including all mutual Swan conductors. We shall specify at the
end which fields and preceding sequences are needed in this
assumption.

\begin{lemma}[Interpolation with an inverse parameter]
For
$\mathbb k=\mathbb F_{p^n}$ one may work on
$\mathbb k^\times$ with functions of bounded degree in the
two residue vectors $w,w^{-1}$. If such a function is
constant except possibly at one specified argument, it
is constant for large $n$.
\end{lemma}
\begin{proof}
Express each coordinate by the trace pairing as a combination of
$w^{p^i}$ or $w^{-p^i}$, $0\le i<n$. After subtraction
of the constant a polynomial of degree $d$ involves at most
$\sum_{i=0}^d(2n)^i$ characters of the multiplicative group
over $\mathbb k$. A nonzero multiple of a point indicator
has all $p^n-1$ coefficients nonzero by the geometric sum.
Apply this argument to each digit. It permits inversion of
an initial which is a fixed nonzero multiple of a fixed
power of $w$.
\end{proof}

Let $g<u<\ell$ with $pu$ integral prime to $p$ on the
chosen grid. Write $f,G,P$ for the respective monics of
$\widehat T,\widehat V,\widehat C$, with $P$ an edit
over $G$ of order $v_0$. Put
\begin{equation}\label{br:motion}
        v=pu-(p-1)c,\qquad P_z=P+[z]H,\qquad
                         \nu(H(\widehat V))=-A_V-v .
\end{equation}
Here $\nu$ is the valuation in degree-$D$ units, and an
evaluation at a split entry means evaluation at its chosen coefficient.

\begin{lemma}[Raising the order]
One may realize \eqref{br:motion} by entries $C_z$
with $C_0=C$ such that for $z\ne0$ the inductions
$IC_z$ have scalar primitive disagreement at $u$ over $T$.
\end{lemma}
\begin{proof}
The low basis of $G$ provides a single such
term in the required coset. Take the entries $C_z$ given
by the inverse in degree $D$ with these monics. Use
\eqref{intp:quadratic} at $v$ and the choice of actual
characters after Lemma~\ref{intp:digits}, retaining $C$
at zero. Indeed $v_0<v$, so the required range near
$v/2$ is strictly above $v_0/2$ and the prescription there
is the existing strict one at zero, including the quadratic
term when it is visible. The field has the same low initial
basis at every parameter, since $v<A$. At $z\ne0$,
$X_z=IC_z$ has scalar primitive disagreement at $u$ over
$T$. This follows by scalarity beyond the original
disagreement, the subgroup rule, and
\[
           S_F(X_z,T)=A_V+v+D^2R_0=p(A_T+u)
\]
with right hand side prime to $p$.
\end{proof}

\begin{lemma}[Recovery of the varying monics]\label{br:read}
The monics $F_z$ of the actual partners of $X_z$ can be
taken with bounded-degree digits in $z$ to any fixed
precision, including the original monic at zero. At order
$u$ their initial relation is $f^p+b_z$, with
$b_z=\xi z^p$ in one fixed low homogeneous line,
$\xi\ne0$. The same recovery holds starting with $P=G$
or with the restriction of a degree-$D$ entry having the
same twist distance $c$ and earlier sequence, using that
entry as reference. At zero in these two cases use the
product of the $p$ twists.
\end{lemma}
\begin{proof}
Use the variation of \S\ref{intp:spec}, this time with
a degree-$D$ test just \emph{beyond} $u$. Choose
\[
 \begin{gathered}
 u/2<\beta_0<\beta<\min(\ell/2,v/2),\quad
          p\beta-(p-1)c<v/2<p(u-\beta),\\
 3(u-\beta)>u,\qquad 2(u-\beta)+B>2u,\qquad
                              u-\beta>\max(g,c)/2 .
 \end{gathered}
\]
All upper bounds are strict at $\beta=u/2$.
Take $j>u$ sufficiently near $u$, with $j<\ell$,
$p(j-u)<\beta-\beta_0$ and denominator greater than $p$
relative to the parameter grid, using a further tame grid.
Its restriction has order $j'=pj-(p-1)c<A$ at $V$.
It stays totally wild by degree divisibility, has adjoint
$A_V$ by the single edit, and the upper test has adjoint
$A_T$. Thus its twist distance is $c$ by the adjoint
restriction formula. A variation of order $t<\beta$
gives mutual order at most
$\max(t,pt-(p-1)c)<v/2$ after restriction, by
\eqref{ram:sum}. The two varied restrictions are
consequently on the same field below the separating
half. In the quotient of responses at $z$ and zero,
the two lower character evaluations use $P_z/P$
at that fixed restricted coefficient. This argument
is principal with bounded-degree digits since $j'>v$.
The character of the trace scale cancels in the double
quotient. The same test with tame characters gives a
principal ratio on the original field.

For the opposite variations over $F$, the identity
\eqref{intp:oddformula} holds with the test on the
exterior. To verify the change in the proof, write its
monic as $f+E$. On the source $E$ dominates and on the
test the leading evaluation is $(-E)^p$. Thus an edit
of order $t$ gains $j-t$, and every preceding reduction
has its additional gain, with final difference at least
$B-j$. At zero use the actual source order $g$ for
the norm on the powers of $f$, or the orders $0,c$
on the product of twists. The gain still equals at least
$j-t$, and the source prescription is strict there by
$u-\beta>\max(g,c)/2$. The determinant identity at the
first zero, the cancellation of its derivative and the
even quadratic contribution are unchanged. Equivalently,
apply the proof to each twist and multiply before
reading the quotient. All comparisons used in this
calculation have smaller opponent.

We now know the opposite responses on the whole residue
space from the lower comparison. The square can be
undone on the primary group. Recover $F_z/F_0$ at
the fixed test through gain $\beta$ by
Lemma~\ref{intp:digits}. The leading evaluation of the
denominator has weight $-p(A_T+j)$. The terms in
$1,f,\ldots,f^{p-1}$ of the difference are read in
distinct cosets because of the detecting denominator.
Passing to the formal weights at $u$ loses at most
$p(j-u)$. Thus all digits before gain $\beta_0$ are
known with bounded degree. Keep the higher digits fixed
to give the original product at zero. At nonzero points
the resulting edit has order $\le u-\beta_0<u/2$ and
preserves the entry by the last-column correction of
\S\ref{intp:spec}.

Finally compare the tame variations at $T$ for $z\ne0$
with those at $z=1$. In the lower resultant at $G$ the
relative initial is $z^D$. Induction raises it to $p$
by the norm on residues. In the upper resultant at $f$
the relative initial is $(b_z/b_1)^D$. The orientation
is the same in both, and all scale factors cancel.
Injectivity of Frobenius proves the assertion, including
zero by the smaller original orders.
\end{proof}

\begin{lemma}[The character on the varying algebra]\label{br:character}
In Lemma~\ref{br:read} use the algebra modulo $F_z$ with
the formal weights at $u$. On arguments of fixed weight
with invertible low initial of bounded-degree digits,
the primary values of the actual field character divided
by their values at zero have bounded-degree digits if the
arguments do. At a product take the product character.
We allow a fixed power of $w$ in the initial on the
punctured residue space of \S\ref{br:raise}, using the
two vectors there.
\end{lemma}
\begin{proof}
By an invertible low initial we mean an initial represented
by a nonzero member of the graded low field, with no power
of the terminal variable. This qualification permits the
graded relation $f^p=0$ at zero. Multiplication preserves
the filtration since all actual orders are at most $u$,
and the initial algebra has the fixed low field at all
parameters. Formal lower bounds persist on every component
at zero.

Take first a fixed exterior test of degree $D$ with order
$j$ strictly between $u$ and $\ell$. Its monic $f+E$
has such a low initial. The strict comparison against
$X_z$ holds also at zero, componentwise on a product.
In its ratio to zero, the test character sees a principal
ratio of the $F_z$ evaluations, and the explicit additive
terms have bounded-degree digits. By induction the
arithmetic side uses the lower block against the fixed
restricted test of order $pj-(p-1)c>v$. All arguments
have fixed low initial, with bounded-degree digits by
\eqref{br:motion}. The character on the block has the
chosen extensions, including on its prime. All constants
from changing the additive character are fixed or are
determinants evaluated by these same characters on fixed
elements. This proves the asserted bound for $f+E$.

On arguments of initial one apply the generation in
\S\ref{ns:read} with $h=u$, $q=p$, taking the probes
in $(u,\ell)$. In detail, for the smallest positive grade
$\delta$ of the original grid choose $4p\varepsilon<\delta$
and an exterior scalar at $u+\varepsilon$ on a further
tame grid of degree $a$ prime to $p$. In
\eqref{intp:correct} use $a^{-1}L f^i$ for a homogeneous
term $L f^i$ of positive grade $s$ on the old grid.
Norm to the old grid gives $1+L f^i$ modulo grades $>s$.
Indeed the linear tail starts at $s+(p-i)\varepsilon$
and the terms of degree two start at
$2(s-i\varepsilon)>s$. This uses no inversion of $f$.
The normed evaluations are the actual values just compared
by tame lifting. At zero one uses the fixed product on
arguments of initial one. Take basis lifts at every grade
on the old grid and divide successively. It suffices to
work to fixed depth, since on deep units the divided
prescription is common with bounded conductor. By
Lemma~\ref{intp:digits} this gives bounded degree for
the character itself on principal arguments, retaining
its value at zero.

Finally an arbitrary low weight on the old grid can be
made up by signed copies of exterior monics. On a sufficiently
fine grid two consecutive orders give a difference of one
grade, with a low monomial in each required coset. Here the
probes need only the single-edit prescription, including
its value at an attained half. No congruence for a
detecting variation is required. If the grid has been
enlarged, use the compared ratios there for the lifted
argument and cancel its extension degree prime to $p$.
Divide by the product with the specified weight and
remove the remaining residue by a Teichm\"uller unit,
whose primary value is trivial. This leaves a principal
argument, with inversion of the initial allowed as in
\S\ref{br:raise}. This proves the assertion.
\end{proof}

\begin{proposition}[Unequal scalar comparisons]\label{br:unequal}
Under the common-order assumption, two scalar primitive
comparisons with the same $T$ at different orders give
the full comparison of the two sources. Moreover, for
a fixed opponent $Y$ of order $u<l<B$, the comparison
of $X,Y$ follows if the comparisons of $X_z,Y$ in
\eqref{br:motion} hold for $z\ne0$ on the preparations.
This includes $l=\ell$ when $\ell<B$.
\end{proposition}
\begin{proof}
In the first assertion orient the two comparisons with
$g<l$. If $l>\ell$ use Proposition~\ref{br:exterior}.
The equality $l=\ell$ is impossible by the denominator,
so take $u=l<\ell$. Write $L$ for the monic of
$\widehat Y$. The initial at $u$ is $f^p+b_Y$ with
$b_Y\ne0$. By Lemma~\ref{br:read} there is exactly one
$z_*\ne0$ with $b_{z_*}=b_Y$. For $w=z-z_*\ne0$ the
difference has low initial a fixed multiple of $w^p$.
This includes $z=0$. Thus on the split side of
\eqref{pair:central} both opposed arguments have fixed
weights and these initials. The character of $Y$ is fixed
and Lemma~\ref{br:character} applies on $X_z$.

On the arithmetic side use induction against $RY$ with
the trace character. At the disagreement with $T$ at
order $u$ the scalar action of $Y$ is also that on each
constituent of its restriction, after the common translation.
The group there is unchanged by restriction since $k<s$.
The scalar of $C_z$ there coincides with this one precisely
at $z_*$, by Lemma~\ref{br:difference} and
Corollary~\ref{pair:tree} applied to the strict tests at
$T$. In fact equality of the labels is equivalent to
agreement on this group in both directions. On a fixed
constituent of degree $r'=D$ or $pD$ with chosen coefficient
$\alpha$, the evaluation $P_z(\alpha)$ has initial a fixed
nonzero multiple of $w$. It is affine in $[z]$ and loses
the initial exactly at the coincidence by the lower
conductor comparison. The opposite evaluation has initial
a fixed multiple of $w^{r'/D}$, by taking the two resultants
and using injectivity of the $D$-th power on residues.
This holds on the orbit field as well. Remove the
Teichm\"uller factors. The actual characters chosen in
\eqref{br:motion} and the fixed characters now give
bounded-degree primary digits. The scale and induction
factors are handled as in Lemma~\ref{br:character}.

For the second assertion use a presentation of $Y$ at
its first different symbol. Its order is strictly above
$u$. The upper evaluations then have fixed low initials
at the source, and fixed initials on $Y$. On restriction
all orders are $pl-(p-1)c>v$. When this reaches the
preceding cut $A$, use separation at the preceding symbol.
The changes of $P_z$ have smaller order and do not affect
that symbol. In detail a later low edit is of positive
relative gain in the earlier weights, and the reverse
evaluation at the edited coefficient has that same initial
by the norm formula. Thus the preceding calculation needs
only $z$, without an excluded value.

In either case divide the arithmetic central value by the
split one and denote the quotient by $D(z)$. It is primary
by Corollary~\ref{br:third} on the separated parameters.
We have proved that $D(z)/D(0)$ has bounded-degree digits
on the stated domain. It equals $D(0)^{-1}$ off zero by
the common-order assumption in the first case and the
hypothesis in the second. In the first case use the
punctured residue argument at $w=-z_*$, in the second
Lemma~\ref{intp:digits} at zero. Hence $D(0)=1$ after
sufficiently large unramified enlargements of degree prime
to $p$, with the ramification grids fixed first. Return
by Proposition~\ref{ret:base}.
\end{proof}

\section{Separation of the two references}\label{ib:sec}
Continue with $q=p$ and the hypothesis of \S\ref{br:raise}.
Suppose
\[
             h=a_T(T')>\max(g,g'),\qquad h<\ell .
\]
This time $h$ is integral. We use an equal variation of
three degree-$D$ monics over the cyclic field. Two of the
inductions enter a quotient of comparisons. The third
will locate the restriction of the varying opponent.

\subsection{Changing the reference}

\begin{lemma}[The two restrictions]
The restriction $V'=RT'$ is totally wild,
has order $d=ph-(p-1)c$ at $V$ and has the same
preceding cut and adjoint conductor as $V$.
\end{lemma}
\begin{proof}
The order of each constituent of $V'=RT'$ at $V$ is
$d=ph-(p-1)c<A$ by \eqref{ram:sum}. Consequently $V'$
is totally wild by divisibility of degrees. It continues
the scalar of $V$ at the preceding disagreement, hence
has the same primitive comparison with $Z$ and
$A_{V'}=A_V$. Subtracting adjoint identities gives
$a_{T'}(T'\epsilon)=c$. In particular both references
have the same preceding cut on either field. Use
$f,f'$ for the calibrated monics on $F$ and $G,G'$ for
those on $K$.
\end{proof}

\begin{lemma}[Transport of the prescription]
Changing between the two references preserves the
filtration at $h\le u<B$ and transports the divided
character prescription at the separating half.
\end{lemma}
\begin{proof}
We detail two conventions concerning the divided character
rule in these coordinates. Let the two reference coefficients
be $\Gamma,\Gamma'$ on the same low basis, differing at
order $h$, and take repetitions at a bound $h\le u<B$.
Replacing $f$ by $f'=f+(f'-f)$ and conversely preserves
the filtration at $u$. Indeed each substitution respects
the power weights, and a low carry gains at least $B-u$.
Let $I$ be near $u/2$ with
\[
                3I>u,\qquad 2I+B>2u,\qquad I+B-u>B/2.
\]
Use the divided prescription of $\Gamma'$ relative to
$\Gamma$ in this range, by the correction preceding
Lemma~\ref{intp:odd}. Then using \eqref{intp:value}
relative to $\Gamma'$ for the final coefficient $C$
gives the prescription relative to $\Gamma$ as well.

Indeed if $x$ of grade $I$ commutes with $C$, approximate
it by the $\Gamma'$-linear endomorphism $y$ with the
same values on the starting vectors. The error has grade
$\ge I+B-u$ by Lemma~\ref{intp:frame}. On this linear
endomorphism the repeated rule for $\Gamma'$ is its
one-copy character on the determinant over the field
of $\Gamma'$. The prescription over $\Gamma$ with
correction against $\Gamma'-\Gamma$ has exactly this
determinant rule. To check multiplicativity the quadratic
commutator has zero trace against the repeated difference,
since the sum of its diagonal blocks is zero over the
commutative field of $\Gamma'$. Cubic terms disappear by
$3I>u$. Elementary shears have value one, so elimination
at the unit diagonal pivots gives the assertion also with
the prescribed offsets. On $(1+x)(1+y)^{-1}$ use the strict
rule since its grade exceeds $B/2$. Mixed products have
grade at least $2I+B-u>u$. Adding the two corrections
therefore gives the one against $C-\Gamma$, and the
change of frame is isometric in Lemma~\ref{intp:frame}.
The same calculation applies with $G,G'$, orders $d,v$
and cut $A$. In each use the prescription on the changed
reference is imposed first.

For a product of actual entries continuing a reference
at orders bounded by $a_*<a$, use the cyclic companion
of the product monic at $a$ for strict values of rational
multipliers of increment grade $>a/2$. Indeed the product
monic respects these weights by monic division, so its
companion has difference of order at most $a$ from the
repeated coefficient. Every low action is an exact shift
by the carry bound. The remainder of an increment of
the indicated grade has at least that grade on every
actual factor. The short exact sequence calculation
following Lemma~\ref{intp:frame} gives the product of
the strict values, even with common factors. On a
transitive orbit use restriction of scalars, with norm
in the character and trace in the additive term.
\end{proof}

\subsection{A common change of three monics}
After adjoining the roots of unity of order
$e_0=p^n-1$ take an $e_0$-th root of a prime, with $n$
arbitrarily large prime to $p$. The required unramified
degree divides $n$. Work in original units and set
\[
        u=h+1/(pe_0),\qquad v=d+1/e_0 .
\]

\begin{lemma}[A common variation]
The three monics $P,G,G'$ admit the same variation
for which the inductions at nonzero parameters have scalar
primitive disagreement at $u$ over both $T$ and $T'$.
\end{lemma}
\begin{proof}
Apply \eqref{br:motion} to the three monics
\[
              P_z=P+[z]H,\qquad G_z=G+[z]H,\qquad
                         D_z=G'+[z]H
\]
using one low term of weight $-A_V-v$.
Write $X_z,X_z^0,Z_z$ for the respective inductions,
with $X_0=X$ and with products of twists of $T,T'$
at zero in the last two cases. At nonzero parameters
all three have scalar primitive disagreement at $u$
over $T$ and $T'$. For the last two this uses scalarity
beyond the disagreement of $T,T'$ and
$S_F(I C_z,T)=p(A_T+u)$ as in \eqref{br:motion}.
\end{proof}

\begin{lemma}[A uniform margin]\label{ib:term}
There is an $\eta>0$ independent of all sufficiently large
$e_0$ such that for each of the three product monics
$F_z$ on $F$ one has
\begin{equation}\label{ib:first}
    F_z-F_0=[\xi z^p]H_0
                \pmod{\text{relative weights greater than }\eta}
\end{equation}
at $u$, with the same $\xi\ne0$ and the same low monomial
$H_0$ of weight $-p(A_T+u)$. Relative weights are measured
from this weight.
\end{lemma}
\begin{proof}
In Lemma~\ref{br:read} use exterior tests at $j>u$
with $\sigma=p(j-u)$ in a fixed small positive interval,
taking the distinct weight cosets there. Require
\[
  3\eta<\sigma,\qquad \sigma+2\eta<\min(c,u/2),\qquad
                 j<\ell,\quad \eta<1/3 .
\]
Keep the interval also within the margins for recovery
there. The increment of the lower monic ratio at the test
has grade $\sigma$, and it is additive in $z$ modulo
grades $\ge\sigma+2\eta$. Products of increments have
grade $2\sigma$ and the Teichm\"uller addition error gains
at least the absolute ramification index. Decrease $\eta$
if necessary. For test character changes of order
$<\sigma+2\eta<c$ the restricted changes have no larger
order. Opposite variation and character separation as
in Lemma~\ref{br:read} give the same lower bound and
additivity for the increment of the upper evaluated ratio
$F_z/F_0$. Indeed the ratio corresponding to an additive
relation has trivial response for all those changes,
and the square is invertible on primary values. Reading
the difference polynomial loses at most $\sigma$ in the
weights at $u$. Thus $F_z-F_0$ is additive through
relative gain $\eta$. It is also equivariant under tame
inertia to this precision, by the same comparisons with
the transported tests. Arbitrary extensions of the
lower character do not enter these response quotients.

Take the low basis over the field before this tame change.
Normalize the inertia generator to multiply the new prime
by $\zeta^D$ with $\zeta$ a primitive $e_0$-th root of
unity. An upper low term of weight with fractional part
$b/e_0$ then has character $\zeta^b$, since the valuations
use degree-$D$ units. On the lower field the ramification
index over $F$ is $p$, so the action on the variable $z$
in $[z]H$ is multiplication by $\zeta^{-1/p}$, the exponent
taken modulo $e_0$. For the coefficient of $f^i$ in
$F_z-F_0$ the relevant weights have the form
\[
 -(p-i)(A_T+h)+b/e_0,\qquad
 0\le b+(p-i)/p\le e_0\eta,\quad 0\le i<p .
\]
The first nonzero digit is an additive function of $z^p$,
so its character is $\zeta^{-p^j}$ for some $j$ by the
linearized polynomial expression over the residue field.
The residues of $p^j$ modulo $e_0$ are
$1,p,\ldots,p^{n-1}$. Only $b=-1$, $i=0$ is possible.
That digit is the one already determined by the tame
resultant in Lemma~\ref{br:read}. It is the same in all
three cases since $G'-G$ has order $d<v$ and $P-G$ has
order $v_0<d$, so evaluation against $G$ gives the same
leading term. Subtract its lift, which remains additive
to this precision, and apply the character calculation
to the next possible digit. None is left. Substitution
of $f'$ for $f$ preserves the conclusion.
\end{proof}

\begin{lemma}[Varying the second entry]
The deformation of the second entry can be chosen
with special value $Y$ and with bounded-degree primary
digits for the normalized comparison.
\end{lemma}
\begin{proof}
Take the actual monic $L$ of $\widehat Y$ over $f'$ and
put $L_z=L+[\xi z^p]H_0$. At $z\ne0$ this has a primitive
binomial initial at $u$ over either reference. Take its
inverse $Y_z$ in the strict matching, keeping $Y$ at zero.
The comparison with $T'$ gives the scalar primitive
disagreement by scalarity and the denominator, and the
same holds at $T$. Use the divided prescription over $f'$
through a fixed neighborhood below $u/2$ whose lower end
is greater than $g'/2$.

We explain the extension of the character in this
construction. The formal positive filtration at $u$ is
multiplicative and has the same additive slot quotients
at every $z$, including the graded relation $(f')^p=0$
at zero. At zero it is contained in the actual positive
filtration and its deep formula is the prescribed one
by the true smaller order. On each quotient take the
same lifted basis and extend by taking roots successively
as after Lemma~\ref{intp:digits}, with the fixed action
at zero. Fix also the value on residue lifts and on
one low element of valuation one in the low lattice,
with the values at zero. These choices are compatible
because the latter element and its inverse have invertible
low initials and its nonzero valuation makes the powers
independent of the units. At nonzero parameters extend
to the remaining field group by divisibility. The
character on arguments with invertible fixed low initial
now has bounded-degree digits in its primary part,
relative to the original value.
\end{proof}

\begin{lemma}[The two primary comparisons]\label{ib:gap}
For the two pairs $X_z,Y_z$ and $X_z^0,Y_z$ the primary
parts of the split central values divided by their
respective values at zero have bounded-degree digits.
The constituents of $\mathcal Y_z=RY_z$ have orders at
the entry of $D_z$ bounded by $a_*<d$ with a fixed gap
for all sufficiently large $e_0$.
\end{lemma}
\begin{proof}
The first two monic differences have relative gain
$1/e_0$ at $u$, with fixed low initial from $(f'-f)^p$.
Indeed the terms in \eqref{ib:first} cancel. The binomial
cross terms gain the absolute ramification and the
original source orders $g,c,g'$ are strictly below $h$.
At nonzero parameters the difference gives an edit
of order $u-1/e_0$ in these weights. Since both
prescriptions hold through this separating half with
surplus, \eqref{ns:divide} gives the divided comparison
on the given monics. Explicitly take $t=u$ in
\S\ref{ns:edit}, with $\lambda=1/e_0$ and $s_1=u-\lambda$.
The two individual prescriptions may be taken through
$\theta_0<s_1/2$; on the separating group they already
give \eqref{ns:relative} by the projection to the first
field, so the correction there is zero. Here and below
the two prescriptions can be used in the same frame by
the calculation at the beginning of this section.
At zero use separation at $h$, componentwise on the
product of twists. In the formal quotient, evaluating
the opposite monic is evaluation of the difference.
Thus both arguments have fixed invertible low initials
including at zero. Apply Lemma~\ref{br:character} and
the just constructed character of $L_z$. The traces are
computed by the coefficients of the monics. The same
reasoning gives bounded degree for the comparison of
$Y_z$ with a \emph{fixed} exterior representation of
scalar primitive order just above $u$, using its fixed
character on the principal ratio.

For the third pair $Z_z,Y_z$ the relative gain is
bounded below by a fixed positive number. Indeed both
constant monics start on $f'$ and the leading change
cancels. Hence for $z\ne0$ and some fixed $\eta_1>0$,
\begin{equation}\label{ib:estimate}
         S_F(Z_z,Y_z)\le p^2(A_T+u)-p\eta_1 .
\end{equation}
On the split side use \eqref{ns:sw} for gain up to the
half. For greater gain the two monics can be identified
by an edit of order below half, leaving a scalar of
relative order below half by the divided prescription.
More precisely, in the first case a gain $\eta'$ gives
$p^2(A_T+u)-p\eta'$ by \eqref{ns:sw}, including at
$\eta'=u/2$. In the second case the common adjoint is
$p^2 A_T+p(p-1)u$ and Theorem~\ref{proj:main} adds at
most $pu/2$ to that adjoint, with zero addition for
identical classes. We may take $\eta_1$ smaller than both
the fixed lower bound on the gain and $h/2$.
The assumed common-order comparison gives
\eqref{ib:estimate} on the arithmetic side. This invokes
it only over tame extensions of $F$, for $Z_z,Y_z$
at the same order $u$ against $T'$.

Induction now bounds the mean order at $D_z$ by
$v-\eta_1$. The nonidentity conjugate orders of the
restored entry of $D_z$ are $v-c$. Indeed if their
common value is $r'$ then
\[
 pA_V+pD^2R_0+(p-1)r'=A_{Z_z}
                 =p^2A_T+p(p-1)u .
\]
Substitution gives $r'=p(u-c)$. If one order exceeds
$r'$ they are all equal by conjugacy. At zero they
are at most $\max(c,pg'-(p-1)c)$ by \eqref{ram:sum}
with $T'$. Each bound is strictly below $d$ with fixed
surplus for large $e_0$, proving the lemma.
\end{proof}

\subsection{Determining part of the product of the restrictions}
Let $Q_z$ be the product of the monics for $\mathcal Y_z$
over $D_z$, including the whole unramified orbit when
necessary. We will need its coefficients in the powers
of $D_z$ through a precision just above $d/2$. We do
not know its individual field characters.

\begin{lemma}[Recovery from the interior]\label{ib:recover}
For some $a_*<a<d$ arbitrarily near $d$ and $b>d/2$
with fixed surplus, the digits of $Q_z$ of relative
weight $<b$ at $a$ have bounded degree in $z$. Here
the weight for the leading term $D_z^p$ is $-p(A_V+a)$.
\end{lemma}
\begin{proof}
Choose $a'\in(a_*,d)$ first. Then take $a<d$ near $d$,
$e_0$ large, $j>v$ near $v$ and $b,\beta_1$ near $d/2$
with
\[
 \begin{gathered}
 d/2<b,\qquad b+p(j-a)<\beta_1,\qquad
 I=j-\beta_1>a'/2,\quad a'<a,\\
                    3I>j,\qquad 2I+A>2j,\qquad j<A .
 \end{gathered}
\]
These are possible by $a'<d<A$, taking the two positive
surpluses at the half small in that gap and then the
distances to $d$ still smaller. Require $p\nmid A_V+j$
in integral units and a detecting denominator greater
than $p$ over the parameter grid. These conditions allow
a further tame refinement of degree prime to $p$.

Take a fixed degree-$D$ test $E$ at $j$ over $G'$
with all variations of order $<\beta_1$. Use $E$ also
for its monic. It has the same order over $D_z$ since
$j>v$. Each induction is scalar primitive at
$(j+(p-1)c)/p>u$ over $T'$ and $T$ by the denominator
calculation of \S\ref{br:raise}. Its comparison with
$Y_z$ therefore follows for every $z$ from
Proposition~\ref{br:unequal}, also for the variations.
The primary ratios to zero on these fixed exterior tests
have bounded-degree digits by the proof of
Lemma~\ref{ib:gap}. Applying induction gives the same
assertion for the comparisons over $K$ against
$\mathcal Y_z$. Here the unramified-orbit convention
is essential. Changing the trace scale in an opposite
quotient cancels the determinant of the varying opponent.

For the opposite variations we justify reading the
polynomial on the product. At a fixed $z$ write $Q=Q_z$
and $E=D_z+H_1$. In the companion of $Q$ take weights
at $a'$, with last variable $Y=D_z$. At the test use
weights at $j$. Impose the divided prescriptions on
$D_z$ and the test over $G'$, and pass to $D_z$ on the
test by the change of reference above. For the edited
test $E+\tau J$ of Lemma~\ref{intp:odd} the source
ratio is multiplication by $1+\tau J/(Y+H_1)$.
It has increment grade at least $I>a'/2$ since
$H_1$ dominates. Thus we may use the companion of $Q$.
On the test take the ratio of the multiplication matrices
of $Q$ in the changed and original monic quotients, each
reduced in its own relation. Substitute $Y=-H_1-\tau J$
in the numerator also at a zero last parameter of
\eqref{ssep:slots}.

In both matrices, for cuts $B_i$ ending at $A$ and
$B_{h_1+1}=j$ after the last cut $B_{h_1}=A$, the
coefficient of $\tau^n\boldsymbol\alpha^{\boldsymbol r}$
in the increment has gain at least
\[
            nI+\sum_{i=1}^{h_1}r_i(B_i-B_{i+1}) .
\]
Indeed each insertion replaces a term of order $j$
by one of order at most $\beta_1$. The low denominator
on the source is invertible with its shift, and on the
column $Y^p$ dominates in $Q$. Source carries gain at
least $A-a'>A-j$. Apply Lemma~\ref{ssep:projection}.
At each first zero the two determinant ratios agree by
elimination after the last zero in \eqref{ssep:slots}.
This also cancels their logarithmic derivatives. At
ones use \eqref{ssep:log} with just the column moving.
For the two matrix ratios $J_{\rm col},L_{\rm src}$
it gives
\[
 \tr(C_E\dot J_{\rm col})
    -\tr(C_Q\dot L_{\rm src})
                  =(\deg Q)\tr\dot C_E ,
\]
where $C_E,C_Q$ denote multiplication by the original
variable. This cancels the explicit phase. Quadratic
terms are even and higher terms are invisible by the
chosen margins. The evaluation of a nonunit shift in
the varied field is the one in the proof of
Lemma~\ref{intp:odd}, with $j$ for its separating order.
Thus the two opposite responses read the square of the
test character on $Q$ at the test coefficient, up to
orientation.

The ratio to the evaluation at zero is principal by
exterior domination. Decode it by Lemma~\ref{intp:digits},
using oddness of $p$. Subtract the evaluation of $D_z^p$,
known since the test coefficient is fixed. The initial
of $D_z$ there is fixed since $j>v$. The $p$ powers
are read in distinct cosets by the detecting denominator,
and the $D$ low coefficients in each by the split low
basis. Reading at $a$ loses at most $p(j-a)$ in gain
from the leading evaluation, giving the assertion.
The smaller $a'$ used to evaluate the strict action
does not change any of these polynomial coefficients.
\end{proof}

\subsection{A signed product of exterior tests}
Write $Q^\circ$ for the truncation of $Q=Q_z$ in
Lemma~\ref{ib:recover}, keeping $D_z^p$. Write $C_0$ for
its companion. No character of this algebra will be used.

\begin{lemma}[A signed product]
After adjoining pairs of exterior probes, one can choose
multiplicities with bounded-degree digits giving a product
of signed degree zero equal to one at $C_0$ to any fixed
precision at $a$.
\end{lemma}
\begin{proof}
Begin with $R_1=P_z,R_2=G_z$, of multiplicities $1,-1$.
Their orders over $D_z$ are $d$, since the common changes
cancel. Impose their prescriptions through a neighborhood
below $d/2$ over $G$ at $v$. The original orders $v_0,0$
are strictly below $d$, so their characters at zero may
be retained. Use the prescription of $D_z$ over $G'$,
and then over $G$, as at the beginning of this section.
Thus the divided prescriptions are available also relative
to $D_z$ at $d$.

Adjoin fixed probes of degree $D$ at order $r_*>v$ over
$G'$, in pairs of opposite multiplicity. They have the
same order over $D_z$. Take $r_*<\min(A,2b)$ with
$p\nmid A_V+r_*$ in the prepared units. The preceding
choices can be made with
\begin{equation}\label{ib:gaps}
  8p(r_*-a)<\min(d-v_0,A-r_*),\qquad
                         8p(v-a)<r_*-v .
\end{equation}
Indeed first reserve the strict surpluses at the half
using $a_*$, then the small distance of $r_*$ above $d$,
and finally take $a,v,j$ sufficiently close to $d$.
Use the divided prescriptions through the indicated
neighborhood on the fixed probes also. We claim that
the integer multiplicities $n_i$ can be chosen with
bounded-degree exponent digits so that
\begin{equation}\label{ib:product}
     U=\prod_i R_i^{n_i},\qquad \sum_i n_i=0,\qquad
                      U(C_0)=1
\end{equation}
to arbitrarily high fixed precision in the weights at $a$.

In fact $P_z/G_z$ has increment grade at least $d-v_0$
on this algebra. To remove a term $L D_z^j$, $0\le j<p$,
of grade $s\ge d-v_0$, write $D_z=G'+[z]H$.
In the weights of $G'$ at $v$ the loss is at most
$p(v-a)$. Use \eqref{intp:correct} with $G'$ as variable,
the $p$ powers through $p-1$, and $H_*$ of low order
$r_*$ in place of the exterior scalar. For clarity, to
produce $L' (G')^i$ take $H_l=\lambda_l H_*$ with
$p$ distinct nonzero residue lifts and use
\[
        \prod_l\left(1+
           \frac{d_l H_l H_*^i L'}{H_l-G'}\right),
         \qquad \sum_l d_l\lambda_l^{-j}={\bf1}_{i=j}
                                     \quad(0\le j<p).
\]
The $d_l$ are integral in the field, by the unit
Vandermonde determinant. Reduce the numerators to low
terms modulo $G'$. This introduces a carry gaining
at least $A-r_*$ beyond the individual lower bounds.
In the linear part the tail gains at least $r_*-v$
over the desired term. Terms of degree at least two
have grade $\ge2(s-p(r_*-a))$. The quotient by
$Q^\circ$ respects both weight bounds since the lower
terms at $a$ only gain relative to $D_z^p$ at $v$.
Returning to $D_z$ at $a$ does not decrease a lower
bound at $v$. Thus \eqref{ib:gaps} gives a fixed positive
gain after removing the term. Use fixed residue basis
lifts in the numerators and the varying digits as
integer exponents. Each ratio consists of two actual
probes with the same initial, independent of $z$.
Successive removal by Lemma~\ref{intp:digits} gives
\eqref{ib:product}. All calculations here use fixed
grids before enlarging the residue field.
\end{proof}

\begin{lemma}[Replacement in a signed comparison]\label{ib:replace}
In the signed primary comparison of the $R_i$ against
$\mathcal Y_z$, replace evaluations of $Q$ on the
probe characters by evaluations of $Q^\circ$ and omit
the evaluation of $U$ on the product character of
$\mathcal Y_z$. The resulting value is unchanged.
\end{lemma}
\begin{proof}
Interpolate $Q_t=Q^\circ+t(Q-Q^\circ)$ in the low
expressions with final variable $Y=D_z$. Use the
parameters $\boldsymbol\alpha$ of \eqref{ssep:slots}
through $D_z$, so the last relation before $Q_t$ reads
$D_z=\alpha_{h_1}Y$ in the reduced variables. Write
$R_i=D_z+H_i$. On the source let $M_\alpha(t)$ be
multiplication by $\prod_i(Y+H_i)^{n_i}$ in the algebra
with relation $Q_t=0$, and put
\[
 S_\alpha(t)=M_\alpha(t)M_\alpha(0)^{-1}.
\]
On probe $i$ let $J_{i,\alpha}(t)$ be multiplication
by $Q_t(-H_i)/Q^\circ(-H_i)$ in its deformed algebra.
At a corner with first zero $j$ we have
\[
    \det_{M_j'} S_\alpha(t)=
             \prod_i \det_{M_j'}J_{i,\alpha}(t)^{n_i}.
\]
Indeed over the free algebra through the variables before
the last zero, eliminate the subsequent relations starting
with the next variable. This gives the two orientations of
the same resultant ratio, as in Lemma~\ref{ssep:resultant}.
Take determinants to $M_j'$.

Each insertion of $t$ gains at least $b$ in the weights
at $a$, since only the terminal relation changes. Each
exterior factor has an invertible low initial with its
shift, and the sum of the signed shifts is zero by the
pairing. On probe $i$, replacing $a$ by $r_i>a$ only
improves the gain relative to $Y^p$. With $r=\max r_i$
the coefficient of positive degree $n$ in $t$ therefore
has grade at least $nb$, and the remainder after successive
projections at a preceding cut $B_j$ has grade at least
$nb+B_j-r$, by \eqref{ssep:degrees}. In particular
$b+A-r>A/2$. At ones the actual value of $U$ is a strict
increment of grade $\ge b$ by \eqref{ib:product}. Its
value can be computed on the companion by the short
exact sequence calculation. In replacing $U$ by the
matrix ratio one can take the precision of
\eqref{ib:product} beyond all character and trace bounds.
Indeed the omitted factor differs from one by a matrix
of arbitrarily high grade on the same finite basis.

Use the linear version of \eqref{ssep:projectionvalue}
since $2b>r$. This bound also kills the product of
the change of the source companion with the increment
of $S$, since its positive part gains $b$ relative to
order $a$. The determinant factors at the corners
cancel, and their derivatives cancel the projected
traces. At ones it remains to check
\[
 \tr(C_0\dot S_{\bf1}(0))=
       \sum_i n_i\tr
                        (C_{R_i}\dot J_{i,{\bf1}}(0)).
\]
Keep the actual inverse $M_{\bf1}(0)^{-1}$ in this
calculation. Cyclicity and commutation with $C_0$
give the logarithmic derivative of each factor with
its signed multiplicity. By \eqref{ssep:log} the difference
is $(\sum_i n_i\deg R_i)\tr\dot C_0=0$.
Thus the characters on the changes of evaluations
cancel the product character on $U$. This proves the
lemma also with repeated or nonsplit factors.
\end{proof}

\begin{proposition}[Comparison in the interior]\label{ib:inside}
Under the common-order hypothesis the full comparison
holds when $\max(g,g')<h<\ell$.
\end{proposition}
\begin{proof}
Use the ratio of the two comparisons for $X_z,Y_z$
and $X_z^0,Y_z$, divided by its value at zero. We check
bounded degree of its primary exponent digits. On the
split side this is Lemma~\ref{ib:gap}. On the arithmetic
side induce from the comparison over $K$ of the two
entries at $P_z,G_z$ against $\mathcal Y_z$. All these
comparisons on $K$ are strict or of smaller degree,
using the product and orbit convention. Adjoin the
probes of \eqref{ib:product}, using the very same
multiplicities in numerator and denominator, with the
correction imposed only in the numerator.

By Lemma~\ref{ib:replace} the numerator uses just
$Q^\circ$ on the probe characters. The explicit term
from the trace of the varying opponent vanishes by
$\sum n_i=0$. The remaining additive terms have
bounded-degree digits. Truncated and actual evaluations
have the same low initials by exterior domination.
For the first two probes use the character choices in
\eqref{br:motion} on these arguments. For an added probe
its truncated evaluation divided by its original
evaluation at zero is principal, and in the denominator
each added pair acts on the fixed restriction by a
fixed principal ratio. The unit exponents are uniformly
bounded, so taking the varying integer powers is allowed
by Lemma~\ref{intp:digits}. The scale change contributes
no determinant of the varying opponent and only values
on fixed ground elements for the varying probes.
This proves the degree assertion for the enlarged list.
Each added probe induces at a strictly exterior primitive
order over $T'$. Its comparison with $Y_z$ is known by
Proposition~\ref{br:unequal}, and its primary ratio to
zero has bounded degree by Lemma~\ref{ib:gap}. Remove
these probes.

For every nonzero $z$ the two comparisons hold by the
common-order hypothesis. At zero the second one holds
on each twist of $T$, and the first discrepancy is
primary by Corollary~\ref{br:third}. Thus the normalized
quotient of discrepancies is constant off zero, and
Lemma~\ref{intp:digits} proves constancy at zero. The
value there is one. Returning by Proposition~\ref{ret:base}
gives the required comparison.
\end{proof}

\subsection{The two endpoints}
We need an actual cyclic step which changes the cut. Here
is the numerical observation with arbitrary preceding degree.

\begin{lemma}[The least self twist]\label{ib:new}
Let $P,V$ of degree $D$ have the same scalar primitive
disagreement with $Z$ of degree $n<D$ at $y$, and have
scalar disagreement with one another at $s'<y$ with
prime-to-$p$ Swan conductor. Write $\rho=D/n$ and
$\Delta=D^2(y-s')$. For $d_0>0$ at most both the least
self twist break of $V$ and $Dn(y-v_Z)$, suppose
$0<\Delta<(\rho-1)d_0$. Use $v_Z=0$ for a line.
The least break of a wild self twist of $P$ is
$\Delta/(\rho-1)$.
\end{lemma}
\begin{proof}
Put $w=\max(v_P,v_V)$ and $b=Dn(y-w)$. The last projective
break of $P\otimes V^\vee$ is $w$ since a tensor of
invertible operators is scalar only if both are scalar.
Its first self twist break is $D^2(s'-w)=\rho b-\Delta$
by Proposition~\ref{rf:algebra}. For the two tensors with
$Z^\vee$, the indices opposite $w$ have $J$-value $b$
for the respective tensor and so are at most $b$. Thus
the matrices at $w$ commute with the action at $b+$
on each tensor by \eqref{rf:dual}. Cancelling the common
conjugation scalar on $Z$ gives this commutation on
$P\otimes V^\vee$. Its first break is at most $b$ since
some matrix at $w$ is nonscalar. Hence
$b\le\Delta/(\rho-1)<d_0$ and $w>v_Z$.

If $v_V=w$, a nonscalar matrix on $V$ at $w$ gives a
self twist on $V\otimes Z^\vee$ of break $b$ by the
first and last break calculation of
Proposition~\ref{rf:algebra}. The corresponding matrix
acts in $V$ alone, contradicting the choice of $d_0$.
Thus $v_P=w>v_V$. On both tensors with first member
$P$, a last nonscalar matrix acts in $P$ alone and
supplies a self twist there. Conversely each self twist
of $P$ gives one of each tensor. Therefore both first
breaks equal the least one of $P$. This gives
$b=\rho b-\Delta$ and proves the assertion.
\end{proof}

\begin{lemma}[Moving the cut]
For the admissible probes sufficiently close to the cut
$A$ from below one can choose a new step with
$u<\ell_1<B$. If $\ell<B$, one may take $\ell_1>\ell$.
\end{lemma}
\begin{proof}
Use a degree-$D$ probe $P$ at $v<A$ sufficiently close
to $A$ over $V$, with $p\nmid A_V+v$, and put
$u=(v+(p-1)c)/p$. The scalar disagreement with $V$
is at $s'=(A_V+v)/D^2$ since $s'$ exceeds $v_V$.
Thus $P$ continues $V$ at $y=(A_V+A)/D^2$ and has the
same comparison with $Z$. The induction $IP$ is scalar
primitive over $T$ at $u$. By Lemma~\ref{ib:new} the
least self twist break of $P$ is
\begin{equation}\label{ib:mark}
          k_1=(A-v)/(\rho-1),\qquad
          \rho=D/d_Z=
          \begin{cases}
           p&(\ell<B),\\
           pQ&(\ell=B).
          \end{cases}
\end{equation}
The bounds defining $d_0$ are fixed before taking the
interval. Take $k_1$ below $k$ and below the first
positive adjoint breaks of $T,W$ when nonlinear.

A character of this break giving a self twist of $P$
extends uniquely at the same break to wild inertia of
$F$. Indeed the cyclic kernel maps onto the quotient by
$G_F^k$ since $G_F^k$ still maps onto the cyclic group.
Its intersection with $G_F^k$ is killed by the character,
and the subgroup rule preserves all indices through $k$.
Induction gives a self twist of $IP$. The extensions of
the order dividing $p$ self twists of $P$ of break at
most $k_1$ form a nonzero stable vector space. Indeed
they are fixed by wild inertia, and conjugation by $W_K$
preserves the original group of self twists and its unique
extensions. Also $P_FW_K=W_F$. Each nonzero vector has
break $k_1$ by minimality. On a Sylow preparation of degree
prime to $p$ take a nonzero fixed vector. Its intertwining
line is stable under the prepared Weil group, giving the
actual character of order $p$ and the cyclic step by the
eigenblock argument of Lemma~\ref{ns:step}.

The distances on $T,W$ for this step are both $k_1$
by irreducibility through this index or the character
calculation for a line. The new cut is therefore
\[
              \ell_1=B-(Q-1)k_1<B .
\]
When $\ell<B$ arrange $\ell_1>\ell$. When $\ell=B$
we still have $u<\ell_1$, since $A-v=p(B-u)$ and
$p(Q-1)<pQ-1$.

Suppose first that $h=\ell<B$ in the case of integral
separation. Move the order of $X$ to $u$ just below
$\ell$ by \eqref{br:motion}, keeping $Y$ fixed. At
nonzero parameters use the new step above. The
separation $h$ is now strictly inside $\ell_1$ and
larger than both source orders. Apply
Proposition~\ref{ib:inside}, then the second assertion
of Proposition~\ref{br:unequal}. This is why the
exterior argument in Proposition~\ref{br:exterior}
does not have to include equality at its endpoint.
\end{proof}

\begin{lemma}[The exterior endpoint]
The comparison holds for $l\ge B=\ell$.
\end{lemma}
\begin{proof}
Suppose next that $l\ge B=\ell$. Choose intervals
\[
                          g<I<J<B
\]
sufficiently near $B$ for \eqref{ib:mark} to apply on
$pI-(p-1)c$. Take degree-$D$ probes over $T$ on $J$ and
degree-$D$ probes over $V$ on this latter lower interval
in the two slots $2c,3c\bmod p$. They induce at orders
$u\in I$ in degree $m$. Each induction has the required
comparison with $Y$ by Proposition~\ref{br:exterior}(ii)
on its new step, since $l\ge B>\ell_1$. The comparisons
with the probes on $J$ are strict.

Apply Proposition~\ref{intp:reverse} with these auxiliary
inductions. On restriction the orders for $Y$ and the
probes on $J$ are $pl-(p-1)c\ge A$ and
$pj-(p-1)c<A$, respectively, all above the lower interval.
The target $C$ is strictly inside. The first insertion
in Proposition~\ref{intp:propagation} allows the whole
gap down to $v_0$. Its generation takes a threshold
inside the probe interval, then a generating grade
sufficiently near that threshold after fixing the
precision and the gap to all exterior orders.
All lower comparisons are strict or in the lower
table. In the original field the exponents at a probe
of order $j$ in $J$ are $p(A_T+j)$ for both $X$ and
each auxiliary induction. Hence the multiplicities
can be taken with sum one. Here the auxiliary inductions
have degree $m$. Their comparisons with $Y$ were proved
using the new step, on which the auxiliary inductions of
Proposition~\ref{br:exterior}(ii) have degree $D=m/p$.
Thus the application of Proposition~\ref{intp:reverse}
uses no further comparison at degree $m$. The reversed relation has
zero signed degree, and the second insertion allows the
earlier departure of $Y$, including $l=B$. This proves
the primary assertion, and Corollary~\ref{br:third}
and Proposition~\ref{ret:base} finish the comparison.
\end{proof}

\begin{theorem}[Reduction to a common order]\label{ib:reduce}
Assume the strict and lower comparisons of
\S\ref{br:sec}. For a scalar primitive comparison with
a nonlinear smaller test, the equal-degree comparison
against every opponent follows from the common-order
assertion of \S\ref{br:raise}. Only common-order assertions
over tame extensions with the same minimized slope in
original units are needed.
\end{theorem}
\begin{proof}
For identical classes use Proposition~\ref{diag:comparison}.
For different classes the alternatives after
Proposition~\ref{br:exterior} are exhausted by
Propositions~\ref{br:unequal} and~\ref{ib:inside} and the
two endpoints just proved. The common reference $T'$
when needed continues the scalar at the preceding
disagreement $x$ and has the same primitive comparison
with $W$. All changes contributing a common-order test
at rank $m$ have order $<B$ and retain that comparison
with $W$. Thus after division by the minimizing line of
\S\ref{rk:sec} they have the same slope $t$. It has
nontrivial $p$-power denominator, so a line twist cannot
lower it, also after tame scaling. This also holds if one interchanges the two original
entries to raise the smaller order. In that case both
orders were below $B$ and both entries continued the
same scalar at $x$. The induction parameter on a tame
extension is unchanged, since the minimizing slope and
the absolute ramification index scale together. In
particular every moving pair used for a common-order
assertion still has an entry with the specified parameter.

On a cyclic field a restriction of degree $m$ that stays
totally wild occurs only opposite an inducing block or
a test of degree at most $D=m/p$. In either other case
of Lemma~\ref{ram:blocks} the individual degrees are
$m/p$, with the full orbit factor on the unramified
field when necessary. Hence the auxiliary wild fields
have been used only for lower or strict comparisons.
\end{proof}

\needspace{11\baselineskip}
\part{Cyclic comparison at a smaller reference}
\section{Two cyclic inductions below half the preceding cut}
\label{ord:sec}

Continue to assume the full comparison through $m/p$ and
strict comparisons through $m$ with their inverse assignments
and naturality. Let $W,P$ be a scalar primitive pair, of
degrees $d>b$ with $d\mid m/p$, and use $x,y,z,B,J$
as in Lemma~\ref{pf:early}. Thus $B_W=dB$ and
\[
        v_W<y<x,\qquad F_W(y)=J,\qquad
        F_P(z)=B-J,\qquad z<K_W\le v_W.
\]
Suppose $2J<B$ and put $M=B-2J$. Take as working set
the totally wild entries of degrees dividing $m$ with
$a_W\le dJ$. We use slightly larger open bounds within
all strict inequalities. Every member of the set agrees
with the scalar of $W$ above $y$ by Lemma~\ref{ram:metric}.
For a cyclic character $\epsilon$ of order $p$ with
positive break $k<y$, put
\[
 a=(S_F(P,P\epsilon)-A_P)/b,\qquad
 c=(S_F(W,W\epsilon)-A_W)/d,\qquad
                       \Delta=\max(0,a-c).
\]
Call the cyclic step ordinary for this set if
\begin{equation}\label{ord:input}
                 0<c\le J,\qquad \Delta<M.
\end{equation}
We always specify the reference and bound when using
this convention.

\subsection{The order condition after a second restriction}

\begin{lemma}[The preceding cut after restriction]
On such a step $K/F$ the restricted $V=W|_{W_K}$ is
totally wild. The bound and preceding cut on $K$ are
\begin{equation}\label{ord:cut}
       G_K=pdJ-(p-1)dc,\qquad
       B_K=pd(B-\Delta)-(p-1)dc .
\end{equation}
\end{lemma}
\begin{proof}
$J_V(\Psi_{K/F}(y))=G_K$ by the adjoint
calculation. A smaller continuation agreeing with $V$
above that index would induce to a totally wild entry
of degree $d$ by the reduced denominator against $P$
at $x$. Its deficit with $W$ in \eqref{pf:inter} would
be at least $b(B-J)>ba$ since $a\le\Delta+c$.
This transfers the self twist $\epsilon$ to $W$,
contrary to $c>0$. The rank calculation in
Proposition~\ref{path:step} gives \eqref{ord:cut}
and a primitive test $Z$ for $V$ with scalar
disagreement strictly above the transported $y$.
Thus $2G_K+(p-1)dc<B_K$. The two strict margins
are precisely the ones in \eqref{cyc:range}.

Take a second cyclic extension over $K$ of break $l$
below the transported $y$, with character $\chi'$. Put
\[
 c'=S_K(V,V\chi')-A_V,\qquad
                   D'=d(S_K(Z,Z\chi')-A_Z)/d_Z .
\]
If $0<c'\le G_K$ and
\begin{equation}\label{ord:second}
                    (D'-c')_+<B_K-2G_K ,
\end{equation}
then \eqref{ord:cut} applied over $K$ gives both margins
on this next step, with new order $pG_K-(p-1)c'$.
This use of the cut of $V$ includes a possible change
of degree of the preceding reference.
\end{proof}

\begin{lemma}[The induced degree and its order]\label{ord:sharp}
Suppose $0<k<z$, so $dc=k$. Write $U=\Ind_{W_K}^{W_F}Z$
and $r=d_U=p d_Z$. For an order-$p$ character $\chi$
over $F$ with break $0<f<z$ put
$a_\chi=(S_F(P,P\chi)-A_P)/b$. Then
\begin{equation}\label{ord:distance}
 \frac{S_K(Z,Z\chi|_{W_K})-A_Z}{r}
                    \le\max(f/d,a_\chi-\Delta).
\end{equation}
\end{lemma}
\begin{proof}
Write $L(f)=F_P(f)-f/d$. For $L(f)\le\Delta$
use $J_Z(\Psi_{K/F}(f))\le J_U(f)$ from the proof of
Corollary~\ref{pf:orbit} and \eqref{pf:earlyfun}. If
$a_\chi-f/d>\Delta$ apply Lemma~\ref{pf:early} to the
field of $\chi$. The opposite endpoint $x_\chi$
is strictly smaller than $x_K$ and greater than $y$.
As in the proof of \eqref{pf:earlyfun}, comparison of
the two heights at the image of $x_K$ gives
\[
                 (S_F(U,U\chi)-A_U)/r=a_\chi-\Delta .
\]
In this calculation use the actual twist distances in
the two adjoint restrictions. They agree for all
nonidentity powers by the ultrametric. Purity of the
restricted $U$ follows from the same full denominator
against the new block as in that proof.

The numerator on the left in \eqref{ord:distance} is
exactly $S_F(U,U\chi)-A_U$. Indeed $H_{W\otimes U^\vee}(z)=y$
by \eqref{pf:earlyfun}, the equality of normalized heights
at $x_K$ and \eqref{rf:prod}. Since $z<y$ the commutant
of that tensor at $z$ is commutative. Hence the restriction
of $U$ there is multiplicity free. The $p$ blocks on $K$
have disjoint restrictions there and $\chi$ is trivial
there. In Mackey's formula each nonidentity conjugate
therefore gives zero change. For indices up to the
transported $z$ there are no intertwiners and for larger
indices the twist is trivial.

It remains to consider
$a_\chi\le f/d+\Delta<F_P(f)$. Choose
$f/d+\Delta<A<F_P(f)$ arbitrarily close to its lower
endpoint, with $A=F_P(u)$ for a generic cyclic break
$u<f$, of character $\eta$. Use the dense set in the
proof of Proposition~\ref{pf:rec}. The character $\chi\eta$
has break $f$ and normalized distance $A$ on $P$ by the
ultrametric. The preceding calculation applies to it.
For $\eta$ itself use the bound
$F_U(u)=A-\Delta$ by \eqref{pf:earlyfun}.
The ultrametric for the two twists of $Z$ gives the same
bound for $\chi$, and taking the limit proves the result.
\end{proof}

\subsection{Comparison by the two inductions}
Write $\Phi_W$ for the composite of the assignment with
projection at $W$ and the lower inverse, and use the same
notation after change of field. In such a formula the field
of the projection is part of the notation. On a cyclic
extension of that field one uses the identification of
Theorem~\ref{cyc:main} in defining the second map.

\begin{proposition}[Comparison for ordinary steps]\label{ord:pair}
Suppose $p\ge11$. Let $X_i$ be two members of degree $m$
of the working set, induced from totally wild blocks
$C_i$ over ordinary cyclic extensions $K_i$ of breaks
$k_i<z$. Then the full comparison holds in each of the
following cases.
\begin{enumerate}
\item The breaks differ, or they are equal and the
characters are independent on the last nontrivial
ramification group.
\item The characters agree on wild inertia up to a
nonzero power.
\item The breaks are equal to $k$, and a product $\eta$
of nonzero powers has positive break $h<k$, with
\begin{equation}\label{ord:tied}
   a_\eta<M+\frac{(p-1)k+h}{pd}.
\end{equation}
\end{enumerate}
In particular $L(\max k_i)<M$ suffices in all cases.
\end{proposition}
\begin{proof}
The bounds $G_{K_i}$ on $C_i$ follow by \eqref{ram:mean}.
Use slightly larger bounds, increasing the first order
$dJ$ by the same sufficiently small amount on both
paths. By \eqref{ord:cut}, Corollary~\ref{cyc:higher}
identifies the inductions in the two sets. For coincident
fields this suffices. Indeed the images of the conjugates
of $C_2$ are the full orbit of the image, by injectivity
and the equality of the inductions. Use \eqref{ram:adj}
and compare $C_1$ with each of these conjugates in degree
$m/p$.

In the other cases put $K_{12}=K_1K_2$. If $K_{12}/F$
is totally ramified, write $l_i$ for the remaining
break over $K_i$. The two twist distances on the
restrictions of $W$ are exactly $l_i$, since the group
at $z$ acts irreducibly and is contained in both
kernels. In particular the last restriction is totally
wild, and $l_i<G_{K_i}$ since
$l_i<\Psi_{K_i/F}(z)$ and $dJ\ge z$.
In the first case take $k_1\le k_2$. The subgroup formula
gives $l_1=pk_2-(p-1)k_1\ge l_2=k_1$.
On the path through $K_1$, Lemma~\ref{ord:sharp} gives
\[
 \begin{aligned}
 D'&\le pd\max(k_2/d,a_2-\Delta_1)
                      <pd(M-\Delta_1)+pk_2,\\
 (D'-l_1)_+&<pd(M-\Delta_1)+(p-1)k_1
                                      =B_{K_1}-2G_{K_1}.
 \end{aligned}
\]
For the third case $l_1=l_2=h$. Over $K_1$ the character
$\eta$ is a nonzero power of the second character. Thus
\[
        D'\le pd\max(h/d,a_\eta-\Delta_1)
                        <pd(M-\Delta_1)+(p-1)k+h
\]
by \eqref{ord:tied}, with the same conclusion. In either
case \eqref{ord:second} gives the second cut and
$2G_{12}+(p-1)l_1<B_{12}$. Both $B_{12}$ and
$G_{12}=J_{W|_{W_{K_{12}}}}(\Psi_{K_{12}/F}(y))$
are intrinsic to the last vertex. Hence the other path
satisfies the required margins as well.

Now use Proposition~\ref{cyc:square}. The double coset
space for the two distinct fields has a single element.
The factor to compare is that of the two restrictions
of the blocks over $K_{12}$ with the trace character.
Their transfers are the restrictions of the two images
by Corollary~\ref{cyc:higher} in input degree $m/p$.
For the second case the remaining extensions are
unramified and we use actual tame compatibility instead.
The comparison in degree $m/p$ applies also to a sum
or an unramified orbit by Proposition~\ref{ram:order}.
In particular a transitive orbit uses the induction of
one member from its unramified field of definition. A
change in one identification by an automorphism over
the initial projection field just conjugates the inducing
block there. Induction gives the same representation.
Apply Mackey's formula again and \eqref{ram:target}.

Finally $\Delta_i\le L(k_i)$, and in the third case
$a_\eta\le F_P(h)<M+h/d$ under the last hypothesis.
This proves the assertion.
\end{proof}

For later use at $d=p$, suppose $P$ is the trivial line,
$x=t$, and express orders in units of $t$. Then $B=1$,
$A_W=p(p-1)$ and, writing $X=pJ$, one has
$z=1-X/p=p(1-y)$. In particular for $X>p/(p+1)$
the strict inequality
\[
                         2X<p-(p-1)k
\]
implies $k<z$. Here $a=k$, $c=k/p$, $L(k)=\beta k$.
Thus Proposition~\ref{ord:pair} applies when both
directions satisfy this inequality. This is the comparison
on the ordinary part of Lemma~\ref{ram:square}.

\subsection{An auxiliary restriction}
Assume $K/F$ ordinary and take a generic cyclic $A/F$
with break $f<z$, $L(f)<M$, $f\ne k$. When $k<z$,
the square with $A$ is already covered by the proof of
Proposition~\ref{ord:pair}. Suppose $k\ge z$.

\begin{lemma}[Auxiliary restriction]
In the remaining case $k\ge z$ one has $dc>f$.
Both paths in the square are available, and the
restriction identity \eqref{ord:aux} holds for entries
induced from $K$.
\end{lemma}
\begin{proof}
We claim $dc>f$. Otherwise take $f<u<z$. The two
restrictions of $W,W\epsilon$ are isomorphic at $u$
by Lemma~\ref{ram:metric}, since $J_W(u)=u$. The line
of intertwiners is stable under the full wild group and
gives a self twist of $W$ agreeing with $\epsilon$ at
$u$. It is nontrivial since $u<k$. Its normalized distance
on $P$ is at most $\max(a,F_P(u))<B-J$. Let $R$ be
the self intertwiner. The strict inequality on the
distance gives a nonzero intertwiner $M_0$ on $P^\vee$
of the opposite character at some index $u_0<z$.
Hence $R\otimes M_0$ lies in
$E_{W\otimes P^\vee}(u_0)$, which acts only in the
second factor by \eqref{rf:dual} since the reflected
index is $>y$. This would make $R$ scalar.

The two remaining distances, on the paths through
$K$ and $A$ respectively, are
\[
                        f,\qquad pdc-(p-1)f.
\]
Use \eqref{ram:sum} and the strict inequality just
proved. These distances are positive and bounded by the
respective working orders. With $K$ first we have
\[
                    D'\le pd\max(f/d,F_P(f)-\Delta).
\]
Indeed the proof of \eqref{pf:earlyfun} applies unchanged
to $U=\Ind_{W_K}^{W_F}Z$ here. Its requirements on the
first step are the primitive disagreement at
$x_K=x-\Delta/d>y$ and $\Delta<L(z)$, the latter following
from $\Delta<M$ and $J>z/d$. The fresh steps all have
break below $z$. Now use $J_Z(\Psi_{K/F}(f))\le J_U(f)$.
Consequently
\[
            (D'-f)_+<pd(M-\Delta)+(p-1)f.
\]
This proves \eqref{ord:second} since $dc>f$. With
$\Delta'=(D'-f)_+$, it gives also the stronger last
inequality
\[
       B_{KA}-2G_{KA}-(p-1)(pdc-(p-1)f)
            =p\{pd(M-\Delta)+(p-1)f-\Delta'\}>0 .
\]
Thus both paths work.

For $Y=\Ind_{W_K}^{W_F} C$ in the working set, this
square proves, with $M_A/M_0$ the cyclic extension
of the projection field at $W$ supplied by $A$,
\begin{equation}\label{ord:aux}
     \Phi_{W|_{W_A}}(Y|_{W_A})
                      =(\Phi_W Y)|_{W_{M_A}} .
\end{equation}
Here $M_0$ denotes the field, to distinguish it from
the numerical margin $M$. It suffices to take $A$ for
which $Y$ stays totally wild. Indeed, induce $C$ by
the top step and restrict $C$ to $KA$ by the comparison
in degree $m/p$. Induce the latter by the step out of
$A$ and apply Mackey on the projection fields with
Proposition~\ref{cyc:square}. Both inductions in
output degree $m$ use only the unequal comparisons
with the lower table. Conjugating the inducing block
on the composite has no effect on its induction up to
the action over $M_0$, and restriction of the ground
image is invariant under that action. Formula
\eqref{ord:aux} proves the comparison of $Y$ against
the induction of every block of degree $m/p$ in the
transported set at $W|_{W_A}$, by \eqref{ram:adj} and
Corollary~\ref{cyc:higher}. Conversely these comparisons
suffice for \eqref{ord:aux} by the same corollary.
\end{proof}

\begin{corollary}[The small ratio case]\label{ord:small}
In mixed characteristic suppose $J/B\le .116$, $B\le x$
and both entries have ordinary inducing steps. Then the
comparison holds for the pair.
\end{corollary}
\begin{proof}
Since $F_P(x)=B$, convexity gives $z\ge x(1-J/B)$.
For $k\le .625x$ we have $L(k)\le .625B<M$. Thus
Proposition~\ref{ord:pair} suffices unless one break,
say $k_1$, exceeds $.625x$. Write $K=K_1$.
As $E=v_F(p)\ge\beta k_1$, Lemma~\ref{ram:selection}
gives arbitrarily many auxiliary directions on one
preparation with
\[
      .478x<f<.482x,\qquad x-\beta f<E.
\]
For the second inequality use $\beta(.625+.478)>1$
at $p\ge11$. Exclude the two breaks and the exceptional
directions for restrictions of the two entries and
their inducing blocks. Formula \eqref{ord:aux} applies
to either entry. For the physical references over $A$
and $K$ the last projective breaks, divided by $p$, are
at most $\max(v_W-\beta f,v_W/p)$, hence smaller than
$E$. Theorem~\ref{bc:half} gives the equal comparisons
on these sets. The same holds on the composite by the
subgroup rule. Thus Corollary~\ref{cyc:higher} gives the
restrictions in input degree $m$ on the two remaining
steps, including on the blocks of an unramified orbit.

Write $M_K$ for the cyclic field corresponding to $K$.
For the second entry we have proved that
\[
        \Phi_{W|_{W_K}}(X_2|_{W_K}),\qquad
                             (\Phi_W X_2)|_{W_{M_K}}
\]
agree over $M_AM_K$. The identifications on the fixed
step can be held fixed for all these choices. Any remaining
conjugation in Proposition~\ref{cyc:square} fixes the
restriction from $M_0$ up to isomorphism. Distinct leading
lines at $f$ give distinct lines over $M_0$ by the norm
identity, since every nonzero product across two such
lines has twist distance $f$. They stay distinct over
$M_K$ since $dc_1>f$ on the first direction.
Use more than $(m/d)^2$ choices and Lemma~\ref{ram:hom}
to get equality over $M_K$. Formula \eqref{ram:adj}
with the inducing block of $X_1$ finishes the calculation.
The preparations can be taken of degree prime to $p$
for the auxiliary directions. For return use
Lemma~\ref{inv:return} and the common-class comparison.
\end{proof}

\section{Recovery from induced characters}\label{rev:sec}
We give the converse calculation to the one in
\S\ref{cyc:sec}. The parameter of a line before induction
can undergo a nonlinear change. Multiplicativity is required
only on the characters obtained after induction.

Let $L/I$ be totally ramified cyclic of degree $p$ and
break $R>0$. Take the trace of an additive character of $I$
and denote the resulting conductor exponent on $L$ by
$1-A$. Thus $A+R\equiv0\bmod p$. Let $M$ have the same
residue cardinality, with additive character of the same
conductor exponent. Put
\[
       R<N<\min(v_L(p),v_M(p)),\qquad
       a(v)=R+(v-R)/p\quad(v\ge R),
\]
allowing an infinite valuation for zero. Use corresponding
tame extensions on both sides, with all orders multiplied
by their ramification index and the additive characters
taken by trace. The correspondence of the tame extensions
is given on residues and the initial classes of primes,
as in \S\ref{isom:sec}. In particular norm pullback is
used on characters. For a character $x$ on $I^\times$
write $\beta_x=x\circ\Nr_{L/I}$, and put
\[
                G=\{\beta_x:\Sw x<a(N)\}.
\]
We may always increase the bounds slightly when there is
a strict surplus.

\begin{definition}[Hypotheses for recovery]
Suppose $p\ge11$. Consider injections
$g:G\to\widehat{M^\times}$ fixing the identity, preserving
Tate factors of quotients, commuting with tame translations
and carrying characters of $p$-power order to characters
of $p$-power order. Require compatibility with the indicated
tame extensions and their isomorphisms. Suppose for every
$\xi$ on $M^\times$ of order
$n=R+C<N$, $C>0$, $p\nmid C$, there is a character
$\eta$ on $L^\times$ of order $n$ with
\begin{equation}\label{rev:mate}
       \gamma_M(\xi/g(y))=\gamma_L(\eta/y)\qquad (y\in G).
\end{equation}
Require that such pairs can be taken to persist, by norm
pullback, with all the tests after tame extension.
It suffices to assume the following additional data on
arbitrarily fine grids over each base.
\begin{enumerate}
\item Either evaluation of $g(y)$ on each member of
a full shell of valuation prime to $p$ is multiplicative
in $y$,
\item or $N<2R$ and \eqref{rev:mate} is also available for
every $\xi$ of an auxiliary order
\begin{equation}\label{rev:short}
       2N-R<t<\min(2N,3R,v_L(p),v_M(p)),\qquad p\nmid A+t .
\end{equation}
\end{enumerate}
Allow prime-to-$p$ refinements and arbitrarily small strict losses at $N$.
\end{definition}

\begin{proposition}[Recovery of shifts]\label{rev:shift}
Under either of the preceding hypotheses there is a comparison of shifts
$U:L\longrightarrow M$ below $N$ carrying the additive
characters to each other and giving
\[
                   g(y)\circ U=y \qquad(y\in G).
\]
The comparisons can be taken compatibly on the tame
extensions. On any strictly smaller interval they are
unique up to $\Gal(L/I)$ on sufficiently fine grids.
\end{proposition}

\begin{proof}
Quotient orders are preserved by the spectral exponents
and Euler factors. In particular $g$ carries the full
character group below $R$ onto that below $R$, by counting
modulo the tame characters. Here $\beta_x$ runs over all
these characters by the subgroup rule and the same count.
In (i) the multiplicative defect is one on every unit
by taking quotients in the shell. Removing tame parts
shows that the prime value has $p$-power order. It is
therefore one as well.

\smallskip\noindent\emph{The shorter auxiliary order.}
In (ii) we first have multiplicativity below $R$ by the
proof of Lemma~\ref{ram:homomorphism} with $n=R-1$, for
$R>1$ on a refined grid. That proof applies to different
fields since the two discrepancies compared there are on
the same target. By finite duality and the inversion of
the Tate sums preceding Lemma~\ref{cyc:carry}, identify the
shifts through grade $R-1$. Extend this comparison by
the prime digits, and let $u\in U_L^R$ give the transported
additive character $\Psi_L(u\,\cdot)$. This is valid through
order $t$ by \eqref{rev:short}. Use one field in
the following calculation, writing $\xi$ also for its
transport and $g$ for the transported map.

For $y\in G$ and for $\xi,\eta$ of order $t$ as in
\eqref{rev:short}, we have
\begin{equation}\label{rev:near}
  \Sw(g(y)/y)\le\max(0,\Sw y-R),\qquad
                           \Sw(\xi/\eta)\le t-R .
\end{equation}
Indeed compare against every character through $R-1$ in
the quotient identity or \eqref{rev:mate}. The additive
change contributes a constant independent of that character.
Use Lemma~\ref{ram:tate} with proportional factors, which
gives both bounds without a restriction on $t/2$.

For variations $x,y$ of orders $<N$ set
\[
   P_\lambda(x,y)=
     \frac{\gamma(\lambda/(xy))\gamma(\lambda)}
          {\gamma(\lambda/x)\gamma(\lambda/y)} .
\]
This quantity is independent of the additive scale.
Put $D=t-N$. We have $D>N-R$, $2D+R>t$, and
$D>t/4$ if $t\ge2R$. Changing $x,y$ into $g(x),g(y)$
does not change $P_\xi(x,y)$ for $x,y\in G$. By
\eqref{rev:near} the corrections are strictly below half
of $t$ and the stationary arguments with and without the
other variation agree through the orders of the corrections.

We claim $P_\xi(x,y)=P_\eta(x,y)$. If $t<2R$ the change
of character has order $\le t-R<t/2$. Its evaluations
are on four stationary arguments which can be taken as
\[
                     z,\quad z-z_x,\quad z-z_y,\quad z-z_x-z_y ,
\]
with $z_x/z,z_y/z$ of grades at least $D$. Use the common
linear prescription above half. The cross ratio is one
through grade $t-R$ by $2D>t-R$.

Suppose $t\ge2R$. Choose an integral $i$ strictly between
$t/4$ and $\min(t/3,D,R)$ after refinement. For the base
character and the three variations $x^{-1},y^{-1},\xi/\eta$
use the logarithm through degree $p-1$ on $U^i$, possible
since $pi>t$. Write $z,h_1,h_2,h_3$ for their respective
coefficients, with $v(z)=-A-t$ and the grades of $h_j/z$
at least $D,D,R$. For any sum $h$ of a subset of the
increments, averaging at depths $>t-i$ confines the Tate
integral to $(z+h)U^i$. In the variable $w$ on that coset
the residual phase is
$(z+h)(w-\mathcal L(w))$ with
$\mathcal L(w)=\sum_{l=1}^{p-1}(-1)^{l-1}w^l/l$.
The measure preserving bijection on the ideal of grade $i$
\[
                w\longmapsto
 w\sqrt{(1+h/z)\,2(w-\mathcal L(w))/w^2}
\]
reduces this to the same quadratic phase for all subsets.
Use the principal square root, the second factor having
constant term one. After removing constants and first
differences the remaining phase is
$h-(z+h)\mathcal L(h/z)$. Every term of its third mixed
difference uses all three increments, so has grade
$>-A$ by $2D+R>t$. This proves the claim, including the
case of a change at the separating half.

It follows that $P_\xi(g(x),g(y))=P_\eta(x,y)$.
Use \eqref{rev:mate} also at $xy$. By \eqref{rev:near}
the discrepancy $g(xy)/(g(x)g(y))$ has order at most
$N-R$. Hence it is one on a stationary argument of
$\xi/(g(x)g(y))$ and therefore on one of $\xi$.
Here $D>N-R$ also removes the additive change by $u$.
As $\xi$ varies these arguments exhaust the shell of
valuation $-A-t$, by extending the prescription on the
high units. This reduces (ii) to (i). The multiplicative
identity descends after any prime-to-$p$ enlargement by
taking norms of old arguments and removing tame parts.

\smallskip\noindent\emph{The shift and the additive character.}
We spell out the use of \S\ref{cyc:sec} because no
identification on a common ground field has been assumed.
In \eqref{cyc:first}--\eqref{cyc:translate} take $E=I$,
$J=M$, $d=R$, $h=a(N)$, $h'=N$ and
$F_0(x)=g(\beta_x)$. The first identity follows from the
quotient identity. The second is \eqref{rev:mate}.
For translation, the products $\xi g(\beta_z)$ and
$\eta\beta_z$ satisfy the same equations when
$\Sw\beta_z<n$. These are all the choices needed in
\eqref{cyc:close}. If desired, uniqueness of the orbit
of $\eta$ follows from Theorem~\ref{rec:bounded} applied
to $\Ind_{L/I}\eta$, since the given equations test against
all lines below $a(N)$ also on the tame extensions.

Low duality gives the prescribed map of residue fields
and initial classes of primes by tame translation, and
the shift through grade $R-1$ by shell inversion.
For all subsequent prime changes and continuations,
the precision is below both absolute ramification
indices, and hence lifts by the digit rule. In particular
the old comparison on $p$ used in Lemma~\ref{cyc:carry}
is unnecessary here. On the source side
$v_L(p)=p v_I(p)\ge(p-1)R$, giving the power bounds
\eqref{cyc:power}. Above $R$ the norm characters have
jumps at $R+pj$, $j>0$, with all leading characters
at every such jump. This follows by the subgroup rule,
since each nonzero graded difference at $R+j$ retains
the predicted order on $L$. At $R$ use the annihilator
of the kernel line. Thus \eqref{cyc:firsterror} holds,
including the exponent assertion and the initial prime
change on the subspace at $R$. The calculation
\eqref{cyc:invariant}--\eqref{cyc:affine} applies with
these data. The only character products used there are
products of the $\beta_x$ and of their images under the
homomorphism $g$. It gives the norm identity through
every strict bound below $\min(2R,N)$. For continuation
use \eqref{cyc:step} with $d=R$ and the same two Tate
identities. In particular Lemma~\ref{cyc:short} is used
over $I$, on the two inductions of $\xi\circ U$ and
$\eta$. The formula for the conjugate distances there
uses the genuine cyclic action on $L$. This gives
\eqref{cyc:close}, then \eqref{cyc:inverror}, and the
same advancement by $\Delta/2$.

At each stage descend the norm identity from fine
prime-to-$p$ Galois grids as in the proof of
\eqref{cyc:orbit}. Uniqueness modulo translation by
$\Gal(L/I)$ follows there by interpolation on the norms
of $1+a\pi$ for a prime $\pi$. In this use the norm is
determined by all the tests $\beta_x$, with the same
loss of at most $p$ grid units. The initial of the
prime is already fixed by the tame duality. The
prime-to-$p$ descent on the torsor, followed by descent
on character values of $p$-power order, therefore works
without ground determinants. Choose compatible solutions
on this system at the current precision by the finite
intersection argument there.

To recover the additive character let $u$ be the
remaining unit of discrepancy. It is annihilated by
every matched $y$ by the Tate identity at the identity
character. Take a generic pair from \eqref{rev:mate}
strictly inside the current range and put $\alpha=\xi\circ U$.
Then $\gamma_L(\alpha/y)/\gamma_L(\eta/y)$ is constant
in $y$ in the matched range. Apply
Lemma~\ref{cyc:short} over arbitrarily fine extensions
as in \eqref{cyc:orbit}, with $v_0=\lfloor a(n)\rfloor$
in the new units and $H=p^2$. The inductions are totally
wild because $C$ is prime to $p$. The order difference
is bounded by $p^2$ independently of the refinement, so
it vanishes before scaling. The inductions agree on wild
inertia. By Mackey, after a conjugation $\alpha/\eta$ is
tame.

Here the following argument replaces \eqref{cyc:det}.
Work on a sufficiently fine grid to have two consecutive
integers $j,j+1$ with $R+pj>n$ and $R+p(j+1)$ still
in the matched range. Take $y$ of either of these orders.
The tame quotient evaluates on a stationary argument of
$\eta/y$, whose leading unit is arbitrary since all
leading characters occur at the indicated jumps.
Constancy forces the quotient to be unramified. Its
prime value has $p$-th power one by the two orders and
hence the constant is one since $p\mid A+R$. Taking
$y=1$ now kills the prime value by $p\nmid A+n$.
Thus $\alpha$ is conjugate to $\eta$ and $\alpha(u)=1$.
Generic characters at each such $n$ generate all
characters through $n$ by taking quotients. They detect
the additive discrepancy through every interior order.
This equality descends by trace on the additive ideal,
since the extension degree is prime to $p$. The argument
can be used after each advance of the norm identification.

Finally extend a solution to any corresponding tame
fields by transporting residue digits and the tame root
of a prime with the prescribed initial. The prime image
itself specifies the higher digits of the root by Hensel's
lemma. This extends a comparison of triples with its
relative precision multiplied by the ramification index.
It respects norms and traces, by taking a tame normal
closure and using the corresponding embeddings. Compare
with a solution constructed independently there. We can
first make a common fine Galois extension of degree prime
to $p$ and argue on the resulting systems. For two
consecutive generic orders strictly above the required
precision the preceding orbit identity holds on the old
fine grid and on its lifts. This uses the compatibility
in \eqref{rev:mate}. The two comparisons therefore carry
each such lifted character to conjugates. As in the last
part of the proof of Theorem~\ref{cyc:main}, at a possible
first displacement $i$ use the units of depth $an-i$
for one of the two orders $n$ with $p\nmid an-i$, where
$a$ is the remaining tame ramification index. Below $aR$
this is incompatible with the conjugate distances
$an-aR$. At $aR$ remove the indicated cyclic translation.
Above $aR$ the characters must be fixed and the same
two tests preclude any further displacement in range.
The norm identity and additive identification are invariant
under this translation. This proves tame compatibility,
including residue degrees divisible by $p$.
\end{proof}

\section{Polynomial changes in equal characteristic}\label{sq:change}

We need a change of the action on a cyclic field of degree
$p$, including when its break is maximal. The change of
variable on characters will be needed also on representations
of higher rank. We prove this extension using
\S\ref{fourier:sec}. In this section ranks other than
powers of $p$ can occur inside a Fourier calculation.
The final comparison requires recognition only for totally
wild entries in the given ranks.

Put $I=k((t))$, $\partial=t\,d/dt$, $Dg=\partial g/g$,
and $[a]=\psi_0(\Res(a\,d\log t))$ as
in \S\ref{disp:sec}. Use the corresponding trace on
extensions. Write $\mathcal L(x)$ for the expansion of
$\log(1+x)$ through degree $p-1$. A coefficient $c$ for
a line $\chi$ on grades $\ge l$ means
$\chi(1+x)=[c\mathcal L(x)]$ there. At positive Swan
conductor $H$ such a coefficient exists for $pl>H$,
since the polynomial identifies the two group laws
modulo terms of degree $\ge p$ in the increment.
Use zero on a tame line. We call $-v_t(x)$ the pole of
$x$. All inequalities can use the units before a
ramification change. Restore integral indices in
conductor and residue calculations.

\subsection{Powers of the coefficients}

\begin{definition}[Moments]
For a representation $V$ of slopes at most $H$ use a
Brauer expression as a signed sum of inductions of
characters $\xi$ from fields $B$. Remove unramified
parameters first, restoring them on inducing lines.
Use a quotient killed above $H$. Thus all permutation
breaks are at most $H$, and in the original units
\[
 w_B=\frac{v_B(\mathfrak D_{B/I})+1}{e(B/I)}-1\le H,
 \qquad \Sw_B(\xi)/e(B/I)\le H-w_B
\]
by the subgroup rule. Here $\mathfrak D$ is the different
ideal. Use a coefficient $c_\xi$ on the trace scale
from grade $l$ with $pl>H$, of pole at most $H$.
It is unique modulo poles $<w_B+l$ in these units.
Define
\[
           M_i(V)=\sum_\xi\pm\Tr_{B/I}(c_\xi^i)
             \quad(1\le i<p),\qquad M_0(V)=\dim V .
\]
Within this description the digits at poles
$\ge(i-1)H+l$ are independent of the coefficients,
since trace gains at least $w_B$. The first moment is
the coefficient of the determinant there by transfer,
as permutation determinants are tame.
\end{definition}

\begin{lemma}[Moments of a line character]\label{sq:moments}
Take $v=H+l$ integral, $(p-1)l>v$, and $\alpha$ a
line of order $v$ with coefficient $A$ from $l$. On
the logarithmic scale one has
\begin{equation}\label{sq:phase}
 \frac{\Delta(V\alpha)}{\Delta(\alpha)^{\dim V}}
 =\det V(A)^{-1}
   \left[\sum_{i=2}^{p-1}\frac{(-1)^{i-1}M_i(V)}
                                     {i(i-1)A^{i-1}}\right].
\end{equation}
Thus the rank, determinant and the moments $M_i$ at
poles $\ge(i-1)v$, $2\le i<p$, determine the tests
at $v,v+1$. Conversely for fixed rank those tests
determine all these data, including the prime value,
over sufficiently large residue fields.
\end{lemma}
\begin{proof}
On $B$, $\alpha\circ\Nr_{B/I}$ has coefficient $A$
on the trace scale at grades $\ge l$, by expanding
the logarithm of the norm through degree $p-1$.
Indeed the omitted terms have grade $\ge pl>v$.
If $v-w_B\ge2l$, use the actual two coefficients
on the closed separating half in the Tate sum.
Since $c_\xi/A$ has grade at least $l$, the quadratic
factors agree and the phase after removing $\xi(A)^{-1}$
is the trace of
\[
       c_\xi-(A+c_\xi)\mathcal L(c_\xi/A).
\]
This gives the sum in \eqref{sq:phase}. For
$v-w_B<2l$ one has $H-w_B<(v-w_B)/2$. Use ordinary
variation below half, giving just $\xi(A)^{-1}$.
All the other terms vanish by $2l+w_B>v$.

Induction in dimension zero leaves the assertion
that the quotient for the permutation representation
on $B$ is its determinant evaluated inversely at $A$.
Break up the extension into primitive steps. After
each step of accumulated different $w$ the two
bounds are $v-w,H-w$ with the same gap $l$. Use
determinant transfer at each step. On a tame step
the result is \eqref{res:tame} with
\eqref{res:lastline}. On a wild primitive step
the faithful finite permutation group is solvable.
A minimal normal subgroup is elementary abelian
and transitive by primitivity, hence regular. The
point stabilizer acts faithfully and irreducibly
on it. The wild group contains this normal subgroup
since a nontrivial normal subgroup is transitive
and the centralizer of the regular abelian group
is itself. Its image in the point stabilizer is
trivial by the fixed vector property in characteristic
$p$. Thus the wild group is this elementary abelian
group. Decompose its functions by characters.
Each orbit gives induction from a tame field of a
line extended trivially over the stabilizer in the
complement. Apply the line calculation just made on
these tame fields, and the tame permutation assertion.
Over the common tame splitting field the coefficients
can be taken additive over $\mathbb F_p$ in the wild
characters by restriction to the indicated grades.
More precisely their classes there are additive and
the traces of powers use only these classes by the
precision above. The sums over all characters vanish
for $1\le i<p-1$ by scaling, and $i=p-1$ is invisible
by $(p-1)l>v$. This is a sum over the embeddings
before the residue trace. The argument proves the
permutation assertion also with any trace scale.

For recovery apply the formula to a virtual difference
of rank zero and let $A$ vary by residue units $a$.
All such coefficients are possible by character
extension. Divide by the value at $a=1$. The residue
determinant has order prime to $p$, so is one.
The exponents $1-i$ and their residue Frobenius
translates are distinct modulo $|k|-1$, by their
base-$p$ digits for $[k:\mathbb F_p]\ge3$.
Consequently the trace of the nonlinear sum can be
constant only when all its individual constant
coefficients before residue trace vanish. Varying
the principal unit of $A$ reads every digit claimed,
since $i-1$ is a unit. The determinant must now be
trivial at both orders and hence everywhere.
\end{proof}

Call these finite data, with the full determinant,
the data at $v$.

\begin{lemma}[Tensor products]
The data at $v$ obey the binomial rule on tensor products
within the available precision and commute with residue
extension.
\end{lemma}
\begin{proof}
Tensor products of coefficients on the inducing fields use addition. Indeed use a common
quotient, tensor the inducing fields and take all
components. The logarithm of each norm agrees with
the trace of the logarithm in the required precision,
and the trace of a product on the tensor algebra
gives the binomial rule for moments. At any pole
where more precision is required use those same
descriptions with smaller $l$ satisfying the strict
logarithm bound. We use the binomial rule only where
every product is read in the available precision.
The data are compatible with residue extension
by the very same trace rule.
\end{proof}

\begin{lemma}[Realization of the data by lines]
Each entry has the same data at $v$ as an integral
signed sum of lines of orders at most $H$, taken
integral by a slight enlargement of the bound.
\end{lemma}
\begin{proof}
Start with the determinant, adjusting rank by copies
of the trivial line. For $2\le j<p$ correct the
$j$-th moment using
$\prod_{i=1}^j(\chi_i-1)$ in the representation ring.
Its rank is zero, its determinant is one, the preceding
moments vanish, and the $j$-th is $j!\prod c_i$ by
finite difference. Take the first $j-1$ coefficients
equal to $t^{-H}$. The remaining one is required only
at poles $\ge(j-1)l$ and is available by the logarithm
rule. This argument concerns the data and does not
replace an entry by lines in a comparison at its
own slope.
\end{proof}

\subsection{The Fourier operation}

\begin{definition}[Polynomial changes of line characters]
Suppose $p\ge11$. Work with a gain $b>H/(p-2)$
and choose $l$ as above with $H/(p-2)<l<b$.
Use an integral grid fine enough that $v+1<H+b$,
and retain strict margins in all choices. We shall
use the following motion of line characters. Write
$c$ for a logarithmic coefficient from grade $b$.
Let $G(t,Y)$ be a polynomial, possibly depending on
a parameter $s$. The infinitesimal change of the
character at an argument $g$ is an additive phase.
The two equations are
\begin{equation}\label{sq:line}
        \dot\Phi_g=\operatorname{ct}(G(t,c)Dg),\qquad
                       \dot c=-\partial(G(t,c)).
\end{equation}
Here $\operatorname{ct}$ denotes constant term and
the resulting multiplier is $\psi_0(\Phi_g)$. The
second identity follows from the first by integration
by parts on units of grades $\ge b$. Separate the
terms $h_r Y^r$ into positive integral levels $i$ with
\begin{equation}\label{sq:degrees}
  2\le r\le i+1,\qquad
  \nu(h_r)\ge (r-1)H+i b,\qquad \deg_s h_r\le i-1 .
\end{equation}
\end{definition}

\begin{lemma}[Truncation by level]
The equations \eqref{sq:line} define an invertible change
preserving quotient orders and initials. It commutes with
changes of order $<b$.
\end{lemma}
\begin{proof}
An insertion of level $i$ gains at least $ib$ over
pole $H$. Retain total levels through $q=\lfloor H/b\rfloor$.
One has $q\le p-3$. Integration is of polynomials
of degree at most $i-1$ at each level $i$, so involves
no zero denominator. Unspecified digits of $c$ of
poles $<b$ contribute only positive grades in the
phase. We allow compositions and inverses. In
particular differences of line coefficients of pole
$j$ retain their extra gain $H-j$ in these equations,
so quotient orders and initials are preserved, and
a change of order $<b$ including a tame translation
commutes with the operation.
\end{proof}

To produce such a motion take $d\ge H+b$ integral,
$B=t^{-d}/s$, $p\nmid e=d+1$, first using a nonzero
value of the parameter $s$. Write $z=t^e$, $J=k((z))$, and take
$\eta$ to be a line with coefficient $B$ on units of
grade $>d/p$. Using the normalized $W$ in
\S\ref{fourier:sec}, put
\begin{equation}\label{sq:fourier}
 \mu=W^{-1}\Ind_{I/J}\eta,\qquad
 \mathcal S_{d,s} V=\mu^{-1} W^{-1}\Ind_{I/J}(\eta V).
\end{equation}
Identify the output parameter with $Bt^e/e$.

\begin{lemma}[The elementary Fourier operation]
Below $d$ the operation \eqref{sq:fourier} is bijective
in each of the indicated degrees. It preserves slopes,
disjointness and pair Swan conductors.
\end{lemma}
\begin{proof}
The $e$ conjugates of the high line have distinct
leading characters since $B(\zeta t)=\zeta B(t)$.
The induced slope is $d/e$, and the inverse transform
has rank $n$ and slope $d$ before division. The high
summands separate on inertia. Thus the construction
preserves irreducibility on inertia, commutes with
unramified extension and unramified twists, and is
injective by Fourier inversion and the distinguished
summand. An inertia-irreducible entry of $p$-power
rank has only one wild type, with multiplicity one
by cyclicity of the tame quotient. Hence the images
of totally wild entries are totally wild.

For two entries the identity Mackey term has the
original pair Swan. The other $d$ terms on the
residue splitting field have slope $d$, so contribute
$d^2 nm$ in total, counting embeddings. This is exactly
the correction in \eqref{fourier:S}. Disjointness
also follows from Proposition~\ref{fourier:swan}.
Testing against one gives preservation of slopes,
since $\mathcal S_{d,s}1=1$. These calculations apply
through any bound strictly below $d$. Bijectivity
in each degree follows by finiteness of the wild
classes at a bounded slope with their finite residue
twists and by equivariance for unramified twists.
For the finiteness one can use Theorem~\ref{wit:tree},
or the count in \S\ref{count:sec}.
\end{proof}

\begin{lemma}[The generator on lines]
On a line, including evaluation at a uniformizer, the
operation \eqref{sq:fourier} satisfies \eqref{sq:line}
with generator \eqref{sq:generator}.
\end{lemma}
\begin{proof}
We calculate on lines, in particular on a prime.
Use the inverse formula of Lemma~\ref{disp:lower}
with $Q=1$, including its Artin--Schreier term.
The signed Witt differential in that proof gives
the logarithmic coefficient of a line of order $j$
on grades $>j/p$. Indeed in the lifted residue
calculation keep the degrees $1,\ldots,p-1$ of the
logarithm. Integration by parts cancels the same
Witt denominator in each degree, and terms of
degree $\ge p$ in the logarithmic differential
have positive grade. Thus the two output parameters
are $Bt^e/e$ and $(B+c)t^e/e$, with $c=c_\chi$,
up to errors in the coefficients at poles $<d-H$.
The hypotheses of \cite[Th.~3.9(iv)]{DispAS} are as
there, and the quadratic Kummer factors agree since
the leading parameter and derivative initials
are unchanged. The constant Gauss factors cancel.
Write $G=Dg$ and $T=t(1+c/B)$. Put
$Z_g=\mathcal L(g(T)/g(t)-1)$.
This precision suffices since $p(d-H)>d$. The ratio of the two formulas
after dividing by $\chi(g)$ has phase
\[
       (B+c)Z_g-cG/e-(B+c)\partial Z_g/e .
\]
Indeed the last two terms are the difference of
the opposite kernel contributions on the two
arguments. Integrating by parts gives
\[
     \Phi_g=\operatorname{ct}
       \big\{(B+c+\partial(B+c)/e)Z_g-cG/e\big\}.
\]
First use the exact differential of $\eta$ as $B$
plus an error in the combined perturbation. The term
linear in the perturbation vanishes by
$\partial B=-dB$ and $e=d+1$. Every product with
an error of pole $<d-H$ has positive grade after
division by $B$. Thus the same formula results on
subtracting the expression for the background alone.

Write $y=c/B$. The output line has coefficient $C$
satisfying, in the required digits,
\[
                C(T)=\frac{B(T)}e\big((1+y)^e-1\big).
\]
This follows by applying the preceding formula on
units and using $B+c+\partial(B+c)/e=B(1+y)DT/e$.
In this calculation on $g=1+\xi$ of grade $\ge b$
a term omitted in replacing a difference of two
logarithms by $Z_g$ contains at least one displacement
and has grade $\ge pb+d-H>d$. The same bound
applies on differentiating. Thus only $pb>H$
is needed here.

As $s$ varies, the motion has generator
\begin{equation}\label{sq:generator}
 G_s(t,Y)=\frac1s\int_0^Y
                 (1-(1+es t^d z)^{-1/e})\,dz ,
\end{equation}
where terms of degree $\ge p$ in $Y$ are omitted
before taking any inadmissible primitive.
Indeed $s\dot Z_g=yG(T)/(1+y)$, and
\[
 es\dot\Phi_g=\operatorname{ct}\,B(yDT\,G(T)-Z_g).
\]
In the second term use
\[
 \operatorname{ct}\, BZ_g
   =\operatorname{ct}\,B(T)
      \sum_{i=1}^{p-1}\binom{d-1}{i-1}\frac{y^i}{i}
                                DT\,G(T).
\]
To see the identity lift the series and work first
in characteristic zero. Integrate
$\partial Z_g=DT\,G(T)-G$ against $B$, substitute
the parameter in the second term and divide by the
positive integer $d$ before reducing. The quotient
$((1+y)^d-1)/d$ has exactly the indicated integral
coefficients through degree $p-1$. The terms beyond
these degrees have zero constant term by their
grades even in the lift. This argument includes
$p\mid d$. Substitution of $C(T)$ now gives
\eqref{sq:generator} and the two equations
\eqref{sq:line}. The first term is $t^dY^2/2$,
and the term of time degree $i-1$ is a multiple of
$t^{id}Y^{i+1}$. The expressions for the phase are
polynomial from $s=0$, with zero constant term and
degree bounded by $q$ after truncation. This verifies
the integration of the equations.
\end{proof}

\begin{lemma}[Passage to larger degrees]
The elementary Fourier operations and their inverses
preserve equality of the data at $v$. For any composition,
the determinant change and the factor quotient of a
disjoint pair can be computed on signed sums of lines.
\end{lemma}
\begin{proof}
We give the factor calculation needed to pass from
lines to larger degrees. A useful consequence of
\eqref{sq:fourier} is that equality of data at $v$
is preserved. To see this, take the difference of
two inputs with equal data, allowing signed sums.
Test after transformation against $\mathcal S_{d,s}\chi$
for every line $\chi$ of order $v$ or $v+1$.
The identity Mackey term agrees, since it is the
original test with scale $e$ and equal determinants.
For each $\zeta\ne1$ put the entire tester into the
line $\eta/(\eta\chi)^\zeta$ on the corresponding
field of constants. It has order $d$. By
Lemma~\ref{sq:moments} its value against the two
inputs agrees since $d>v+1$. Here the gap $d-H$
satisfies $(p-1)(d-H)>d$ and the inputs have
identical data on the residue extension. Likewise
the two individual factors against $\eta$ agree.
The determinant formula \eqref{fourier:residue}
and the functional equation allow dualization of
the second individual factor. Thus
Propositions~\ref{fourier:individual} and
\ref{fourier:pair} give equal tests after transformation.
The testing shells map bijectively to themselves,
so Lemma~\ref{sq:moments} applies. In taking each
residue orbit we have used induction of a dimension-zero
quotient, with the trace additive character. This
argument does not require a residue orbit of degree
prime to $p$.

For disjoint inputs of slopes through $H$ the same
calculation shows that the quotient of the new and
old pair factors depends separately only on these
data. Indeed put either opponent into the high
lines of the Mackey calculation, using the common
description on the tensor algebras. In the term of
degree $i$ of \eqref{sq:phase} the scale has pole
$d$. A moment of degree $j$ is needed only at poles
at least $(j-1)d+(i-j)(d-H)$, within its precision.
The individual quotients use the same rule. More
explicitly the phase from the nonlinear terms is
the sum for $2\le i<p$ of
\[
 \frac{(-1)^{i-1}}{i(i-1)B^{i-1}}
 \left\{
 \sum_{\zeta^e=1,\ \zeta\ne1}
 \frac{\sum_{j=0}^i(-1)^j\binom ij
       M_{i-j}(V)M_j(W_1)^\zeta}{(1-\zeta)^{i-1}}
       -d(mM_i(V)-nM_i(W_1))\right\},
\]
where $W_1$ is the second input, $n,m$ are the ranks
in this order, and $P^\zeta(t)=P(\zeta t)$.
The first sum uses coefficient $(1-\zeta)B$ and
the two individual terms use $B$ and $-B$, with
the second entry dualized. With the trace scale
the coefficients divide by $e$ and the phase
gains the corresponding differential, giving
the displayed expression. For $A=B/e$, the first determinant
is evaluated inversely on
$\prod_{\zeta\ne1}(1-\zeta)A=e A^d$ with exponent $m$.
Conjugating back the second argument gives
$e(-A)^d$ with the opposite orientation and exponent $n$.
Thus after removing the individual quotients, only
the inverse of the scale contribution $e$ on the
identity term remains. All induction constants
independent of the inputs occur to power $nm$.
Their combined constant is one, by taking
two disjoint wild lines of Swan one, fixed by
\eqref{sq:line} on the fine grid. Hence the
expression is separately additive under direct
sums even as a formal phase for overlapping inputs.
For two lines with tame quotient this expression
vanishes. Indeed perturb one line by a line of
Swan one. This leaves unchanged the indicated data
used in the phase and the corrections to the two
lines, which coincide by \eqref{sq:line}. The
resulting quotient line was unchanged, proving
the assertion.

Consequently the pair quotient for disjoint pairs,
as well as the determinant change and the new data,
can be calculated on the signed sums of lines.
For inverse operations, preservation of equality
of data follows first on signed sums. Indeed the
map on lines permutes a finite set modulo unramified
translations, commuting with those translations.
Some positive power therefore acts by unramified
changes of exponent dividing $p$ by \eqref{sq:line}.
A further $p$-th power acts identically. For general
inputs replace the inverse images by signed sums
and use the forward result and this observation.
The inverse pair quotient is the reciprocal
on the inverse images. Thus any word in these
operations has its determinant change and disjoint
pair quotient calculated entirely on signed lines.
This holds after change of prime too, using the
differential and the determinant in the scale
change.
\end{proof}

\subsection{The general motion}

\begin{lemma}[Generation by Fourier operations]
Every change satisfying \eqref{sq:degrees} with strict
surplus is realized on lines by a composition of elementary
Fourier operations and their inverses.
\end{lemma}
\begin{proof}
Decrease $b$ slightly if necessary. The commutator

of two derivations in \eqref{sq:line} for polynomials
$P,Q$ has polynomial, up to the order of commutation,
\begin{equation}\label{sq:bracket}
               P_Y\partial_t Q-Q_Y\partial_t P
\end{equation}
where $\partial_t$ holds the indeterminate fixed.
In fact act first on the phase before taking
constant term. The derivatives of $c$ cancel.
Differentiating with $-\partial$ gives the action
on the coefficient, extending to derivatives by
commutation with $\partial$. Levels add under this
bracket.

Work in the positive level filtration through $q$.
The logarithm of the motion is a sum of such
derivations, with the same bounds. For example,
differentiate the exponential of its unknown
logarithm, then invert the series
$\sum_{i\ge0}\operatorname{ad}^i/(i+1)!$ with
the appropriate sign. Solve in increasing level.
The integrand at level $i$ has time degree $\le i-1$,
and all factorials in the calculation are units
since $q+2<p$. The same applies to products, by
the Campbell--Hausdorff formula in this truncated
filtration. Hence it suffices to correct the first
unmatched level at each stage.

For $\lambda t^j Y^2$ take the operation
\eqref{sq:generator} at $s=2\lambda$ assigning
this parameter the desired level if $p\nmid j+1$.
Otherwise use $r=t(1+z_0t)$ and the difference
of two quadratic terms with coefficient
$r^{j-1}/(Dr)^2$ and $t^{j-1}$. Indeed residue
substitution changes $c$ and $Dg$ by division by
$Dr$, and contributes the differential $Dr$.
The leading difference is $(j-3)z_0t^j$, with
$j-3\equiv-4\bmod p$. Continue in increasing
order through the needed digits. For degree
$r_0\ge3$ at level $i$ bracket a quadratic
of level one with $t^uY^{r_0-1}$ of level $i-1$,
using the result already proved to first order.
If the quadratic exponent is $a$, the multiplier
in \eqref{sq:bracket} is $2u-(r_0-1)a$. For
fixed $a+u$ this changes by $r_0+1$ up to sign
on changing $a$ by one. The latter is a unit.
Both choices can respect
$a\ge H+b,\ u\ge(r_0-2)H+(i-1)b$ by using the
strict surplus. Choose finitely many intermediate
bounds on the gain, one for each level and recursive
stage, to allow this one-digit loss and the one
in the quadratic construction. The monomials at
each stage can all use the same bounds. This proves
realization, including on a prime.
\end{proof}

\begin{lemma}[Determinants and pairs]
The determinant and pair quotients are obtained by
integrating the velocities \eqref{sq:det} and
\eqref{sq:pair}, with the moments evolving by
\eqref{sq:evolve}.
\end{lemma}
\begin{proof}
We give the determinant and pair rules for this
motion. For a generator $\sum_r h_rY^r$, integrate
in the additive phase the determinant velocity
\begin{equation}\label{sq:det}
                   \sum_r h_r M_r(V)Dg
\end{equation}
and the pair velocity
\begin{equation}\label{sq:pair}
 -\sum_r h_r \sum_{j=0}^{r-1}
 \left\{\frac{\partial M_{r-j}(V)}{r-j} M_j(W_1)
   -M_{r-1-j}(V)\frac{\partial M_{j+1}(W_1)}{j+1}\right\}.
\end{equation}
For a scale change at $g$ add \eqref{sq:det} for $V$
times $m$ minus the corresponding term for $W_1$
times $n$. Evolve the moments by
\begin{equation}\label{sq:evolve}
 \dot M_j=-j\sum_r\left\{(\partial h_r)M_{j+r-1}
       +\frac{rh_r}{j+r-1}\partial M_{j+r-1}\right\}
                  \quad(j>0)
\end{equation}
with rank fixed, retaining just the indices needed.
Indeed \eqref{sq:det} and \eqref{sq:evolve} are
the signed sums of \eqref{sq:line} and its power
rule. In the phase of a pair of lines write $x,y$
for their moving coefficients, $z=x-y$, and
$P=G(t,x)-G(t,y)=zQ$. The velocity is $-Q\partial z$.
To see this, if the quotient order is $j<b$ the
change is invisible even on a prime. For $j\ge b$
choose the digits agreeing above the difference
order. The pole of $z$ is $j$, and its change has
relative grade $\ge b$. If $j\ge2b$, use the Tate
sum with stationary argument $z$. The quadratic
factor is fixed by its initial. Differentiating the
inverse value on this argument times $[z]$ leaves
$-P Dz$, since the variation of the argument gives
$-\dot z$ and cancels the additive part. This is a
polynomial differentiation of the phase on the
moving principal ratio, using $pb>j$, with all
terms truncated by level as in \eqref{sq:line}.
For $b\le j<2b$ use ordinary variation below half.
Only the stationary argument through relative grade
$j-b$ is needed, given by the coefficient through
pole $b$, and the same phase results, including
$j=b$. Summing this polynomial identity gives
\eqref{sq:pair}.

In expanding the velocities at total level $i$, the
moment indices sum to at most $i+1$, and the pole
is bounded by $H-ib$ by \eqref{sq:degrees}. Thus
no index above $q+1$ is used, and a moment of
positive index $j$ is needed only through poles
\begin{equation}\label{sq:poles}
                \ge (j-1)H+\max(1,j-1)b .
\end{equation}
These are among the data at $v$. Consequently the
signed calculation gives the actual formulas on
disjoint pairs and for determinants. It also proves
that the formulas depend only on the resulting line
operation. On a tame twist of the same entry the
phase is zero by alternation.
\end{proof}

\subsection{Descent and adjunction}\label{sq:descent}

We need the construction simultaneously over the tame
testing fields. We give a descent by totally ramified
tame extensions. This avoids a converse assertion on
a single grid for arbitrary testing degrees.

\begin{lemma}[Tame twists and common wild classes]
On a fixed grid the operations commute with tame twists
and preserve tame representatives. The pair quotient on
a common wild class is one.
\end{lemma}
\begin{proof}
First on a single grid the tame representatives of a
disjoint totally wild pair are preserved. Indeed
$\mathcal S(V\chi)$ and $\chi\mathcal S(V)$ for
a tame twist have the same wild type by preservation
of disjointness in both directions. Their determinants
are identical by \eqref{sq:det}, since the initial
moments are unchanged by tame twisting. Thus their
difference is an unramified character of $p$-power
order, by Schur's lemma and total wildness. Varying
$V$ by a residue character trivial on a prime now gives
the same value on the two representatives, since their
quotient under this variation has both prime-to-$p$
and $p$-power order by \eqref{sq:pair}. Their valuations
agree by pair Swan preservation. This proves the
assertion. It also removes the unramified discrepancy
just found, using a primitive smaller test as in
Theorem~\ref{cop:all}, necessarily of slope $\le H$
by the denominator. Indeed the ratios for its two
comparisons agree under the tame twist and the exponent
of an unramified change is prime to $p$. Thus the
construction commutes with all tame twists. As in
Proposition~\ref{diag:comparison}, Theorem~\ref{res:adj}
with those same smaller tests gives preservation of the
adjoint representative, by induction on the degree.
Lemma~\ref{diag:sign} and the scalar summand then give
\eqref{sq:pair} also on a common wild class, where
the right hand side is one.
\end{proof}

For a finite separable extension $L/I$ with prime $r$
put
\[
        a=D_r t,\qquad G_L(r,Y)=G(t,Y/a),\qquad w=v_t(a),
\]
where $D_r$ is the logarithmic derivative in $r$.
Here $w=w_L$ by the different formula. We use $L/I$
tame or cyclic of degree $p$ of break $b_0$ so small that
\begin{equation}\label{sq:tiny}
 b_0<\min(H,b-w),\qquad b-w>(H-w)/(p-2),
                     \qquad p(b-w)>H .
\end{equation}
On $L$ use $H_L=H-w$, $b_L=b-w$ in $I$ units.

\begin{lemma}[Adjunction of the factor changes]
For a tame extension or a cyclic step satisfying
\eqref{sq:tiny}, the induced and restricted moments satisfy
\eqref{sq:trace} to the required precision. The changes
of pair factors satisfy adjunction with the trace scale.
\end{lemma}
\begin{proof}
Then \eqref{sq:degrees} holds since the gain at
level $i$ is at least $ib-w\ge i b_L$.
For the accuracy entering \eqref{sq:det} and
\eqref{sq:pair}, put $\bar M_j=M_{j,L}/a^j$.
The initial moments satisfy
\begin{equation}\label{sq:trace}
 \bar M_j(V|_L)=M_j(V),\qquad
 M_j(\Ind Y)=\Tr_{L/I}\bar M_j(Y).
\end{equation}
In fact take coefficients on all Brauer fields from
grade $b_L$, in the $I$ differential. The joint
quotient is killed above $H$ by the subgroup rule.
Every norm pullback in a component uses the same
coefficient by the trace of the logarithm, since
$pb_L>H$. The two rules are now the trace on the
tensor algebra and trace in a tower. The estimates
\eqref{sq:poles} on $L$ use only poles
$\ge(j-1)H_L+b_L$ for $M_{j,L}$. Work on these
descriptions before truncation. In fact the barred
moments obey \eqref{sq:evolve} with the extended
derivation $\partial=a^{-1}\partial_r$, as follows
on dividing the line equation for the coefficient
by $a$ and taking powers. The derivation commutes
with trace, so \eqref{sq:trace} holds term by term
in the evolution. Precision after differentiation
is guaranteed by returning to \eqref{sq:evolve}
on $L$ with gain $b_L$.

Write $C_I$ for the factor given by \eqref{sq:pair},
$C_{L,\tr}$ for the same rule over $L$
with the trace character, hence including the
change in \eqref{sq:det} at $a$. Then
\begin{equation}\label{sq:adj}
             C_I(V,\Ind Y)=C_{L,\tr}(V|_L,Y).
\end{equation}
Indeed replace the two line coefficients $x,y$ by
$ax,ay$. With $P,Q$ as in the proof of
\eqref{sq:pair}, the new velocity is
\[
        -(Q/a)\partial_r(a(x-y))
          =-aQ\partial(x-y)-P D_r a .
\]
The last term cancels with the scale correction,
and $a$ converts the logarithmic differential to
that of $I$. This polynomial identity summed on
the two lists of moments proves the formula by
\eqref{sq:trace}. This also gives the reversed
formula. The determinant changes themselves commute
with restriction and induction by
$D\Nr g=\Tr_{L/I}(D_r g/a)$ and $D_r g=a Dg$ for a
ground argument. These calculations hold for all
tame extensions, with no bound on the residue degree.
\end{proof}

\begin{lemma}[Simultaneous tame descent]
The bijections descend uniquely to the tame testing
fields, compatibly with changes of field and preparation.
\end{lemma}
\begin{proof}
Fix now an arbitrary finite list of tame fields $E/I$
and entries. Choose a common multiple $e_0$ of the
ramification indices prime to $p$ with $e_0\equiv1\bmod p$.
For each $E$ extend totally tamely to a field $M/E$
of ramification index $e_0/e(E/I)$ so that
$t=u r^{e_0}$ with $u$ a residue unit. This is possible
by taking $t=u r_E^{e(E/I)}$ first. The various $M$
become identical after extending constants. On them
use the following one construction, compatible with
these extensions of constants and all the identifications
over $I$.

For a monomial as in \eqref{sq:fourier} use
$B_M=e_0^2 B$, $\eta_M=(\eta\circ\Nr_{M/I})^{e_0}$,
and $e_M=e_0d+1$, prime to $p$. The high coefficient
is indeed $B_M$ by the logarithmic norm rule. In
an extended field use the norm pullback of this
choice. On changing $r$ by a residue multiplier,
both Fourier parameters $r^{e_M}$ and $B_Mr^{e_M}/e_M$
are multiplied by the same constant. The kernel
is unchanged, so the identifications commute with
\eqref{sq:fourier}, including the dividing line.
This can also be seen by the simultaneous scaling
of the two coordinates of the compact transform.
For any changed prime of $I$ in a word of operations
choose its corresponding root by extracting the
$e_0$-th root of the principal unit. Since the
choice is unique, the same covariance holds for
the word. This yields exactly the transported generator.
Indeed $D_r t=e_0=1$ in the residue field, and
$e_M=e$ there. Thus \eqref{sq:generator} applies
with $t^d=u^d r^{e_0d}$, absorbing $u^d$ into
the time parameter. For a changed prime of $I$
use the chain rule in the transport of $G$. All operations preserve the
additive scale in the sense of \eqref{sq:pair}
and its determinant correction.

For a totally wild entry on $E$ its transformed
restriction on $M$ therefore descends to $E$ with
the prescribed determinant. Here are the details.
Its wild type is invariant under the Weil group of
$E$, by using the normal closure over an extension
of constants and the equivariance just proved.
Extend this type by \S\ref{count:low}. The ratio
on $M$ to the desired entry is tame. Its $n$-th
power for rank $n$ extends to a tame character of
$E$ by the determinant rule \eqref{sq:trace}. The
cokernel of restriction of tame characters is killed
by $[M:E]$ in this totally tamely ramified situation:
on residue characters the map is the $[M:E]$-th
power and an unramified value can be chosen freely.
As $(n,[M:E])=1$ the ratio extends. Finally adjust
the determinant by taking the $n$-th root in the
kernel of restriction on characters, also killed by
$[M:E]$ by transfer. This proves existence and
uniqueness of the lift with this determinant.

For this lift all Swan assertions descend by scaling.
Tame representatives of disjoint pairs descend by
\eqref{res:incl}. Thus their central quotients are
primary by Theorem~\ref{ret:primary}, since the
determinants changed by primary values. By
\eqref{res:tame} on the tame permutation representation
and induction in dimension zero the quotient on $M$
is their $[M:E]$-th power. The phase on $M$ is the
same power by \eqref{sq:trace} and residue trace.
This proves \eqref{sq:pair} on $E$. The same
disjointness, tame twist and adjoint argument gives
it on a common class. The lifted map is injective
since equal images on $M$ imply equal inputs there,
and the determinant rule and uniqueness of lift
then give equality on $E$. Indeed the two inputs
have identical wild restriction and hence identical
moments. The same finiteness as before gives
surjectivity.

We explain compatibility of these lifts, since the
different choices of $M$ need not give the same
totally ramified extension of $E$. To compare a
restriction of an image with an image on a further
tame field, pass to constants where the fields
with ramification index $e_0$ coincide. The wild
classes agree and the determinants agree. Thus the
only possible error is an unramified character of
$p$-power order. We can also take $M$ compatibly
for any one tower, but need a simultaneous choice.
The following descent removes the error.

Add to the finite list a primitive smaller test for
each nonlinear entry on each smaller base, recursively,
and their restrictions. The claim on lines is
\eqref{sq:line}. By induction on the degree the
smaller images restrict correctly. For a chosen
primitive test on the smaller base the phase quotient
restricts to the appropriate power by \eqref{res:tame},
since the tame representatives agree. It is also
the phase quotient on the larger base by
\eqref{sq:trace}. Thus the error dies on the
restricted primitive test, whose pair Swan is still
prime to $p$, and is trivial. This proves the required
simultaneity. The same argument gives equivariance
on residue extensions.

For precision about arbitrary testing fields, the
possible images of each fixed input with the given
determinant and slope form a finite set. Impose the
pair identities, injectivity, restriction and the
other stated identities as closed conditions in the
product of these finite sets. The finite construction
above proves the finite intersection property.
Surjectivity may equivalently be imposed on each
finite fiber modulo unramified twists, by including
all the residue twists and wild classes at once.
Thus the constructions can be taken simultaneously.
They are unique by induction on degree, since the
line rule is fixed and \eqref{sq:pair} against the
smaller images on all tame extensions determines
the image by Theorem~\ref{rec:bounded}. Use open
bounds with slight surplus throughout. In particular
coordinate changes, isomorphisms and changes of
preparation give the same maps. The reversed motion gives
the inverse by the same argument.
\end{proof}

\begin{proposition}[Polynomial changes in higher degree]\label{sq:operation}
For \eqref{sq:degrees} with $b>H/(p-2)$ and strict
surplus the bijections $\mathcal S$ prescribed by
\eqref{sq:line} exist in every fixed range of
$p$-power degrees, simultaneously over tame fields.
They preserve slopes, pair Swan conductors, wild
disjointness and tame representatives and commute
with tame twists. Their determinant and pair factor
quotients are given by \eqref{sq:det}--\eqref{sq:evolve}.
They commute with restriction and induction for a
cyclic step satisfying \eqref{sq:tiny}, using
$G_L$ and the bound $H-w$, including on sums and
unramified orbits as in Lemma~\ref{ram:blocks}.
\end{proposition}
\begin{proof}
There remains the cyclic step. For lines the restriction
rule follows from \eqref{sq:line} by trace of the
logarithmic derivative and the norm on grades
$\ge b-w$. For higher degrees proceed in the order
of Proposition~\ref{ram:order}. For induction test
first against smaller images, using restriction in
those degrees. For restriction then test against
smaller images over the new field, using induction
to the current degree. The two computations acquire
precisely the same factor by \eqref{sq:adj}. This
works also for an equal-degree comparison in the
restriction argument, since the arithmetic factor
formula was proved for every pair. The phase is
additive in each list and its evaluation for an
unramified orbit is the product over the Mackey
components by \eqref{sq:trace}. Thus the pole and
zero argument for sums and orbits and
Theorem~\ref{rec:bounded} for totally wild output
apply verbatim. All slopes in these tests are in
range by the subgroup formula and
\eqref{sq:tiny}.
\end{proof}

\subsection{Straightening the cyclic action}\label{sq:affine}

Take $H=R+\Delta$, $\Delta\ge0$, and put $b_*=k-\Delta$.
Use a substitution of arguments $\sigma t=t(1+v_0)$
of relative grade $k>0$, that is, $\nu(v_0)=k$.
It need only be given through relative grade $H$.
Let $\Sigma$ denote the corresponding pullback, with
$\Sigma x(g)=x(\sigma g)$ for a character.

Let $\delta_0$ be a line of order $p$ and Swan $R$ and assume
\[
              \min(R,b_*)>H/(p-2).
\]

Put $\beta=1-1/p$, choose $H_0=R+\Delta_0$ with $0\le\Delta_0\le\Delta$,
and for an operation $\mathcal S$ write, at any additive scale,

\begin{equation}\label{sq:invariant}
              C(Q,V)=\frac{\gamma_I(\mathcal S Q,\mathcal S V)}
                                {\gamma_I(Q,V)} .
\end{equation}

\begin{proposition}[Straightening conjugation]\label{sq:motion}
There exist a line $\epsilon$ of order $p$ and Swan conductor $R$
and an operation $\mathcal S$ as in Proposition~\ref{sq:operation}
with $\mathcal S(\epsilon V)=\delta_0\Sigma(\mathcal S V)$.
The same choice works through $H,H_0$ with gains approaching
$b_*,k-\Delta_0$ from below. It fixes $1$, preserves orders
and initials of wild character quotients, and commutes with
twists bounded strictly below $b_*$.

For $Q=\epsilon Q$, including sums and unramified orbits,
$C(Q,V)$ and the determinant change on $Q$ are trivial if
$b_*>H-\beta R$. Under
\begin{equation}\label{sq:exterior}
           2b_*+2(H-H_0)>H-\beta R,
\end{equation}
$x\mapsto C(Q,x)/C(Q,1)$ is multiplicative through Swan
conductor $H_0$ for $Q$ through $H$. Both conclusions hold
with the arguments interchanged.
\end{proposition}

\begin{proof}
In the formal calculation allow degrees zero and one also,
using the stronger order inequalities
\begin{equation}\label{sq:affine-orders}
        0\le r\le i+1,\qquad
             \nu(h_r)\ge(r-1)R+ik
\end{equation}
in positive level $i$. These bounds are closed under
\eqref{sq:bracket}. They give gain at least $ib_*$
at weight $H$, and $i(k-\Delta_0)$ at weight $H_0$.
Use $b$ just less than $b_*$ and retain levels
through $\lfloor H/b\rfloor$. A constant $h$ in
the polynomial adds the character $g\mapsto[hDg]$
with coefficient $-\partial h$ where needed.
Changes of gain greater than $H$ are invisible even
after translation by a character of Swan at most $R$.

The action $\Sigma$ is a motion of degree one.
Use the path $\tau_s(t)=t(1+s v_0)$ with generator
\[
        u_s(t)Y,\qquad
        u_s=(\dot\tau_s/\tau_s)\circ\tau_s^{-1}.
\]
At level $i$ it has time degree $i-1$ and order
$\ge ik$, by composition of series. Indeed evaluate
a line on $g(\tau_s(t))/g(t)$ by the logarithm,
valid since $pk>H$. Differentiation through the
retained levels and change to the current coordinate
give the phase velocity $\operatorname{ct}(c_s u_s Dg)$,
with $c_s$ the current coefficient. Terms discarded
in differentiating contain at least $p$ factors of
order $\ge k$ before pairing. Integration therefore
recovers the action also on a prime.

Write $T$ for translation by $\delta_0$, and take
$c=-\partial A$ for a reduced Artin--Schreier
representative $A$ in the convention $\delta_0(g)=[A Dg]$.
This is a coefficient at the needed grades by
integration by parts and $pb>R$. Conjugation
$T^{-1}\exp(G)T$ gives the polynomial $G(t,Y+c)$,
by both equations in \eqref{sq:line}. This change
respects \eqref{sq:affine-orders}. Write the action
currently being conjugated as $T U$ with $U$ of
positive level, initially $\Sigma$. In level $i$
its logarithm has degree at most $i$. This remains
true after conjugation, since the new second factor is
\[
           \exp(-G(t,Y+c))\,U\,\exp(G(t,Y)).
\]
Indeed the terms of degree at most $i$ at each level
$i$ form an ideal for \eqref{sq:bracket}, and the
outside factors are inverse in the quotient.
If all levels before $i$ are constant, solve for
the level-$i$ term $P$ of the logarithm
\[
        G(t,Y+c)-G(t,Y)=P(t,Y)\pmod{\text{constants}},
\]
using just degrees $2$ through $i+1$. Solve in
decreasing degree. The multiplier at degree $j-1$
from degree $j$ is $jc$, with $j<p$. Division by
$c$ gains exactly $R$, and all lower terms of the
difference respect the bounds. Conjugating by this
$\exp G$ at level $i$ removes the nonconstant terms
there and does not change preceding levels.
The residual constants commute and add to $\delta_0$
a character of exponent dividing $p$ and Swan at
most $\max(0,R-k)$, trivial even on a prime if $R<k$.
The result is $\epsilon$. The product of the
conjugating operations is $\mathcal S$, realized
by Proposition~\ref{sq:operation}. This proves the
identity on lines. The same formal operations at
weight $H_0$ give the same line action, and thus
the same action in all the ranks by uniqueness.
On tame fields use the lift of the substitution
with positive gain, obtained by extracting the
tame root, and transport the generators as in
\S\ref{sq:descent}.

For the identity in higher rank compare the determinant
and simultaneous disjoint pair changes on the two sides.
They are equal by the signed line calculation. Indeed
translation preserves agreement of the data at $v$ by
the binomial rule and leaves pair factors unchanged.
Substitution preserves the data equivalence by change
of variable on coefficients, and its effect on a
pair is a change of additive scale, hence depends
only on the determinants. Each $\mathcal S$ uses
\eqref{sq:det} and \eqref{sq:pair}. Thus both changes
can be evaluated on signed lines, where the identity
has been proved including on primes. Test against
all smaller images on all tame fields. They fill
the interval and agree in the two constructions
by induction on degree. Theorem~\ref{rec:bounded}
proves the claim, and unramified induction gives
it also on orbits. The same proof works for
commutation with a twist of order $<b$ by
\eqref{sq:line}, since all its needed coefficients
are zero.

Let $L/I$ be cut out by $\epsilon$. Invariance gives
$Q$ as a sum of inductions from $L$. For a fixed
irreducible summand use cyclic Clifford theory,
and for an orbit of length $p$ induce the restriction
of one member. In Brauer expressions from $L$
for these inductions every trace to $I$ gains
at least $\beta R$ by the different. Hence
\[
             \operatorname{pole}(M_a(Q))\le aH-\beta R
               \quad(a>0),\qquad p\mid\dim Q.
\]
To apply this estimate the descriptions need only
be taken on a quotient killed above $H$, as follows
from the subgroup rule since $R\le H$. The bound
also holds for sums after residue trace on orbits.

Expand \eqref{sq:pair} by \eqref{sq:evolve}. Each
term at total level $i$ contains one initial moment
of each entry with indices $a,j$ of sum at most
$i+1$, allowing derivatives. The terms with $a=0$
vanish. If the second entry has slope at most
$H_0$ the pole is bounded by
\[
                      H-ib-\beta R-j(H-H_0).
\]
Indeed each insertion for an index $d>0$ raises
it to $d+r-1$ and gains $(r-1)H$ in coefficient
order in addition to the level gain. Differentiation
does not increase the pole. In the scale correction
the varying determinant has multiplier $\dim Q$,
and the other determinant change satisfies the
same estimate with $j=0$. This gives full vanishing
under the first inequality, also taking $H_0=H$.
For \eqref{sq:exterior} shrink the margin on $b$
as needed. Terms with $j\ge2$ have $i\ge2$ and
vanish. For a line the terms with $j=0$ disappear
after division by the value at $1$, and the terms
with $j=1$ are additive in its logarithmic coefficient
and derivatives. Such coefficients add in the
required precision. This proves the assertion at
every scale and in both orders.
\end{proof}

\begin{proposition}[Compatibility with a cyclic step]\label{sq:vertical}
Use Proposition~\ref{sq:motion} through $H_0$.
For a cyclic extension $I'/I$ of degree $p$ and
break $f$ put $w=\beta f$. Suppose that
\[
\begin{gathered}
 f<\min(k,R,k-\Delta_0-w),\qquad p(k-\Delta_0-w)>H_0,\\
 \min(R-w,k-\Delta_0-w)>(H_0-w)/(p-2).
\end{gathered}
\]
Use $I$ units on both fields. Let the substitution
on $I'$ have relative displacement of grade $k-w$,
compatible with $\sigma$ through relative grade
$H_0$ in the image of $t$. The operation at
$H_0-w,R-w,k-w$ on $I'$ may then be chosen with
$\delta_0|_{I'},\epsilon|_{I'}$ and compatible with
induction and restriction.
\end{proposition}
\begin{proof}
Write $t=T(r)$ with $r$ a prime of $I'$ and
$a=D_r t$. Transport the polynomials in the proof of
Proposition~\ref{sq:motion} by $Y\mapsto Y/a$.
In \eqref{sq:bracket} the two terms from differentiating
$a$ cancel and $\partial_r=a\partial$ on the image of
$I$. In \eqref{sq:affine-orders} the primed bounds
hold with surplus $(i-1)w$. Shifting by the
translation coefficient commutes with transport,
since the restricted Artin--Schreier function
has coefficient $ac$. For constants the substitution
on this function is restriction. Formal terms discarded
at $H_0$ are still invisible at $H_0-w$, since replacing
a coefficient of pole $H_0$ by a primed coefficient
divided by $a$ respects this bound.

The degree-one term requires the argument action
itself. Solve
\[
    T(\rho_s(r))=\tau_s(T(r)),\qquad
        \rho_s/r=1+\sum_{i\ge1}s^i z_i,\quad
                  \nu(z_i)\ge i(k-w),
\]
through relative grade $H_0$ in $T$. The linear
coefficient in $T(r(1+z))/T(r)$ is $a$ of grade $w$.
All the coefficients of powers $2,\ldots,p-1$ have
grade at least $w$, since every exponent of $T$
prime to $p$ has relative grade at least $w$ by
the first derivative. Higher powers of $z$ are
invisible by $p(k-w)>H_0$. Division by $a$ thus
gives the bounds recursively and uniqueness through
grade $H_0-w$ for the ratio. In particular at $s=1$
it is the given substitution through this grade.
Differentiating gives
\[
       (\dot\rho_s/\rho_s)\circ\rho_s^{-1}
                     =u_s(T(r))/a
\]
through the same grade, just the transported
polynomial coefficient. Realize the resulting
motions separately on both fields. Their compatibility
follows from Proposition~\ref{sq:operation} since
\eqref{sq:tiny} holds with $H_0$ and gain sufficiently
close to $k-\Delta_0$. No lift preserving the order
of $\sigma$ was required.
\end{proof}

\subsection{A character at the inducing field}\label{sq:apply}

We now work in mixed characteristic in the units of
\S\ref{ram:bounds}, with $P$ of degree $p$ and slope
one, so that $pt$ is an integer prime to $p$ in
the original units. In particular $A_P=p(p-1)$
in our units. Take a nonordinary inducing field
$K/F$ with generator $\sigma$, character $\epsilon_K$,
break $k\le x$, and put
\[
        c=S_F(P,P\epsilon_K)-A_P,\quad R=p(1-k),
        \qquad N=\max(X,R+c).
\]
Use a strict enlargement in $N$ whenever needed,
in particular to have $N>R$. In this and the
next arguments we spell out the inequalities used,
so that they apply also outside the range of
Lemma~\ref{ram:margin} when verified separately.

\begin{lemma}[The character on the inducing field]\label{sq:center}
Assume $c<pk$. There is a line $Z$ of Swan $R+k$
over $K$ with
\[
  U=\Ind_{K/F} Z,\quad A_U=A_P,\quad
  a_P(U)\le N,\qquad
           \Sw_K(Z^\sigma/Z)=R .
\]
Here $U$ is totally wild and has slope one.
If $\min(R,k)>H/(p-2)$ and $v_K(p)>H\ge R$,
the character $Z^\sigma/Z$ has order $p$.
\end{lemma}
\begin{proof}
The restriction $P_K$ has slope $p-(p-1)k=R+k$.
The adjoint computation in Lemma~\ref{ram:blocks}
gives
\[
             A_{P_K}=(p-1)(pR+c)
\]
even on a sum. If totally wild, removal of a minimizing
line gives slope $(pR+c)/p<R+k$ by Lemma~\ref{rk:cut}.
Take this line for $Z$, necessarily of Swan $R+k$.
In the other cases of Lemma~\ref{ram:blocks}, $c=0$
since the $p$ distinct wild types give the self twist
on wild inertia. Over the splitting unramified field
the $p$ lines have equal mutual distance by conjugacy
and the ultrametric, hence distance $R$ by the adjoint.
Take one of the lines if defined over $K$. Otherwise
their common wild restriction strictly past $R$ is
Frobenius invariant. Lemma~\ref{rec:fixed} in degree
one gives an invariant wild class continuing this
restriction, using any integral bound at least $R+k$
in integral units. Extend this class to $K$ by
\S\ref{count:low}. This gives $Z$ of Swan $R+k$ with
all distances at most $R$ to the given lines.
In both cases induction has slope one, by the subgroup
rule since $R+k>k$. The denominator of $t$ forces
total wildness in degree $p$. Lemma~\ref{rk:cut}
with the trivial test gives $A_U=p(p-1)$.
Hence the mutual distance of the conjugates of
$Z$ is $R$ by \eqref{ram:reverse-order} or its
first Mackey sum. Moreover
\[
       S_F(P,U)=S_K(P_K,Z)+p(p-1)k
                 \le pR+c+p(p-1)k ,
\]
giving the required bound at $P$.

The character $\delta_0=Z^\sigma/Z$ kills $F^\times$.
For $g\in K^\times$ set $z_j=(\sigma-1)^jg/g$
with $\sigma-1$ acting additively. We have
$\nu(z_j)\ge jk$ by the ramification inequality.
In the product
\[
       \frac{\Nr_{K/F}g}{g^p}
        =\prod_{i=0}^{p-1}\left(1+\sum_{j=1}^{p-1}
                                      \binom ij z_j\right)
\]
give $z_j$ weight $j$. Modulo $p$ every nonconstant
term of weight $<p-1$ vanishes. Indeed take the
logarithm through these weights and sum polynomials
of degree $<p-1$ in $i$, then exponentiate.
Since $(p-1)k>R$ and $v_K(p)>R$, the ratio has
relative difference from one of grade greater than
$R$. This shows $\delta_0(g)^p=1$ also on a prime.
The Swan conductor is positive.
\end{proof}

Choose $T>N$, and put
\[
 h=R+(T-R)/p,\qquad h_0=R+(N-R)/p,\qquad
           \Delta=h-R,\quad \Delta_0=h_0-R.
\]
Suppose \eqref{ram:basic}, \eqref{ram:real} and
\eqref{ram:vertical} hold with strict surplus for the
chosen $f$. Identify the digits of $K$ through $h$
with those of a Laurent field $I$ by a choice of prime,
possible since $h\le T<pE=v_K(p)$. As usual first
make the integral grid sufficiently fine and use
a length strictly larger than the given bound.
Use the comparison of \S\ref{tr:sec} with the additive
character corresponding to the trace character over $K$,
including its full window from Lemma~\ref{tr:eps}.
Denote this transport by $\mathcal D_K$.

\begin{lemma}[Conversion on the inducing field]
After division by $Z$ the map \eqref{sq:convert} is
bijective through $h$ and converts conjugation into
multiplication by $\epsilon$. It preserves pair factors
through $h_0$, with quotient \eqref{sq:invariant} through $h$.
\end{lemma}
\begin{proof}
In these digits $\sigma$ operates by substitution
of arguments with displacement $k$ if visible, and
otherwise acts trivially through $h$. In the latter
case one may choose a term at $k$ in the extension
of the substitution. This follows on the Weil quotient
from functoriality for triples, with the convention
on local reciprocity fixed by characters.

Apply Proposition~\ref{sq:motion} to the transported
$\delta_0=Z^\sigma/Z$ of Lemma~\ref{sq:center}
and put
\begin{equation}\label{sq:convert}
 \mathcal C_K(C)=\mathcal S^{-1}\mathcal D_K(C/Z),
       \qquad L/I\ \text{cut out by }\epsilon .
\end{equation}
This is a bijection in the slope interval through $h$
after division by $Z$, including the orders of all
pairs of characters, their initials, $p$-primary
characters in the divided coordinate, and tame
translations. Indeed the correction on characters
in \eqref{sq:line} has exponent dividing $p$ even
at the prime. The action by conjugation goes to
multiplication by $\epsilon$. Hence every $Y_K$
in range goes to an invariant object.
Through $h_0$ we have \eqref{ram:fixedpair} in
both orders with arbitrary ranks, since
$k-\Delta_0>\Delta_0+R/p$ by \eqref{ram:vertical}.
Through $h$ the exact quotient of the physical
pair by the converted pair is \eqref{sq:invariant}
at the two converted arguments. In particular the
same full identity holds there if $k-\Delta>
\Delta+R/p$. For a varying converted line through
$h_0$ the normalized quotient is multiplicative
if $2(k-\Delta)+2(h-h_0)>\Delta+R/p$. These are
consequences of Proposition~\ref{sq:motion} at
the transported scale. The conclusions include
all needed coincidences of wild restrictions.
\end{proof}

\subsection{The two orders after a change of field}

We use the hypotheses on the lower
tables, inverse assignments and unequal degrees of
Corollary~\ref{cyc:higher}, with $m=p^a$, $a\ge2$,
on all the fields in question. Write $M$ for the
projected field at $U$. Use projection on the split
partners followed by the inverse correspondence
through degree $m/p$, and assume an identification
of shifts $L\to M$ through $N$, with the additive
characters, tame compatibilities and strict surplus.
Write $\mathcal B_F$ for the resulting map to
representations over $L$. We require on characters
\begin{equation}\label{sq:unprimed}
       \mathcal B_F(\Ind_{K/F}y)=\mathcal C_K(y)_L
             \qquad(\Sw_K(y/Z)\le h_0).
\end{equation}
The construction of the shift and \eqref{sq:unprimed}
is given in Proposition~\ref{rev:comparison}. In the next proposition
it is only the unprimed data that are assumed.

Let $A/F$ be totally ramified cyclic of degree $p$ at $f$.

Write $q'=p(q-w)$, $w=\beta f$, for
$q=k,R,N,h_0$.
We allow sums and unramified orbits
as in Lemma~\ref{ram:blocks}.

\begin{proposition}[The two orders of induction]\label{sq:horizontal}
Under \eqref{sq:convert} and \eqref{sq:unprimed} there are
corresponding fields $I'/I$, $L'=LI'$ and compatible maps
$\mathcal C_{KA}$ through $h_0'$ and $\mathcal B_A$ through
$N'$ at $U_A$ such that
\begin{enumerate}
\item the lower maps commute with the operations on $KA/K$
and $I'/I$, and the upper maps identify induction for $A/F$
and $L'/L$ through output degree $m$ on the original side
and restriction through input degree $m/p$,
\item induction from $K/F$ and $KA/A$ corresponds to
restriction to $L$ and $L'$ through output degree $m$,
respectively, with the reverse identities through $m/p$,
\item the extra comparisons over $A$ in
Corollary~\ref{ram:reversal} for $Y_A$ of degree $m$ imply
\eqref{ram:primed} and \eqref{ram:lower}.
\end{enumerate}
For fixed original data, distinct early wild character
directions over $F$ give distinct $I'/I$.
\end{proposition}

\begin{proof}
For the primed assertion in (ii) only the interval through $N'$
with a small surplus is needed. The two identities are
\[
 \mathcal B_F(\Ind_{K/F} C)=\mathcal C_K(C)_L,\qquad
 \mathcal B_A(\Ind_{KA/A} C')=\mathcal C_{KA}(C')_{L'}.
\]
Over $F$ and $K$, \eqref{ram:reverse-order} gives
the correspondence of the intervals at $U$ and
$Z$, also on the additional forms of output.
Use open bounds slightly larger than the closed
working bounds. The degree on the first side is
divisible by $p$ since $2N<p$ and $B_U=p$.
Theorem~\ref{proj:main} gives bijectivity and
\eqref{ram:target} as in Corollary~\ref{cyc:higher}.
The smaller inverse is applied only through degree
$m/p$. In particular the arithmetic pair comparison
holds for $\mathcal B_F$ in unequal degrees and all
degrees through $m/p$. All the tame tests are present
by \S\ref{ram:tests}, with the shorter comparison
length on the subgroup as in \S\ref{tr:sec}.
Use \eqref{ram:fixedpair} just proved and
\eqref{sq:unprimed}. Corollary~\ref{ram:reversal}
gives the first induction and reverse restriction
in (ii) to the stated degrees.

Let $\theta$ cut out $A/F$. Since $f<\min(k,R)$,
its restriction $\theta_K$ has the same break
and $KA/K$ is totally ramified of degree $p$.
Let $I'/I$ correspond to this extension by
\S\ref{tr:sec}. Its kernel character is
$\mathcal D_K(\theta_K)$, fixed by $\mathcal S$
since $f<k-\Delta_0$. This break is distinct from
$R$, so the compositum with $L$ is totally ramified
of degree $p^2$. The breaks of $L'/I'$ and $KA/A$
are $R'$ and $k'$ by \eqref{ram:psi}. The breaks
of $KA/K$ and $L'/L$ are $f$. In particular
$U_A=\Ind_{KA/A}Z_{KA}$ with conjugate order $R'$.
Distinct wild directions remain distinct after
restriction to $K$ since $f<k$ and no nonzero
power of $\epsilon_K$ has break at most $f$.

Use the triple of $I'$ from the comparison on $I$
through $h_0$ with surplus. It identifies the
digits of $KA$ through $h_0'$ with surplus and the
additive characters by trace. In the measurement
on $I$, the longer representative in \S\ref{tr:sec}
identifies the embedded prime of $K$ with that of
$I$ through relative grade $h_0$. The action of
the generator fixing $A$ on a prime of $KA$,
of relative displacement $k-w$, therefore gives
a substitution compatible through grade $h_0$
on the embedded prime. Indeed one can compute this
identity first with the physical digits in the
longer representative, since $v_K(p)>h_0$.
Changing the extension prime past relative grade
$h_0-w$ changes the image of the ground prime
only past $h_0$ by the expansion in the proof of
Proposition~\ref{sq:vertical}. The same proof
works when the action through these lengths is
trivial. The translating character is the actual
restriction of $\delta_0$, by norm compatibility.
Thus \eqref{ram:vertical} and Proposition~\ref{sq:vertical}
give the simultaneous choice of operation on $I'$.
Use \eqref{sq:convert} with $Z_{KA}$ and this operation
for $\mathcal C_{KA}$. The two lower maps now commute
with restriction and induction, the common line
being removed by the projection formula. The primed
invariant pair assertion follows from
$k-\Delta_0-w>\Delta_0+(R-w)/p$.

For the upper maps apply Theorem~\ref{cyc:main}
to $A/F$ at $U$. By the proof of Lemma~\ref{ram:square},
$U_A$ is totally wild and the twist distance is $f$.
The two cuts are $p$ and $p^2-(p^2-1)f$, so that
\eqref{cyc:range} follows from $2N<p(1-f)$.
The kernel is generated in the $M$ coordinate
by the label of $U\theta$, because restriction
kills this twist, the label is nontrivial and
the kernel has size $p$. Under the shift to $L$
this label is
\[
     \mathcal C_K(Z\theta_K)_L
              =\mathcal D_K(\theta_K)_L
\]
by \eqref{sq:unprimed}. Thus the new extension is
$L'/L$ under the truncated comparison of that shift.
Its functorial length gives $N'=pN-(p-1)f$ with
surplus, including the trace additive character by
Lemma~\ref{tr:eps}. Use the resulting identification
on the projected field at $U_A$. This defines
$\mathcal B_A$ and gives (i) by Corollary~\ref{cyc:higher}.
It sends $U_A$ to $1$, since $\mathcal B_F(U)=1$.

For a character $y$ over $KA$ with
$\Sw_{KA}(y/Z_{KA})\le h_0'$, the two orders of
induction now give \eqref{ram:orbit}. More explicitly
the route by $A$ uses (i) on a degree-$p$ entry,
and that by $K$ uses (i) on a character followed
by the first induction of (ii) on a degree-$p$
entry. The output degree is $p^2$ in each case.
At $m=p^2$ only tests of physical degree $p$ are
used for the last induction by Proposition~\ref{ram:order}
and Lemma~\ref{ram:reverse}. Split outputs and
transitive orbits use the same calculations there.
No equal comparison in degree $p^2$ over $F$ is
required at this stage.

Check the tame translations in \S\ref{ram:apply}.
Every tame character on $KA$ is the restriction
of one on $A$, since the norm has valuation degree
one and acts by $p$-th power on residues.
The corresponding translation on induced labels
is independent of the input by \eqref{proj:twist}
and the lower table. Its value is determined by
taking $y=Z_{KA}$ and twisting it, since the restriction
to $L'$ of a tame character of $I'$ is fixed by
$\Gal(L'/L)$ and the orbit identity holds there.
This gives exactly the required tame rule. In
particular this argument also identifies the
unramified parameter.

We have verified all the hypotheses of
\S\ref{ram:apply} with $R',N',h_0'$ after restoring
integral indices. For the one extra order slightly
past $N'$ use the same lower change through $h_0'$
with surplus and the upper comparison in degree $p$.
Such surplus is fixed before constructing the shifts.
The choice of the two integer orders and the residue
size, and the uniqueness of the resulting power on
all tame fields, are as at the end of \S\ref{ram:apply}.
Proposition~\ref{ram:coherent} gives the character
identity over $A$ after a single conjugation over
$L$. This adjustment preserves (i), also on the
additive character. Corollary~\ref{ram:reversal}
now proves (ii) over $A$ and gives \eqref{ram:primed}
under the extra comparisons in (iii). The assertion
\eqref{ram:lower} was proved in (i) without those
comparisons. When applying Proposition~\ref{ram:decrease}
to obtain them, the normalized slope bound after
restriction is $p-(p-1)f$. Indeed $U_A$ has that
slope and $N'<B_{U_A}$, so a higher slope in its
ball is excluded by comparison with the trivial
line and Lemma~\ref{ram:metric}. Thus one may use
the induction for a distinguished source of smaller
integer whenever its hypotheses hold.
\end{proof}

\section{The comparison at a reference of degree \texorpdfstring{$p$}{p}}
\label{rev:rank}

Retain the hypotheses on $p$ and the lower and strict
correspondences of \S\ref{ord:sec}, in mixed characteristic.
Use the notation of \S\ref{ram:bounds}. We take a reference
$P$ of degree $p$ of slope $t$ with $pt$ prime to $p$.
For the estimates take $t=1$. As before, in a formula
involving a grade, a conductor, or divisibility, use integral
field units. Thus the notation $p$ for the cut of $P$ in
the estimates means $pt$ on the original field.

\subsection{The comparison on the inducing subgroups}

\begin{definition}[Ranges for the comparison]
Let $K/F$ be a totally ramified cyclic inducing field of
degree $p$, break $k$, with $2X\ge p-(p-1)k$. Use the
line $Z$, its induction $U$, and $R,N$ of
\S\ref{sq:affine} and Lemma~\ref{sq:center}. In particular
\[
   R=p(1-k),\qquad
    A_U=A_P=p(p-1),\qquad
    \Sw_K(Z^\sigma/Z)=R\quad(1\ne\sigma\in\Gal(K/F)).
\]
We allow strict enlargements in $N$ and use $a(v)$ as in
\S\ref{rev:sec}. Put $h_0=a(N)$, $h=a(T)$ with $T>N$,
$\Delta=h-R$ and $\Delta_0=h_0-R$. We will use the following
conditions, where $E=v_F(p)/t$ in normalized units.
\begin{align}
  2N&<p,\qquad T<\min(p,pE),&
  \min(R,k-\Delta)&>h/(p-2),\label{rev:bound}\\
  k-\Delta_0&>h_0-\beta R .&&\nonumber
\end{align}
In addition, use one of the following ranges.
\begin{enumerate}
\item $N<2R$, $T>2N-R$, $2T<p$,
$k-\Delta>h-\beta R$.
\item $T>2N$ and $2(k-\Delta)+2(h-h_0)>h-\beta R$.
\end{enumerate}
\end{definition}

Let $I$ be the Laurent field of the digits of $K$ and use the
conversion $\mathcal C_K$ given by division by $Z$, the
comparison of triples, and $\mathcal S^{-1}$ from
Proposition~\ref{sq:motion}. Write $L/I$ for the cyclic extension cut out by $\epsilon$ there.

\begin{lemma}[Induction of a line]
For each line $C$ in the indicated set the conjugates of $C$
map to the $\epsilon$-orbit of $\mathcal C_K(C)$.
The induction of $C$ is totally wild.
\end{lemma}
\begin{proof}
The orbit assertion follows from Proposition~\ref{sq:motion}.
The $p$ conjugates are distinct on wild inertia since the line changes preserve
distances and $\epsilon$ has order $R$ in the Swan filtration.
\end{proof}

Let $M$ be the field of the split presentation of the partner
of $U$. Write $\Phi_U$ for projection at $U$ followed by
the lower inverse. On $I$ use the transferred additive
character from $\psi_F\circ\Tr_{K/F}$, and on $L$ use its
trace. Its conductor in integral grades is
\[
          1-p(p-1)k-(p-1)R=1-A_U .
\]
This is also the conductor of the projected character on
$M$. Both fields have absolute ramification index greater
than $T$.

\begin{proposition}[Comparison of shifts]\label{rev:comparison}
Under these conditions there is a comparison of shifts
$U_0:L\to M$ below $N$ with the additive characters and
all tame extensions, such that for each line $C$ over $K$
with $\Sw_K(C/Z)<h_0$,
\begin{equation}\label{rev:line}
        \Phi_U(\Ind_{K/F}C)\circ U_0
                         =\mathcal C_K(C)\circ\Nr_{L/I}.
\end{equation}
\end{proposition}
\begin{proof}
Put $x=\mathcal C_K(C)$ and $y=\beta_x$.
The order at $U$ of $\Ind_{K/F}C$ is
\[
             \sum_{i=0}^{p-1}\Sw_I(x/\epsilon^i)-(p-1)R
                    =\Sw_L y .
\]
The first equality with the order follows by Mackey,
the common distances on lines and subtraction of the
adjoint, and the second by cyclic induction. The result
is $<N$, including for $\Sw x\le R$. The projected
character $g(y)=\Phi_U(\Ind_{K/F}C)$ is therefore defined
and the assignment on $G$ is well defined and injective,
by the character fibers of induction. It takes $1$ to
$1$. For two such inductions restrict the first over
$K$ and use adjunction. Its image on $I$ is the sum
of the $\epsilon^i x$. Proposition~\ref{sq:motion} at
$h_0$ gives the invariant comparison with the second line
at the actual scale. Thus
\[
       \gamma_M(g(y)/g(y'))=\gamma_L(y/y') .
\]
In this argument the factor on $M$ uses only the full
comparison in degree $p$ and Theorem~\ref{proj:main}.

All tame translations come from $F$ by total ramification
and the $p$-power degrees. On both sides they correspond
to restriction and thus have the same unramified prime
value. For a $p$-primary $y$ take a $p$-primary $x$,
since the kernel has order $p$. Then $C/Z$ is $p$-primary
by the character calculation in \S\ref{sq:change}.
By transfer of determinants and \eqref{proj:center},
$g(y)|_{F^\times}=(C/Z)|_{F^\times}$. This proves
the assertion on $g(y)$ since the residue field is
unchanged and a prime to the $p$-th power is a ground
prime times a unit. The simultaneous construction and
Mackey give compatibility with tame extension. In
particular the initial identifications for the two fields
are those dual to the preceding tame translations.
Explicitly on residues the map from $L$ to $M$ is
the $p$-th power, the norm from $L$ having one more
factor $p$ in the total degree. On a prime use the
initial determined by the same tame norms. For a ground
tame root equation the two transported initial equations
therefore correspond by raising the root to the $p$-th
power. Since the tame degree is prime to $p$, this
identifies the same testing extensions.

Take a line $\xi$ of order $n=R+j$ on $M$ with
$p\nmid j$, $R<n<N$. Its inverse $Y$ at $U$ has
degree $p$. On restriction to $K$ and division by $Z$
its mean slope is $a(n)$, by the Swan induction formula
applied to $Y\otimes U^\vee$. If the restriction split
after unramified extension, the individual slopes would
all be equal to this mean. Indeed the lines by which
the conjugates differ in the reference have order $R$
and the mean exceeds $R$. This is impossible since
$a(n)$ is nonintegral. The converted entry $Q$ is
therefore totally wild of degree $p$, slope $a(n)$,
and satisfies $\epsilon Q=Q$. Thus $Q=\Ind_{L/I}\eta$
with $\Sw\eta=n$ by Clifford theory and cyclic induction.
Comparing $Y$ with $\Ind_{K/F}C$ gives
\eqref{rev:mate} by the same invariant identity at $h_0$.
The construction of $Q$ and Mackey on a tame extension
show that the same mate works after norm pullback, with
all new tests.

In range~\textup{(i)} take an auxiliary order as in
\eqref{rev:short} below $T$ on a fine grid. Its existence
follows from $N<2R$. The inverse at this order exists
since $2T<p$. Repeat the calculation of $Q$ with the
full invariant identity at $h$. This supplies the
additional comparison in Proposition~\ref{rev:shift}(ii).

In range~\textup{(ii)} take an odd integral $n$ with
$2N<n<T$, $p\nmid n-R$. Here use the split tests of the
proof of \eqref{cyc:high} at $U$, with monic $f-H$
for the reference monic $f$ and all values $H(\Gamma)$
of valuation $-A_U-n$. The current hypothesis is $n<p$,
so the depth is strictly below the last proper depth.
The half condition on $n$ is not needed to construct
these tests. Take their inverses $Y$ by the degree-$p$
table. The same mean calculation gives $Q=\Ind_{L/I}\eta$
of slope $a(n)$ on $I$ with $\Sw_L\eta=n$.
By the variation preceding \eqref{cyc:high} the ratio
of the factors against $\Ind_{K/F} C$ and $U$ is
evaluation of $g(y)$ on the prescribed shell, up to
the fixed sign in the argument. On the other side
adjunction and \eqref{sq:invariant} give the ratio
\[
            \frac{\gamma_L(\eta/y)}{\gamma_L(\eta)}
                     \frac{C(Q,x)}{C(Q,1)} .
\]
The first term is multiplicative in $y$ by $2N<n$.
The second is multiplicative in $x$ by \eqref{sq:exterior}.
The product is constant on the fibers $x\epsilon^i$ by
the physical inductions, hence is multiplicative in $y$.
Since $p\nmid A_U+n$, Proposition~\ref{rev:shift}(i)
applies. In either case that proposition proves
\eqref{rev:line}.
\end{proof}

\subsection{The range of the two directions}

Choose one of the two entries as distinguished and let
$t$ be its slope after removal of a minimizing character.
At the present degree $m$ suppose the comparison against
every opponent over every base known for smaller integers
$i_F$ of \S\ref{ram:decrease-sec} on the distinguished
entry. Suppose both entries have order at most $X$ at $P$
as in \S\ref{ram:bounds}, with the common twist removed.
The first and last projective breaks of $P$ in these
units are $\kappa,1-\kappa/p$ by \eqref{rf:prod}.
In particular $\kappa\le p/(p+1)$. Assume $X>p/(p+1)$,
$X\le4.4$ and $1-X/p<\kappa$, and put $\delta=1-X/p$.
Thus the order $X$ corresponds to $x=1-\delta/p$.
The entries are scalar strictly beyond $x$ and their
inducing breaks are $\le x$.

\begin{theorem}[Two directions]\label{rev:small}
If $X<L_p=p(p-3)/(4(p-2))$, the
full pair comparison holds. This includes $m=p^2$ and $X\le2$.
\end{theorem}
\begin{proof}
For $E\ge1$ use Theorem~\ref{bc:half}. Otherwise
$i_F>0$ and $E\ge\beta\kappa>\beta(1-4.4/p)>1/2$.
Work after a common preparation for the cyclic inducing
steps. First use \eqref{ram:ordinary} on each step where
it holds. These steps have precisely the comparison of
\S\ref{ord:sec}. In particular if both are ordinary
Proposition~\ref{ord:pair} suffices.

For every other step take $N$ and $T$ from
Lemma~\ref{ram:margin} with the indicated open
enlargements. That lemma gives \eqref{rev:bound}
and either \textup{(i)} or \textup{(ii)}. Choose the
auxiliary fields $A$ with $1/2000<f<1/1000$ as in
Lemma~\ref{ram:selection}, avoiding the finitely many
exceptional directions as there. We describe the
application of Proposition~\ref{ram:conditional}.
\begin{enumerate}
\item The maps in (i) are the projections followed by
the lower inverse. Theorem~\ref{proj:main} and
Corollary~\ref{cyc:higher} give the hypotheses on one
step, with the actual scales \eqref{cyc:scale}.
Proposition~\ref{cyc:square} gives compatibility. In the
mixed case the square at $P$ for the ordinary member
uses only $X$, by \eqref{ord:aux}, even if its break is
smaller than $f$. The resulting identity on that member
is the same in the larger sets at $P$ because one fixes
the presentations and extends the same cyclic comparison
by uniqueness modulo conjugation.
\item On a nonordinary step the bound $c\le X<pk$ gives
the required change of reference. The map $\mathcal B_F$
is projection and inverse at $U$, transported by
Proposition~\ref{rev:comparison} and Lemma~\ref{tr:eps}.
Its character induction is exactly \eqref{rev:line}.
The lower invariant identity is \eqref{sq:invariant} at
$h_0$ using \eqref{ram:vertical}. The domains agree by
\eqref{ram:reverse-order}, including for split restrictions
and unramified orbits. The vertical comparisons and the
identification after passage to $A$ are those of
Propositions~\ref{sq:vertical} and~\ref{sq:horizontal}.
In particular the two orders of induction use the first
and second assertions of Lemma~\ref{ram:reverse} in
that order. Physical degree $p^2$ occurs there as output
of induction against degree $p$. The degree-$p$ comparison
over the projected field is already available. This checks
the rank condition also when $m=p^2$. The extra generic
orders and residue size in Proposition~\ref{ram:coherent}
are supplied by refining within the strict margins.
Since $f<k$, the chosen distinct lines remain distinct
over $K$ and on the Laurent field by the comparison of
triples. Take more than $m^2$ of them on the common
preparation, keeping the first comparison fixed.
\item The comparison over $A$ for each required entry
in degree $m$ follows by Proposition~\ref{ram:decrease}.
In detail the references over $F$ have slope one after
the common twist, and a member of a working set has
normalized pair Swan at most one with the reference,
since its order is below $p$. Its slope cannot exceed
one. On $A$ use the calculation following
Proposition~\ref{ram:conditional}, giving the entire
transported set, and on a further extension use the
subgroup bound. Thus the smaller integer is available
for every specified input, regardless of the slope of
an arbitrary opponent. No condition on a new first
height enters this induction hypothesis.
\end{enumerate}
Proposition~\ref{ram:conditional} now gives the comparison.
In particular it uses the restriction at the current rank
on the earlier field only after the decrease in (iii).
Return from the preparations by Lemma~\ref{inv:return}
and the common-class comparison.
\end{proof}

\begin{corollary}[A nonordinary inducing direction]\label{rev:late}
The same calculation applies to any one nonordinary
inducing direction in the following ranges. In the last
two rows require $N\le p(X+1)/(p+1)$ before enlargement.
\[
\begin{array}{c|c|c}
   p&X& k\\ \hline
   11& X\le2.8& k>.81\\
   11& 2.8<X\le3.6& k>.868\\
   13,\ 17& X\le4.4& k>.882
\end{array}
\]
More precisely the direction supplies \eqref{ram:earlier}
in its own coordinates and all the tests against inductions
from $A$ in the corresponding sets. It suffices that both
members supply the required tests on the same smaller set
for the descent of Proposition~\ref{ram:return}.
\end{corollary}
\begin{proof}
For this assertion take $T$ just above $2N$. It suffices
to have, with strict margins,
\[
  2N<\min(p(1-f),pE),\quad
  (p-2)(1-2N/p)>\beta R+2N/p,\qquad
                  R>(\beta R+2N/p)/(p-2).
\]
Indeed $h=\beta R+T/p$, $k-\Delta=1-T/p$ and
$k-\Delta_0=1-N/p$. Inequality \eqref{sq:exterior}
at the limit is $2(1-N/p)>2N/p$. In all the ranges here
$N/p<.47$ and $h/(p-2)<.49$, so \eqref{ram:vertical}
also holds with the stated $f$.

At eleven in the first row use $R<2.09$ and
$N\le3.8$. The latter follows from the convexity bound
in Lemma~\ref{ram:margin} when $k\ge\kappa$ and
$R+k<3.09$ otherwise. Hence $pE>8.1$,
$h<2.60$ and $9(1-2N/p)>2.78$. In the second row
$R<1.452$, $pE>8.68$, $h<2.088$ and
$9(1-2N/p)\ge2.10$. In the last row $R<.118p$,
$pE>.882(p-1)$ and
\[
       h<.118(p-1)+10.8/(p+1)<(p-2)(1-10.8/(p+1))
\]
on choosing the surplus small enough. For the last test
on $R$ in every row use $R\ge1-4.4/p$.
This proves the bounds for the cited operations. The
proof of Proposition~\ref{ram:conditional} up to the
individual calculation of \eqref{ram:earlier} uses only
that direction. The comparison against the indicated
inductions follows by \eqref{ram:adj}. For the last
assertion use recognition in Proposition~\ref{ram:order}
and then \eqref{ram:primed} at the smaller integer as above.
\end{proof}

\needspace{11\baselineskip}
\part{Characters on successive coefficient fields}
\section{Contacts of coefficient fields}\label{ct:sec}
In the rest of the mixed characteristic comparison we use the
ground valuation $\nu$, extended without renormalization,
even on a compositum. Write $E=v_F(p)$ and $\pi$ for a
prime of $F$. In inequalities in which the first slope
$t$ is set equal to one, $E$ and all other grades are
divided by that slope. We distinguish the contacts of the
coefficient of a presentation from those of a prime of
its field.

\begin{definition}[Prime contacts]
For a total extension $N/F$ of degree $d$ put
\[
 \omega_N=\nu(\mathfrak D_{N/F})-1+1/d,\qquad
 \rho^N_j=\nu(x_j/x-1),\qquad
 \mathcal H_N(z)=\sum_j\min(z,\rho^N_j),\qquad
                         X_N=\mathcal H_N^{-1},
\]
where $x$ is any prime, $x_j$ runs over its conjugates,
and the identity contributes $z$.

Let $\ell_N=\omega_N+\max_{j\ne1}\rho^N_j$, the last
permutation break. We take $\mathcal H_F=X_F$ equal to
the identity, $\ell_F=\omega_F=0$.
\end{definition}

\begin{lemma}[Composition of contact functions]
The prime contacts are independent of the prime and sum to
$\omega_N$ off the identity. For a tower $L/N/F$ of total
extensions, in ground grades,
\[
 \mathcal H_L=\mathcal H_N\circ\mathcal H_{L/N}.
\]
The reciprocal slopes of $X_N$ are the orbit sizes on the embeddings.
\end{lemma}
\begin{proof}
The contacts are independent of the prime by expansion in powers of a prime
in both directions. Their sum excluding the identity is
$\omega_N$ by the derivative of the Eisenstein polynomial.

For the composition rule, work in a common Galois closure, extending the
constants first so that the closure is totally ramified.
If $H$ is a subgroup, the norm of the prime of the
closure is a prime of the fixed field. Its relative
contact at a nonidentity embedding is the sum of the
relative contacts in the corresponding coset. Indeed
evaluate the polynomial of the prime over the fixed
field at the conjugate prime and subtract its conjugate
polynomial. Each coefficient change has gain at least
the relative displacement of the norm prime, by expansion
in that prime. All nonconstant coefficients are in the
maximal ideal except the unchanged leading one, so the
constant term determines the valuation. In the coset
take a representative with maximal contact $b$. The
contacts there are the subgroup contacts truncated at
$b$, by the ultrametric and maximality at ties. The same
argument on truncating at $z$ proves the composition
identity. It also identifies $X_N$ with the subgroup
change of upper index divided by $d$, by the usual
lower numbering calculation in the closure. Thus the
reciprocals of its slopes give the orbit sizes on the
embeddings. When $d$ is a power of $p$ these sizes are
powers of $p$. Indeed wild inertia acts transitively,
since the extension is total, and its normal subgroups
in the ramification filtration have equal orbit sizes.
\end{proof}

\subsection{Two successive fields}
For a list $(b_i)$ including the value $\infty$ at the
identity write $B_b(z)=\sum_i\min(z,b_i)$. Let
$N=F[\gamma]$ and $L=F[A]$ be consecutive fields of
degrees $1<d<n$ in the polynomial construction, with
monics $Q,P$. Both extensions are total and both
degrees are powers of $p$. Suppose the coefficients have valuation
$-t$ and the cross differences have valuation $-s$,
with $nds$ integral prime to $p$. Suppose all internal
differences have valuation at least $-s$. Denote by
$W_d,W_n$ the weights of the last vectors of the reduced
bases of the two fields, with the weights of every
earlier slot unchanged. Thus
\[
        W_d+ds=W_n+ns=J_0,\qquad g=s-J_0 .
\]
The equality follows by appending powers of $Q$ of
weight $-ds$ through exponent $n/d-1$. Put
\[
  \alpha_i=\nu(A_i-A)+s,\quad
  \beta_j=\nu(\gamma_j-\gamma)+s,\quad
  w=\omega_N,\quad f=\omega_L .
\]

\begin{lemma}[Composition on the two fields]\label{ct:pair}
With $K=LN$ one has
\begin{align}
    \mathcal H_N\circ B_\alpha&=\mathcal H_L\circ B_\beta
                                        =\mathcal H_K,\label{ct:func}\\
 \sum_{i\ne1}\alpha_i&=f-g,\quad
 \sum_{j\ne1}\beta_j=w-g,\quad \omega_K=f+w-g,\label{ct:sum}\\
 r_{ij}&=\nu(A_i-A-\gamma_j+\gamma)+s
                               \ge\min(\alpha_i,\beta_j),\nonumber\\
                       \sum_{i,j\ne1}r_{ij}&=g.\label{ct:mixed}
\end{align}
In the last sum both indices are nonidentity. The full
sum at a fixed nonidentity $j$ is $\rho^N_j$, and that
at a fixed nonidentity $i$ is $\rho^L_i$.
\end{lemma}
\begin{proof}
The denominator of $s$ forces $K$ to be total of degree
$nd$ and generated by $A-\gamma$. A prime is a monomial
in $\pi,A-\gamma$ with exponent on the difference prime
to $p$. The conjugate ratios of the difference have
residue one by wild transitivity. Hence the relative
contacts of that prime are exactly the $r_{ij}$. With
one coordinate unchanged they are $\alpha_i$ or
$\beta_j$. This proves \eqref{ct:func} and the full
row and column identities by composition.
The last coefficient functional in the reduced monic
basis of $L$ is $\Tr_{L/F}(\,\cdot\,/P'(A))$ by
interpolation. Its composition with a conductor-one
character has last nontrivial grade $W_n$, by the
valuation basis. Thus $\nu(P'(A))=W_n+f$ by the
different. Similarly $\nu(Q'(\gamma))=W_d+w$.
The derivative products give the first two sums of
\eqref{ct:sum}. Transitivity of the different gives
the third, and subtracting the first two gives
\eqref{ct:mixed}.
\end{proof}

\subsection{Power series of a prime and of a coefficient}
Take a prime $y$ of a total field $L$ of degree $n$
a power of $p$. Write
\[
   \pi=F_L(y),\qquad A=A_L(y)
\]
in Teichm\"uller digits, allowing a finite negative part
for $A\ne0$. Write $C_j$ for the sum of the largest $j$
nonidentity contacts of $y$, $C_0=0$. Put $f=\omega_L$
and suppose $\nu(A_i/A-1)\ge a$ for all conjugates.
For a digit in position $i$ its excess is $i/n$ minus
the valuation of the element.

\begin{lemma}[Digits of the norm]\label{ct:digits}
Let $R=p^r\mid n$, $r\ge1$, $m'=R/p$. At positions
not divisible by $R$ the excesses of nonzero digits
of $\pi,A$ respectively are at least
\begin{equation}\label{ct:excess}
       f-C_{m'-1},\qquad
       \max(0,\min\{f-C_{m'-1},a-C_{m'}\}).
\end{equation}
\end{lemma}
\begin{proof}
Put $z_i=y_i/y-1$, $D(V)=\prod_i(V-z_i)$.
For $1\le j\le n$ the valuation of the coefficient
of $V^j$ is at least $f-C_{j-1}$, since one root
is zero. Divide
\[
            F_L(y(1+V))/\pi-1,\qquad A_L(y(1+V))/A-1
\]
by $D(V)$. Both series are integral, and division
is integral since $D$ reduces to $V^n$. The first
remainder is zero. In the second use interpolation at
the $z_i$. All derivative denominators have valuation
$f$ by transitivity. The numerator at $i\ne1$ contains
the factor $V$ and the coefficient in degree $j$ has
valuation at least $f-C_j$. The summand at the identity
vanishes. Consequently, writing $a_i,c_i$ for the
two sets of digits, for $1\le j<n$ we have
\begin{align}
 \nu\left(\sum_i [a_i]\binom ij y^i\right)
      &\ge 1+f-C_{j-1},\label{ct:hasse}\\
 \nu\left(\sum_i [c_i]\binom ij y^i\right)
      &\ge \nu(A)+\min(f-C_{j-1},a-C_j).\nonumber
\end{align}

Let $d_\pi$ be the actual first excess outside multiples
of $R$ in $F_L$, allowing infinity. In a sum of powers
$y^i$ with $R\mid i$, $i\ge b$, with integral unramified
coefficients divisible by $p$, no digit outside multiples
of $R$ occurs below $b/n+E+d_\pi$. Indeed expand those
coefficients from $\pi^E$ and substitute $F_L$. The
first new index outside the multiples costs $d_\pi$
in addition to the starting weight. A further carry
in a sum of digits again goes through a positive power
of $\pi$ and obeys the same estimate. This proves the
claim at any finite precision by successively clearing
the least position, including for negative $b$.

Take the first nonzero digit off the multiples at $i$
and $j=p^{v_p(i)}\le m'$. Then $\binom ij$ is a unit
by expansion modulo $p$, even for negative $i$. All
earlier nonzero terms have binomial coefficient divisible
by $p$. For $F_L$ their sum has no digit at $i$ by
the preceding estimate. If its valuation is below $i/n$,
\eqref{ct:hasse} already gives the desired bound.
Otherwise the digit at $i$ survives and gives the same
bound. Thus $d_\pi\ge f-C_{m'-1}$. In $A_L$ we need
consider only an excess below this bound. The same
argument with the second estimate of \eqref{ct:hasse}
proves \eqref{ct:excess}.
\end{proof}

\subsection{A disk and its prime}
Return to Lemma~\ref{ct:pair}. Take
\[
    0<\delta<J_0,\quad J=J_0-\delta,\quad
       s'=s-\delta/n,\quad a=t-s',\quad
       g'=s'-J,\quad Z=\mathcal H_N(\delta),\quad c=Z/n .
\]
Assume $\nu(A_i-A)\ge-s'$ for all $i$. Write
$\mathcal D=\{S:\nu(S-A)\ge-s'\}$, taken in an
algebraic closure with the extended valuation.
Choose a prime $y=y(A)$ of $L$ given by a monomial
in $\pi,Q(A)$, the exponent on $Q(A)$ being prime to
$p$ by the denominator of $ds$.

\begin{lemma}[The bound on a disk]\label{ct:disk}
Throughout $\mathcal D$ one has
\begin{align}
 \nu(y(S)/y-1)&\ge c=B_\beta(\delta/n),&
       \mathcal H_L(c)&=Z,\label{ct:prime}\\
 \nu(\pi-F_L(y(S)))&\ge1+Z,&
 \nu(S-A_L(y(S)))&\ge-t+\max(0,\min(Z,a-\Lambda)),
                                                    \label{ct:series}
\end{align}
where $\Lambda=f-(n-1)c\ge0$. Moreover
\begin{equation}\label{ct:ineq}
                    Z-c\le g'.
\end{equation}
If $\delta\ge\max_{j\ne1}\rho^N_j$, then
\begin{equation}\label{ct:eq}
       w-g=w/n,\qquad Z=\delta+w,\qquad
                      Z-c=g',\qquad \Lambda=f-g'.
\end{equation}
\end{lemma}
\begin{proof}
Give $V$ Gauss weight $-s'$. The positive Hasse
coefficients of $Q(A+V)$ are evaluations of polynomials
of degree $<d$ and hence have the valuations of the
corresponding coefficients at $\gamma$ by the unchanged
basis. Thus $Q(A+V)-Q(A)$ has Gauss weight
$-ds+B_\beta(\delta/n)$ by factoring $Q(\gamma+V)$.
This positive relative gain persists in the monomial
$y(A+V)$. Since $B_\alpha(\delta/n)=\delta$,
\eqref{ct:func} gives
$\mathcal H_L(B_\beta(\delta/n))=Z$. Every conjugate
of $A$ is in the disk. Consequently all nonidentity
prime contacts are at least $B_\beta(\delta/n)$ and
$\mathcal H_L$ has slope $n$ up to this argument.
This proves \eqref{ct:prime} and
\[
                  C_j\le jc+\Lambda\quad(0\le j<n).
\]
Use \eqref{ct:hasse} with the gain $c$ in the argument.
For $1\le j<n$ the gains are at least $nc$ and
$\min(nc,a-\Lambda)$ respectively. At $j\ge n$ use
integrality after dividing by the initial value.
Comparison with $S$ gives \eqref{ct:series}.

For \eqref{ct:ineq}, \eqref{ct:mixed} gives
\[
        (n-1)\sum_{j\ne1}\min(\delta/n,\beta_j)\le g.
\]
Add $(1-1/n)\delta$. Under the premise of \eqref{ct:eq}
each $\beta_j$ with $j\ne1$ is at most $\delta/n$.
Indeed if greater, its full column would have sum
$>\delta$. For a strict inequality in the other direction
all $n$ terms are equal to $\beta_j$, and at equality
the column bound forces this again. Thus
$\rho^N_j=n\beta_j$. Sum and use \eqref{ct:sum}.
This proves all the identities.
\end{proof}

\begin{corollary}[Precision on the disk]
With $pR\mid n$, $m'=R/p$, we can take
the following bounds in Lemma~\ref{ct:digits}, the second
one on $\pi$ for divisibility by $pR$:
\[
   h=(n-m')c,\qquad h_+=(n-R)c,\qquad
      \nu_0=\max(0,\min\{h,a-m'c-\Lambda,E\}).
\]
The same bounds hold for the substitutions in
\eqref{ct:series}. If $h,E\ge a$, then $t-h-\nu_0\le J+2m'c+2\Lambda$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{ct:digits} with the bounds of Lemma~\ref{ct:disk}.
For the last inequality use $f\ge g'$ by \eqref{ct:sum} and
the internal contacts.
\end{proof}

\begin{remark}[The first nonlinear field]
At the first nonlinear field, $N=F$, take
$Q(S)=S$ and $s=t$, $g=0$. A monomial prime again
exists. Its conjugate contacts are the coefficient
contacts by the full denominator of $t$. The same
proof gives \eqref{ct:prime}--\eqref{ct:eq} with
$Z=\delta$.
\end{remark}

\subsection{Persistence in subsequent fields}
The following argument retains the contribution of a
carry in a mixed characteristic expansion.

\begin{lemma}[Persistence of contacts]\label{ct:persist}
Let $L/F$ be total of degree $n$ with all prime contacts
at least $c>0$. Suppose a finite extension $B/F$ contains
an element $a_1$ with
$\nu(a_1)=1/n$ and $\nu(\pi-F_L(a_1))\ge1+nc$.
Take the total part of $B$ after extension of constants.
Then for $0<b<nc$,
\[
             \mathcal H_B'(X_B(b))\in n\mathbb Z_{>0},
                \qquad X_B'(b)\le1/n .
\]
Use one-sided derivatives at a corner, and the left
derivative at $nc$.
\end{lemma}
\begin{proof}
After extending constants write $l$ for the total degree
of $B$, $z$ for a prime, and $F_B(z),A_1(z)$ for
the expansions of $\pi,a_1$. Substitute $z'=z(1+V)$,
giving $V$ Gauss weight $q>0$. Then
\[
           \nu(F_B(z')-\pi)=1+\mathcal H_B(q),\qquad
             D(q)=\nu(A_1(z')/a_1-1)>0 .
\]
Indeed $F_B(Y)-\pi$ prepares to the minimal polynomial
of $z$ over the ground field, by its degree $l$ modulo
$\pi$. Factor it and use the Gauss valuation even at
a tie. The function $D$ is a minimum of affine functions
with positive integral slopes, finite since $A_1$ has
positive order.

We have
\begin{equation}\label{ct:carry}
 \nu(F_B(z')-F_L(A_1(z')))\ge1+\min(nc,E+\mathcal H_B(q)).
\end{equation}
In fact $F_B(Y)-F_L(A_1(Y))$ is divisible by $Y^l$.
The quotient at $z$ has valuation at least $nc$.
Subtract its digit expansion, starting in degree at least
$\lceil lnc\rceil$. The remaining series over the unramified
coefficient ring is divisible by $p-P_0(F_B(Y))$, where
$P_0(\pi)=p$ is the digit series starting at $E$. Indeed
the latter series has order $lE$ modulo $p$ and prepares
to the minimal polynomial over the unramified field.
At $z'$ its valuation is at least $E+\mathcal H_B(q)$
by subtracting the value at $z$ in each power of $F_B$.
Multiplication by $(z')^l$ proves \eqref{ct:carry}.

The relative distances of $a_1$ from every conjugate of
the prime of $L$ have grade at least $c$. Otherwise all
would have the same smaller grade, contradicting the
hypothesis by factorization of $F_L(Y)-\pi$. Hence
$\nu(F_L(A_1(z'))-\pi)$ equals $1+nD(q)$ if $D(q)<c$,
and is at least $1+nc$ otherwise. When
$\mathcal H_B(q)<nc$, the right hand side of
\eqref{ct:carry} exceeds $1+\mathcal H_B(q)$.
Thus $\mathcal H_B(q)=nD(q)$ on this interval. Taking
the slopes gives the assertion.
\end{proof}

For a list of fields $N_i$ in increasing degrees $D_i$,
write $B_{-1}=s_{-1}=t$, $B_i=W_{D_i}+D_i s_i$,
$\delta_i=B_{i-1}-B_i=D_i(s_{i-1}-s_i)$,
$g_i=s_i-B_i$ and
\[
                 Z_i=\mathcal H_{N_{i-1}}(\delta_i),
                    \qquad c_i=Z_i/D_i,\qquad N_{-1}=F .
\]
These are field indices. Their identification with
indices of \S\ref{pf:sec} will require an additional
comparison. Assume the hypotheses of Lemma~\ref{ct:disk}
at the indicated radii, and that each subsequent chosen
point lies in all preceding disks. Call $i$ an index of
equality when $i=0$ or $\delta_i$ reaches the largest
nonidentity prime contact of $N_{i-1}$.

\begin{corollary}[The accumulated loss between equalities]\label{ct:loss}
Let $i$ be an index of equality and suppose there is no
further such index through $l$. Write $\beta=1-1/p$.
Then
\[
  M=B_i-B_l\le c_i\left(1+\frac1{\beta(p-1)-1/D_i}\right)
                   <1.112\,c_i\qquad(p\ge11).
\]
For $l>i$, $s_i-s_l\le M/D_{i+1}$.
\end{corollary}
\begin{proof}
The prime monomial at $i$ evaluated on any later point
satisfies Lemma~\ref{ct:persist} by \eqref{ct:series}.
Thus $X_{N_j}'(b)\le1/D_i$ for all $j\ge i$ and $0<b<Z_i$.
This argument for the derivative applies from any index,
whether or not an index of equality.

Put $b_*=\max_{i\le j\le l}Z_j$. Integrate
$\delta_j=X_{N_{j-1}}(Z_j)$ for $i<j\le l$.
For a given $b$ list the indices from $i$ through $l$
with $Z_j>b$. Each after the first contributes at most
$1/D_{j'}$ to the integrand with $j'$ the preceding
index in this list. If $i$ is absent the first contributes
at most $1/p$ since its gap is less than the largest
prime contact of the preceding field. Therefore
\[
                     M\le(b_*-Z_i)/p+\sum_{j=i}^{l-1}c_j .
\]
If the maximum occurs at $h>i$, use \eqref{ct:ineq}
there and \eqref{ct:eq} at $i$. Applying the last bound
through $h$ gives
\[
 b_*-Z_i\le g_h-g_i+c_h-c_i
      \le B_i-B_h+c_h-c_i\le (b_*-Z_i)/p+\sum_{j=i+1}^{h}c_j.
\]
The last inequality with left side $b_*-Z_i$ is immediate
also for $h=i$. Since the later reciprocal degrees sum
to at most $1/((p-1)D_i)$, both $b_*-Z_i$ and $M-c_i$
are bounded above by $b_*/(\beta(p-1)D_i)$. Eliminate
$b_*$ to get the asserted estimate. The second assertion
follows by summing $\delta_j/D_j$.
\end{proof}

\section{Field characters from the prime expansion}
\label{dc:sec}

We work in mixed characteristic with $p$ odd. Write
$O$ for the unramified coefficient ring of $F$ and
$k$ for its residue field. Fix a Teichm\"uller series
$P_0(\Pi)$ of order $E$ representing $p$ at the chosen
prime $\pi$. On $O((\Pi))$ use the Laurent series order,
giving $p$ order zero. Put $e=p-P_0(\Pi)$. Evaluation
at $\pi$ gives $O((\Pi))/eO((\Pi))=F$ by preparation.

\begin{definition}[The constant coefficient functional]
For Laurent series $z$ with coefficients in the fraction
field of $O$ define
\begin{equation}\label{dc:functional}
  \mathcal C(z)=
  \Tr_{\operatorname{Frac}(O)/\mathbb Q_p}
                 [\Pi^0]\left(\frac z e\right)
                  \pmod{\mathbb Z_p},\qquad
                \frac1e=\sum_{a\ge0}\frac{P_0(\Pi)^a}{p^{a+1}} .
\end{equation}
\end{definition}

The coefficient is a finite sum. The functional annihilates
positive orders, and on integral series annihilates the ideal
generated by $e$. Exponentiate by the positive exponential
of $2\pi\sqrt{-1}$ times the class in the $p$-primary
subgroup of $\mathbb Q/\mathbb Z$. On $F$ this gives
the additive character $\psi_F$ of conductor one which
we use here. On elements of valuation $>-E$ it reads
the constant digit by the residue character $\mathbf e_k$
given by absolute trace and the same exponential with
denominator $p$. Use residue traces on extending constants.

Let $L/F$ have ramification degree $d$, a power of $p$.
After extending constants take it total, with prime $x$.
For $a\in L$ write $\widehat a$ for its series of digits
in $x$ with coefficients reduced modulo $p$, in variable
$X$ of grade $1/d$. On differentials give $dX/X$ grade
zero. Keep $t>0$ and take $R=p^r$, $r\ge1$, $pR\mid d$.
Assume
\begin{align*}
  0\le h_+\le h\le t,\qquad
       h_+<E,\qquad t<\min(2h,2E,E+h_+).
\end{align*}

\begin{definition}[The field prescription]
In the prime series $\widehat\pi$ require every index of
excess $<h$ to be divisible by $R$, and every index of
excess $<h_+$ to be divisible by $pR$. Write
\[
    \widehat\pi=G(X^R)+V(X),\quad \nu(V)\ge1+h,\quad
                       D_L=V(X)/G(X^R).
\]
We can collect all the $R$-divisible indices in the
first term. For an element $A$ of grade $\ge-t$ suppose
\begin{equation}\label{dc:coefficient}
        \widehat A=B^R+C,\qquad \nu(B^R)\ge-t,\qquad
        \nu(C)\ge-t+\nu_0,\qquad 0\le\nu_0\le\min(t,E).
\end{equation}
With $\mathcal L(Y)=\sum_{j=1}^{p-1}(-1)^{j-1}Y^j/j$ put
\begin{align}
                Ri&>t-h,\qquad pi>t-h-\nu_0,\qquad i>0,
                                                       \label{dc:window}\\
 \Lambda_{L,A}(1+y)&=
  \mathbf e_{k_L}\left(\Res_X
       \big\{-D_L B^R\,d\log(1+\widehat y)
                     + C\mathcal L(\widehat y)\,dD_L\big\}\right),
                          \qquad \nu(y)\ge i .\label{dc:phase}
\end{align}
\end{definition}

\begin{theorem}[Independence and functoriality]\label{dc:char}
Formula \eqref{dc:phase} gives a character, independent of
the prime of $L$ and of the two splittings, and additive
in $A$ on the indicated domain. For a tower $K/L/F$ of
ramification degrees powers of $p$, the same conditions
hold on $K$ and
\begin{equation}\label{dc:norm}
       \Lambda_{L,A}(\Nr_{K/L}(1+y))=\Lambda_{K,A}(1+y)
                                        \qquad(\nu(y)\ge i).
\end{equation}
If $\nu(A)\ge-t+\eta$ and $pi>t-h-\eta$, $\eta\ge0$,
then on the interval \eqref{dc:window}
\begin{equation}\label{dc:literal}
             \Lambda_{L,A}(1+y)=
                       \psi_F(\Tr_{L/F}(A\mathcal L(y))).
\end{equation}
\end{theorem}
\begin{proof}
We first calculate the additive character and the ambiguity
of the series $D_L$.

\subsection{Direct calculation of the trace}
Write $F_L$ for the actual digit series of $\pi$ in $x$,
and $Q$ for the Eisenstein polynomial of $x$. By preparation
$F_L(X)-\pi=W(X)Q(X)$ with $W$ a unit. The grade of
$xF_L'(x)/\pi$ is $\omega_L$ by the derivative at $x$.
Terms whose indices are divisible by $pR$ contribute
at grade $\ge2E$. Terms divisible by $R$ alone contribute
at grade $\ge E+h_+$, and the remaining terms at grade
$\ge h$. Hence $\omega_L\ge h$. We claim that
\begin{equation}\label{dc:trace}
 \psi_F(\Tr_{L/F}z)=\mathbf e_{k_L}
                  \Res_X(\widehat z\,dD_L)
                                    \qquad(\nu(z)\ge-t).
\end{equation}
For a negative power times a digit use the identity in
$F[[X]]$
\[
  \sum_{j\ge1}\Tr_{L/F}(x^{-j})X^j
    =-\frac{XQ'}Q=\frac{XW'}W+
            \sum_{l\ge1}\pi^{-l}X F_L' F_L^{\,l-1}.
\]
At $X^j$ with $j/d\le t$, the summands for $l<E$
in the sum have trivial character, also on multiplication
by a digit, since their numerators are unramified integral.
If $l\ge E$, every index entering the derivative has
excess at most $j/d-l<h_+$, so is divisible by $p^2$.
Since $l\le j/d<2E$ the resulting grade is positive.
The remaining term reduces to $X\widehat\pi'/\widehat\pi-d$.
Constants and positive powers agree by integrality and
the degree. Finally $d\log\widehat\pi$ agrees with $dD_L$
through grade $t$ since $dG(X^R)=0$ and $2h>t$.
This proves \eqref{dc:trace}.

\subsection{Substitution}
Write $x=g(z)$ in digits of a prime $z$ of $K$ and use
the letter $Z$ for its formal variable. Put
$T_*=\min(2E,E+h_+)$ and denote reduction of $g$ by
$\bar g$. We have
\begin{equation}\label{dc:sub}
                   D_K-D_L(\bar g)
          \in k_K((Z^R))+\{\text{grades greater than }t\}.
\end{equation}
Indeed ordinary digit substitution is correct below
relative precision $E$ since every coefficient carry
costs at least $E$. Thus the second prime condition
at $h_+$ persists, and the first holds at least through
excess $<\min(E,h)$. More precisely the difference
of the reduced prime series for $K$ and
$\widehat\pi(\bar g)$ has only $R$-divisible indices
below grade $1+T_*$. To see this, first compose with
unramified integral coefficients. A term of $F_L$
of index not divisible by $pR$ has excess at least
$h_+$, so that a carry there costs at least $E+h_+$
in excess. In $g^j$ with $pR\mid j$, every coefficient
at an index not divisible by $R$ is divisible by $p^2$.
Group the choices of $j$ factors under cyclic rotation.
An orbit of length $l$ is a repetition $j/l$ times,
so $p^2\mid l$ at such an index. Carries on the
$R$-divisible indices have coefficients divisible
by $p$. By the carry calculation in Lemma~\ref{ct:digits}
their further expansion cannot affect a nonmultiple below
excess $E+\min(E,h)$. This proves the assertion and
the prime condition at $h$.

Divide the difference by $G(\bar g^R)$ and then by
$1+D_L(\bar g)$. The second division does not change
the answer through $t$ by $E+h>t$. Thus the ratio of
the two prime series has only $R$-divisible indices
through relative grade $t$. Removing the quotients of
the $G$ parts and using $2h>t$ gives \eqref{dc:sub}.
The argument applies also to a different prime of $L$
or choice of $G$. The coefficient condition is preserved
by ordinary substitution since $\nu_0\le E$.

\subsection{Two residue calculations}
If the first summand of \eqref{dc:coefficient} is changed
by $H$ of grade $\ge-t+\nu_0$, the phase increment
is the residue of
\[
       -D_L H\,d\log(1+\widehat y)-H\mathcal L(\widehat y)\,dD_L .
\]
Replace the logarithmic differential by
$d\mathcal L(\widehat y)$ using $pi>t-h-\nu_0$.
The form becomes exact since $dH=0$. The same calculation
with $H=B^R$ and \eqref{dc:trace} gives
\eqref{dc:literal} if $\eta\le\nu_0$. For $\eta>\nu_0$
use the zero approximant. Ordinary carries in the products
cost $E$ and disappear since $E+h>t$.

If $D_L$ changes by an $R$-th power of grade $\ge h$,
its differential does not change. The absolute trace of
the new residue in the first summand is zero by
$Ri>t-h$. Indeed for a multiplier $b^R$ and a
logarithmic differential of a unit the residue is
the $R$-th power of the residue with multiplier $b$.
Factor the unit into factors $1-aX^j$. Those with
$p\mid j$ give zero, and otherwise $R\mid jl$ implies
$R\mid l$ in the logarithmic expansion. Now apply
invariance of the absolute trace under Frobenius.
Terms above grade $t$ in the potential are invisible.
Together with \eqref{dc:sub} and invariance of residue
under an invertible change of parameter this proves
independence. In multiplication of units the error in
the truncated logarithm starts in grade $pi$, invisible
in the second term of \eqref{dc:phase}. The first term
uses the product rule. Coefficient addition uses addition
of the two approximants. In both operations the cost
$E$ of a carry again suffices.

\subsection{Norms}
By integration by parts the phase has the equivalent form
\begin{equation}\label{dc:parts}
  -\Res_X D_L
  \big(\widehat A\,d\log(1+\widehat y)
                 +\mathcal L(\widehat y)\,d\widehat A\big).
\end{equation}
Here $d\widehat A=dC$ and the error has grade at least
$h-t+\nu_0+pi>0$. In the formal extension
$X=\bar g(Z)$ denote norm and trace by $N_0,T_0$.
Use the residue rules in the proof of
Proposition~\ref{rat:main}:
\[
\begin{aligned}
 \Res_X a\,d\log N_0 u
       &=\Res_Z a(\bar g)\,d\log u,\\
 \Res_X a\,T_0(v)\,db
       &=\Res_Z a(\bar g)v\,d(b(\bar g)).
\end{aligned}
\]
We have extended constants first. These rules also follow
by lifting the series with unchanged leading indices to
the unramified coefficient ring. The basis of powers of
$Z$ through the relative degree minus one is free by
successive subtraction of leading terms. Hence determinants,
traces and these residues commute with reduction. In the
fraction field, take a root of the unit in the substitution
to reduce to $X=Z^n$ in a new parameter, where summing
over the roots of unity proves both identities. This
argument includes $\bar g'=0$ after reduction.

For the actual norm the increment agrees with
$N_0(1+\widehat y)-1$ up to error of grade at least
$i+E$. Expand the columns of multiplication by $y$ in
the powers basis of $z$ by subtracting terms $[a]x^k z^j$
in increasing grades. The errors in each column gain
$E$ over the bound $i$ including its offsets. These
offsets cancel in the determinant and every nonconstant
term contains an insertion. Thus the same error bound
holds even if the first terms of the norm cancel.
In the second term of \eqref{dc:parts} replace
$\mathcal L(N_0(1+\widehat y)-1)$ by
$T_0(\mathcal L(\widehat y))$. The error has grade
at least $pi$ by the logarithm of a determinant through
total degree $p-1$, and disappears since
$\nu(d\widehat A)\ge-t+\nu_0$. Use the two residue
identities and then \eqref{dc:sub}. The unramified
step is the product over the embeddings of constants
and uses residue trace. This proves \eqref{dc:norm}
without a bound on the relative different.
\end{proof}

We record two consequences. The power $R$ can be changed
when \eqref{dc:window} holds with the smaller of the
two powers and the separate minima of $h,\nu_0$.
Indeed use the larger-power approximant on both sides
and the smaller power in the two residue calculations.
The two potentials differ by a power of this smaller
exponent through grade $t$, by $2\min(h,h')>t$.

\begin{corollary}[Stationary evaluation on a compositum]\label{dc:stationary}
Use the same constants on two fields. Let $K$ be
a compositum factor of ramification degree a power of $p$,
$\Omega=\omega_K$, and let $2I=s_*-\Omega>0$
with \eqref{dc:window} at $I$ and $s_*\le t-\nu_0$.
If $\nu(A_1-A_2)\ge-s_*$, the quotient of the two
norm characters at $\nu(y)\ge I$ is
\[
               \psi_F\Tr_{K/F}((A_1-A_2)(y-y^2/2)).
\]
If $2I$ is its actual positive break in ground grades,
then $\nu(A_1-A_2)=-s_*$, even without the hypothesis
on the difference.
\end{corollary}
\begin{proof}
Use \eqref{dc:norm}, additivity and the zero approximant
for the difference. Terms past degree two have grade
$>-\Omega$. Conversely put $a=-\nu(A_1-A_2)$ for a
nonzero difference. If $a>s_*$ take $l=a-\Omega>2I$.
Then $pl>a-h$ since $pI>s_*-h$ and $p>1$.
Formula \eqref{dc:literal} for the difference applies
there, giving a nontrivial character at $l$ by trace
duality. This grade is attained on $K$ since both $a$
and $\Omega$ are on its grid. This is impossible.
The asserted formula now forces equality, again by trace
duality. The zero difference cannot give the prescribed
break.
\end{proof}

\subsection{Successive powers}
Let $R_j=p^j$ for $0\le j\le r+1$, with $pR_r\mid d$,
$r\ge1$. Suppose the powers $R_j$ have the prime
conditions above with nonincreasing bounds $h_j\ge0$,
including $j=r+1$, and
\[
                  t<\min(2E,2h_r,E+h_{r+1}).
\]
Use $D_j$ for $D_L$ at $R_j$, decreasing $h_{j+1}$
when used as $h_+$ to be less than $E$ if necessary.
Use $B_j$ for the entire $R_j$-th power in
\eqref{dc:coefficient}, with nonincreasing bounds $\nu_j$.
On units of grade at least $I>0$ suppose
\begin{equation}\label{dc:joint}
 \begin{aligned}
 pI&>t-h_1-\nu_1,\qquad R_r I>t-h_r,\\
 R_j I&>t-h_{j+1}-\nu_{j+1}\qquad(1\le j<r).
 \end{aligned}
\end{equation}
Write
\begin{align}
 U_A&=D_1\widehat A+\sum_{j<r}(D_{j+1}-D_j)B_{j+1},
                                               \label{dc:multi}\\
 \lambda_A(1+y)&=\mathbf e_{k_L}\Res_X
 \big\{-U_A\,d\log(1+\widehat y)
             -D_1\mathcal L(\widehat y)d\widehat A\big\}.
                                               \label{dc:lambda}
\end{align}
Here and below such sums start at $j=1$.

\begin{proposition}[Successive powers]\label{dc:powers}
This character is intrinsic to the coefficient with the
indicated bounds and choice of ground data. It is additive
in $A$ and satisfies \eqref{dc:norm}. If two coefficients
on a common field differ by grade $\ge-t+\nu_1$, their
quotient is \eqref{dc:literal} for the difference.
\end{proposition}
\begin{proof}
Through grade $t$ the difference $D_{j+1}-D_j$ is an
$R_j$-th power of grade $\ge h_{j+1}$ by division of
the two denominators. Hence a change of $B_{j+1}$
is invisible by the logarithmic residue calculation of
Theorem~\ref{dc:char} and the last inequality of
\eqref{dc:joint}. For changes of the potentials write
\begin{equation}\label{dc:telescope}
 U_A=D_1(\widehat A-B_1)+\sum_{j<r}D_j(B_j-B_{j+1})+D_r B_r .
\end{equation}
An $R_1$-th power change in $D_1$ in the first term,
combined with its change in \eqref{dc:lambda}, integrates
to zero by the first inequality in \eqref{dc:joint}.
In the sum and the final product use the power calculation
again at $R_j$ and $R_r$ respectively. This allows
independent changes by the indicated powers of grades
at least $h_j$. By \eqref{dc:sub} these include substitution
on a further field. The proof of \eqref{dc:norm} now
applies termwise, using the first inequality again on
the differential $d\widehat A$. It also gives the two
character laws. For the difference take every approximant
zero and integrate by parts.
\end{proof}

\subsection{Using one prime monomial on a whole disk}
At an index of equality of degree $d\ge p^2$ use $s$
for the disagreement with the following term and put
\[
       u=t-s,\qquad J=s-Z+c,\qquad c=Z/d.
\]
Choose a field on this disk for which
$\omega_L\le s-J+c+\eta=Z+\eta$, with $\eta>0$ small.
The next sections will give the choice when it is needed.
Use its prime monomial $x$, with the actual digit series
$F_L,A_L$ of $\pi$ and of its coefficient. In this
paragraph let $A$ range over the disk. By
Lemmas~\ref{ct:digits} and \ref{ct:disk} we have the
bounds
\begin{align}
 h_j&=Z-R_{j-1}c,\quad
 \nu_j=(u-(R_{j-1}+1)c-\eta)_+,\quad
                  \nu_*=(u-c-\eta)_+,\label{dc:diskdata}\\
 \nu(\pi-F_L(x(A)))&\ge1+Z,\qquad
                  \nu(A-A_L(x(A)))\ge-t+\nu_* .\nonumber
\end{align}
Here $u<\min(E,h_r)$ and $t<\min(2E,2h_r,E+h_{r+1})$
are assumed. Indeed $\Lambda\le c+\eta$ in
\eqref{ct:series}. Any two values of $x$ have relative
contact at least $c$.

\begin{definition}[Carrying one digit]
Write
$\Pi,g,A^*$ for integral lifts of the digit series of
$\pi,x(A),A$ in a prime of a field containing $A$,
with the given lower weights. Negative powers are
allowed in Laurent series. For a series $V$ of
nonnegative grade before counting $p$, whose coefficients
through grade $t-E$ are divisible by $p$, split
$V=V_1+pV_0$ with $V_1$ supported above $t-E$. Set
\begin{equation}\label{dc:carry}
                [V]_\pi=\bar V_1+\bar P_0(\bar\Pi)\bar V_0
                                     \pmod{\text{grades }>t}.
\end{equation}
\end{definition}

\begin{lemma}[Precision of the carry]
The operation \eqref{dc:carry} computes the digits above
$t-E$ through $t$. It is independent of the splitting, additive,
and compatible with multiplication by integral series of
nonnegative grade after reduction of the multiplier.
\end{lemma}
\begin{proof}
A carry above $t-E$ passes $t$, and a second carry does so
since $2E>t$.

Linearity in the reduced digits proves both compatibilities. A common monomial shift gives the version at a
different lower weight.
\end{proof}

Let $G_j,A_j$ be the parts of $F_L,A_L$ supported at
indices divisible by $R_j$. In \eqref{dc:multi} use
\begin{equation}\label{dc:fixed}
        D_j=[\Pi/G_j(g)-1]_\pi,\qquad
     B_j=\bar A_j(\bar g),\qquad A^\natural=\bar A^*
                                \quad\text{in place of }\widehat A.
\end{equation}

\begin{lemma}[Substitution on the disk]
Use the prime variable $X$ of the field containing the
point in \eqref{dc:lambda}. The constants in
\eqref{dc:diskdata} give, compatibly with changes of prime and extension of fields,
\[
             \nu(D_j)\ge h_j,\qquad
              \nu(A^\natural-B_j)\ge-t+\nu_j .
\]
\end{lemma}
\begin{proof}
In fact at relative grades $<E$ use ordinary reduction.
For the first bound the lower coefficients through $t-E$
are thus divisible by $p$, and the remaining digits
have the asserted bound by \eqref{dc:carry} applied to
the mixed evaluation. After this operation every surviving
term is above $t-E$. Consequently on passing to any
other prime or any further field, the $D_j$ undergo
literal substitution of the residue series through $t$.
For $B_j,A^\natural$ use the corresponding assertion
below relative gain $E$.
\end{proof}

\begin{lemma}[Power support]
Through grade $t$ the difference $D_i-D_j$ is a power
of exponent $\min(R_i,R_j)$. The potential $D_j$ differs
from the intrinsic potential at the point by an $R_j$-th
power to the same precision.
\end{lemma}
\begin{proof}
In $G_j(g)$ at relative grades through $t-E$ the exponents
are multiples of $pR_j$ modulo $p$, and multiples of
$R_j$ modulo $p^2$. Indeed $t-E<h_{j+1}$ and one can
use the rotation calculation of \eqref{dc:sub}. The
initial exponent is a multiple of $pR_j$. At all grades
through $t$ the exponents modulo $p$ are multiples of
$R_j$. These properties are preserved under taking
quotients with the smaller power, by factoring out the
leading monomial and expanding the inverse unit. In
\eqref{dc:carry} the factor $\bar P_0(\bar\Pi)$ is needed
only through relative grade $t-E$, where $\bar\Pi$
has the same support as the denominator. Thus the carried
difference of two potentials is a power at the smaller
exponent. More explicitly for $V_i=\Pi/G_i(g)-1$
use the ratio $(V_i-V_j)/(1+V_j)$. Its carry equals
$D_i-D_j$ through $t$ since
$2\min(h_i,h_j,E)>t$.

This also compares with the intrinsic potentials of the
field of the point. Indeed take $\Pi$ to be its actual
digit series. Below relative grade $\min(E,h_j)$ it
agrees modulo $p$ with $G_j(g)$, giving the required
support through $t-E$ and below $h_{j+1}$ when the latter
is reduced to be $<E$. The carry of $\Pi-G_j(g)$ through
grade $1+t$ is $\bar G_j(\bar g)D_j$. At low positions
through excess $t-E$ the digits of $\Pi$ off the multiples
of $R_j$ are zero, so division by $p$ there introduces
no such indices by the support modulo $p^2$ just proved.
Thus the intrinsic prime series has no nonmultiple below
excess $h_j$. The same denominator argument now proves
that the two potentials differ by an $R_j$-th power
through $t$. The trace calculation \eqref{dc:trace}
in particular uses $dD_1$.
\end{proof}

\begin{proposition}[A fixed monomial]\label{dc:ref}
Fix the reference and the monomial. The bounds
\begin{equation}\label{dc:weak}
                  I>c+(J+\eta)/p,\qquad R_r I>t-Z
\end{equation}
give a character \eqref{dc:lambda} independent of the prime and
compatible with norms. On a common field $M$ of the prescribed
ramification degree, any two points of the disk satisfy
\begin{equation}\label{dc:quot}
              \frac{\lambda_A(1+y)}{\lambda_{A'}(1+y)}
      =\psi_F(\Tr_{M/F}((A-A')\mathcal L(y)))
                                     \qquad(\nu(y)\ge I).
\end{equation}
Under \eqref{dc:joint} this is the intrinsic character of
Proposition~\ref{dc:powers}.
\end{proposition}
\begin{proof}
We prove a slightly stronger assertion. For $r=1$ we may replace
the first bound in \eqref{dc:weak} by $pI>J+2c+\eta$. For
a single point, multiplicativity and norm compatibility only
require $pI>t-h_1-\nu_1$. In comparing two points, the two
monomial values may even be supplied separately, provided
\eqref{dc:diskdata} holds, their relative contact is at least
$c$, and $\nu(A-A')\ge-s$.

For two sets of data in one field we have
\begin{equation}\label{dc:change}
 \begin{aligned}
        D_j'-D_j&\in k_M((X^{R_j}))\quad\text{through }t,
                    &\nu(D_j'-D_j)&\ge Z,\\
        B_j'-B_j&\in k_M((X^{R_j})),
                    &\nu(B_j'-B_j)&\ge-t+\nu_* .
 \end{aligned}
\end{equation}
The support follows from the preceding calculation. For
the bounds compare first the full series $F_L$ at the
two points. A term removed to make $G_j$, of index $a$
with exact $p$-part $P<R_j$, has excess at least $Z-Pc$.
Its change gains at least $Pc$ modulo $p$ and at least
$E+(P/p)c$ on terms carrying once. Indeed at positive
$b$ use $v_p\binom ab\ge v_p(a)-v_p(b)$.
Here $E\ge (1-1/p)Pc$, since $P\le d/p^2$,
$Z\le t+c$ and $2E>t$. This gives the first bound
including $Z>E$. For $A_L$ use the excess bound
$u-(P+1)c-\eta$ and ordinary reduction below gain $E$,
then compare with $A,A'$.

We have $pI>J+2c+\eta\ge t-h_1-\nu_1$.
This is the only logarithm truncation needed for the
character and norm laws with literal substitution.
Indeed the potentials undergo literal substitution, so
the logarithmic norm identity applies to their products
without changing any approximation. The only replacement
by a truncated logarithm in this argument is against
$D_1d\widehat A$, of grade $\ge h_1-t+\nu_1$.
The preceding comparison with intrinsic potentials
proves agreement under \eqref{dc:joint}.

In the primed expression first change $B'_j$ to $B_j$.
Each error in \eqref{dc:multi} is an $R_j$-th power
at the summand with $B_{j+1}$, invisible by
\[
               R_j I> J+R_j c+\eta\ge t-h_{j+1}-\nu_*.
\]
Use \eqref{dc:telescope} to change the $D'_j$ to $D_j$.
In its first term, with the second term of
\eqref{dc:lambda}, integrate by parts using
$pI>t-Z-\nu_1$ and $d(D'_1-D_1)=0$ to the required
precision. The sum contributes no change since
$R_jI>J+R_jc+\eta\ge t-Z-\nu_{j+1}$. For the last
term use the second bound of \eqref{dc:weak}. What
remains is the linear difference of coefficients, of
gain at least $u$. Integration by parts and
\eqref{dc:trace} give \eqref{dc:quot}. For $r=1$ the
two sums over $j<r$ are empty. The first term uses
$pI>t-h_1-\nu_1$, implied by $pI>J+2c+\eta$, and
the last term uses $pI>t-Z$ as before.
\end{proof}

Even without \eqref{dc:weak}, degrees one through $p-1$
in the phase for $1+Ty$ are the traces with coefficient
$A$ of the same degrees of $\mathcal L(Ty)$, read by
their constant digit. Indeed the additional multipliers
in \eqref{dc:multi} have zero differential. Integrate
by parts in each of these degrees. This is a statement
about a formal variable $T$.

\section{Successive determinants in mixed characteristic}
\label{det:sec}
We compare the preceding prescriptions on fields with
the repeated characters of \S\ref{split:prescribed}.
Even when two adjacent polynomials give distinct fields
there is a determinant over the earlier field, on a
deformation where the earlier polynomial relation holds.
Keeping all these deformations permits us to take the
successive differences of the traces.

\subsection{The polynomial relations}

\begin{definition}[Weights and heights]
Use proper fields $L_i$ of degrees $D_i$, $0\le i\le m$,
their monics $P_i$, roots $A_i$, and a final field $L$
with monic $P_{m+1}$, degree $n$ and root $A$. Write
\[
 Y_{-1}=S,\qquad Y_i=P_i(S),\qquad
 \nu(S)=-t,\quad \nu(Y_i)=\beta_i=-D_i s_i .
\]
Use the reduced basis of \S\ref{split:prescribed} with
successive multiplicities
$D_0,D_1/D_0,\ldots,n/D_m$, powers of $p$ exceeding one
except possibly the last. Take $D_0t$ integral prime
to $p$ and the successive weights of the specified
orders modulo the preceding grids. The final multiplicity
one includes a change of order at most the stated order,
even zero change. Write
\[
 B_{-1}=s_{-1}=t,\quad B_i=W_{D_i}-\beta_i,\quad
 \delta_i=B_{i-1}-B_i>0,\quad
 J_f=B_m>0,\qquad \Delta_i=B_i-J_f .
\]
Here $W_{D_i}$ is the weight of the last vector of the
reduced basis of $L_i$. In particular
$\delta_i=D_i(s_{i-1}-s_i)$.
\end{definition}

\begin{definition}[The parameter relations]
Write each relation in reduced form, with its monic
top power. Insert indeterminates $z_i$ by requiring
\begin{equation}\label{det:slots}
 P_i(Y_{-1},\ldots,Y_{i-1})=z_iY_i\quad(0\le i\le m),
             \qquad P_{m+1}(Y_{-1},\ldots,Y_m)=0 .
\end{equation}
The notation on the left refers to the separate reduced
polynomial, before substituting the slots. When $n=D_m$
eliminate $Y_m$ by the last linear equation.
\end{definition}

In each genuine power relation there is just one other
term tied with the top power by the distinct grades
of the reduced basis. In the first its ground exponent
is prime to $p$. In each further relation the exponent
on the variable preceding the one raised to the top
power is prime to $p$, since the weight of that top
power has full order on the preceding grid relative
to the one before it.

Take an increment $y$ of grade $\ge I>0$ in $L$ with
\begin{equation}\label{det:half}
                      3I>J_f,\qquad 2I+B_{m-1}>2J_f .
\end{equation}

\begin{definition}[Successive determinants]
Use the one reduced representative throughout. Let $C$
be multiplication by $S$ and $\mathcal S(T)=1+Ty$ the
unit matrix with the indicated multiplication increment.
At $z_0=\cdots=z_{i-1}=1,\ z_i=0$ the algebra is free
over $L_i$ and $C$ acts as $A_i$. Put
\begin{equation}\label{det:signed}
 U_i(T)=\prod_{\epsilon\in\{0,1\}^{m-i}}
       \det_{L_i}\big(\mathcal S(T)|_{(1,\ldots,1,0,
                           \epsilon_{i+1}z_{i+1},\ldots,\epsilon_m z_m)}\big)
                       ^{(-1)^{\#\{j:\epsilon_j=0\}}}.
\end{equation}
For $i=m$ take the single determinant. Denote evaluation
of all remaining parameters at one by a subscript $\bf 1$.
\end{definition}

\begin{lemma}[Insertion of a parameter]
The reduced basis is free over the formal parameter ring.
The coefficient of $T^l\prod_{j>i}z_j^{b_j}$ in $U_i-1$
vanishes unless each $b_j>0$, and has grade at least
$lI+\sum_{j>i}b_j\delta_j\ge lI+\Delta_i$.
\end{lemma}
\begin{proof}
Every insertion of $z_j$ gains at least $\delta_j$.
Indeed reduce a top power by the indicated relation.
Every other term has at least the original weight, and
the inserted term has the extra weight $\delta_j$.
At fixed parameter degree, reductions without insertions
terminate by lexicographic order from the last variable.
This gives the assertion by induction in total parameter
degree, for matrices with the basis offsets included.
The reduced basis is free over the formal parameter ring.
For instance, modulo the parameters the relations are
successive monics, a regular sequence with the stated
basis. Lifting the reductions one parameter degree at
a time gives uniqueness, since the relations among these
initial monics are generated by their pairwise Koszul
relations, which themselves lift. Alternatively the
Laurent realization below gives independence. Each minor
uses the same filtration with the corresponding offsets,
which cancel for principal minors. In \eqref{det:signed}
each later parameter occurs in every term of $U_i-1$,
by setting that parameter to zero. Thus at degree $l>0$
in $T$ its coefficients have grade at least $lI+\Delta_i$,
and at exponents $b_j$ at least $lI+\sum_{j>i} b_j\delta_j$.
All evaluations at one converge.
\end{proof}

\subsection{A Laurent series for the varying algebra}
Lift ground coefficients in each relation and in $y$
by digits to $O((\Pi))$ as in \S\ref{dc:sec}. Choose
a monomial $X$ in $\Pi$ and the last genuine generator
giving a prime of $L$, of grade $1/n$.

\begin{lemma}[Laurent realization]
The expansions $f,a,b$ of $\Pi,S,y$ in $X$ are
integral Laurent series in $X$ coefficientwise in the
parameters, with lower grades $1,-t,I$ before counting
$p$, and with the extra insertion gains just specified.
\end{lemma}

\begin{proof}
Indeed, divide each variable and relation by its initial
power of $X$. The equations on the leading units are the
binomials just described and the prime equation. Their
logarithmic Jacobian modulo $p$ is triangular in the
successive order starting at $\Pi$, since the genuine
top powers have zero derivative. Each diagonal entry
is a unit, the last by the choice of prime. The original
graded field gives the residue solution. Lift over $O$,
then solve successively for the higher coefficients by
this same Jacobian. Each parameter insertion in a normalized
relation has the asserted gain, so the same is true of
the solution. The leading exponent of $f$ is $n$, and
the reduced monomials have pairwise distinct indices
modulo $n$. This realizes the algebra after lifting, by
the Laurent basis theorem, also seen by successive
subtraction of leading terms.
\end{proof}

For a given $i$ fix the earlier parameters at one and give
$z_i$ grade zero, $z_j$ grade $-\delta_j$ for $j>i$.
An estimate of grade $w$ thus means the estimate
$w+\sum_{j>i}b_j\delta_j$ on the coefficient of the
indicated monomial. We can check it first with weights
$-\delta_j+\epsilon_j$, $\epsilon_j>0$, and then pass to the limit.

\begin{lemma}[Evaluation at positive net gains]
With $\epsilon_j>0$, parameters of the assigned rational grades
admit a mixed characteristic evaluation satisfying \eqref{det:slots}.
\end{lemma}
\begin{proof}
For

$\xi^n=\pi$ solve $f(\xi V)/\pi=1$ for a unit $V$.
The series on the left is restricted integral with
reduction $c_0 V^n$ for a nonzero $c_0$ independent
of all inserted terms. Preparation gives a solution
over the algebraic closure, with unique residue because
$n$ is a power of $p$. The other series evaluated there
satisfy \eqref{det:slots} over the actual ground field.
\end{proof}

Suppose the prescription at $i$ uses a disk as in
\eqref{dc:diskdata}, containing the closed disk at
$P_i$ of radius given by $-s_i$, with the earlier slot
grades unchanged there. Require the roots of $P_i$
to have internal differences of valuation $\ge-s_i$.

\begin{lemma}[Specialization of the potentials]
The bounds and power conditions for \eqref{dc:fixed} hold jointly
in the prime and the remaining parameters. At $z_i=0$ the
potentials specialize to those over $L_i$, and at all ones
to those over the final field for its prescription.
\end{lemma}
\begin{proof}
At these evaluations $P_i(S)$ has valuation at least
$-D_i s_i$ by \eqref{det:slots}. Hence at least one
root is within the indicated disk. Use the same prime
monomial of the reference there, in the slots of
\eqref{det:slots}, with series $g$. Its relation to
$S$ is the prescribed one since the earlier parameters
are one. In \eqref{dc:fixed} take $\Pi=f$, $A^*=a$.
The bounds, carry and power calculations of that formula
hold in the assigned weights, with powers taken jointly
in $X$ and all remaining parameters.

Here are details of this passage. Up to any fixed weight
at strictly positive insertion gains, only finitely many
coefficients occur. A first failure of an estimate below
relative grade $E$ after reduction gives a nonzero
Laurent polynomial in the leading residues of the
parameters, since the initial of $X$ is independent of
them. Unramified extension detects it, contradicting the
estimate on actual values. For the ratios defining $D_j$
this first gives divisibility by $p$ through $t-E$.
Replace $p$ there by $P_0(f)$ and make the same test
above $t-E$ through $t$, since any further carry is
invisible. This proves the carried estimate. Increasing
a parameter weight commutes with \eqref{dc:carry}
through $t$, since a low term moved above $t-E$ is
divisible by $p$ and its carried part moves beyond $t$.
This proves the estimates also in the limiting weights.
The rotation argument for power support applies to
tuples of indices, including the parameter exponents.
In particular $D_{j+1}-D_j$ is jointly an $R_j$-th
power to this precision. On setting $z_i=0$ the monomial
and the reference series are the very ones evaluated
from $L_i$. Thus the potentials are the literal
substitutions from that field, by the same specialization
test applied to their difference. For the coefficient
approximations one only needs precision below relative
gain $E$. The same argument applies at the final field
when all parameters equal one.
\end{proof}

\subsection{The matrix trace at a varying parameter}
Put $\partial=z_i\partial/\partial z_i$, $d=d_X$,
and use $D_1$ on this disk.

\begin{lemma}[Logarithmic derivatives]
For either logarithmic
derivation $\nabla$ in $X$ or $z_i$,
\begin{equation}\label{det:der}
                   [\nabla\log f]_\pi=\nabla D_1
                           \qquad\text{through grade }t ,
\end{equation}
where the bracket uses \eqref{dc:carry}.
\end{lemma}
\begin{proof}
The derivative of the denominator $G_1(g)$ has a factor
$p$ and below relative grade $h_2$ a factor $p^2$.
Its logarithmic derivative is therefore invisible.
In differentiating the carried terms the derivative of
$\bar P_0(\bar f)$ is also invisible since
$\nabla\log\bar f$ has grade $\ge\min(E,h_1)>t-E$.
For $V=f/G_1(g)-1$ this gives the carry of
$\nabla V/(1+V)$ as $\nabla D_1/(1+\bar V)=\nabla D_1$,
since $h_1+\min(h_1,E)>t$.
\end{proof}

Write $[\,\cdot\,]_0$ for the constant digit on grades
$>-E$.

\begin{lemma}[Trace and residue]
For $l\ge1$ we have, coefficientwise,
\begin{align}
 [\tr(C y^{l-1}\partial y)]_0
 &=\Res_X\bar a\bar b^{l-1}
          (\partial\bar b\,dD_1-d\bar b\,\partial D_1),
                                                  \label{det:digit}\\
 [\tr(C y^l)]_0
 &=\Res_X\bar a\bar b^l\,dD_1 .\notag
\end{align}
Here the matrix derivative on the left is taken with
the ground prime fixed, in the reduced basis.
\end{lemma}
\begin{proof}
Work over the fraction field of $O$ with $\Pi$ a variable.
The coefficient at $\Pi^j$ in the first trace equals
\[
 \Res_X f^{-j} a b^{l-1}
           (\partial b\,d\log f-db\,\partial\log f).
\]
Indeed simultaneously diagonalize the multiplication
matrices over a splitting field. Differentiating the
basis change contributes a commutator with $y$ whose
trace against $Cy^{l-1}$ is zero. Differentiate each
entry with $f$ fixed, then apply the trace and residue
identity, which follows by making $f$ an $n$-th power
of a coordinate over an extension of constants. The
derivative denominator has canceled in the displayed
expression. In the second formula use
$f^{-j}ab^l\,d\log f$. Both calculations are integral
in the coefficients of $O$.

Split the form after omitting $f^{-j}$ as $Q_1+p Q_0$,
splitting each logarithmic derivative at grade $t-E$
as in \eqref{det:der}. Then $Q_1$ has grade
$>-E+lI$, and $Q_0$ has grade $\ge-t+lI$. Thus
$\Res_X f^k Q_1=0$ for $k\ge E$. On actual evaluation
the traces have grades $>-E$, since $2E>t$, and no
second carry reaches grade zero. Besides $\Res_X\bar Q_1$
the digit receives exactly
\[
       \sum_{k\ge E}([\Pi^k]\bar P_0(\Pi))\Res_X\bar f^k\bar Q_0
                       =\Res_X\bar P_0(\bar f)\bar Q_0 .
\]
This proves both identities by \eqref{det:der}, including
when reduction of a Laurent substitution is inseparable.
\end{proof}

\subsection{Comparison of determinants}
All logarithms of units with constant term one in $T$
are formal in $T$. In degrees below $p$ they can be
read over the integer ring. In the higher degrees we
use only logarithmic derivatives and the polynomial
$\mathcal L$ after reduction. For instance, if $U=1+V$
with $V$ of strictly positive $T$-order, then
\[
       d\log U-d\mathcal L(V)=\frac{(-V)^{p-1}}{1+V}\,dV
\]
for odd $p$, also with a parameter derivative in place
of $d$. For a derivation preserving insertion grades,
each term on the right has at least $p$ factors,
counting the differentiated one. This gives a gain
of $p(I+\Delta_i)$ for $U_i$.

\begin{definition}[Ordinary and nonordinary indices]
At an initial segment, possibly empty, use the character
\[
         \lambda_{A_i}(1+v)
              =\psi_F(\Tr_{L_i/F}(A_i\mathcal L(v)))
                                      \quad(\nu(v)\ge I+\Delta_i)
\]
with $p(I+\Delta_i)>t$. Call these indices ordinary.
At the remaining indices use \eqref{dc:lambda} and
\eqref{dc:fixed} with the disk hypotheses above, requiring
\begin{equation}\label{det:first}
           p(I+\Delta_i)>t-h_1-\nu_1
\end{equation}
for the constants of that disk. This suffices for a
character at one point by the proof of
Proposition~\ref{dc:ref}, since there is no change
of the monomial. At $L$ use the prescription of $m$
at $I$.
\end{definition}

In a list containing both kinds require the
individual ordinary trace coefficients of positive
degree in the truncated logarithm of $U_i$ to be of
grade $>-E$. For instance it suffices that
$-t+\omega_{L_i}+I+\Delta_i>-E$, by the trace ideal.
When a nonordinary index occurs require $t<2E$.

For every nonordinary $i$ and $l\ge p$ use the following
residue, with earlier parameters one:
\begin{equation}\label{det:high}
 H_i=-[T^l]\Res_X
 \left(D_1\bar a+\sum_{j<r}(D_{j+1}-D_j)B_{j+1}\right)
                                      d\log(1+T\bar b).
\end{equation}
Here $r$ refers to the powers on that disk. At successive
nonordinary indices $i-1,i$ require
\begin{equation}\label{det:switch}
 [z_i^{b_i}\cdots z_m^{b_m}]H_i
  =[z_i^{b_i}\cdots z_m^{b_m}]H_{i-1}|_{z_{i-1}=1}
                 \qquad (b_j\in p\mathbb Z_{>0}).
\end{equation}
For identical choices of the disk and reference this
is automatic by substitution, since the prime $X$ and
the lifted relations are unchanged. We shall verify
the other transitions separately.

\begin{proposition}[Successive determinants]\label{det:id}
Under these conditions, with $[\ ]_{<p}$ denoting the
positive degrees in $T$ less than $p$, we have
\begin{align}
 \lambda_A(1+y)&=\prod_{i=0}^m\lambda_{A_i}(U_i(1)_{\bf 1})
                                   \cdot\psi_F(\mathcal T),\label{det:main}\\
 \mathcal T&=\tr(C\mathcal L(y))_{\bf 1}
       -\sum_{i=0}^m\Tr_{L_i/F}\left(A_i
          [\log U_i(T)_{\bf 1}]_{<p}\big|_{T=1}\right).\nonumber
\end{align}
In $\mathcal T$ all terms of degrees at least three
can be omitted.
\end{proposition}
\begin{proof}
Let $F_i$ be the phase for $U_i(T)$ with its later
parameters retained. In a mixed list take the constant
digit for the ordinary terms and the residue in
\eqref{dc:lambda} for the others, in $k$ before applying
$\mathbf e_k$. One may reduce the determinant entries
before products in the latter formula, as a relative
error of grade $E$ is invisible by $E+h_r>t$.
The ordinary prescription on an entirely ordinary list
can be used directly in $F$.

In degrees below $p$ all phases are the traces of the
logarithm through those degrees by integration by parts,
as at the end of \S\ref{dc:sec}. Thus $\mathcal T$
is exactly the required correction there. At degree $l$
in that range it is the alternating difference in all
the parameters of
$(-1)^{l-1}\tr(Cy^l)/l$. Indeed group
the terms having a zero by their first zero, use the
action of $A_i$ there, and take the trace of the matrix
logarithm over $L_i$. The remaining alternating sum is
the logarithm of \eqref{det:signed}. Hence the grade
is at least $-t+lI+\sum_i\delta_i=lI-J_f$, positive for
$l\ge3$. If all indices are ordinary, terms of degree
$\ge p$ vanish separately by $pI>t$, proving the formula.

Fix $l\ge p$ for the rest of the proof. The logarithmic
derivative $\partial_j$ in any later parameter gives
\begin{equation}\label{det:earlier}
 \partial_j F_i=
     [\Tr_{L_i/F}(A_i(\partial_j U_i)/U_i)]_0\qquad(j>i).
\end{equation}
Indeed in \eqref{dc:lambda} integrate by parts in the
field variable. The defect from replacing the derivative
of $\mathcal L(U_i-1)$ by that of $\log U_i$ against
$D_1d\widehat A_i$ has grade
$\ge h_1-t+\nu_1+p(I+\Delta_i)>0$. Additional powers
in \eqref{dc:multi} have zero differential. Apply
\eqref{dc:trace}. On ordinary indices the error has
grade at least $-t+p(I+\Delta_i)>0$. The digit of
a traced coefficient of grade $>-E$ commutes with
multiplication by integers reduced modulo $p$, which
justifies the parameter derivative in this argument.

We recall the formal power calculation. A residue of
a joint $R$-th power times $d_X\log V$, for a formal
unit $V$ with positive $X$-order increment, is a joint
$R$-th power in the remaining variables, including $T$.
The factorization into $1-cX^j$ used in
Theorem~\ref{dc:char} works over the formal coefficient
ring. Each positive parameter exponent, and $l$ itself,
must then be divisible by $R$ for a nonzero term.
This applies to each summand of \eqref{det:high} beyond
the first, with $R=R_j$. In particular all their
parameter derivatives vanish.

At stage $i$ retain any fixed exponents $b_j$ positive
multiples of $p$ for $j>i$. With those coefficients
understood, the following two identities hold:
\begin{align}
 \partial_i H_i&=[T^l]
     [\tr(C(\partial_i\mathcal S)\mathcal S^{-1})]_0,
                                                 \label{det:vary}\\
 H_i|_{z_i=0}&=[T^l] F_i .\label{det:zero}
\end{align}
For the derivative, differentiate the first term of
\eqref{det:high} and integrate by parts. Both terms
containing derivatives of $\bar a$ are invisible,
since its approximation $B_1$ is jointly a $p$-th
power and the error contributes in grades at least
\[
 h_1-t+\nu_1+lI+\sum_{j>i}b_j\delta_j
                 \ge h_1-t+\nu_1+p(I+\Delta_i)>0 .
\]
The remaining expression is \eqref{det:digit} times
$(-1)^{l-1}$. For the second identity the term with
$\mathcal L(U_i-1)$ in \eqref{dc:lambda} vanishes
at the indicated coefficients by the very same bound
on each product. In the other terms use the residue
norm identity in Theorem~\ref{dc:char} for the prime
of $L_i$ expressed in $X$. Its leading index is
$n/D_i$, and the remaining slots give a basis by
their distinct grades modulo the grid of $L_i$.
The determinant over this field therefore gives the
norm for the formal substitution, also after reduction.
The literal substitutions of the multipliers have been
checked above. The signed product retains precisely the
terms containing every later variable in the logarithmic
differential. This proves \eqref{det:zero}.

At all ones $H_m$ gives the final phase in degree $l$,
because $\mathcal L(T\bar b)$ has no such term.
Subtract the sum of $[T^l]F_a$ and descend in $i$ from
$m$. At each stage retain the later exponents above,
with $z_{a+1},\ldots,z_{i-1}$ set equal to one in the
terms $F_a$, $a<i$. The constant in $z_i$ cancels
against $[T^l]F_i$ by \eqref{det:zero}, since every
earlier term contains $z_i$. For $b_i>0$ prime to $p$
apply $\partial_i$. Equations \eqref{det:vary} and
\eqref{det:earlier} give the alternating difference
over all preceding parameters of the trace in
\eqref{det:vary}, at the specified exponents. Indeed
at the first zero the logarithmic derivative of the
determinant is the trace of the matrix logarithmic
derivative, while the retained positive exponents
exclude the remaining zero specializations. Its grade is
at least
\[
     -t+lI+\sum_{j<i}\delta_j+\sum_{j\ge i}b_j\delta_j
                     \ge lI-J_f>0 .
\]
The derivative of the matrix in the same filtered basis
preserves every insertion gain. Thus the digit vanishes
and we may divide by $b_i$ in $k$. Only positive
multiples of $p$ remain, exactly as required for
\eqref{det:switch}. This continues the descent.

At the first nonordinary index $i$, put
$\Delta_{-1}=t-J_f$. We have $p(I+\Delta_{i-1})>t$,
using \eqref{det:half} if $i=0$. Give $z_i$ weight
$-\delta_i$ as well for a final crude bound on
\eqref{det:high}. All normalized lifted series then
have nonnegative grade. Division by units with fixed
leading monomial preserves that assertion and the
already performed carries only increase grades. Thus
each multiplier has grade at least $-t$. With the
remaining exponents we have gain
$lI+\sum_{j\ge i} b_j\delta_j\ge p(I+\Delta_{i-1})$.
This kills $H_i$ and every earlier ordinary coefficient.
All evaluations used only finitely many terms at each
needed precision. This proves \eqref{det:main}.
\end{proof}

\subsection{The repeated action}

\begin{corollary}[The repeated action]
Let $\Gamma_i$ denote the repeated companion of $P_i$
in the reduced basis, and put $\Gamma_{-1}=0$. Assume
the earlier simple characters use the indicated scalar
prescriptions on the increments at $I+\Delta_i$ and
above. Then
\begin{equation}\label{det:actual}
 \lambda_A(1+y)=\theta_{\Gamma_m}(1+y)
       \psi_F\big(\tr((C-\Gamma_m)(y-y^2/2))\big)
\end{equation}
at all ones, with the repeated and strict rules of
\S\ref{split:prescribed}.
\end{corollary}

\begin{proof}
Starting with $R_{m+1}=\mathcal S$, set successively
\[
         V_i=R_{i+1}|_{z_i=0},\qquad R_i=R_{i+1}V_i^{-1}.
\]
At every stage the later parameters still occur in each
increment term. At degree $l$ the bound on $R_i-1$ is
$lI+B_{i-1}-J_f$. At earlier parameters one, $V_i$ is
$L_i$-linear with determinant $U_i$, by expanding the
successive divisions. Its increment has grade at least
$I+\Delta_i$. The remaining factor is strict at
$B_{i-1}/2$ by \eqref{det:half}. In detail, $R_0$
is strict for the first field, and recursively
$R_i=R_{i-1}V_{i-1}$ at all ones belongs to the group
of $\Gamma_{i-1}$ by \eqref{split:rec}. Its strict grade
allows \eqref{split:strictchange} for $\Gamma_i$.
The scalar parts thus give the product of
\eqref{det:main}. The remaining phase, including the
correction in \eqref{det:actual}, is the trace of
\[
 (C-\Gamma_m)(y-y^2/2)+
                 \sum_{i=0}^m(\Gamma_i-\Gamma_{i-1})(R_i-1).
\]
Terms of degrees at least three have positive grade
by $3I>J_f$, since
$\nu(\Gamma_i-\Gamma_{i-1})\ge-B_{i-1}$. Replacing
$R_i-1$ by the logarithm through degree two makes
no change by $2I+B_{i-1}>2J_f$. Telescope using
$R_{i+1}=R_iV_i$. The quadratic commutator has trace
zero against $\Gamma_i$ as $V_i$ commutes with
$\Gamma_i$. The traces against the $V_i$ give the
field traces of the logarithms of their determinants.
This gives exactly $\mathcal T$ and proves
\eqref{det:actual}. The calculation covers one final
string since its eliminated variable only needs the
specified lower bound on its grade.
\end{proof}

\section{An additional differential in degree \texorpdfstring{$p^2$}{p squared}}
\label{corr:sec}
In degree $d=p^2$ the test $pI>t-Z$ for comparing
two different points may fail. We give a modification
with a condition involving the differential of the
prime monomial on their compositum.

\begin{lemma}[Absolute ramification]
For any disk as in Lemma~\ref{ct:disk},
\begin{equation}\label{corr:absolute}
                             E\ge(1-1/p)Z .
\end{equation}
\end{lemma}
\begin{proof}
The permutation action of the upper ramification
group is transitive through $Z$, by \eqref{ct:prime}.
Pass to a tame extension on which the image in the
Galois closure is the wild inertia group. A maximal
subgroup containing a point stabilizer has index $p$
and is normal. The resulting degree-$p$ character has
break at least $Z$ in ground grades. Its break is at
most $pE/(p-1)$ by local reciprocity, since at any
larger grade the units are $p$-th powers by the logarithm
and exponential. The tame change preserves these bounds
in ground grades.
\end{proof}

Retain \eqref{dc:diskdata} for $d=p^2$, and write
\[
       \rho=(t-Z)/p,\quad h=Z-c,\quad h_+=Z-pc,\quad
       G=G_1,\quad \nu_1=(u-2c-\eta)_+ .
\]
For a variable $Y$ of grade $1/d$ form
\[
      L_b(Y)=[V^b]\big(G(Y(1+V))/G(Y)-1\big),\qquad
                    L_p=L_p^{(0)}+pL_p^{(1)} .
\]
In the numerator for $L_p$ take separately indices of
exact $p$-part $p$ and indices divisible by $p^2$,
using the common denominator. The latter contributions
are divisible by $p$. Thus $L_p^{(0)}$ has grade at
least $h_+$ and $L_p^{(1)}$ has nonnegative grade.
Use the unique roots
\begin{align}
 L_*&=\bar L_p^{(0)}+\bar P_0(\bar G)\bar L_p^{(1)},\nonumber\\
 C_*^p&=\bar A_1 L_*,\qquad C_d^p=\bar A_1\bar L_d ,
                                               \label{corr:root}
\end{align}
where $A_1$ here is the part of the reference series
$A_L$ supported on multiples of $p$. All exponents
are multiples of $p$ before taking roots. By
\eqref{corr:absolute}, $E\ge h_+$, so that
$\nu(C_*)\ge-\rho-c$ and $\nu(C_d)\ge-t/p$.

\begin{definition}[Corrected prescription]
In a field $M$ of computation write $y$ for the reduced
prime series of $x(A)$, in the variable $X$ of $M$.
Define
\begin{equation}\label{corr:def}
 \lambda_A^+(1+b)=\lambda_A(1+b)\,
   \mathbf e_{k_M}\Res_X\mathcal L(\widehat b)C_*(y)\,d\log y .
\end{equation}
Throughout, a differential in $X$ uses $dX/X$ as basis.
\end{definition}

\begin{proposition}[The quotient of the correcting characters]\label{corr:quot}
When
\begin{equation}\label{corr:tests}
        pI>J+2c+\eta,\qquad pI>\rho+c,\qquad E>\rho+c
\end{equation}
this is a character on increments of grade at least $I$,
independent of the prime of computation and compatible
with norms. For two points as in Proposition~\ref{dc:ref},
suppose on the common field additionally that
\begin{equation}\label{corr:extra}
               I+c>\rho,\qquad I+\nu(d\log y)>\rho .
\end{equation}
Then \eqref{dc:quot} holds for the corrected characters.
\end{proposition}
\begin{proof}
The original character at a fixed point uses just
$pI>t-h-\nu_1$ by Proposition~\ref{dc:ref}. For the additional
factor substitution is literal up to a gain $E$,
and the logarithm defect has grade at least $pI$.
The differential trace identity in the proof of
Theorem~\ref{dc:char} gives norm compatibility, also
for inseparable substitutions after reduction.

Use the second point as numerator and write
$y'=y(1+V)$, $\nu(V)\ge c$. Change the coefficient
first, leaving $D=D_1$ fixed. This gives the required
literal trace for $A'-A$ since $pI>t-h-u$.
In changing $D$ to $D'$ use \eqref{dc:change}. The
change is a $p$-th power through $t$, of grade at
least $Z$. In its product we can use $\bar A_1(y)$
in place of the coefficient, dropping the term involving
the derivative of the coefficient. In fact the error
gains $\nu_1$ and $pI>t-Z-\nu_1$ permits truncation,
after which the two errors cancel by parts. Thus the
extra phase before correction is
\[
           -\Res_X(D'-D)\bar A_1(y)\,d\log(1+\widehat b).
\]
Through $t$, modulo $p$-th powers above $t-pI$, we have
\begin{equation}\label{corr:both}
                  D'-D=-L_*(y)V^p-\bar L_d(y)V^d .
\end{equation}
Indeed the carried difference equals the negative
carried change of $G$ divided by $G$, since the change
has relative grade at least $Z$ and $Z+h>t$.
For indices of exact $p$-part $p$ the excess is at
least $h_+$ and all carries disappear. After degree
$p$ the remaining powers of $V$ have grade at least
$h_++2pc=Z+pc$ including the excess. For indices
divisible by $p^2$, reduction gives only powers divisible
by $d$, of grade at least $Z$ and after degree $d$
at least $2Z$. A single carry matters only at a multiple
of $p$, by the binomial estimate in the proof of
\eqref{dc:change}. From degree $2p$ on its grade is
at least $E+2pc\ge Z+pc$. In degree $p$ one can replace
$p$ by $\bar P_0(\bar G(y))$ since $E+h>t$.
All omitted terms through $t$ are $p$-th powers,
and $Z+pc>t-pI$ by \eqref{corr:extra}. This proves
\eqref{corr:both}.

The omitted powers have zero residue by the logarithmic
residue calculation. Applying it once again and taking
absolute trace, we obtain
\[
    \Res_X\big(C_*(y)V+C_d(y)V^p\big)d\log(1+\widehat b).
\]
Both multipliers have grade at least $-\rho$ since
$-t/p+pc=-\rho$. Truncate the logarithm by
\eqref{corr:tests}. The differential of the second
multiplier has grade at least $-\rho+\nu(d\log y)$
because $d(V^p)=0$. Thus its residue vanishes by
parts and \eqref{corr:extra}. The first contributes
$-\Res_X\mathcal L(\widehat b)d(C_*(y)V)$. Finally
\[
 C_*(y')\,d\log y'-C_*(y)\,d\log y=d(C_*(y)V)
                      \pmod{\text{grades }\ge-\rho+c}
\]
by expansion, since every omitted term contains at
least two factors $V$ or $dV$. This cancels the
remaining residue by $I+c>\rho$. The second test
of \eqref{corr:extra} is symmetric in the two points
under the first test.
\end{proof}

\begin{lemma}[Differential in a subfield]
For an element
$z\ne0$ of a subfield $N$ in $M$, after extending constants,
\begin{equation}\label{corr:diff}
       \nu(d\log\widehat z)\ge\min(E,\omega_M-\omega_N).
\end{equation}
\end{lemma}
\begin{proof}
For a prime of $N$ its digit series minus that prime
prepares to the relative Eisenstein polynomial over $N$.
Differentiate at a prime of $M$ and multiply by the
ratio of the primes. The result has grade
$\omega_M-\omega_N$ by transitivity of the different.
Reduction is accurate below $E$. Apply the chain rule
to the digit series of $z$ in the smaller prime, again
below relative precision $E$.
\end{proof}

\section{Changing the field prescription at a half index}
\label{sw:sec}
Use the list of \S\ref{det:sec} with the hypotheses
of Lemma~\ref{ct:disk} at each proper radius, including
the internal contacts there. Assume each later point
belongs to the earlier disks. At an index of equality
assume a reference with the different bound in
\eqref{dc:diskdata} is available for arbitrarily small
$\eta>0$. In this section scale numerical grades to $t=1$.
Suppose at every such index
\begin{equation}\label{sw:cut}
         D_i B_i>
      \begin{cases}
         4.4&D_i=p,\\
         4.45&D_i=p^2,\\
         6.25&D_i\ge p^3 .
      \end{cases}
\end{equation}
For each proper field use the most recent index of
equality $i$, including itself, and write
\[
 d=D_i,\quad H=B_i,\quad C=Z_o/d,\quad
 Z_o=Z_i=1-u_o-H+C,\quad u_o=1-s_i .
\]
For $H>3/p$ use the ordinary prescription. Otherwise
use the fixed monomial of that disk with last power
$d/p$. For $d=p^2$ and $dH\le6.25$ we also permit
\eqref{corr:def}, with the same choice throughout
the interval using this disk. At the final field take
the prescription of the last proper radius.

\begin{theorem}[Change of prescription]\label{sw:main}
For $I=J_f/2-\varepsilon$ with sufficiently small positive
$\varepsilon,\eta$, \eqref{det:main} holds, including
the quadratic simplification. Thus \eqref{det:actual}
holds with the earlier scalar prescriptions there.
On a field starting a new disk the prescriptions for
the preceding and the new disk agree on increments at
or just below half the preceding height and above.
\end{theorem}
\begin{proof}
First omit the additional differential. On the interval
of the disk let $B$ be the height at a proper field.
By Corollary~\ref{ct:loss},
\begin{equation}\label{sw:constant}
 H-B\le a_d C,\qquad
          a_d=1+\frac1{(1-1/p)(p-1)-1/d}<1.112 .
\end{equation}
Here $Z_o\le1$ by $H>C$ (equivalently $dH>1-u_o$).
Thus $dB>3.288$, $C<.305B$ and $H<1.34B$.
For $d\ge p^3$ use $dB>5.138$, $C<.195B$ and
$H<1.217B$. The successive drops give
\[
   u_o\le(1-H)/p,\qquad  u-u_o\le(H-J)/(pd)
\]
at any later height $J$ with $u=1-s_j$.

For $H>3/p$ one has $B>2.89/p$, using the first
of \eqref{sw:cut} when $d=p$. Otherwise $d\ge p^2$,
$Z_o\ge1-4/p$ and $E\ge(1-1/p)Z_o$ by
\eqref{corr:absolute}. Thus $h_r=(1-p^{-2})Z_o$,
$h_{r+1}=(1-p^{-1})Z_o$ meet the absolute tests of
\eqref{dc:diskdata}. We have
\[
   I+B-J_f\ge B/2-\varepsilon,\qquad
                p(B/2-\varepsilon)>H+2C+\eta ,
\]
so \eqref{det:first} holds. The ordinary trace coefficients
in a mixed list have grade at least $-u_a-J_f+I>-E$,
where $u_a=1-s_a$ at the ordinary field. Indeed
$\omega_{L_a}\ge s_a-B_a$ by the internal contacts,
$u_a\le1/p$, $J_f\le3/p$ and $E\ge(1-1/p)(1-4/p)$.
Shrinking $\varepsilon$ after the gaps are fixed gives
\eqref{det:half}. Thus only \eqref{det:switch} for
two different nonordinary disks needs verification.

\subsection{The two weights}
Let $j$ be the next index of equality after $i$. Write
\[
 \begin{aligned}
 B&=B_{j-1},\quad J=B_j,\quad \delta=B-J,\quad n=D_j,\\
 Z&=1-u-J+c,\qquad c=Z/n,\qquad u=1-s_j .
 \end{aligned}
\]
Write $R_l=d/p,\ R_r=n/p$ so $r>l$.
For the coefficient test \eqref{det:switch}, give later
parameters their full negative insertion weights and put
$q_0=I+J-J_f$. For $\delta\le1/d$ give $z_j$ weight
zero and put $q=q_0$. For $\delta>1/d$ give it weight
$-(\delta-C)$ and put $q=q_0+\delta-C$. In this case
$Z\ge Z_o$ since
\[
     Z-Z_o\ge (1-1/(pd))(H-J)-C+c,\qquad
                Z_o\le1-H+C<1-1/(pd).
\]
Also $c<C$ by $Z_o\ge1-4/p$. In both cases
\begin{equation}\label{sw:q}
         q_0\ge J/2-\varepsilon,\qquad
                      q\ge(B-1/d)/2-\varepsilon .
\end{equation}
A joint $R_a$-th power multiplying the logarithmic
differential supplies gain at least $R_a q$ from unit
and parameter exponents in the retained residue.

Use superscripts $o,n$ for the preceding and new
potentials and approximants and for the bounds
$h_a,\nu_a$ of \eqref{dc:diskdata}. Write
$h'_a,\nu'_a$ for the lesser bounds at common powers.
Denote the common residue coefficient by $A$.
We need the following estimates through grade one.
\begin{enumerate}
\item $D^n_a-D^o_a$ is a joint $R_a$-th power of grade
at least $h'_a$. For the second weighting its positive
$z_j$-powers have grade at least $Z_o$. For the first
weighting terms of $z_j$-degree at least $R_a$ have
grade at least $\min(h^n_a,h^o_a+R_a\delta)$.
\item $D^n_{a+1}-D^n_a$ is a joint $R_a$-th power
of grade at least $h^n_{a+1}$, also when $a\ge l$.
\item $A-B^o_a$ has gain at least $\nu^o_a$ over $-1$,
and $B^n_a-B^o_a$ has gain at least $\nu'_a$.
\end{enumerate}
For the first weighting use \S\ref{det:sec}, retaining
the full insertion gains on the preceding disk. For
the second, work with the ratio of denominators giving
the potential difference by \eqref{dc:carry}. The
constant term of the carried ratio minus one has grade
at least $h'_a$. The monomial in either denominator
has relative gain at least $b C$ in degree $b>0$ of
$z_j$ by the implicit equations. For either pair
$(Z_*,c_*)=(Z_o,C),(Z,c)$, a term of exact $p$-part $P$
in the reference prime series has therefore positive
changes of excess at least
\[
          \max(0,Z_*-Pc_*)+PC
\]
modulo $p$, using \eqref{ct:excess} and the lower
contact $c_*$. With one carry replace $PC$ by
$E+(P/p)C$, by the binomial estimate. Both bounds
are at least $Z_*$ by \eqref{corr:absolute}, including
$P$ at least the field degree. The positive changes
in the ground prime have relative gain $>1-E$ after
reduction, by the preceding denominator and its potential.
Thus the series replacing $p$ on a divided coefficient
can be taken at $z_j=0$ for this estimate.

The same bounds hold on division by the normalized
units. In particular low coefficients of the ratio
minus one are divisible by $p$ through $1-E$.
The carried ratio represents the difference of
potentials since the products of two errors exceed
precision one, as in the proof of \eqref{dc:fixed}.
This proves the first assertion. Compare two new
denominators directly for the second, keeping the
new bound even beyond the last common power. For the
third, positive changes in the approximants have gain
at least $(u_*-c_*-\eta)_+$ by the analogous calculation
below gain $E$ using the reference coefficient series.
At degree zero use the individual bounds. This proves
the third assertion. Joint power support persists
since the support calculation concerns the exponents
themselves. Terms already omitted above precision one
at weight zero cannot contribute in ordinary grades.

\subsection{The difference of the multipliers}
By \eqref{dc:multi} and \eqref{dc:telescope} the
difference, new minus preceding, is
\begin{align}
 &(D^n_1-D^o_1)(A-B^o_1)\nonumber\\
 &\quad+\sum_{a<l}(D^n_a-D^o_a)(B^o_a-B^o_{a+1})
                  +(D^n_l-D^o_l)B^o_l\label{sw:full}\\
 &\quad+\sum_{a<l}(D^n_{a+1}-D^n_a)(B^n_{a+1}-B^o_{a+1})
        +\sum_{l\le a<r}(D^n_{a+1}-D^n_a)B^n_{a+1}.\nonumber
\end{align}
Use the positive exponents in \eqref{det:switch}.
For the first line $pq>1-h'_1-\nu^o_1$ suffices.
The right side is at most $H+2C+H/(pd)+\eta$,
and \eqref{sw:q} with $dB>3.288$ proves the inequality.
For the first sum with $a<l$ it suffices to have
\[
       R_a q>H+(R_a+R_{a-1}+1)C+H/(pd)+\eta ,
\]
by $h'_a,\nu^o_{a+1}$. For the other sum with $a<l$
replace $R_{a-1}C$ on this right side by $R_a c$,
using $h^n_{a+1},\nu'_{a+1}$. These products are joint
$R_a$-th powers. Both tests hold after division by
$R_a\ge11$, since $d\ge p^3$ when they occur,
$q>.402B$, $C<.195B$, $c<B/(5.138p)$ and $H<1.217B$.

For the final sum it suffices to prove
\begin{equation}\label{sw:last}
                      (d/p)q>1-h^n_{l+1}.
\end{equation}
Indeed increasing $R_a$ to $pR_a$ adds at most
$(p-1)R_a c$ to the required bound and $q>c$.
For the remaining product with $B^o_l$, separate
the constant and positive powers of $z_j$ in
$D^n_l-D^o_l$. The constant can contribute only with
$z_j$-degree at least $R_l$ in the other factors,
including the logarithmic differential. Those factors
have the full insertion gains in ordinary weights.
For the positive part all nonzero exponents are
multiples of $R_l$. By the first estimate above, in
addition to \eqref{sw:last} it thus suffices to have
\begin{equation}\label{sw:old}
       (d/p)(q_0+\delta)>1-h^o_l,\qquad
                   (d/p)q>1-Z_o\quad(\delta>1/d).
\end{equation}
Here the bound with $h^n_l$ follows from \eqref{sw:last}.

\subsection{The last power}
For $d\ge p^3$, multiply \eqref{sw:last} and
\eqref{sw:old} by $p$. Each left side is at least
$(dB-1)/2-d\varepsilon$ and the right sides are at most
\[
                         1+pB+2/p+1/p^2 .
\]
Indeed $p(H-B)\le1.112p/d$, $p R_l c\le1/p$,
$pR_{l-1}C\le1/p$ and $pu,pu_o\le1$. The comparison
follows from $dB>5.138$, $p/d\le1/p^2$.

For $d=p^2$ put $X=dH>4.45$ and test the strict
inequalities at zero tolerances. For the first of
\eqref{sw:old} we can use
\[
                (X-1.112)/2>1+X/p+1/p .
\]
For the second, $Z_o\ge p(1-H)/(p+1)$ by
$u_o\le(1-H)/p$. From $q\ge B/2+\delta/2-C$ and
\eqref{sw:constant} it suffices that
\[
     (X+1)/2-p+(p-1.556)\frac p{p+1}(1-X/p^2)>0 .
\]
This is increasing in $X$, and at $4.45$ multiplication
by $p(p+1)$ gives
\[
           8.3982+1.993(p-11)+.169(p-11)^2>0 .
\]

For \eqref{sw:last} use the bound $u\le u_o+H/(pd)$,
and $pR_lc\le d/n$. It suffices to check at
$J_*=B-1/d$, since for $J\ge J_*$ the bound $q\ge J/2$
increases faster in the comparison than the required
right side, and for $J<J_*$ the bound $q\ge J_*/2$
suffices. The test becomes
\begin{equation}\label{sw:square}
       (1/2-1/p)(X-1-a_d Z_o)>p u_o+H/d+d/n .
\end{equation}
For $j=i+1$ omit $a_d Z_o$ since $B=H$, and use
$d/n\le1/p$. This gives the assertion already at
$X=4.45$ and $p=11$. Otherwise $d/n\le1/p^2$.
The worst value of $u_o$ is its maximum, since
$Z_o=(1-H-u_o)/(1-1/d)$. At eleven the left side
is at least
\[
    (1/2-1/11)(4.45-1-1.112\cdot11/12)>.99 ,
\]
and the right side at most
$1-4.45(1-1/d)/d+1/d<.973$. At $p\ge13$ the lower
bound $(1/2-1/p)(4.45-1-1.112p/(p+1))$ increases
by differentiation and exceeds $1.02$, whereas the
right side is at most $1+1/p^2$. This proves the
transition, and hence the determinant comparison.

On a single field with the same coefficient the
comparison at $B/2-\varepsilon$ uses \eqref{sw:full}
without parameters, $q=B/2-\varepsilon$. The first
product and two short sums disappear by the same
tests. For the last power one needs
$(d/p)q>\max(1-h_l^o,1-h_{l+1}^n)$. The preceding
large degree test still applies. At $d=p^2$ the first
bound follows as for \eqref{sw:old}, and the second
from $dB/2>1+pB+1/p$ since $dB>4.45-1.112$.
All lower degrees agree by the literal trace. With an
ordinary preceding choice use $p(B/2-\varepsilon)>1$.

\subsection{Ending the additional differential}
Now take $d=p^2$ and $4.45<X=dH\le6.25$.
Put $\rho=(1-Z_o)/p$. If $i=0$, $Z_o=1-H$.
Otherwise the preceding degree is $p$, of height
$B_*>4.4/p$, and
\[
      Z_o=1-H-(1-B_*)/(p+1)
\]
by the two successive drops. Thus
$\rho/H<1/p+(p-4.4)/(4.4(p+1))<1/4.4$ in this last
case. In either case $\rho+C<.46H$. In particular
\eqref{corr:tests} holds at the increased increment
grades of this interval by \eqref{sw:constant}. The
initial gap $\delta_i$ exceeds $\rho+C$, using
$B_{-1}=1$ if necessary.

Use the series of \S\ref{det:sec} with parameters
beginning at $i$. Write $y$ for the reduced series
of the monomial of this disk. Take the single phase
\[
                  \Res_X\mathcal L(T\bar b)\,C_*(y)\,d\log y .
\]
Positive powers of $z_i$ disappear by the initial
gap, since the substitution in $C_*$ and the logarithmic
derivative preserve the insertion gains. At a first
zero $z_a=0$ on this interval, with preceding parameters
one, $y$ is obtained from the field $L_a$. In degrees
below $p$ the differential trace identity gives the
correction on the determinant there. Take the alternating
sum in all the remaining variables to obtain that on
$U_a$. Its terms of degree at least $p$ have gain
$\ge pI+B_a-J_f\ge B_a-p\varepsilon>\rho+C$ and
vanish, since each later parameter occurs. Errors
of gain $E$ disappear as well. Thus when the disk
continues to the end, taking the alternating difference
from $i$ onward proves the identity for the corrections
alone. When another disk begins at $j$, grouping by
the first zero leaves only the expression with all
parameters before $j$ equal to one, and all parameters
from $j$ on occurring in positive degree.

The remaining expression has grade at least
\begin{equation}\label{sw:one}
                 J/2+\delta-\rho-C-\varepsilon .
\end{equation}
We give a second estimate using weight zero on $z_j$
and the negative insertion weights thereafter.
In these weights
\begin{equation}\label{sw:dy}
             \nu(d\log y)\ge C-(1+1/(p-1))c-O(\eta).
\end{equation}
Indeed take the minimizing reference on the new disk.
Its prime contacts are at least $c$, and the sum of
their excesses over $c$ is at most $c+\eta$. The
largest contact occurs at least $p-1$ times since
the equivalence classes at that contact have equal
size a power of $p$ by transitivity. Hence this contact
is at most $c+(c+\eta)/(p-1)$. In the new prime expand
the preceding monomial, whose values on this disk have
mutual relative contact at least $C$. By
\eqref{ct:excess} every nonmultiple of $p$ in the
expansion has relative gain at least
$C-c-(c+\eta)/(p-1)$, since the different bound
is larger. Substituting the new prime monomial of
any point gives the preceding monomial through relative
gains $<C-c-\eta$. In fact in Hasse degree $b<n$
use \eqref{ct:hasse} with $C_b-bc\le c+\eta$ and
the relative displacement bound $C$. Degrees at least
$n$ gain $nc=Z>C$. Compare with the value at the
reference. All gains needed here are below $E$.
The specialization argument in \S\ref{det:sec} transfers
this assertion to the weighted series. Differentiation
kills the multiples of $p$ and proves \eqref{sw:dy}.

The second lower bound for the remaining expression
is therefore $J/2-\rho-1.1c-\varepsilon-O(\eta)$.
Taking the mean with \eqref{sw:one}, it suffices that
\begin{equation}\label{sw:tight}
                        B/2-\rho-C/2-.55c>0 .
\end{equation}
When $n=pd$ we have $B=H$ and may use
$\rho+C<.46H$, $c\le1/(pd)$. For $n\ge p^2d$ it
suffices by \eqref{sw:constant} and the lower bound
on $Z_o$ to have
\[
 X/2-p+(p-(1+a_d)/2)\frac p{p+1}(1-X/p^2)-.55/p^2>0 .
\]
It increases in $X$. At $4.45$ replace $a_d$ by
$1.111$ from above and multiply by $p^2(p+1)$.
The result at $p=11+b$ is
\[
             1.446225+16.725475b+3.3685b^2+.1695b^3>0 .
\]
This proves \eqref{sw:tight} and finishes the determinant
calculation. For the overlap on one field use
\eqref{sw:dy} directly at $B/2-\varepsilon$, since
\eqref{sw:tight} gives $B/2>\rho+1.1c$ by $C>1.1c$.
A correction just beginning is invisible at half its
preceding height by $B_*/2>2.2/p$, or by height one
for an initial disk. This proves the theorem.
\end{proof}

\section{The norm on the preceding field}
\label{nc:sec}
We need a calculation in which the increment of the norm
may be much smaller in absolute value than the original
increment. The discrepancy in the logarithm at degree
$p$ can still affect the preceding character. We retain
it by varying the prime series in the norm.

\subsection{A lower bound for the norm}

\begin{lemma}[The norm increment]
Let $W/N$ be total of degree $n$ a power of $p$, with
every relative prime contact at least $\delta/n$,
in common ground grades. Let $\nu(Y)\ge I>0$. For
a positive homogeneous degree $l<n$ in $\Nr_{W/N}(1+Y)$
the grade is at least
\begin{equation}\label{nc:gain}
                           lI+(1-l/n)\delta .
\end{equation}
The same estimate holds for the difference
$\mathcal L(\Nr_{W/N}(1+Y)-1)-\Tr_{W/N}(\mathcal L(Y))$,
which has no terms below degree $p$.
\end{lemma}
\begin{proof}
Group the monomials
in the conjugates by the orbits of their exponent vectors
in a Galois closure. At relative upper index $\delta$
the ramification group is transitive on the embeddings
of $W$. Each orbit of an exponent vector under that
group has size at least $n/l$, by counting the incidences
with its nonempty support. Through this index all such
orbit sizes are at least $n/l$, also for each conjugate
vector. Thus the field of the stabilizer has normalized
wild different at least $(1-l/n)\delta$, by integrating
one minus the reciprocal orbit size. An unramified
extension in that field has no effect on this calculation.
The sum over the full orbit is a trace with integral
multiplier. Apply the trace ideal. For the logarithm
difference use the same reasoning and the determinant
logarithm through degree $p-1$, in which all denominators
are units. In particular if $I\ge\delta/n$ the two
bounds for the norm increment and the difference are
\[
           \min(nI,I+(1-1/n)\delta),\qquad
                         \min(nI,pI+(1-p/n)\delta).
\]
For the second bound here take $n\ge p$.
\end{proof}

\subsection{Deforming a prime series}
Take $F\subset N\subset W$ total with both degrees
powers of $p$ and $[W:N]=n\ge p^2$. Write $Q$ for a prime
variable of $N$, $X$ for that of $W$. Use digit lifts
$f(Q),\Gamma(Q)$ for $\pi,\gamma\in N$, where
$\nu(\gamma)\ge-t$, and $G(X)$ for the prime of $N$.
Take the part $G_0$ on multiples of $n$ and put
\[
 G_z=G_0+z(G-G_0),\qquad
 \lambda=(1-1/p)\delta,\qquad
           \phi_z=f(G_z)/f(G_0)-1 .
\]

\begin{lemma}[Deformation of the norm]
In the norm $V_z$ of $1+TY$ for $Q=G_z(X)$, computed
using a digit lift of $Y$, the coefficient of $T^l z^j$ in
$V_z-1$ has grade at least $lI+j\lambda$ before counting $p$.
\end{lemma}
\begin{proof}
By \eqref{ct:excess} over $N$,
$\nu(G/G_0-1)\ge\lambda$, since the sum of the smallest
$n-n/p$ contacts is at least $\lambda$. Use the powers of
$X$ below $n$ as a basis.

In changing from $G_0$ to $G_z$, every coefficient
of $z^j$ in a power of the prime gains $j\lambda$.
The inverse basis change has the same property by
successive substitution. Take weighted minors.
\end{proof}

Suppose in what follows that
\[
               2E>t,\quad nI>t,\qquad
           \nu(\bar\phi_z)\ge h_*>t/2 .
\]
Take the carried series
\begin{equation}\label{nc:pot}
              D_*(z)=[\phi_z]_\pi,\qquad D_*=D_*(1),
               \qquad \Gamma_*=\bar\Gamma(\bar G_0)
\end{equation}
with $P_0(f(G_0))$ supplying $p$. The unramified lifts
have $p$ of Laurent weight zero. Let $w_*=\omega_N$,
$b$ the largest prime contact of $N$. At an exponent
of exact $p$-part $P$, the excess of $f$ is at least
$\max(0,w_*-(P-1)b)$ by \eqref{ct:excess}, including
$P\ge[N:F]$ by the sum of the contacts. If
$\lambda>b$ we may take $h_*=w_*+\lambda$ whenever
this exceeds $t/2$. If the relative displacement of
$\gamma$ under all embeddings is at least $u_0$, and
$w_*\ge u_0$, then
\begin{equation}\label{nc:gamma}
       \nu([z^j]\bar\Gamma(\bar G_z))
                         \ge-t+u_0-b+\lambda\quad(j>0)
\end{equation}
when $\lambda>b$. Indeed a term of exact $p$-part $P$
gains $P\lambda$ in addition to excess at least
$\max(0,u_0-Pb)$. These are estimates in reduction.

\begin{lemma}[Ordinary prescription]\label{nc:ordinary}
Suppose $L=I+\lambda$, $pL>t$ and the actual norm
increment has grade $>t/p$. Require also
$\nu(D_*(z))\ge h_*$. Suppose
\[
     E+(n/p)I+\min(w_*,E)>t,\qquad pI+\eta_*+h_*>t ,
\]
where $\eta_*\ge0$ bounds from below the gains over
$-t$ in the positive $z$-degrees of $\bar\Gamma(\bar G_z)$.
Then the ordinary character of coefficient $\gamma$
on the norm equals the product of the trace character
of $\gamma\mathcal L(Y)$ on $W$ and the exponential
under $\mathbf e_{k_W}$ of the terms of degree at least
$p$ in $T$, evaluated at one, in
\begin{equation}\label{nc:target}
                 -\Res_X D_*\,\Gamma_*\,d\log(1+T\widehat Y).
\end{equation}
\end{lemma}
\begin{proof}
We explain the use of a lifted logarithm on $N$.
Apply \eqref{dc:functional} to the Laurent trace of
$\Gamma\log(1+U)$ for an integral series lift of an
increment of weight at least $I$. Two unit lifts
give a quotient $1+eZ$ with $Z$ of the same lower
weight, by preparation for $e=p-P_0(f(Q))$ in $Q$.
Division by $e$ when exact preserves Laurent order,
since its constant term $p$ is nonzero and has Laurent
weight zero. The trace sends integral series to integral
series and preserves a lower weight bound, by the weighted
powers basis. Here the logarithm is a formal series
in an increment of positive Laurent order. At any fixed
order only finitely many terms enter, before evaluation
in the local field. The change after division in the functional is a sum
of signed traces of
\[
                       \Gamma Z^l e^{l-1}/l .
\]
For $p\nmid l$ integrality is immediate. Otherwise
put $a=v_p(l)$. Terms with fewer than $a$ copies
of $p$ in the expansion of $e^{l-1}$ have weight
at least $-t+lI+(l-a)E>0$ since $l-a\ge p-1$.
The others are integral. Thus this computation is
independent of the lift. At an actual norm increment
of grade $>t/p$ we can use a lift at that grade,
where terms past degree $p-1$ vanish by Laurent order.
Consequently the lifted logarithm gives the required
ordinary character.

The lifted norm $V_1$ evaluates to the actual norm
by the weighted powers basis. By transitivity of
Laurent traces and the logarithm of a determinant
the phase is the unramified trace modulo the integers of
\begin{equation}\label{nc:lift}
       \Res_X\Gamma(G_z)\log(1+TY)
            \frac{d\log f(G_z)}{p-P_0(f(G_z))}
\end{equation}
at $T=z=1$. Here $Y$ in the lift denotes its integral
series. The formula follows from the trace and residue
identity of \S\ref{det:sec} coefficient by coefficient.
Degrees below $p$ are the actual trace terms, since
their denominators are units and integral lifted traces
specialize to the actual traces.

At $z=0$ we prove vanishing modulo the integers
coefficientwise. In the Laurent ring, writing $[s]$
for an integral series of weight at least $s$, we have
\[
                V_0-1\in[nI]+p[(n/p)I]+p^2[I].
\]
Indeed in the powers basis for passage from $X$ to
$X^n$, cyclic translation of an index subset leaves
its principal minor unchanged, by conjugation by the
weighted cyclic shift representing $X$. The diagonal
weights cancel in the minor. The orbit of an $l$-element
subset has size divisible by $n/\gcd(n,l)$. The
remaining change from $X^n$ to $G_0$ preserves weights.
In $\log V_0$ products involving a term at weight $nI$
are invisible even after division, by Laurent order.
A product of $j\ge2$ terms divisible by $p$ still
has at least $j-v_p(j)\ge2$ factors of $p$ after
division. In the functional only $1/p$ and $P_0/p^2$
can occur by $2E>t$. The remaining term with one
$p$ thus has weight at least $(n/p)I$ and matters
only against $P_0/p^2$. Take its residue on $N$
before tracing. The form $d\log f$ in reduction has
grade at least $\min(w_*,E)$ by the derivative
calculation in \eqref{corr:diff}. The first displayed
inequality of the lemma kills this last contribution.

Differentiate \eqref{nc:lift} in $z$ and integrate
by parts in $X$. Both $f$ and $\Gamma$ depend on $z$
through $G_z$. The derivative is
\[
       -\Res_X\Gamma(G_z)
        \frac{\partial_z\log(1+\phi_z)}{p-P_0(f(G_z))}
                                            d\log(1+TY).
\]
In degrees $l\ge p$ of $T$ and $j-1\ge p-1$ of $z$
the residue vanishes already in characteristic zero
since each of the $j$ insertions gains $\lambda$,
and $p(I+\lambda)>t$. Integrations in the remaining
$z$-degrees have unit denominators. Modulo integrals
the fraction in this last residue is represented to
the required precision by $p^{-1}\partial_z D_*(z)$.
Indeed for the term with $1/p$ use $2h_*>t$. For
the term with $P_0/p^2$, all coefficients of
$\partial_z\phi_z$ through $t-E$ are divisible by $p$.
Hence the denominator $1+\phi_z$ can be taken as one
and $P_0$ evaluated at $f(G_0)$ there. This also
permits replacing $\Gamma(G_z)$ by a lift of $\Gamma_*$
using $pI+\eta_*+h_*>t$. Integrating gives
\eqref{nc:target} since $D_*(0)=0$ and the omitted
$z$-degrees in this target also have gain at least
$p\lambda$. This proves the lemma.
\end{proof}

\subsection{The support at the other field}
A stronger bound will be needed when $\lambda>b$.

\begin{lemma}[Support of the carried series]
Suppose $\lambda>b$ and
\begin{equation}\label{nc:ceil}
                   E\ge(1-1/p)(w_*+\delta).
\end{equation}
Then $\nu(D_*(z))\ge w_*+\lambda$. Moreover for
$R_a=p^a$, $R_{a+1}\mid n$, the terms in $D_*$
off the $R_{a+1}$-multiples have grade at least
\begin{equation}\label{nc:off}
                         h_a^*=w_*+\delta-R_a\delta/n .
\end{equation}
\end{lemma}
\begin{proof}
For the first assertion positive changes in an exponent
of exact $p$-part $P$ gain at least $P\lambda$ modulo
$p$, and with one carry at least $E+(P/p)\lambda$.
Add the excess $\max(0,w_*-(P-1)b)$ and use
\eqref{nc:ceil}. For the second, in reduction one needs
$P\le R_a$ and a term of $G$ outside the multiples
of $R_{a+1}/P$. Such terms have excess at least
$(1-R_a/(nP))\delta$ by \eqref{ct:excess}. Raising
to $P$ and adding the preceding excess gives
\eqref{nc:off} since $b<\delta$.

For an exponent $a$ of exact $p$-part $P\ge p$,
regard $G_z^a$ as the product of $P$ copies of
$G_z^{a/P}$. If the index of a copy fails a divisibility test,
at least one factor $G_z$ in it has an index failing
the same test. A tuple contributing modulo $p^2$ can be taken
of cyclic period at most $p$, by grouping its rotations.
Thus $P/p\le R_a$ is necessary, and at least $P/p$
factors use terms outside the multiples of
$R_{a+1}/(P/p)$. Its excess after a carry is at least
\[
 E+\max(0,w_*-(P-1)b)+(P/p)\delta-R_a\delta/n
                                      \ge h_a^* .
\]
Indeed the two middle terms sum to at least
$(w_*+\delta)/p$ since $b<\delta$. For $P=1$ the
calculation without the carry suffices. The factors
for the denominator and the substitution for $p$
are supported on $n$-multiples. This proves the
assertions.
\end{proof}

We record how to match \eqref{nc:target} from another
field. Suppose on $W$ a prescription pulled back from
a disk of degree $n$ has final power $R_r=n/p$ and
data $Z,c,u,J$ as in \eqref{dc:diskdata}. Suppose
\[
   pI>t-h_1-\nu_1,\quad \nu(\widehat A-\Gamma_*)\ge-t+\nu_1,
       \quad h_r,\ w_*+\lambda,\ E>t/2 .
\]
Take $\lambda>b$ and \eqref{nc:ceil}. In
\eqref{dc:multi} use the following difference from
the target multiplier:
\begin{align}
 &D_1(\widehat A-\Gamma_*)+(D_r-D_*)\Gamma_*
                                                   \label{nc:comp}\\
 &\hspace{20mm}+\sum_{a<r}(D_{a+1}-D_a)(B_{a+1}-\Gamma_*).
 \nonumber
\end{align}

\begin{lemma}[Vanishing of the discrepancy]
If \eqref{nc:top} and \eqref{nc:split} below hold, the residue of
\eqref{nc:comp} against the unit logarithmic differential
vanishes in homogeneous degrees at least $p$.
\end{lemma}
\begin{proof}
Through $t$, $D_r-D_*$ is an $R_r$-th power. Indeed,
using the digit lift $f_W$ of the ground prime on $W$,
the ratio $f_W/f(G_0)-1$ evaluates to the same element
as $\phi_1$. Its reduction starts above $t/2$ since
that holds for $\bar\phi_1$ and $E>t/2$. The carried
values therefore agree through $t$, and the substitution
for $p$ can use $f(G_0)$ since agreement in reduction
holds through $t-E$. The denominator is supported on
$n$-multiples integrally. Apply the denominator comparison
of \eqref{dc:fixed} with this common numerator.

In homogeneous degrees at least $p$ the first term
in \eqref{nc:comp} has zero residue against the unit
logarithmic differential by the first test. The second
vanishes if
\begin{equation}\label{nc:top}
            R_r I>t-\min(h_r,w_*+\lambda).
\end{equation}
For the sum it suffices to have
\begin{align}
        R_a I&>t-\min(h_a,h_a^*)-\nu_{a+1},
                                                \label{nc:split}\\
        R_{a+1} I&>t-h_{a+1}-\nu_{a+1}\qquad(1\le a<r).
                                                \nonumber
\end{align}
Indeed split $D_{a+1}-D_a$ at the multiples of
$R_{a+1}$. Use the power residue calculation at that
power on the multiples. On the complement use it at
$R_a$, with the better lower grade $\min(h_a,h_a^*)$
since $D_{a+1}-D_*$ is an $R_{a+1}$-th power by
telescoping and \eqref{nc:off}. In both terms the
second factor is an $R_{a+1}$-th power with gain
at least $\nu_{a+1}$.
\end{proof}

\section{Comparison of the two norms at a change of disk}
\label{in:sec}
Continue with the hypotheses of Theorem~\ref{sw:main}.
Use the differential on each disk of degree $p^2$ with
height at most $6.25/p^2$.

\begin{definition}[Successive indices of equality]
We work at a new index of equality $j>0$. Write
\[
 \begin{aligned}
  n&=D_j,\quad B=B_{j-1},\quad J=B_j,\quad \delta=B-J,\\
  s&=s_{j-1}=1-u_0,\qquad s'=s_j=s-\delta/n=1-u .
 \end{aligned}
\]
The preceding index of equality $i$ has constants
$d,H,C,Z_o,u_o$ as in \S\ref{sw:sec}. Write $w$ for
the different $\omega$ of the unaltered field of degree
$D_{j-1}$. By \eqref{ct:eq},
\begin{equation}\label{in:equal}
       g=s-B,\quad w=g+w/n,\quad Z=w+\delta,\quad
                c=Z/n,\qquad 1-Z=J+u-c .
\end{equation}
\end{definition}

Use a preceding probe $N=F[\gamma]$ and a new point
$M=F[A]$, with the same grade and contact hypotheses
as in Lemma~\ref{ct:pair}, of degrees $D_{j-1},n$.
Assume the probes stay on their respective disks,
with the prime substitutions there, and
\begin{equation}\label{in:min}
 \begin{gathered}
   w_*=\omega_N,\quad 0\le\zeta=w-w_*\le w/n,\quad
              \mathcal H_N(C)\ge Z_o,\\
   f=\omega_M\le s'-J+c+\xi,\qquad
                  w_*=w\quad\text{if }n=p^2 .
 \end{gathered}
\end{equation}
Here $\xi$ is an arbitrarily small tolerance. The
hypotheses include the internal contacts for $A$ at
$s'$. All grades in numerical comparisons are scaled
by $t$ as in \S\ref{sw:sec}.

\begin{proposition}[Comparison on the compositum]\label{in:main}
Let $W=MN$, $\Omega=\omega_W=f+w_*-g$ and
$I_0=(s-\Omega)/2$. For $I$ sufficiently close to
$J/2-w/n$ from below, with sufficiently small tolerances,
\begin{equation}\label{in:norm}
 \frac{\lambda_A(\Nr_{W/M}(1+Y))}
      {\lambda_\gamma(\Nr_{W/N}(1+Y))}
      =\psi_F(\Tr_{W/F}((A-\gamma)\mathcal L(Y)))
                                  \qquad(\nu(Y)\ge I).
\end{equation}
The notation includes the prescribed correction where
applicable. In particular one may take the lower limit
strictly below $I_0$.
\end{proposition}
\begin{proof}
Use $\beta=1-1/p$, $\lambda=\beta\delta$, $L=I+\lambda$.
By \eqref{ct:sum}, \eqref{in:equal} and \eqref{in:min},
\[
                 2I_0\ge J-2w/n-\xi .
\]
Here and in the strict estimates below first choose a
positive loss $\tau$ at $I=J/2-w/n-\tau$ within the
available margins, then take $\xi<2\tau$. This gives
$I<I_0$. We have $Z<1$ and $nI>1.19$, since $nJ>4.45$
and $w<1$. Also $I>\delta/n$ since $\delta<1$.
Write $b$ for the largest prime contact of $N$.
By $\mathcal H_N(C)\ge Z_o$ and the size of the last
cluster as in \eqref{sw:dy},
\begin{equation}\label{in:contact}
 b\le C+\frac{w_*-Z_o+C}{p-1}
   \le C+\frac{1.112C+w/n}{p-1}<.343B .
\end{equation}
Here we used \eqref{sw:constant} and
$w/n<B/(3.288p)$. On $W/N$ the prime contacts
are the internal coefficient contacts at $s$ by
Lemma~\ref{ct:pair}, so at least $\delta/n$.
By \eqref{nc:gain} the norm increment to $N$ has grade
at least $L$, since $nI>1$ and $I+\lambda<B$.
Use the series of \S\ref{nc:sec} on this extension.

\subsection{A drop of at least half}
Suppose $\delta\ge B/2$. Under the remaining hypotheses
the new index must in fact be an index of equality, since
otherwise $B/2\le H-J\le1.112C<.34B$ by
Corollary~\ref{ct:loss}. We have $b<\lambda$ and
\begin{equation}\label{in:long}
 L\ge(1/4+\beta/2)B-1/n-o(1)>.676B .
\end{equation}
Here and below $o(1)$ denotes a loss tending to zero
with the tolerances on a fixed finite list. If
$J>3/p$, then $pI>1$ by $n\ge p^2$. The truncated
logarithm commutes with trace and norm through degree
$p-1$ and all higher degrees vanish by weight, giving
\eqref{in:norm}. Assume henceforth $J\le3/p$ in
this case. Then $Z\ge1-4/p$ and $E\ge\beta Z$ by
\eqref{corr:absolute}. In particular \eqref{nc:ceil}
holds.

We first compute the character from $M$. The fixed
prescription pulls back by norm at $I$, since
$pI>J+2c+\eta$ by $nJ>4.45$. In the case of the
additional differential, $n=p^2$, the norm to $M$
has grade at least $\min(pI,I+w/n)$. Indeed
$\Omega-f=w/n$ since $w_*=w$, so the lower degrees
in the logarithm of the norm have that trace gain,
and the remaining degrees gain at least $pI$.
Both bounds exceed $(1-Z)/p+c$ by the calculation
for $\rho+C$ in \S\ref{sw:sec} on this new disk.
Thus the extra factor on the norm is one. We may
use the uncorrected prescription for the calculation
of its value.

We claim its degrees at least $p$ equal
\eqref{nc:target}. In fact $w_*\ge s-B\ge(p-1)u_0$.
Thus \eqref{nc:gamma} shows that $\Gamma_*$ agrees
with $A$ below gain $u_0$, since $\nu(A-\gamma)=-s$
and reduction is accurate below gain $E$. We have
$u-u_0=\delta/n\le c$, giving the required approximation.
Moreover
\[
         w_*+\lambda\ge 1-u_0-J-\delta/p\ge1-5/p>1/2 .
\]
Use \eqref{nc:comp}. The first test of \eqref{nc:split}
follows from
\[
      I>c+\max(c/p,\delta/n)+(J+\zeta+\eta)/p .
\]
Indeed $1-h_a-\nu_{a+1}\le J+(R_a+R_{a-1})c+\eta$,
and $1-h_a^*-\nu_{a+1}\le
J+\zeta+R_a(c+\delta/n)+\eta$. For this test $n\ge p^3$
and it suffices that
\[
 (1/2-1/p)nJ>w+Z+\max(Z/p,\delta)+w/p .
\]
Use $w+\delta=Z<1$ and $(1/2-1/p)6.25>2+2/p$.
The other test of \eqref{nc:split} follows by
$R_{a+1}=pR_a$ and $I>c+(J+\eta)/p$.

For \eqref{nc:top} the required strict inequality at
zero tolerance is
\begin{equation}\label{in:top}
 nJ/2-w>pJ+pu-pc+\max(Z/p,p\zeta+\delta).
\end{equation}
For $n\ge p^3$ use $pu\le1-J$, $p\zeta\le p/n$ and
$w+\delta<1$. It suffices that
$(1/2-(p-1)/n)nJ>2+1/p$. For $n=p^2$,
\[
     u_0=(1-B)/p,\qquad w=p(1-B)/(p+1),\qquad pc=Z/p .
\]
Then $pu-pc+\max(Z/p,p\zeta+\delta)\le1+\delta/p$,
even using $p\zeta\le w/p$. Now
\[
          w+1+\delta/p\le 2-B+1/p<2-3.4/p
                                  <(1/2-1/p)nJ ,
\]
since $pB>4.4$. This proves \eqref{in:top} and the claim.

\subsection{The earlier norm for the large drop}
If $B>1.5/p$, then $pL>1$. Hence even a fixed
prescription on $N$ gives the ordinary trace at the
norm, by the weights and the literal lower degrees.
A possible correction is trivial since $\rho+C<.46H$
and $L>.676 B$. Apply Lemma~\ref{nc:ordinary}
with $h_*=w_*+\lambda$ and $\eta_*=u_0-b+\lambda$.
Indeed $pI+2\lambda>B+b$ by \eqref{in:contact},
$I>J(1/2-1/4.4)-o(1)$ and $\delta=B-J$. The carried
bound holds by \eqref{nc:ceil}. For $n\ge p^3$,
\[
 p(1-E)\le1+p(u+J-c),\qquad
 nI-p(1-E)\ge(n/2-p)J-w-2+pc-o(1)>0
\]
since $(1/2-1/p^2)6.25>3$. For $n=p^2$ use $2E>1$
and
\[
 E+pI+w\ge \beta(1-u_0-J)+(p/2)J+\beta w-o(1)>1 ,
\]
since $w\ge u_0$ and $(p/2-\beta)J>1/p$.
The term $\min(w_*,E)$ in that lemma is important here.
This proves \eqref{in:norm} in the ordinary case.

Suppose $B\le1.5/p$. Then $d\ge p^2$, $n\ge p^3$,
$H\le B+1.112/d<3/p$ and $Z_o> .76$. Use $R_l=d/p$.
In this subsection use $h_a,\nu_a$ for the bounds on
the preceding disk at $Z_o,C,u_o$. We may use the
intrinsic potentials of $N$ with its actual coefficient
projections at the norm grade $L$. Indeed the prime
series has excess at least $h_a$ outside the multiples
of $R_a$ through $a=l+1$ by \eqref{ct:excess} and
$\mathcal H_N(C)\ge Z_o$. In detail the sum of the
$n'-R_{a-1}$ smallest contacts, $n'=[N:F]$, is
at least $Z_o-R_{a-1}C$, by truncating at $C$.
The coefficient assertion follows from \eqref{dc:fixed}.
For \eqref{dc:joint} we have
\begin{align}
       pL&>H+2C+\eta,\qquad
           R_a L>H+2R_a C+\eta\quad(1\le a<l),\nonumber\\
                    (d/p)(L-C)&>1-Z_o .\label{in:prior}
\end{align}
For the middle tests $d\ge p^3$ and $C<.195B$.
The final bound implies $R_l L>1-h_l$. To prove it
put $X=dH$. By \eqref{in:long} it suffices to have
\[
 (1/4+\beta/2)(X-1.112Z_o)-1/p>
                      pu_o+pH+(1-p/d)Z_o .
\]
For $d\ge p^3$ use $Z_o\le1$, $X>6.25$,
$pu_o\le1$, $pH\le X/p^2$. For $d=p^2$ the worst
value is $u_o=(1-H)/p$ by substituting
$Z_o=(1-H-u_o)/(1-1/d)$. It suffices to check
\[
      .704(X-1.112)-1/p>1+X/p+(p-1)/(p+1)-H .
\]
The left side increases faster in $X$. At $X=4.4$
the difference is
$.704(4.4-1.112)-2-5.4/p+2/(p+1)+4.4/p^2>0$
for $p\ge11$ by multiplication by $p^2(p+1)$.
The possible additional differential disappears at
$L>.676B>.50H$.

\subsection{Successive powers in the varying norm}
We compute the high degrees of the preceding prescription
on $V_z$ in residue series. Omit bars in the next
calculation. The specialization $z=1$ computes the
actual norm to the needed precision by the weighted
basis calculation of Theorem~\ref{dc:char} since
$E+h_l>1$. At $z=0$, $V_0-1$ begins in degree $n$
by inseparability, so contributes nothing by $nI>1$.

In positive $z$-degrees below $p$ replace
$d_Q\log V_z$ by $d_Q\mathcal L(V_z-1)$, since a
constant factor from $V_0-1$ costs at least $nI$.
The extra powers in \eqref{dc:multi} have zero
differential. Integration by parts gives the phase
$\Res_Q\Gamma\mathcal L(V_z-1)d_QD_1$.
Its derivative through $z$-degree $p-2$ is
\begin{equation}\label{in:vary}
             -\Res_X\Gamma(G_z)\,\partial_z(D_1(G_z))\,
                                    d_X\log(1+T\widehat Y).
\end{equation}
Indeed for a Laurent series $U$ the identity
\[
  \Res_Q U(Q)(\partial_z\log V_z)dQ
   =-\Res_X U(G_z)(\partial_zG_z)\,d_X\log(1+T\widehat Y)
\]
follows on integral lifts by differentiating the conjugates
at fixed $Q$ and taking the Laurent trace. Both expressions
are integral by the norm determinant, so reduction also
proves the formula at an inseparable specialization.
Apply this to $U=\Gamma D_1'$. Through grade one the
derivative of $D_1(G_z)$ is that of $\bar\phi_z$,
by the power denominator in $D_1$ and the two gains
above half. Use \eqref{nc:gamma} and $pI+2\lambda>B+b$
to replace $\Gamma(G_z)$ by $\Gamma_*$ in the high
$T$-degrees. Integration uses unit denominators here.
The contribution of the carry in $D_*$ is checked
below.

For $z$-degree at least $p$ and $T$-degree at least
$p$ the term with $\mathcal L(V_z-1)d_Q\Gamma$
in \eqref{dc:lambda} disappears by
$pL+h_1+\nu_1>1$. Use the logarithmic norm identity
for the remaining term. Decompose $\Gamma$ into
$\Gamma_a$, $0\le a<l$, at indices of exact $p$-part
$R_a$, and $\Gamma_l$ at all multiples of $R_l$.
The gains are at least $\nu_{a+1}$ for $a<l$, zero
for the last. Set $b(a)=\max(1,a)$. By
\eqref{dc:telescope} the multiplier becomes
\[
                      \sum_{a=0}^l D_{b(a)}(G_z)\Gamma_a(G_z).
\]
Replace $\Gamma_a(G_z)$ by $\Gamma_a(G_0)$. For
$a=0$ the retained degrees give $pL>1-h_1-\nu_1$.
For $1\le a<l$ the change starts in $z$-degree $R_a$,
and
\[
       R_a\lambda>H+(R_a+R_{a-1})C+\eta
                             \ge1-h_a-\nu_{a+1}
\]
since $C<.195B$ and $\lambda\ge\beta B/2$.
At $a=l$ we have $R_l\lambda>1-h_l$. Indeed with
$Y_0=dB>3.288$ it suffices that
$\beta Y_0/2>1+(Y_0+1.112)/p+1/p$, which holds
at $p=11$, $Y_0=3.288$ and improves thereafter.
Indeed after subtraction the margin is
\[
         Y_0/2-1-(1.5Y_0+2.112)/p ,
\]
increasing in both variables with value $1/275$
at that corner. These estimates precede the use of
power support.

In the positive part of $D_{b(a)}(G_z)$ we may now
use $\bar\phi_z$. Indeed writing $F_b$ for the part
of $f$ on $R_b$-multiples, the difference up to sign
through grade one is
\[
                         F_{b(a)}(G_z)/F_{b(a)}(G_0)-1,
\]
by division and the two greater than half gains.
After multiplication by $\Gamma_a(G_0)$ this is
a joint $R_{b(a)}$-th power, since $G_0$ itself is
supported on $n$-multiples. Thus each contributing unit
degree is at least $R_{b(a)}$. A term of $F_{b(a)}$
of exact $p$-part $P\ge R_{b(a)}$ changes with excess
at least $\max(0,Z_o-PC)+P\lambda$ by the prime
bounds above, also for $P\ge d$. Since $\lambda>C$,
adding the unit gain gives at least
$Z_o+R_{b(a)}(L-C)$. At $a=l$ use \eqref{in:prior}.
For $1\le a<l$ add $\nu_{a+1}$ and use
$R_a(L-2C)>H+\eta$, while at zero use
$p(L-C)>H+C+\eta$. This proves the replacement and
gives the multiplier $\bar\phi_z\Gamma_*$.

Finally all terms of $f$ of exact $p$-part $P<d$
have $E+Z_o-PC>1$. Thus the numerator of a carry
in \eqref{nc:pot} through grade one uses only
exponents divisible by $d$. Modulo $p^2$ their
positive changes are supported jointly on powers of
$X^{d/p},z^{d/p}$ and gain at least $(d/p)\lambda$.
Indeed for a multinomial coefficient surviving modulo
$p^2$ with total divisible by $d$, multiplication by
each multiplicity gives a multiple of $d$. Hence each
multiplicity is a multiple of $d/p$. The denominator,
the series replacing $p$, and $\Gamma_*$ are supported
on $n$-multiples in $X$. The divided and reduced part
thus supplies gain at least another $(d/p)I$ by the
power residue calculation. This suffices since
\[
    p(1-E)\le2+pJ,\qquad
    dL-pJ\ge(1/4+\beta/2-p/(2d))dB-1/p-o(1)>2
\]
by $d\ge p^2$ and $dB>3.288$. This proves
\eqref{nc:target} for the earlier norm. The terms
below $p$ give the actual traces on both sides.
This finishes the large drop.

\subsection{A drop of at most half}
Suppose now that $0<\delta\le B/2$. Since $n\ge pd$
we have the bounds
\begin{equation}\label{in:short}
                 nJ>18,\quad nI>8,\quad
                   I>.222 B,\quad pI>2.44B .
\end{equation}
If $pI>1$ both prescriptions at the required grades
are ordinary, including the case of a preceding
correction since $\rho+C<.46H<1/p$ there. Otherwise
\[
       J\le 2/p+2/n+o(1),\qquad
       Z\ge 1-3/p-2/n-o(1),\qquad E\ge\beta Z>1/2 .
\]
The new disk uses the fixed prescription and has no
additional differential. Its pullback to $W$ only
requires $pI>J+2c+\eta$.

Here is a useful way to compute the high homogeneous
degrees on the new disk. Take $A_*$ supported on
$n$-multiples in $X$, with grade at least $-1$ and
$\nu(\widehat A-A_*)\ge-1+v_*$. Take $\mathscr D$
to be the carried potential with numerator the ground
prime and denominator supported on the same multiples
in reduction and also modulo $p^2$ through relative
grade $1-E$. Require both reduced and carried gains
above half for the ratio minus one. We also permit
$d$ in place of $n$ in these support conditions when
$dI>1$. In this latter version one can use the
denominator comparison at power $d$ if its leading
exponent and its low reduction have the required
support, since the calculation of the carried ratio
uses only $d$-multiple support modulo $p^2$ there.

The multiplier can be replaced by $\mathscr D A_*$
if
\begin{equation}\label{in:replace}
 pI>J+2pc+\eta,\qquad pI>J+u-v_*+pc,\qquad
                    R_r I>1-\nu(\mathscr D),
\end{equation}
where $R_r=n/p$. Indeed use \eqref{nc:comp} with
$\mathscr D,A_*$ in place of $D_*,\Gamma_*$. For
the first term $pI>J+u-v_*$ suffices, and for the sum
we need
\[
     R_a I>J+2R_a c+\eta,\qquad
      R_a I>J+u-v_*+(R_a-1)c.
\]
These follow from \eqref{in:replace} since $I>2c$.
For the shorter support, discard summands with
$R_a\ge d$ directly by $dI>1$, applying the power
calculation at $d$. The final potential difference
is a power at $R_r$ or at $d$ by the denominator
comparison. Use $h_r=(1-1/p^2)Z>1/2$ and
$R_r I>8/p$. More precisely $R_r I>1-h_r$
since $nI>nJ/2-1-o(1)$ and
$p(1-h_r)\le1+pJ+1/p$, with $nJ>18$ and
$p/n\le1/p$. This proves the replacement.

\subsection{Ordinary or uncorrected preceding prescription}
For $H>3/p$, $2.89/p<B\le4/p+4/n+o(1)$.
Consequently
\[
            w_*\ge1-u_0-B>1/2,\qquad pI>.62,\qquad pL>1 .
\]
Use $u_0\le(1-B)/p$, $pI\ge pB/4-1/d-o(1)$ and
$pL\ge pB/2-1/d-o(1)$. Also $\lambda>b$.
Indeed $\delta\ge B-2/p-2/n-o(1)$, and for $d\ge p^2$
we have $b<1.13/d$ by \eqref{in:contact}. For $d=p$
use $pB>3.288$, $C=(1-H)/p$ and
\[
     pb\le1.112(1-4.4/p)+1/(p(p-1))
                        <\beta(1.288-2/p).
\]
Take $\mathscr D=D_*$, $A_*=\Gamma_*$ of
\eqref{nc:pot}. The reduced and carried gains are
at least $\min(w_*+\lambda,E)>1/2$ and $R_r I\ge pI$.
One may take $v_*=0$ since $J+u+pc<.40$.
Lemma~\ref{nc:ordinary} now supplies the same multiplier
on the preceding field. Indeed $nI>1$, $E+nI/p>1$,
and $pI+\min(E,w_*+\lambda)>1$.

Suppose next $H\le3/p$ and $dH>6.25$. Then $d\ge p^2$,
$C<.195B$, $H<1.217B$ and $dB>5.138$. Both fixed
prescriptions can be pulled directly to $W$, since
$pI>H+2C+\eta$. Denote the earlier data by the
superscript $o$ and the new ones by $n$.
If $d\delta\le1.29$ use \eqref{sw:full} at the two
points with the extra term $D^n_1(\widehat A-\widehat\gamma)$.
The latter has no effect by $pI>J+\delta/n$. We have
\[
            dI\ge(dB-1.29)/2-1/p-o(1)>1.83,\quad I>.356B .
\]
The two short sums and the first product in
\eqref{sw:full} satisfy their tests with $q=I$, since
the displacement has gain $u_0\ge u_o$ and
$.356>(1.217+.195)/11+.195(1+1/11)+1.217/(11^2p)$.
For the final powers use $dI>1+pH+1/p$ and
$dI>1+pJ+d/n$, by the same lower bound and
$H\le B+1.112/d$. This proves the comparison for this
gap.

For $d\delta>1.29$ substitute $G$ and $G_0$ respectively
into the expansion on $N$ of the preceding monomial.
Denote the results by $y,y_*$, so that
$\nu(y/y_*-1)\ge\lambda$. Use integral lifts of
these substitutions in ratios. For $\mathscr D$ use
the potential with denominator $G_l^o(y_*)$, where
$G_l^o$ denotes the preceding reference series at
power $R_l=d/p$ in \eqref{dc:fixed}. Take
$A_*=\Gamma_*$. Since $\lambda>1.17/d>b$, we have
$v_*=u_0$ by \eqref{nc:gamma}. A term of exact
$p$-part $P$ in $G_l^o$ changes with gain at least
$\max(0,Z_o-PC)+P\lambda\ge Z_o$ modulo $p$.
With a carry replace $P\lambda$ by $E+(P/p)\lambda$
and use $E\ge\beta Z_o$. Thus both absolute bounds on
$\mathscr D$ hold, and $R_r I\ge dI>dB/4-1/p-o(1)>1$.
The new character satisfies \eqref{in:replace}.

On the preceding side first replace the coefficient of
$D^o_1$ by $A_*$ in \eqref{dc:multi}, using $pI>H$.
For $1\le a<l$ consider
\[
          (D^o_{a+1}-D^o_a)(B^o_{a+1}-A_*) .
\]
This is an $R_a$-th power. At $G_0$ in both factors
it contributes nothing since $nI>1$. On returning to
$G$ the change gains $R_a\lambda$ in addition to
$h^o_{a+1}-1+\nu^o_{a+1}$. Indeed the first factor is
the substitution of an $R_a$-th power of that potential
grade on $N$. For the second, each exponent in the
reference approximation has exact $p$-part $P\ge pR_a$
and excess at least $u_o-(P+1)C-\eta$. Its change
gains $P\lambda$, giving the required bound since
$\lambda>C$. For $P\ge d$ the same estimate uses
nonnegative excess when $u_o-(P+1)C-\eta\le0$.
The constant discrepancy at $G_0$ has gain
$\nu^o_{a+1}$ by substitution. Thus it suffices to have
$R_a L>H+2R_a C+\eta$. In fact
\[
 dL\ge(dH-1.112)/2-1/p+(1/2-1/p)1.29-o(1)>dH/p+2
\]
for $dH>6.25$.

The remaining product $(D_l^o-\mathscr D)A_*$
is an $R_l$-th power through precision zero.
The positive changes in the denominator have gain
at least $Z_o+R_l(\lambda-C)$ in reduction.
For exact $p$-part $R_l$ a carry is invisible by
$E+Z_o-R_l C>1$. For higher $p$-parts a carry has
gain at least $E+R_l\lambda$. The series replacing
$p$ has the required $R_l$-multiple support by
\eqref{dc:fixed}. Both parts disappear since
$dL>p(1-Z_o)+Z_o$ and $dL>p(1-E)$ by
$p(1-Z_o)\le1+pH$, $p(1-E)\le2+pJ$ and the preceding
bound on $dL$. This proves the comparison.

\subsection{The preceding differential}
It remains that $d=p^2$ and $4.45<X_o=dH\le6.25$.
Let $y$ be the reduced series on $W$ of the preceding
monomial evaluated at $\gamma$. If $d\delta>.75$
take $y_*$ by substitution of $G_0$ as before, so
$\nu(y/y_*-1)\ge\lambda$. If $d\delta\le.75$ take
the part of $y$ supported on multiples of $p$. In
this case $dI>1$ and
\[
                    \nu(y/y_*-1)\ge C-1.1c-o(1).
\]
Indeed the monomial at $\gamma$ agrees with that at
$A$ to relative grade $C$. At $A$ apply the expansion
in the new minimizing prime used in \eqref{sw:dy},
before differentiation. The bound on the nonmultiples
of $p$ persists by substitution on $W$ below grade $E$.
The leading exponent is divisible by $p$ since the
degree of $W$ is a multiple of $pd$.

Put $V=y/y_*-1$, $b_*=\nu(V)$ and take
\[
    A_*=\bar A_1^o(y_*),\qquad
          \mathscr D=[\Pi/G_1^o(y_*)-1]_\pi
\]
with the preceding reference as in \eqref{corr:root},
using a lift of $y_*$ with unchanged support and the
actual ground prime series $\Pi$. For the second choice
of $y_*$, $A_*$ and the reduced denominator are
supported on $d$-multiples. In the denominator through
relative grade $1-E$, indices of exact $p$-part $p$
in $G_1^o$ are absent by $Z_o-pC>1-E$. For the
remaining indices divisible by $p^2$, modulo $p^2$
only tuples of cyclic period at most $p$ need be
retained, giving $d$-multiple support also there.
For the first choice there is $n$-multiple support
throughout.

We use
\begin{equation}\label{in:four}
 \begin{aligned}
  dI&>.74,\qquad db_*>.65,\\
  d(I+b_*)&>1+X_o/p+1/p,\qquad
  d(I+2b_*)>2+X_o/p .
 \end{aligned}
\end{equation}
For the first two use $dI\ge(X_o-1.112)/4-1/p-o(1)$,
$Z_o\ge1-1/p-6.25/p^2>.857$, $dc\le1/p$, and
$\beta\cdot.75>.68$. For the other two use
$dI\ge(X_o-1.112-d\delta)/2-1/p-o(1)$.
For instance the last left side exceeds
\[
 (X_o-1.112)/2-1/p+
             \min(1.30-.375,(2\beta-1/2)\cdot.75)-o(1)
                                      >2+X_o/p .
\]
For the preceding inequality the corresponding minimum
is $\min(.65-.375,(\beta-1/2)\cdot.75)$.

For approximating both $\widehat A$ and $\widehat\gamma$
use $v_*=\min((u_o-2C-\eta)_+,pb_*)$ since the change
in the $p$-th power approximation gains $pb_*$.
This gives the first two tests of \eqref{in:replace}.
For the first choice in the minimum use
$u-u_o\le H/(pd)$, $pc\le1/d$ and $pI>2.44B$.
For the other use $p(I+b_*)>u+J+pc$, by
\eqref{in:four} and $J\le H$. The same estimates
give $pI>H+u_o-v_*$. Thus $\widehat\gamma$ can be
replaced by $A_*$ in the preceding multiplier
$D_1^o\widehat\gamma$ in degrees at least $p$.

The carried change of the preceding denominator has
gain at least $\min(Z_o-pC+pb_*,db_*)>.64$.
Here $E\ge Z_o-pC$ handles the carry from indices
divisible by $d$. Thus both gains for $\mathscr D$
exceed half, and $R_r I\ge dI>.74$ proves the last
test in \eqref{in:replace}. This gives the new
multiplier $\mathscr D A_*$.

Compare $D_1^o-\mathscr D$ by the expansion of
\eqref{corr:both}. Through grade one the result is
the negative relative change of the denominator.
The positive changes from indices divisible by $d$
in reduction are $d$-th powers after multiplication
by $A_*$, since $y_*$ is a $p$-th power and the
reduced denominator is supported on $d$-multiples.
They give nothing by $d(I+b_*)>1$. Apart from degree
$p$ in $V$, all other retained changes are $p$-th
powers of gain at least $Z_o-pC+2pb_*$ before
multiplication by $A_*$. Indeed in the carry use
$G_1^o(y_*)$ in the series for $p$, by agreement
with the numerator to relative grade $>1-E$.
Terms of degree prime to $p$ from indices of exact
$p$-part $p$ require a carry with $E+Z_o-pC>1$.
Those from the $d$-multiples require two factors
of $p$. Now
\[
              pI+Z_o-pC+2pb_*>1
\]
by \eqref{in:four} and $p(1-Z_o)+Z_o\le2+X_o/p$.
Thus only $L_*(y_*)V^p$ remains in the relative
change. We have used no lower bound $b_*\ge C$.

The phase in excess of the new multiplier on the
preceding side, after taking absolute trace and
using the logarithmic residue identity at $p$, is
\[
             \Res_X C_*(y_*)V\,d\log(1+\widehat Y).
\]
The original term of degree $p$ in $V$ before the
power identity contributes only in unit degrees
divisible by $p$. Thus in this last expression all
positive unit degrees are to be included. Truncate
by $pI>\rho+C$ with $\rho=(1-Z_o)/p$. Integration
by parts gives
$-\Res_X\mathcal L(\widehat Y)C_*(y_*)\,dV$ since
$dy_*=0$. The preceding differential gives exactly
the opposite residue, because $d\log y=dV/(1+V)$
and $I+2b_*>\rho+C$ by \eqref{in:four}. This proves
cancellation after absolute trace. In every case the
uncorrected terms below $p$ are the actual traces
of the truncated logarithms. This proves
\eqref{in:norm}.
\end{proof}

\needspace{11\baselineskip}
\part{Choice of a reference and bounds on the last disagreement}
\section{Returning to an earlier member of the sequence}
\label{mid:sec}

Maintain the hypotheses of \S\ref{ord:sec} in mixed
characteristic. We give a second method of using a
direction of induction. In this method the direction
is also used to change the reference. Throughout we
make tame preparations as in \S\ref{ram:tests}. A bound
for a closed set of orders in a strict inequality will
always be increased a little when testing by an open
set. We specify separately the use of the induction
of Proposition~\ref{ram:decrease}.

\subsection{Induction of a new reference}

Use the notation $W,P,d,b,x,y,B,J,z$ of \S\ref{ord:sec}
with $d\ge p^2$, allowing $b=1$. Write $K/F$ for the
field of a direction of induction, $\sigma$ for a generator
and $k<y$ for the break. Thus the distances of the twist
on $P,W$ are $ba,dc$. Assume
\[
           0\le c\le J,\qquad a>c,\qquad
 n=d/p,\quad R=d(B-a),\quad N=\max(dJ,R+dc)<dB .
\]
We have $a\le F_P(k)$, so $R>0$. Write
\begin{equation}\label{mid:mean}
   u(j)=R+(j-R)/p,\qquad H=u(N),\qquad D_K=(p-1)k .
\end{equation}

\begin{lemma}[Induced reference]\label{mid:center}
Suppose
\[
   2R<n\{pB-(p-1)a\}.
\]
In case $n=p$ this condition can be replaced by
$2R<(n^2(px-D_K)-n(pB-(p-1)a))/(p-1)$.
There are totally wild $Z$ of degree $n$ over $K$
and $U=\Ind_{K/F}Z$ with
\begin{align}
 S_K(Z,Z^{\sigma^i})-A_Z&=R\quad(1\le i<p),&
      A_U&=A_W,\qquad B_U=dB, \label{mid:conj}\\
 S(W,U)-A_W&\le R+dc,&
      A_Z&=n^2(px-D_K)-n\{pB-(p-1)a\},\nonumber\\
 B_Z&\ge n\{pB-(p-1)a\},&
              pB_Z&\ge dB+(p-1)R .\nonumber
\end{align}
The entries $U,Z$ have scalar disagreements with $P$
and its restriction at $x$ and $px-D_K$, respectively.
\end{lemma}
\begin{proof}
Put $x'=px-D_K$, $V=W|_{W_K}$. Since $a>0$ the
restriction of $P$ is totally wild. When $c>0$ the
same holds for $V$. Take a primitive smaller test
$Z$ of $V$ and let the disagreement be $x_0$.
It is at most $x'$ by comparison with the restricted
$P$. Equality would imply
\[
  B_V/d=pB-(p-1)c>pB-(p-1)a
\]
by scalarity and endomorphism induction. But the
same endpoint argument as in \eqref{path:strict}
would give the opposite strict inequality. Indeed
$Z$ then has degree $b/p$ by the denominator and
agrees with the restricted $P$ at $x'$ by integrality.
Its normalized height there is the minimum by
Theorem~\ref{wit:tree} and equals $B_V/d$.
This also excludes equality if $b=1$, already
impossible by the degree.

Thus the common scalar at $x'$ is retained in $Z$.
Every wild constituent of $\Ind Z$ has dimension
divisible by $d$, by comparison with $P$ at $x$.
This gives the two degrees and total wildness.
The pair of $Z$ and the restricted $P$ has Swan
conductor $dbx-nbD_K$, prime to $p$ since $p\mid n$.
By \eqref{rf:prod} the normalized heights coincide
there, giving $A_Z$. The primitive cut of $Z$ is at
least $J_Z(x')$, since a smaller continuation past
that index would violate the same denominator.
Here $B_Z=A_Z/(p-1)$ if $n=p$.
Comparison with $P$ gives $A_U=A_W$ and $B_U=dB$.
The nonidentity conjugate distances are equal by
cyclicity and the ultrametric. Write $R_0$ for their
common value. Mackey's formula gives
\[
 \begin{aligned}
 A_W&=pA_Z+pn^2D_K+(p-1)R_0,\\
 pA_W-d^2D_K+(p-1)dc
     &=A_V=pA_Z+(p-1)S_K(V,Z),\\
 S(W,U)&=S_K(V,Z)+dnD_K .
 \end{aligned}
\]
The middle identity uses \eqref{wit:adj}, with no
scalar hypothesis at $x_0$. Substitution gives
$R_0=R$ and $S(W,U)-A_W=R+dc$.

If $c=0$, use a block of $V$ in the same argument,
first over the unramified field of degree $p$ if needed
by Lemma~\ref{ram:blocks}. The scalar calculation and
the first displayed Mackey identity give its adjoint,
cut bound and conjugate distance as before. In the
orbit case the ball of wild classes through order
$R$ at this block in degree $n$ is stable by residue
Frobenius. We show that it has a fixed class. At any
integral order $j$ from $R$ down to one, in a stable
ball the children form an affine line over the enlarged
residue field. Indeed there are exactly that many by
the open projection of Theorem~\ref{proj:main} on
characters, applicable by the assumed bound, and the
differences of Lemma~\ref{br:difference} distinguish
them. To use that lemma take the ramification index
where the order $j$ is attained, the same throughout
the ball by common restriction above that index.
The differences are in a fixed graded piece of $K$
after the unramified extension, with Frobenius acting
on the residue coordinate because we use the trace
character. Thus the action is Frobenius followed by
translation, with $p$-th iterate one. The translating
element has trace zero, and hence is a difference by
Frobenius. This gives a fixed child and then a fixed
class. It extends to $W_K$. Indeed the wild type is
stable under inertia and Frobenius, and extends as in
\S\ref{count:sec}. Equivalently one first extends to
inertia, adjusts the tame twist there by surjectivity
of the $(|k_K|-1)$-power map on characters of tame
inertia and chooses an intertwiner for Frobenius.
Use this entry for $Z$. Since $R<J_{\rm block}(x')$
the scalar at $x'$ is unchanged. This last inequality
also follows from $n\{pB-(p-1)a\}=R+na$.
The first adjoint calculation therefore still applies.
In the comparison of $V$ with $Z$, all $p$ block
orders are at most $R$. Subtracting $(p-1)R$ after
induction gives $S(W,U)-A_W\le R$ as asserted.
\end{proof}

\begin{lemma}[Orders under restriction and induction]
Write $Y_K$ for restriction. An upper order at $U$
less than an open bound $N>R$ gives on each constituent
of $Y_K$ an order at $Z$ less than $H=u(N)$.
Conversely induction from this lower set lies in
the upper one.
\end{lemma}
\begin{proof}
The mean of the lower orders
for $Y_K$ is $u(a_U(Y))$ by adjunction. An order
above $R$ is common to all by conjugacy and the
ultrametric. For the induction sum the $p$ orders
against $Z^{\sigma^i}$ and subtract $(p-1)R$.
The constituents on induction have equal orders,
since $U$ is invariant under the step twist.
\end{proof}

\subsection{An earlier cyclic extension}

Take $A/F$ of generic break $0<f<\min(k,R,z)$.
Use primes on $Z,U$ for restrictions to $AK,A$,
and on numerical bounds or breaks $j>f$ to mean
$j'=pj-(p-1)f$. Assume
\begin{equation}\label{mid:early}
                      2N<d(B-F_P(f)).
\end{equation}

\begin{lemma}[Restriction to the earlier extension]
Under \eqref{mid:early}, $U$ and $Z$ remain irreducible through $f$.
The vertical twist distances are $f$, the conjugate distance at $Z'$
is $R'$, and the cuts satisfy \eqref{mid:cuts} below.
\end{lemma}
\begin{proof}
Take $y_1=x-(B-N/d)/d\ge y$. The entries
$U,W$ have the same scalar strictly above $y_1$,
and $J_U(y_1)=N$. By \eqref{pf:inter}, any earlier
wild self twist transfers from $U$ to $W$, since
the deficit at $P$ is at least $b(B-N/d)>bF_P(f)$.
Use $f<z<K_W$ and the first jump criterion of
\eqref{pf:initial}. The same is true for $Z$, by
restricting the induced representation to this
group which still surjects onto $\Gal(K/F)$.
In particular the two vertical twist distances
are $f$, and $U'=\Ind_{AK/A}Z'$ is totally wild.
The conjugate distance at $Z'$ is $R'$ by
\eqref{ram:sum}, since all twists by the earlier
character leave the distance $R>f$ unchanged.

We shall use the bounds
\begin{equation}\label{mid:cuts}
 B_{U'}\ge p[dB-(dF_P(f)-f)_+]-(p-1)f,\qquad
                         pB_{Z'}\ge B_{U'}+(p-1)R'.
\end{equation}
For the first, apply the calculation of
\eqref{ord:cut} to $U,P$ with the bound $N$.
One may first increase $N$ arbitrarily little to
put $y_1$ strictly above the last projective break.
The calculation works with scalarity strictly above
$y_1$, since a smaller continuation agreeing above
the transported $y_1$ already gives the forbidden
self twist by the same deficit. The primitive smaller
test for $U'$ thus has scalar disagreement strictly
above the transported $y_1$, hence above $k'$.
Restrict it to $AK$ and compare with $Z'$ at this
disagreement in subgroup numbering. The denominator
again gives a primitive pair, since $p\mid n$. Its
order at $Z'$ is a lower bound for $B_{Z'}$, by
the same argument as for $Z$ in Lemma~\ref{mid:center}.
On subtracting adjoints as in \eqref{mid:conj} this
gives the second bound.
\end{proof}

Write $I,M$ for the fields of the projections at
$Z,U$. Use the trace additive character on $K$ and
the convention of \eqref{cyc:scale} at $Z$. Write
$\Psi_I,\Psi_M$ for the resulting characters with
conductor exponents $1-w_I,1-A_U$ respectively,
\[
             w_I=A_Z+n^2D_K,\qquad
                  A_U=pw_I+(p-1)R.
\]
Use the same convention over $AK,A$ by trace from
$K,F$. In the vertical application of
Theorem~\ref{cyc:main} this includes the old scale
factor in $K$ on both sides of the lower comparison,
by the assertion on ground elements.

\begin{definition}[Direct comparison bounds]
For arbitrary rank $n$, the direct comparison requires
\begin{equation}\label{mid:direct}
 \begin{aligned}
  2N+(p-1)R&<d(B-F_P(f)),\\
  N+(p-1)R&<d(k-\beta f),\qquad N,H<d v_F(p).
 \end{aligned}
\end{equation}
\end{definition}

These imply the hypothesis of Lemma~\ref{mid:center}
and \eqref{mid:early}. Moreover
\[
 \begin{aligned}
  2N'+(p-1)R'+p(p-1)f&<B_{U'},\\
  2H<B_Z,\quad 2H'+(p-1)f&<B_{Z'},\quad
                       H<nk,\quad H'<nk'.
 \end{aligned}
\]
Indeed the first left side is $p(2N+(p-1)R)-(p-1)f$,
and $pH'=N'+(p-1)R'$. In particular both vertical
steps satisfy \eqref{cyc:range}, and on both pairs
of fields the orders $N,H$ or $N',H'$ are below
the corresponding absolute valuations of $p$.

\begin{lemma}[The direct comparison]\label{mid:directshift}
Under \eqref{mid:direct} there is a cyclic $L/I$ of
degree $p$ and break $R$ and a comparison $L\to M$
of shifts below $N$ with additive characters matched
by trace from $I$. In these coordinates, writing
$Z[x]$ for the inverse with label $x$ on $I$,
\[
  F(x):=\Phi_U(\Ind_{K/F}Z[x])=x\circ\Nr_{L/I}
                         \qquad(\Sw x<H).
\]
\end{lemma}
\begin{proof}
Take $N>R$ with the indicated surplus. The order
calculation above justifies the definition of $F$.
An induction of degree $d$ must be totally wild,
since every constituent lies in the set of minimum
degree $d$, also over an unramified field of definition.
By \eqref{proj:center} and determinant transfer
$F(x)(v)=x(v)$ for $v\in F^\times$. Take an upper
test of order $j$ with
\[
           2N+(p-1)R<j<\min(B_U,pB_Z-(p-1)R),
                      \qquad p\nmid j-R.
\]
Such tests exist by \eqref{mid:conj}, on arbitrarily
fine grids, and we use the full shell of
\eqref{cyc:high}, with the role of the two bases
exchanged. The restriction is totally wild. Otherwise
after a possible unramified extension the corresponding
blocks of degree $n$ have order $u(j)$, impossible
since this is nonintegral. Now $2H<u(j)<B_Z$.
Thus on both sides the variation calculation before
\eqref{cyc:high} applies, including the fixed scale
on $I$. It says that evaluation of $F(x)$ on each
member of the entire upper shell is multiplicative
in $x$. Since $A_U+j\equiv j-R\not\equiv0\bmod p$,
and $v_M(\varpi_F)=d$, this gives multiplicativity
on all arguments. Descent is as in that calculation.

The kernel consists of the $p$ conjugates of $Z$ in
these coordinates, by cyclic induction, and its
generator has order $R$ in the Swan filtration.
Let $L/I$ be its class field. Comparison against the
unperturbed induction, using these kernel labels on
$I$, gives the equality of Tate factors of $F(x)$
and $x\circ\Nr_{L/I}$, by Mackey and
\eqref{ram:adj}. For any $\xi$ of order $j=R+C<N$,
$C>0$, $p\nmid C$, its inverse at $U$ restricts
to an entry projecting at $Z$ to a totally wild
entry $Q$ of degree $p$ and slope $u(j)$ by the
same nonintegrality. Thus
\[
                \gamma_M(\xi/F(x))=\gamma_I(Q,x).
\]
This is unchanged by multiplication of $x$ by a
kernel label. Theorem~\ref{rec:bounded} gives the
self twist on $Q$, so $Q=\Ind_{L/I}\eta$ for a line
of Swan conductor $j$. This is \eqref{rev:mate},
also over all the tame fields by Mackey.
Proposition~\ref{rev:shift} applies, using the
determinant identity for the $p$-primary condition
as in \S\ref{isom:sec}. The tame line correspondence
here is specified by the common residue values and
the common unramified parameter, as in the proof of
\eqref{fs:shift}. This proves the lemma.
\end{proof}

\subsection{Two successive degrees \texorpdfstring{$p,p^2$}{p and p squared}}
\label{mid:affine}

\begin{definition}[The two successive degrees]
Let $b=p$, $d=p^2$ and let $P$ have slope $t$ with $pt$
prime to $p$. Assume
\begin{equation}\label{mid:profile}
 \begin{gathered}
 x=t-(t-B)/p,\qquad S=t-(t-B)/(p+1),\qquad
 K_P=(t-B)/(1-1/d),\\
 K_P<k<y<v_P=x-K_P/(pd),\qquad f<K_P,\\
 a=k-(S-B),\quad R=d(S-k),\qquad l=pa=pB-R/p .
 \end{gathered}
\end{equation}
\end{definition}

Thus $B_U=dB=R+pl$ and Lemma~\ref{mid:center}
gives, upon checking $2R<b_1$,
\[
       b_1=B_Z=pk+R=pS+\beta R,\qquad
          T_Z=b_1/p=p(t-k)+a .
\]

\begin{definition}[Bounds for the affine action]
Use $T$ just larger than $2N$ or, if
$2R-N>\beta f$, just larger than $2N-R$.
In the latter case require $2T<dB-pf$. Write
$h=u(T)$. The other inequalities we shall use are
\begin{equation}\label{mid:affbounds}
 \begin{gathered}
 \max(2N,T,2R+4f)<dB-pf,\quad b_1-2h>(p-1)f,
       \quad b_1-2R>(p-1)^2 f/p+4f/p,\\
 h+(p-1)^2f/p<pk,\qquad h-R<l-\beta f,\qquad
                 (p-2)(l-\beta f)>R,\\
     k,l>T_Z/2,\qquad \max(T,2h)<d v_F(p),\\
           b_1/2-l>h/p\qquad\text{if }l\le h .
 \end{gathered}
\end{equation}
\end{definition}

In particular \eqref{mid:early} holds. By
\eqref{mid:cuts} and the rank-$p$ adjoint,
\[
        B_{U'}\ge R'+pl',\qquad
                 B_{Z'}=p b_1-(p^2-1)f=pk'+R' .
\]
Thus on the two vertical steps \eqref{cyc:range}
holds at $N,h$ and $T'<R'+pl'$, also
$2T'+(p-1)f<R'+pl'$ for the shorter choice.
We have $h'<pk'$, $h'-R'<l'$ and $(p-2)l'>R'$.
Use an arbitrarily small surplus at the inner orders
so that the strict inequalities, including the one
on $T$ for the shorter choice, persist. For the
exterior choice take the actual probe a little
above $2N$ or $2N'$ in the respective calculations,
still inside $T,T'$.

\subsubsection{The argument of the conjugated character}

\begin{lemma}[Conjugation on line labels]
Conjugation on the lower line family through $h$
has the form
\begin{equation}\label{mid:act}
         x\longmapsto \delta(x\circ D),\qquad \Sw\delta=R,
\end{equation}
where $D$ is a comparison of shifts preserving
$\Psi_I$.
Under a Laurent coordinate of the prescribed precision the
shift $D$ is induced by an automorphism of order $p$ and break $l$.
\end{lemma}
\begin{proof}
Conjugation preserves all quotient
Tate factors by the trace character on $K$.
After dividing by the image of one, use
Theorem~\ref{isom:fixed}(ii). Tame twists lift from
$K$ and are fixed by this wild action. On $K^\times$
the varying determinant is conjugated, by
\eqref{proj:center}. This implies the $p$-primary
condition, as in that theorem.

We determine the shift by testing against physical
lines. Remove a line $\mu$ from $Z$ to give the
minimal entry of slope $T_Z$. Use this presentation
for the projection, restoring $\mu$ on the outputs.
This convention also works on the vertical edge by
using the restriction of $\mu$ there. Pair factors
are unchanged and the common determinant powers
cancel.
The slope of $Z$ is $pt-(p-1)k$, since $Z$ has the
original scalar at the transported last slope and
$k<x<t$. Thus $\mu$ has that order since $k>a$.
The line $\mu^\sigma/\mu$ has order
\[
                     j=p(t-k)=T_Z-a .
\]
Indeed the relative displacement on an increment
of order $j$ has grade $j+k$ with nonzero leading
multiplier, since $p\nmid j$ in the original units.
Greater orders are invisible. Use a conductor-one
character on $K$ and write $b_0$ for a coefficient
of this line on units above $j/2$.

In fact \eqref{mid:act} is valid throughout the open
half $b_1/2$. The required digit precision is available
since $b_1/2<pk<d v_F(p)$ by $k>T_Z/2$ and
$\beta k\le v_F(p)$. The shift fixes $K^\times$
through this range. Indeed determinant ratios give
$D(v)=\sigma^{\pm1}v$ there for $v\in K^\times$ and
$pk>b_1/2$. Write $\alpha$ for the minimal coefficient
of the split presentation of $Z/\mu$, so
$I=K[\alpha]$, $v_I(\alpha)=-b_1$. Compare
$\gamma_K(\mu,Z[x])$ with the same expression at
$x=1$, then conjugate both entries. We can use the
conductor-one additive character on both sides. The
change of its scale by conjugation is in $U_K^k$,
hence invisible on the varying determinant. By
\eqref{pair:central}, the two ratios are
\[
              x(-\alpha),\qquad
              (x\circ D)(b_0-\alpha)
\]
by \eqref{pair:args}, since the first argument has
degree one. Indeed in the second ratio
the common label $\delta$ cancels. The opposing
line after removing $\mu$ has coefficient $b_0$
strictly lower than $T_Z$ in pole order. The
variation of the field scalar is below the separating
half on both sides, as in \S\ref{cyc:sec}.
The uncertainty
in $b_0$ has gain at least $T_Z-j/2>T_Z/2$ relative
to $\alpha$. By character duality on $I^\times$ and
additivity on the indicated ideals we conclude
\[
          D(\alpha)=\alpha+b_0,\qquad
               D(\alpha/b_0)=\alpha/b_0+1
\]
in shifts below $b_1/2$. In particular this determines
the action also on primes.

In integral grades $l=b_1-p^2(t-k)$ is prime to $p$,
$R\equiv l$ and $w_I\equiv-l\bmod p$. In particular
$p\nmid R$, and $l>K_P>f$ since $l=p(k-\beta K_P)$.
The element $z_0=\alpha/b_0$ has order $-l$ in $I$. Factor its
leading residue and write it as that residue times
the negative $l$-th power of a prime, by Hensel's
lemma. Identify $I$ through our precision with
the Laurent field $J_*$ in this prime. The substitution
$z_0\mapsto z_0+1$ with trivial initial on the prime
defines an automorphism $\tau$ of order $p$ and break
$l$ on $J_*$. It gives $D$ on our shifts by uniqueness
of the prime root. All these identifications work on
tame extensions by taking the tame prime roots and
the trace scales. Write $J_0=J_*^{\langle\tau\rangle}$.
\end{proof}

\subsubsection{The scale of the auxiliary calculation}

If $l>h$, the action through $h$ is just translation
by $\delta$. In that case we shall use the ordinary
extension $L/I$ cut out by $\delta$.

\begin{lemma}[The additive scale]
Suppose $l\le h$. On the additive interval through $h$
\begin{equation}\label{mid:scale}
 \Psi_I=\psi_0\Tr_{J_*/J_0}(u_*\,\cdot),\qquad
  v_{J_*}(u_*-1)>h/p,\qquad
        w_0=(w_I-(p-1)l)/p ,
\end{equation}
where $\psi_0$ has conductor exponent $1-w_0$.
\end{lemma}
\begin{proof}
Start with any character of that conductor exponent.
By the cyclic different the trace character has
conductor exponent $1-w_I$. Represent the discrepancy
on the whole open half by a unit $u_1$ in $J_*$.
Invariance under $D$ through this larger interval
gives
\[
             v_{J_*}(\tau u_1-u_1)\ge b_1/2 .
\]
Indeed the dual ideal for testing below $b_1/2$
starts in grade $\lceil b_1/2\rceil$.
In the basis of the first $p$ powers of a prime
over $J_0$ subtract the constant coordinate. The
leading valuation of a nonzero remainder is prime
to $p$, and its difference under $\tau$ gains
exactly $l$. Thus the remainder has valuation at
least $b_1/2-l>h/p$. Absorbing the constant coordinate
into $\psi_0$ proves \eqref{mid:scale}.
\end{proof}

\begin{lemma}[An auxiliary character]
Use the superscript $\tau$ for the action on lines
in \eqref{mid:act}. There exists a line $\xi$ of
$J_*$ with
\begin{equation}\label{mid:xi}
              \xi^\tau/\xi=\delta,\qquad \Sw\xi=R+l .
\end{equation}
\end{lemma}
\begin{proof}
The $p$-th iterate of \eqref{mid:act} gives
$\prod_i\delta^{\tau^i}=1$, including the prime
value. Thus $\delta$ on $J_0^\times$ kills the norm
group. A nontrivial restriction would have break
$l$, impossible since $pl>R$. Define $\xi$ first
on the image of $v\mapsto \tau(v)/v$ by $\delta(v)$.
If the relative difference has order $>R+l$, the
same prime basis calculation shows that $v$ is
in $J_0^\times U_{J_*}^{R+1}$. Extend the resulting
character modulo $U_{J_*}^{R+l+1}$. Nontriviality
at order $R+l$ follows by using $U_{J_*}^R$.
Consequently
\[
   U_0=\Ind_{J_*/J_0}\xi,\qquad A_{U_0}=(p-1)(R+pl),
                         \qquad B_{U_0}=R+pl .
\]
Indeed all nonidentity conjugate quotients have
order $R$ by their initial, and these formulas follow
by induction of the adjoint and Lemma~\ref{rk:cut}.
The entry is totally wild by the distinct wild lines.
\end{proof}

Use the actual degree-$p$ projection at $U_0$ with
base character $\psi_0$ and field $M_0$. The resulting
character $\Psi_{M_0}$ has conductor exponent $1-A_U$,
since $A_{U_0}+p^2 w_0=pw_I+(p-1)R$.

\begin{lemma}[Adjunction with the corrected character]
Put $v_*=\Nr_{J_*/J_0}u_*$. For $D_0$ of degree
$pj_0$ at $U_0$ and $P_*$ of degree $i$ over $J_*$
write $D_*=\xi^{-1}(D_0)_{J_*}$ and assume the
orders of $D_*,P_*$ are through $h$, with the two
upper entries in the open half at $U_0$. We have
\begin{equation}\label{mid:adj}
 \gamma_{J_*}(D_*,P_*;\Psi_I)=
 \gamma_{M_0}\big(\Phi_{U_0}D_0,
     \Phi_{U_0}(\Ind(\xi P_*));\Psi_{M_0}(v_*\,\cdot)\big).
\end{equation}
\end{lemma}
\begin{proof}
The uncorrected identity follows from
\eqref{ram:adj} and Theorem~\ref{proj:main}.
For $e=v_{J_*}(u_*-1)$ both $u_*^p,v_*$
in $J_*$ differ from one in grade $>h$.
Indeed the bound on the norm is
$\min(pe,e+(p-1)l)$ by expanding the elementary
symmetric functions. Each intermediate degree is a
sum of cyclic traces by the free action on proper
nonempty subsets. Use $h<R+l<(p-1)l$.
Also
\[
                 \prod_i(\xi^{\tau^i}/\xi)(u_*)=1 .
\]
In fact the exponent on $u_*$ in evaluating $\delta$
is $\sum_i\sum_{a=0}^{i-1}\tau^a$, congruent to
$(\tau-1)^{p-2}$ modulo $p$ by the geometric sum.
The $p$-multiples are invisible by $pe>h$, and
$(p-2)l>R$. Determinant transfer thus gives
\[
 \det D_*(u_*)=\frac{\det D_0(v_*)}{\det U_0(v_*)^{j_0}}
       =\det\Phi_{U_0}(D_0)(v_*),\qquad
 \det\Phi_{U_0}(\Ind(\xi P_*))(v_*)=\det P_*(v_*)=1 .
\]
The remaining lower term $\det P_*(u_*)^{pj_0}$
is one as well, proving \eqref{mid:adj}. The other
orientation follows in the same way, including on
sums. The change by $v_*$ here is on the label field.
\end{proof}

\subsubsection{Comparison at the two upper references}

Define $F(x)$ as in Lemma~\ref{mid:directshift}. In
the case $l\le h$ put
\[
        F_0(x)=\Phi_{U_0}\big(\Ind_{J_*/J_0}(\xi x)\big)
\]
on $M_0$ with the corrected character in \eqref{mid:adj}.
If $l>h$ use $M_0=L$ and $F_0(x)=x\circ\Nr_{L/I}$,
with the trace character. Here $\delta^p=1$ follows
from \eqref{mid:act}. Use $\Sw x<H$ for the inner
comparison.

\begin{lemma}[Fibers and fixed characters]
The maps $F$ and $F_0$ have the same fibers and give identical
factors for quotients of induced labels. Their images are the
fixed subgroups for the respective shifts.
\end{lemma}
\begin{proof}
In the first case the fibers
are the orbits of the action in \eqref{mid:act}, since
on the varying label the argument change has order
$\le\max(0,h-l)<R$. For the norm they are the cosets
of $\langle\delta\rangle$. The Mackey products against
other such inductions therefore give identical factors
of the quotients by \eqref{mid:adj} or by cyclic induction.

The images of $F$ and $F_0$ are subgroups. For $F$
the image is precisely the fixed group of the step
twist on labels of order $<N$. Indeed a fixed entry
is induced, by the eigenspaces of the intertwiner for
the twist, which are permuted transitively already by
wild inertia. Its blocks have order $<H$ by the mean
rule, so are given by lower labels. Conversely every
such induction is fixed. The same proof works for
$F_0$ with $U_0$, and the assertion for norms is
immediate. Each step twist acts by a shift, by
Theorem~\ref{isom:fixed}(i) or (ii) on the entire
indicated interval. In fact twisting fixes the
reference and simultaneous twisting preserves all
quotient Tate factors. Determinants of the upper
entries are unchanged, so the corrected character
for $M_0$ works as well. Tame translations commute
with both maps. To see the correspondence, lift
a tame lower character from the physical base,
using that the residue degrees are one and the
ramification indices are powers of $p$. The
unramified parameter is unchanged on induction,
by the projection formula on the ground, and the
residue values agree by determinant transfer.
For the norm use its $p$-power residue convention.
The initial class of a prime is then specified by
this tame correspondence. For $p$-primary input
the prime value of either output has $p$-power
order, by determinant transfer on a ground prime
and totality. Conversely a preimage of a $p$-primary
character can be chosen $p$-primary by the tame rule.
\end{proof}

\begin{lemma}[Orders in the fixed subgroup]
On either upper field the fixed characters fill
all orders below $R$ and at $R$ their leading
characters have codimension one over $\mathbb F_p$.
Above $R$ their orders are $R+pj$, with all
leading characters for each positive integral $j$
in range.
\end{lemma}
\begin{proof}
The order of an induced label is
the sum of its distances from the conjugate origins
minus $(p-1)R$. If one distance is $<R$ the order
is this distance. Thus below $R$ one can use the
single sheet $\Sw x<R$ bijectively, and count
modulo tame characters. At $R$ use the same count
divided by $p$ for all labels through $R$. Above
$R$ use the formula $R+p(\Sw x-R)$, dividing
the counts by $p$ at both ends. For the norm this
is ordinary cyclic restriction. It follows that
the upper shift has first displacement exactly
$R$ and order $p$. Indeed below $R$ it acts trivially
on all shifts by duality, and at $R$ is nontrivial.
\end{proof}

Write $\rho$ for the shift on $M_0$.

\begin{lemma}[The two upper references]\label{mid:match}
There is a comparison of shifts $M_0\to M$ below
$N$, with the additive characters specified above,
identifying $F_0(x)$ with $F(x)$ on all the tame
testing fields.
\end{lemma}
\begin{proof}
Take an upper character $\lambda$ of order $j=R+C$
with $C>0$, $p\nmid C$, inside $N$ or at the shorter
auxiliary order if it is used. Let $Y$ be its inverse
and $Q=\Phi_Z(Y_K)$. By nonintegrality of $u(j)$ as
in Lemma~\ref{mid:directshift}, $Q$ is totally wild
of degree $p$ and slope $u(j)<h$. When using the
exterior order take instead $Y$ to be the inverse
of any of the full shell tests just above $2N$ as
in \eqref{cyc:high}. This still gives $Q$ with the
same properties, without using a line label for $Y$.
In all cases $\gamma_I(Q,x)$ through $h$ is unchanged
on replacing $x$ by $\delta(x\circ D)$. This follows
by conjugation on $K$ and projection, using all lower
lines and the invariance of $Y_K$. Theorem~\ref{rec:bounded}
therefore gives $Q=\delta Q^\tau$ up to isomorphism
on $J_*$ if $l\le h$, using \eqref{mid:act} and
the additive comparison of \S\ref{tr:sec}. If $l>h$,
$Q=\delta Q$ and we get $Q=\Ind_{L/I}\eta$ for
a line of order $j$ as before.

In the first case $\xi Q$ extends to a totally
wild $D_0$ over $J_0$. Indeed choose an intertwiner
and normalize its $p$-th power, using irreducibility
on wild inertia. The order at $U_0$ is $j$, since
\[
          S(D_0,U_0)=pR+C+p(p-1)l=A_{U_0}+j .
\]
For an interior or shorter auxiliary order take
$\eta=\Phi_{U_0}(D_0)$. This gives on both systems
\begin{equation}\label{mid:mate}
       \gamma_M(\lambda/F(x))=\gamma_{M_0}(\eta/F_0(x))
                              \qquad(\Sw x<H)
\end{equation}
by \eqref{mid:adj} or norm adjunction. The extensions
may be restricted on tame change, giving the same
identities there with all tests.

At an exterior order we only want multiplicativity
in $F_0(x)$ of the ratio $\gamma_I(Q,x)/\gamma_I(Q,1)$.
For $l>h$ this is the Tate variation at $\eta$,
since $j>2N$. For $l\le h$ the change by $u_*$
has varying term $x(u_*)^{\pm p}=1$. Hence the ratio
is the variation at $D_0$ against $\Ind(\xi x)$
with character $\psi_0$. As $2N<j<R+pl$, the
calculation of \eqref{cyc:high} gives evaluation on a
fixed shift of $F_0(x)$, without requiring any upper
projection of $D_0$. On the original side this same
ratio gives evaluation of $F(x)$ on any prescribed
member of the full shell. This proves (i) of
Proposition~\ref{rev:shift}. The shorter order gives
(ii) there. In particular for $l>h$ that proposition
completes the proof.

For clarity we detail the extension of its proof
for $l\le h$. We have a subgroup on $M_0$ with an
order-$p$ shift of truncated arguments. We will
only use this action in the given precision. Use $y=F_0(x)$ and
$g(y)=F(x)$. The proof through \eqref{rev:near}
and the shorter order calculation are unchanged.
They use only the full low range, quotient identities,
\eqref{mid:mate} and the tame and primary conditions.
This gives a homomorphism. Up to twice $R$ use
\eqref{cyc:firsterror}--\eqref{cyc:affine} as in
Proposition~\ref{rev:shift}, with $y$ itself in place
of the norm character. Indeed $y^p$ is below $R$
there, the low characters are all present and the
higher leading coefficients are unrestricted precisely
at the required $R+pj$. All stationary comparisons
in those formulas use \eqref{mid:mate} and products
of elements of this subgroup. Thus they use no lift
of $\rho$.

For the continuation and additive comparison we
verify the replacement for \eqref{cyc:close}.
For an arbitrary character $\alpha$ of $M_0$
of order $j$ in the inner range write $D_\alpha$
for its inverse at $U_0$, and put
\[
                Q_\alpha=\xi^{-1}(D_\alpha)_{J_*}.
\]
It is totally wild of degree $p$ and slope $u(j)$
by nonintegrality, using the same conjugate order
$R$ at $\xi$. The mutual distance of the distinct
$\rho$-conjugates of $\alpha$ is $C$, by applying the
shift on $U_{M_0}^C$ and using $p\nmid C$. Consequently
for any two such characters
\begin{equation}\label{mid:orbit}
 S(Q_\alpha,Q_\eta)-A_{Q_\alpha}
        =\sum_{i=0}^{p-1}\Sw(\alpha/\eta^{\rho^i})-(p-1)C .
\end{equation}
Use restriction of the pair to $J_*$ and subtract
the formula for the diagonal. The different terms
cancel and \eqref{proj:S} applies to each step twist.

In \eqref{cyc:step} take $\alpha$ to be the provisional
transport of $\lambda$. Equations \eqref{mid:mate},
\eqref{mid:adj} and the old match through $R+C_0$
show that the factors of $Q_\alpha,Q_\eta$ against
lines through
$\min(\lfloor u(j)\rfloor,R+C_0/p)$ are proportional.
The possible scale discrepancy is killed by every
matched $F_0(x)$ by comparison against one.
Lemma~\ref{cyc:short} and \eqref{mid:orbit} therefore
give \eqref{cyc:close} with exactly the same bound
$p(\Delta+4p)$ as there. Apply it also to
$\lambda g(y)$ with mate $\eta y$ when $\Sw y<j$.
Every $y$ is fixed by $\rho$, so the independent
leading coefficients give \eqref{cyc:inverror}.
Here $y^p$ lies in the old range since
$\Sw(y^p)\le\Sw(y)/p$. Thus the continuation by
\eqref{cyc:step} applies, using the same smaller
gains on the successive primes.

For uniqueness on fine grids consider the first
nonzero displacement $i$ of a comparison fixing the
subgroup. A displacement below $R$ is excluded
by low duality. At $R$ its coefficient belongs to
the annihilator of the leading characters, namely
the line of displacements of the powers of $\rho$.
Remove that power. If $i>R$ and $p\mid i-R$, test on
a prime with the fixed characters of order $i$.
Otherwise take the next $j_0>i$ with $p\mid j_0-R$
and test on $U^{j_0-i}$. The change there has a
nonzero leading term in grade $j_0$, a contradiction.
This loses at most $p$ grid units. Thus prime-to-$p$
descent in the proof of \eqref{cyc:orbit} applies,
since $\rho$ comes from a fixed step twist and is
unchanged under tame transport.

For an inner generic order on the matched interval,
apply Lemma~\ref{cyc:short} with testing bound
$\lfloor u(j)\rfloor$ after arbitrarily large
prime-to-$p$ refinements. Equations \eqref{mid:adj}
and \eqref{mid:orbit} give a conjugate of $\eta$
agreeing with $\alpha$ up to an order bounded by
$p^2$ in the enlarged units. Thus on the old field
they agree up to a tame twist. The two consecutive
orders $R+pj_0,R+p(j_0+1)$ above $j$ and the test
at one in the proof of Proposition~\ref{rev:shift}
remove this twist and the scale discrepancy, since
$p\mid A_U+R$. Finally two consecutive generic
orders on a sufficiently fine grid recover the
comparison after any further tame extension by the
last displacement argument of that proposition.
The conjugate distances used there are exactly $C$
and the powers of $\rho$ lift compatibly. This proves
the lemma.
\end{proof}

\subsection{The two orders of induction}
\label{mid:coherence}

We use two descriptions of the horizontal operations.
In the case of Lemma~\ref{mid:directshift}, or
\eqref{mid:profile}--\eqref{mid:affbounds} with $l>h$,
put $M_0=L$. Use the projections at $U,Z$ on the
fields $M_0,I$, respectively. In those coordinates
physical induction is restriction to $L$ and physical
restriction is induction from $L$. In the remaining
case write
\[
       \mathcal C(C)=\xi\Phi_Z(C),\qquad
       \mathcal B(Y)=\Phi_{U_0}^{-1}(\Phi_U Y)
\]
using the two comparisons of shifts to work on
$J_*,M_0$. Thus $\mathcal B$ takes values over $J_0$.
The corresponding operations are ordinary induction
and restriction for $J_*/J_0$. For uniform notation
in the first case put $\mathcal C=\Phi_Z$ and
$\mathcal B=\Phi_U$ with the indicated identification.

\begin{lemma}[Horizontal induction and restriction]
In the preceding coordinates, the description of induction
holds through output degree $m$, and the description of
restriction through input degree $m/p$ on the original fields.
\end{lemma}
\begin{proof}
Start with induction in degree $n$, proved above.
Write $q=m/d$. To prove the assertion for restriction
of a member of degree $di$, $i\mid q/p$, test over
$K$ against all members of degrees $nj$, $j\mid i$.
Their inductions have degrees $dj$. Adjunction and
the induction assertion through $di$ prove equality
of the factors against these tests in the lower
coordinates. In the case of $\mathcal B,\mathcal C$
over $J_0,J_*$ use \eqref{mid:adj}, removing $\xi$
on both lower arguments. Recognition in degree $pi$
gives the assertion. For the next induction of
degree $npi$ use as tests at $U$ all entries of
degrees $dj$, $j\mid i$. The just proved restriction
assertion gives equality against them by adjunction
in the other order, proving induction by recognition
on $M_0$ in degree $pi$. This is the argument of
Corollary~\ref{ram:reversal} with initial degrees
$d,n$. In particular all equal-degree comparisons
on the physical side are through degree $m/p$.
The projected degrees and the auxiliary degrees
over $J_0,J_*$ are at most $pq\le m/p$.
Each set on which recognition is used contains
all the tests in its order range, by
Theorem~\ref{proj:main}, Lemma~\ref{tr:eps} and
\S\ref{ram:tests}. The order rules apply also on
the auxiliary fields, with lower center $\xi$ or
with the ordinary order rules of cyclic induction.
For sums and unramified orbits use the argument
of Proposition~\ref{ram:order} on each side, with
the given Frobenius and trace conventions.
If comparisons in degree $m$ are given on the
upper set, the last restriction also follows,
requiring on $K$ those comparisons for its lower
tests against the restriction. We will use this
last assertion over $A$, with the full comparisons
over $A,AK$.
\end{proof}

\begin{lemma}[Compatibility of the vertical kernels]
The comparison of the upper fields identifies their vertical
kernels. The new lower action is obtained from the old one
by cyclic base change, with additive scales transported by trace.
\end{lemma}
\begin{proof}
By \eqref{cyc:range} the vertical extension for
$Z$ is cyclic $I'/I$ of break $f$. Let $\omega$
be the label of $Z$ twisted by the character of
$AK/K$, generating its kernel on lines. The upper
vertical kernel is generated by $F(\omega)$ by
the projection formula. In the direct case, or for
translation, the comparison of $M$ with $L$ therefore
identifies this extension with $LI'/L$.
Indeed $f<R$ and the two lines give a totally ramified
plane. Put $L'=LI'$. In the direct case the horizontal
comparison over $A$ applies by the inequalities
following \eqref{mid:direct}, using $R',N',H'$.
Its kernel on the lower field is the pullback of
the old one since the conjugate blocks restrict
to the conjugate blocks. Thus it also uses $L'$.

We verify the analogous statement in the case of
\eqref{mid:profile}--\eqref{mid:affbounds}, including
the possibility of just translation. In the coordinates
given by the vertical comparison the action on the
primed lower line family is
\[
     x'\longmapsto\delta'(x'\circ D'),\qquad
     \delta'=\delta\circ\Nr_{I'/I},\qquad
                 \Nr_{I'/I}D'=D\Nr_{I'/I}.
\]
Indeed the first assertion follows as in
\eqref{mid:act}, and the others by commuting
conjugation with restriction on all the old labels
through $h$. The last identity uses the two
corresponding shift lengths through $h,h'$.
In the translation case the expected lift of $D$
is the identity. Otherwise, in the Laurent
coordinates, $\omega$ is pulled back from a unique
line $\omega_0$ of $J_0$ below $l$, of order $p$
and break $f$, by the norm rule below the break.
Let $J_0'/J_0$ be its cyclic field and
$J_*'=J_*J_0'$. The vertical extension of $I$ is
identified with $J_*'/J_*$ by the lifting calculation
of Proposition~\ref{cyc:square}. Take the lift of
$\tau$ fixing $J_0'$, of break $l'$. The norm identity
above shows that $D'$ differs from the expected lift
at most by a vertical automorphism, by the uniqueness
calculation preceding \eqref{cyc:orbit}.

In fact no nonidentity power occurs. To see this,
take every lower label of order just above $R'+2f$.
The lower and upper orders are available by
\[
           B_{Z'}/2>R'+2f,\qquad
                  B_{U'}/2>R'+2pf ,
\]
which follow from \eqref{mid:affbounds}. Each of
these labels has conjugate displacement exactly $R'$.
Indeed all distances from the conjugate origins
are its own order. Its induction has the indicated
upper order by summing, and must be totally wild by
minimum degree, also after unramified extension.
The two adjoints are the reference adjoints by
\eqref{proj:S}, so subtraction gives $R'$.
Hence $x'\circ D'/x'$ has order at most $R'$ for
every such character. A nontrivial vertical power
would have first displacement $f$, since $l'>f$.
Choosing the auxiliary order $j$ with $p\nmid j-f$
on fine grids gives exact order $j-f>R'$, by testing
on units of grade $j-f$. This excludes the ambiguity.
If $R'+2f$ is outside the original range for the
comparison of shifts, one uses the actual argument
action on the larger open half at $Z'$ to exclude
its first displacement at $f$. Only the shift
through grade $f$ is compared here.

In the translation case we can now use $L'$ as
before. Otherwise take the literal
$\xi'=\xi\circ\Nr_{J_*'/J_*}$. Its conjugate quotient
is $\delta'$. Its order is $R'+l'+(p-1)f$.
The construction of \eqref{mid:xi} on the new field
gives a line of order $R'+l'$ with this same
quotient. The difference extends from $J_0'$ by
cyclic invariance, so only a common twist is involved.
The new auxiliary reference is exactly the restriction
of $U_0$ and has cut $R'+pl'$. In \eqref{mid:scale}
the unit $u_*$ has new relative grade $>h'/p$ and
its norm to $J_0'$ is still $v_*$. Thus the two
additive scales are the old ones transported by
trace, by the ground assertion of Theorem~\ref{cyc:main}
for the correction on $M_0$. The proof of
Lemma~\ref{mid:match} now applies on the primed
fields. The shorter test uses $2R'-N'>0$ and
$2T'<R'+pl'$, and the exterior test uses
$2N'<T'<R'+pl'$. All uses of the lower projection
are within $h'$. The auxiliary vertical step
at $U_0$ has distance $f$ by the $p$ lower
distances from $\xi\omega$. The vertical bounds
thus give \eqref{cyc:range} there as well. Its
kernel on $M_0$ is generated by $F_0(\omega)$.
\end{proof}

\begin{lemma}[Choice of the lift]
One can choose the lift to the primed upper fields so that
both horizontal and vertical operations agree in the indicated
degrees on all the tame extensions.
\end{lemma}
\begin{proof}
We still have to compare the two identifications on
the primed upper fields. The unprimed comparison
on $M_0,M$ identifies the vertical kernels in all
cases. Lift it to the cyclic extensions as in
Proposition~\ref{cyc:square}, matching the additive
characters. In the lifted coordinates vertical
induction and restriction are the given ones.
In the case of $\mathcal C$ over $J_*$ this uses
the literal pullback of $\xi$. Take an arbitrary
primed lower line label through $H'$ and write
$P'$ for the physical inverse at $Z'$. Compare the
two inductions to $F$,
\[
  \Ind_{A/F}\Ind_{AK/A}P'=\Ind_{K/F}\Ind_{AK/K}P'.
\]
The degrees used are $d$ then $pd$ on the left,
$pn$ then $pd$ on the right, with $pd\le m$.
The order bounds follow from \eqref{ram:mean}
and \eqref{mid:mean}. On the right apply first
the horizontal description at $U$, then the
vertical one at $Z$. This gives, over the compared
fields, the vertical induction of the image of the
primed horizontal induction by the direct primed
comparison. Indeed in the case of $J_0$ use
transitivity via $J_*$ and $J_0'$, then vertical
projection at $U_0$. For $L$ use Mackey over the
plane $L'/I$. The left side gives the same induction
using the lifted comparison. This uses only the
induction assertions at the indicated degrees.

Restriction of these equal inductions on $M_0$
shows that the two images of every induced label
differ by a power of the vertical automorphism.
One power works for the entire subgroup. In fact
the equality loci for each power are subgroups,
since the compared maps are shifts and the induced
labels form a subgroup. They agree on the tame
labels, and a finite abelian $p$-group is never the
union of $p$ proper subgroups, by counting the
common identity. A finite set of witnesses against
all powers would give such a group on removing
the tame factors, since the remaining characters
can have $p$-primary prime values. To fix this power
simultaneously, take on one
fine grid a character of order $j$ strictly between
$f$ and $R'$ with $p\nmid j-f$. It belongs to the
induced subgroup, which contains the full low range
in all cases. The different powers separate it on
units of grade $j-f$, and continue to do so after
every tame extension. Indeed the scaled difference
of orders is still prime to $p$ and the residue trace
is surjective. Thus the power is forced on this grid
and all refinements. This suffices since we can
start the comparison on this preparation of degree
prime to $p$. Alternatively the same power works
by common refinement, first on the prime-to-$p$
refinements of each base, then on that base by
descent. Alter the lift by this power. The vertical
operations are unchanged, and the lifted comparison
now gives the primed horizontal assertion on lines.
The very same proof by recognition gives it in all
the indicated degrees.
\end{proof}

\begin{proposition}[Reversing a step]\label{mid:reverse}
Suppose $X=\Ind_{K/F}C$ has degree $m$ in the set
through $dJ$ at $W$. Assume either \eqref{mid:direct}
or \eqref{mid:profile}--\eqref{mid:affbounds}, and
assume the full comparisons on the indicated sets
over $A,K,AK$. Then $X$ gives the full comparison
against every $\Ind_{A/F}P'$ with $P'$ of degree
$m/p$ in the set at $U'$ through $N'$. Here and
in the converse use all tame extensions and a small
open surplus. If an opponent $Y$ in the original set
has these same comparisons for sufficiently many
independent earlier directions, the comparison holds
for $X,Y$.
\end{proposition}
\begin{proof}
Exclude the finitely many exceptional restrictions
of $X,Y,C$ by Lemma~\ref{ram:selection}. Apply the
two inductions from $K$ and $AK$, and restriction
on $C$. Mackey gives
\[
                     \Phi_{U'}(X_A)=(\Phi_U X)_{M'}
\]
in the vertical coordinates, where $M'$ is the
extension of $M$. In the case of $J_0$ this is
first obtained over $J_0'$ and then by vertical
restriction at $U_0$. In the case of $L$ it is
restriction to $L'$. The assertion gives all the
stated comparisons by adjunction and vertical
induction at $U$. Conversely these tests and the
strict comparisons give this same identity for $Y$,
by Corollary~\ref{cyc:higher}.

For the latter member now use primed horizontal
restriction and lower vertical restriction in
degree $m$. In the case of $L$ this gives
\[
           (\mathcal C(Y_K))_{I'}
                  =(\Ind_{L/I}\mathcal B(Y))_{I'} ,
\]
as in Proposition~\ref{ram:return}. In the other
case we get
\[
           (\mathcal C(Y_K))_{J_*'}
                      =(\mathcal B(Y)_{J_*})_{J_*'} .
\]
These are restrictions of fixed entries of degree
$pq$. The fields of restriction on the lower side
are distinct on wild inertia for distinct leading
lines at $f$. Indeed every nonzero combination
across two such lines has distance $f$ on $Z$
by irreducibility through $f$, and the vertical
kernels consist of the labels of the corresponding
twists. Choose more than $(pq)^2$ lines, retaining
the fixed unprimed comparisons. Lemma~\ref{ram:hom}
gives the respective identity before restriction,
including the Weil action. For the final calculation
use $\gamma_F(Y,X)=\gamma_K(Y_K,C)$, then projection
at $Z$. In the first case apply adjunction for $L/I$.
In the other case use \eqref{mid:adj} with
$D_0=\mathcal B(Y)$ and $P_*=\Phi_Z(C)$.
In either case the result is the factor of
$\Phi_U Y,\Phi_U X$ on $M$, as required. All these
comparisons respect the orbit convention of
Proposition~\ref{ram:order}. A preparation used in
this proof can be removed by Lemma~\ref{inv:return}
and the diagonal comparison.
\end{proof}

\section{Tests at three successive degrees}
\label{mid:tests}

Use the increasing order of \S\ref{pf:sec}, dividing
all indices by the slope $t$ after removal of the line.
Thus $t=1$ in inequalities, and integral orders are
restored in the conductor calculations. Write
$E=v_F(p)/t$. A member in any of the sets below agrees
with the initial scalar at slope one, so has this
slope after the line removal. The original $t$ has
nontrivial $p$-power denominator, and is therefore
minimal also on tame extension.

Use the induction on $i_F$ of \S\ref{ram:decrease-sec}
for comparisons of degree $m$. At the present integer
we assume the assertion for every specified entry of
smaller integer against all opponents of that degree.
For the auxiliary direction take
\begin{equation}\label{mid:f}
                         .0005<f<.001
\end{equation}
generic, always avoiding the other breaks. If $E<1$
this direction will be used only for $E>1/2$ and
with the direction used for final descent of break
$k>f$.

\begin{lemma}[Auxiliary comparisons]
The induction hypothesis gives all the comparisons over
$A,K,AK$ required in Proposition~\ref{mid:reverse}.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{ram:decrease}.
Indeed $A_U+N<d^2x$ and $A_Z+H<n^2(px-D_K)$ by
\eqref{mid:conj}, since $pH=N+(p-1)R$.
The same bound with transported endpoint holds after
the earlier restriction by the adjoint formula.
Thus the sets in use satisfy \eqref{ram:bound} on
their respective fields by Lemma~\ref{ram:metric}.
The identical argument applies to the ordinary
sets by \eqref{ord:cut}. If $E\ge1$, the original
set at the level of a successful comparison lies
below half the cut, and Theorem~\ref{bc:half} already
gives the assertion. One can also apply that theorem
over the auxiliary fields since the projective
breaks are bounded by the corresponding transported
slope.
\end{proof}

Put
\[
 T_2=4.45,\quad T_r=1.4r+4.6\ (r\ge3),\qquad
 A_r=2.6r+17,\qquad L_p=\frac{p(p-3)}{4(p-2)} .
\]
If degree $p$ occurs, use $P_0$ for this entry and
$X=pB_0$ for its order at the next disagreement,
where $B_0$ is its normalized height. We assume
\begin{equation}\label{mid:init}
     X>4.4\qquad\text{or}\qquad
         p\in\{11,13,17\},\quad L_p\le X\le4.4 .
\end{equation}
There is no such condition when the degree is absent.

\begin{theorem}[Tests at three successive degrees]\label{mid:trial}
Let $W$ of degree $d=p^r$, $r\ge2$, have normalized
height $J$ at $y$ and put $X_W=dJ$. At every preceding
degree $p^i$ with $i\ge2$ suppose the order exceeds
$T_i$. Assume \eqref{mid:init} when applicable.
For two entries of degree $m>d$ through order $X_W$
at $W$, the comparison holds in the following cases.
\begin{enumerate}
\item $X_W\le T_r$.
\item $r\ge3$, $T_r<X_W\le A_r$, the index of $W$
is saturated, and each source has a least direction
of break $k$ satisfying
\begin{equation}\label{mid:late}
     z<k<y,\qquad d(S-k)\le4.002+(3X_W+r+.124)/p ,
           \qquad S=z+J .
\end{equation}
\end{enumerate}
These assertions require no equality of the two orders
at $W$ and no condition on the degrees after $W$.
\end{theorem}

\begin{proof}
Use $P,b,B,x,z$
as in \S\ref{mid:sec}, with $B=x=1$ for $b=1$.
Here $1\ge x>y>\beta$ since the sum of the successive
drops in ground indices is less than $1/p$ by
\eqref{ram:chain}. Take least directions for the
sources on the indicated preparations. They have
breaks $k<y$, since both sources are scalar beyond
$y$ and $y$ has nontrivial $p$-power denominator.
The bound $dc\le dJ$ follows from the self twist
of the source and the ultrametric.

\subsection{The ordinary comparisons and the choice of a common set}

In (i) one has $J/B<.18$, by the successive ratios.
The two closest bounds are $4.45/(11L_{11})<.166$
and $8.8/(11\cdot4.45)<.18$.
We have $z\ge x(1-J/B)$ by convexity. If both
directions are ordinary and $k\le .635x$ on both,
Proposition~\ref{ord:pair} applies since
$F_P(k)\le .635B<B-2J$. Otherwise in the ordinary
case choose a direction $k>.635x$, so
$E\ge\beta k>.5$. The argument of
Corollary~\ref{ord:small} works with \eqref{mid:f}.
Indeed $f<z$, $F_P(f)<B-2J$, so \eqref{ord:aux}
holds on both steps. For the descent through the
chosen direction use the smaller integer over $K,A$
and their compositum, as just verified.

For each nonordinary direction in (i) one has
\[
 a>c,\quad B-a+c\le2J,\quad
     k\ge x(1-2J/B)\ge .64x,\qquad R\ge z .
\]
For $c>0$ the first two bounds follow from failure
of \eqref{ord:input}. For $c=0$, $a<B-J$ would
give a nonzero operator on $P^\vee$ of the opposite
twist at some index strictly below $z$. Tensoring
with the self intertwiner on $W$ contradicts
\eqref{rf:dual}, since the reflected algebra acts
only in the second factor, as in the proof of
\eqref{ord:aux}. The remaining bounds follow from
$a\le F_P(k)\le kB/x$ and $B-F_P(y)=z/d$
by \eqref{pf:dual}. Hence $E>.5$ as well,
$N\le2T_r$ and $f<\min(k,R,z)$.

In (ii) use both directions. Saturation gives
$F_P(k)=k-(S-B)$, without an adjoint jump at $k$,
and $y=S-z/d$ by \eqref{pf:sat}. Thus
\begin{equation}\label{mid:sat}
      a=k-(S-B),\qquad R=d(S-k)>z,\qquad
                         N\le X_W+z .
\end{equation}
Indeed $S-u+F_W(u)$ is convex on $[z,y]$ with
both endpoint values $J+z/d$. Since $dB>X_W+1$
by the lower bound at the preceding degree, $a>c$.
Here $S\ge x$ and $k\ge x-R/d>.90$, using
\eqref{mid:late}. For example at $p=11,r=3$
the bound subtracted from $\beta$ is at most
$(4.002+(3\cdot24.8+3+.124)/11)/1331<.00831$,
and it decreases thereafter. Also $z\ge x(1-J/B)>.4$.
We may again use \eqref{mid:f}.

We record how we will combine the tests. If two
directions use Proposition~\ref{mid:reverse} at
the same reference level, choose for final descent
the smaller of the two cutoffs $N$. Both centers
are within the corresponding orders of the old
reference, and remain so after the early step with
cutoffs $N'$ by \eqref{ram:sum}. Thus all the
required tests at the smaller cutoff occur among
those supplied by the other direction. This uses
only inclusion by the ultrametric, with the same
assertion for the small open surpluses. The tests
are comparisons with actual inductions, and use
no comparison between the choices of presentations
of the references.

Suppose the other direction $k_0$ is ordinary at
$W$. If reversal is at $W$, use \eqref{ord:aux}.
The single vertical comparison extends through
$N$ at $W$ since $2N<d(B-F_P(f))$. The same
shifts can be used on the smaller interval by
Theorem~\ref{cyc:main} and uniqueness up to the
vertical group. Consequently the identity on the
ordinary member gives comparisons with every needed
earlier induction through the larger interval, by
adjunction and the full comparisons over $A$.

If reversal is earlier, write $U_1$ for the old
reference at this level, $d_1$ for its degree,
$J_1$ for its height, $V_1$ for its predecessor
and $B_1$ for the preceding height. The inequalities
there give
\[
        2d_1J_1\le 2N_1<d_1(B_1-F_{V_1}(f)).
\]
The same argument works if $k_0<f$, using
\eqref{ord:aux} with $U_1$ since both directions
are below its reflected index and ordinary.
For $k_0>f$ finish by the ordinary descent through
$k_0$ at $W$. The other member supplies every
earlier test needed there. Indeed a test at the
restricted $W$ through $pdJ-(p-1)f$ has at the
restricted $U_1$ order at most
$pd_1J_1-(p-1)f$. This follows successively by its
agreement with the transported scalar above the
image of $y$ and the preceding scalar disagreements,
or by the ultrametric and \eqref{ram:sum} for $W$
at $U_1$. The same inclusion holds for a slight
surplus. The change of center then gives the claim.
Use the converse of \eqref{ord:aux} and the last
argument of Corollary~\ref{ord:small} over the
ordinary field, whose break exceeds $f$.
This reasoning includes a use of
Corollary~\ref{rev:late} at degree $p$, since its
cutoff satisfies $2N_1<p(1-f)$, and the earlier
tests there have the same meaning.

\subsection{The first short order in degree \texorpdfstring{$p^2$}{p squared}}

We verify (i) for $r=2$. If $b=1$, use
\eqref{mid:direct}, since
\[
      2(p+1)4.45/d<.884,\qquad
                 2p\,4.45/d<.81 .
\]
For the second inequality of \eqref{mid:direct}
use also $k\ge1-2J>.926$ in this case.
For $b=p$, $p(B-J)>1$ so $z>K_P$.
By Proposition~\ref{pf:single} and duality for
the initial degree $p$,
\[
 S=1-(1-B)/(p+1),\quad z=S-J,\quad
       K_P=(1-B)/(1-1/d),\quad v_P=x-K_P/(pd)>y .
\]
Indeed $v_P=1-K_P/p$ by \eqref{rf:dual}. For
each nonordinary direction $pa\ge p(B-2J)>1$,
hence $k>K_P$, and \eqref{mid:profile} holds
apart from the condition on $f$.
If $k<z$ then $dc=k$ and $R>dJ$, so
$N=R+k\le8.9$ and $k\ge(dS-8.9)/(d-1)$.
Otherwise $R\le4.45$, $N\le5.45$ by
\eqref{mid:sat}. We obtain $k>.868$ at eleven
and $k>.882$ at thirteen and seventeen.

When $X\le4.4$, except at eleven with $X>3.6$,
apply Corollary~\ref{rev:late} at $P_0$. In fact
$k>K_P>1-B$, so this direction is nonordinary
there since $p-(p-1)k<1+X<2X$.
For the sharper bound on the changed cutoff there,
use the twist distance $p(k-\beta K_P)$, giving
\begin{equation}\label{mid:pbound}
             p(1-k)+p(k-\beta K_P)=p(X+1)/(p+1).
\end{equation}
This argument will be used again.

In the remaining range $S>.9439$, $k>.877$,
$R<8.03$, $l=X-R/p>2.87$. If $f\ge K_P$
then $S-f=B-F_P(f)$, so \eqref{mid:direct}
holds. For instance $(17.8+8.03(p-1))/p^2<.812$
and $(8.9+8.03(p-1))/p^2<.738$.
Otherwise use \eqref{mid:affbounds} at $W$.
For $R>4.45$ take the shorter test, since
$N=R+k$, $2R-N>3$ and $2T<20.1$.
One has, up to the arbitrarily small surplus,
\[
 h=R+2k/p<8.22,\qquad
 b_1-2h=pS-(1+1/p)R-4k/p>1.25 .
\]
For $R\le4.45$ use the exterior test. Then
$N\le5.45$, $h<5.45$ and
$b_1-2h=pS-\beta R-4N/p>4$.
Here and below the lower bounds for $b_1-2h$
increase at least as fast as $.8p$ in the sense
that one can add $.8(p-11)$ to the indicated lower
bounds at eleven, using the same estimates for
$R,N,S$. Thus they exceed $(p-1)f$.
In both cases $b_1-2R>1.6+.8(p-11)$,
$h-R<1$, $pk>.877p$, and $2N\le17.8$.
These verify the remaining order and digit
conditions directly. For the scale if $l\le h$
and $X\le4.4$ use $b_1/2-l\ge pS/2-X>.79>h/p$.
If $X>4.4$ the same conclusion follows from
$b_1-2h>2h/p$ except possibly for the shorter
test at eleven. In that case if $X<7$ and
$R>6$ use $b_1/2-l\ge(pS+R)/2-7>1$.
For $R\le6$ the displayed shorter bound is $>3$,
and for $X\ge7$ use $S\ge1-4/132$ and
$R\le 8.9-(121S-8.9)/120$.
Then $pS-(1+1/p)R-4/p>2h/p$ at eleven,
by $h\le R+2/p$. This proves (i) in degree $p^2$.

\subsection{The first attempt in degree at least \texorpdfstring{$p^3$}{p cubed}}

Try \eqref{mid:direct} at $W$ for all the indicated
directions, namely the nonordinary ones in (i)
and both in (ii). The second inequality holds.
In (i) use $2pT_r/d\le17.6/121<.64\beta-.001$.
In (ii) use $N\le A_r+1$ and \eqref{mid:late},
giving $(N+(p-1)R)/d<.11$. These estimates and
$E\ge\beta k$ give the digit bounds.
Suppose the first test fails for at least one.
Since $f/x<.0011$, convexity gives
\[
 .9989dB\le\max\{2(p+1)T_r,\
  2(A_r+1)+(p-1)[4.002+(3A_r+r+.124)/p]\}
                         <.9989\cdot2.2pT_r .
\]
For the second term divide by $p$ and use
$4.002+(5A_r+r+2.124)/11$, checking $r=3$
and then slopes. Consequently
\begin{equation}\label{mid:failed}
                  b=d/p,\qquad bB<2.2T_r .
\end{equation}
Indeed $pT_{r-2}>2.2T_r$ for $r\ge4$, with a
larger lower bound on $dB$ for each further
degree omitted. At $r=3$ use $pL_p>2.2T_3$
in the middle range or $4.4p>2.2T_3$.
The line case is excluded as well.

For $r\ge4$, $P$ must be saturated. Otherwise
if the last saturated exponent $i$ is at least
two, Lemma~\ref{pf:loss} gives
$bB>.679p^{r-1-i}T_i>2.2T_r$, using
$.679pT_{r-2}>2.2T_r$. For $i=1$ the fraction
retained is $>.495$, since
\[
           1/p+(\beta+1/(p-1))/\min(4.4,L_p)<.505 .
\]
Thus $bB>.495p^{r-2}\min(4.4,L_p)>2.2T_r$
also in this case.

At $r=3$ the initial $P$ of degree $p^2$ is
saturated if degree $p$ is absent. If present,
$p(B_0-B)>1$ implies saturation of $P$ by
Proposition~\ref{pf:single} at $P_0$. Otherwise
$bB\ge pX-p$, possible under \eqref{mid:failed}
only at $p=11$, $X\le2.8$. Then $bB\ge143/9$
and $k\ge x(1-17.6/(p bB))>.81$ in (i), with
the stronger bound in (ii). Thus
$p(1-k)<2.09<X$, and the nonordinary direction
at $P_0$ is covered by Corollary~\ref{rev:late}.
This finishes the possible exception.

In all remaining cases $P$ is saturated, and
$b(B-J)>1$ by $T_{r-1}-A_r/p>1$.
Proposition~\ref{pf:single} gives the profile of
$P$ since $z>K_P$. Write $Q$ for the preceding
entry of degree $c_0$, with height $C$ at $x_0$,
where $c_0=C=x_0=1$ for a line. Put
\[
          \alpha=1-1/b,\qquad
       z_P=(x-B)/\alpha>.71,\qquad z_P<K_P .
\]
Here use \eqref{pf:sat} and \eqref{mid:failed}.
We have $K_P<k<y<v_P<x$. For the lower inequality
in (i) use $ba\ge bB-2T_r/p>1$, and for the
upper use $v_P=x-K_P/(bd)$ and $b(B-J)>1$.
Thus
\begin{equation}\label{mid:r}
                 R=d(x-k)+\alpha K_P .
\end{equation}
For $r=3$ put $S_P=1-(1-C)/(p+1)$, also
for the line. Then $z_P=S_P-B$ and $x=S_P-z_P/b$.
Indeed for $c_0=p$ apply the degree-$p$ profile
with $p(C-B)>1$ as above. This gives
$S_P>.935$, so $k>S_P-1/b-17.6/d>.912$
by \eqref{mid:r}, using also
$4.002+(3A_3+3+.124)/p<17.6$.
If $c_0=p$ the direction lies between $K_Q$
and $v_Q$ since $K_Q<z_P<k<x<v_Q$.
For the middle values covered by \eqref{mid:pbound}
we can again use Corollary~\ref{rev:late}.
In the remaining cases $S_P>.9439$ and $k>.922$.
For $r\ge4$ we have $k>x-2T_r/d>.90$.

\subsection{The two earlier attempts}

Put $l_*=.922$ at $r=3$ and $.90$ otherwise.
We have $R\le2T_r-l_*$. In (i) use $dc=k$
for $k<z$ and $R\le X_W$ otherwise, and in
(ii) use \eqref{mid:late}. Since $F_P(f)=f/b$,
failure at $W$ implies
\begin{equation}\label{mid:b}
               bB\le2(1+1/p)T_r-\beta l_*+.001 .
\end{equation}
For (ii) this uses
$4.002+1+(5A_r+r+2.124-2T_r)/p<2T_r$,
again by substitution at $r=3,p=11$ and comparison
of slopes.

Use $P$ for all directions under consideration.
Every source lies through $bB$ there. Saturation
gives the twist distance $c_0 F_Q(k)$ at $Q$,
since $z_P<k<x$. By \eqref{mid:r},
\begin{equation}\label{mid:again}
 \begin{aligned}
 R_P&=b(C-F_Q(k))=z_P+(R-\alpha K_P)/p,\\
 N_P&=R_P+ba=bB+z_P-\alpha K_P/p>bB .
 \end{aligned}
\end{equation}
Here $bC>bB+R_P$, since for $r=3$ we have
$bC>39.6$, and for $r\ge4$ use $bC>pT_{r-2}$
with \eqref{mid:b} and $R_P\le1+2T_r/p$.
In particular $F_Q(k)>a$. The second test in
\eqref{mid:direct} holds since
\[
 \frac{N_P+(p-1)R_P}{b}
       <\frac{2(1+1/p)T_r+1+p+2T_r}{b}<.42 .
\]
This gives the digit bounds as well. For the first
test use $K_P>z_P$, $(p+1)(1-\alpha/p)\le p$
and $z_P<1$ to get
\begin{align}
 2N_P+(p-1)R_P
   &\le (6+2/p)T_r+.002+(p+1)(1-\alpha/p)z_P-3\beta l_*
       \nonumber\\
   &<(6+2/p)T_r+p-2.18=:U_r .\label{mid:upper}
\end{align}
For $r\ge5$, $U_r<.865pT_{r-2}<b(C-F_Q(f))$.
Divide by $p$ and check at $p=11,r=5$, where
$U_5<80.54$ and $.865pT_3=83.732$, then compare
slopes. For $r=3,4$ with $b\ge p^2 c_0$ use
$bC\ge p^2$ for a line or
$bC\ge p^2\min(4.4,L_p)$ otherwise. These give
\eqref{mid:direct} as well.

For $r=3$, $b=p^2,c_0=p$, apply
\S\ref{mid:affine} with $P,Q$ in place of $W,P$.
If $f\ge K_Q$ use \eqref{mid:upper} directly since
$C-F_Q(f)=S_P-f$. Otherwise put
$l=pC-R_P/p$ and take the exterior test,
$h=\beta R_P+2N_P/p+o(1)$. Write $v_0=1-\alpha/p$.
Equations \eqref{mid:b}--\eqref{mid:again} give
\[
 \begin{aligned}
 R_P&\le v_0S_P+(17.6-.922)/p<2.43,\\
 N_P&\le 17.6(1+1/p)-.922\beta+.001+v_0S_P<19.28.
 \end{aligned}
\]
Thus $l>3.37$, $h<5.72$ and
\[
        b_1-2h=pS_P-\beta R_P-4N_P/p-o(1)>1.22
\]
at eleven. Substitute the two simultaneous bounds
at $S_P=.9439$ since its final coefficient is
positive. For $p\ge13$ the separate bounds give
$>.9439p-2.43-77.12/p$. In particular the difference
exceeds both $(p-1)f$ and $2h/p$. We have
$2N_P<bC-pf$, which gives $h-R_P<l-\beta f$
since $pl=bC-R_P$. The remaining inequalities in
\eqref{mid:affbounds} follow from $pk>.922p$,
$b_1-2R_P> .9439p-(1+1/p)2.43$ and $E\ge\beta k$.
This proves the comparison at $P$.

It remains to consider $r=4$, $b=p^3,c_0=p^2$.
If the first direct test at $P$ fails for some
direction, \eqref{mid:upper} gives
\[
                       c_0 C\le U_4/(.9989p)<6.55 .
\]
The entry $Q$ is saturated, since if $P_0$ occurs
then $p(B_0-C)\ge\min(4.4,L_p)-6.55/p>1$.
We have $c_0(C-B)>1$ by $c_0C>4.45$ and
\eqref{mid:b}, hence $z_P>K_Q$. Thus $Q$ has the
single profile. Write $\alpha_0=1-1/c_0$ and
$z_Q=(x_0-C)/\alpha_0>.84$. As $K_Q<k<x<v_Q$,
the same calculation as \eqref{mid:again} gives
\[
   R_Q=z_Q+c_0(x_0-k)<1.18,\qquad
   N_Q=c_0C+z_Q-\alpha_0K_Q/p<7.55 .
\]
Here $R_Q\le1+C/p+2T_4/p^2$ since
$x_0-x=(C-B)/b$. We have $N_Q>c_0C$ and the
preceding twist distance divided by degree exceeds
that at $Q$ by the lower bound
$p\min(4.4,L_p)>6.55+1.18$ on the cut at $Q$.
For a line predecessor \eqref{mid:direct} follows
immediately. Otherwise $k>z_P>K_Q>z_Q>K_{P_0}$
and $k<x_0<v_{P_0}$. In the first three ranges of
Corollary~\ref{rev:late} use \eqref{mid:pbound}
there. In all remaining cases the cut at $Q$ is
$>3.6p$, and
\[
  2N_Q+(p-1)R_Q<15.10+1.18(p-1)<.9989\cdot3.6p .
\]
This and $k>.90$ give \eqref{mid:direct} once
more. This completes the proof.
\end{proof}

\subsection{Some further orders in degree \texorpdfstring{$p^2$}{p squared}}

We give also the cyclic comparisons needed at a larger
order in degree $p^2$. Write $d=p^2$, $H$ for the
height at $W$, $x_*=dH$, $B$ for the preceding
height and $S=1-(1-B)/(p+1)$, with $B=1$ for a
line. In this paragraph let $Z=S-H$ and $y=S-Z/d$.
Suppose that $y$ is the disagreement following $W$
and the reflected index is $Z$.

\begin{corollary}[Larger orders in the second degree]\label{mid:second}
Use \eqref{mid:init} if degree $p$ occurs and
assume $4.45<x_*\le22.2$. Suppose that two sources
through order $x_*$ at $W$ have least directions
$Z<k<y$ with $R=d(S-k)$ bounded as follows on both
directions.
\[
\begin{array}{c|c|c}
\text{preceding condition}&x_*& R\\ \hline
 B=1\ \text{or}\ X>4.4 &\le9.5&<6.24\\
 B=1\ \text{or}\ X>4.4 &\le10&<5.411\\
 B=1\ \text{or}\ X>4.4 &\le a_1&<3.037\\ \hline
 p=11,\ 3.6<X\le4.4 &\le10.8&<6.101\\
 \text{other middle values}&\le12&<6.701\\
 L_p\le X\le4.4 &\le a_1&<3.037
\end{array}
\qquad
 a_1=
 \begin{cases}
 16.5&p=11,\\
 18.3&p\ge13 .
 \end{cases}
\]
Then the comparison holds. At $p=11$, $Z>.95$
and $x_*<4.55$ it holds for the entire ball
without any condition on the least directions.
\end{corollary}
\begin{proof}
In the last three rows $k>.879$ at eleven and
$k>.905$ at thirteen and seventeen. Indeed use
$k=S-R/p^2$ and $S\ge1-(1-L_p/p)/(p+1)$, giving
$S>.935,.9448,.946$ respectively. At eleven with $X\le2.8$ we have
$p(1-k)<1.331<X$, so Corollary~\ref{rev:late}
applies at $P_0$. For all other entries of the
table with predecessor of degree $p$ one has
$p(B-H)=X-x_*/p>1$. Thus $K_{P_0}<Z<k<y<v_{P_0}$
by the single profile. Corollary~\ref{rev:late}
again applies with \eqref{mid:pbound} for
$p=11,\ 2.8<X\le3.6$, or $p=13,17,\ X\le4.4$.

It remains to consider $X>4.4$ or a line and
the middle range at eleven with $X>3.6$.
The twist distance at the predecessor divided by
its degree is $B-R/d$. By \eqref{mid:sat}
$N\le x_*+1<dB$, so $a>c$. For a line or
$f\ge K_{P_0}$ use \eqref{mid:direct} since
$B-F_P(f)=S-f$. Indeed in the short ranges
$N\le11.8$, $R<6.24$ and $k>.89$, and in
the longer ones $N\le19.3$, $R<3.037$.

Otherwise consider the exterior test,
$h=\beta R+2N/p+o(1)$. In the first three rows,
respectively, use
\[
  (R,N)\le(6.24,10.5),\quad (5.411,11),\quad
                 (3.037,a_1+1).
\]
Then $l>3.83$, $h<7.60$ for the first two rows,
$h<6$ for the third. We check
\[
     b_1-2h>\max\{2h/p,(p-1)f\}.
\]
For the exterior choice use
$b_1-2h=pS-\beta R-4N/p-o(1)$.
In the first row if $R>5.35$ take instead the shorter
test. Then $2R-N>.20$, $2T<31.31$ and
\[
        b_1-2h=pS-(1-3/p)R-4N/p-o(1)>2.08 .
\]
For $R\le5.35$ the exterior bound is $>1.76$.
For the second and third rows the exterior bound
is $>1.53$ and $>1.32$, respectively, using
$N\le17.5$ in the third row at eleven. These
bounds only improve for $p\ge13$, where direct
substitution gives a margin growing faster than
$(p-1)f$. For the middle range at eleven we have
$(R,N)\le(6.101,11.8)$ or $(3.037,17.5)$,
so $h<7.70$ or $h<5.95$ and $b_1-2h>.54$.
Here $b_1/2-l\ge pS/2-X>.79>h/p$ and $l>3.04$.
In every case $2N<dB-pf$ gives $h-R<l-\beta f$,
and $pk>.89p$, $b_1-2R>3.5$ give the other
windows of \eqref{mid:affbounds}, using $E\ge\beta k$.

For the extra assertion $S>.98677$. Use the
ordinary comparisons as in Theorem~\ref{mid:trial},
since $H/B<.095$. For each other direction the
degree-$p^2$ calculation there gives $k>.919$,
$R<8.181$ and $N\le9.1$, since $k\ge(dS-9.1)/(d-1)$
if $k<Z$. For degree-$p$ predecessor $B>.841$.
Thus
\[
     2N+(p-1)R<100.01<d(B-F_P(f)),\qquad
       N+(p-1)R<90.91<d(k-\beta f).
\]
Use Proposition~\ref{mid:reverse} directly and
the combination of tests above.
\end{proof}

\section{The three shorter initial intervals}
\label{mid:initial}

We give the estimates for the field calculations when
\begin{equation}\label{mid:range}
       p\in\{11,13,17\},\qquad L_p\le X=pB_0\le4.4 .
\end{equation}
The tests at earlier references are those of
Theorem~\ref{mid:trial} and Corollary~\ref{mid:second}.
In particular we need only consider paths with every
order in degree $p^r$, $r\ge2$, above $T_r$.
Retain the normalized grades, and the field notation
of \S\ref{ct:sec}. In the following calculations
coefficients and differents may be given at a minimizing
limit. A finite list of strict inequalities at this
limit holds on taking the prescribed errors sufficiently
small.

\begin{definition}[Hypotheses for the field comparisons]
We assume the following comparisons in their stated ranges.

\begin{enumerate}
\item Use the successive monics, with the contact
and minimizing derivative bounds, including interior
probes at a temporary stop. To identify the arithmetic
and field indices use the preceding diagonal comparison
through the reflected index, when the preceding
permutation break is below the incoming projective break.
\item Use the reductions on proper inducing spaces
retaining the scalar agreements and the incoming
threshold at the last projective break, also on a
separated branch. We state the bounds required of
one step below. Assume the separation and common
field comparisons by stationary variation, including
the two corrections, opposite variations, determinant
calculation and specialization, in their respective
strict ranges.
\item Use the incoming norm and change of coordinate
comparisons subject to their grade tests, with the
differential at degree $p^2$ where specified. For
directions above the last permutation break use the
calculation on the new field and the reduction from
two exterior orders, with the bounds given below.
\end{enumerate}
\end{definition}

We prove the needed numerical assertions independently
of these comparison hypotheses. In particular the
estimates on a partial tower only use induction up
to that vertex.

\subsection{Before a second equality}

Start at the initial equality of degree $p$ and
stop before the next equality in the sense of
Corollary~\ref{ct:loss}. Write
\[
 H=X/p,\quad Z=1-H,\quad C=Z/p,\quad s_o=1-C,
 \quad A=1+1/(p-2).
\]
At the stopping point put
\[
 J=H-M,\qquad s=s_o-\epsilon,\qquad
       g=s-J,\qquad 0\le\epsilon\le M/p^2 .
\]
For a chosen field $N$ there write
$w=\omega_N=g+\zeta$, $b=\ell_N-w$.

\begin{lemma}[Bounds before the second equality]
The minimizing derivative estimate used here is
$\zeta\le C+\epsilon$. Then
\begin{equation}\label{mid:first}
 \begin{gathered}
    M+X_N(Z)\le AC,\qquad
    \zeta,\ 1-s\le(1+A/p^2)C<1.01C,\\
    M+b\le (A+.010/p)C/\beta<1.224 C,\\
    pJ>1.58,\qquad \zeta<J/2,\qquad b<.39J,\qquad
             \ell_N\le s_o-H+2.234 C .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
To obtain the first bound include $X_N(Z)$ in
the integral of Corollary~\ref{ct:loss}. At any
$u<Z$ the list there is nonempty, and its last
index $i$ contributes the bound $1/D_i$ for the
derivative of this extra term by Lemma~\ref{ct:persist}.
Thus the same estimate using the full geometric
tail gives $AC$. In particular $X_N'\le1/p$ through
$Z$, whence $\ell_N\ge Z$, and this derivative
bound continues up to $\ell_N$ by the orbit sizes.
Consequently
\[
       b\le X_N(Z)+(M-C+\zeta+b)/p .
\]
This proves the second line. To check the last line
use $pJ\ge X-AZ\ge22/9-(10/9)(7/9)>1.58$,
$p\zeta\le1.01(7/9)<.79$ and
$b/J\le(M+b)/H$. All these calculations apply
also to the earlier probes at their respective radii.
\end{proof}

\begin{lemma}[An intermediate field]
The extra integral has the following version for a
partial field $L$ in the tower of a source of degree
$m$, with remaining degree $r=m/[L:F]$,
\begin{equation}\label{mid:partial}
                    M+X_L(Z)/r\le AC .
\end{equation}
Here the earlier indices $Z_i$ must have been
identified with the arithmetic reflected indices.
\end{lemma}
\begin{proof}
For $u<Z_i$ take the sum of the inducing spaces
over an orbit of $\Gamma^u$ on the embeddings
of $L$. Its stabilizer in wild inertia contains
$\Gamma^u$. A constituent for the stabilizer
still has the specified scalar strictly beyond
the transported $s_i$. On a finite wild preparation
refine to this stabilizer by normal steps of index
$p$. The iteration in the proof of
Corollary~\ref{pf:orbit} forces degree at least
$D_i$, since all these breaks are strictly below
the successive images of $u$. Thus the orbit has
length at least $D_i/r$. The same integral proves
\eqref{mid:partial}.
\end{proof}

\begin{lemma}[A compositum]
If $L,N$ have full total product and
$f_L=\omega_L$, $G_L=\omega_{LN}-w$, then
\begin{equation}\label{mid:cost}
  \ell_L<Z\ \Longrightarrow\
     G_L\le\min(f_L/p,X_N(Z)),\qquad
  \ell_L\ge Z\ \Longrightarrow\ f_L\ge\beta Z.
\end{equation}
\end{lemma}
\begin{proof}
Let $a$ be the orbit length on the embeddings
of $L$ at $u$, $a'$ that for the intersection with
the subgroup of $N$. By the subgroup rule
$G_L=\int(1-1/a')\,dX_N(u)$ and $a'\le a$.
Use $X_N'\le1/p$ through $Z$ in the first case
and $a\ge p$ for $u<Z$ in the second.
On any component of a composite of two fields
the different in ground grades is at most the
greater last permutation break, by the same orbit
integral.
\end{proof}

\subsection{The literal characters}

\begin{lemma}[Literal character on the first interval]
For $pI>H+C$ on the ordinary list, the determinant identities
\eqref{det:main} and \eqref{det:actual} hold with this bound in
place of $pI>1$. At consecutive probes the bound holds
slightly below the stationary half.
\end{lemma}
\begin{proof}
In particular
\begin{equation}\label{mid:literal}
                 X-2.244Z>2(H+C).
\end{equation}
The difference is increasing in $X$ and at the
three lower endpoints is smallest at eleven, where
the left side exceeds $.699$ and the right side
is less than $.586$. This estimate permits use of
the literal logarithm through degree $p-1$. Indeed
on each nonlinear prefix the different is at
least $s_o-H$ since $s-J$ is nondecreasing.
For an increment of grade $I$ the term of degree
$j$ in an earlier determinant has grade at least
$jI$ by weighted minors and the inverse series.
If $pI>H+C$, every term of degree at least $p$
is therefore killed by trace after multiplication
by the coefficient of weight $-1$. The determinant
and trace of the logarithm agree through degree
$p-1$ by the formal identity. This also gives
multiplicativity on the final field. For a ground
term before the first change use its insertion gain
$1-H$. Thus the proof of Proposition~\ref{det:id}
on this ordinary list gives \eqref{det:main}
and \eqref{det:actual} with $pI>H+C$ in place
of the crude bound $pI>1$. The alternating sum
below degree $p$ still has the original bound
$lI-J_f$ at degree $l$, since the total insertion
gain is unchanged. At a temporary initial height $H'\ge H$
use $pH'/2>1$ and
$H'/2+\beta(1-H')>1/2$ for $H'<1$.

For consecutive probes with composite different
$\Omega$, take $2I_0=s_{\rm old}-\Omega$. Then
$pI_0>H+C$ by \eqref{mid:first}--\eqref{mid:literal},
since $\epsilon<.01C$. The same trace argument
works on each field to which the norm is taken
at grades just below $I_0$. For the norm test at
the actual half we have $pI_0>H$. At a possible
first boundary contact the corresponding grade
is $s-\Omega'$ and has the same strict bound.
The norm there reaches $J-\zeta>J/2$ or at least
$p(s-\Omega')>H$ by the derivative minimum. A
drop not reaching the next equality cannot reach
even a sufficiently small neighborhood of half.
Otherwise at this stop the total drop would be
at least $H/2-o(1)>AC$, contrary to
Corollary~\ref{ct:loss}. Also $s-\ell_N>.69/p$,
whereas the loss to the last projective break of
an incoming entry of degree $m$ is at most $J/m$.
\end{proof}

These checks precede the use of \eqref{mid:partial}.

\begin{lemma}[Displaced coefficients]
At an internal displacement of excess
$0<\alpha\le\zeta/(p-1)$ the literal trace detects the
coefficient at $s-\alpha$ without changing the inducing
action at or above $s$.
\end{lemma}
\begin{proof}
For the auxiliary off-diagonal calculations on an
old field we can extend its literal prescription
down to $J-\zeta-\zeta/(p-1)-o(1)$. Indeed $p$
times this grade exceeds $H+C$ by \eqref{mid:first}.
The values above the ordinary half are retained.
If old lower values are changed for this calculation,
the quotient has order at most $J/2+o(1)$, with
$w+J/2<s$. The induced action at and above $s$
is unchanged by the final linear segment of the
subgroup function. Thus the primitive disagreement
still gives total wildness by the denominator and
the same adjoint by \eqref{wit:adj}. For an internal
displacement of excess $0<\alpha\le\zeta/(p-1)$
on a component of different $\Omega'$, we have
$p(s-\alpha-\Omega')>H+C$ by
\eqref{mid:literal}, even allowing this additional
loss, and the norm reaches
$\min(p(s-\alpha-\Omega'),J-\zeta-\alpha)$.
Hence the literal trace calculation and trace duality
detect the displaced coefficient at $s-\alpha$.
Only the field assertions are retained after this
calculation. The actual probe characters are used
in all pair evaluations.
\end{proof}

\subsection{The last equality still in degree \texorpdfstring{$p$}{p}}
\label{mid:firstlast}

Let the terminal reference have degree $D\ge p$,
and $m=p^k>D$, $k\ge3$. Include the case in which
the initial equality is itself terminal. In that
case $D=p$, $M=\epsilon=0$, $J=H$, $g=\beta Z$
and $1-s=C$. Indeed there are $p-1$ equal prime
contacts, so $b=w/(p-1)$, $\ell_N=w/\beta\ge Z$
and $X_N(Z)=Z/p=C$. Thus \eqref{mid:first} holds
also at this stop, with the same strict estimates
on the probes by taking the tolerances small.
On a high initial branch the relation $\zeta=w/m$
gives $w=mg/(m-1)$ as for later stops. There is
no change of prescription from an intervening degree.

\begin{definition}[The two primitive attachments]
Write $X_1,X_2$ for two primitive
attachments at $s$, and put
\[
        v=(S(X_1,X_2)-A_{X_1})/m,\qquad
        \mu_i=m(s-v_{X_i}),\qquad R_i=J-\mu_i .
\]
Apart from the common class use the two alternatives
of the direction calculation, including $v=J$ for
distinct leading symbols. In the independent case $v>\max R_i$
put $u_0=J-v$. In the matched case $v\le R_1=R_2$
put $u_0=\mu_1=\mu_2$. Thus $R_i\le V=J-u_0$.
\end{definition}

\begin{definition}[Bounds for a change of block]
We specify the bounds from the reductions on
proper inducing spaces used when $u_0\le b$.
For a vertex over $L$ put
\[
        D_L=G_L+\mu_L/[L:F],\qquad a_L=\mu_L/m ,
\]
where $\mu_L$ denotes the corresponding distance
in $L$ units. Write $D_*$ for the maximum of $b$
and the $D_L$ already used. The bounding permutation
break is $w+D_*$, enlarged by $\ell_{N_*}$ for
each old probe $N_*$. At a low vertex use
$D_L\le b$, $a_L\le b/r$. On an initially high
branch of the independent reduction use
$\zeta=w/m$, $a_L+\zeta\le1.112/m$, and increase
over $b$ at most $(p+1.112(k-1))/m$. After low
steps let $n$ be the number of remaining steps
starting with the first high one. Use at its
field $L$ the identity $p^n\zeta=w+G_L-f_L<1$.
With the smaller incoming threshold these steps
stay high. At remaining rank $p^i$ use the upper
bound on the increase of $D_L$ by
\begin{equation}\label{mid:prod}
        a_L+\zeta\le P_i(\zeta+b/p^{n+1}),\qquad
                  P_i=\prod_{j=i}^n(1-p^{-j})^{-1}.
\end{equation}
The incoming threshold is imposed before this cost
is charged. Thus the estimates may be used on a
shorter list during the change of a proper block.
\end{definition}

\begin{lemma}[Costs at a terminal reference of degree $p$]\label{mid:lastcost}
With these step bounds one has
\begin{align}
  a_L&<.113C,\qquad M+\zeta+D_*<2.352C,\nonumber\\
  (1-2/p)M+\zeta+D_*+.113C&<2.354C,\qquad
                       M+D_*<1.80 C .\label{mid:three}
\end{align}
\end{lemma}
\begin{proof}
At low vertices use \eqref{mid:first}, including
$1.224+1.01+.113<2.354$. On an initially high
branch the increase is less than $.183C$, since
$Z\ge.6$ and $k\ge3$, while $1.112/m<.016C$.
For $n\ge2$ one has $P_i<1.112$ and
$\sum_i P_i<n+.123$ by bounding $P_i-1$ by
$1.112\sum_{j=i}^n p^{-j}$ and summing.
As $\zeta/C\le p^{1-n}/.6$, the increase divided
by $C$ is less than
\[
             (n+.123)(p^{1-n}/.6+1.224/p^{n+1})
                       <.326 .
\]
Subtracting $\zeta$ in \eqref{mid:prod} gives
the first bound as well.

When $n=1$ write $y=f_L/Z$, $h=G_L/C$,
$z=\zeta/C$ and $t_0=M/C$ at the last vertex.
The previous value is at most $G_L/\beta$
by $G_L-G_{\rm par}=\beta(D_{\rm par}-G_{\rm par})$,
and $G_L\le b$. Here
$a_L\le\zeta/(p-1)+b/(\beta p^2)<.113C$.
By $p\zeta=w+G_L-f_L$ and \eqref{mid:prod},
\[
 z\le 1-y+(t_0+h-y)/(p-1),\qquad
           D_L/C\le(h+z+1.224/p^2)/\beta .
\]
If $\ell_L\ge Z$, then $y\ge\beta$, so
$z\le1.224/(p-1)$ using $t_0+h\le1.224$.
The increase over $b$ is at most
$(\zeta+b/p^2)/\beta$, which suffices.
Otherwise \eqref{mid:partial}--\eqref{mid:cost}
give simultaneously
\[
        h\le y,\qquad t_0+h\le A,\qquad t_0\le A-1+y ,
\]
since $X_L(Z)=Z-f_L$. In the bounds for
$t_0+z+D_L/C$, $(1-2/p)t_0+z+D_L/C$ and
$t_0+D_L/C$ the coefficients of $t_0,h$ are
positive, that of $h$ the larger. Set $h=y$ and
$t_0=\min(A-1+y,A-y)$. On the first segment
all three expressions increase, the smaller slope
in the first two being
$-2/p+(1+1/\beta)/(p-1)>0$. On the second
they decrease. At $y=1/2$ substitute
\[
       t_0=A-1/2,\qquad z=1/2+(A-1/2)/(p-1)
\]
in the bounds. At $p=11,13,17$ the first is
less than $2.351$, the second plus $.113$ less
than $2.353$, and the third less than $1.790$.
This proves the lemma.
\end{proof}

\begin{lemma}[Stationary grades]
Take $I$ just above $(J+1.01C)/p$, so
$pI>1-g$ and $pI>J+\zeta$ also for old probes.
For a separated or nonidentity component write
$a$ for the absolute disagreement level,
$\Omega$ for the component different, $f$ for
the different of a terminal inducing field there.
Use $a=s$ on the old comparisons. Then
\begin{equation}\label{mid:stationary}
              a-\Omega>2I,\qquad a-f>3I ,
\end{equation}
the second required only in the common field
calculation.
\end{lemma}
\begin{proof}
For $u_0\le b$ the reduction
uses $s-a\le\max a_L$ and $a-f\ge J-D_L$ at
the last parent. The latter follows from
$f-g=D_L-a_L$ and $s-a\le a_L$ there.
A separated matched outcome has $v\ge J-D_*$.
For the old probes include their individual
$\zeta_*,b_*$ in the permutation bounds.
The two inequalities now follow from
\[
     X-2.354Z>2(X+1.01Z)/p,\qquad
     X-1.80 Z>3(X+1.01Z)/p .
\]
These have least margins $>.026$ and $>.16$
respectively by substituting the three lower
endpoints. The second bound in \eqref{mid:three}
also gives $w+D_*<s-.113C$ and
$w+D_*<s-\zeta_* /(p-1)$, the required strict
inequalities at preceding vertices.

For $b<u_0\le J/2$ the directions are both high,
$\zeta=w/m$. Use the increase $1.112(k-1)/m$
after a matched initial step with
$a_L+\zeta\le1.112/m$. After the initial independent
change use the increase $(p+k)/m$ and loss at the
separation at most $J/(2m)$. For the new fields
the required margins are respectively
\[
       J/2-(1+1.112k)/m>3I,\qquad
       J/2-(p+k)/m-J/(2m)>2I .
\]
Multiply by $p$ and use $pJ>1.58$, $pC\le7/9$,
$k\ge3$. The largest subtractions at fixed $p$
occur at $k=3$. The old probes have the bound
of \eqref{mid:literal}, with the same additional
loss at a separation. Thus \eqref{mid:stationary}
holds in the required cases.

Here are the uses of these strict inequalities.
On a terminal field put $l=s-f-\zeta$ using the
old composite different $f+\zeta$. Then $l>2I$.
The first correction at $l-o(1)$ has order at most
$l+2\zeta\le J+\zeta<pI$ since $f\ge g$.
For the old norm the lower bound is
$\min(p(l-o(1)),J-\zeta-o(1))>J/2$.
The last linear segment for the second correction
is available because for a terminal field $M_1$,
\[
       X_{M_1}(\ell_N)\le
             \max(\ell_N,\ell_{M_1})-f<l+\zeta-2I .
\]
The literal prescription from $I$ and the stationary
comparisons against the old probes thus have their
required ranges. At $v>2I$, $i$ just below $v/2$
satisfies $pi>v+1-s$, $3i>v$ and $2i+J>2v$
for $v<J$. On an earlier determinant of height
$B$ the retained degrees at least $p$ have grade
at least $pi+B-v>1-s+B\ge1-w_B$, where $w_B$
is the prefix different. This includes the insertion
gains, with the initial insertion used on the ground.

For a common field with $v\le2I$ we have $2I<J/2$
by \eqref{mid:first}. Put $2I'=a-\Omega$ and
$B'=a-f$ on each component used for the opposite
variations. Then $I'>I$, $B'>3I$ and $B'\ge2I'$.
One can choose a grade just below
$\min(I',B'-v)$ exceeding $I$ and with triple
strictly greater than $2I'$, since $B'-v>B'/3$.
For the old probe norm use the derivative bound
$\min((J+f-w_*)/2,J-v)$ and the $p$-power
bound $>J$ at this grade. Here $w_*$ denotes
the probe different, and the derivative minimum gives
$f\ge w_*-o(1)$ within the chosen tolerance.
The mixed term has positive gain $J/2-v$.
Thus one can use the opposite variations with
these two separate inequalities of
\eqref{mid:stationary}.
\end{proof}

\subsection{The large drop and the next equality}

\begin{lemma}[A large drop in the first interval]
If $u_0>J/2$ both first directions are high. The old derivative
test holds in the change of coefficient, and the remaining
interior case admits the two exterior orders of \eqref{mid:inside}.
\end{lemma}
\begin{proof}
For $u_0>J/2$ in \S\ref{mid:firstlast}, $b<.39J$
implies that both first directions are high. Use
the high direction identity $w=g+w/m$ and take the
corresponding probes. The calculation in
\eqref{mid:first} improves to
\[
 M+b\le\{A-1/p+(w/m)/(pC)\}C/\beta<1.125 C,
                       \qquad p(J-b)>1.569 ,
\]
using $w<1$, $m\ge p^3$ and $Z\ge.6$.
For the independent comparison use the change
at the new coefficient when $mv>1.6(p+k)$, and
for the matched comparison when $mV>1.60k+7$.
Here the transported gain is at least $\beta J/2>b$,
and $pJ>1.58>1.5$. With the new grade satisfying
$pI_{\rm new}+2\lambda>1.81J$ in the derivative
test, the required old inequality is
\[
       p((1.81-\beta)J-b)
            \ge(.81+1/p)X-1.125Z>1.327 .
\]
For this estimate expand $J=H-M$ and use
$1.81-\beta<1$. This also gives the old derivative
test for the independent case with $mv\le1.6(p+k)$
and both $mR_i>1.60k+7$, where the norm grade
exceeds $.80J$. The earlier effective grade at a
change to height at most $J/2$ is at least
$3J/4-o(1)$ and its $p$-fold multiple exceeds one.
The new calculations use $1-s\le(1-J)/p$.

Consequently the stated comparison inputs cover
$v\ge.12J$ since $.12mJ>1.6(p+k)$, already at
$p=11,k=3$, and also the just indicated independent
case. For the remaining interior take $mR_1\le1.60k+7$
and $\theta=.121$. The first direction has break
$j=s+w/m-R_1=w+\mu_1$. We have $(1-E)/\beta<w$,
since $E\ge\beta j$, $w\ge s-J$, $s>\beta$ and
$J\le4.4/p$. Take $f$ just above $\ell_N=w+b$.
Then $f<j$, $f-w<J/2$ and
\begin{equation}\label{mid:inside}
          2\theta J+(p-1)R_1+f-w<J,\qquad
                              \theta mJ>mR_1+1 .
\end{equation}
Indeed
\[
  p(.758J-b)\ge .758 X-1.125(1-X/p)
        >.9778>10(11.8)/121\ge p(p-1)(1.60k+7)/m .
\]
Check the left bound at the three lower endpoints,
and the right at $k=3$. Also $f-w>f/D$ since
the maximum prime contact is at least $\ell_N/D$
by the contact sum. These are the margins for the
two consecutive exterior orders on the refined grids.
\end{proof}

Now suppose the initial equality is followed by
another. For this calculation write $B$ for the
height just before this change and $J$ for the new
height of degree $n$. Put
\[
      \delta=B-J,\quad \lambda=\beta\delta,\quad
      I=J/2-w_0/n-o(1),\qquad L=I+\lambda .
\]
Here $w_0$ is the preceding different at contact.
Let $u_0$ now denote one minus the preceding
disagreement, $u_{\rm new}=u_0+\delta/n$.
We have $pB>1.58$, $pu_0\le1-B$, and $nJ>4.45$
at $n=p^2$, $nJ>6.25$ otherwise.

\begin{lemma}[Passage to the second equality]
At grade $I$ the incoming norm and change of prescription
satisfy the required bounds. The old effective grade suffices
also for a change directly from $p$ to $p^2$.
\end{lemma}
\begin{proof}
If $J>B/2$, then
\[
          pI>pB/4-1/p>B+u_0+1/p^2 .
\]
For the last inequality use
$(1/4-\beta/p)1.58>2/p+1/p^2$.
Thus the literal calculation works on the old
probe by its different bound $1-u_0-B$. For the
new highest power the retained coefficient gain
$h_r$ satisfies
\[
         1-h_r\le1-Z_{\rm new}+Z_{\rm new}/p^2
            \le J+u_{\rm new}+1/p^2\le B+u_0+1/p^2 ,
\]
by \eqref{ct:eq}. This erases every term of degree
at least $p$ there as well. The old norm has
$pI>B$, and no differential at degree $p^2$
is needed since $nJ>1.58p/2>6.25$.

If $J\le B/2$, then $b<.39B<\lambda$ and
\[
           pL\ge(1/4+\beta/2)pB-p/n-o(1)>1 .
\]
Also $pI+2\lambda>B+b$ from
$I>(1/2-1/4.45)J-o(1)$, by minimizing the
linear expression in $J$ on $[0,B/2]$.
At $n=p^2$, $B=H$, the contact formula gives
$w_0=p(1-B)/(p+1)$, hence
\[
      1+w_0+\delta/p<1.75<(1/2-1/p)4.45 .
\]
For $4.45<nJ\le6.25$ put
$\rho=(1-Z_{\rm new})/p$, $c=Z_{\rm new}/n$.
Then
\[
    \rho/J\le1/p+(p-X)/(4.45(p+1))<.252,\qquad
      \rho+c<.477J,\qquad pI>\rho+c,\qquad p\delta>1 .
\]
For the last bound use $X-6.25/p>1$.
This checks invisibility at the incoming norm.

For a list continuing past this first change
one uses the same improvement in the proof of
\eqref{det:earlier}. The error of the ordinary
logarithmic derivative after trace on a nonlinear
prefix is in grade at least
$-1+w_a+p(I_f+B_a-J_f)>0$ by the same bound on
$w_a$ and $B_a\ge B$. Every individual trace
coefficient has grade at least $-H-C+I_f>-E$
when a nonordinary prescription occurs. In fact
$E\ge\beta(1-4/p)$ on the new disk, while
$H+C\le4.4/p+1/p$. The digit operation and
parameter descent therefore apply. At the
determinant change the old effective grade
is at least $B-J/2-o(1)$, sufficient by $3pB/4>1$
for a long drop. For a short drop use the descent
to positive exponents divisible by $p$, retaining
the incoming parameter at weight zero on the new
disk. In the last step of the descent of
\eqref{det:high} all multipliers then have
grade at least $h_r-1$ by their potential bounds.
At a later height $J_f\le J$ the terms of high
degree have grade at least $h_r-1+p(I_f+J-J_f)>0$
for $I_f=J_f/2-o(1)$, by the short inequality.
On an earlier field they have grade at least
$-1+w_a+p(I_f+B-J_f)>0$, since $w_a\ge1-H-C$
and $pB/2>.79>H+C$. Use the extra insertion gain
$1-H$ on the ground. The overlap on one field uses
$pB/2>1-h_r$, valid also on a long drop since
$J\le B/2$ and $u_{\rm new}\le1/p$.
For a change directly from $p$ to $p^2$ the
stronger initial bound $pB/2\ge11/9$ already
suffices for the old effective grade.
\end{proof}

\subsection{An equality in degree \texorpdfstring{$p^2$}{p squared}}
\label{mid:secondlast}

Return to \eqref{mid:range}. At an equality of
degree $d=p^2$ let $H$ be its height,
$x_*=dH$, and put
\begin{equation}\label{mid:eq2}
 \begin{gathered}
  A_0=(p-X)/(p+1),\quad S=1-A_0/p,\quad
  Z=S-H,\quad C=Z/d,\quad s_o=S-C,\\
       \rho=(1-Z)/p,\qquad R=d\rho=A_0+x_*/p .
 \end{gathered}
\end{equation}

\begin{lemma}[The reflected index in degree $p^2$]
At the second equality the formula \eqref{mid:eq2} holds
and $Z$ strictly exceeds the preceding permutation break.
\end{lemma}
\begin{proof}
These are the contact formulas even when
$p(B_0-H)\le1$. Indeed the preceding field has
different $A_0$ by \eqref{ct:eq} at the new
equality, and $Z=B_0-H+A_0$ by that formula.
The largest finite prime contact is passed strictly.
In actual units the drop $d(x-s_o)$ has denominator
of $p$-part the degree following $d$, by the two
primitive denominators. The largest prime contact
of the preceding field has denominator of $p$-part
at most its degree. To see this use the last
nontrivial cluster in the polynomial of a prime
translated by that prime and scaled to relative
increments. The segment for that contact has length
$p^j-1$ since the cluster has $p$-power cardinality.
Its endpoint coefficients have valuations in the
value group of the field. This argument works also
at a subsequent equality. The index $Z$ thus exceeds
the preceding permutation break, giving saturation
and identification of the reflected index by the
diagonal calculation. For the single profile of
the predecessor we use separately the strict bound
$p(B_0-H)>1$ when needed.
\end{proof}

On the subsequent part before another equality
write $s=s_o-\epsilon$, $J=H-M$, $g=s-J$.
Thus $M\le1.112C$, $\epsilon\le M/(pd)$ and
$\zeta\le1.001C$ for the minimizing fields and their probes.

\begin{lemma}[The differential after the second equality]
When $x_*\le6.25$ the differential passes the adjacent
half and contact tests and is invisible on the long norm
of grade $>.676J$ when $J\le1.5/p$.
\end{lemma}
\begin{proof}
In the differential test $x_*\le6.25$
one has $Z>.86$, $\rho/H<.252$ and $p(B_0-H)>1$.
At adjacent stationary halves of grade $I$ the
test $I+C>H/2-.557C-o(1)>.37H$ suffices,
and $J/2>.37H$ as well. At a contact or a
nonidentity component use the derivative gain
$\min(E,\Omega-w)$ with the existing bounds
$I_{\rm off}+\Omega-w>.65J$ and
$I_{\rm off}>.287J$. Then $I_{\rm off}+C>\rho$
since $J\ge H-1.112C$. These verify the use of
the correction on the succeeding part. At a
later change of coordinate the two numerical tests
for preserving the correction are
\[
 \frac12-.252-\frac{.5}{4.45}-\frac{.55}{4.45p}>0,\qquad
 \frac12-.252-\frac{1.056}{4.45}-\frac{.55}{4.45p^2}>0 .
\]
Use the first for new degree $p^3$, when the
preceding height is $H$, the second for larger
degree, when it is at least $H-1.112C$. The
incoming bounds also use
\[
 p(1-Z)+Z\le2+pH,\qquad dJ>4.45-1.112,\qquad
                C<.305J,\qquad H<1.34J .
\]
In particular when $J\le1.5/p$ we have
$Z\ge 1-1/p-1.5/p-1.112/p^2>.76$ and
$.676J>.50H$. Thus the correction is invisible
on the long norm of grade $>.676J$. These estimates
apply also when a subsequent field has larger
degree.
\end{proof}

Suppose now the equality at $d=p^2$ is the last,
the final reference having degree $D\ge d$, and
\[
                      4.45<x_*\le22.2 .
\]
Then $S>.935$, $Z>.75$ by \eqref{mid:eq2}, and
$1-s\le1/p$ since $1-A_0=(1+X)/(p+1)$.
We continue to use $v,\mu_i,u_0,V$ as in
\S\ref{mid:firstlast}.

\subsubsection{Steps at or below the largest prime contact}

\begin{lemma}[Costs below the last prime contact]
For $u_0\le b$ on the low initial branches, $a_L\le 0.112C$.
Moreover $M+D_L$ is at most $b_p C$ if $D=d$ and at most
$2.336C$ if $D>d$.
\end{lemma}
\begin{proof}
Suppose $u_0\le b$. Put $c_p=1/\beta$,
$b_p=2c_p+1/(p-1)^2$. We record the costs of
\eqref{mid:prod} on this part. When $D=d$ one has
$M=0$, $\zeta\le C$, $b\le c_p C$.
When $D>d$ one has
\[
       M+b\le1.2234C,\qquad b\le1.213C .
\]
Indeed include the last derivative in the integral
as in \eqref{mid:first} with $A$ replaced by
$1+1/(\beta(p-1)-1/d)$ and initial degree $d$.
Then use $b\le X_N(Z)+(M-C+\zeta+b)/p$,
also separately with $X_N(Z)\le C$.

For low initial branches the bounds are
\begin{equation}\label{mid:secondcost}
 \begin{aligned}
   a_L&\le .112C,\\
  M+D_L&\le b_p C\quad (D=d),&
             M+D_L&\le2.336C\quad(D>d).
 \end{aligned}
\end{equation}
At low vertices $a_L\le b/p$. At $n=1$ use
$P_1\le1.1$ and the two preceding bounds, with
$1.2234+1.1(1.001+1.213/121)<2.336$.
For $n\ge3$, $\zeta/C<p^{2-n}/.75$, so the
additional cost divided by $C$ is at most
$(n+.123)(p^{2-n}/.75+1.213/p^{n+1})<.382$.
At $n=2$ use $P_1\le1.11$, $P_1+P_2\le2.118$,
giving the asserted bound on $a_L$ after subtraction
of $\zeta$. If $\ell_L\ge Z$, then
$d\zeta=w+G_L-f_L\le Z/p+1.225C$, so the
additional cost is $<.22C$.
Otherwise $G_L\le f_L/d$ by the integral
\eqref{mid:cost} with $1/d$ in place of $1/p$,
and $D_{\rm par}\le G_L/\beta$.
For $D=d$ this gives the bound on $dD_L$ and
all subsequent costs together by
\[
       c_p f_L+(P_1+P_2)
             (Z-(1-1/d)f_L+c_p Z/p^3).
\]
The coefficient of $f_L$ is negative, and the
coefficient of $Z$ is at most $2c_p$ since
$(1+c_p)(1+c_p/p^3)\le2c_p(1-1/p^2)$.
For $D>d$ put $y=f_L/Z$. By \eqref{mid:partial}
in degree $d$, $M/C\le.112+y$, and
$\zeta/C\le1-(1-1/d)y+1.113/d$.
Hence the total bound on $(M+D_L)/C$ is
\[
 .112+(1+c_p)y+
     (P_1+P_2)(1-(1-1/d)y+1.113/d+1.213/p^3)<2.336 .
\]
Here the coefficient of $y$ is zero, since
$(P_1+P_2)(1-1/d)=1+c_p$ for $n=2$. At the
constant term the bound follows from
$P_1+P_2\le2.118$ and $d\ge121$.
\end{proof}

\begin{lemma}[Variation below the last prime contact]
For $u_0\le b$, a variation of grade $-s+.06/d$ admits
the fixed prescription, the separate stationary comparisons,
and the opposite variations, including the differential where required.
\end{lemma}
\begin{proof}
Consequently for $D=d$ the permutation bounds
are $g+(1+b_p)C$, and $a-f\ge H-b_p C$
in the matched case. For $D>d$ the corresponding
bounds are $s-H+3.337C$ and $H-2.336C$.
Use \eqref{mid:stationary} with component loss
at most $.112C$. For a high initial branch after
the independent change use $\zeta=w/m$ and
$D_L\le b+(p+1.112(k-1))/m$. Thus for $D=d$
the permutation bound is
$g+(c_p Z+1+3.224/p)/d$, using $k\ge3$.
For $D>d$ the extra cost is $<.159C$ using $k\ge4$.
The loss on the separated component is at most
$b/m$, and a check at a projective break uses
$a_L+\zeta\le1.112/m$.

Take a coefficient variation of grade $-s+\tau$
with $q_*=d\tau=.06$. Write $i=dI$ and
$x=x_*$ in the following tests. If $D=d$ and
$x\le5.8$, use the differential and $i=.135x$.
The tests for the fixed prescription, its two
corrections, the separate components and opposite
variations are
\begin{equation}\label{mid:table1}
\begin{gathered}
 pi>\max(x+2Z,R+Z),\quad i+Z>R,\quad i+pq_*>R,\quad
                   x/2>R+Z,\\
 x>4i,\quad x>2i+(1.112+b_p)Z,\quad
              x-b_pZ-2i>\max(i,R),\\
 x-(b_p+.112)Z>2R,\quad
        x-c_pZ-1-2.224/p-1.1/p^3>2R,\\
 x-(1+b_p)Z-q_*>R+Z/p,\qquad x-b_p Z-q_*>2R .
\end{gathered}
\end{equation}
For $x\ge5.8$ omit the differential on the
stationary halves and take $i$ just above
$i_0=\max(R,(x+2Z)/p)$. The bounds here are
\begin{equation}\label{mid:table2}
 x>4i_0,\qquad x>2i_0+(1.112+b_p)Z,\qquad
                     x>3i_0+b_pZ .
\end{equation}
The inequality $x/2>R+Z$ continues to hold.

For $D>d$ write $j=x-1.112Z$,
$T=(x+2Z+.004)/p$. Use $i=T$ with the
differential at $x\le6.25$, and
$i=\max(T,R+.001)$ otherwise. The tests are
\begin{align}
 &2i+3.449Z<x,\quad 3i+2.336Z<x,\quad 4i<j ,
                                                   \label{mid:table3}\\
 &x-3.337Z-q_*>R+Z/p,\ \ x-2.336Z-q_*>2R,
       \ \ j-1.001Z-q_*>\max(j/2,R+Z),\label{mid:table4}\\
 &i+Z>R,\quad i+pq_*>R,\quad pi>R+Z,\quad
           x-2.336Z-2i>R\quad(x\le6.25),\label{mid:table5}\\
 &j/2>\max(R+Z/p+.002,1.001Z+q_*),\quad
               j/2>R+Z\quad(x\ge6.25).\label{mid:table6}
\end{align}
The penultimate bound on $j/2$ is used throughout.
The following are strict lower bounds on the least
margins. For each row split the maxima into their
several inequalities. Each difference is affine or
a minimum of affine functions in $(x,X)$, so it
suffices to substitute $X=L_p,4.4$ and the endpoints
of the indicated intervals of $x$, using both
prescriptions at a change.
\[
\begin{array}{c|rrr}
       &11&13&17\\ \hline
 \eqref{mid:table1} &.023&.163&.190\\
 \eqref{mid:table2} &.118&.329&.608\\
 \eqref{mid:table3} &.138&.284&.450\\
 \eqref{mid:table4} &.056&.124&.205\\
 \eqref{mid:table5} &.097&.202&.322\\
 \eqref{mid:table6} &.469&.514&.577
\end{array}
\]
For instance the second test on the third line of
\eqref{mid:table1} at eleven with $X=22/9$,
$x=4.45$, $R=77/108+4.45/11$, gives
$4.45-1.1(1-R/11)-1-2.224/11-1.1/1331-2R>.023$.

In these tests $a-\Omega>2I$, $a-f>3I$ and
$v>2I$ on separation follow just as in
\eqref{mid:stationary}, keeping $c_p Z$ in the
independent high bound. Also $4I<J$. For the
first literal correction at $U_1=s-f-\zeta-\tau$
use $pU_1>1-g$, since $1-g\le p\rho+C$ and
$dU_1>R+Z/p$. Its norm reaches the actual earlier
half. On the corrected part $I+C>\rho$ and
$I+p\tau>\rho$ apply also to the variation. The
condition $q_*<2i$ holds throughout. For $v\le2I$
on a common field use $a-f-2I>\rho$ in the
corrected calculation, precisely the last test
of \eqref{mid:table5} or the bound involving
$\max(i,R)$ in \eqref{mid:table1}. The old
probe uses $a=s$. This checks the two stationary
grades separately, allowing a correction on the
old field when the terminal formula is uncorrected.
\end{proof}

\subsubsection{Steps above the last permutation break}

\begin{lemma}[The high directions in degree $p^2$]
For $u_0>b$, Corollary~\ref{mid:second} gives the comparison
in the ranges \eqref{mid:two}. Outside them one can use
the stationary estimates or the return from two exterior orders.
\end{lemma}
\begin{proof}
For $u_0>b$ both first directions have breaks
$k_i=s+\zeta-R_i>\ell_N\ge Z$ with $\zeta=w/m$.
Thus
\[
             Z<d(S-k_i)=Z+d(\epsilon+R_i-\zeta)
                      <1.001+dV .
\]
For $D=d$ replace $1.001$ by $1$. Put
\[
 (a_0,v_*)=
 \begin{cases}
 (10.8,5.1)&p=11,\ X>3.6,\\
 (12,5.7)&\text{otherwise}.
 \end{cases}
\]
Apply Corollary~\ref{mid:second} whenever
\begin{equation}\label{mid:two}
  x_*\le a_0,\quad dV\le v_*,
      \qquad\text{or}\qquad
  D=d,\quad a_0<x_*\le a_1,\quad mV\le1.6(p+k).
\end{equation}
Indeed $1+1.6(p+k)d/m<3.037$ at $k\ge3$
and the sources agree with $W$ above $s_o$.
This proves the actual comparisons in
\eqref{mid:two} without a terminal field test.

For $u_0\le J/2$ outside these ranges take
$dI$ just above $I_0=A_0+x_*/p$.
Since $A_0>2Z/p$, this gives $pI>H+2C$
as well as $I>\rho$. One has
\begin{equation}\label{mid:fixed}
 4I<J,\qquad 2dI+c_2<dV,\qquad 3dI+c_3<dV,
 \quad(c_2,c_3)=
 \begin{cases}
 (1.40,.22)&D=d,\\
 (.15,.027)&D>d .
 \end{cases}
\end{equation}
For $x_*\le a_0$ use $dV>v_*$, checking
the last two at $a_0$. For the first use
$dJ\ge\max(v_*,x_*-1.112)$ and check at
$v_*+1.112$. For $x_*>a_0$ use $dV\ge dJ/2$,
$dJ\ge x_*$ or $x_*-1.112$ respectively and
compare at $a_0$, then use $3/p<1/2$. In these
substitutions $A_0\le(p-L_p)/(p+1)$, improved
to $7.4/12$ in the first row. For example at
eleven in the other range the last difference
for $D>d$ exceeds
\[
        (12-1.112)/2-3(77/108+12/11)-.027>.005 .
\]
On an independent branch the extra cost including
the projective test is at most $(1+p+1.112k)/m$.
For a matched branch the added different cost is
at most $(k-1+.124)/m$. These give respectively
$c_2/d,c_3/d$ by $k\ge3$ or $k\ge4$, as appropriate.
On the old probes $x_*-(1+c_p)>2I_0$ already at
$x_*=v_*$, also with $1.224+1/p^2$ in place
of $1+c_p$ in the continued case. If $x_*\le6.25$,
then $dJ>v_*\ge5.1$ and
$d(\rho+C)\le A_0+6.25/p+1<2.55$.
Thus the old correction is invisible on the actual
halves. These are precisely the two component
margins and the old probe test for the fixed
prescription.

Finally let $u_0\ge J/2$. Use the comparisons
on the new field for $mV>1.6(p+k)$ in the
independent case or $mV>1.60k+7$ in the matched
case. For the old carry tests use
$p(1-Z)\le1+x_*/p$, $p(1-E)\le2+pv$ in
the small independent range and
$.548x_*>2+x_*/p$ if $D=d$. When $D>d$
the norm grade $>.676J$ in the residue range
suffices, by the preceding switch test.
For $D=d$ the other cases up to $a_1$ are
included in \eqref{mid:two}. For $D>d$ this
holds through $a_0$ since $1.6(p+k)d/m<.20$.

Above these bounds the exterior and interior tests
can be made as follows. At $D=d$ use
$(\theta_0,\theta)=(.124,.125)$ at eleven,
$(.12,.121)$ otherwise. Then
$\theta_0mJ>1.6(p+k)$, $b\le c_p C<.067J$.
In the remaining small independent range with
$mR_i>1.60k+7$ the gain
$\lambda=\beta(J-v)>.796J$ gives
$.796x_*>2+x_*/p$. The new grade test
$pI_{\rm new}/v>2\beta$ gives
$pI_{\rm new}+2\lambda>1.81J$. For the last
interior with one $mR_i\le1.60k+7$, use
$f$ just above $\ell_N$. We have
$(1-E)/\beta<w$ by $E\ge\beta k_i$ and
$w\ge Z-C>.74$. The size test
\eqref{mid:inside} follows since
\[
  .25+(\beta\cdot11.8+1.1)/16.5<1\quad(p=11),
    \qquad .242+(11.8+1.1)/18.3<1\quad(p\ge13).
\]
Also $f-w>f/D$ and $f-w<J/2$.

At $D>d$, $dJ>8.888$, $b<.137J$ and
$.12mJ>1.6(p+k)$ since $m/d\ge p^2$.
In the high case one can use
$b\le C+(1.112C+w/m)/(p-1)<1.13/d$.
The stronger gain $>.80J$ in the small independent
comparison gives $.80dJ>2+(dJ+1.112)/p$.
For the remaining interior $pR_i<.14J$,
so with $\theta=.121$ one has
$2\theta J+(p-1)R_i+f-w<(.242+.14+.137)J+o(1)$.
Here choose $f$ just above the greater of $\ell_N$
and $(1-E)/\beta$, the second giving at most
$J/(p-1)+R_i$ for the difference from $w$.
The other inequalities of \eqref{mid:inside} hold
as well. Thus both consecutive exterior orders
for the reduction lie in the proved range.
\end{proof}

\subsection{Subsequent degrees}

We finish the numerical reduction for
\eqref{mid:range}. For a last equality of degree
$d=p^r$, $r\ge3$, write $H$ for its height,
$Z$ for its index, $C=Z/d$, $y=Z+H-C$ and
$x_*=dH$. For a later terminal reference retain
$J=H-M$, $s=y-\epsilon$ with $M\le1.112 C$
and $\epsilon\le M/(pd)$. The estimates in this
paragraph also hold for an initial degree larger
than $p$ and for $X>4.4$, since they use only
the height thresholds of Theorem~\ref{mid:trial}
and the preceding field bounds. Assume
\[
                         T_r<x_*\le A_r .
\]

\begin{lemma}[The subsequent degrees]
Under these bounds either Theorem~\ref{mid:trial} gives
the comparison or the intermediate powers and both stationary
orders satisfy \eqref{mid:many} below.
\end{lemma}
\begin{proof}
Then $Z>.89$ since $y>\beta$ and
$H\le24.8/1331$. As in \S\ref{mid:secondlast},
the preceding permutation break has been passed
strictly so that the arithmetic index is saturated.
If $u_0>b$ and $dV\le3+(3x_*+r+.124)/p$, the
two actual breaks $k_i=s+w/m-R_i$ satisfy
\eqref{mid:late}. Indeed
$d(Z+H-k_i)\le Z+d(\epsilon+V)$ and
$d\epsilon\le1.112/(pd)<.002$.
Thus Theorem~\ref{mid:trial} gives the comparison.

In the complement choose $dI$ just above
$1+x_*/p$. We have $4I<J$, $I>C+H/p$ and
$dI>1+pH$ since $(1-4/p)T_r>4+1.112$
and $d\ge p^3$. Write $g+\Theta$ for a bound
on all permutation breaks and $s-\alpha_1$ for
a lower bound on the relevant separated levels.
Put $U=J-\Theta-\alpha_1$. The tests for the
intermediate powers and the two stationary orders
are
\begin{equation}\label{mid:many}
   U>2I,\qquad pU>H+\Theta+.112C+2\zeta+2pC,\qquad
               J-\max D_L>3I
\end{equation}
with the last test required on a matched branch.

Here are the estimates on the low initial branches,
including the common bound for use on a partial
tower. The integral with the last term included
gives $M+X_N(Z)\le1.112C$, and likewise
$M+X_L(Z)/r_L\le1.112C$ for remaining degree
$r_L$. Hence $M+b<1.2234 C$, $b<1.213C$, and
$\zeta\le1.001C$. Using \eqref{mid:prod} gives
\[
       M+\max D_L\le(r+.352)C,\qquad
      a_L\le.113C,\qquad M+\Theta\le(r+1.353)C .
\]
Indeed if the number $n$ of final high steps
satisfies $n<r$ use
$1.2234+(n+.123)(\zeta/C+1.213/p^{n+1})$
with $\zeta/C\le1+1.112/(pd)$, using $P_1\le1.1$
for $n=1$. If $n>r$ replace $\zeta/C$ by
$p^{r-n}/.89$. At $n=r$, if $\ell_L\ge Z$
then $d\zeta\le Z/p+1.225 C$. Otherwise put
$y_0=f_L/Z$. As in \eqref{mid:secondcost} use
$G_L\le f_L/d$, $M/C\le.112+y_0$,
$\zeta/C\le1-(1-1/d)y_0+1.113/d$. The total
bound at high vertices divided by $C$ becomes
\[
   .112+(1+1/\beta)y_0+
       (r+.123)(1-(1-1/d)y_0+1.113/d+1.213/p^{r+1}).
\]
Its slope is negative and the constant is less
than $r+.258$. On an initially high independent
branch in this low range use the extra cost
$(p+1.112(k-1))/m$ with $a_L+\zeta\le1.112/m$,
and $kd/m\le(r+1)/p$. If $D=d$ use the bound
on this sum directly in $\Theta+\alpha_1$.
In every case \eqref{mid:many} follows by
\[
  (1-2/p)x_*>r+3.466,\qquad
  (1-3/p)x_*>r+3.352,\qquad
  p(x_*-r-1.466)>x_*+r+3.467+2p .
\]
These follow at $p=11$, $x_*=T_r$ by checking
$r=3$ and comparing slopes. Larger $p$ only
improves them.

In the remaining high range $\zeta=w/m<1/m$.
Using $D_L\le u_0+p/m$ on the initial independent
change, or $D_L=u_0$ initially in the matched case,
and the subsequent increase $(k-1+.124)/m$ gives
\[
 \Theta+\alpha_1\le
        \max\{u_0+(p+k+.236)/m,\ 2.225 C+1.112/m\}.
\]
The second term includes all the old probes.
Thus
\[
 dU\ge\min\{2+(3x_*-1.112)/p,\ x_*-3.337-1.112/p\}
                    >2+2x_*/p .
\]
This gives the first two bounds in \eqref{mid:many}
using $d\Theta\le x_*-dU$. Indeed the first
candidate gives $pdU\ge2p+3x_*-1.112$, and
the second is greater than $3+2x_*/p$ in $dU$.
In the matched case
$d(J-\max D_L)\ge dV-(r+.124)/p>3+3x_*/p$.
For separation one has $v\ge J-\max D_L$ on
matched branches, or $v=V>2I$ on independent ones.

For the intermediate power $R_i=p^i$ the
preliminary test reads
$R_iU>H+\Theta+.112C+2\zeta+2R_i C$.
It follows at once from \eqref{mid:many} and
$U>2C$. Indeed the prime contact estimate for
a terminal field $M_1$ uses $X_{M_1}(Z)\le C$
by the orbit calculation in \eqref{mid:partial}.
Indeed for remaining degree one the orbit has size
at least $d$ throughout the interval below $Z$.
Thus the sum of the largest $j$ contacts is at
most $jC+\omega_{M_1}-Z+C$, with the last three
terms after $jC$ bounded by $\Theta+1.112C$.
The last power uses $dU>2+2pH$. These bounds
and $pI>J+2\zeta$ give the correction and probe
tests as in \S\ref{mid:firstlast}, with the fixed
prescription. In particular the smaller translation
in a common field uses separately $U>2I$ and
$a-f>3I$.
\end{proof}

\begin{corollary}[Comparison in the three initial intervals]\label{mid:middle}
In the range \eqref{mid:range}, suppose the
comparison hypotheses at the beginning of
\S\ref{mid:initial} hold, including the comparisons
at a last equality of degree $p^r$, $r\ge2$, with
$x_*>2.6r+17$ under the indicated incoming and
change of coordinate bounds and the subsequent
changes after degree $p^2$. Then the comparisons at a
common scalar attachment of any degree $m\ge p^3$
follow under the rank hypotheses of \S\ref{mid:tests}.
\end{corollary}
\begin{proof}
An earlier short order uses Theorem~\ref{mid:trial}(i)
since all later entries agree with the earlier scalar
above the indicated index. Otherwise use the first
part through \eqref{mid:first} and the incoming tests
at each change. The last equality at $p$ uses
\S\ref{mid:firstlast} through \eqref{mid:inside}.
At $p^2$ and at the later degrees use respectively
\S\ref{mid:secondlast} and \eqref{mid:many}, or the
large height comparison of the hypothesis. In
particular the arithmetic returns are made only at
the earlier references of Theorem~\ref{mid:trial},
Corollary~\ref{mid:second} or Corollary~\ref{rev:late}.
The argument at these references uses the auxiliary
fields at a smaller integer, with no restriction
on the new sequence of heights.
\end{proof}

\section{Calibration at the current separation}
\label{cal:sec}
Return to the scalar sequence of \S\ref{pf:sec}.
Write $B_j=L_j$ there, and use the notation for monics
of \S\ref{det:sec}. For now require the bounds of
\eqref{sw:cut} at every reference degree. We assume
the strict assignments and all comparisons, including
inversion, at degrees through the reference being
constructed. The degree of the two final entries being
compared is strictly larger. We give the construction
on the fields of tame testing, with actual repeated
characters. The polynomials chosen in it need not
descend to the original field.

\subsection{Refining the grid}

\begin{lemma}[Refinement of a tame grid]
For the characters of \S\S\ref{dc:sec}--\ref{in:sec}
on a finer tame grid keep the original prime, coefficient
ring enlarged on constants, and the original series
$P_0$ for $p$. Use the trace character from the original
field. In particular no factor equal to the degree of
an extension of residue fields is inverted.
\end{lemma}

\begin{proof}
After enlarging constants we may take the prime
of the refining field to satisfy $\pi'^a=\pi$ for
$(a,p)=1$. For arbitrarily fine auxiliary grids we can
take $a$ a power of two. The additional constant
extensions to extract the required units can then be
taken of degree a power of two. The ordinary character
formula is compatible with norm by the determinant
logarithm below degree $p$ where $pI>t$. For the
fixed prescription on an existing disk use the
substitution proof of \eqref{dc:norm} and \eqref{dc:fixed}
on the extended field. The leading index of the series
of $\pi$ is now multiplied by $a$. All power divisibilities
are preserved. The powers basis for the relative norm
and the reduction identities in the proof of
Theorem~\ref{dc:char} allow an arbitrary leading index
in that substitution. The extra differential in
\eqref{corr:def} uses the same coefficient series and
the substituted differential, so the same assertion
holds for it. Norms reach the prescribed individual
grades by the elementary expansion in conjugates.
The absolute residue trace accounts for the unramified
part.

For use also on new disks on this grid observe that
the prime monomial of a new reference may be taken
in $\pi'$ and the last genuine slot. Its grade in
the original units is $1/(aD_i)$. Write the series
of the original $\pi$ in this prime. All excess and
displacement estimates of Lemma~\ref{ct:digits}
and \eqref{ct:series}
hold in original units. Indeed the division by the
polynomial of relative displacements for this series
still has zero remainder, since $\pi$ is fixed. Carries
are computed by expanding $p=P_0(\pi)$, and the sum
of relative contacts is the wild different in these
units, since the refining extension is tame.
For Lemma~\ref{ct:persist} on a new disk use the prime
$\pi'$ first. At an inherited disk the orbit sizes
in the wild filtration are unchanged under tame
refinement. For a new point in that disk the same
persistence assertion follows from the approximate
prime argument: after an extension of constants take
an $a$-th root of the inherited prime monomial in its
field. Such a root exists since its valuation on that
field is divisible by $a$ and $a$ is a unit. Choose
the leading root as at the reference. The series for
$\pi'$ in the new reference prime is obtained by
taking the $a$-th root of $F_L(X^a)$, with its chosen
leading unit. The approximation to $\pi$ gives that
to $\pi'$ with identical relative precision, by the
unit derivative after removal of the leading monomial.
This series can be used in the proof of
Lemma~\ref{ct:persist} since that proof only requires
an integral series with the given initial, value and
degree after preparation.

In the traces use $\Tr_{F'/F}$ after the trace to
the refined field $F'$. The identity \eqref{dc:trace}
with the series of $\pi$ follows from the same
preparation over the original field, of total degree
multiplied by $a$. In \S\ref{det:sec} solve for the
series $f'$ of $\pi'$ first and put $f=(f')^a$.
Taking the additional Laurent trace gives exactly the
residue with $d\log f$ in \eqref{det:digit}. The matrix
derivative at fixed $\pi'$ is still taken at fixed $f$.
Likewise use $f$ in \eqref{nc:lift}. Its derivative
gain in reduction is bounded below by the same
different, since multiplication of the logarithmic
derivative by $a$ is a unit operation. This proves
the conventions with all old choices fixed. In
particular the carried potentials need not be changed
to new intrinsic ones below their independence range.
\end{proof}

\subsection{Stopping the list}
For numerical inequalities put $t=1$. Let $n=D_j$
be the reference degree to be treated. Put
\[
         P=B_{j-1},\qquad s=s_{j-1},\qquad a_0=1-s,
                   \qquad u_j=1-s_j .
\]
Initially $P=s=1$, $a_0=0$. Denote the last genuine monic
by $H$, with multiplier $C$. In this section use $Q$
for its preceding monic of degree $d_0=D_{j-1}$,
or $Q(S)=S$ and $d_0=1$ initially. The grade of the
last slot $Q(C)$ is $-d_0s$, and
\[
                    W_n+ns=P.
\]
These identities follow by induction from the last
vector weight of the repeated basis and
$B_i=B_{i-1}-D_i(s_{i-1}-s_i)$. Equivalently the primitive
pair with the preceding center has parameter $nd_0s$
in \eqref{pair:in} before scaling. The coefficient
there has last coefficient weight $W_{d_0}$, giving
$P=W_{d_0}+d_0s$. Its denominator relative to that
grid forces a genuine change of multiplier $n/d_0$.
Use the actual presentation at this change as in
\S\ref{ssep:sec}.

\begin{definition}[A stop]
At any radius $a$ with
\begin{equation}\label{cal:stop}
     a_0<a\le u_j,\qquad J=P-n(a-a_0)\ge B_j,\qquad
      s'=1-a,\qquad g'=s'-J
\end{equation}
assume just that the internal relative contacts of $H$
are at least $a$.
\end{definition}

We first construct the references
and estimates at such a stop. The required strict
inequalities for contact at $u_j$ will be proved after
the construction.

\begin{lemma}[Derivative of a generator]
Put $w_j=\omega_{F[C]}$. Denote by $c_j^{\rm der}$
the least logarithmic derivative gain of the generators
below degree $n$, including $S$. Then
\begin{equation}\label{cal:der}
      c_0^{\rm der}=1,\qquad
      c_j^{\rm der}=\min(c_{j-1}^{\rm der},w_{j-1}+P)
                              \quad(j>0).
\end{equation}
\end{lemma}
\begin{proof}
$Q'$ has degree below $d_0$, hence its value
on the unchanged valuation basis has grade
$W_{d_0}+w_{j-1}$. Subtract $-d_0s$ to get the
last gain. Products and sums on the reduced basis
therefore have derivative of grade at least their
weight plus $c_j^{\rm der}$. This last assertion for
a sum uses the distinct grades modulo the base. For
the full relation the derivative has grade at least
$-ns+c_j^{\rm der}$, by applying the product rule also
to the top power. In particular
$w_j\ge c_j^{\rm der}-P$.
\end{proof}

\begin{lemma}[Minimizing the different]
On arbitrarily fine grids there are perturbations preserving
the closed disk and its boundary contacts for which the different
is $\min(w_j,c_j^{\rm der}-J+\xi)$, with $\xi>0$ arbitrarily small.
\end{lemma}
\begin{proof}
Choose a generator $U$ realizing the minimum. We can
require its weight to generate the $n$-grid modulo
the base grid. Indeed, if it is not the last generator
$V$, use $UV$ or $UV^2$. Only one choice can cancel
in the logarithmic derivative, and the powers are
reduced. The last generator has primitive weight, the
others belong to the preceding grid. On a finer grid
take a ground multiple $D$ of this reduced monomial
of weight $-ns'+\xi$ with $\xi>0$ arbitrarily small.
Avoid a tie in the following minimum. For any nonzero
residue multiplier $z$ and any further addition $D'$
of degree $<n$ and weight $>-ns'+\xi$ take
\begin{equation}\label{cal:probes}
         H_*=H+[z]D+D',\qquad
              f=\min(w_j,c_j^{\rm der}-J+\xi).
\end{equation}
This is the different of the new field. Indeed $H'$
and the derivatives of the additions are all read
in the same reduced basis, with the derivative of $D'$
strictly higher than that of $D$. The last vector
weight $W_n$ is unchanged. The leading relation is
unchanged since $J<P$. The new roots lie in the disk
at $a$ by factorization of $H$, because $H$ at any
such root has valuation $>-ns'$. At a root of $H$
the positive displacement terms on this disk have
initial polynomial obtained from the product of
the linear factors. Adding the perturbation does not
change that polynomial: the earlier slots keep their
weights on the disk, and the added term has strictly
higher weight. In particular attainment of the least
contact precisely at $a$ persists, as does strict
contact when it holds. This proves
\begin{equation}\label{cal:probe}
               0\le f-g'\le c_j^{\rm der}-s'+\xi .
\end{equation}
\end{proof}

Let $i$ be the most recent equality index on the stopped
list, allowing $i=j$, and denote its data by
$d,H_o,Z_o,C_o=Z_o/d$. At $i>0$ the derivative gain
of its preceding slot is $s_i+C_o$ by \eqref{ct:eq}
and \eqref{cal:der}. For the first disk $1=s_0+C_o$.
Use the stopped value if $i=j$. Thus a minimizing
reference for \eqref{dc:diskdata} on that disk is
provided by \eqref{cal:probes} at $i$ itself, with
its own tolerance $\eta$.

\begin{lemma}[Margins at a stop]
Throughout the interval we have
\begin{equation}\label{cal:margin}
 \begin{aligned}
  H_o-J&\le1.112 C_o,\qquad C_o<.305J,\\
   0\le f-g'&\le C_o+1.112 C_o/(pd)+\xi<.309J,\\
  b_M&\le C_o+(f-Z_o+C_o)/(p-1)<.371J,\qquad
                      \ell_M<s'-.319J .
 \end{aligned}
\end{equation}
Here $M$ is the field of $H_*$ and $b_M$ its largest
prime contact.
\end{lemma}
\begin{proof}
Apply Corollary~\ref{ct:loss} and
\eqref{cal:probe}. By Lemma~\ref{ct:persist},
$\mathcal H_M(C_o)\ge Z_o$ since $X_M(Z_o)\le C_o$.
The excess of the prime contacts over $C_o$, summed
where positive, is at most $f-Z_o+C_o$, and the
largest occurs at least $p-1$ times. Finally
$f-Z_o+C_o\le H_o-J+f-g'\le2.122 C_o+\xi$.
These arguments use only closed contact on the stopped
disk. They also apply to a previously chosen center
already satisfying the minimizing estimate.
\end{proof}

\subsection{The two adjacent probes}
For $j>0$ take an earlier probe $Q_*$ of $Q$ with
tolerance $\xi_0$ as in \eqref{cal:probes} at the
preceding radius. Let $A,\gamma$ be roots of $H_*,Q_*$
and $M,N$ their fields. All cross differences have
valuation $-s$. Indeed $Q_*(A)$ has the same initial
as $Q(A)$ and the earlier roots have strict internal
contact there. For $j=0$ take $N=F$, $\gamma$ of
grade $-1+\xi_0$, $Q_*=S-\gamma$, and use the
ordinary prescription on the line above $1/p$.
Put
\[
    W=MN,\quad w_*=\omega_N,\quad
    \Omega=\omega_W=f+w_*-(s-P),\qquad
                         2I_0=s-\Omega .
\]
The zero case has $w_*=0$. We have
\begin{equation}\label{cal:adj}
       w_*\le f+\xi_0,\qquad
         w_*+P\ge c_j^{\rm der},\qquad
                  f+J\le c_j^{\rm der}+\xi .
\end{equation}
Indeed $c_j^{\rm der}-P\le w_*\le c_j^{\rm der}-P+\xi_0$
by \eqref{cal:der} and \eqref{cal:probes} at the
preceding step. Also $f\ge c_j^{\rm der}-P$ by the
full relation derivative bound. These are the bounds
at the actual probe, including when it has smaller
different than the unchanged monic.

\begin{lemma}[Adjacent probes]\label{cal:adjacent}
The quotient \eqref{in:norm} for these two adjacent
probes holds from a grade strictly below $I_0$. Only
the prescriptions on the two separate fields from
grades slightly below $J/2,P/2$ respectively are needed,
provided the tolerances and the difference from $I_0$
are sufficiently small. We have $pI_0>J/2$. Either
$pI_0>P/2$ or the earlier norm has increment grade
strictly greater than $P/2$ throughout this range.
\end{lemma}
\begin{proof}
First let $j>0$ be an index of equality. With
$w=w_{j-1}$ we have $s-P\le w_*\le w$ by contact
and minimization. Thus $w-w_*\le w/n$ by \eqref{ct:eq},
and for $n=p^2$ we have $w_*=w$ since
$w=p(1-P)/(p+1)<1-P$. The new different is bounded
by \eqref{cal:probe}. Apply Proposition~\ref{in:main},
with $B=P$. The higher norm bound for $J\le P/2$
is \eqref{in:long}, and the other case uses
\eqref{in:short}. In all cases $pI_0>J/2$ by
$2I_0\ge J-2w/n-\xi$ and $nJ>4.45$.

If the disk remains the same, put $e_0=w_*-(s-P)$
and $e_1=f-(s'-J)$. Then
\[
       2I_0=J+(P-J)/n-e_0-e_1,\qquad
       I_0\ge H_o/2-1.566C_o-o(1)
\]
by \eqref{cal:margin}. Thus $pI_0>P/2$ since
$dH_o>4.4$. For $d\ge p^2$ one can replace $1.566$
by $1.557$ using $1.112/(pd)<.001$. For $d\ge p^3$
use $a_d<1.111$ in \eqref{sw:constant} and
$1.111/(pd)<.00008$, giving the bound with $1.556$.

For an ordinary disk with $d\ge p^2$, $pI_0>1$ by
$pH_o>3$, $p C_o\le1/p$. For $d=p$ we need only
$pI_0>H_o+C_o$. This follows from
$(1/2-1/p)4.4>1.566+1/p$. Both differents are at
least $1-C_o-H_o$ by contact and the successive drops.
Thus terms of degree at least $p$ in the logarithm
of the norm vanish in the trace phase at each field.
Lower terms give the trace of the logarithm.

For $d\ge p^3$ in the nonordinary range the two
inequalities of \eqref{dc:weak} hold strictly at
$I_0$. For the first use
$(1/2-1/11)6.25>2.556$, and for the second use
\[
       dH_o/2-1.556>1+(p-1)H_o\ge p(1-Z_o)
\]
by $dH_o>6.25$. For $d=p^2$ and $dH_o>6.25$
there is only one power. The first inequality needed
in Proposition~\ref{dc:ref} in this case is just
$pI_0>H_o+2C_o+\eta$, by the proof there, since
there is no sum with $a<r$. It follows from
$(1/2-1/p)6.25>1.557+2/p$. Also
$dH_o/2-1.557>1+(p-1)H_o$ by
$(1/2-(p-1)/p^2)6.25>2.557$.

For the remaining degree-$p^2$ disk use
Proposition~\ref{corr:quot}. We have $\rho<H_o/4.4$,
$pI_0>H_o+2C_o+\eta$ by
$(1/2-1/p)4.4>1.557+2/p$, and $I_0+C_o>\rho$.
For the other test of \eqref{corr:extra} apply
\eqref{corr:diff} to the two monomial values in their
own fields. Their logarithmic differentials agree
below grade $C_o$. Hence either has grade at least
\[
        \min(E,C_o,\max(\Omega-w_*,\Omega-f)),\qquad
        \max(\Omega-w_*,\Omega-f)\ge(P-2I_0)/2 .
\]
Since $P/2\ge(H_o-1.112 C_o)/2>\rho$, this gives
the required strict test.

At $j=0$, $2I_0\ge J-\xi$ by \eqref{cal:adj}.
For $pJ/2>1$ take $I$ sufficiently close to $J/2$
from below and use the ordinary trace calculation,
the possible additional differential being invisible
there. Otherwise $n\ge p^2$. Set
$Z=\delta=1-J$, $w=w_*=0$, $c=Z/n=u$ and
$\lambda=\beta\delta$. The relative contacts over
the line are at least $\delta/n$. At $I$ just below
$J/2$ we have
\[
       nI>2.2,\qquad nI>1+pJ\ge p(1-E)
\]
by $(1/2-1/p)nJ>1$. In \S\ref{nc:sec} use $f(Q)=Q$
for the ground prime series. The first change of the
line coefficient gains at least $\lambda$, and both
prime ratio gains are at least $\lambda>1/2$. This
gives the ordinary lemma there and
\eqref{nc:target}, with norm grade at least
$\min(nI,I+(1-1/n)\delta)>1/2$. On the new disk
$\nu_1=0$ and $pI>J+2c+\eta$. For the intermediate
powers in \eqref{nc:split} use
$(1/2-1/p)nJ>2$ when $n\ge p^3$, as in the calculation
of \eqref{in:top} with $w=\zeta=0$. The top test is
$nI>pJ+\delta$, valid also for $n=p^2$. The latter
degree's differential is invisible by $J/p+c<J/2$.
This proves the assertion at the line.

Finally for a field of different $r$ in $W$ the norm
increment from grade $I$ reaches at least
$\min(pI,I+\Omega-r)$ by the trace ideal through degree
$p-1$ and the inverse truncated logarithm. By
\eqref{cal:adj},
\[
        I_0+\Omega-f\ge J/2-\xi/2,\qquad
              I_0+\Omega-w_*\ge P/2-\xi_0/2 .
\]
Thus on taking $I$ sufficiently close to $I_0$ the
norm arguments already lie in the prescribed ranges,
using the stronger preceding norm bound when needed.
This proves the assertion for arbitrary extensions
of the two prescriptions.
\end{proof}

\subsection{Changing a final column}

\begin{lemma}[Changing the final column]
Append to $H$ a single relation of multiplicity one
at height $J$ in \eqref{cal:stop}. Denote the old
and new companions by $C$ and $C'=C+Z'$ in the same
reduced basis. Suppose that the actual order of the
last column change is $b'\le J$. Then for matched
increments $y,y'$ of grade at least $I$ and
$1+V=(1+y')(1+y)^{-1}$,
\begin{equation}\label{cal:edit}
 \frac{\lambda_{C'}(1+y')}
      {\lambda_C(1+y)\theta_C(1+V)}
        =\psi_F\big(\tr(Z'(y'-y'^2/2))\big)
\end{equation}
whenever $I$ is at or sufficiently near $J/2$ from
below, or greater.
\end{lemma}
\begin{proof}
The grade of $V$ is at least
$I+P-b'$ by the reduction estimate before
Lemma~\ref{intp:odd}. Choose $3I>J$, $2I+P>2J$,
$I+P-J>P/2$. By Theorem~\ref{sw:main} we may use
the prescription at this stop for $C$, since it agrees
with the preceding one on the required overlap.
The last relation has weight at least $-ns'$ and its
root is on this disk by factorization. Apply
\eqref{det:actual} with $H$ as the last proper monic.
The quotient group element $1+V$ is strict above
$P/2$, and $1+y$ belongs to the field. This gives
\eqref{cal:edit}. Thus even if $J<P/2$ this argument
only requires a determinant calculation at half the
current separation.
\end{proof}

\begin{lemma}[Overlapping radii]
For two sufficiently close heights in $[B_j,P/2]$ or a
sufficiently small neighborhood of $P/2$, the prescriptions on the same monic
agree from $.9$ times the larger height.
\end{lemma}
\begin{proof}
Every stop with $J\le P/2$ is an equality
index. Otherwise $P/2\le H_o-J\le1.112 C_o<.34P$.
This reasoning works also in a neighborhood of $P/2$.
For two such sufficiently close heights on the same
monic write $J_+$ for the larger. Their prescriptions
agree from $.9J_+$, even for independent choices of
minimizing series. At an ordinary transition these
grades exceed $1/p$. At two nonordinary heights compare
the intrinsic characters of Proposition~\ref{dc:powers}
with common bounds taken at their minima. The
inequalities of \eqref{dc:joint} at this grade follow
from
\[
      .9R_a J_+>J_++2R_a/n+o(1),\qquad
                .9nJ_+>1+pJ_++1/p+o(1).
\]
Indeed $nJ_+>4.4$, $n\ge p^2$, and the radii can
be as close as desired. The error here includes the
difference of the radii and the freely small tolerances.
The additional differential is invisible by its order
bound. On the closed interval of heights from $B_j$
to $P/2$, when needed, the margins for this comparison
are uniform.
\end{proof}

\begin{proposition}[Calibration at a stop]\label{cal:fixed}
Given the preceding calibrated centers with strict
internal contacts, an actual next row in the primitive
frame has a presentation with the indicated scalar at
a stop \eqref{cal:stop}, through a grade slightly below
$J/2$. At this stop either $a=u_j$ or the least internal
relative contact is precisely $a$. Minimized probes
at this radius satisfy \eqref{cal:margin} and
Lemma~\ref{cal:adjacent}.
\end{proposition}
\begin{proof}
Start in the preceding frame, with the actual row
aligned at $P$. All internal relative contacts of
$H$ exceed $a_0$. Indeed at a displacement of valuation
$-s$ the preceding monic has only its constant and top
terms initially by its strict internal contact. The
new relation has a power of that monic and one tied
low term. At a root the constant cancels, the tied
low term keeps its initial, and in residue characteristic
$p$ the displacement initial is the pure top power.
At the first degree this uses the minimal relation.
Use the actual strict and supported action at $P/2$,
including the edit at an attained half as before
Lemma~\ref{intp:odd}. The determinant calculation gives
agreement with the preceding prescription at and
above $P/2$. For a minimal first field this is the
ordinary prescription.

For the current monic put
\[
 a_*=\min(u_j,\text{least internal relative contact of }H),
              \qquad J_*=P-n(a_*-a_0).
\]
Then $B_j\le J_*<P$. At a field grade $h<P/2$
choose a temporary height $J$ with $J_*\le J<P$,
$h<J$, and $h$ in the range of \eqref{cal:edit}.
Suppose the actual scalar already agrees with that
prescription strictly above $h$. At $h$ the discrepancy
is a character on an additive grade. Change the last
column by order at most $h$. This retains the actual
entry by the argument preceding
Lemma~\ref{split:variations}. On matched multipliers
the actual change is its strict value on $1+V$.
By \eqref{cal:edit} the prescription changes relative
to this by $\psi_F(\tr(Z'y))$, since
the quadratic term and the change from $y$ to $y'$
are invisible. This pairing is perfect on the opposite
grades by extraction of the last coordinate in the
graded field. Choose the column to remove the discrepancy.
The change preserves all higher grades and the
displacement initials at the temporary radius since
$h<J$. The new $J_*$ is at most $J$.

If initially $J_*\ge P/2$ use this fixed height from
the outset. Otherwise descend the positive field grades
strictly below $P/2$. At each next grade $h$, if
$J_*>h$, take $J=J_*$ and stop changing the height.
If $J_*\le h$ use $J=h+\tau$ for $\tau>0$ smaller than
the grid step, perform the edit and recompute $J_*$.
The first height is near $P/2$ and requires only the
initial agreement there. Each next height is at most
the preceding choice and differs from it by at most
the mesh plus the preceding $\tau$. Use a tame grid
with mesh smaller than a sufficiently small fraction
of $B_j$. Thus the overlap at $.9J_+$ gives agreement
above the next grade until the height is fixed. This
procedure ends after finitely many steps since
$J_*\ge B_j$. Equality $J_*=h$ does not call for an
edit at order $J_*$.

At the fixed height descend through a grade slightly
below $J_*/2$ allowed by \eqref{cal:edit}. If already
below the required range no edit is needed. Every
further edit has order $<J_*$. It preserves both the
disk and attainment or strictness of the contact at
its boundary. Keep one reference throughout these edits,
with its tolerance below their positive gaps. Indeed
the derivative minimum uses only the preceding slots
and the higher additions preserve the minimum as in
\eqref{cal:probes}.
\end{proof}

\section{Recognition by two opposite variations}
\label{opp:sec}
Use the notation of \S\ref{cal:sec} at a stop.
For a total field $M/F$ of odd degree and a character
$\lambda$ of $M^\times$ put
\[
      I_M(\lambda)=\delta_{M/F}\otimes\Ind_{W_M}^{W_F}\lambda ,
       \qquad\delta_{M/F}=\det\Ind_{W_M}^{W_F}\mathbf1 .
\]
Transfer gives $\det I_M(\lambda)=\lambda|_{F^\times}$.
The permutation sign is tame as wild inertia has odd
order. We use this normalization throughout.

Assume the preceding centers have the prescribed
presentations and the assertion below for their probes.
Take a minimizing probe $H_*$ at \eqref{cal:stop}, of
degree $n$ with root $A$ and field $M$. Let $\lambda$
be any full extension of the indicated prescription
on $M$ down to a grade slightly below $J/2$. All orders
are Swan conductors divided by ramification degrees on the
common scale. We work over the tame testing fields and keep
the full scalars at primes.

\begin{proposition}[Opposite variations]\label{opp:main}
$I_M(\lambda)$ is totally wild and its assigned entry
has the actual presentation $(H_*,\lambda)$. For all
sufficiently small $\epsilon>0$ and each character $x$
of $M^\times$ of order less than $J/2+\epsilon$,
trivial on residue units and a chosen prime, the entries
assigned to $I_M(\lambda x^{\pm1})$ have presentations
\begin{equation}\label{opp:signs}
            (H_*,\lambda x^{\pm1}r_x),\qquad
                   \operatorname{ord}(r_x)\le\xi+2\epsilon ,
\end{equation}
where $r_x$ is the same character for both signs and
$r_1=1$.
\end{proposition}
\begin{proof}
Use the adjacent probe $Q_*$ of degree $d_0$ with
root $\gamma$ and field $N$ as in
Lemma~\ref{cal:adjacent}. Let $\nu_*$ denote its full
character. To avoid confusion with the valuation we
keep the subscript on this character. Take $D=A-\gamma$
in $W=MN$, and $\psi_W=\psi_F\circ\Tr_{W/F}$.
Set $\eta=(\lambda\circ\Nr_{W/M})/
(\nu_*\circ\Nr_{W/N})$. Then
\begin{equation}\label{opp:phase}
       \eta(1+Y)=\psi_W(D(Y-Y^2/2))
                  \quad(\nu(Y)\ge z),\qquad
     \nu(D)=-s=-\Omega-2I_0 ,
\end{equation}
where $z<I_0$ is sufficiently close to $I_0$ and
$3z>2I_0$. Terms of degree at least three disappear
by this last inequality. Trace duality gives exact
order $2I_0$.

The unique compositum is total of degree $nd_0$,
so the induced tensor is, up to the two tame signs,
the induction of $\eta$. Both permutation actions stop
strictly before $s$ by \eqref{cal:margin}, so the same
holds for the composite. The subgroup change at $s$
is in its final linear interval with value $s-\Omega$.
Thus the induced tensor has sole break $s$. Its Swan
conductor $nd_0s$ before numerical rescaling is prime
to $p$. The full denominator forces wild irreducibility
by Swan integrality after tame preparation and hence
wild irreducibility of the two factors. The argument
also works with the unchanged preceding minimizing
center. If the latter has been substituted for the
original reference, they have the same scalar at
$s$ and above, as established in the preceding step.
Thus the primitive placement is the one over $Q$.
At the line take also the trivial test for this
placement, with $\gamma=0$ and the same computation
without a coefficient on $N$.

\subsection{The stationary sum}
Vary $\lambda$ by $x^l$ and $\nu_*$ by $y^h$, where
$l,h\in\{0,1,-1\}$ and $y$ is trivial on the residue
units and a prime, of order $<P/2+\epsilon_0$. Choose
$\epsilon,\epsilon_0$ so small that
$\epsilon+\epsilon_0<(P-J)/2$. The earlier tolerance
$\xi_0$ can vary down to zero within the prescribed
interval. On the stationary lattice represent the
variations by coefficients $b_x,b_y$ in $M,N$ with
\[
           \nu(b_x)\ge-f-J/2-\epsilon,\qquad
              \nu(b_y)\ge-w_*-P/2-\epsilon_0 .
\]
When the norm to $N$ has grade $>P/2+\epsilon_0$
on this lattice use $b_y=0$ there, retaining the value
of $y$ on the norm of $D$. Otherwise $pz>P/2+\epsilon_0$
by Lemma~\ref{cal:adjacent}, and always
$pz>J/2+\epsilon$. Thus the truncated logarithm identifies
the necessary unit quotients from $z$ with their
additive groups. Additive duality gives the indicated
coefficients. In the norm logarithms all terms past
degree $p-1$ are invisible for these variations. The
representative $b_x$ may be fixed for the entire
preceding family by working from a common lower grade
within these strict bounds.

By \eqref{cal:adj},
\[
        \nu(b_x/D)\ge I_0-\epsilon-\xi/2,\qquad
        \nu(b_y/D)\ge I_0-\epsilon_0-\xi_0/2 .
\]
Choose $z$ less than both lower bounds, still satisfying
\eqref{opp:phase}, the two strict truncation tests
where needed, and $3z>2I_0$. This choice is possible
by first fixing the gaps and then taking the tolerances
and excesses small within the prescription intervals.
On $W$ the linear parts of the variations now suffice
from grade $z$, by $3z>2I_0$. Their orders are below
$2I_0-z$, leaving the primitive placement unchanged.

In the Tate sum use the orientation
$\eta(a')^{-1}\psi_W(a')$. At valuation $\nu(D)$
average over multiplication by $1+Y$ with
$\nu(Y)>2I_0-z$. The variations are trivial and
the square against $D$ is invisible there. By trace
duality only $a'=D(1+Y)$ with $\nu(Y)\ge z$ remain.
We may take $z$ off the grid. On this coset the
unvaried sum has phase $\psi_W(DY^2/2)$ apart from
its constant, and the added linear term is
$-(l b_x-h b_y)Y$. Translation in the same lattice
completes the square. The ratio to the original
central value is therefore
\begin{equation}\label{opp:two}
 x(Q_*(A))^{-l}\,y((-1)^n H_*(\gamma))^h
           \psi_W\left(-\frac{(l b_x-h b_y)^2}{2D}\right).
\end{equation}
The induction constant cancels, as do the tame signs
which are constant on the coset. We used
$\Nr_{W/M}D=Q_*(A)$ and
$\Nr_{W/N}D=(-1)^nH_*(\gamma)$. The mixed term
is trivial since
\[
      \nu(b_xb_y/D)+\Omega
       \ge s+\Omega-f-w_*-(J+P)/2-\epsilon-\epsilon_0
         =(P-J)/2-\epsilon-\epsilon_0>0 .
\]
Thus the ratio for the two opposite changes on $N$
does not depend on $l$, while the correction at $h=0$
is even in $l$. The argument includes an attained half.

\subsection{Determining the monic}
Fix $l$ and use the actual assigned presentation
over $Q$ at the primitive order $P$, with monic $H_l$.
Use \eqref{ssep:monic} and the edit before
Lemma~\ref{intp:odd} to give it the relative action
through a threshold $\theta$ slightly below $P/2$.
Fix this monic before refining the grid of the
preceding probes. At $j>0$ let $P_0'$ be the
preceding genuine height for $Q$, with value one
if $Q$ is the first nonlinear field. We can take
\[
 P/2+\epsilon_0<P-\theta<P_0'/2,\quad
           3\theta>P,\quad 2\theta+P_0'>2P .
\]
In the two opposite tests at $Q_*$ the prescribed
scalars are $\nu_*r_y y^{\pm1}$ by the induction
hypothesis. The common factor $r_y$ has order at
most $\xi_0+2\epsilon_0$ and is trivial on the
required increments. By \eqref{cal:edit} at the
preceding stop the common scalar has the relative
action over $Q$ through $\theta$, taking $\xi_0$
sufficiently small. Thus Lemma~\ref{intp:odd} applies.
It concerns the lower argument first. Reversing the
two arguments inverts the primary ratio, by duality
and the determinant at $-1$. By the assigned comparisons
and \eqref{opp:two} we obtain
\begin{equation}\label{opp:test}
                y(H_l(\gamma)/H_*(\gamma))^2=1 .
\end{equation}

For the first field we verify the same assertion on
the line. Write $C_l$ for the multiplier of the actual
minimal presentation and take $b$ representing $y$
on units just below $1/2$ by the truncated logarithm.
The two lower coefficients are $\gamma\pm b$ since
their order $1-\xi_0$ is unchanged and both satisfy
the closed quadratic rule at its half. We can take
$\nu(b)\ge-1/2-\epsilon_0$. In \eqref{pair:central}
the first arguments are $C_l-\gamma\mp b$, the second
$(-1)^n H_l(\gamma\pm b)$. The ratios to the arguments
at $\gamma$ have increments of grade at least
$1/2-\epsilon_0$. The Gaussian is unchanged. Evaluate
these increments by the quadratic rules with coefficients
$C_l,\gamma$ and the variation with coefficient $b$,
choosing the same lower threshold before the refinements.
The variation on the changed increment contributes
only an even quadratic term, since its second degree
has grade $1-2\epsilon_0>1/2+\epsilon_0$. The linear
phase from the two scalars for the positive change is
\[
    b\tr\big(C_l(C_l-\gamma)^{-1}\big)
          +b\gamma H_l'(\gamma)/H_l(\gamma)=nb .
\]
It cancels $-nb$ in the additive phase. Terms of
degree at least three are invisible by
$3(1/2-\epsilon_0)>1$, and quadratic terms cancel
between the signs. This leaves the square of the
variation at $(-1)^nH_l(\gamma)$, as required.

Put $r=n/d_0$, $\rho_0=-d_0s$. The only low slot
tied with the top power $Q^r$ is the same for both
monics by the distinct grades. It gives the unique
initial on evaluation at $\gamma$, since $Q(\gamma)$
has gain $\xi_0$ over $\rho_0$. Thus the quotient
has a fixed initial $c'$ which we lift by its
Teichm\"uller representative. The characters in
\eqref{opp:test} have odd order. Unit duality therefore
gives
\[
       \nu(H_l(\gamma)/H_*(\gamma)-c')\ge P/2+\epsilon_0
\]
on arbitrarily fine grids. If $c'\ne1$, the top
term of $H_l-c'H_*$ has gain $r\xi_0$, whereas all
lower terms have strictly positive gain before
refining. For sufficiently small $\xi_0$ this is
impossible. A first discrepancy of gain $b'<P/2+
\epsilon_0$ in a slot of $Q$-exponent $k$ would
likewise give a unique minimum at gain $b'+k\xi_0$.
Hence the difference of the monics has weight at
least $r\rho_0+P/2+\epsilon_0$. In particular this
detects a discrepancy at an attained half. The edit
to $H_*$ has order strictly less than $P/2$, retains
the entry and preserves the relative action on a
slightly shorter interval still including $P/2$,
by the edit calculation before Lemma~\ref{intp:odd}.

\subsection{Determining the whole scalar}
With the common monic let $r_l$ be the assigned scalar
divided by $\lambda x^l$. It is trivial on $F^\times$
by transfer and the equality of centers. In particular
every value is of $p$-power order: the extension is
total of degree $n$ and the quotient by the base
and principal units has order $n$. Take finite order
normalizations by unramified twists. Use the unvaried
earlier probe now, whose assignment has scalar $\nu_*$
by induction. For $l=h=0$ the arithmetic primary part
is
\[
 \left[\lambda(Q_*(A))^{-1}\nu_*((-1)^nH_*(\gamma))\,
   \psi_F\big(d_0\Tr_{M/F}A-n\Tr_{N/F}\gamma\big)\right]_p .
\]
Indeed apply \eqref{ret:line} at $D$ and use the two
partial norms and the trace of $D$. The quadratic
constant and the induction constant have fourth power
one, and the permutation signs have order at most two.
The split primary part has the identical expression
with the assigned scalars by \eqref{pair:central}.
Using \eqref{opp:two} for $h=0$ gives
\begin{equation}\label{opp:scalar}
 \begin{aligned}
          r_0(Q_*(A))&=1,\\
          r_{\pm1}(Q_*(A))&=\psi_M\left(
              \frac{b_x^2}2\frac{Q_*'(A)}{Q_*(A)}\right) .
 \end{aligned}
\end{equation}
Here $\psi_M=\psi_F\circ\Tr_{M/F}$ and the logarithmic
derivative is the trace of $1/D$ to $M$. We have
compared actual $p$-primary values, so no prime-to-$p$
ambiguity remains. The unramified normalizations
can now be removed.

We verify that the probes detect all the principal units.
Write $Q_*=Q+[z]D_0+D'$ as in \eqref{cal:probes}
at the earlier radius, with $\nu(D_0(A))=\rho_0+\xi_0$,
and put $V=D_0(A)/Q(A)$. On the line take $D_0$ to be
a ground element of the indicated grade. Use $r$
distinct nonzero residues $z_i$ on a constant extension,
and the ratios
\[
              1+\frac{D_i'(A)}{Q(A)+[z_i]D_0(A)} .
\]
The products of the low slots with $V^j/Q(A)$ for
$0\le j<r$ give a valuation basis: their classes
modulo the low grid are $-(j+1)\rho_0$, since
$\rho_0+\xi_0$ belongs to that grid. At a desired
grade $b>0$ take $2r\xi_0<b$. For the term with
index $j$ prescribe a low numerator with quotient
by $Q(A)$ of grade $b-j\xi_0$. Multiply it by constants
solving the Vandermonde equations in $-[z_i]$ to
isolate degree $j$ among the first $r$ terms in the
geometric expansions. These constants are integral
since the determinant is a unit. The tail has grade
greater than $b$ and products of two increments
have grade $\ge 2(b-(r-1)\xi_0)>b$. All additions
are allowed. Thus products give every leading
increment at $b$.

Applied at a highest nontrivial positive grade, this
proves that $r_0$ and $r_1/r_{-1}$ are trivial on
principal units. In this argument use the fixed
presentation at the original testing field, then
its norm transport on finer grids. Under tame
refinement a highest positive grade persists in
ground units, by the trace on the graded units,
and the new increments detect every residue by the
same calculation. We may also take the auxiliary
degrees prime to $p$. Totality gives the residue
units from the base. Finally $Q_*(A)$ has valuation
$\rho_0$ generating the $n$-grid modulo base grades
by the primitive denominator. Thus \eqref{opp:scalar}
determines these two characters also at a prime,
proving $r_0=1$ and $r_1=r_{-1}$.

To bound this last common character let an addition
to $Q_*$ have gain $b'>\xi_0$ over $\rho_0$.
The change of $Q_*'/Q_*$ at $A$ has valuation at
least $b'+c_j^{\rm der}$. Indeed the addition uses
the low slots with derivative gain at least
$c_{j-1}^{\rm der}$, and the original logarithmic
derivative has grade $w_*+P$. At the line the addition
is constant and the original gain is one. Thus the
right side of \eqref{opp:scalar} is unchanged when
\[
             b'+c_j^{\rm der}-f-J-2\epsilon>0 ,
\]
in particular when $b'>\xi+2\epsilon$ by
\eqref{cal:adj}. If the highest nontrivial grade
$b$ exceeded this latter bound take
$2r\xi_0<b-\xi-2\epsilon$. Every numerator in the
Vandermonde calculation has gain at least
$b-(r-1)\xi_0$. We get a contradiction on that grade.
This proves \eqref{opp:signs}.
\end{proof}

\subsection{Excluding a boundary contact}

\begin{theorem}[Exclusion of boundary contact]\label{opp:contact}
On the scalar sequence with the height hypotheses of
\S\ref{cal:sec}, the centers and the probes of
Proposition~\ref{opp:main} can be chosen through
every reference degree. They have internal relative
contacts strictly greater than $u_j$ at the indicated
reference. Their signed inductions have the same
scalar as $T_j$ at $s_j$ and above.
\end{theorem}
\begin{proof}
Induct on the indices. At the first degree use the
line case of Proposition~\ref{opp:main}. At the next
one, the preceding center has the same scalar as
the earlier reference at the incoming disagreement,
so the new entry has its primitive comparison against
this center with the prescribed parameter. Use it
for the preceding frame. This gives the hypothesis
of Proposition~\ref{cal:fixed} and its stop $a$.
A perturbation of order $J-\xi$ as in \eqref{cal:probes}
has the relative action at that separation by
\eqref{cal:edit}, taking $\xi$ small within the
available interval. By \eqref{pair:in} its split mean
Swan against the actual reference is
\begin{equation}\label{opp:mean}
          (J-\xi-W_n)/n=s'-\xi/n<s'.
\end{equation}
Indeed the last multiplier is one and the new initial
is distinct at order $J-\xi$. Proposition~\ref{opp:main}
identifies the perturbed presentation. Thus \eqref{opp:mean}
is the arithmetic mean Swan as well, by the equal
comparison in degree $n$, a strictly smaller degree
than the final sources.

Since $s'\ge s_j$, the actual reference acts by scalars
on $G_F^{s'}$ and above. A mean Swan below $s'$ gives
a nonzero invariant there in the tensor with the dual
of the new induction. The matching scalar subspace in
the latter is stable by normality, since the scalar
character is invariant. Hence the new induction has
that same scalar on the group.

If the least relative contact were $a$, it would
still be attained by two roots of the perturbed
monic. Use the compositum of their fields, of different
$\Omega'$, extending constants first and on demand
making a tame preparation with wild Galois group.
The permutation break on the compositum is at most
$\ell_M$ by the two projections, so $\Omega'\le\ell_M$.
The grade $I'=s'-\Omega'$ exceeds $.319J$ by
\eqref{cal:margin}. The norm increments to the two
fields reach at least
\[
                  \min(pI',s'-f)>J/2 .
\]
We verify the character quotient at this grade.
For an ordinary disk $1-f\le1/p+J$ and $pJ>2.89$,
so $pI'>1-f$. Thus trace kills the logarithm defect.
On a nonordinary disk with $dH_o>6.25$ we have
$C_o<.195J$, $H_o<1.217J$,
$I'>C_o+(H_o+\eta)/p$. Also
\[
   dI'>.319(dH_o-1.112)>1+(p-1)H_o\ge p(1-Z_o)
\]
since $d\ge p^2$. Apply Proposition~\ref{dc:ref}.
On the corrected disk $\rho<H_o/4.4<.305J$, so
both \eqref{corr:tests} and \eqref{corr:extra} hold.
These arguments apply to the actual norm arguments
by the individual grade bound, and give the literal
trace quotient on the compositum with coefficient the
difference of the two roots.

This difference has valuation $-s'$. In particular
$I'$ occurs on the grid of the compositum, and the
quotient is nontrivial there by trace duality.
The subgroup change at $s'$ is in its final linear
part. The two conjugate characters therefore differ
on $G_F^{s'}$, contradicting the scalar just obtained.
This rules out attainment at $a$, hence $a=u_j$
by Proposition~\ref{cal:fixed}. Take the perturbed
induction as center. Further probes about it can use
smaller positive tolerances, avoiding the derivative
tie, since the earlier initials and the strict disk
property persist. For these probes \eqref{opp:mean}
with the center in place of the original entry gives
the same scalar agreement. This proves the induction.
\end{proof}

\section{Bounds at the final disagreement}
\label{tb:sec}

We give the remaining choices of grades for the
comparisons at a common scalar attachment. Use the
rank hypotheses and the simultaneous induction in
\S\ref{mid:tests}. We retain the comparison hypotheses
at the beginning of \S\ref{mid:initial}. We make
explicit the estimates on the inducing fields and
the numerical conditions for using their characters.
These estimates will be used also before completing
the reductions on proper spaces.

Let the final reference have degree $D\ge p$ and
the sources degree $m=p^k>D$, $k\ge3$. If the final reference is
the first nonlinear member, the initial equality
is terminal. Then $d=D$, $H=J$, $Z=1-J$ and
$M=\epsilon_s=0$ in the notation below. Suppose that either
degree $p$ is absent or \eqref{mid:init} holds.
Remove the case of a first short order by Theorem~\ref{mid:trial}(i).

\begin{definition}[Data at the last equality]
Use $d=p^r,H$ for
the degree and height at the last equality and write
\begin{equation}\label{tb:data}
 \begin{gathered}
  x=dH,\quad s_o=Z+H-C,\quad C=Z/d,\quad
  J=H-M,\quad s=s_o-\epsilon_s,\quad
  0\le\epsilon_s\le M/(pd),\\
  u=1-s\le(1-J)/p,\qquad g=s-J,\qquad
     w=\omega_N=g+\zeta,\quad b=\ell_N-w .
 \end{gathered}
\end{equation}
Here $s_o,s$ are respectively the disagreement
following the equality and that of the attachments.
The notation for $N$ includes the choice by the
minimizing derivative. Use a star for an old probe.
\end{definition}

All strict inequalities involving a minimizing limit
or an intermediate step allow sufficiently small
tolerances. As before the slope after removal of the
line is one in the estimates.

Use the full earlier height condition
\eqref{sw:cut} except at degree $p$ in
\eqref{mid:range}, where the amendments in
\S\ref{mid:initial} apply.

\begin{lemma}[Margins after a nonlinear equality]
For $r\ge2$ we have
\begin{equation}\label{tb:list}
 \begin{gathered}
 M\le1.112C,\quad \zeta_*\le1.001C,\qquad
        M+b_*\le1.2234 C,\quad b_*<1.213 C,\\
     dJ>3.338,\quad C<.305J,\quad H<1.34J .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The integral and the two estimates on $b$
in \S\ref{mid:secondlast} apply in every such degree.
In the separate estimate use
$b_*\le C+(M+\zeta_*)/(p-1)$.
For $r\ge3$ we even have $dJ>7.688$ and $C<.131J$.
\end{proof}

We use the direction notation of
\S\ref{mid:firstlast}. Thus $V=J-u_0$ is $v$ in
the independent case and the common $R_i$ in the
matched case. In either case $R_i\le V$. The
common class is treated separately. Distinct
leading symbols give $v=J$ and $u_0=0$ in the
independent case. No final change of monic is
needed there.

\subsection{Tests on the preceding disk}
\label{tb:old}

We first use $u_0\le J/2$. The estimates in this
subsection cover
\begin{equation}\label{tb:wide}
  r=1,\quad x>4.4,\qquad\text{or}\qquad
  r\ge2,\quad x>A_r=2.6r+17 .
\end{equation}

\begin{definition}[Bounds at a step]
The step estimates are those at \eqref{mid:prod},
with the following details. For $u_0\le b$ and
a low initial step bound $D_L$ at a low vertex
by $b$, and its subsequent increases by
\eqref{mid:prod}, using $p^n\zeta<1$. Here $n$
is the number of remaining steps at the first high
vertex. Use $a_L\le D_L/p$ before a step. On an
initially high independent branch with $u_0\le b$
use the increase over $b$ of at most
$(p+1.112(k-1))/m$, with $a_L+\zeta\le1.112/m$.
If $u_0>b$, charge $u_0$ initially, adding at most
$p/m$ in the independent case, and then
$(k-1+.124)/m$. The last bound follows by summing
the products in \eqref{mid:prod} from the initial
high direction, since
\[
  \sum_{i=1}^{k-1}
  \left(\prod_{j=i}^{k-1}(1-p^{-j})^{-1}-1\right)
          \le1.112\sum_{j\ge1}jp^{-j}<.123 .
\]
In that case $\zeta=w/m<1/m$ and
$a_L+\zeta\le1.112/m$. Use the same different on
the close old probes when the first direction is high.
\end{definition}

\begin{definition}[Component bounds]
Let $g+\Theta$ bound the permutation breaks, including
those of the probes, and $s-\alpha$ bound the
separated and nonidentity levels $a$ from below.
Use the same allowance for an incoming projective
test. Thus $\Theta$ can be taken to be the maximum
of the $b_*+\zeta_*$ and the $\zeta+D_L$.
For $\alpha$ allow the $a_L$ at the relevant steps,
including the loss $u_0/m$ at an initial independent
separation. Write $U=J-\Theta-\alpha$. We use
$a-f\ge J-D_L$ on a matched branch, with $f$ the
terminal different and $L$ the last parent there.
This uses $f-g=D_L-a_L$ and $s-a\le a_L$.
Throughout the old comparisons use the full
total products of each terminal field $A$ with
each $N_*$, of different $f+\zeta_*$ where
$f=\omega_A$. In particular $f\ge g$ by
comparison with $w_*$. On separation use $v\ge J-\max D_L$ for a
previously matched pair, and $v=V$ otherwise.
\end{definition}

\begin{lemma}[The preceding disk]\label{tb:low}
Under the preceding bounds take $I$ just above
\[
       (J+1/p)/p\quad(H>3/p),\qquad
       (1+x/p)/d\quad(H\le3/p).
\]
Then
\begin{equation}\label{tb:orders}
  4I<J,\quad U>2I,\quad
      J-\max D_L>3I\quad\text{on a matched branch}.
\end{equation}
In particular $v>2I$ on separation. In the ordinary
case $pI>\max(1-g,J+\zeta_*)$. In the other case
$r\ge2$, and
\begin{equation}\label{tb:powers}
 \begin{gathered}
   I>C+H/p,\quad dI>1+pH,\qquad
         pI>\max(H+2C,J+2\zeta_*),\\
   pU>H+\Theta+.112C+2\zeta+2pC .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Suppose first $r=1$. Put $y=1-4.4/p$, $c_0=y/p$,
$A=1+1.24/p$, $Z_1=1+1.12/p^2$, $B=1+2.35/p$.
Here $Z=1-H<y$. Only the integral and derivative
bounds in the proof of \eqref{mid:first} are needed.
They do not require \eqref{mid:range}. Indeed,
including the last derivative in Corollary~\ref{ct:loss}
gives $M+X_{N_*}(Z)\le(1+1/(p-2))C$ at the respective
stop, and the minimizing bound gives
$\zeta_*\le C+M/p^2$. Since $X_{N_*}'\le1/p$
up to $\ell_{N_*}\ge Z$, we have
$b_*\le C+(M+\zeta_*)/(p-1)$.
This includes the initial terminal stop $D=p$,
where $M=0$, $w_*=\beta Z+\zeta_*$ and the
equal prime contacts give
$\ell_{N_*}=w_*/\beta$, $b_*=w_* /(p-1)$.
Thus
\[
 M\le AC,\qquad \zeta_*\le Z_1 c_0,\qquad
 b_*\le Bc_0,\qquad pJ>4.4-Ay>3.4+3.16/p .
\]
Indeed $1+1/(p-2)< A$ and
$(A+Z_1)p/(p-1)<2.35$. Thus $Z_1y<1$
gives the assertion about $pI$ and $4I<J$.

For $u_0\le b$ the total increase after low steps
is at most $L c_0$, $L=(Z_1+B/p^2)/\beta$.
At $n=1$ use \eqref{mid:prod} directly. For
$n\ge2$ use
\[
   (n+.123)(p^{-n}+Bc_0/p^{n+1})<.327c_0
\]
by $y\ge.6$. The initially high independent
increase and the initial loss $u_0/m$ together
are $<.19c_0$, using $k\ge3$. Hence in all cases
\[
 \Theta+\alpha\le [Z_1+(1+1/p)(B+L)]c_0
                           <(3+6.30/p)c_0 .
\]
Here $p(L-1)<1.34$, by substitution at eleven
and monotonicity. The same bound holds for $\max D_L$.
It suffices that $J-(3+6.30/p)c_0>3I$.
After multiplication by $p$ the limiting difference
is greater than
\[
     (3.4+3.16/p)(1-3/p)-3/p-(3+6.30/p)y
            =.4-3.14/p+18.24/p^2>0 .
\]
If $u_0>b$ the old probe bound still suffices,
allowing $1.112/m$ for the step test. For the
other fields it suffices that
\[
 J/2-(1+1.112k)/m>3I,\qquad
            J/2-(1+p+1.112k)/m>2I .
\]
These follow by $pJ>3.4$, checking at $k=3$ and
$p=11$ after multiplication by $p$.

Suppose now $r\ge2$. Write $y=dJ>x-1.112$.
For $u_0\le b$ we can take
\[
 d(\Theta+\alpha),\quad d\max D_L
                                \ \le\ 1.02r+2.8 .
\]
Indeed at $n\ge1$ the increase multiplied by $d$
is at most
\[
  (n+.123)\big\{\min(1.001,p^{r-n})+1.213/p^{n+1}\big\}
                          <1.012(r+.123).
\]
Use $n\le r$ directly and for $n>r$ check first
$n=r+1$. The initial bound on $db$ is $1.213$,
$d\zeta\le1.001$, and $d a_L<.114$ by
\eqref{mid:prod}, using $P_1\le1.1$ at $n=1$.
The initially high independent case uses instead
$d(p+1.112k)/m\le1+1.112(r+1)/p$ in addition
to $db$. For $u_0>b$ we have
\[
 d(\Theta+\alpha)\le y/2+1+(r+1.236)/p,\qquad
    d\max D_L\le y/2+(r+.124)/p
                     \quad\text{in the matched case}.
\]
For the first bound use $a_L+\zeta\le1.112/m$,
and include the old probes by \eqref{tb:list}.

It follows that $U>.42J$ and, on a matched branch,
$J-\max D_L>.42J$. Indeed at $r=2$ use $y>21.088$,
and compare the slopes in $r$ using
$y>2.6r+15.888$. If $H>3/p$ then $pJ>2.89$,
$I<.123J$ and $p\zeta_*<1$, which suffice.
Otherwise
\[
 \begin{aligned}
 dU &\ge\min\{y-1.02r-2.8,\ y/2-1-(r+1.236)/p\}
                                         >3+2x/p,\\
 d(J-\max D_L)&\ge\min\{y-1.02r-2.8,\ y/2-(r+.124)/p\}
                                         >3+3x/p
 \end{aligned}
\]
in the indicated cases. These and $y>4+4x/p$
follow by putting $y=x-1.112$, $x=2.6r+17$,
$p=11$ and checking the constants at $r=2$ and
the linear coefficients. Since $d\Theta\le y-dU$
and $d\zeta\le1.001$, the first inequality gives
the last test of \eqref{tb:powers}. The remaining
ones are immediate.
\end{proof}

\begin{lemma}[Application to the preceding disk]
In the ranges \eqref{tb:wide}, the grades of
Lemma~\ref{tb:low} suffice for the character corrections
and component tests. On a matched branch the two
stationary inequalities hold separately.
\end{lemma}
\begin{proof}
The ordinary corrections require only
$pI>\max(1-g,J+\zeta)$, since the first correction
on the terminal field has order at most
$s-f+\zeta\le J+\zeta$. For $i$ just below $v/2$
in the divided calculation, $v>2I$, one has
$pi>u+v$ and $p(i+J-v)>1$ by $pJ>2.89$.
On an earlier field of height $B$ the grade of a
term of degree at least $p$ before trace and the
coefficient is at least $pi+B-v>u+B$, sufficient
also on an ordinary face.

For $H\le3/p$ there is no correction by a
differential on this last disk. We use
\eqref{dc:weak} at $I$ since $p(1-Z)\le1+pH$,
and the earlier determinant tests at the effective
grades above the earlier halves. For the character
before choosing the coefficient, the argument at
the end of \S\ref{mid:initial} works with $X_A(Z)\le C$
for a terminal field $A$. Namely take
\[
 \Delta=f-Z+C\le\Theta+M,\qquad
 h_j=Z-p^{j-1}C,\qquad
 \nu_j=(u-\zeta-p^{j-1}C-\Delta)_+ .
\]
If necessary decrease $\nu_j$ to the estimate
in \eqref{dc:diskdata} on the old field. Then at
the initial trace test and the intermediate powers
in \eqref{dc:joint} use
\[
  p^j U> H+\Theta+.112C+2\zeta+2p^j C\quad(j\ge1)
\]
by \eqref{tb:powers} and $U>2C$. At the last
power use $dU>2+2pH$. The absolute tests hold
since $Z\ge1-4/p$ and $E\ge\beta Z$, by
\eqref{corr:absolute}. On a composite with the
old field use the smaller bound in the two
approximations as above. The grade of the rough
coefficient may be $-1-\xi$ with sufficiently
small $\xi$, since $\zeta\le u+\xi$ by the
linear variable in the derivative minimum.

In both calculations put $l=s-f-\zeta\ge U$.
The first correction just below $l$ uses
$J-\zeta>J/2$ and $pU>J$. For the second, use
\[
          X_A(\ell_N)\le\max(\ell_A,\ell_N)-f
                                    \le l+\zeta-U .
\]
For the old probe of different $w_*$ use
$f\ge w_*-o(1)$ after the coefficient is recovered.
The derivative bound at the stationary half is
$(J+f-w_*)/2$ and the power bound exceeds $J$.
At separated and nonidentity components of
different $\Omega$ we have
$a-\Omega>2I$, and also $a-f>3I$ in a matched
outcome by \eqref{tb:orders}. For $v\le2I$ in
a common field use $v<J/2$ and the smaller
translation grade of \S\ref{mid:firstlast} with
these two bounds separately. This describes the
requirements on the comparison on the preceding
disk in \eqref{tb:wide}.
\end{proof}

\subsection{The second degree with a line or a larger first height}
\label{tb:second}

Suppose $d=p^2$, degree $p$ absent or $X>4.4$,
and $4.45<x\le22.2$. Use \eqref{mid:eq2} with
$x_*=x$, taking $A_0=0$ in the line case. Thus
\begin{equation}\label{tb:seconddata}
 0\le A_0\le A_{\max}=(p-4.4)/(p+1),\quad
 R=A_0+x/p,\qquad Z=1-R/p>.75 .
\end{equation}
The single profile is available since $pB_0-x/p>1$
if the predecessor has degree $p$. The initial
gap in the line case has $p(1-H)>1$ as well.
These inequalities give the ordinary side of the
switch. The absolute tests for the fixed prescription
use $E\ge\beta Z$, $2(Z-C)>1$, $E+Z-pC>1$.
We omit the case $p=11$, $Z>.95$ and $x<4.55$
by Corollary~\ref{mid:second}.

\begin{lemma}[The low range in the second degree]\label{tb:secondlow}
If $u_0\le b$, the permutation and different
bounds of \S\ref{mid:secondlast}, including
\eqref{mid:secondcost} and the estimate on an
initially high independent branch, apply.
The tests \eqref{mid:table1}--\eqref{mid:table6}
hold with the choices of $q_*,i$ there, subject
to the following lower bound for $D>d$. Replace
$i$ by $\max(i,.031)$, both with and without the
differential. Thus $q_*=.06<2i$ on the entire range
where this displacement is used.
\end{lemma}
\begin{proof}
The cost estimates there use only $Z>.75$,
\eqref{tb:list}, the step bounds and the
orbit estimate on partial fields of
\eqref{mid:partial}. In particular they are
unchanged when the predecessor is a line.
The initially high permutation bound at $D=d$
fits the old maximum since
\[
 (1+b_p-c_p)Z>1+3.224/p .
\]
Here $b_p=2c_p+1/(p-1)^2$, $c_p=1/\beta$.
When using the terminal different separately on
that branch take
$d(f-g)\le c_p Z+1+2.224/p$.

We check the numerical tests for all $p\ge11$.
The upper bound on $R$ is at most 1 at $x=4.45$,
less than $1.078$ at $5.8$ and less than $1.119$
at $6.25$. Indeed it is
$1+(x-5.4)/p+5.4/(p(p+1))$.
At fixed $A_0$ its slope is $1/p$, while $Z$
decreases. Also $Z(1+2/p)>1$ for $x\le6.25$,
by $Z\ge1-1/p-6.25/p^2$.

For \eqref{mid:table1} we have $i=.135x$,
$q_*=.06$. Use
\[
   (.135p-1)4.45>2,\quad
       .135\cdot4.45+.06p>1.078,\qquad
                      x/2>R+Z .
\]
The last inequality follows at $4.45$ and then
by the slopes. For the bound with $1.112+b_p$
use $.73\cdot4.45>(1.112+b_p)Z$. At eleven
and thirteen use $Z\le1-4.45/p^2$. Thereafter
$1.112+b_p<3.242$. The other bounds follow at
$4.45$ using $Z\le1$, $R\le1$, $b_p\le2.21$,
$c_p\le1.1$, and improve by slopes. For instance
\[
 \begin{aligned}
 .73\cdot4.45-2.21&>1,\qquad
        4.45-1.1-1-2.224/11-1.1/11^3>2,\\
 4.45-3.21-.06&>1+1/11 .
 \end{aligned}
\]
For \eqref{mid:table2} use $i_0\le1.078$ at $5.8$
and slopes at most $1/p$ for both candidates.

For \eqref{mid:table3} first use
$i=T=(x+2Z+.004)/p$. The only bound requiring
$Z$ below 1 is $2T+3.449Z<x$ at eleven. Use
$Z\le.95$ or $x\ge4.55$ and $Z<.963$, so
\[
   2(4.45+1.904)/11+3.449\cdot.95<4.44,\qquad
   2(4.55+1.930)/11+3.449\cdot.963<4.51 .
\]
At thirteen $2(4.45+2.004)/13+3.449<4.45$.
Also $3(4.45+2.004)/11+2.336<4.45$ and
$4(4.45+2.004)/11+1.112<4.45$. For the alternative
$i=R+.001$ use $i<1.120$ at $x=6.25$. These
tests improve with $x$ in each case. The additional
candidate $i=.031$ is needed because $T$ can tend to
zero as $p$ increases. Its three upper bounds here
follow immediately from $x>4.45$, $Z<1$. In the
last test of \eqref{mid:table5} it gives
$x-2.336Z-2i>2.05>R$ on the corrected interval.
The other tests either improve on increasing $i$
or are independent of it.

In \eqref{mid:table4} substitute $4.45$,
$Z\le1$, $R\le1$ except in the first test.
There the margin is
\[
   x-3.397-R+(3.337R-Z)/p ,
\]
which at $x=4.45$ is minimized with $Z=1-R/p$
at $R=1$ and exceeds $.053$. Likewise the last
margin in \eqref{mid:table5} at $4.45$ is bounded
below by
\[
        1.114-10.572/p+4/p^2>0 .
\]
Both increase with $x$. For the other tests in
\eqref{mid:table5} use $Z(1+2/p)>1$,
$.06p>A_{\max}$ and $pT>x$. For \eqref{mid:table6}
use $j\ge x-1.112$, first at $4.45$, and for
$j/2>R+Z$ at $6.25$. This proves the lemma.
\end{proof}

\begin{lemma}[The two differential thresholds]
In Lemma~\ref{tb:secondlow} use the differential for
$x\le5.8$ if $D=d$, and for $x\le6.25$ if $D>d$.
These choices give the component and translation tests,
including when the final reference is the first one.
\end{lemma}
\begin{proof}
At $D=d$ take the differential at $x\le5.8$,
at $D>d$ take it at $x\le6.25$. In the other
cases $J/2>\rho+C$ where this differential might
have been retained earlier. For a single power
in Proposition~\ref{dc:ref} the first test of
\eqref{dc:weak} can be replaced by $pI>H+2C+\eta$.
Indeed the sums with $j<r$ in that proof are empty
for a single power, and the last test reads
$pI>1-Z$. Thus $i>R$ suffices for that test in
the uncorrected range. In the corrected range
use \eqref{corr:tests}. Here and below a grade
specified by an equality may be moved by an
arbitrarily small amount inside the strict margins.

Write $\tau=.06/d$ on the corrected part and also
when using \eqref{mid:table4}. Thus $\tau<2I$ by
Lemma~\ref{tb:secondlow} for $D>d$ and by
$i=.135x$ for $D=d$ in the corrected range. On the uncorrected
part at $D=d$ use $\tau>0$ sufficiently small.
On an inducing field of different $f$ put
$l=s-f-\zeta$, $U_1=l-\tau$. At $D=d$ use
$l\ge H-(1+b_p)C$ and at $D>d$ use
$l\ge H-3.337C$. We obtain
\begin{equation}\label{tb:rough}
 \begin{gathered}
 U_1>\max(2I,\rho+C/p),\qquad
       pU_1>\max(H,1-g),\\
  J-\zeta-\tau>\max(J/2,\rho+C),\qquad
                   pJ/2>1-g .
 \end{gathered}
\end{equation}
For the first bound use $.112 Z>.06$ where
$\tau$ is specified. For the last use $g\ge Z-C$
and $dJ/2>R+Z/p$. At $D=d$ the third follows
also from $x/2>R+Z$ and $x/2>Z+.06$.
Thus on the norm from grade $U_1$ the actual
old line is literal. The first correction of
order at most $l+2\zeta$ is allowed by
$pI>J+\zeta$. For the second correction the
relative last segment applies by the permutation
bound as in \S\ref{tb:old}. Its coefficient
has grade at least $-s+\tau$. The old prime
monomial changes by gain at least $C+\tau$
by the coefficientwise estimate on the disk.
In the proof of Proposition~\ref{corr:quot}
the term $C_d(y)V^p$ consequently has grade
at least $-\rho+p\tau$, so $I+p\tau>\rho$ and
$I+C>\rho$ suffice on this one field.

On a separated or nonidentity component we have
$a-\Omega>2I$, and in the corrected case
$a-f>2\rho$ on either side. For the latter,
the initially high independent estimate at $D=d$
uses the term $1.1/p^3$ of \eqref{mid:table1}
for the level loss. At a stationary half use
\eqref{corr:diff} and
$(a-\Omega)/2+\Omega-f\ge(a-f)/2$. In a
common field the identity component of order
$2I<v\le2\rho$ uses the same-field estimate of
the preceding paragraph. In fact if the two
coefficients differed at a grade below $-s+\tau$,
the quotient above $\max(I,\rho)$ would detect an
order greater than $s-f-\tau>2\rho$, a contradiction.
For $v\le2I$ the smaller translation uses
$a-f-2I>\max(I,\rho)$ when corrected and
$a-f>3I$ otherwise, by the matched bounds in
the tables. The estimates on a probe use $a=s$.
This gives the tests also when the last reference
is the initial one.
\end{proof}

\begin{lemma}[The high range in the second degree]\label{tb:secondhigh}
Suppose $u_0>b$ in \eqref{tb:seconddata}. We have
the arithmetic comparisons in the following ranges.
Use $a_1=16.5$ for $p=11$ and $18.3$ otherwise.
\begin{equation}\label{tb:trial}
 \begin{array}{c|c|c}
    & x&\text{order condition}\\ \hline
 D=d& x\le9.5& dV\le5.24\\
 D=d& 9.5<x\le a_1& mV\le1.6(p+k)\\
 D>d& x\le10& dV\le4.41
 \end{array}
\end{equation}
In the complement with $u_0\le J/2$ take $dI$
just above $\max(R,(x+2Z)/p)$. Then
\eqref{mid:fixed} holds, as do the uncorrected
stationary and probe tests on the old disk.
\end{lemma}
\begin{proof}
The actual first breaks $K_i$ are
$s+w/m-R_i>\ell_N\ge Z$. As in \eqref{mid:two}
the quantities $d(S-K_i)$ exceed $Z$ and are
less than $1+dV$ if $D=d$, than $1.001+dV$
otherwise, where $S=Z+H$. In the middle row
$1+1.6(p+k)d/m<3.037$. Thus all three rows
use Corollary~\ref{mid:second} at the preceding
reference, without changing the inducing spaces.

For the complement under consideration use
$dI\le I_0+o(1)$ with $I_0=A_{\max}+x/p$.
For $D=d$ one has $x>5.24$, and if $x\le9.5$
then $I_0<1.414$, $dV>5.24$. Also $4I_0<x$
by checking at $5.24$ and using the slopes.
For $x\ge9.5$ the other tests at $9.5$ read
\[
              2I_0+1.40<4.75,\qquad
              3I_0+.22<4.75 .
\]
Continue using $dV\ge x/2$. If $D>d$ then
$dJ\ge\max(4.41,x-1.112)$. Check $4I_0<dJ$
at $5.522$ where $I_0<1.053$. At $x=10$,
\[
     2I_0+.15<4.41,\qquad 3I_0+.027<4.41
\]
by $I_0\le.55+10/11$. For $x\le10$ we have
$dV>4.41$, and thereafter $dV\ge(x-1.112)/2$.
In each substitution for $I_0$ use its expression
as $1+(x-5.4)/p+5.4/(p(p+1))$. This proves
\eqref{mid:fixed} with the stated constants.

For independent branches, including incoming
projective tests, use $(1+p+1.112k)/m$ over
$g+u_0$ as in \S\ref{tb:old}. Multiplied by $d$
this is less than $1.40$ for $k\ge3$ and $.15$
for $k\ge4$. On a matched branch use
$(k-1+.124)/m$ for the increase of $D_L$, giving
$.22$ and $.027$ respectively. For old probes
use $d(s-\ell_*)\ge x-1.224 Z-d\zeta$
with $d\zeta<1/p$, improving to $1/p^2$ for
$D>d$. This exceeds $2I_0$ at $x=4.45$ and
thereafter by slopes. If $x\le6.25$ we have
$d(\rho+C)<2.12<dJ/2$, so the old differential
is invisible on these halves. We have
$pI>\max(1-Z,H+2C)$, $2pI>1-g$ since
$1-Z>C$, and $pJ/2>1-g$. These are the first
literal and subsequent fixed tests, since the
first correction is just below $l>2I$ and
$pI>J+\zeta$. As before take the smaller
translation on using $a-f>3I$ in a common field.
\end{proof}

\subsection{The new field for a large drop}
\label{tb:new}

We now treat $u_0\ge J/2$. The estimates here also
apply in \eqref{mid:range}. Write
\begin{equation}\label{tb:change}
 \begin{gathered}
  \delta=u_0,\quad e=w/m,\quad w=g+e,\quad q=mV,\\
  Z'=w+\delta,\quad c=Z'/m=e+\delta/m,\quad
                       a=s-\delta/m .
 \end{gathered}
\end{equation}
In the independent case the sole disagreement
is $a$. In the matched case it is the upper
bound on the separated and nonidentity levels.

\begin{lemma}[The preceding contact]
In the range $u_0\ge J/2$ one has $e<u$, $Z'<1$ and
$b<\beta J/2$, also on the old probes of the same different.
\end{lemma}
\begin{proof}
The two first directions have breaks at least
$Z'$, so $E\ge\beta Z'$. We have $e<u$ and $Z'<1$. Indeed adding
the successive drops, $1-J\le Du$, so
$e=(1-u-J)/(m-1)<u$. Take old probes of the same different $w$.
The old contact condition $b<\beta J/2$ holds
also on these probes. In fact for $r\ge2$
we have
\begin{equation}\label{tb:contact}
          b\le C+(1.112 C+e)/(p-1)
                       <\min(.343J,1.13/d)
\end{equation}
by \eqref{tb:list} and $e<1/(pd)$.
For $r=1$, $x>4.4$ we have $b<.358J$ by
Lemma~\ref{tb:low} and its proof, or directly
by $b\le (1+2.35/p)(1-4.4/p)/p$.
In \eqref{mid:range} with $r=1$ use
\eqref{mid:first} and its improvement for a
high initial direction.
\end{proof}

\begin{definition}[Three ranges on the new disk]
Here are three choices of grades. The first two
cover the indicated orders without any extra
restriction on the old height. The third is
used below in supplement to the first.
In the third put $T=m\min(R_1,R_2)$.
\begin{equation}\label{tb:cases}
 \begin{array}{c|l}
  1&\text{independent},\quad q>1.6(p+k)\\
  2&\text{matched},\quad q>1.60 k+7\\
  3&\text{independent},\quad T>1.60 k+7,\quad
                  q\le1.6(p+k),\quad V<.124J
 \end{array}
\end{equation}
On both branches take the upper bound $Z'+\Delta$
on the permutation breaks of the terminal fields
as follows, and use the grade $U$ for the first
coefficient calculation.
\begin{equation}\label{tb:step}
 \begin{array}{c|cc}
 &\Delta & U\\ \hline
 1&(p+k-1)c &V-(p+k)c\\
 2&(k-1+.124)c&V-(k+.30)c\\
 3&(q-T+k-.85)/m &(T-k-.20)/m
 \end{array}
\end{equation}
\end{definition}

\begin{lemma}[Permutation bounds]
The indicated successive step bounds give the permutation
allowances $\Delta$ of \eqref{tb:step}.
\end{lemma}
\begin{proof}
For the independent reduction in case 1 use
the successive bounds $Z'/(1-p/m)$ at the
first step, then $Z'/(1-1/r_i)$ for the
steps of rank $r_i=m/p^i$, $1\le i<k$,
up to arbitrarily small tolerances. The successive
subgroup changes give an excess over $Z'$ of at most
\[
 c\left(\frac{\beta p}{1-p/m}+
     \sum_{i=1}^{k-2}\frac{\beta}{1-1/r_i}
                          +\frac1{1-1/p}\right)+o(1).
\]
Indeed invert each linear segment above its break,
with slope $1/p$. The coefficient of the first
break is $\beta$, then $\beta/p^i$ and finally
$1/p^{k-1}$. The displayed sum in parentheses is
at most $p^2/(p+1)+k-2+1.1<p+k-1$.
In case 3 keep the actual first
directions, with excess at most $(q-T)/m$.
The bound in that row permits the full first
excess, $k-2$ subsequent terms of size $c$ and
a last term $1.1c$, with room since $mc<1$.
These bounds and the retention of the scalar at
$a$ are requirements on the independent changes.
In case 2 start with the actual common direction.
The products with sum bounded in \S\ref{tb:old}
give the displayed $\Delta$ when the costs at
remaining rank $p^i$ are bounded by the respective
products times $c$. In this case allow
$s-a_{ij}\le1.112c-e$ at separated or nonidentity
levels $a_{ij}$, and use $v\ge V-\Delta$ at
separation. As usual apply the incoming projective
test before charging the cost.
\end{proof}

Suppose the final fields $A$ are transitive on
their embeddings through $Z'$ and satisfy
\eqref{tb:step}. Use the old composites of full
total product with different $f+e$, $f=\omega_A$,
relative last break over $A$ below $c$, and prime
contacts over $N$ at least $\delta/m$. These
are the field conditions for the norm comparisons.

\begin{lemma}[Component separation]
Since all prime contacts of $A$ are at least $c$,
we have
\begin{equation}\label{tb:jump}
 \begin{gathered}
  0\le\Lambda=f-Z'+c\le\Delta,\qquad
  l=s-f-e=V-\Lambda+c-2e\ge U+2\delta/m,\\
    a_{ij}-\Omega_{ij}\ge U
       \qquad\text{on separated and nonidentity components}.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Subtract a maximum prime contact from the
permutation bound for the first line. For the
second use $\Omega_{ij}\le Z'+\Delta$ and
$a-Z'=V-c$. In case 2 this leaves at least
$V-(k+.236)c>U$. In case 3 use $mc<1<1.05$.
The estimate in case 1 allows an arbitrarily
small decrease of $U$ if required.
\end{proof}

\begin{proposition}[Comparison on the new disk]\label{tb:high}
In \eqref{tb:cases} put $I_H=U/2-\varepsilon$
with sufficiently small positive $\varepsilon$.
Use $I=I_H$ in cases 1 and 3 and $I=.249U$
in case 2. Under the stated field bounds the old probes satisfy
\eqref{tb:highgrades} and their norms satisfy \eqref{tb:oldnorm}
together with \eqref{tb:der} or \eqref{tb:carry}, as appropriate.
The differential in degree $p^2$, if present, is invisible on
the old norm. The new disk satisfies \eqref{tb:fixed}. Thus
the upper comparison may use $I_H$ even when the pair on
the new field uses the smaller grade $I$.
\end{proposition}

\begin{proof}
We record the precise inequalities to be proved.
\begin{enumerate}
\item For comparison with the old probes,
\begin{equation}\label{tb:highgrades}
 \begin{gathered}
 pI_H>V+2pc,\qquad pU>V+2pc+\Delta,\qquad
                    mI_H>4,\\
 mI_H>\max\{p(1-E),\,p(1-Z')+1,\,p(1-w-\beta\delta)\}
                          \quad\text{if }pI_H\le1 .
 \end{gathered}
\end{equation}
\item Put $\lambda=\beta\delta$, $L=I_H+\lambda$.
Then
\begin{equation}\label{tb:oldnorm}
    L>.548J,\qquad pI_H+2\lambda>1.81J,\qquad
                        b<\lambda .
\end{equation}
For $J>1.5/p$ we have $pL>1$ and
\begin{equation}\label{tb:der}
        pI_H+u-b+\lambda+\min(w+\lambda,E)>1 .
\end{equation}
For $J\le1.5/p$ we have $r\ge2$ and
\begin{equation}\label{tb:carry}
 \begin{gathered}
      d(L-C)>p(1-Z),\quad dL>p(1-E),\\
      p(L-C)>H+C,\qquad
      p^j(L-2C)>H\quad(1\le j<r-1).
 \end{gathered}
\end{equation}
The degree-$p^2$ differential, if present, is
invisible on the old norm.
\item For the new disk,
\begin{equation}\label{tb:fixed}
 \begin{gathered}
        pI>U+e,\quad I>c+V/p,\quad mI>p(1-Z'),\\
      pI>1-Z'+c\qquad(V>3/p).
 \end{gathered}
\end{equation}
In particular the upper comparison can use
$I_H$ even when the pair on the new field uses
the smaller grade $I$.
\end{enumerate}
In case 1,
\[
       I_H>.1875V,\qquad
       mI_H>.30(p+k),\qquad mI_H>2+q/p .
\]
For the last inequality use
$(.30-1.6/p)(p+3)>2$ and increase $q$
from $1.6(p+k)$. In case 2, $U>.375V$ and
\[
      mI\ge.249(q-k-.30)>1+q/p,\qquad
             mI_H>2+q/p,\qquad mI_H>4.25 .
\]
For the strict bounds check first $q=1.60k+7$,
$p=11$, $k=3$, then increase $k$ along the
boundary and compare the coefficients of $q$.
In case 3,
\[
        mI_H>.30 k+3.40\ge4.3,\qquad
        2+q/p\le3.6+1.6k/11<.30 k+3.40 .
\]
In all cases we have $pI_H>2\beta V$.
For the first two use $.1875p>2\beta$.
For the third use
\[
        \frac{p I_H}{V}>
              \frac{p(.30k+3.40)}{1.6(p+k)}>2\beta .
\]
At eleven the right quotient decreases to
$3.30/1.6$ as $k$ tends to infinity. At thirteen
and above it increases in $k$, and its value
at $k=3$ is greater than two. Since $\Delta<V$,
these bounds prove the first line of
\eqref{tb:highgrades}, and the first line of
\eqref{tb:fixed} by $p(1-Z')\le1+pV\le1+q/p$.

If $pI_H\le1$ then
\[
   pV<2.117,\qquad Z'=1-u-V+e>1-3.117/p .
\]
Indeed in the first two cases
$pV\le2+p(p+k)/m+o(1)$ and in the third
$pV\le1.6p(p+k)/m\le1.6(14/121)$.
All three right sides in the last test of
\eqref{tb:highgrades} are bounded by $p(1-Z')+1$,
using $E\ge\beta Z'$ and $w+\beta\delta=Z'-\delta/p$.
This is $<4.117$ and the lower bounds on
$mI_H$ suffice. We have $E>1/2$ and
$w+\lambda>1-4.117/p>1/2$ here.
If $V>3/p$, the first two cases give $pI_H>1$
by $p(p+k)/m\le14/121$, and the third is
impossible. At the smaller grade of case 2
use $p(k+.30)/m\le3.30/p^2$ to get
\[
    pI=.249p(V-(k+.30)c)>V+1/p+1/m\ge1-Z'+c .
\]
This finishes \eqref{tb:fixed}.

For \eqref{tb:oldnorm} use $\delta\ge J/2$ and
$I_H>.1875V$ in cases 1 and 2. In case 3 we
have $\lambda>.796J$. The other assertion follows
from $pI_H>2\beta V$ and $V+\delta=J$.
When $J>1.5/p$ it remains to check $pL>1$ in
cases 1 and 2. Here $Z'\le1-V+1/m$, so by
minimizing at $V=J/2$,
\[
   pL\ge p(1/4+\beta/2)J
            -\frac{p(p+k)}{2m}(1-J/2+1/m)-o(1) .
\]
The right side exceeds $1.002$ before the small
loss at $p=11$, $k=3$, $J=1.5/p$. At $p\ge13$
one may replace the last parenthesis by one.
This proves the bound as $(p+k)/m$ decreases
with $k$. For the derivative use \eqref{tb:oldnorm}.
With $w+\lambda$ the required difference exceeds
$.81J-b$. With $E\ge\beta(w+\delta)$ it suffices
that
\[
                     p((1.81-\beta)J-b)>1.
\]
For $r\ge2$ use $pJ>1.5$ and $b<1.13/d$.
For $r=1$ use $pJ>3.4$ and $b<.358J$ when
$x>4.4$, and the estimate before \eqref{mid:inside}
otherwise.

Suppose $J\le1.5/p$. We must have $r\ge2$
by \eqref{mid:first} and Lemma~\ref{tb:low}.
The second line of \eqref{tb:carry} follows
from $H<1.34J$, $C<.305J$, using $C<.131J$
for the intermediate powers. For the first use
\[
           p(1-Z)\le1+pH,\qquad p(1-E)\le2+pV .
\]
If $D=d$, use $.548x>2+x/p$ since $x>4.45$.
If $D>d$, $r\ge3$, write $y=dJ>7.688$ and
use $.548y>2+(y+1.112)/p^2$. In the remaining
case $d=p^2<D$,
\[
              L>.676J .
\]
Indeed in cases 1 and 2 use
$L\ge(1/4+\beta/2)J-(p+k)/(2m)-o(1)$,
$d(p+k)/m\le(p+4)/p^2$ and $dJ>3.338$.
For case 3 use $\lambda>.796J$. Thus
$dL>2+dJ/(2p)\ge p(1-E)$. For the other test
use \eqref{mid:eq2} or \eqref{tb:seconddata}.
In both cases
\[
    p(1-Z)\le1.119+(x-4.45)/p,\qquad
      .676(x-1.112)>2.119+(x-4.45)/p .
\]
The first bound at $4.45$ uses $X\ge L_p$ for
the three middle intervals. For larger $X$
use $A_0\le A_{\max}$. This proves the two
inequalities. The differential can occur only
for $d=p^2$, $x\le6.25$. Its order is at most
$\rho+C<.477H$ by \eqref{mid:eq2} and
\eqref{tb:seconddata}. In this case $L>.548H$
if $D=d$ and $L>.676J>.50H$ otherwise.
\end{proof}

\begin{lemma}[Norm to the preceding probe]
At grade $I_H$ the norm reaches $L$, kills the old variation
at the half, and satisfies the ordinary derivative test or
\eqref{in:prior} in the respective ranges.
\end{lemma}
\begin{proof}
By \eqref{nc:gain} the norm to the old probe reaches
at least $\min(mI_H,I_H+(1-1/m)\delta)\ge L$
under the transitivity and relative contact
conditions above. Thus the old variation at the
half is trivial here. Use \eqref{tb:der} in
Lemma~\ref{nc:ordinary} in the ordinary range,
since $mI_H>p(1-E)$ when $pI_H\le1$. In the other range we have also
\[
 \begin{gathered}
 pI_H+(w+\lambda)+(u-b+\lambda)>1,\quad
 pL>H+2C,\quad
         p^jL>H+2p^j C\quad(1\le j<r-1).
 \end{gathered}
\]
These follow from \eqref{tb:oldnorm},
\eqref{tb:carry}, and $b<.343J$. In particular
the last two and the first test of
\eqref{tb:carry} give \eqref{in:prior}. In either
range a calculation at $pI_H>1$ can use literal
traces. At $pI_H\le1$ the bounds on $E$ and
$w+\lambda$ in the proof apply. The tests here
use the norm calculation with the old coefficient
on the composite. They allow $I_H$ to be well
below half the new height.
\end{proof}

\begin{lemma}[Precision on the new field]
The intermediate powers may be tested at $U$ for the first
coefficient and at $I_H$ for the fixed coordinate. In the
matched case the opposite translations require no comparison
with the old probes at the lower grade.
\end{lemma}
\begin{proof}
For the first coefficient on the new field,
take $R_j=p^j$, $R_{k-1}=m/p$ and
\[
       h_j=Z'-R_{j-1}c,\qquad
     \nu_j=(u-e-R_{j-1}c-\Delta)_+ .
\]
The largest $i$ prime contacts sum to at most
$ic+\Lambda$ by \eqref{tb:jump}. On comparing
with the old probes the relevant coefficient
differences have gain at least $u-e$. Thus the
initial and intermediate tests of \eqref{dc:joint}
at $U$ use
\[
     R_j U>V+2R_j c+\Delta\quad(1\le j<k-1).
\]
This follows from \eqref{tb:highgrades} since
$U>2c$. For the last use $mU>p(1-Z')+1$
and the last test of \eqref{tb:highgrades}
for a change of the old multiplier. For the
second comparison, with the new coordinate
fixed at height $V$, the intermediate tests
at $I_H$ use $R_j I_H>V+2R_j c$, and the
last uses \eqref{tb:highgrades} again. Indeed in
\eqref{nc:split} use $h_j^*=Z'-R_j\delta/m$
and the new
$\nu_{j+1}=(u+\delta/m-(R_j+1)c-\eta)_+$.
Both right sides are at most $V+2R_j c+\eta$
since $1-Z'=u+V-e$ and $c=e+\delta/m$.
For \eqref{nc:top} use $h_{k-1}=Z'-Z'/p^2$.
The absolute tests when required follow from
$Z'>1-3.117/p$, $E\ge\beta Z'$. When $V\le3/p$
and $pI_H>1$ one can still use the fixed
prescription at $I$ since $Z'\ge1-4/p$ and
\eqref{tb:fixed} gives \eqref{dc:weak}.
The ordinary prescription at $V>3/p$ uses
$pI>1-Z'+c\ge1-f$.

For the two corrections use respectively the
orders $l+2e\le V+c<pU$ and $U+e<pI$.
The first comparison forces the exact old grade
since $U<l$, and the second coefficient change
has grade at least
\[
             -f-U-e=-s+l-U\ge-s+2\delta/m>-a .
\]
The upper half probes use $l/2>I_H$, and
the new order has $mV>6.25$. In case 2 use
only $I$ on a common field or between different
new embeddings. For $v>U/2$ we have $v>2I$.
On the ordinary list $i$ just below $v/2$
has $pi>v+1/p$ in this case when $V>3/p$,
since
\[
          (p/2-1)U/2>1/p
\]
by $p(k+.30)/m\le3.30/p^2$. In case 1 with
$V>3/p$ use $v=V$ directly. Thus the ordinary
earlier determinants have the trace bound
$pi+B-v>1-w_B$ at a height $B$ of different
$w_B\ge1-B-1/p$. The grade at the preceding
change is at least $V/2-o(1)$ by $v\le V$.
When $v\le U/2$ on a common field of case 2,
\[
  s-f-v=l+e-v>l/2,\qquad
  a_{ij}-f-v\ge a_{ij}-\Omega_{ij}-v>
                                  (a_{ij}-\Omega_{ij})/2
\]
on nonidentity components. These are the two
opposite translation bounds. They require no
comparison with the old probes at the smaller
grade $I$.
\end{proof}

\subsection{Orders for the last return}
\label{tb:return}

Assume the comparison at a new disk is available
under the field conditions and grade tests of
\S\ref{tb:new}. In \eqref{tb:seconddata}, if
$D=d$, $x\le a_1$, or if $D>d$, $x\le10$,
cases 1 and 2 of \eqref{tb:cases} suffice for
$u_0>J/2$ together with \eqref{tb:trial}. Indeed
otherwise $mV\le1.6(p+k)$, so $dV\le22.4/11$
for $D=d$, $dV<.20$ for $D>d$.
Thus only the following ranges remain here.
The last column bounds $b/J$.
\begin{equation}\label{tb:returns}
 \begin{array}{l|cc|c}
             &\theta_0&\theta& b/J\\ \hline
 r=1,\ x>4.4&.12&.121&<.358\\
 r\ge2,\ x>A_r&.12&.121&<.066\\
 r=2,\ D=d,\ a_1<x\le22.2,\ p=11&.124&.125&<.067\\
 r=2,\ D=d,\ a_1<x\le22.2,\ p\ge13&.12&.121&<.067\\
 r=2,\ D>d,\ 10<x\le22.2&.12&.121&<.137
 \end{array}
\end{equation}
In the last three rows suppose degree $p$ is absent
or $X>4.4$. The corresponding shorter initial
intervals are already in \S\ref{mid:secondlast}.
For the third and fourth rows use $b\le C/\beta$.
For the last use $dJ>8.888$ and \eqref{tb:list}.

\begin{lemma}[Interior orders]\label{tb:inside}
In \eqref{tb:returns} the comparisons of the
preceding subsections give the entire exterior
$v\ge\theta_0J$. For any remaining pair one can
choose a first direction of break $j$ and an
earlier order $f_0$ such that, with $R_0$
the $R_i$ on that side,
\begin{equation}\label{tb:insidebounds}
 \begin{gathered}
   j=w+J-R_0,\qquad
   \max(\ell_N,(1-E)/\beta)<f_0<j,\quad
              f_0/D<f_0-w<J/2,\\
  2\theta J+(p-1)R_0+f_0-w<J,\qquad
                         m\theta J>mR_0+j .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
In each row
\[
                   \theta_0 mJ>1.6(p+k).
\]
In the first use $mJ>3.4p^{k-1}$ and $k\ge3$.
In the second use
$mJ>p^{k-r}(2.6r+15.888)$, checking at
$k=r+1$, then at $p=11$ after dividing by $p$.
In the third and fourth rows use $mJ>p^{k-2}a_1$
and $k\ge3$. The closest bound there is
$.124\cdot11\cdot16.5>22.4$. In the fifth row
use $mJ>8.888p^{k-2}$ and $k\ge4$. The bound
on $mJ$ acquires a factor $p$ for each increase
of $k$ in these verifications. Since $v\le V$,
this proves the exterior assertion by the first
two cases of \eqref{tb:cases} and the comparisons
already made for $u_0\le J/2$.

For the remaining independent comparisons with
$m\min R_i>1.60k+7$ use case 3 of \eqref{tb:cases}.
This applies because $V=v<\theta_0J$. We may
therefore choose a first direction with
$mR_0\le1.60k+7$. Since $u_0>J/2$, its break
satisfies the formula for $j$ in
\eqref{tb:insidebounds}. Take $f_0$ just above
$\max(\ell_N,(1-E)/\beta)$. We have
$f_0-w>f_0/D$ since $b\ge\ell_N/D$ by the
contact sum. Also
\[
     (1-E)/\beta-w\le J/(p-1)+R_0
\]
by $E\ge\beta j$, $w\ge1-u-J$ and
$u\le(1-J)/p$.

In the first, second and fifth rows respectively
we have
\[
         pR_0/J<.316,\qquad pR_0/J<.65,\qquad
                            pR_0/J<.14
\]
by the same lower bounds on $mJ$. In the second
row check $1.60(r+1)+7<.65(2.6r+15.888)$.
Thus for the left side of the first inequality
on the second line of \eqref{tb:insidebounds},
divided by $J$, we obtain upper bounds, apart
from an arbitrarily small tolerance,
\[
       .242+.316+.358,\qquad .242+.65+.1,\qquad
                          .242+.14+.137 .
\]
For the candidate $J/(p-1)+R_0$ include the last
$R_0$ before using the estimate on $pR_0$.
All three bounds are below one. In the other
two rows $w\ge Z-C>.74$ and $j>w$ give
$(1-E)/\beta<w$. Thus use
\[
       .25+\frac{\beta\cdot11.8+1.1}{16.5}<1
                  \quad(p=11),\qquad
       .242+\frac{11.8+1.1}{18.3}<1
                  \quad(p\ge13)
\]
at $k=3$ and the improvement thereafter.
In all cases $f_0-w<J/2$, $f_0<j$, and the last
inequality of \eqref{tb:insidebounds} follows
from $j<1$ and $\theta_0mJ>1.6(p+k)$.
\end{proof}

\begin{lemma}[Cuts at the two exterior orders]
On sufficiently fine grids the bounds \eqref{tb:insidebounds}
admit two consecutive exterior orders
whose differences from $mR_0$ are prime to $p$. Under the
earlier restriction calculation the corresponding cut tests
hold, also with the parameters of \eqref{mid:inside}.
\end{lemma}
\begin{proof}
These are strict conditions. In particular on
the fine grids the interval with endpoints
$\max(\theta_0 mJ,mR_0+j)$ and $m\theta J$
contains two consecutive integral orders with
both differences from $mR_0$ prime to $p$,
in the original units. The comparison at these
two orders also uses the earlier cyclic tests on
the changed fields. The bound $\beta f_0>1-E$
applies to $j$ as well.

We specify the corresponding cut tests, assuming
the earlier restriction calculation, including when
the inducing block has degree $D$. Write $X_1$
for the entry with the chosen direction and $P$
for its inducing block, of degree $n=m/p$. Set
\[
 \begin{gathered}
  A=w+J,\quad A_P^*=pA-(p-1)j,\qquad
  g_0=A-\theta J,\quad R=mR_0,\quad N_0=m\theta J,\\
  H_0=(N_0+(p-1)R)/p=n(A_P^*-g_0),\\
  L_X=m(A-f_0)+f_0,\qquad L_P=n(A_P^*-f_0)+f_0 .
 \end{gathered}
\]
In these tests use $R\ge j$ and the cuts
$B_X=mJ$, $B_P\ge n(A_P^*-w)$, and on
restriction by the earlier direction
\[
      B_{X'}=pL_X-(p-1)f_0,\qquad
      B_{P'}=pL_P-(p-1)f_0 .
\]
The same calculations apply to \eqref{mid:inside}
with its specified $\theta$. Indeed
$2g_0>A_P^*+f_0$, $g_0<j$, and hence
\[
  2H_0<L_P<B_P,\qquad
  2N_0+(p-1)R<L_X<B_X,\qquad L_X>B_X/2 .
\]
For the upper bounds use $f_0-w>f_0/D$, $n\ge D$.
For the last use $f_0-w<J/2$. Write
$z'=pz-(p-1)f_0$ here on orders and breaks. Then
\[
 \begin{aligned}
    2H_0'+(p-1)f_0&<B_{P'},&
             2N_0'+(p-1)f_0&<B_{X'},\\
  2pH_0'-(p-1)R'&<B_{X'},& H_0'&<nj' .
 \end{aligned}
\]
For the last use $A_P^*-g_0<g_0-f_0<j-\beta f_0$.
Thus the further test of order $L_X$ is also
exterior. With the normalizations restored
the slopes over the first and earlier steps are
$p(1-\beta j)$ and $p(1-\beta f_0)$ in scaled units,
both less than $pE$ with the latter greater than $j'$.
Over the compositum the slope is
$p(p(1-\beta j)-\beta f_0)$, less than $p^2 E$
and greater than $j'$. These checks concern the
ranges for the return. The determination of the
cyclic fields and the comparisons on them are
separate inputs.
\end{proof}

\begin{corollary}[Reduction to the terminal comparisons]\label{tb:all}
Assume $m\ge p^3$ and the hypotheses at the beginning of
this section. Suppose the reductions on proper spaces,
the coefficient and stationary comparisons, and the interior
return are available in the ranges specified below.

Then the common scalar comparisons follow for every
path with degree $p$ absent or satisfying
\eqref{mid:init} when present.
\end{corollary}
\begin{proof}
Here are the precise hypotheses used in the reduction.
\begin{enumerate}
\item Use the direction and proper-space
reductions, including the orbit and product
conditions and specialization, with the incoming
threshold and step bounds at \eqref{mid:prod},
in \S\ref{tb:old} and at \eqref{tb:step}.
\item On the preceding disk use the two coefficient
corrections, recognition and stationary comparisons
with the old norm and component tests of
\S\ref{mid:initial} and \S\S\ref{tb:old}--\ref{tb:second}.
On the new disk use these comparisons under the
hypotheses of Proposition~\ref{tb:high}, including
the change of prescription on the old norm.
\item Use the interior reduction with the cut and
order inequalities \eqref{mid:inside} or
\eqref{tb:insidebounds}, including the comparisons
on the three auxiliary bases.
\end{enumerate}
Use Theorem~\ref{mid:trial}(i) at a first short
order. Thereafter take the last equality. This includes
a list with just one nonlinear reference. In this
case the estimates for the list start at $Z=1-J$,
with $X_N(Z)=Z/D$. Indeed a prime at that first
degree is a monomial in the minimal coefficient
and a ground prime, with coefficient exponent
prime to $p$. The internal relative coefficient
contacts are at least $1-s=Z/D$, so the prime
contacts are at least $Z/D$ too. Thus the initial
orbit has size $D$ through $Z$, as in
Lemma~\ref{ct:persist}. No bound on a preceding
drop is needed.
At $r=1$ use \S\ref{mid:firstlast} in the three
shorter intervals and Lemmas~\ref{tb:low}
and \ref{tb:inside} otherwise, with
Proposition~\ref{tb:high} on the new disk.
For $r\ge2$ with $x>A_r$ use the same two lemmas
and proposition independently of the earlier
heights. At $r=2$, $x\le A_2$ use
\S\ref{mid:secondlast} or \S\ref{tb:second},
with the indicated new comparisons and returns.
For higher $r$ with $x\le A_r$ the arithmetic
tests and the estimates at \eqref{mid:many}
apply. This supplies in particular the large
height assertion in Corollary~\ref{mid:middle}.
The argument uses no comparison at equal degree
on the original base beyond the earlier ranges
in this order of proof.
\end{proof}

\needspace{11\baselineskip}
\part{Two changes of degree and the comparison in degree \texorpdfstring{$p^2$}{p squared}}
\section{First self twists and a reversed induction}
\label{hp:sec}

Let $p\ge11$ and let $m=Dq\ge p^2$, with $D,q$ powers
of $p$ greater than one. We use the mixed characteristic
hypotheses of \S\ref{ord:sec}. Thus we have simultaneous
strict comparisons through $m$ and full comparisons through
$m/p$, with inverse, centers and naturality on all fields in
question. Use the same notation $\Phi$ for the assignment
followed by projection and the lower inverse.

\begin{definition}[The first mark]
Take $T$ of degree $D$ with slope $t$, where $Dt$ is prime to $p$.
Let $X,Y$ be of degree $m$, with scalar primitive disagreement
at the same $s$ from $T$. Write $\kappa$ for the first mark
of $T$, the least positive break of a wild self twist.
\end{definition}

In particular
\[
   v_T=t-\kappa/D<s<t,\qquad p\nmid mDs,\qquad
     \delta=D(t-s)<\kappa,\qquad J=t-\delta,\quad \beta=1-1/p .
\]
The first identity follows from the first and last breaks in
the proof of Lemma~\ref{wit:tensor}. We have $a_T(X)=DJ$,
$B_T=Dt$, $B_X=mJ$, $A_X=m^2s-mJ$, and likewise for $Y$.
For distinct wild classes put
\[
        e=ms-S_F(X,Y)/m,\qquad
        v=J-e=(S_F(X,Y)-A_X)/m .
\]
Then $0\le e<J$. Throughout, the assertion for the pair
means comparison at the spectral parameter, with the actual
scale and all tame tests. By Proposition~\ref{diag:comparison}
we need only distinct wild classes. The preparations of degree
prime to $p$ used in the proof are removed by
Lemma~\ref{inv:return}.

\subsection{The first group of self twists}

We record two facts, the first also for a general $T$ in
Lemma~\ref{rk:scalar}, using $J=F_T(s)$. For a wild
character $\chi$ write $d_T(\chi)=S(T,T\chi)-A_T$, using
the integral on wild inertia. Put
\[
     \mu_X=m(s-v_X),\qquad R_X=J-\mu_X,\qquad
       h_X=H_{X\otimes T^\vee}(v_X),\qquad k_X=K_X .
\]

\begin{lemma}[First self twists]\label{hp:first}
The minimum of $d_T(\chi)$ on nontrivial wild self twists
of $X$ is $D\mu_X=J_T(h_X)$. The minimizing characters,
together with $1$, form the group of conjugation characters
of matrices $X(g)$ for $g\in\Gamma^{v_X}$. Also $h_X\le k_X$.
If $e\ge\min(\mu_X,\mu_Y)$ then $\mu_X=\mu_Y$ and the two
groups are equal. A common character can be taken to give
actual cyclic inductions on the preparations, with at most
an unramified discrepancy of order $p$ at equality.
If $e<\min(\mu_X,\mu_Y)$ the tensor for the pair has only
the break $s-e/m$, with distinct scalars at this break.
\end{lemma}
\begin{proof}
Use \eqref{rf:prod} at $v_X$ and scalarity above it for
the formula involving $J_T$. Put $U=X\otimes T^\vee$.
If $d_T(\chi)<D\mu_X$ and $R$ is the implementing operator,
then $R\otimes M$ belongs to
\[
      E_U(h_X)=\mathcal B_U(v_X+)
                             \subset 1\otimes\End(T^\vee)
\]
for some $M\ne0$, by the argument of \eqref{pf:inter}.
Thus $\chi=1$. With non-strict inequality use
$E_U(h_X+)=\mathcal B_U(v_X)$. Applying a linear
functional taking $M$ to $1$ puts $R$ in the span of
$X(g)$ at the last projective group. These are eigenvectors
of wild conjugation with characters of order dividing $p$,
by the group law on a positive grade. Conversely
$U(g)\in E_U(h_X+)$ gives $d_T(\chi)\le J_T(h_X)$
for the corresponding character. Taking any least self
twist gives $J_T(h_X)\le J_T(k_X)$.

For equality in \eqref{pf:inter} put $a=s(X,Y)$ and
$u=J_T^{-1}(De)$. A character $\nu$ of
$\Gamma^a/\Gamma^{a+}$ occurring in
$\Hom_{\Gamma^{a+}}(X,Y)$ is wild invariant. Thus
$X|_{\Gamma^a}\otimes\nu$ and $Y|_{\Gamma^a}$ are
isomorphic by the single orbit of types with equal
multiplicities. Use this isomorphism in
\eqref{pf:algebra} with $\mathcal B_U(a)=E_U(u+)$.
Conjugation now intertwines the two wild actions since
$\nu$ is invariant. The proof of \eqref{pf:inter} gives
transfer through $d_T(\chi)=De$ inclusive on wild inertia.
This gives the assertion on the two minima by applying it
to the smaller one and then in both directions. On a
Sylow preparation a nonzero invariant character exists by
the action on this elementary abelian group. Its implementing
line is Weil stable by Schur's lemma on wild inertia. The
$p$-th power of the operator is scalar, giving an actual
order-$p$ character, and the two characters with that
wild restriction can differ only by an unramified one.
For strict inequality \eqref{pf:algebra} identifies the
implementing lines equivariantly for the whole Weil group.
In the last case use $J_X(a)=m(J-e)$ and scalarity
beyond both last projective breaks, also when $e=0$.
\end{proof}

\begin{lemma}[High first break]\label{hp:high}
Suppose again $Dt$ is prime to $p$. If $k=k_X>\kappa$,
put $z=(1-1/D)\kappa$. Then
\begin{gather}
  \delta=(1-1/m)\kappa,\qquad
  v_X=v_T-(k-\kappa)/m\ge k,\qquad
  h_X=k,\qquad \mu_X=k-z,                                  \label{hp:profile}\\
  F_T'(x)=1\quad(\kappa<x<v_T).\notag
\end{gather}
The $D$ characters of $T$ on $\Gamma^{\kappa+}$ are
distinct, and the wild permutation group is elementary
abelian regular with its only break at $\kappa$.
For $k_X\le\kappa$ a minimizing step in
Lemma~\ref{hp:first} can be taken of break $\le\kappa$.
\end{lemma}
\begin{proof}
Write $H=H_U$ as in the preceding proof, with fixed point
$r$. For $x\le s$ use \eqref{rf:prod} twice to get
\[
  q_0(x)=H_T(H(x))=\delta+F_X(x),\qquad
  \dim E_U(x)=\dim E_X(x)\dim E_T(q_0(x)).
\]
Indeed off the jumps the second formula follows by
differentiation and the reciprocal derivatives of $H_T$.
In particular $\dim E_T(q_0(x))\ge\dim E_T(x)$ there.
Thus $y=H(v_T)\le\kappa$ since $q_0(y)=\kappa$.
Also $r\le v_T$ since for $x>v_T$ the commutant on the
second factor is a full matrix algebra, whereas $E_U(x)$
is commutative before $r$.

Suppose $k>\kappa$. If $y<\kappa$, take $y<x<\kappa$
and a nonscalar $T(g)$ at $v_T$. The conjugation character
on it has break $\kappa$ by Lemma~\ref{wit:tensor} and
its proof. Since $U(g)\in E_U(x)$ the same character
acts on the line of $X(g)$ under $\Gamma^x$.
This line is unique by irreducibility at $x$, hence
wild stable, giving a self twist of break $\kappa$, a
contradiction. Thus $y=\kappa$, giving the formula for
$\delta$. We must have $v_X\le v_T$. Otherwise a
nontrivial last conjugation character of $U$ is one of
$X$, of break $mD(s-v_X)<mD(s-v_T)=\kappa$.
As $v_X\ge k>\kappa$ this also proves $v_T>\kappa$,
$r>\kappa$. Until $r$ one has $F_X'\le1$ by commutativity,
with strict inequality just after $\kappa$.
Thus $q_0(x)<x$ on $(\kappa,r]$. A jump of $E_T$ there
contradicts the dimension inequality immediately to its
right. Since $H_T(r)=q_0(r)<r$, reflection about the fixed
point of $H_T$ gives the single middle interval with
commutant dimension $D$. This is the argument of
Proposition~\ref{pf:single}.

For $\kappa<x<k$ one has
$\kappa<q_0(x)=\delta+x/m<x<v_T$.
The dimension formula gives
$E_U(x)=1\otimes E_{T^\vee}(x)$, so $X$ acts by
scalars strictly beyond $H(x)$. Taking the limit at $k$,
and the nonscalar
commutant of $X$ immediately afterwards, give
$v_X=H(k)$. Now $H'=-1/m$ on $(\kappa,k)$ by
\eqref{rf:prod}, giving \eqref{hp:profile}.
The multiplicity-free assertion follows from commutativity
and dimension $D$. The group at $\kappa$ is transitive
by irreducibility. Its image is elementary abelian,
central in the wild image, hence regular and its own
centralizer in the permutation group.

Finally for $k_X\le\kappa$ we have $D\mu_X\le k_X$
by irreducibility of $T$ through $\kappa$. If $v_X<v_T$
the last conjugation characters on $U$ come from $T$
alone, so $mD(s-v_T)=\kappa$ by the first and last
breaks. This contradicts the bound on $D\mu_X$.
At $v_X\ge v_T$ every nontrivial last conjugation
character on $X$ is a product of one on $U$ and one
on $T$, of breaks at most $D\mu_X$ and $\kappa$.
This proves the assertion.
\end{proof}

\subsection{A reversed step with the full lower comparison}

For this calculation allow either characteristic,
with $v_F(p)=+\infty$ in equal characteristic.
Take a totally ramified cyclic extension $K/F$ of degree
$p$, break $k$. Let $W$ be totally wild of degree $d>1$
over $K$ and $U=\Ind_{K/F}W$ totally wild of degree
$D=pd$ over $F$. Use
\[
     R=S_K(W,W^\tau)-A_W,\qquad
     A_U=pA_W+pd^2(p-1)k+(p-1)R
\]
for any nonidentity $\tau$, by Mackey and the
ultrametric. Assume $R>0$. Use $H>R$ and
$N=pH-(p-1)R$. Use projection at $W,U$ with bounds
$H,N$ respectively, and fields $I,M$ respectively.
On $I$ use the character for physical scale
$\psi_F\Tr_{K/F}$, so the last coefficient functional
has the additional multiplier $b_K^{-d}$ of
\eqref{cyc:scale}. Write $A'=A_W+d^2(p-1)k$.
The conductor exponent there is $1-A'$, and on $M$
it is $1-A_U$.

\begin{lemma}[Reversal of a step]\label{hp:reverse}
Assume full comparison and inversion through degree $D$
on the fields used. Suppose
\begin{equation}\label{hp:window}
    2H<B_W,\qquad 2N+(p-1)R<B_U,\qquad N<Dv_F(p).
\end{equation}
Then there is a cyclic extension $L/I$ of degree $p$
and break $R$, with a comparison of shifts $L\to M$
below $N$, matching the trace additive character and
identifying
\[
      \Phi_U(\Ind_{K/F}W[x])=x\circ\Nr_{L/I}
                   \qquad(\Sw_I x<H).
\]
Here $W[x]$ is the inverse column at $W$. All choices
can be made with the tame compatibilities of
Proposition~\ref{rev:shift}.
\end{lemma}
\begin{proof}
The conjugates of $W$ have labels $x_i$ of orders
$\le R$. For a column as in the lemma one has
\[
  a_U(\Ind_{K/F}W[x])=
       \sum_i\Sw_I(x/x_i)-(p-1)R<N .
\]
If the induction splits on wild inertia, after unramified
extension its summands have the same order at $U$ since
they are twists by characters fixing $U$. This contradicts
the cut $B_U$. Thus the left side in the assertion is a
well-defined character $f(x)$.

Choose an odd integral $n$ on a fine grid with
\[
       2N+(p-1)R<n<\min(B_U,pB_W-(p-1)R),\qquad
                      p\nmid n-R .
\]
The interval is nonempty by \eqref{hp:window}. Take the
split probes of the proof of \eqref{cyc:high} at order
$n$ about $U$, with arbitrary low column giving every
element of valuation $-A_U-n$ in $M$. Use their actual
arithmetic inverses $Z$. By induction
\[
        S_K(Z|_{W_K},W)-p A_W=n+(p-1)R .
\]
A splitting is impossible. Indeed on any unramified
testing field all the block orders on restriction would
be equal to $a(n)=(n+(p-1)R)/p>R$, by the ultrametric
against the conjugates of $W$. This is nonintegral on
the original grid. Thus the relative order of the
restricted entry is $a(n)$ at $W$, in $(2H,B_W)$.
In the factor for $Z$ against $\Ind W[x]$ divide by
the factor at $x=1$. By the variation preceding
\eqref{cyc:high}, the quotient is evaluation of $f(x)$
on the prescribed shell, including its fixed sign.
By adjunction and the same variation over $K$ it is
evaluation of $x$ at a fixed element of $I^\times$,
including the trace scale. Thus $f$ is multiplicative
on evaluation on the shell, hence on units by division.
Also by the determinant formula
\[
                   f(x)|_{F^\times}=x|_{F^\times}.
\]
This uses transfer to the subgroup over $K$ and
\eqref{proj:center}. Since $p\nmid A_U+n$ and $D$
is a power of $p$, this gives multiplicativity on a
prime as well. The defect for characters of $p$-power
order is of $p$-power order by the determinant identity
and totality, so this descends under norm pullback by
the preparation of degree prime to $p$. Tame characters
translate by the actual projection and tame induction.

The kernel consists of the $p$ conjugate labels $x_i$
by induction and Clifford theory. Thus these are a group
and define $L/I$ as asserted. The list of labels of all
conjugates of $W[x]$ is precisely $x\ker f$. Hence
$g(\beta_x)=f(x)$ is well defined and injective with
the notation of Proposition~\ref{rev:shift}. Mackey and
the smaller equal comparison, followed by adjunction
for $L/I$, show that $g$ preserves Tate factors of
quotients. Indeed both products on $I$ are those for
the quotients $x x_i/y$ when the second column is $W[y]$.
The trace exponent on $L$ is $1-pA'-(p-1)R=1-A_U$.
The residue lifts and initial classes of primes on
$L\to M$ are identified by the tame translations. On
residues this is the $p$-th power since $I/F$ and
$M/F$ have degree $D$, and $L/I$ has degree $p$.
The argument with tame root equations in Proposition
\ref{rev:comparison} therefore applies. The determinant
identity gives the $p$-power condition. The extensions
after tame change are the composites, since the kernel
is the transported list of conjugate labels.

For a character $\xi$ of $M$ at order $R<n<N$ with
$p\nmid n-R$, take its inverse column $Z$. The argument
with $a(n)$ now puts its restriction in the ball at $W$
in relative degree $p$. The resulting representation
on $I$ is fixed under $\ker f$, by testing against
the columns $W[x]$, adjunction and
Theorem~\ref{rec:bounded}. It is therefore induced from
a character $\eta$ of $L$ of order $n$. The same
calculation gives \eqref{rev:mate}. These inductions
and restrictions persist under tame change. Proposition
\ref{rev:shift}(i) applies since the absolute
ramification index of $M$ is $Dv_F(p)$ and that of $L$
is $p$ times as large. This proves the lemma.
\end{proof}

\section{Two successive changes of degree}
\label{abs:sec}

Let $p\ge11$. In this section use ground valuation units,
including on auxiliary fields, unless integral units are
specified. Thus a different $\omega_{E/F}$ will mean the
wild part of the different, divided by the ramification
index. In a tower these numbers add when all are measured
in the same units. Use conductor one on $F$. Write
\[
        \mathcal L(X)=\sum_{i=1}^{p-1}(-1)^{i+1}X^i/i.
\]
The prescription at a coefficient $A$ on a subgroup of
the strict group means the character
\[
            1+X\longmapsto
     \psi_F\tr\big(A\mathcal L(X)\big).
\]
On the field we use its multiplication matrices. On
a repeated field representation we use the determinant
over the field for the given character. All depth bounds
in the next calculations are stable under simultaneous
scaling.

\subsection{The logarithm and the division at a half}

\begin{lemma}[Precision of the logarithm]\label{abs:log}
Suppose the pole order of the initial coefficient is $t$
and a sequence as in \S\ref{split:prescribed} is given.
Suppose that at each step the field prescription holds
above $b\ge t/p$. Then the strict prescription holds in
degrees $>b$, also on repetitions. At an operator of
\eqref{split:op} at such a degree the dividing scalar is
the prescription with the final coefficient. The only
correction to additivity in the dividing trace is the
half bracket.
\end{lemma}
\begin{proof}
The determinant identity
\[
 \mathcal L(\det(1+X)-1)=\tr\mathcal L(X)
                \quad\text{through degree }p-1
\]
follows by dilation and formal differentiation. Its
coefficients in these degrees are integral at $p$.
An omitted term has grade at least $pi$ on increments
of grade $i$ over a repeated field, since the offsets
cancel on each closed cycle. Thus the field prescription
gives the one for centralizer increments there.

For clarity, on any strict increment lattice at grade
$i>b$, assume the assertion already holds in deeper
grades. For increments $X,Y$ in it apply the character
to the commutator of $1+rX,1+sY$, $0\le r,s<p$.
The lattice is additive and multiplicatively closed,
and this commutator lies in grade $2i$. Expand its
logarithm through total degree $p-1$. The discarded
terms cost at least $pi>t$. The Vandermonde matrices
on these arguments are invertible over $\mathbb Z_{(p)}$
and the kernel of the additive character is stable
under that ring by continuity. Taking the $rs$
coefficient gives
$\psi_F\tr(A[X,Y])=1$.
Through degree $p-1$ the polynomial
\[
      \mathcal L(X+Y+XY)-\mathcal L(X)-\mathcal L(Y)
\]
is a sum of commutators of nonempty words. Indeed
modulo cyclic rotations its derivative after simultaneous
dilation vanishes through degree $p-2$, by the product
rule for logarithmic derivatives, and one integrates
only in unit degrees. Thus the prescription is
multiplicative on this lattice. By \eqref{split:rec}
one need only check the field part and the preceding
strict part. On the latter the increment is strictly
above half the depth of the change. Hence only its
linear term pairs with the change, as in
\eqref{split:strictchange}. This proves the assertion
by induction on the sequence and descending induction
on the grade, starting above $t$.

In \eqref{split:op} the difference has pole order at
most $2s$, so its terms beyond the square are trivial.
More generally take lifts $X,Y$ at grades $i,j$, $b<i\le j$,
with commutators with $A$ in grades $\ge-i,-j$,
respectively. In the trace against $A$ every mixed
word of length at least three through degree $p-1$
can be cyclically rotated. Moving an $X$ costs a
commutator and leaves at least two other letters.
This works for $Y$ also when there are at least two
copies of $Y$. When there is only one, moving the
other letters suffices. The product correction is
therefore just $\tr(A[X,Y])/2$, trivial
if $j>i$. Independence of the lifts, the action on
the radical and the operators on shears now follow
from Proposition~\ref{split:centered}, since the
divisor on its lifts is the same. In particular no
change of the extension on the field is implicit here.
\end{proof}

\subsection{The two valuation bases}

Let $T$ have degree $p$ and slope $t$ with $pt$
an integer prime to $p$. Write $m=p^2$ and suppose
that an entry $X$ of degree $m$ has a scalar primitive
disagreement from $T$ at $s<t$. Assume the strict
comparisons and bijections through $m$, and the full
comparison through $p$. Put
\begin{equation}\label{abs:slots}
 \begin{gathered}
     \delta=p(t-s),\qquad J=t-\delta>2t/p,\qquad
     z_*=-pt+\delta,\qquad A_X=m^2s-mJ,\qquad B_X=mJ .
 \end{gathered}
\end{equation}
Here and subsequently use $A,B$ of an entry in
integral units. Fix first a minimal presentation of
the image of $T$ satisfying \eqref{lf:log} above $t/p$,
with coefficient $\Gamma$ and monic $Q$. Work in the
basis
\[
        S^i Q(S)^j,\qquad 0\le i,j<p,\qquad
           \text{weights }-it+jz_* .
\]
Use $\nu$ for the corresponding weight or matrix shift.

\begin{lemma}[The upper monic]
An upper monic has the form
\[
       P=Q^p+\sum_{j<p} D_jQ^j,\quad \deg D_j<p,\quad
         \nu(D_j)+jz_*\ge pz_*,\quad \nu(D_0)=pz_* .
\]
\end{lemma}
\begin{proof}
The primitive test calculation of
\S\ref{ssep:sec}, with this very prescription for $T$,
gives $g=pJ$ in its units and $p\nmid mJ$.
It gives these assertions including \eqref{ssep:strict}.
In particular $\nu(Q(A))=z_*$ on the resulting field
with coefficient $A$, and the slots have distinct
weights modulo the ground grid. Conversely these
conditions give a proper step of degree $p$ on the
repeated minimal presentation by
\S\ref{split:prescribed}. The last coefficient has
basis weight $pz_*+J$. If two such monics have gain
$h=\nu(P_1-P_0)-pz_*$, the difference of their
companions has pole order $w=J-h$.
\end{proof}

For this paragraph and the two results that follow,
assign wild different $+\infty$ to an inseparable
field. Let $\omega_Q$ be the normalized wild different
of the minimal field, and set $\lambda=(\delta-\omega_Q)_+$.

\begin{lemma}[The wild different and the derivative]
For a root $\alpha$ of an upper monic one has
\begin{equation}\label{abs:der}
 \omega_{F[\alpha]/F}\ge\min(\omega_Q,\delta),\qquad
       \nu(SG'(S))\ge\nu(G)-\lambda
\end{equation}
for a reduced slot polynomial $G$, with the derivative
evaluated by the same weights.
\end{lemma}
\begin{proof}
We have
$v_F(Q'(\Gamma))=\omega_Q-(p-1)t$ by trace duality
for the last coefficient, using the distinct power
weights. Thus each term satisfies this bound separately.
On a factor $Q$ differentiation gains at least
$J+\omega_Q$, on an ordinary power at least $t$.
Apply this also to $P$, and use
$v_F P'(\alpha)=pz_*+J+\omega_{F[\alpha]/F}$, again
by last coefficient duality. In the separable case the
last coefficient functional is
$\Tr(P'(\alpha)^{-1}\,\cdot)$.
The sign of the different follows since the trace
on a field of wild different $\omega$ is trivial in
grades $>-\omega$ and nontrivial on the boundary. In the inseparable case
the defining derivative and the field trace are zero.
In particular \eqref{abs:der} still holds with the
stated convention.
\end{proof}

Let $A,C=A+Z$ be two companions of positive gain $h$
in these slots, $w=J-h$. Put
\[
    Y=G(A),\quad X=G(C),\quad V=(X-Y)(1+Y)^{-1},
           \qquad I=\nu(G)>0,\quad 2I\ge w .
\]
Call the following two values the residuals of a matched increment.
\begin{equation}\label{abs:residual}
   l_A(1+Y)\psi_F\tr(-A\mathcal L(Y)),
   \qquad l_C(1+X)\psi_F\tr(-C\mathcal L(X)).
\end{equation}

\begin{lemma}[Matched increments and the pair formula]\label{abs:two}
The element $1+V$ belongs to the common strict group above
$J/2$. If $pI>w+\lambda$ or $pI>t$, then
\begin{equation}\label{abs:matched}
  \psi_F\tr(A\mathcal L(V))=
  \psi_F\tr\big(A(\mathcal L(X)-\mathcal L(Y))\big).
\end{equation}
Suppose $w>0$ and both presentations satisfy the strict rule
above $J/2$. If the indicated bound holds and the residuals
agree for every matched increment with $I\ge w/2$, then
\eqref{pair:central} holds with $S=m^2s-mh$. At zero gain it
suffices that the terminal symbols differ and the centered rules
hold at $J/2$ over the given minimal term.
\end{lemma}
\begin{proof}
With a central indeterminate $u$ write
$A_u=A+uZ$, $X_u=G(A_u)$, $V_u=(X_u-Y)(1+Y)^{-1}$.
Each coefficient of degree $r$ has shift at least
$I+rh$, with $V_0=0$. An insertion costs $t-w$ in
ordinary powers with loss $\delta$ at most once per
touched $Q$. Coefficientwise,
\[
 [A,X_u]=-[uZ,X_u],\quad
 [A,V_u]=[A,X_u](1+Y)^{-1},\quad
       \nu(A_uG'(A_u))\ge I-\lambda .
\]
The last assertion uses \eqref{abs:der}, valid since
$\nu(Q(A_u))\ge z_*$. Thus $V$ has shift
$\ge I+h>J/2$ and its commutator shift is at least
$I-w>-(I+h)$. The strict test of
\S\ref{split:prescribed} applies.

Consider
\[
 f(u)=\tr A\big(\mathcal L(X_u)
                    -\mathcal L(Y)-\mathcal L(V_u)\big).
\]
Expand in $Y,\Delta=X_u-Y$. Below total degree $p$
the product calculation of Lemma~\ref{abs:log}
applies, using $(1+V_u)(1+Y)=1+X_u$. A rotation of
$Y$ is exact, that of $\Delta$ in length $j\ge3$
has error in grade at least $jI-w>0$, and the
quadratic commutator with $Y$ has zero trace against
$A$. Thus these terms vanish modulo the maximal
ideal. For length $\ge p$ this is immediate if
$pI>t$. In general the coefficients in $u$ of degrees
$\ge p$ in this remaining part also vanish, since
$p(I+h)>t$.

To treat degrees $1,\ldots,p-1$ differentiate $f$.
Moving past $A$ in cyclic differentiation costs
a commutator of grade $\ge I-w$ and leaves a
differentiated factor of grade $\ge I+h$. The error
is therefore in positive grade. With a dot for
differentiation, the result modulo the maximal ideal is
\[
 \tr A\{\dot X_u(1-X_u^{p-1})(1+X_u)^{-1}
               -\dot V_u(1-V_u^{p-1})(1+V_u)^{-1}\}.
\]
The ordinary logarithmic derivatives cancel exactly.
The $V_u^{p-1}$ term dies by $p(I+h)>t$. In the other
term replace $A$ by $A_u$, at cost $pI+h-w>0$.
All remaining factors apart from the differentiated
one commute with $A_u$, so cycling the insertions
leaves, up to sign,
\[
   \tr\big(Z A_uG'(A_u) X_u^{p-1}
                                   (1+X_u)^{-1}\big).
\]
Its grade is at least $pI-w-\lambda>0$. Integration
in the indicated degrees and $f(0)=0$ prove
\eqref{abs:matched}. The series in $Y$ used above
converges coefficientwise and at $u=1$.

Equality in \eqref{abs:residual} therefore gives
exactly \eqref{split:square} for the change $A\mapsto C$.
Indeed the lift from $Y$ to $X$ uses the strict value
on $1+V$, and terms of degree at least three against
$Z$ have grade $\ge3I-w>0$. The last column has
nonzero initial of order $w$ by the distinct weights,
so this is a same-degree step with nonzero symbol
opposite the identity. Its centered systems are the
given ones by Proposition~\ref{split:centered}. In
particular no separate formula on a weak increment
at the earlier depth is needed. Apply
Theorem~\ref{pair:theorem} and evaluate the resultant
on either field. At zero gain use the two distinct
proper symbols at $J$ directly.
\end{proof}

\begin{corollary}[A presentation of the image]\label{abs:cal}
There is an actual presentation of the image of $X$
on these slots, with the strict prescription above
$J/2$ and the field prescription above $t/p$.
The field threshold may be lowered to $b>0$ if
\[
        pb>t-\min(\omega_Q,\delta),\qquad
                         (p-2)b>\lambda .
\]
The same assertions apply to any prescribed upper monic
when constructing a new split entry.
\end{corollary}
\begin{proof}
The first strict rule follows from
\eqref{ssep:strict} and Lemma~\ref{abs:log} at the
repeated minimal term, since the terminal change
has order $J$. For a prescribed new monic the field
rule above $t/p$ exists by the commutative logarithm
and agrees with \eqref{split:square} at $J/2$.
For this last assertion the new field increments at
the half belong to the preceding strict group by
Lemma~\ref{split:half}. On the actual monic the field
rule is thus already given strictly above $J/2$.
Proceed downwards one field grade $i$ at a time.
The desired field rule is multiplicative throughout
the indicated range by \eqref{abs:der}, since the
commutative errors have grade $\ge pi$. Represent its
discrepancy at $i$ by a last column of order $i$
using the perfect pairing of
Proposition~\ref{split:centered}. Such an edit retains
the very same character by the argument after
\eqref{split:detect}. On matched increments of
grade $I\ge i$ the new value is the old one times
the strict value at $1+V$ of Lemma~\ref{abs:two}.
This cancels the logarithm change there. Against
the edit only the linear pairing with $Y$ remains,
since $2I>i$ and $I+J-i>i$. Choosing the prescribed
sign corrects the discrepancy and preserves all
earlier grades. The strict rule above $J/2$ persists
by the same linear estimate. Retain the field scalar
in the actual extension, including on a prime.
On tame refinements the corresponding rules follow
by the determinant identity of Lemma~\ref{abs:log}
and trace, using the field different for the lower
threshold.
\end{proof}

\subsection{Identification with a prescribed monic}

Use a probe of degree $p$ of monic
\[
     f=Q+H,\qquad \deg H<p,\quad
     \nu(H)=-pt+\lambda_1,\qquad
          0<|\lambda_1-\delta|\ \text{small}.
\]
We call it interior if $\lambda_1>\delta$ and exterior
otherwise. Give it the field rule with coefficient
$\gamma$ a root of $f$ above $t/p$. This gives a
same-degree change from $\Gamma$ at $t-\lambda_1$.
On matched powers of grade at least half this change
the quotient uses the strict action of the initial
field, as in Lemma~\ref{lf:gain}. Thus it is centered
also at this change. Comparisons with an upper monic
use separation at $J$ for interior probes and
$t-\lambda_1$ for exterior probes. On the latter the
step at $J$ is strictly later and has only its linear
effect. For the former we can use arbitrary field
variations of order below $(t-\lambda_1)/2$, which
tends to $J/2$. Such variations preserve the probe
prescription even at its change from $\Gamma$.

\begin{lemma}[Identification by probes]\label{abs:identify}
Suppose a proposed upper monic and full scalar have
the two primitive initial relations, the prescribed
center and the logarithm on the field in grades
$\ge J/2$ with its own coefficient. They give the
actual image of $X$ if the following comparisons
with $X$ hold on sufficiently fine tame fields of
degree prime to $p$.
\begin{enumerate}
\item For interior probes tending to $\delta$ the
formula \eqref{pair:central} holds, including all field
variations of orders below a bound tending to $J/2$.
\item For exterior probes tending to $\delta$ the
same formula holds for one initial monomial $H$ at
each of the chosen orders, all its nonzero residue
multiples and their arbitrary strictly higher changes.
Here no scalar variation is necessary.
\end{enumerate}
\end{lemma}
\begin{proof}
In the second assertion one may take $H$ a linear
monomial on the testing grids and require that the
index $p(t-\lambda_1)$ be odd in the integral units
there. In the first assertion the full set of variations
can equivalently be tested in primary parts if all
tame evaluations and the exponent have been checked.
Use the prescription of Corollary~\ref{abs:cal}
for the actual entry. For the proposed entry use
Lemma~\ref{abs:log} and \eqref{split:square} at $J$.
These give two split representations. Let $P_0,P_1$
be their monics. At an interior root the term of
$Q$-degree zero has sole minimum, and its initial
is on the same ordinary monomial in both, by distinct
weights. Write $c$ for the Teichm\"uller lift of the
ratio of these initials, taken on the original
slots. If $\epsilon=\lambda_1-\delta$, variations
show that $P_1(\gamma)/P_0(\gamma)-c$ has grade at
least the variation bound, up to the spacing of the
refined grid. Indeed the varying scalar is evaluated
at this quotient by division, and the characters
trivial on the residue lifts and a prime give the
perfect principal pairing. If $c\ne1$, the term
$(1-c)Q^p$ of $P_1-cP_0$ has relative weight
$p\epsilon$ there while all lower powers have gains
bounded away from zero. This is impossible as
$\epsilon\to0$. Thus $c=1$ and
$\nu(P_1-P_0)\ge pz_*+J/2$ by letting $\epsilon\to0$
again. A smaller gain would persist, since the
original least slot is unique.

This is precisely \eqref{ssep:gain}. Use
\eqref{ssep:two}--\eqref{ssep:zero} for the exterior
probes, then the generation argument following
\eqref{ssep:zero}. It requires only all nonzero
residue multiples of the selected initial term
and changes of strictly greater weight. A linear
term is available with $p\lambda_1$ in the class
of $(p-1)pt$ modulo $p$ in the integral units there,
since $-pt+\lambda_1+t$ must be integral.
Together with the parity constraint this leaves a
progression of step $2p$, hence permits the same
arbitrarily small gaps on the tame grids. In the
generation argument their order modulo the refined
low grid is still $p$ by $p\nmid mJ$. The centers
remove the residue discrepancy. The remaining
unramified twist is killed by the interior test
of exponent $mp s$ prime to $p$, on a field of
degree prime to $p$. This proves the lemma.
\end{proof}

\subsection{Inducing fields in degree \texorpdfstring{$p$}{p}}

For the rest of this section work in mixed
characteristic. We will use the following consequence of the line
calculation also over intermediate fields.

\begin{lemma}[Induction from a prime degree field]
Let $E/F$ be total of degree $p$ with wild different $\omega$,
and let $\gamma\in E$ have pole order $t$ with $pt$
prime to $p$. Suppose
\begin{equation}\label{abs:line}
       t-\omega>2\omega/(p-2).
\end{equation}
If a scalar on $E$ has the field rule at $\gamma$
through the half of $t-\omega$, its induction with
the permutation sign has this minimal presentation.
\end{lemma}
\begin{proof}
After a Sylow preparation the field is cyclic
of break $\omega/\beta$, $\beta=1-1/p$, by the
permutation action of a transitive $p$-subgroup in
prime degree. The line order is $t-\omega$ by trace
duality and the last break is smaller than $t$.
The induced entry has only slope $t$ by subgroup
change above the last break. Its full denominator
gives wild irreducibility, as one sees by taking
a wild constituent on an unramified enlargement
of the Sylow preparation. In \eqref{line:depth}
one has $m(C_0)=C_0/2$ and
$\mathcal I=\varnothing$ by \eqref{abs:line}. Indeed
in integral units $w=p\omega=(p-1)A$ and
$(p-2)C_0>2w$. This also gives $C_0>2A$.
The field rule reduces to the square at the indicated
half since three times the half exceeds the line order.
Theorem~\ref{line:prepared} thus applies without
correction. The center is the original scalar on
$F^\times$ by signed induction. Tame transport of
the rule follows by the determinant calculation.
One can return by Lemma~\ref{inv:return} on the
standards followed by Theorem~\ref{ld:line} and
Theorem~\ref{ssep:main}. Equivalently take all
calculations of these tests on a further common
Sylow preparation and return each individual
comparison by Lemma~\ref{inv:return}.
\end{proof}

\begin{lemma}[Choice of the minimal field]
Write $\kappa$ for the first mark of $T$,
$v_T=t-\kappa/p$, so $\delta<\kappa$. We can choose
$Q$ with
\begin{equation}\label{abs:omega}
        \min(\delta,\omega_Q)=R_*=\min(\delta,\beta\kappa)
\end{equation}
after preparation.
\end{lemma}
\begin{proof}
If $\beta\kappa<\delta$
use a cyclic inducing line of $T$ at this mark,
with the trace logarithm above $(t-\beta\kappa)/p$.
The coefficient has valuation $-t$ and
\eqref{abs:line} holds. If $\beta\kappa\ge\delta$
take any minimal presentation with the field
prescription above $t/p$. A different $<\delta$
would give a signed induction by \eqref{abs:line},
since $(t-\delta)/2>t/p$. Its inducing step would
contradict the first mark. In particular
$\lambda\le\delta/p$ in \eqref{abs:der}.
\end{proof}

\begin{lemma}[Swan conductors at a moving probe]
For the linear perturbations with $\lambda_1\ne\omega_Q$,
the probe field has different $\min(\omega_Q,\lambda_1)$.
The pair Swan conductors are $p^2t-p\lambda_1$ against $T$
and $p^3t-m\min(\delta,\lambda_1)$ against $X$.
\end{lemma}
\begin{proof}
Take the probes of Lemma~\ref{abs:identify} with
a linear initial perturbation avoiding equality
$\lambda_1=\omega_Q$. By the distinct power weights
their fields have different
\[
        n=\min(\omega_Q,\lambda_1)=R_*+o(1).
\]
All higher perturbations are allowed. We can always
arrange this initial on the testing grids, taking
the same congruence for interior probes as for the
exterior ones. Write $N=F[\gamma]$ for the probe
field. Use signed induction from a scalar $\nu_1$
with the logarithm above $(t-n)/p$, allowing on
interior probes variations of orders strictly below
$\min(J/2,(t-n)/2)$. The unvaried and varied probes
have the indicated split presentations by
\eqref{abs:line}. Denote their arithmetic entries
by $Z_f$. The strict and lower comparisons give
\begin{equation}\label{abs:probe}
 S(T,Z_f)=p^2t-p\lambda_1,\qquad
 S(X,Z_f)=p^3t-m\min(\delta,\lambda_1)
\end{equation}
on the probes just described, restricting variations
also to orders $<(t-\lambda_1)/2$ for the first
identity. These formulas use the separation of the
two monics on the fixed slots. The scalar variations
do not change the prescriptions required there.
\end{proof}

\subsection{A common cyclic step}

Take two entries $X,Y$ as in \eqref{abs:slots} for the
same $T,s$. Write
\[
      v=(S(X,Y)-A_X)/m=J-e .
\]
We need only $v>0$ by Proposition~\ref{diag:comparison}.
Use a least cyclic step $K/F$ of $X$, of break $k$
with character $\epsilon$, after a Sylow preparation.
Put
\begin{equation}\label{abs:data}
 \begin{gathered}
   c=S(T,T\epsilon)-A_T,\quad d=\beta k,\quad
   d_0=k-c/p,\quad g=d-\beta d_0=\beta c/p,\\
   A_0=t-d,\qquad a=A_0-d_0/p,\qquad
   J'=J-g=a-\delta+d_0,\quad r=J-c/p .
 \end{gathered}
\end{equation}

\begin{lemma}[Normalization on a common step]
One has $0<d_0<\delta$, $0<c<pJ$ and $k<s$. The
factorizations \eqref{abs:normalize} can be chosen with $ma$
prime to $p$, and the blocks of $X$ are irreducible on $G_K^k$.
\end{lemma}
\begin{proof}
Using Proposition~\ref{path:step} with preceding line
the trivial character gives $0<d_0<\delta$, $0<c<pJ$,
$k<s$ and
\begin{equation}\label{abs:normalize}
  X=\Ind_{K/F}(\mu C),\qquad T_K=\mu V_T,\qquad
         \Sw_K C=\Sw_K V_T=ma,\quad \Sw_K\mu=pA_0 .
\end{equation}
Here $\mu$ is the primitive line at $T_K$ and $ma$
is prime to $p$. Indeed its disagreement with $T_K$
is $pa>p(t-d)-\delta$, and the block of $X$ agrees
with $T_K$ above the latter index. In particular
$S(T,\Ind\mu)=p^2t-pd_0$. The blocks of $X$ are
irreducible on $G_K^k$ since $X$ is irreducible on
$G_F^k$, which acts transitively on the blocks with
stabilizer $G_K^k$.
\end{proof}

\begin{lemma}[The first mark and the step break]
The parameters in \eqref{abs:data} satisfy \eqref{abs:low}
for $k\le\kappa$ and \eqref{abs:high} for $k>\kappa$.
\end{lemma}
\begin{proof}
If $k\le\kappa$ then $c\le k$ by the twist bound
through the first mark, $d\le d_0$, and
\begin{equation}\label{abs:low}
    a>J'>r>2A_0/p,\qquad
                  (p-2)A_0/2>\delta .
\end{equation}
Indeed $J>2t/p$, $c\le k<2d$ and
$(p-2)(t-d)>(p-2)2t/p>\delta$.
For the stronger last inequality use
$\delta<(1-2/p)t$ and $d<\delta$.
If $k>\kappa$, Lemma~\ref{hp:high} gives
\begin{equation}\label{abs:high}
 \begin{gathered}
  \delta=(1-1/m)\kappa,\quad x=\delta/(p+1),\quad
     d_0=px=\beta\kappa,\qquad h=k/p,\quad
     q=h-x,\qquad pq>h,\\
        r=t-k-x,\qquad a=r+h,\qquad
          A_0=a+x,\qquad J'=a-x,\qquad mr\ge k .
 \end{gathered}
\end{equation}
Indeed $c=p(k-\beta\kappa)$ by the single interval
of the height function and irreducibility through
the step for $X$. More explicitly
$c\le J_T(k)$, and
$J_T(k)=p\mu_X$ is the minimum twist distance
by Lemma~\ref{hp:first}.
In this case $(p-2)a>px$, since
$pa=t-x+(p-1)r$ and
$p(p+1)x<(p-2)t$.
\end{proof}

\begin{lemma}[Distances of the conjugate blocks]
For $\sigma$ a generator of $\Gal(K/F)$ and
$C_i=(\mu^{\sigma^i}/\mu) C^{\sigma^i}$ one has
\begin{equation}\label{abs:distances}
       S_K(C_i,C)-A_C=mr\quad (i\ne0),\qquad
           J_C(p(t-d)-\delta)=mJ'=mr+c .
\end{equation}
\end{lemma}
\begin{proof}
The nonidentity distances are equal by the cyclic
action and the ultrametric. For the first identity
substitute $A_C=(p-1)ma$ in
$A_X=p A_C+(p-1)(S_K(C_i,C)-A_C)+p^3(p-1)k$.
For the second use scalarity there and the adjoint.
\end{proof}

\begin{lemma}[A common inducing field]
If $pe>c$, so $v<r$, there exist blocks
$C_-=C,C_+$ for $X,Y$ on this same field with
\begin{equation}\label{abs:matchedblocks}
   S_K(C_+,C_-)-A_C=mv,\qquad
             S_K(C_+,C_i)-A_C=mr\quad(i\ne0).
\end{equation}
\end{lemma}
\begin{proof}
To see this put $J_C(u')=mr$. We have $u'\ge k$.
For the high step use $J_C(k)=k$.
For the low step the last projective break of $C$
is $pa-j/p\ge j$ where $j$ is its first mark.
It exceeds $k$, since $pa=p(t-d)-d_0>2t-d_0$
and $k\le d_0/\beta<(1-2/p)t/\beta$ imply
$pa>(1+1/p)k$. Before the last projective break
the commutant has dimension at most $p$ in prime
degree. Thus $J_C(k)\le pk<mr$, using $pr>2t-c>k$.
Write $u=\Psi_{K/F}^{-1}(u')$. Strictly above $u'$
the block restrictions coincide, so integration gives
$J_X(s)-J_X(u)=p(mJ'-mr)=pc$ and $J_X(u)=mr$.
The two upper entries therefore agree at $u$.
On $G_K^{u'}$ the blocks are disjoint, so their
projectors belong to the algebra of this restriction.
Transport them to $Y$ by the same combinations of
group elements. The permutation persists under the whole Weil group.
Indeed conjugation of a linear combination of group
elements is given by conjugating each argument on
this normal subgroup. This works also at $u'=k$
by using $G_F^k\cap W_K=G_K^k$. The matching block
has the same normalized slope because
$u'<p(t-d)-\delta<pa$. The off-diagonal distances
are unchanged and Mackey gives \eqref{abs:matchedblocks}.
\end{proof}

\begin{proposition}[Comparison on a common cyclic step]\label{abs:common}
The full comparison holds when $pe>c$ and either
$k\le\kappa$, or $k>\kappa$ and
\[
                      r>t/(p-1)-x.
\]
\end{proposition}
\begin{proof}
In the high case the extra inequality is equivalent to
$J'/2>(t-d_0)/p$ and implies $(p-2)r>4x$, by
$p(p+1)x<(p-2)t$. In both cases
\[
           J'/2>\max(A_0,t-R_*)/p .
\]
Indeed in the low case $R_*\ge d$, in the high case
$R_*=d_0<d$. Fix
\[
     \psi_K=\psi_F\Tr_{K/F}(D\,\cdot),\quad v_F D=-d,
 \qquad \mu(1+y_1)=
      \psi_F\Tr_{K/F}\big(y\mathcal L(y_1)\big)
                                \quad(v_F y_1>A_0/p).
\]
Here $v_F y=-t$. Choose the minimal presentation of
$C$ with coefficient $M$ on the scale $\psi_K$,
monic $R$, field $B$ and scalar $l$ with the field
prescription above $a/p$. We first prove that
\begin{equation}\label{abs:transfer}
 \begin{gathered}
 \alpha=y+DM,\quad B=F[\alpha],\quad
 U(S)=D^pR((S-y)/D),\quad P=\prod_{\sigma\in\Gal(K/F)}U^\sigma,\\
 \widehat l=l\cdot(\mu\circ\Nr_{B/K})
 \end{gathered}
\end{equation}
give the actual upper presentation. In this assertion
one may weaken the field threshold $a/p$ to any
$b<J'/2$ with $b\ge a/p$ and $b<a/2$.
We give the argument for either block.

Take the probes of \eqref{abs:probe}, with
$\lambda_1>d_0$. Their restrictions to $K$ are
wild irreducible. Otherwise wild Clifford theory
gives lines, after unramified extension if necessary.
Each line has mean disagreement at least $pa$
with $\mu V_T$, by the denominator. By induction
this gives $S(T,Z_f)\ge S(T,\Ind\mu)$, contrary
to \eqref{abs:probe}. Thus $B_1=KN$ is total of
degree $m$, by transitivity of wild inertia over
$K$ on the inducing lines. The line inducing
$(Z_f)_K/\mu$ has order
\[
             L_1=t-d_0/p-w_1,\qquad
               w_1=\omega_{B_1/F}.
\]
Indeed $S(Z_f,\Ind\mu)=S(T,\Ind\mu)$ by the
ultrametric and this is conductor induction.
Here and in this calculation work on a further
Sylow preparation to remove permutation signs.

We justify the coefficient on this field for the
unvaried probe. In the low case $n\ge d-o(1)$
and $w_1\le n+d/p+o(1)$ by the product permutation
action. More precisely, through the smaller last
break the codimension fraction is at most $1-1/m$,
and afterwards at most $\beta$ to the larger one.
Thus $L_1>A_0/p$ since
$J-(d+d_0)/p>(t-d)/p$. In the high case $n=d_0$
and $w_1=d+d_0/p$ since the group at $k$ is
transitive on the cyclic labels and fixes the
probe labels. Here $L_1=J'$.
On the composite the logarithm of a norm equals
the trace of the logarithm through degree $p-1$.
On increments of grade
$I>\max(A_0,t-n)/p$ the two discarded errors
have grades $>A_0,t-n$ on the respective fields.
The norm increments have grade at least $I$.
Consequently the quotient has coefficient $\gamma-y$,
and trace duality at its last grade gives
\[
              v_F(\gamma-y)=-t+d_0/p,\qquad
               G=(\gamma-y)/D,\quad v_F G=-a .
\]
The denominator gives $B_1=K[G]$. Differentiating
its monic $D^{-p}f(y+DS)$ gives
\[
 \begin{gathered}
   w_1-d=n-\beta d_0,\qquad w_1-n=g,\\
   L_1=a-n+\beta d_0=J'+\delta-n-d_0/p .
 \end{gathered}
\]
For the low case
$pL_1-2A_0=(p-2)t-pn+(p-2)(d_0-d)>0$,
with $n\le\delta+o(1)$. In the high case use
$L_1=J'$. In particular $L_1>2a/p$, hence
$L_1>2(w_1-d)/(p-2)$. By \eqref{abs:line} over $K$
the coefficient $G$ gives the prescribed lower
presentation with scalar
$(\nu_1\circ\Nr_{B_1/N})(\mu^{-1}\circ\Nr_{B_1/K})$.

For the interior variations keep the same coefficient.
At grades $I\ge J'/2$ the norm to $N$ has increment
in grade at least
\[
              \min(pI,I+g)\ \ge\ J/2 .
\]
For the bound, the intermediate elementary symmetric
functions are sums of traces after cyclic preparation
and have gain at least $g$. Here $B_1/N$ is already
cyclic. Also $pJ'/2>\max(A_0,t-R_*)\ge J$ since
$R_*\le\delta$. At the
line half $L_1/2$ we have $pL_1/2>J/2$ in
both cases. For the other norm bound use
\[
              L_1+2g=J+\delta-n+(c-k)/p .
\]
In the high case $L_1=J'$. In the low case with
$k<\kappa$ we have $c=k$, since $T$ stays
irreducible just beyond $k$ and the twist of break
$k$ can give no intertwiner on the group at $k$.
Hence $L_1+2g\ge J-o(1)$ as $n\le\delta+o(1)$.
At $k=\kappa$ use $n\le\beta k+o(1)$ and
$\delta>d_0=k-c/p$, so that
$\delta-\beta k>(k-c)/p$. This proves the
same bound there. Thus all these variations are
trivial on the required units, also through the
line half, with an arbitrarily small loss on the
variation bound. They multiply the scalar by
their full norm pullbacks.

By \eqref{abs:probe} and induction the lower
separation, in ground units, is
\[
                J_\lambda=J'+\delta-\min(\delta,\lambda_1).
\]
Indeed subtract $A_C$ from the lower pair Swan
$m\{p(t-d)-\min(\delta,\lambda_1)\}$ and divide
by $m$. For any fixed variation bound strictly
below $J/2$ the lower prescriptions hold strictly
past this half towards smaller grades on sufficiently
close probes. Lemma~\ref{lf:gain} on $K$ gives the
actual gain $a-J_\lambda$ on these coefficients
and the full separated formula. In particular
\[
        v_F f(\alpha)=-pt+\min(\delta,\lambda_1).
\]
The interior probes give $v_F Q(\alpha)=z_*$, so
$\alpha$ generates $B$ over $F$ and has the required
slots. The scalar in \eqref{abs:transfer} has the
prescribed center by transfer and the upper logarithm
at $J/2$ by the same norm identity, since
$J/2>J'/2$ and $pJ/2>A_0$.

Before restoring the trace scale the two arguments
over $K$ are $D^{-p}f(\alpha)$ and
$(-1)^pD^{-p}U(\gamma)$. The determinant rule for
the scale change cancels the two powers of $D$.
Now
\[
    \Nr_{B_1/N} U(\gamma)=P(\gamma),\qquad
    \Nr_{B_1/K} U(\gamma)=(-1)^{p^2}\Nr_{B/K} f(\alpha).
\]
This gives precisely the two scalar arguments for
\eqref{abs:transfer} with the signs of
\eqref{pair:args}. The two occurrences of $y$ in
the additive term cancel, leaving
$\psi_F(p\Tr_{B/F}\alpha-m\Tr_{N/F}\gamma)$.
These comparisons include tame variations and
therefore the tame representatives. The homogeneous
terms and induction constants contribute only
prime-to-$p$ factors, removed by Theorem~\ref{ret:primary}.
The formula on the stated probes thus follows,
on returning each preparation as in Lemma~\ref{inv:return}.
Apply Lemma~\ref{abs:identify} to prove
\eqref{abs:transfer}.

We next choose the two block presentations and
check all the conjugate comparisons. Write
$\tau=\sigma^i$, $i\ne0$, $h=k/p$, $x_0=d_0/p$,
$q=h-x_0>0$. Use on the conjugate of the minus field
\[
\begin{gathered}
 M_i=(\tau\alpha_--y)/D=u_i\tau M_-+c_i,\qquad
 u_i=\tau D/D,\quad c_i=(\tau y-y)/D,\\
 l_i=l_-^\tau\cdot((\mu^\tau/\mu)\circ\Nr_{\tau B_-/K}).
\end{gathered}
\]
Here $-v_F c_i=t-d-h=a-q$ by $p\nmid pt$.
This is an actual presentation. In fact on grades
$I\ge a/2$ the determinant twist is linear with
coefficient $c_i$, since $pI>A_0$ and $2I>a-q$.
The translation does not change the field, the
commutator or the filtration, and leaves the centered
operators unchanged by the linear rule in
\eqref{split:op}, so the field scalar changes by the
indicated determinant also on a prime. Transport
of scale for the other factor uses
$\psi_K(u_i\tau z)=\psi_K(z)$.

In the low case take the field rules above $a/p$.
The translated field has the rule above $A_0/p$ by
the norm identity. Thus Lemma~\ref{lf:gain} applies
at $r$ by \eqref{abs:low}, giving the actual gain
$a-r$ and the separated formula. The same holds
with the plus block having the rule above any
threshold strictly below $r/2$ and at least $a/p$.

In the high case we verify a more precise assertion,
also for future use. Take the minus field calibrated
above $a/p$. Its different $\omega$ over $K$ in
ground units satisfies $\omega>x$. Otherwise
$a-\omega\ge a-x>2a/p$ gives signed induction by
\eqref{abs:line}. The block is irreducible through
$k$ over $K$, so this would give $\omega\ge\beta h>x$.
The monic of $u_i\tau M_-$ differs from $R_-$ at
gain exactly $h$. Its constant coefficient has
valuation prime to $p$ in integral $K$ units,
$u_i^p-1$ has strictly higher grade, and all other
coefficients apart from the top one start at
positive gain. Translation by $c_i$ costs at least
\[
               q+\min((p-1)q,\omega)>h
\]
by evaluating at the old root. Indeed all nonidentity
relative contacts have grade $\omega/(p-1)$ since
the prime degree permutation action is cyclic on
a tame preparation and the sum is the derivative
excess. Consequently the gain remains $h=a-r$.

On matched lower powers at any grade $I$ satisfying
\begin{equation}\label{abs:translated}
                 2I\ge r,\qquad pI>r+x
\end{equation}
the residuals \eqref{abs:residual} of $M_-,M_i$
on the $K$-scale agree. To see this use
$\mu^\tau/\mu$ on a unit $1+z$ of $K$ in this
range. Its defining ratio for $\mu$ has increment
of grade at least $I+h>A_0/p$. The logarithm of
this ratio differs from the difference of the
logarithms in grades $\ge pI+h>A_0$, since the
error vanishes for identical arguments. Thus the
twist has the logarithm at $c_i$, also on a
determinant since $pI>r+x=a-q$. The preimage of
a power increment on the translated field by
transport differs from the matched increment on
the minus field in grade $\ge I+q$, by coefficient
conjugation and the binomial expansion. The quotient
therefore uses the field prescription, and its
logarithm is the difference of the two logarithms
in the trace since $pI+q>a$. Transporting this
identity and multiplying by the twist proves the
assertion. It applies through $r/2$ by the present
bound on $r$. In the minimal powers the changed
multipliers differ by grade at least $I+h>a/2$
at that half. The proof of Lemma~\ref{lf:gain}
now gives the separated formula, since
$3I+h>a$ and $pI+h>a$ and the residuals agree.
The same proof works with a plus block of strictly
larger gain from the minus and the same residuals
through $r/2$.

First suppose $0<v<r/2$. Use projection at $C_-$
on this fixed monic. By the lower table and
Theorem~\ref{proj:main} take $C_+$ on the very same
field with character $l_-\chi$, $\Sw\chi=mv$.
Take a threshold $b$ above $v$ but below $J'/2$
and at least $a/p$ in \eqref{abs:transfer}.
Thus the upper monic is the same with change
$\chi$. In nonidentity summands this character is
invisible on the groups at and above $r/2$.
Divide by the minus diagonal. The identity summand
gives by lower projection the quotient
\[
       \gamma_B(\chi,\Psi)/\gamma_B(1,\Psi),\qquad
                 \Psi=\psi_K\ell_{R_-}(D^{-p}\,\cdot).
\]
For $Z_*=\prod_{i\ne0}U_-^{\sigma^i}(\alpha_-)$
the other factors give $\chi(Z_*)^{-1}$ by the
calculation just made and the determinant scale
change. As $P_-'(\alpha_-)=Z_*D^{p-1}R_-'(M_-)$,
we have $\psi_F\ell_{P_-}=\Psi(Z_*^{-1}\,\cdot)$.
This is exactly the change to the upper quotient
of Theorem~\ref{proj:main}. Restore the diagonal
by Proposition~\ref{diag:comparison}.

Now suppose $r/2\le v<r$. We choose the block
presentations to have gain $q_0=a-v$ and equal
residuals on matched powers through $v/2$.
If $v\ge a/2$ use the two calibrations above $a/p$
and Lemma~\ref{lf:gain}. Otherwise start with the
minus coefficient $M$ calibrated above $a/p$ and
the change $\chi$ as before. On field increments
in grades $I\ge v/2$ or $I>a/p$, write
\[
         \chi(1+Y)=\psi_K\tr(E\mathcal L(Y))
\]
for a last column of order $v$. This is possible
since $pI>v$ and by last coefficient duality.
Edit the plus presentation to $M+E$, retaining the
entry as $v<a/2$. A matched power multiplier changes
in grade $\ge I+a-v>a/2$, hence its quotient uses
the deep linear rule. The contribution cancels
the difference of logarithms against $M$ since
$2(I+a-v)>a$ and $pI+a-v>a$, by the cyclic
calculation of Lemma~\ref{lf:gain}. The change
against $E$ is trivial since $I+a-v>v$.
This proves both the residual assertion and the
prescription above $a/p$ on the new field. Thus
the identity pair uses the actual two monics by
the same divided calculation. The nonidentity
ones use those already checked because $v<r$.
In the high case the plus monic also has derivative
excess $>x$. Indeed its gain from the minus monic is
$a-v>h>x$. On differentiating the difference each
term therefore has weight $>-(p-1)a+x$. The same
termwise bound holds on the minus monic by distinct
power weights. This proves the assertion without
any choice of a first mark of the plus block.

We verify the residual identity on the upper fields.
For either low block one has
\[
                  \omega_{B/K}\ge\beta(\delta-d_0).
\]
Indeed its last projective break $pa-j/p$ is less
than $p(t-d)-\delta$, so $j/p>\delta-d_0$.
If the bound fails then $a-\omega_{B/K}>J'>2a/p$,
and \eqref{abs:line} would induce the block with a
step of mark $<j$. Consequently in both cases
\begin{equation}\label{abs:errors}
 \max\{x_0,A_0-\omega_{B/K}-J',\lambda\}
                                 < (p-2)v/2.
\end{equation}
For the low step the three bounds are $\le\delta/p$,
using $A_0-J'=d_0/p+\delta-d_0$ and
\eqref{abs:omega}, and use \eqref{abs:low}.
For the high step they are $\le x$ by $\omega_{B/K}>x$
and $\omega_Q=px$, and use $(p-2)r>4x$.

On matched lower powers in grades $I\ge v/2$
the extra factor in the upper residual is
\[
   \mu(\Nr_{B/K}(1+Y))\,
        \psi_F\Tr_{B/F}(-y\mathcal L(Y)).
\]
The multiplication matrices differ in grade
$\ge I+q_0>a/2>A_0/p$. Apply the logarithm of
$\mu$ to the norm ratio. The determinant identity
leaves an error of grade at least
$pI+q_0\ge a+(p-2)v/2>A_0$, since it vanishes
when the two matrices coincide. Thus the extra
factors agree. For matched upper slots the two
expansions in lower powers agree up to grade
$I+J'-v$. Indeed the linear expression $y+DM$
is common, while in reducing $Q(y+DM)$ the only
change comes from $D^pM^p$ and has grade at least
$-p(d+a)+q_0=z_*+J'-v$. Further multiplications
lose no more by the lower gain $q_0\ge J'-v$.
On passing to these powers in the same field
the quotient has grade $\ge I+J'-v>J'/2>A_0/p$,
where the upper field prescription holds by the
norm identity. The error in subtracting the
logarithms has grade at least
$pI+J'-v>A_0-\omega_{B/K}$ by \eqref{abs:errors}.
This proves equality of the upper residuals.

Finally
\[
 v_F P_-(\alpha_+)=-m(d+a)+(a-v)+(p-1)(a-r)
                                  =pz_*+J-v
\]
by the lower gains. Thus the upper gain is $J-v$,
and Lemma~\ref{abs:two} applies by \eqref{abs:errors}.
In the $\tau$ summand of Mackey put
\[
    A_\tau=U_-^\tau(\alpha_+),\qquad
    B_\tau=(-1)^p U_+(\tau\alpha_-).
\]
The scale change cancels both powers $D^{-p}$
as in \eqref{abs:transfer}. The two norms of
$A_\tau,B_\tau$ to $K$ are equal. Thus one can
multiply both field characters by the pullback
of $\mu$ without effect on the product, leaving
exactly $\widehat l_+,\widehat l_-^\tau$.
Multiplication over $\tau$ gives the two upper
oriented arguments by \eqref{abs:transfer}.
The additive exponent sums to
$m\Tr_{B_+/F}\alpha_+-m\Tr_{B_-/F}\alpha_-$.
The argument with all tame twists identifies the
tame representatives, and Theorem~\ref{ret:primary}
removes the remaining homogeneous factors as before.
Return by Lemma~\ref{inv:return}.
\end{proof}

\subsection{Changing a block with the opponent fixed}

Use a cyclic step
with $pe\le c$. It is enough that the step have the
properties \eqref{abs:data}--\eqref{abs:distances}
and that $c>0$. Put
\[
           k'=mJ'=p^2 J-(p-1)c,\qquad
        \rho_0=p(\delta-d_0),\qquad A=ma=k'+p\rho_0.
\]

\begin{definition}[The varying column]
Use integral orders for the projection at $C$.
Choose $\eta$ just larger than $pe$ with $\eta<k'$
and $p\rho_0+\eta$ integral prime to $p$ after
tame scaling. This is possible since $pe\le c<pJ<k'$.
On the minimal monic $R$ of $C$ make a single
last column change
\begin{equation}\label{abs:edit}
                  R_z=R+[z]H,\qquad
                   \nu(H)=-pa+(p\rho_0+\eta)/m .
\end{equation}
Here the valuation is in ground units and a single
reduced power realizes this weight since $p\nmid A$.
Use the centered prescription at relative order
$k'-\eta$, on the original representation at zero
and with extension to the lower units, residue and
prime as in Lemma~\ref{intp:digits} and its proof
of extension. More precisely at zero the step is
the identity with the original character, including
on the new prescribed subgroup. The value there
on the varying increments has bounded-degree digits
by \eqref{split:square} on the fixed action and
the last column trace. Take $C_z$ by the degree-$p$
inverse and $X_z=\Ind_{K/F}(\mu C_z)$.
\end{definition}

\begin{lemma}[Variation of a block]\label{abs:special}
The entries $X_z$ are totally wild scalar attachments
at $s$ with the original symbol and with the same
$v$ against $Y$. If the full comparison with $Y$
holds for $z\ne0$ on arbitrarily large unramified
enlargements of degree prime to $p$ of the prepared
grid, it holds for $X,Y$.
\end{lemma}
\begin{proof}
For $z\ne0$ the comparison with $C$ has Swan
$pA-(p\rho_0+\eta)$ by the single change and
the lower table. The two entries therefore agree
on the group at $s'=p(t-d)-\delta$, since
$J_C(s')=k'$ and their distance is $k'-\eta$.
After induction the same scalar at $s$ is retained,
and the full denominator against $T$ forces wild
irreducibility. In particular the tame representative
of $X_z$ against $T$ is fixed by
Lemma~\ref{br:difference}.

Let $D$ be a block of $Y_K/\mu$, using an unramified
orbit field if necessary. Its loss from $C$, i.e.,
\[
       m s'-p S_K(C,D)/\dim D ,
\]
is $pe$. In the irreducible case this follows by
induction. In the split case the $p$ losses sum to
$me$. They are equally the losses of a single
block from the $p$ translates $C_i$. The loss
between two translates is $c$ by
\eqref{abs:distances}. If any loss exceeds $c$
the others are $c$, impossible since $pe\le c$.
If one is less they are all equal by the
ultrametric. This proves the assertion including
equality and unramified orbits. Thus the order at
$C$ is $k'-pe>k'-\eta$, and the change preserves
it. This proves the assertion on $v$.

Normalize by unramified twists and take fixed grids
and precisions before increasing the residue dimension.
We give the bounded-degree argument for the return,
using Lemma~\ref{intp:digits}. The arithmetic values
against $Y$ divided by those at zero have bounded
primary digits, and constant tame representatives.
Indeed use induction and the fixed opponent $D$.
Place the actual presentation of $C$ in
Proposition~\ref{split:list}. The departure of $D$
in the common list is strictly earlier than the
edit by the order just computed. The new monic
therefore retains the old initial on this opponent.
In the opposite evaluation the constant block in
powers of $R$ is initial on $R_z$, since the added
term has strictly higher weight there than the
separating term. This is precisely the argument
in the first part of Lemma~\ref{lf:special}.
Hence the monic ratios on fixed fields are principal
and the arguments on the moving field have fixed
initial. Use \eqref{pair:central}, with the lower
scalars of bounded degree, restoring the scale by
the determinant. This uses only the comparison
through $p$ or the strict comparison in degree
$m$ against degree $p$. For an orbit use its
fixed unramified base and the norm pullback of
the moving scalar. The same proof works with any
fixed test of degree $p$ sufficiently close to $T$
in the sense of order less than $pJ$ at $T$.
In fact it agrees with $T$ at $s$, so its restriction
has loss zero in the displayed formula. For a test
departing just earlier the loss is negative. This
holds for each block separately by scalarity, with
bounds uniform on the fixed grids. The arguments
also apply to $T$ itself. The orders and precision
of all principal ratios are bounded independently
of the residue enlargement. On an initial of fixed
weight and residue only the ratio of prime values
is needed.

Here are details on recovering the actual upper
monics. Use the fixed $Q$ and \eqref{abs:slots}.
The leading relation is fixed, by the tame test
against $T$ and the injectivity of the $m$-th
power on graded residue values. Choose in ground
units
\[
 J/2<\beta_0<\beta_1<t/2,\qquad
 \theta<J-\beta_1,\qquad
        3\theta>J,\quad 2\theta+t>2J,\quad\theta>t/p .
\]
Use $\theta$ close enough to $J/2$ and the other
two sufficiently close to $J/2$. The field
calibration of Corollary~\ref{abs:cal} implies
\eqref{intp:quadratic} above $\theta$ by the
preceding strict prescription, with $3\theta>J$.
Use the interior column in \eqref{intp:denom}
with $g=pJ$, multiplying all bounds here by $p$
to use that equation. Its variations of orders
$<\beta_1$ still agree with $T$ at $s$ by the
lower table, the projection and $\beta_1<J$.
The preceding fixed-test calculation therefore
gives bounded-degree digits for every quotient
required in Lemma~\ref{intp:odd}, including the
negative variation, on the original parameter
space. The unvaried monic evaluations have
principal ratios by the fixed initial. Hence
the recovery following \eqref{intp:denom} gives
bounded-degree coefficients of the actual upper
monics through all gains $<\beta_0$, including at
zero. In this use there is just one moving field.
Complete the tails with the tails at zero.
The edit has order $\le J-\beta_0<J/2$, so it
retains the entry and the strict rule above $J/2$.
The centered rule at that half persists as well.

On these exact bounded monics the full field values
on arguments of fixed weight and initial, divided
by the corresponding values at zero, have bounded
primary digits. For principal units take the fixed
interior tests of Lemma~\ref{intp:generators} at
$Q$, with $u=Q(A_z)$ of valuation $mz_*$ prime
to $p$ and $A_z$ the upper coefficient. On their
ratios the strict comparisons just proved read
the moving scalar by \eqref{pair:central}, since
the other values are on fixed fields with principal
ratios and the traces have bounded digits. These
tests need only ordinary split prescriptions, so
their perturbations can be constants as in that
lemma. Tame norms of the ratios give fixed generating
initials on every original grade. Use successive
division in Lemma~\ref{intp:digits}. The center
gives residue lifts and a ground prime, and the
test $T$ gives the value on $Q(A_z)$. Bezout's
identity with $m$ now gives also the prime ratios.
In this argument fixed character values cancel
before taking digits. In particular the normalized
ratios have uniformly bounded primary order.

We may recalibrate these representatives by
Corollary~\ref{abs:cal} down to any
\[
          (t-R_*)/p<b_0<J/4,\qquad
                         (p-2)b_0>\delta/p .
\]
Indeed $t-R_*\le J+\delta/p<3J/2$ and $p\ge11$,
so such a choice is possible. The same bounds
on digits persist. At each grade the discrepancy
on a residue basis has bounded digits. The perfect
pairing has fixed initial and uses linear inversion.
Values on the changed representatives are read on
matched increments with the strict correction at
$1+V$ of Lemma~\ref{abs:two}. Alternatively repeat
the fixed-test generation after each edit, using
only the centered half and the new bounded monic.

Calibrate the fixed opponent likewise. At any
trial gain $h\le J/2$ the divided comparison on
these very monics holds by Lemma~\ref{abs:two}.
For $h>J/2$ the order of their split pair is
strictly below $mJ/2$. Indeed edit both to the
same monic with a change of order $<J/2$.
At and above the half the two scalar prescriptions
then coincide, since on matched powers the
correction is \eqref{abs:matched} and the linear
edit there is invisible. Use Theorem~\ref{proj:main}.
Thus if $v\ge J/2$ the gain at every nonzero
parameter is $e$ and the leading difference is
fixed. For the latter assertion take the tame
representative of the known pair and use the norm
on the unique initial slot in the difference of
monics. This norm has a fixed nonzero factor times
the $m$-th power of the residue coordinate.
By Lemma~\ref{intp:digits} the same gain and
initial hold at zero. Formula \eqref{pair:central}
therefore gives constant tame representatives and
primary central ratios of bounded degree on all
parameters.

If $v<J/2$ the difference of monics has gain
$>J/2$ off zero and therefore at zero. Make the
edits to the fixed opponent monic. The values on
this field still have bounded-degree ratios by
the same strict tests. The quotient character
to the opponent has order $mv$ off zero by
projection, with fixed leading character by the
known tame representative. In detail the norm
to $F$ of the leading Tate coefficient gives the
argument of ground tame variation by
Theorem~\ref{proj:main}. At the fixed valuation
this recovers the leading coefficient by the
same $m$-th power, hence its additive character
on the last grade. These vanishing and leading
equations on all residue basis lifts persist at
zero. The quotient Tate calculation has bounded
primary ratios since the closed-half coefficients
can be recovered by linear functionals grade by
grade, their initials are fixed, and one evaluates
on arguments of fixed valuation and residue.
This is the last calculation of
Lemma~\ref{lf:special} on the fixed field.

In either case compare at one nonzero point for
normalization. The tame representatives agree by
constancy. Theorem~\ref{ret:primary} leaves a
primary discrepancy, whose ratios have bounded
digits and whose generic values are one.
Lemma~\ref{intp:digits} gives one at zero, and
Lemma~\ref{inv:return} gives the comparison on
the original base. Each assertion of the argument
applies on the further testing fields, with the
same strict inequalities.
\end{proof}

\subsection{The two cyclic fields supporting a line}

Suppose now $pe\le c_i$ at a least step on each side.
The following preparation uses only
Lemma~\ref{abs:special} with fixed opponent. Use both
entries successively, returning the inner comparison
before applying the outer specialization. All upper
bounds on final marks and differents in this preparation
allow arbitrarily small positive tolerances. We suppress
these only in estimates with strict final margins.
The resulting questions concern line inductions
from towers $M_i/K_i/F$ with cyclic steps of degree
$p$ and breaks $k_i,j_i$ in their respective integral
units. For one tower omit the subscript. Its last
permutation break $\Lambda$ and wild different
$\omega$ are
\begin{equation}\label{abs:tower}
 \Lambda=\max(k,\beta k+j/p),\qquad
 \omega=\beta k+\beta j/p=\beta\Lambda+\beta\min(k,j)/p .
\end{equation}
This follows by subgroup numbering on the fiber
and transitivity of the different. The labels are
transitive through $\min(k,j)$ by that same
subgroup change and transitivity on the first labels.

\begin{lemma}[Bounding the second mark]
On a joint Sylow preparation the second mark can be made
at most $j_0+pe/(p-1)$, where $j_0=p\rho_0/(p-1)$,
with the stated tolerance.
\end{lemma}
\begin{proof}
Here is the preparation in detail. Compare $C,V_T$
of \eqref{abs:normalize}. Write $j,j_T$ for their
marks over $K$ and $j_0=p\rho_0/(p-1)$. Then
$\min(j,j_T)\le j_0$, with equality for unequal
marks. Indeed their tensor with the second dual
has Swan $pA-p\rho_0$ prime to $p$. Its last
projective break is at most
$A/p-\min(j,j_T)/p$. By the first and last
break formula in Lemma~\ref{wit:tensor} its first
mark is at least $p\min(j,j_T)-p\rho_0$,
and at most $\min(j,j_T)$ by inherited twists.
For unequal marks its last nonscalar action comes
from the factor with smaller mark alone. Its
conjugation character thus gives equality at both
ends. This argument also applies to any edit
preserving the attachment. If
\[
                         j>j_0+\eta/(p-1),
\]
make the edit \eqref{abs:edit}. The new mark is
exactly $j_0+\eta/(p-1)$. Indeed the old and new
tensor has coprime Swan $pA-p\rho_0-\eta$,
its mean strictly above the last projective
break of the old entry by the displayed inequality.
At the mean the tensor is scalar, so the new block
also acts by a scalar. The preceding argument with
$p\rho_0+\eta$ forces a smaller new mark and then
gives its value. Otherwise keep the block. Thus
the final mark is bounded by $j_0+pe/(p-1)$.
Least cyclic steps are available on a joint Sylow
preparation, including for these blocks by the
fixed direction argument of Lemma~\ref{hp:first}
on the first twist group. The tame quotients for
$K,F$ agree under inclusion, so the preparation
can be taken on $F$.
\end{proof}

\begin{lemma}[Choice of the two line fields]
Up to arbitrarily small positive tolerances, the line fields
can be chosen with the bounds \eqref{abs:lowfields} and
\eqref{abs:highfields} in the low and high cases, respectively.
\end{lemma}
\begin{proof}
For a low step $k\le\kappa$ put $Z_*=R_*/\beta$.
We obtain
\begin{equation}\label{abs:lowfields}
 \begin{gathered}
 k\le Z_*,\qquad R_*\le\omega\le\delta+e/p,
    \qquad \Lambda\le Z_*+e/(p-1),\\
 k<\kappa\ \Longrightarrow\ j\ge k\ge pe,\qquad
 k=\kappa\ \Longrightarrow\ \delta\ge(1-1/m)\kappa .
 \end{gathered}
\end{equation}
Indeed $d=\beta k\le d_0<\delta$ and the upper
different bound follows by substitution of the
mark bound and $c\le k$. If $k<\kappa$ then
$c=k$ by irreducibility through this index and
$j_T=p\kappa-(p-1)k>k$ by subgroup change.
The original block has $j\ge k$, whence $j_0\ge k$.
The edited block therefore still has $j\ge k$.
If $j=j_T$ we have $\omega\ge\beta\kappa$,
otherwise $j\ge j_0$ gives $\omega\ge\delta$.
Also $j\le j_T+pe/(p-1)$ by the unequal-mark
assertion. If $k=\kappa$ then $j_T\le k$ and
the same reasoning gives $j\le k+pe/(p-1)$,
while $\omega\ge\beta k$. The bound on $\delta$
follows from the proof of Lemma~\ref{hp:high}, since
$q_0(\kappa)\ge\kappa$ and
$F_X(\kappa)=\kappa/m$. Combining the resulting
bound $\Lambda\le\kappa+e/(p-1)$ with
$\beta\Lambda\le\omega$ proves \eqref{abs:lowfields}.

When a step is high, use \eqref{abs:high} and put
\[
   L=px+e=t-x-v,\qquad K_*=L/\beta,\qquad
                R_c=x+L/m,\quad u=\delta/p=x+px/m .
\]
Every high step can give a tower with
\begin{equation}\label{abs:highfields}
 \kappa<k,\qquad L\le k\le j\le K_*,\qquad
             (1-1/m)k\le\omega\le(1+1/p)L .
\end{equation}
Indeed $pe\le c$ says $L\le k$, and the bound
for $j$ is $\kappa+\eta/(p-1)$ approaching $K_*$
from above. If $k\le K_*$ keep this cyclic step,
using the original $j\ge k$ if no edit is made.
For $k>K_*$ make an edit with bound $j_*<k$.
The new first mark is exactly $j_*$. Its block is
irreducible through $j_*$ and the conjugates are
disjoint there, since their common order in
\eqref{abs:distances} is $mr\ge k>j_*=J_{C_z}(j_*)$.
The group at $j_*$ permutes these irreducible types
transitively. Immediately afterwards the block
splits and the induced representation can no
longer be irreducible, by Clifford theory on the
cyclic quotient. Take the new least step and use a
slightly larger tolerance for the second edit.
This proves \eqref{abs:highfields}. The new step
still has $pe\le c$ because $j_*>L$. In all
uses with an upper bound on an actual mark we
retain the indicated small error separately
from exact comparisons between two marks.
\end{proof}

\subsection{A comparison on the line fields}

\begin{proposition}[Direct comparison on the line fields]\label{abs:direct}
Suppose $pe\le c_i$ on both least steps. The full
comparison holds in each of the following cases.
\begin{enumerate}
\item Both steps are low.
\item At least one step is high, and
$(p-1)v>t+x$. This includes every mixed pair.
\item Both steps are high, $\kappa<L$, and with
$K$ the larger original least mark,
\[
        x+\beta L-\beta(1-2/p)(K_*-K)_+<(1-2/p)t .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Make the preparations just proved. Put $C_*=1-2/p$.
For a high step put $\bar K$ equal to $K_*$ in
case (2) and to $\min(K,K_*)$ in case (3). Then
\[
 L\le\bar K\le K_*,\qquad k_i\le\bar K,\qquad
 w=t-\beta\bar K-L/p,\qquad C_*w>x+2L/m .
\]
Indeed the last inequality is precisely
$x+\beta C_*\bar K+L/p<C_*t$. In case (2) this
says $x+\beta L<C_*t$, equivalent to its hypothesis.
For a mixed pair $pe\le\kappa$ on the low side,
hence $L\le\kappa$ and $x+\beta L\le\delta<C_*t$.
For high fields
\[
  t-\omega_i\ge w,\qquad
  t-\Lambda_i\ge w-L/[p(p-1)],\qquad
                  \beta(t-\Lambda_i)>x .
\]
For the last inequality use $C_*w>x+2L/m$.
For low fields $\Lambda_i\le\delta/\beta<s$,
as checked in the low estimate below. Thus $t$
is beyond all the last breaks, also in the high
case since $C_*w>x+2L/m$ gives
$t-\Lambda_i>u$ when $L\ge px$.

For a line on a field $M$ in the calculation let
$\omega_M$ be its normalized wild different.
All source lines have order $t-\omega_M$ by the
subgroup rule beyond the last permutation break.
Take a coefficient $\alpha_M$ with
\begin{equation}\label{abs:field}
 v_F\alpha_M=-t,\qquad
 \theta_M(1+y)=\psi_F\Tr_{M/F}(\alpha_M\mathcal L(y)),
                  \qquad v_F y>(t-\omega_M)/p .
\end{equation}
This uses the commutative logarithm and its truncated
inverse with trace duality. The same prescription
is taken for the unvaried probes. Their last break
is $n/\beta$ and their coefficient is $\gamma$.

We first describe the internal contacts on a high
field. For two embeddings define their relative
contact to be $t$ plus the valuation of the difference
of the two coefficients. For distinct embeddings
of $M$ this is
\begin{equation}\label{abs:contacts}
    x+j/m\ \text{on one fiber over }K,\qquad
    x+k/m\ \text{on different fibers}.
\end{equation}
Indeed in \eqref{abs:normalize} write
$C=\Ind_{M/K}\nu_0$. Then $a-j/p=t-\Lambda-x>0$
and
\[
   a-\beta j/p-(t-d)/p=\beta(t-\Lambda)-x>0 .
\]
Thus the last nonzero grade of $\nu_0$ is
$a-\beta j/p$ in our units. On grades
$>(t-d)/p$ divide \eqref{abs:field} by the
norm pullback of $\mu$ using $y,D$ as in the proof
of Proposition~\ref{abs:common}. The determinant
identity applies on these grades, and the resulting
coefficient $M_0=(\alpha_M-y)/D$ has order $a$
by trace duality. Since $ma$ is prime to $p$,
its relative displacement on the cyclic fiber
is exactly $j/m$, giving the first assertion.
For $\tau$ moving the first field, evaluation of
the monic of $M_0$ on $\tau M_0$ gives valuation
$-pa+k/p$ by the change of the constant term,
as in the proof of \eqref{abs:translated}.
The $p$ contacts relative to $M_0$ therefore sum
to $k/p$. All equal $k/m$ by the ultrametric
since the internal contacts are $j/m\ge k/m$.
The change of $D$ has relative grade $\ge k/p$,
and that of $y$ contributes no initial since
$k/p>x+k/m$ by $k>\kappa$. This proves
\eqref{abs:contacts}. In particular all internal
contacts are at least $R_c$.

\subsubsection*{The norm estimates}

On a composite factor $B$ of two fields at contact
$r_1$, use
\[
     I=(t-r_1-\omega_B)/2,\qquad D_M=\omega_B-\omega_M
\]
for either projected field $M$. The contact may be
truncated to a fixed cut. We will verify, with
strict margins,
\begin{equation}\label{abs:stationary}
 \begin{gathered}
     C_*(t-\omega_M)>r_1,\qquad mI>t-\omega_M,\qquad
                r_1+\omega_B-2A_M/p<C_*t ,\\
             A_M=\omega_M+\beta T_M .
 \end{gathered}
\end{equation}
Here $T_M$ is any length in common units through
which the relative wild group is transitive on
$m$ labels, with zero allowed and used also for
smaller degrees. Indeed on increments of grade
$\ge I$, the norm increment has grade at least
$\min(I+D_M,pI)$ by Newton's identities in degrees
$<p$ and the trace ideal. The error in replacing
its logarithm by the trace of the logarithm has
grade at least
\[
                     \min(mI,pI+\beta T_M).
\]
Terms below degree $p$ cancel. For the remaining
degrees below $m$ group the monomials in the
conjugate increments into orbits of exponent
vectors. If $T_M>0$ none is fixed by the indicated
transitive group, as the sum of the exponents is
positive and less than $m$. On each conjugate
vector the orbit has size at least $p$ throughout
this interval. The stabilizer field thus has
relative wild different at least $\beta T_M$ by
the permutation integral, and the orbit sum is
its trace, even if values coincide. The same
estimate applies to terms of degrees $\ge p$
in the norm increment itself. By
\eqref{abs:stationary}, $I+D_M>(t-\omega_M)/p$
and $pI+\beta T_M>t-\omega_M$, as required.

Thus for an actual contact through the cut the
line quotient has coefficient the difference on
the entire stationary half and order $2I$ in
common units. Its quadratic prescription there
follows by trace duality since $3I>2I$. For a
larger contact the strict calculation at the
cut gives the corresponding upper bound on the
order. Induction from $B$ gives Swan contribution
$[B:F](t-r_1)$, an upper bound in the truncated
case. For later use, put $\Lambda=\max_i\Lambda_i$.
Two general bounds are
\begin{equation}\label{abs:composite}
 \omega_B\le(1-1/m)\Lambda+\omega_M/m,\qquad
        \omega_B-2A_M/p\le\beta\Lambda-\omega_M/p
\end{equation}
where in the second use the full interval $T_M$.
For the first, projection of embeddings to $M$
does not increase the number of orbits. The
fraction of invariant dimensions for $B$ is
at least $1/m$ times that for $M$. Integrate
to $\Lambda$. For the second the last relative
break is at most $\Lambda-\omega_M$ by the
subgroup rule. Outside the initial transitive
interval all orbit sizes are at most $p$,
since the relative degree is at most $m$.
Hence $D_M\le\beta(\Lambda-\omega_M)+\beta T_M/p$,
which gives the assertion.

\subsubsection*{Low fields}

For a low side $e\le\delta/(p-1)<t/p<J/2$
by $pe\le c\le k$ and $\beta k<\delta$. Put
$\rho=(\delta+e)/p$. Then
\begin{equation}\label{abs:lowestimate}
              \beta\Lambda_i\le\delta,\qquad
            \rho+\beta\Lambda_i-R_*/p\le\delta .
\end{equation}
To check this put $a_1=\delta-R_*$. We have
$\beta\Lambda_i\le R_*+e/p$. This suffices for
both bounds when $(p-1)a_1\ge2e$. In particular
this holds at $k=\kappa$ by \eqref{abs:lowfields},
since $a_1\ge R_*/p$ and $e\le R_* /(p-1)$.
Otherwise use $k<\kappa$ and
$\beta\Lambda_i\le\delta+e/p-\beta e$
by \eqref{abs:tower}. The second left side is
then at most $\delta+(a_1-(p-3)e)/p$.

For low pairs, including two copies of one source,
take contacts through $\rho$. For a low source
and a probe take contacts through $u=\delta/p$.
The last bound of \eqref{abs:stationary} follows
from \eqref{abs:composite} and \eqref{abs:lowestimate}
since $\omega_M\ge R_*$. If the probe has larger
last break use $u+\beta R_*\le\delta$.
For the second bound use
\[
   \rho+\Lambda\le(p+1)\delta/(p-1)
                         <(1-2/(p(p-1)))t .
\]
For the first use $\omega_M\le\delta+\delta/(p(p-1))$
and
$1/(p-1)+C_*(1+1/(p(p-1)))<1$.
All estimates allow the small errors for probes
and preparations and a slight increase of the
contact cut.

\subsubsection*{Fields with a high step}

For a mutual pair with at least one high field
use contacts through $R_c=x+L/m$.
For either side
\[
 t-\omega_i\ge w,\quad
 t-\Lambda_i\ge w-L/[p(p-1)],\quad
                \omega_i\ge\beta L .
\]
For a low field here use
$\Lambda_i\le\kappa+e/(p-1)\le K_*$,
$\omega_i\le\delta+e/p\le(1+1/p)L$ and
$R_*=px\ge\beta L$ since $L\le\kappa$.
The first inequality of \eqref{abs:stationary}
follows from $C_*w>x+2L/m$. The first bound
of \eqref{abs:composite} gives
\[
\begin{aligned}
 2m I-2(t-\omega_i)
 &\ge (m-1)(w-L/[p(p-1)])-mR_c-(t-\omega_i)\\
 &>(2p-2)w-3L/p>0 .
\end{aligned}
\]
Indeed $t-L\le w+L/p$, $t-\omega_i\le w+2L/p$
and $w>2L/(p(p-2))$.

Choose the field with largest last break. If this
can be taken high denote it by $M_h$, the other
by $M_l$, with indices $h,l$ only for this
calculation. For the side $M_h$ use
\eqref{abs:composite} to get
\[
   r_1+\omega_B-2A_h/p
    \le R_c+\beta\Lambda_h-\omega_h/p
    \le x+\beta C_*\bar K+L/p<C_*t.
\]
The second inequality is obtained by substituting
$k_h\le\bar K,j_h\le K_*$ in \eqref{abs:tower}.
For two high sides of equal last break this suffices
for both.

Suppose $\Lambda_l<\Lambda_h$. Set $B'=M_l K_h$
in the chosen factor. The group at $\Lambda_h$
fixes $M_l$, and its intersection with the group
fixing $K_h$ is transitive on the cyclic fiber.
Thus $B/B'$ is cyclic of degree $p$ and its break
in common units is $b=\Lambda_h-\omega_{B'}$.
Here the subgroup numbering at $\Lambda_h$ is
already affine, since the labels of $B'$ are fixed
just beyond this break. This holds also when
$\Lambda_h=k_h$, taking the intersection at that
index. If $B'/M_l$ is wild with cyclic break $b_1$,
then $b_1\le\Lambda_h-\omega_l=b+\beta b_1$,
so $b\ge b_1/p$. The relative action over $M_l$
is therefore transitive through $b_1$, by subgroup
change on the fiber. We may take
$A_l=\omega_l+\beta b_1=\omega_{B'}$. If $B'/M_l$
is trivial or unramified take $A_l=\omega_l=\omega_{B'}$.
An automorphism of $B/B'$ moving the fiber changes
the coefficient difference by an element of grade
$-t+x+j_h/m$ by \eqref{abs:contacts}. Its relative
displacement on any nonzero element is at least
$b/p$. Consequently $r_1\le x+j_h/m-b/p$, even
after truncation, and
\[
 r_1+\omega_B-2 A_l/p
 \le x+j_h/m+C_*\Lambda_h
 = x+\beta C_* k_h+\beta j_h/p
 \le x+\beta C_* \bar K+L/p<C_*t .
\]

For a mixed pair where the low last break is at
least the high one, use $\bar K=K_*$ and
$\Lambda\le\kappa+e/(p-1)=K_*-e$.
Thus $\omega_B-2A_M/p\le\beta\Lambda-\omega_M/p
\le\beta L-(\beta^2-1/p)e$ by $\omega_M\ge L-e$.
Since $0\le e\le\kappa/p$ we have
$L/m\le\beta(\kappa-L)+(\beta^2-1/p)e$
by checking the endpoints. This gives
$r_1+\omega_B-2A_M/p\le\delta<C_*t$.

For a high field and a probe take contacts through
$u=x+px/m$. The latter has $\omega_N=px$,
$\Lambda_N=\kappa$. The product is one total
field since the group at $k_i$ is transitive
on the source embeddings and fixes all probe
embeddings. Thus $\omega_B=\omega_i+px/m$.
Indeed through $k_i$ the size of each orbit of
pairs is $m$ times the size on the probe, and
afterwards only the source contributes.
Use $A_N=\beta k_i+x$ from relative transitivity
through $k_i-px$. Then
\[
 r_1+\omega_B-2A_N/p
 \le x+\omega_i-2\beta k_i/p
 \le x+\beta C_*\bar K+L/p<C_*t .
\]
The ordinary $A_i=\omega_i$ on the source is larger
by $j_i\ge k_i>\kappa$. In particular
$pI>t-A_N\ge w+L/p-x>t/p$.
Indeed $w-x>2w/p+2L/m>(t-L)/p$.
The other bounds follow from $u\le R_c$ on
the source and $u<C_*(t-px)$ on the probe.
Again a sufficiently small increase of the contact
cuts is allowed.

\subsubsection*{Recovering the two presentations}

On a low source all internal contacts are at least
$u$. Otherwise a factor in the endomorphism
induction would have mean break $>s$ by the exact
calculation on the two copies. This contradicts
scalarity above $s$. For a high source this follows
from \eqref{abs:contacts}. We claim
\[
                      v_F Q(\alpha_i)=z_* .
\]
If not, take an interior probe arbitrarily close
to $\delta$ with $\lambda_1\ne pt+v_F Q(\alpha_i)$.
At a fixed probe embedding the mean relative
contact over the source embeddings is
$\min(\lambda_1,pt+v_F Q(\alpha_i))/p$ by the
product formula, averaging first over the probe
embeddings and using transitivity. If below $u$,
all contacts equal this mean by the internal
bound. If above $u$, all are at least $u$ and
one is larger, so the truncated mean at a cut
slightly above $u$ is still strictly larger.
Both contradict \eqref{abs:probe} by the exact
or truncated Swan calculation. The denominator
of $z_*$ gives generation and the stated slots.
The same mean argument now gives contact exactly
$\min(\lambda_1,\delta)/p$ at every probe.
For the interior probes the mean $u$ combined
with the internal bound forces equality also
at the endpoint.

For the interior variations there is a useful
additional precision. The difference of coefficients
has order $s$ with full denominator $p^3$. Hence
$M_iN$ is total of degree $p^3$ and over $M_i$
the powers of $\gamma-\alpha_i$ have distinct
fractional grades. The derivative of
$f(S+\alpha_i)$ gives
\[
   \omega_B-\omega_i=n-\beta\delta,\qquad
                  I+D_N=(J+\omega_i-n)/2 .
\]
This last bound is at least $J/2$ up to the
arbitrarily small probe error. The terms of
degree at least $p$ in the norm increment have
grade $>t-n$ by the same monomial estimates
in \eqref{abs:stationary}. Thus the norm reaches
all the required interior variations up to a
bound tending to $J/2$. This sharper use of the
norm concerns the increment itself.

Use the actual line and its complete scalar in
\eqref{abs:field}. For any exact calculation
against another such line, Tate's formula
\eqref{ret:line} on the composite with the trace
scale uses the coefficient difference. Indeed
one can scale first to conductor one, then undo
the determinant of the scale. The two partial
norms over all factors of the tensor algebra
give the two oriented monic evaluations by
the product over embeddings. The traces give
the additive exponent of \eqref{pair:central}
by transitivity with the opposite degrees.
The tame representatives therefore agree on
all twists. Permutation signs can be removed
on Sylow preparations, and the source tower
already has trivial sign by its two cyclic steps.
The remaining induction and quadratic factors
have order prime to $p$, so the centered identity
follows by Theorem~\ref{ret:primary}, as in
\eqref{abs:transfer}. The centers agree by
transfer. This proves the hypotheses of
Lemma~\ref{abs:identify} and identifies the two
actual upper presentations.

\subsubsection*{The mutual pair}

If a high field occurs, fix the other embedding
and vary those of the high field. Its internal
contacts are at least $R_c$. Thus any contact
smaller than $R_c$ forces all to equal it, also
after varying the other embedding by transitivity.
If all are at least $R_c$ and any is strictly
larger, even truncating just above $R_c$ gives
a larger mean. Both possibilities contradict
$S(X,Y)/m^2=t-R_c$. Thus all contacts are $R_c$.

For two low fields no cross contact is less than
$u$, by scalarity of both entries with their
common restriction above $s$ and the exact
calculation. For fixed first embedding we have
\[
           \sum_{\tau}(\min(r_\tau,r_*)-u)\le e
\]
where $r_\tau$ are contacts with the other orbit
and $r_*>\rho$ is the cut. This follows from
$S(X,Y)=m^2s-me$ and transitivity, and holds
also with the roles exchanged. Partners at
contact $>\rho$ form, when nonempty, an entire
equivalence class on the second set for mutual
contact $>\rho$. Its size divides $m$, while
$p$ such partners would violate the bound
since $\rho-u=e/p$. A closer partner thus gives
an equivariant bijection of the embeddings and
a common field $M$ upon alignment. All other
contacts equal the internal contacts with its
other conjugates. Their excesses over $u$ sum
to $\omega_M+u-\delta$, by differentiating the
upper monic and using \eqref{abs:der} with
$v_FP'(\alpha)=pz_*+J+\omega_M$. Therefore
the closer contact $r'$ satisfies
\[
      \rho+\omega_M<\min(r',r_*)+\omega_M\le\delta+e .
\]
Choose $\delta+e<R_1<t-2(t-R_*)/p$.
Indeed $pJ/2>t$ and $pe/2\le\delta/(2\beta)<R_*$.
On this diagonal factor there is no norm error.
At cut $R_1-\omega_M$ the half is strictly
above $(t-R_*)/p$. If $r'+\omega_M\ge R_1$,
the same bound for the excesses gives
$e\ge R_1-\delta$, impossible. The diagonal
therefore has its exact calculation as well.

In all cases the product of the differences
at a fixed first embedding gives monic gain
$e$ by the distinct slot weights. For low pairs
$pv/2>t-R_*$ as just proved, and
$(p-2)v/2>\delta/p$ by $v>J/2$.
For high or mixed pairs we have
\[
                 (p-2)v/2>x+L/m,\qquad
                    pv/2>t-\omega_i .
\]
Indeed $v+x=t-L\ge w$ and
$C_*w>x+2L/m$ give the first, and for high
fields use $\omega_i\ge(1-1/m)L$.
For the low member use $pv/2>t-R_*$ again.
Consequently the actual fields have the logarithm
at $v/2$ and Lemma~\ref{abs:two} applies with
$\lambda\le\delta/p$ or $\lambda=x$ respectively,
using distinct symbols when $e=0$.
The two oriented norms and traces are exactly the
split arguments by the computation for the probes.
This proves the full comparison on the final towers.
Return the edits by Lemma~\ref{abs:special} and
the preparations by Lemma~\ref{inv:return}.
\end{proof}

\subsection{The ratio on a common high step}

We give an additional comparison which does not require
identifying either upper monic separately with the
affine translate. This will leave only steps with
small conjugate distance.

\begin{proposition}[The ratio on a high step]\label{abs:ratio}
Suppose $k>\kappa$, $pe>c$, and $mr>4t$ in
\eqref{abs:high}. Then the full comparison holds.
\end{proposition}
\begin{proof}
We can assume $r\le t/(p-1)-x$ by
Proposition~\ref{abs:common}. Put $g_0=a-t/p$.
We have
\begin{equation}\label{abs:strip}
 \begin{gathered}
   (p-2)r>4x,\qquad q>2r/5,\qquad
   g_0=((p-1)r-x)/p>2r/3,\qquad pg_0>r+x,\\
   J=pq+r>2r,\qquad J'=q+r,\qquad pJ'/2>A_0 .
 \end{gathered}
\end{equation}
Indeed $x<(p-2)t/[p(p+1)]$ and $r>4t/p^2$
give the first inequality and
$g_0>(3p-2)r/(4p)$. Also
\[
  r-q=\frac{(p+1)(r+x)-t}{p}
       \le\frac{2t}{p(p-1)}<\frac{pr}{2(p-1)} .
\]
Thus $q>(p-2)r/(2(p-1))$. For the last bound
use $A_0=J'+2x$. Use the matching blocks of
\eqref{abs:matchedblocks}. Choose their lower
presentations as in Proposition~\ref{abs:common}.
For $v<r/2$ this means the same monic, with
scalar ratio of order $v$ in ground units.
Otherwise take the matched residuals, gain
$j=a-v$ and calibrations above $a/p$.
The proof there of \eqref{abs:translated} applies
through $r/2$ in both cases. For $v<r/2$ any use
of the absolute rule on the plus field is restricted
also to grades $>v$.

\subsubsection*{The two restricted coefficients}

Keep the fields and additive scales of
\eqref{abs:transfer}. Use first the unvaried probes.
On $B_1=KN$ the line
\[
       \xi=(\nu_1\circ\Nr_{B_1/N})(\mu^{-1}\circ\Nr_{B_1/K})
\]
has order $J'$ in ground units by the calculation
there. The different over $K$ is $x$ and that
over $N$ is $(p-1)q$. Choose a coefficient $G_1$
on the $\psi_K$ trace scale with the field rule
above $J'/p$. It has order $a$, and \eqref{abs:line}
gives the actual minimal presentation with this
coefficient since $J'>2a/p$. For
$G=(\gamma-y)/D$,
\[
                  v_F(G_1-G)\ge -t/p=-a+g_0 .
\]
Indeed on increments of grades $>(t-d_0)/p$ both
norms reach the prescribed rules with their logarithms
equal to trace to the required precision, since
$d>d_0=n$. Thus both coefficients give the same
character there, and the trace different $x=d_0/p$
gives the bound by duality. In particular $G$ is
also minimal of order $a$. The line variation on
an interior probe of order $<J/2$ pulls back to a
character trivial through the half $J'/2$, since
\[
      \min(pJ'/2,J'/2+(p-1)q)>J/2 .
\]
With the slightly smaller bounds of
\eqref{abs:probe}, the same lower comparison
therefore uses this fixed $G_1$ and the changed
scalar. We will use the same observation at
exterior probes for variations in a strictly
smaller order range.

Write $U_1,U$ for the monics of $G_1,G$ over $K$,
so $U(S)=D^{-p}f(y+DS)$. Put
$x_f=\min(\lambda_1,\delta)-d_0\le x$,
$J_f'=a-x_f$. The two probe monics have derivative
excess $x$ and $R_\pm$ have excess $>x$ by the
proof of \eqref{abs:translated}. For the common
monic use the calibrated minus block in this argument.
Thus in ordinary power weights at $-a$,
\[
 \nu(U_1-U),\quad v_F(R_\pm(G_1)-R_\pm(G))
      \ \ge\ -pa+\min(pg_0,x+g_0)=-pa+x+g_0 .
\]
For the second bound the intermediate powers and
the nonfinal binomial terms of the leading power
gain $x$ by the termwise derivative bound, and
the last term gains $pg_0$. For the first evaluate
$U_1$ at $G$ and use distinct powers. The actual
lower separation uses $U_1$ at order $J_f'$ by
\eqref{abs:probe} and Lemma~\ref{lf:gain}, with
both logarithms available strictly through that
half. Hence $U-R_\pm$ and $U_1-R_\pm$ have gain
$x_f$. It follows that $v_F f(y+DM_\pm)$ is
$-pt+\min(\delta,\lambda_1)$ as before. In
particular \eqref{abs:transfer} gives two proposed
upper monics and field scalars with the correct
slots and centers. These define split presentations
since their field logarithms hold through $J/2$
by the norm identity.

\subsubsection*{Cancellation in a quotient of comparisons}

Take the plus comparison divided by the minus
comparison against the same probe. We claim this
ratio equals the proposed ratio. Replacing $U_1,G_1$
by $U,G$ in the two lower monic arguments gives
the latter by the norm and determinant calculation
in \eqref{abs:transfer}, with the line $\xi$
unchanged. The additive term involving $G_1$
cancels. The tame arguments agree by the positive
precision just proved. It suffices therefore to
check
\begin{equation}\label{abs:quotient}
 \frac{l_+(U_1(M_+)/U(M_+))}
      {l_-(U_1(M_-)/U(M_-))}
   =\xi\left(\frac{(R_+/R_-)(G_1)}{(R_+/R_-)(G)}\right).
\end{equation}
The same equality applies on allowing the stated
probe variations, as will also follow in the
calculation. If $v<r/2$, the right side is one
and the left is one by $g_0>v$. Suppose now
$v\ge r/2$. Set
\[
 W=U_1/U-1,\quad Y_1=R_+/R_--1,\qquad
          L_0=j-x_f\ge q+r-v,\qquad J_f'=L_0+v .
\]
The estimates needed are
\[
   pg_0+L_0>a,\quad pL_0>J_f',\qquad
          2g_0+L_0>J_f',\qquad g_0+L_0>v .
\]
Indeed $a=J_f'+x_f$, $v<r$, $L_0>q>2r/5$
and $g_0>2r/3$ by \eqref{abs:strip}. The left side
of \eqref{abs:quotient} has exponent against $\psi_K$
\[
          A_1=\sum_{R_+-R_-} S\mathcal L(W)
\]
where the sum means subtraction of the two root sums.
Indeed take the reduced power expression for $W(M_-)$
of grade $\ge g_0>v/2$ and match powers on the other
field. Its difference from $W(M_+)$ has grade
$\ge g_0+L_0$, since the denominator $U-R_-$
changes by relative grade $j-x_f$ and multiplication
by grade $j$. Inversion preserves the bounds by
the invertible initial multiplication matrix.
The matched residual rule applies and the extra
quotient has the literal logarithm since
$p(g_0+L_0)>a$. The error in its difference of
logarithms has grade $\ge pg_0+L_0>a$.
The exponent on the right is
\[
       A_2=\sum_{U_1-U} S\mathcal L(Y_1)
           -\sum_G (G_1-G)\mathcal L(Y_1(G)).
\]
Here and below pair the two sets of roots by
the embeddings of $B_1$. Indeed both $Y_1$ values
have grade $\ge L_0>J'/p$. For a varied probe use
this calculation on the original $\xi$. The added
character is trivial on the quotient since
$Y_1(G_1)-Y_1(G)$ has grade $\ge L_0+g_0>J_f'/2$
by the preceding monic estimates.

We give the residue calculation in detail. Write
$\operatorname{res}_U$ for the sum of residues
at the roots of $U$, with $dS$ understood.
Use finite jets in powers of $U$ with low terms
of degree $<p$, assigning $U$ weight $-pa+x_f$
and $S$ weight $-a$. Do likewise at $R_-$.
Reduction does not lower weights by the ordinary
power estimate and positivity of $x_f$. The
inverse of the other monic has weight at least
$pa-x_f$ in the power series part. Its low
remainder has valuation $-pa+x_f$ on the field,
so division there has this bound with opposite
sign, and the carry and the next monic term keep
it recursively at each coefficient. Thus $W,Y_1$
have weights at least $g_0,L_0$ respectively
in either expansion, including their negative
powers. Differentiation gains at least $a$ by
the derivative excesses. Taking the sum of
residues loses at most $J_f'$, since the sum is
the last low coefficient on the power $-1$, by
partial fractions (the powers $<-1$ have zero
sum by the degree at infinity).
These bounds hold also for convergent expansions
of positive-weight corrections coefficientwise.

Use the logarithmic derivatives for the root
sums. Moving the first sum to $U$ gives
$-\operatorname{res}_U S\mathcal L(W)d\log(1+Y_1)$.
The other is
$-\operatorname{res}_{R_-}S\mathcal L(Y_1)d\log(1+W)$.
The opposite initial monics stay invertible in
these calculations, and the rational differentials
have zero residue at infinity. Replace the two
differentials by $d\mathcal L(Y_1),d\mathcal L(W)$.
The errors have grades at least
$g_0+pL_0-J_f'$ and $L_0+pg_0-J_f'$, both positive.
Move the second residue to $U$ and integrate the
exact differential of $S\mathcal L(W)\mathcal L(Y_1)$.
This gives
\[
       A_1-A_2\equiv
       \operatorname{res}_U\mathcal L(W)\mathcal L(Y_1)\,dS
          +\sum_G(G_1-G)\mathcal L(Y_1(G))
                                        \pmod{\mathfrak p_K}.
\]
The powers of $W$ of degree at least two have
weight $>v$. In the linear term expand $U_1-U$
by changing the roots. The contribution after
division by $U$ from just one change is
$-\sum_G (G_1-G)/(S-G)$. For $2\le j_1<p$
changes the numerator has weight at least
$-pa+j_1g_0+x$. Indeed $B_1/K$ is cyclic after
preparation and the proper nonempty subsets
form free orbits, giving traces with gain $x$.
The last term gains $pg_0$. After division all
omitted terms thus have weight $>v$. They cannot
contribute modulo $\mathfrak p_K$ since
$J_f'=L_0+v$. The simple poles cancel the
remaining root sum, proving \eqref{abs:quotient}.

\subsubsection*{Returning the ratio to the actual field}

The proposed split pair has the full comparison with
the arithmetic pair. Indeed repeat the last part of
Proposition~\ref{abs:common}. For $v\ge r/2$ the
bounds there for the relative logarithms are exactly
$J'/2>A_0/p$, $(p-2)v/2>x$, supplied by
\eqref{abs:strip}. For $v<r/2$ use its common
monic calculation. In the latter calculation the
minus diagonal has the same factor by
Theorem~\ref{proj:main} as the actual minus diagonal.
Indeed the last coefficient has the same conductor,
and the trivial Tate factor depends only on that
conductor and residue size. The centers of the
proposed pair are the prescribed ones throughout.
Consequently by $v<r<J/2$ the proposed plus is a
change of the proposed minus by a character $\chi$
of order $mv$ on $B_-$ in integral units, by
Theorem~\ref{proj:main}. This is true also for
$v\ge r/2$. The ratio of the proposed probe
comparisons is $\chi(f(\alpha_-))^{-1}$, since
the character is trivial at the separating halves.

Let $P_0,\alpha_0,E_0$ give an actual calibrated
minus presentation, and $P_-,\alpha_-,B_-$ the
proposed one. Choose
\[
        r<b_1<\min\{J/2,pg_0,g_0+(p-1)q\}.
\]
Vary an exterior probe by all characters of order
$<b_1$. Its restricted coefficient $G_1$ is valid
at the separating half by the same estimate as
for interior variations. In the lower response
the ratio $R_-(G_1)/R_-(G)$ has relative grade
at least $g_0$. Its norm to $N$ is trivial to
relative precision $b_1$ since the norm increment
has grade $\ge\min(pg_0,g_0+(p-1)q)$. Hence we can
make the replacement by $G$ in this response,
obtaining the argument $P_-(\gamma)$, whereas
the strict comparison uses $P_0(\gamma)$. At
these exterior tests the common initial comes
from $Q^p$. As in the proof of \eqref{ssep:gain},
letting the gap tend to zero gives
$\nu(P_0-P_-)\ge pz_*+b_1$.

Map $E_0$ linearly to $B_-$ by matching slots.
The map $I_0$ is an isometry, respects the last
coefficient exactly, and respects products up to
relative grade $\ge b_1$. For the last assertion
evaluate a reduced slot polynomial at the two
companions. Each insertion of their difference
gains $b_1$ as in Lemma~\ref{abs:two}, including
for signed input weights. Hence $\chi\circ I_0$
is a character with unchanged order, restriction
to ground elements and prime convention.
On a tame extension the same statement holds
with the pulled character. Indeed taking the
norm product in the two matched bases retains
the same relative precision and $I_0$ commutes
with the conjugations of a tame splitting field.

Change the actual minus scalar by $\chi\circ I_0$.
Its center is the required plus center by
\eqref{proj:center} for the proposed representations.
Its ratio against every probe used in
Lemma~\ref{abs:identify} is the proposed ratio
since $I_0 f(\alpha_0)=f(\alpha_-)$. This is
the actual arithmetic ratio by \eqref{abs:quotient},
including the interior variations. Apply
Lemma~\ref{abs:identify} to identify this change
with the actual plus. Finally the Tate calculation
in Theorem~\ref{proj:main} is identical for the
two ratios of field scalars. At each fixed
valuation the isometry preserves the additive
character and measure and it preserves the
multiplicative character by definition. This gives
the desired comparison and proves the proposition.
\end{proof}

\section{Two consecutive orders in degree \texorpdfstring{$p^2$}{p squared}}
\label{shell:sec}

Work in mixed characteristic under the hypotheses of
\S\ref{abs:sec}, now allowing all $J>0$. In addition to the strict rows through $m=p^2$
and the comparison through $p$, suppose the comparison
in degree $m$ with a specified member against every
opponent has been proved for smaller integers of
Proposition~\ref{ram:decrease}, after minimizing by
twists. All assertions are simultaneous on the necessary
fields. In applying this induction one may specify any
member at the smaller integer.

\begin{theorem}[Comparison in degree $p^2$]\label{shell:main}
For the two scalar primitive attachments $X,Y$ of
degree $m=p^2$ at the same $s$ to $T$ of degree $p$
with $pt$ prime to $p$, the full pair comparison holds.
\end{theorem}

\begin{proof}[Initial reduction for Theorem~\ref{shell:main}]
We normalize by $t=1$ in the numerical bounds. In
conductor, additive and divisibility formulas all
quantities are in actual integral units. Both entries
have minimizing slope one since $s<1$ and the
original slope is nonintegral. Write
$E=v_F(p)/t$ before normalizing. Since
$\delta<\kappa\le p/(p+1)$ on the normalized scale,
$pJ>p/(p+1)$. Apply
Theorem~\ref{rev:small} when $pJ\le 4.4$ and
$pJ<L_p=p(p-3)/(4(p-2))$. Thus we may assume
\[
           pJ\ge\min(4.4,L_p)\ge22/9,\qquad J>2/p .
\]
We need only distinct wild classes. In particular
the results of \S\ref{abs:sec} apply.
\end{proof}

\begin{lemma}[The case $E>1$]\label{shell:base}
The assertion of Theorem~\ref{shell:main} holds when
$E>1$ without the second induction hypothesis.
\end{lemma}
\begin{proof}
We may take $J\ge1/2$ by Theorem~\ref{bc:half}.
Restore the original scale, so $v_F(p)=e_F>t$.
Use the comparison of triples of length $e_F$ with
$F_*=k_F((\pi_*))$, by matching the prime and its
digits. Take additive characters of conductor one
agreeing on grades $>-e_F$. On tame extensions use
the corresponding primes and residue traces, and
the scaled precision as in \S\ref{tr:sec}.
All arithmetic entries of slope $\le t$, their
pair tensors, determinants and interior tests are
transported by this comparison, with their factors
by Lemma~\ref{tr:eps}.

We specify the split transport needed here. Use the
two slot presentations of \eqref{abs:slots}, or
just the first, minimal one. In matching coefficients
by their digits, for the terms of $Q$ use the weight
bound $b=-pt$, and for the low terms of the upper
monic in powers of $Q$ use $b=pz_*$. In each case
we require matching only modulo errors of weight
$\ge b+e_F$, including the slot weight in this rule.
This leaves freedom on terms of higher weight.
The rules are
\[
   S^p=Q-\sum_{i<p}a_i S^i,\qquad
          Q^p=-\sum_{j<p}D_j Q^j .
\]
Every replacement respects weight. Thus matching
the reduced coefficients at any given weight
gives an additive identification to that relative
precision, which also respects multiplication.
Indeed use the monic reductions in order of
decreasing ordinary degree in $S$, taking the
new slot for $Q$ in the first equation. Equivalently
in the order of the slots reduce the highest power
of $S$ in each block and then the last $Q$ power.
The repeated terms of unchanged formal degree
when introducing $Q$ have smaller $S$ exponent.
All errors have the extra grade $e_F$, since
carry errors in the ground digits have at least
this gain. For field elements use their actual
weight and the distinct slot grades. This gives
an isomorphism on multiplicative groups modulo
relative grades $\ge e_F$, also on the prime,
and the corresponding maps on additive intervals.
It preserves the last coefficient to this precision
measured from its slot. Matrices of multiplication
satisfy the same bounds entry by entry with the
slot offsets. In particular the trace is matched
to absolute grade $\ge b+e_F$ for a multiplier of
weight $\ge b$. Determinants of multiplication by
one element have the corresponding relative
precision by the permutation expansion and total
ramification. These statements apply in both
directions. The same proof on tame grids works
for the old coefficients with the new digits.
The maps commute with norm on all required
character quotients, by taking products over
the tame embeddings with the matched choices
of prime roots.

Calibrate the original entries above $t/p$ on
their fields. Their complete field characters
transport, since they are trivial above $t$.
The logarithm there is preserved, since the
trace error against the coefficient on any
positive increment has grade $>e_F-t>0$.
In particular the scalar and the transported
monic give a split entry, by the repeated rule
and the square at $J/2$. For a minimal monic
of degree $p$ the transport gives the split
image of the transported arithmetic entry.
Indeed the center is preserved, and the
standard factors against lines of slopes $<t$
agree by \eqref{ld:ratio} and its proof. The
line coefficient for the closed square transports
on the same interval, there is no cancellation
in the linear argument since its opposing pole
is smaller than $t$, and the normalized trace
and the initial of the norm are preserved.
This includes the untwisted formula
\eqref{pair:central} with zero opposing coefficient.
Apply Lemma~\ref{lp:interior} over $F_*$.

For the upper entries take the probes of
Lemma~\ref{abs:identify} on the Laurent field.
Lift $H$ in $f=Q+H$ in its own weight and use
the same $Q$ throughout. On interior probes use
all variations of orders strictly below
$(t-\lambda_1)/2$, a bound tending to $J/2$
from below. Their complete scalars pull back
in the minimal powers, with the prescriptions
at the separating half even for the change
from the minimal coefficient. In fact the unvaried
probe prescription above $t/p$ is preserved,
and the variations are unchanged as characters
of bounded order. The minimal comparison just
proved applies to all these entries, using the
same standard calculation when the field rule
is prescribed just through the minimal half.
For the opposite arguments substitute
$Q(\gamma)=-H(\gamma)$ in $P(\gamma)$ and use
$Q(\alpha)+H(\alpha)$ on the upper field.
The former has a single minimizing term, the
top power for an exterior probe and the low
initial for an interior one, and the two terms
of the latter have different weights. Thus both
arguments correspond to full relative precision
$e_F$, including their valuations. The two traces
and the initial of the norm correspond as before.
Consequently the strict comparisons and arithmetic
transport prove all the required probe identities
on the Laurent field. The center is correct by
restriction of the scalar. Lemma~\ref{abs:identify}
therefore identifies the transported upper image.
This argument uses the equal characteristic table
of Theorem~\ref{et:table}.

Finally take the two calibrated upper monics in
the same slots. If their gain $h$ is at most $J/2$,
match their difference in its own weight, defining
the second transported monic by addition to the first.
This meets the indicated precision at each required
slot bound. In detail the coefficients need only
match modulo the error of weight $pz_*+e_F$ for
the monic, not relative to a coefficient of higher
weight separately. Both transported characters
are consequently still available. The two mutual
arguments are the difference polynomial and its
negative on the two roots, preserving relative
precision $e_F$ also after the gain. Apply
Lemma~\ref{abs:two} on both sides, since
$(J-h)/2\ge J/4\ge t/8>t/p$. This gives equality
of the split pair factors.

For gain $>J/2$ edit to the first monic with
change of order $<J/2$ as in the proof of
Lemma~\ref{abs:special}. Both are now prescribed
at the half on this field, and their scalar ratio
has order $<mJ/2$. The preceding identification
by probes applies on this very monic. It uses only
the rule at and above $J/2$ in the comparison
with those probes. Projection expresses the pair
factor as a Tate factor on the common field with
additive character given by the last coefficient.
This character is matched through the required
range. Indeed for inputs of valuation $\ge-A_X-j$
in field units the error of the last coefficient
has ground grade at least $e_F-j/m$, positive
for $j\le mJ/2$, by its slot weight $-A_X/m$.
Use the Tate sum, including the unramified factor.
Thus the two split pair factors again agree.
Arithmetic transport and Theorem~\ref{et:table}
finish the proof.
\end{proof}

\subsection{Reduction to a small conjugate distance}

By Lemma~\ref{shell:base} assume $E<1$ and $i_F(X)>0$.
Equality $E=1$ is impossible by the denominator of $t$.

\begin{lemma}[Outer range]
Every comparison in these attachments with
\begin{equation}\label{shell:outside}
          v>v_*=(1+x)/(p-1),\qquad x=\delta/(p+1),
\end{equation}
holds.
\end{lemma}
\begin{proof}
If $pe>c_i$ use
Proposition~\ref{abs:common}, since on a high step
$r>v$. Otherwise use Proposition~\ref{abs:direct}.
No induction on $v$ is involved.
\end{proof}

\begin{lemma}[A short conjugate distance]
For a remaining comparison we can take $X$ as
the inducing side on a high step of break $k$
with
\[
         S=1-x,\quad R=m(S-k),\qquad
                  k\le R<4.5 .
\]
\end{lemma}
\begin{proof}
If $pe>c_i$ on one side this follows from
Propositions~\ref{abs:common} and~\ref{abs:ratio}.
Otherwise both steps are high by
Proposition~\ref{abs:direct}, $\kappa<L=S-v$,
and take $k$ the larger step. If $k<K_*$ then
$w=1-\beta k-L/p=x+v/p+\beta R/m$ satisfies
$C_*w\le x+2L/m$ by failure of the last test of
that proposition. Here $C_*=1-2/p$. Since $k\ge L$
we have $v\ge R/m$, so $C_* R\le2(px+L)$.
For $11\le p\le17$ use $px\le 1-J\le7/9$
and $C_*\ge9/11$, and for $p\ge19$ use $px<1$,
$C_*\ge17/19$. This gives the asserted bound.
For $k\ge K_*$ one has
\[
 R\le m(pv-S)/(p-1)
       \le (p/(p-1))^2(1+(2p-1)x)<4.5 .
\]
The lower bound is \eqref{abs:high}.
\end{proof}

Keep the cyclic field $K$ of this direction, and
write $Z$ for the block with the line restored, so
$X=\Ind_{K/F}Z$. Thus $R$ is the order of a
nonidentity conjugate by \eqref{abs:distances}.
Take
\begin{equation}\label{shell:bounds}
 \begin{gathered}
        m v_*<N,\qquad 2N<T_1,\qquad
      u(j)=R+(j-R)/p,\quad H=u(N),\quad h=u(T_1),\\
 b_1=B_Z=pk+R=pS+\beta R,\qquad
             l=p(k-px)=pJ-R/p,\qquad B_X=mJ=R+pl .
 \end{gathered}
\end{equation}
The first two choices are sufficiently close to
their lower endpoints. Here $b_1=ma$ in
\eqref{abs:normalize}. We have $R<N$.

\begin{lemma}[The affine bounds]
The orders in \eqref{shell:bounds} satisfy the affine bounds
\eqref{mid:affbounds} with exterior bound $T_1$.
\end{lemma}
\begin{proof}
We check the numerical hypotheses of
\S\ref{mid:affine} with $U=W=X$, $P=T$,
$d=m$, $B=J$, working order $N/m$ in place of
$J$ there, and exterior bound $T_1$. Take
$y=s-(J-N/m)/m=S-(S-N/m)/m$.
Then $k<y<v_T=S-\kappa/m$, since
$R\ge k>S-N/m$ and $J-\kappa/p>N/m$.
Also $y>v_X$ by \eqref{hp:profile} since
$m(s-v_X)=k-px$ and $N>R$. The reflected index
$z$ with $F_T(z)=J-N/m$ is $S-N/m$, since
$z>\kappa$ by the same inequality.
The remaining identities in \eqref{mid:profile}
are \eqref{abs:high}.

Use a generic earlier cyclic step of break
$1/2000<f<1/1000$, avoiding $\kappa$.
For \eqref{mid:affbounds} note that $x<1/(p+1)$,
$k=S-R/m>.87$, and $E=v_F(p)/t\ge\beta k$.
We can take $T_1/p<2.39$ since
$2p(1+x)/(p-1)\le 2.384$ for $p\ge11$.
For $p=11$ use $x\le7/108$ to take $T_1/p<2.35$.
Thus $T_1<mJ-pf$, $h=\beta R+T_1/p<6.89$,
$h-R<l-\beta f$, $l>2$ and
$(p-2)(l-\beta f)>R$. The two bounds on $b_1$
and the bound on $pk$ follow from
\[
      pS>p-1,\qquad
 b_1-2h>p-1-4.5-4.78,\qquad pk>p-1-4.5/p .
\]
Also $2R+4f<mJ-pf$, $k,l>b_1/(2p)$,
$\max(T_1,2h)<m E$. In fact $b_1/2-h>h/p$.
For $p\ge13$ use
$(p-1)/2-2.25-2.39>6.89/p$, and at $11$ use
$11S/2-4.5\beta/2-2.35>6.89/11$.
This proves \eqref{mid:affbounds}, including the
last requirement when $l\le h$.
\end{proof}

\subsection{The lower restriction on many fields}

We detail the application of the affine calculation.
Here $d=m$, so we specify the part of
\S\ref{mid:affine} that is independent of the
larger degree bound in \S\ref{ord:sec}. In
particular no horizontal comparison on $F$ in
degree $m$ will be used. Fix the presentations of
$Z$ on $K$ and $X$ on $F$, and write $I,M$ for
the two projection fields with their additive scales
as in \S\ref{mid:sec}. For the former include the
scale of $\psi_F\Tr_{K/F}$. Put
\[
                   w_I=A_Z+p^2(p-1)k,\qquad
                         A_X=pw_I+(p-1)R .
\]
All uses of degree $m$ comparison over $K$ with
orders in the indicated range are allowed. The
restored slope is $p-(p-1)k$ and $k>.87$,
so Proposition~\ref{ram:decrease} applies.
By \eqref{mid:act} the action on lower line labels
through $h$ is $x_1\mapsto\delta_0(x_1\circ D)$ with $\Sw\delta_0=R$.

\begin{definition}[The auxiliary field and its labels]
Use the following common
notation for the two constructions of
\S\ref{mid:affine}.
\begin{enumerate}
\item If $l>h$, take $M_0/I$ cut out by $\delta_0$.
Write $Q_b=\Ind_{M_0/I} b$ for a character $b$
of $M_0$ of order $<N$, and $\rho$ for a generator
of the cyclic group acting on such characters.
\item If $l\le h$, identify $I$ with $J_*$ to the
required precision. Use $\xi,U_0,M_0$ of
\eqref{mid:xi}--\eqref{mid:adj}. For the inverse
$D_b$ at $U_0$ with line label $b$ put
$Q_b=\xi^{-1}(D_b)_{J_*}$, transported to $I$.
Take $\rho$ on the characters of $M_0$ to be the
step twist at $U_0$ in these coordinates.
\end{enumerate}
The additive character on $M_0$ is the trace
character in (1) and the corrected one with
multiplier $v_*$ of \eqref{mid:adj} in (2)
(the multiplier there is independent of the
numeric cutoff in \eqref{shell:outside}).
\end{definition}

\begin{lemma}[The auxiliary factors]
Its last grade is $-A_X$. In particular
\begin{equation}\label{shell:synthetic}
  \gamma_I(Q_b,1)=\gamma_{M_0}(b),\qquad Q_{b^\rho}=Q_b .
\end{equation}
\end{lemma}
\begin{proof}
Here the first equality is adjunction, using
$P_*=1$ in \eqref{mid:adj}. The second is
restriction of the step twist. The shift $\rho$
has order $p$ and first displacement $R$.
In (2) this follows from the count before
Lemma~\ref{mid:match} on $M_0$ alone. This use
is in degree $p$ and requires no correspondence
between $M_0$ and $M$. All $Q_b$ have degree $p$
and constituents of slopes $<H$ by the mean
argument following \eqref{mid:conj} or ordinary
cyclic induction.
\end{proof}

Choose more than $p^2$ cyclic extensions $A_i/F$
as in Lemma~\ref{ram:selection} at this same $f$,
after a common preparation, with distinct leading
directions. We can increase the residue cardinality
$Q$ to exceed $p^2$. Write $A$ for one such field.
Use a prime to denote restriction to $A$ or $AK$
and $j'=pj-(p-1)f$ on bounds $j>f$.

\begin{lemma}[The cuts after restriction]
The preceding probes remain in the required range after
restriction. In particular $2N',T_1'<B_{X'}$ and
$2h'+(p-1)f<B_{Z'}$.
\end{lemma}
\begin{proof}
By \eqref{ord:cut} at $X,T$,
\begin{equation}\label{shell:cut}
 B_{X'}=pL_A-(p-1)f,\qquad
          L_A=mJ-(m F_T(f)-f).
\end{equation}
Indeed $f<z$ and the distance of the step twist
at $X$ is $f$. Its distance at $T$ is $pF_T(f)$.
For $f<\kappa$ this is $f$, by irreducibility
through the first mark and absence of a self
twist. For $f>\kappa$ it is $p(f-px)$ since
$f<v_T$ and the $p$ distinct lines of $T$
above $\kappa$ have pairwise differences of
order $v_T$. To see the latter, the permutation
on the lines is cyclic regular, so the nonidentity
differences all have the same order by the
ultrametric, necessarily the last projective
break. In either case
$0<mF_T(f)-f<mJ/2$ and
$2N<mJ-(mF_T(f)-f)$. For $f<\kappa$ use
$T_1<mJ-pf$, and for $f>\kappa$ use
$J>1-f$ and $F_T(f)\le f$.
This verifies the ordinary margins in
\eqref{ord:input}, with $X$ as reference,
and justifies \eqref{shell:cut}. This use of the
cut calculation concerns the ramification of
$X$ and needs no split comparisons at a higher
degree. The primitive smaller test of $X'$
has degree $p$ by Proposition~\ref{path:step},
since $mF_T(f)>f$. Also $B_{Z'}=pk'+R'$
in the notation of \S\ref{mid:affine}. This
follows directly from $B_Z=A_Z/(p-1)$, the
early distance $f$ at $Z$ and
Lemma~\ref{ram:blocks}. In particular
$2N'<B_{X'}$, $T_1'<B_{X'}$ and
$2h'+(p-1)f<B_{Z'}$.
\end{proof}

For an entry $V$ with arithmetic order
$a_X(V)<N$ put
\[
                       \tau_V=\Phi_Z(V_K).
\]
Use the convention for split and orbit outputs of Proposition~\ref{ram:order}.

\begin{lemma}[Orders on the auxiliary fields]
The projection $\tau_V$ has degree $p$, and $V_A$ is totally wild
of order less than $N'$ at $X'$. The comparisons over
$A,AK$ hold on the required intervals.
\end{lemma}
\begin{proof}
By the mean following
\eqref{mid:conj} this is defined on every block
and has degree $p$ on $I$. Also $V_A$ has order
$<N'$ at $X'$, by \eqref{ram:sum} and the
ultrametric. Its constituents would have the
same such order by conjugacy, so the primitive
cut forces total wildness in degree $m$, also
after unramified preparation. Over $A,AK$ all
comparisons in these intervals are available by
Proposition~\ref{ram:decrease}. Indeed the common
restored slope over $A$ is $p-(p-1)f$, and the
one over $K$ is $p-(p-1)k$. The assertion on the
full intervals, including the open enlargements,
follows from the mean bounds
$A_X+T_1<m^2s$ and
$A_Z+h<p^2(ps-(p-1)k)$ by
\eqref{mid:conj} and the subgroup rule, also at
the transported endpoints. These assertions
apply to all test entries over the indicated
fields and to all the required tame extensions.
\end{proof}

\begin{lemma}[Restriction of the labels]
There are cyclic fields $I_i/I$
and $M_i/M_0$ of break $f$, and line labels
$r_i(V)$ on $M_i$, such that
\begin{equation}\label{shell:operations}
     (\tau_V)_{I_i}= Q'_{r_i(V)},\qquad
        (Q_b)_{I_i}= Q'_{b|_{M_i}},\qquad
       (b^\rho)|_{M_i}=(b|_{M_i})^{\rho_i}.
\end{equation}
Here restriction of characters means norm
pullback, $\rho_i$ is the corresponding step
action and $Q'$ denotes the primed construction
on $I_i,M_i$. The $I_i$ are distinct, as are
the $M_i$.
\end{lemma}

\begin{proof}
We specify the dependencies in \eqref{shell:operations}.
Apply Corollary~\ref{cyc:higher} at $Z$ to $AK/K$
through the last restriction, using the comparison
over $K$. It gives $I_i/I$ with kernel generated
by the label $\omega_i$ of the early twist at $Z$.
The lower action over $AK$ is the lift of
\eqref{mid:act} with translating character
$\delta_0|_{I_i}$, by the argument in
\S\ref{mid:coherence} starting with the vertical
extension for $Z$. It uses only this vertical
extension, conjugation on the lower field and
the primed upper cut to exclude a nonidentity
vertical power. In case (1) the horizontal
auxiliary field is $M_i=M_0 I_i$. The last two
identities of \eqref{shell:operations} follow
by Mackey. In case (2) use the lifted extension
$J_*'/J_0'$ and $\xi'=\xi\circ\Nr_{J_*'/J_*}$
of that calculation. The auxiliary $U_0'$ is
the restriction of $U_0$. Corollary~\ref{cyc:higher}
on this auxiliary step gives $M_i/M_0$ and
identifies $D_b$ after restriction. The two
identities follow from ordinary restriction and
the projection formula for its step twist.
This part uses the equal characteristic table
on the auxiliary fields. Distinct leading
directions give distinct kernel groups at $Z$
since every nonzero combination from two
directions has distance $f$ there.
Over $M_0$ the full $i$-th kernel is
\[
           \{F_0(\omega_i^a):0\le a<p\}
\]
with $F_0$ as in \S\ref{mid:affine}.
For a norm this follows by restriction. In (2)
write $\omega_i$ as the pullback from $J_0$
of the character defining $J_0'/J_0$ as in
\S\ref{mid:coherence}. By the projection formula
the displayed set consists exactly of the labels
of the twists of $U_0$ by the powers of this
character. These are all the elements of the
kernel by Theorem~\ref{cyc:main}. Thus the
kernels are distinct by injectivity of $F_0$
on the sheet below $R$, since $f<R$.

Now apply the proof of Lemma~\ref{mid:match} only
on the primed fields. The lifted action and scale
just obtained supply the primed versions of
\eqref{mid:act}, \eqref{mid:adj}, without requiring
the restricted coefficient at $Z'$ to remain
minimal. For this application the maps on the two
upper fields involve only characters. Their fixed
subgroups and all tests used to compare them
require only the equal degree-$m$ comparisons on
$A$ and the strict comparisons and the lower table
on $AK$. In particular the exterior entries giving
arbitrary shifts on the field at $X'$ have degree
$m$ and are tested against the inductions from
degree $p$ over $AK$. No induction from $A$ of
these exterior entries is used. This identifies the projection
at $X'$ with labels on $M_i$. Define $r_i(V)$
to be the resulting label of $V_A$. The last
restriction assertion in \S\ref{mid:coherence}
on these primed fields gives the first identity
of \eqref{shell:operations}. More explicitly,
test the projection at $Z'$ of $V_{AK}$ by
each line in range. By adjunction the tests
are those of $V_A$ against inductions of the
lower columns. The primed match identifies
those line labels and \eqref{mid:adj} or norm
adjunction gives the factors of $Q'_{r_i(V)}$.
Recognition gives the assertion, including
ordinary sums and unramified orbits. The equal
comparisons used at the last physical degree
in this argument are over $A,AK,K$.

For precision, when $\kappa<f$ we have $l>h$,
so only the translation case is needed. In
this case \eqref{mid:profile} required $f<\kappa$
for the early cut calculation. We used instead
\eqref{shell:cut}. All remaining inequalities
for the translation case are unchanged. The
horizontal displacement on $I$ is beyond $h$,
$B_{Z'}/2>R'+2f$, $B_{X'}/2>R'+2pf$ and
$2N'<T_1'<B_{X'}$. The first inequality for
$X'$ follows from $L_A>m(1-2f)$ and $R<4.5$.
Thus the lifted action is still translation and
the exterior comparison over $A$ uses the same
range. No identification of the unprimed
fields $M,M_0$ has been used.
\end{proof}

\subsection{Multiplication on the known labels}

\begin{lemma}[Relations among known labels]
Suppose for some of the entries $V$ with $a_X(V)<N$
the split order at the image of $X$ is also $<N$,
and write $y_V$ for the resulting line label on
$M$. We do not yet identify these orders. For
every finite list of such entries we have
\begin{equation}\label{shell:product}
        \prod_V y_V^{n_V}=1
           \quad\Longrightarrow\quad
        \prod_V r_i(V)^{n_V}=1\qquad(n_V\in\mathbb Z).
\end{equation}
\end{lemma}
\begin{proof}
Use the primitive smaller witness $P$ of $X'$
on $A=A_i$ from \eqref{shell:cut}. For the
primed match take at $X'$ a presentation with
the prescribed preceding sequence of $P$, as
in \S\ref{ssep:sec}. The match allowed any
such presentation. Take all interior changes
of this witness as in Lemma~\ref{intp:generators},
arbitrarily near the separation from $X'$.
Their tame fields over $A$ are available by
base change from $F$ by \S\ref{ram:tests}.
They are actual entries by the degree-$p$ inverse.
Use $P$ also for such a change. They all have
the same prime-to-$p$ pair Swan against $X'$.
For $D_P=\Ind_{A/F} P$ we have
\[
           S_F(X,D_P)-A_X
               =(B_{X'}+(p-1)f)/p=L_A
\]
by adjunction and the adjoint restriction formula.
This is strictly between $2N$ and $B_X$.
Thus $D_P$ is totally wild of degree $m$. Otherwise
its wild constituents would have the same normalized
order after unramified preparation, since they
differ by step twists and the distance at $X$
of each such twist is at most $f<L_A$.
This contradicts the primitive cut. Every $V$
in the assertion and each $D_P$ is a scalar
attachment at $s$ to $T$ since order $<B_X$
gives agreement on the group at $s$. Consequently
every comparison of $D_P$ with $V$ or $X$ is
known by \eqref{shell:outside}, with order $L_A$.

Divide the comparison with $V$ by that with $X$.
On $F$ the variation formula preceding \eqref{cyc:high}
is evaluation of $y_V$ on one fixed argument,
since $2N<L_A$. On $A$ the same quotient, by
induction, is evaluation of the label of $V_A$
on the opposing monic at $X'$ with the fixed
scale adjustment, since $2N'<B_{X'}$.
In the latter calculation use the actual
projection field at $X'$ before its transport
to $M_i$. The primitive separation there permits
the same direct variation, as it is trivial
at the entire closed half. These identities on
the auxiliary grids use only the lifts of our
finite list. The product relation on $M$ thus
kills the evaluations of the corresponding
product on the field at $X'$. The quotients
of these arguments generate the principal
units to the required precision by
Lemma~\ref{intp:generators}, taking norms from
the specified grids. The product is trivial
on ground elements by \eqref{proj:center}
and the restriction of the determinant ratios.
In particular it kills residue units. The
unchanged primitive argument has valuation
prime to $p$ since its monic evaluation has
valuation $-S_A(X',P)$ and the scale adjustment
has valuation divisible by $p$. Together with
a ground prime this determines the prime value.
Transport by the primed match now proves
\eqref{shell:product}.
\end{proof}

\subsection{Exhaustion at two orders}

On a sufficiently fine original grid take two
consecutive integers $d,d-1$ strictly between
$mv_*$ and $N$. Require for $j=d,d-1$
\[
        p\nmid j-R,\qquad j-R>f .
\]
The last inequality holds with strict room in
the original units, and there are at most two
excluded classes for $d$. In making this and
the preceding choices take the common preparation
first. Both $f$ and $d$ can be selected on it,
and the residue dimension can then be enlarged
by a degree prime to $p$.

\begin{lemma}[Exhaustion at consecutive orders]
For $j=d,d-1$ the labels $y_V$ obtained from the characters
$b$ of order $j$ exhaust that order on $M$. Their restrictions
satisfy \eqref{shell:conjugate}.
\end{lemma}
\begin{proof}
For any character $b$ of $M_0$ of order $j$,
$Q_b$ is totally wild of slope $u(j)$.
In the norm case use the displacement $R$.
The nonidentity conjugate quotients have order
$j-R$, by testing units in grade $j-R$ and
$p\nmid j-R$. In the other case use the mean
$u(j)>R$ under restriction of $D_b$. A split
restriction would have $p$ lines all of this
same order by the mean rule, impossible by
nonintegrality. This includes an unramified
orbit. The same displacement calculation for
the shift $\rho$ gives order $j-R$ for the
conjugate quotients of $b$ in either case.
Moreover $Q_b$ remains totally wild on $I_i$.
In the norm case
the conjugates remain distinct on $M_i$ since
$j-R>f$. In the other case $D_b$ remains totally
wild over $J_0'$ by the early projection at
$U_0$. Its twists by the order-$p$ step have
distinct labels $(b^{\rho^a})|_{M_i}$ since
$j-R>f$. If its restriction to $J_*'$ were
wild split, a nontrivial step character on wild
inertia would fix the wild type by cyclic
Clifford theory. Its intertwining line is
Weil stable by irreducibility on wild inertia.
The resulting Weil character has order $p$
since the $p$-th power of the intertwiner is
scalar. It differs from that step character
only by an unramified character, since tame
inertia has no quotient of order $p$. The
projected labels would then differ only by
unramified twists, again impossible.

Lift $Q_b$ by the inverse at $Z$ on $K$,
giving a totally wild degree-$m$ entry $P_b$.
It is invariant under $\Gal(K/F)$. Indeed every
test by a lower column at $Z$ changes by
\eqref{mid:act}. Its factor with $Q_b$ is
unchanged by this action, by ordinary induction
in the translation case, and by \eqref{mid:adj}
in the other since the column inductions at $U_0$
coincide. The additive character on $K$ is
invariant. Thus the projections of $P_b$ and its
conjugates have equal tests against all lines
through $H$, including on all tame extensions.
These projections exist since the conjugate
origins are at distance $R<u(j)$. Apply
Theorem~\ref{rec:bounded} in degree $p$ and
injectivity over $K$. Hence cyclic Clifford
theory gives $p$ extensions $V$ of $P_b$ to $F$,
all totally wild, of arithmetic order
$pu(j)-(p-1)R=j$ at $X$ by adjunction.
The exterior comparison \eqref{shell:outside}
gives the split labels $y_V$ of that very order.

By \eqref{shell:operations}, for every such extension
\begin{equation}\label{shell:conjugate}
                  r_i(V)=(b^{\rho^a})|_{M_i}
                           \quad\text{for some }a\bmod p .
\end{equation}
Indeed the fibers of $b'\mapsto Q'_{b'}$ at this
totally wild image are exactly the cyclic orbit.
Use the conjugacy of inducing lines in the first
case, and the extensions of the restriction over
$J_*'$ in the second. For fixed $b$ all $p$
possibilities occur. By vertical restriction at
$Z$ the entry $P_b$ stays totally wild over $AK$,
since $Q_b$ does over $I_i$. The $p$ extensions
therefore restrict distinctly to $A$, and the
primed bijections distinguish them.

The resulting $y_V$ exhaust the characters of
order $j$ on $M$. In fact modulo unramified
characters there are $(Q-1)^2Q^{j-1}$ choices
for $b$. The fibers of $b\mapsto Q_b$ are the
free $\rho$-orbits by the same argument as for
\eqref{shell:conjugate}, also modulo unramified
twists since the nontrivial quotients have
positive order. Each orbit gives $p$ extensions
distinct modulo unramified twists. Totality
preserves the prime value of an unramified
character and a totally wild representation has
no nontrivial unramified self twist. The strict
assignment and projection preserve unramified
translations and are injective. Thus the count
is exactly that for $M$. Varying the unramified
values proves the assertion.
\end{proof}

\subsection{Choosing the conjugates simultaneously}

Write $G$ for the characters of $M$ of order
$\le d$, with all unramified values, $G_0$ for
the analogous group on $M_0$, and $E_i\subset G_0$
for the kernel of restriction to $M_i$.
These are distinct groups of order $p$, fixed
pointwise by $\rho$ since $f<R$. Every element
of $G$ is a quotient of two of exact order $d$
by the choice of the leading characters.

\begin{lemma}[Simultaneous choice of conjugates]
After choosing conjugates simultaneously, the maps given by
restriction arise from a bijection $G\to G_0$ preserving
both orders $d,d-1$ and the unramified prime values.
\end{lemma}
\begin{proof}
By \eqref{shell:product} and \eqref{shell:conjugate}
the maps $y_V\mapsto r_i(V)$ on this order therefore
extend to homomorphisms
\[
                         g_i:G\longrightarrow G_0/E_i.
\]
Here the values on the right are read by restriction.
For any other $V$ with both arithmetic and split
orders in range and $y_V\in G$, these homomorphisms
still give its actual $r_i(V)$ by
\eqref{shell:product}. On unramified characters
they preserve prime values by totality.

Compare $g_i$ and $g_1$ in $G_0/(E_iE_1)$.
For each power of $\rho$ their agreement after
that power defines a subgroup of $G$. By
\eqref{shell:conjugate} the $p$ subgroups together
cover the elements of exact order $d$. On the
finite $p$-group of characters trivial on a chosen
prime and on residue lifts these form the fraction
$1-1/Q$. If the subgroups there are all proper,
enlarge them to index $p$. If all coincide the
fraction is at most $1/p$. Otherwise two distinct
ones have intersection of index $p^2$, so the
union has fraction at most $1-1/p^2$, a
contradiction. One power therefore works on the
whole finite $p$-group. Multiply an element of
top order in it by any character of the residue
units extended trivially on the prime. The
$p$-primary and prime-to-$p$ parts can be read
separately. The power on the first is unique,
since $d-R>f$ and all elements of $E_iE_1$
have order $\le f$ in the Swan filtration.
Thus the same power works on residue characters
and then on all of $G$.

Change the $i$-th coordinates by this power,
fixing the first. This does not change
$Q'_{r_i(V)}$ by \eqref{shell:operations}.
For indices $1,2$ the images have a unique
simultaneous lift to $G_0$. Agreement modulo
$E_1E_2$ gives existence and $E_1\cap E_2=1$
gives uniqueness. Write this homomorphism as
$y\mapsto b_y$. At either of the two orders,
\eqref{shell:conjugate} gives representatives
which are conjugates of the same $b$ for every
$i$. As $j-R>f$, agreement with the first
modulo $E_iE_1$ forces these representatives
to be the very same conjugate. Hence $b_y$
represents every $g_i(y)$ on both orders, and
then on $G$ by generation. On the top order
the lift is a bijection by exhaustion and the
$p$ distinct conjugates for each orbit.
This proves bijectivity on all of $G$. The
top order generates on both sides and any
kernel element is a quotient of two of top
order having the same image. The second order
is also carried onto the corresponding order,
and unramified prime values are unchanged.
\end{proof}

\subsection{The additive character and the interior}

\begin{proof}[Completion of the proof of Theorem~\ref{shell:main}]
At each of the two orders, apply the exterior comparison
against $X$ and then adjunction with $Z$ over $K$. Together with
\eqref{shell:synthetic} this gives
\begin{equation}\label{shell:tate}
               \gamma_M(y)=\gamma_{M_0}(b_y).
\end{equation}
We explain why this identity extends to the
whole group. Duality gives a valuation-preserving
multiplicative isomorphism
\[
     R_0:M_0^\times/U_{M_0}^{d+1}
                    \longrightarrow M^\times/U_M^{d+1},
                    \qquad b_y=y\circ R_0 .
\]
Indeed on units use finite duality modulo the
unramified characters, and on a chosen prime
the values relative to a prime of $M$ define
a unit by the same duality. The complement of
the order-$d$ set is preserved, hence so is the
unit subgroup of grade $d$. Choose matched primes
$\pi,\varpi$ and use them to shift the two
additive characters from last grade $-A_X$ to
last grade zero, writing $\psi_0,\psi$ for the
results. The powers in this change match
exactly under the multiplicative isomorphism.
Fourier inversion on units in the ramified Tate
formula for $j=d,d-1$ gives
\[
       \psi_0(\pi^{-j}u)=\psi(\varpi^{-j}R_0(u))
                       \qquad(u\in\mathcal O_{M_0}^\times).
\]
For the second formula use the units modulo grade
$d$. The transforms at all characters of order
$<j$ vanish by the sum over the last digit.

For units $u,v,u+v$, multiply by an arbitrary
unit and apply the top identity. Since units span
the additive ring, perfect duality gives
$R_0(u+v)=R_0(u)+R_0(v)$ modulo grade $d+1$.
Extend to the truncated ring by
$S_0(a)=R_0(u+a)-R_0(u)$ with both arguments
units. For two such choices whose difference
is a unit this agrees by the preceding addition
rule. Otherwise insert a third choice avoiding
the forbidden residues. Choose $u,u+a,u+a+b$
all units to prove additivity. Products of
differences of units give multiplicativity.
The inverse extends similarly. The top identity
extended by differences of units, compared with
the second identity, gives
\[
       \psi(\varpi^{-d}S_0(\pi)R_0(u))
                         =\psi(\varpi^{1-d}R_0(u)).
\]
Hence $S_0(\pi)=\varpi$ by the same duality.
Multiplication by powers of this prime gives
the additive identity at every smaller order.
The Tate sum and the unchanged unramified
parameter prove \eqref{shell:tate} throughout,
including order zero.

Finally the given $Y$ has arithmetic order at
most $mv_*<d-1$. Compare it with one of the
entries of order $d$ constructed above. This
comparison has order $d$ by the ultrametric
and is known by \eqref{shell:outside}. The split
ultrametric now gives order $\le d$ at the
image of $X$, hence a label $y_Y\in G$.
By \eqref{shell:product} and the simultaneous
choice,
\[
          (\tau_Y)_{I_i}=Q'_{r_i(Y)}
                          =(Q_{b_{y_Y}})_{I_i}
                                      \qquad\text{for every }i .
\]
Apply Lemma~\ref{ram:hom} in degree $p$. We
obtain $\tau_Y=Q_{b_{y_Y}}$ over $I$, including
its Weil action. Adjunction on $K/F$, the strict
comparison there, \eqref{shell:synthetic} and
\eqref{shell:tate} give
\[
       \gamma_F(Y,X)=\gamma_I(\tau_Y,1)
                  =\gamma_{M_0}(b_{y_Y})
                  =\gamma_M(y_Y).
\]
This is the required split factor by projection.
The Euler comparison is already given by the
strict assignment. Return by Lemma~\ref{inv:return}
on the original pair, making the same preparations
over the desired tame testing fields.
\end{proof}

\needspace{11\baselineskip}
\part{The comparison on the final inducing fields}
\section{The reflected index on the inducing field}
\label{dir:sec}

Use the ranks, heights and lower comparisons of
\S\ref{tb:sec}. We first record the scope of the
preceding construction.

\begin{corollary}[Extension of the contact bounds]\label{dir:extend}
The conclusions of Proposition~\ref{opp:main} and
Theorem~\ref{opp:contact} hold also with the initial
bound at $p$ replaced by \eqref{mid:range}. In this
case use the ordinary character throughout the first
interval, including when $pH\le3$. Replace
\eqref{cal:margin} there by \eqref{mid:first}.
\end{corollary}
\begin{proof}
At a stop in the initial degree the temporary height
$H'$ is at least $H$. For $pH'>4.4$ use the ordinary
calculation in \S\ref{cal:sec}. At the remaining stops
in this degree $pH'/2>1$. In later degrees before
the next equality, \eqref{mid:first} uses only
\eqref{cal:probe}, the closed contact at the stop
and the preceding prime expansions. In particular it
does not require identification of the reflected indices.
Use \eqref{mid:literal} for both the trace of each
logarithm and the adjacent probes. It gives
$pI_0>H+C$ and the norm bounds of
Lemma~\ref{cal:adjacent}. The two linear norm estimates
at the end of that proof are unchanged. On this part
a stop at or near half the preceding height is impossible
by \eqref{mid:first}, since $AC<H/2$. This last
assertion concerns a drop after the initial degree.
Thus the moving part of the argument for
Proposition~\ref{cal:fixed} here involves only the
initial ordinary prescription.

At the transition to the next equality use the
two cases following \eqref{mid:inside}. For $J>B/2$
in that notation all the required terms of degree
at least $p$ vanish on both fields. For $J\le B/2$
the old derivative and norm estimates apply with
$\beta(B-J)>b$ and $pL>1$. The increased insertion
grades there give \eqref{cal:edit} in both cases.
For the overlap of successive stops in the latter
range the bounds in the proof of
Proposition~\ref{cal:fixed} use $n\ge p^2$ and
$nJ>4.45$. At $n=p^2$ one uses
$\rho+C<.477J$ for the invisibility of the additional
differential. For the ensuing degree-$p^2$ disk the
only modified tests are those with $\rho$. The
bounds following \eqref{mid:eq2}, with $\rho<.252H$,
give both \eqref{corr:tests} and \eqref{corr:extra}
for adjacent probes and boundary contacts, and the
overlap at a later change. Higher degrees use the
previous estimates unchanged.

In particular the norm to each individual field reaches
the required prescription, and the difference of the
two halves in \S\ref{opp:sec} is positive since the
drop is strict. At a boundary on the first interval
use the grade $s-\Omega'$ of \S\ref{mid:initial}.
The same trace calculation then excludes a boundary
root. This proves the corollary by the same induction.
\end{proof}

\subsection{The first directions}

Let $P$ have degree $r>1$ and scalar primitive
disagreement $S$ with $V$ of degree $D$. Thus
$P\otimes V^\vee$ has sole break $S$ with $rDS$
prime to $p$ in integral units. In particular it is
irreducible on wild inertia. The direction assertion
of Lemma~\ref{hp:first} holds in either ordering of
$r,D$, including equality. Indeed \eqref{rf:prod}
gives
\[
  F_P(S)=F_V(S),\qquad
  \mu=r(S-v_P)=F_V(h),\qquad h=H_{P\otimes V^\vee}(v_P),
\]
using $F_C=J_C/\dim C$. The proof with
$\mathcal B_{P\otimes V^\vee}(v_P+)$ and
$\mathcal B_{P\otimes V^\vee}(v_P)$ uses only these
identities and Schur's lemma. For two entries of
degree $r$ the common algebra in that proof uses
$J_P(a)/r$ at the last disagreement $a$ of the
entries. Multiplying the deficit in normalized units
by $D$ gives the bound for $d_V$. No divisibility of
$r$ by $D$ occurs. We call the nonidentity conjugation
characters on the last nonscalar matrices the first
directions. Each is of order $p$. In a cyclic step
use a Weil invariant one after the indicated preparation.

\begin{lemma}[First directions]\label{dir:dual}
Suppose $V$ is induced from a character on a total
field $N$, up to a tame sign, with last permutation
break $\ell<v_P$. Put $w=\omega_N$, $b=\ell-w$.
For every first direction of $P$ of break $j$ one has
\begin{equation}\label{dir:index}
 F_V(x)=X_N(x)\quad(0\le x\le h),\qquad
         h\le K_P\le j\le\min(v_P,\max(h,\ell)).
\end{equation}
If $\mu>b$, then
\[
    j=K_P=h=w+\mu,\qquad
    F_V(v_P)=v_P-w,\qquad F_V(S)=v_P-w+j/r .
\]
In particular at the ground field for a source of
degree $m$ over the chosen reference at $s$,
\[
        w=\frac{m}{m-1}(s-J),\qquad
        j=s+w/m-(J-\mu)
\]
in this case.
\end{lemma}
\begin{proof}
For $x<h$ apply \eqref{rf:dual} off the jumps.
The reflected group is above $v_P$, so that the
whole commutant on the tensor acts on the second
factor alone. It is diagonal in its inducing basis
since that group is above $\ell$. This commutant
is exactly $1\otimes E_{V^\vee}(x)$, by testing a
pure second-factor operator. Its dimension is the
number of orbits at $x$, since all diagonal orbit
projections commute. Integration gives $F_V=X_N$.

The lower bounds on $j$ follow from the first
directions. The direction is trivial above $v_P$
since the matrices there are scalar. For
$z\in\Gamma^{v_P}$ the matrix of the tensor at $z$
commutes with the group strictly above $h$ by
\eqref{rf:dual}. Above $\max(h,\ell)$ the second
factor commutes with $V^\vee(z)$, so the first
commutes with $P(z)$. This gives the remaining bound.

If $\mu>b=X_N(\ell)$ then $h>\ell$ and all the
bounds give $j=h=w+\mu$. Between $\ell$ and $h$
the commutant on $V$ is the full diagonal. By the
left limit at $h$ on the tensor, the span on $V$
strictly above $v_P$ is that diagonal. Thus $F_V'$
continues to be one between $h$ and $v_P$, if that
interval is nonempty. Finally $F_P(j)=j/r$ at
the first jump and \eqref{rf:prod} gives the last
identity. Substitute $v_P=S-\mu/r$ for the assertion
over the ground field.
\end{proof}

\subsection{Saturation}

\begin{proposition}[Saturation]\label{dir:field}
In the construction of Theorem~\ref{opp:contact} and
Corollary~\ref{dir:extend} the field indices $Z_i$
of \S\ref{ct:sec} are the reflected indices $z_i$
of \S\ref{pf:sec}, using the calibrated representatives.
An equality index is saturated. If a source retaining
the earlier scalar agreements is induced from a block
of degree $r$ on a total field $L$, then
\begin{equation}\label{dir:orbit}
    X_L'(x)/r\le1/D_i\quad(0<x<Z_i),\qquad
    M+X_L(Z)/r<1.112 C
\end{equation}
off the jumps, with the notation of \eqref{tb:data}.
In particular the last field of a line induction
satisfies $X_L(Z)\le C$ before a choice of coefficient
on that field.
\end{proposition}
\begin{proof}
At an incoming disagreement $s_{i-1}$ replace the
preceding reference by its actual induction. It agrees
in scalar there and above. Consequently the tensor
with $T_i$ is still primitive and $F_{i-1}(s_{i-1})$
is unchanged by \eqref{rf:prod}. The induction
has the same last disagreement with its predecessor
for the same reason. This applies also when the
current member has itself been replaced, since the
preceding disagreement is greater than $s_i$.
Use the profiles for this sequence of representatives.

For a nonlinear preceding member the permutation
break is below $v_i$. Indeed the loss
$s_{i-1}-v_i$ is at most $B_{i-1}/D_i$ by duality.
Use \eqref{cal:margin} or the bound $s_{i-1}-\ell>.69/p$
on the first interval of \S\ref{mid:initial}, where
$D_i\ge p^2$. Thus \eqref{dir:index} applies through
$z_i$ by \eqref{pf:initial}. In view of
\eqref{pf:dual} this says
\[
                 X_{N_{i-1}}(z_i)=\delta_i .
\]
For a line this is immediate. Hence $z_i=Z_i$.
At an equality the contact is passed strictly by
the denominator argument following \eqref{mid:eq2}.
Thus $Z_i>\ell_{N_{i-1}}$, so $F'_{i-1}(z_i-)=1$.
In particular \eqref{pf:sat} applies, with
$Z_i+B_i=s_i+c_i$.

For the first bound of \eqref{dir:orbit} use the
stabilizer argument of \eqref{mid:partial} with the
present indices. It requires only agreement strictly
above each $s_i$, as a constituent on the stabilizer
has that scalar. For the second include $X_L(Z)/r$
as a final term in the integral of
Corollary~\ref{ct:loss}. On $0<x<Z$ the list there
is nonempty. Its last member $j$ contributes the
bound $1/D_j$ to the extra derivative. Thus, with
$o$ the last equality and $Z_*=\max_{j\ge o}Z_j$
through the reference degree,
\[
        M+X_L(Z)/r\le (Z_*-Z)/p+\sum_{j\ge o} c_j
              \le C\left(1+\frac1{\beta(p-1)-1/d}\right)
\]
by the same geometric sum. This proves the assertion.
\end{proof}

\subsection{Conductor of a direction on the old field}

Take a chosen center at $s$ with field $N$ and
coefficient $\gamma$, and write $T$ for its signed
induction. The calculation below also applies to
each of the probes at this radius. Put $w=\omega_N$,
$\ell=\ell_N$, $b=\ell-w$, $g=s-J$ and $\zeta=w-g$.
For the field calculation alone, on the first interval
of \eqref{mid:range}, we allow the auxiliary extension
of the ordinary character described just before
\S\ref{mid:firstlast}. It retains the action at and
above $s$. Thus the twist distance of a first direction
of the source against this auxiliary reference is still
$D\mu$, by Lemma~\ref{hp:first}. All factor calculations
will use the actual probes.

\begin{lemma}[Conductor on the old field]\label{dir:exact}
The off-diagonal part of $\End T$ in the inducing
basis has all slopes at least $s-\zeta/(p-1)>\ell$,
with the preceding convention. If $\chi$ is a first
direction of a primitive attachment $X$ at $s$, then
\begin{equation}\label{dir:local}
            \Sw_N(\chi|_{W_N})=D\mu,\qquad
                            \mu=m(s-v_X)
\end{equation}
in integral units. Thus the cyclic field $K$ of this
direction satisfies $[KN:F]=pD$ with total ramification.
\end{lemma}
\begin{proof}
For two conjugates of $\gamma$ write their difference
as an element of valuation $-s+\alpha$. Then
\[
                       0<\alpha\le\zeta/(p-1).
\]
Indeed the sum of the excesses over all nonidentity
embeddings is $w+W_D+(D-1)s=\zeta$ by the derivative
product and $W_D+Ds=J$. The largest is attained at
least $p-1$ times by the last cluster. The field of
the pair has different $\Omega\le\ell$ by the two
projections. At $I=s-\alpha-\Omega$ the subgroup
change is in its final linear part. We check that
the quotient at grade $I$ is the trace character
of that difference.

On the first interval of \eqref{mid:range} this
was verified following \eqref{mid:literal}. Elsewhere
\eqref{cal:margin} gives $I>.287J$, and the norms
reach grade at least
$\min(pI,s-\alpha-w)>J/2$. On an ordinary interval
$1-w\le J+1/p$ and $pJ>2.89$, hence $pI>1-w$.
On a nonordinary interval with $dH>6.25$ one has
$C<.195J$, $\zeta<1.001C$ and $b<1.213C$ by
\eqref{tb:list}. Thus $I>.53J$, so $I>C+H/p$
and
\[
        dI>.53(dH-1.112)>1+(p-1)H\ge p(1-Z).
\]
Use Proposition~\ref{dc:ref}. On the remaining
degree-$p^2$ interval use the corrected prescription.
Here $\rho<.252H$, $I>.287J$, and
\[
 pI>H+2C+\eta,\qquad I+C>.287(H-1.112C)+C>\rho,
 \qquad I+\Omega-w>.65J>\rho .
\]
These give \eqref{corr:tests} and \eqref{corr:extra}
by \eqref{corr:diff} and \eqref{corr:absolute}.
This proves the trace assertion.

The quotient is nontrivial on this grade by trace
duality. Above it both the linear term and all higher
terms disappear. Induction on the orbit therefore gives
the stated off-diagonal bound. If $\mu\le b$ then
$j\le\ell$ by Lemma~\ref{dir:dual}, so this part
has unchanged Swan conductor on twisting by $\chi$.
The diagonal part is the induction of the trivial
line of $N$. Its Swan change is exactly the left
side of \eqref{dir:local}, by induction in dimension
zero. The whole change is $D\mu$. If $\mu>b$,
then $j=w+\mu>\ell$, and the upper change gives
\eqref{dir:local} directly since the ramification
group at $j$ fixes the labels. Positivity gives a
ramified restriction of order $p$. This proves the
assertion on the fields.
\end{proof}

\section{Changing a proper inducing block}
\label{pp:sec}

Let $p\ge11$ and work in mixed characteristic. Assume
the strict comparisons \eqref{inv:test} through $m=p^k$
and the full comparisons in degrees through $m/p$, with
their inverses and compatibilities, over the fields in
use. Keep the convention on the second dual and on
induction of actual representations, including any fixed
tame sign. In the ramification calculations take integral
units on the current base unless otherwise specified.
Use the preparations, including the choice of a Weil
invariant direction, of Lemma~\ref{hp:first}. Under
tame extension all upper indices are multiplied by the
ramification index. In limits compare the indices in
the original units. At a total field $L/F$ in a
tower of cyclic steps of degree $p$, the necessary
tame refinements can be made on $F$. Indeed wild
inertia is transitive on the embeddings, whence
$W_F=P_FW_L$ and $W_L/P_L\simeq W_F/P_F$.
The corresponding tame extension of $F$ has the
same degree and gives the prescribed extension of
$L$ by composition. Refinements can be made
successively, retaining directions already fixed.

\subsection{A high first break}

Let $V$ of degree $D$ be induced from a character of a
total field $N$, up to a tame twist. Put $w=\omega_N$,
$\ell=\ell_N$ and $b=\ell-w$. Write $K_P$ for the least
break of a nontrivial wild self twist of $P$, and $v_P$
for the last projective break. Recall $F_P=J_P/\dim P$
and $f_P=F_P'$.

\begin{lemma}[A primitive inducing block]\label{pp:block}
Let $P$ of degree $r>1$ have scalar primitive
disagreement $S$ with $V$, in either ordering of the
degrees, including equality. If $i=K_P>\ell$, then
every first direction has break $i$ and, writing
$H=H_{P\otimes V^\vee}$,
\begin{equation}\label{pp:index}
 H(v_P)=i,\qquad r(S-v_P)=i-w,\qquad
 F_V(v_P)=v_P-w,\qquad F_V(S)=v_P-w+i/r .
\end{equation}
The span of the matrices of $V$ at $v_P+$ is the
full diagonal in the inducing basis. On $(\ell,v_P)$
one has $f_V=1$.

For a cyclic step of break $i$ the permutation profile
of the compositum over the new base, through its last
break, is unchanged in the respective integral units.
In particular its different and last permutation break
are again $w,\ell$.
\end{lemma}
\begin{proof}
We have $v_P\ge i>\ell$. By \eqref{dir:index},
$H(v_P)\le i$ and no first direction has break above
$\max(H(v_P),\ell)$. Thus $H(v_P)=i$. Since
$X_N(i)=i-w>b$, Lemma~\ref{dir:dual} gives
\eqref{pp:index} and the diagonal assertion in its
proof. For the last statement the group of index $i$
fixes all the embeddings of $N$ and maps onto the
cyclic quotient. Intersecting each earlier group
with the cyclic kernel therefore preserves its image
on the embeddings. The subgroup change of numbering
is the identity through $i$. This proves transitivity,
the assertion about the orbits and hence the statement
about the different.
\end{proof}

Here is the useful precision on the coefficients of the
old field. In this lemma take the final reference $T$
of degree $D<m$ at $s$ in Theorem~\ref{opp:contact}
or Corollary~\ref{dir:extend}, and put $J=F_T(s)$.
Take a scalar attachment $X$ of degree $m$ with $mDs$
integral prime to $p$. The old inductions in question
have the same scalar as $T$ at $s$ and above. Hence
each has normalized height $J$ at $s$ by
\eqref{rf:prod} applied with $X$.

\begin{lemma}[Stability of the initial derivative]\label{pp:der}
Choose the last minimizing tolerance sufficiently
small after fixing the earlier monics. If $K_X>\ell$
for this center then
\[
        w=\frac{m(s-J)}{m-1},\qquad
        c>s+w/m=J+w
\]
for the logarithmic derivative gain $c$ of every
proper generator in \eqref{cal:der}. In particular
$t>s+w/m$ for the linear variable. Every change
of the old monic of degree $<D$ and weight strictly
greater than $-Ds$ preserves the initial of its
derivative on the unchanged reduced basis. The old
interior probes can all be taken of different $w$.
\end{lemma}
\begin{proof}
The first identity follows from \eqref{pp:index}.
Put $w_0=m(s-J)/(m-1)$, a number known before the
last minimizing change. Restore the original scale
before considering denominators. The gains in \eqref{cal:der} are
the slope $t$ and the logarithmic derivative gains
of the preceding monics, computed in the old
degree-$D$ field on a tame preparation. Thus their
denominators have $p$-part dividing $D$. On the other
hand $J=Ds-A_T/D$ has denominator of $p$-part $m$,
whereas $w_0$ has denominator of $p$-part at most
$D$. Thus $J+w_0$ differs from the minimum $c_0$
of the indicated gains. Fix the earlier monics and
choose the last tolerance $\xi$ smaller than this
positive distance, in addition to the preceding
requirements. Then \eqref{cal:probes} on the chosen
center gives
\[
                  J+w_0=J+w\le c_0+\xi ,
\]
which forces $J+w<c_0$.
The derivative of the monic has grade
$-Ds+J+w$ by the last coefficient weight. The
product rule on the reduced basis gives strictly
higher grade for the derivative of every indicated
change. The comparison is in the common basis
of polynomials of degree $<D$, so also holds on
evaluation at the new generator. This proves the
assertion.
\end{proof}

\begin{proposition}[A single permutation break]\label{pp:single}
Let $C,P$ have the same degree $r>1$ and scalar
primitive disagreement $S$ with $V$. Suppose they
have scalar disagreement with one another at
\[
    A'=S-d'/r>\max(v_C,v_P),\qquad
                r^2A'\in\mathbb Z,\qquad p\nmid r^2 A'.
\]
Put $j=K_C$ and $i=K_P$. If
\[
          \min(i,j)>\ell,\qquad
                   j>(w+d')/(1-1/r),
\]
then
\begin{equation}\label{pp:one}
          i=(w+d')/(1-1/r),\qquad
           f_P(x)=1\quad(i<x<v_P).
\end{equation}
On the preparations $P$ is induced from a line over
a total field of degree $r$ whose first and last
permutation breaks are both $i$.
\end{proposition}
\begin{proof}
The tensor $P\otimes C^\vee$ is irreducible on wild
inertia by the denominator. Put $i_0=\min(i,j)$.
Its last projective break is $\max(v_C,v_P)$ since
a tensor product acts by scalars only when each
factor does. By the first and last break calculation
of Lemma~\ref{wit:tensor}, and \eqref{pp:index},
its least self twist has break
\[
     r^2(A'-\max(v_P,v_C))=r(i_0-w-d')\le i_0 .
\]
Here every self twist of either factor is a self
twist of the tensor. Hence $i_0<j$, $i=i_0$ and
$v_P>v_C\ge j>i$. The nonscalar matrices at the
last projective break of the tensor come from $P$
alone. By the same calculation a conjugation character
on such a matrix has the least break of the tensor,
and is a self twist of $P$. Thus equality holds
in the display. This gives the first formula in
\eqref{pp:one}.

Write $H_1=H_{P\otimes V^\vee}$ and
$H_2=H_{P\otimes C^\vee}$. Both exchange $i,v_P$.
On this interval, off the jumps, one has
\[
  -H_1'(x)=f_P(x),\quad f_P(x)f_P(H_1(x))=1,\quad
                  f_P(x)f_P(H_2(x))\le1.
\]
The first two formulas follow from \eqref{rf:prod}
and $f_V=1$. For the third use
$e_{P\otimes C^\vee}(x)\ge e_P(x)e_C(x)$
and the first identity of \eqref{rf:prod}, with
the roles of the factors interchanged. Now
$\varphi=H_1\circ H_2$ satisfies
\[
            \varphi'=f_C,\qquad
                  f_P(\varphi(x))\ge f_P(x).
\]
Indeed $F_V(\varphi(x))-F_C(x)$ is constant, and
the two derivative comparisons give the inequality.
Up to the fixed point $x_2$ of $H_2$ the commutant
on $C$ embeds in the commutative commutant on the
tensor, so $f_C\le1$ until that point. Initially
$f_C=1/r$ since $j>i$. Thus $\varphi(x)<x$ for
$i<x\le x_2$. Applying the inequality just after
any proposed jump excludes all jumps of $f_P$
in this interval, by continuity of $\varphi$ and
monotonicity of $f_P$. Since $H_1(x_2)<x_2$, the
fixed point of $H_1$ lies inside the constant interval.
Reflection gives the second formula in \eqref{pp:one}.

The commutant on $P$ there is commutative before
$x_2$ and then unchanged by inclusion and equality
of dimensions. It has dimension $r$, so the
restriction consists of $r$ distinct lines.
Normality makes this a system of imprimitivity.
The group at $i$ is irreducible, hence transitive
on it, while the group at $i+$ fixes each line.
The stabilizer of one line gives the assertion,
including total ramification.
\end{proof}

\subsection{Coordinates at a primitive disagreement}

We give the details of specialization for use with a
single block or two blocks. They apply also to a
line as preceding test. At that test first divide
by the common line, restoring it after the calculation.

\begin{definition}[Primitive coordinates]
In this subsection use $l$ for the preceding degree,
$n=ql$ for the final degree with $q>1$, and $l v_F$
for the filtration on coefficients. Denote the preceding
coefficient by $\Gamma$, its monic by $f$, the weight
of its last vector by $W=-A_0$ and its critical depth
in these units by $B$. Use the conventions at the line
of \S\ref{intp:sec}. For a primitive change of depth
$0<g<B$ put
\[
 b=qg,\qquad A=q^2A_0+(q-1)b,\qquad
             w=qW-(q-1)g .
\]
Thus $b$ is an integer prime to $p$, the final critical
depth in integral units on the field of degree $n$.
The last weight is $w=-A/q$. Use the reduced polynomials
of degree $<l$ times $1,f,\ldots,f^{q-1}$, with
$\operatorname{wt}(f)=W-g$, as in \eqref{ssep:monic}.
The weights are distinct modulo $l\mathbb Z$.
\end{definition}

The graded field of each primitive monic is determined
by its binomial initial. Hence when this initial is
fixed we have a common homogeneous line in each
degree of $q^{-1}\mathbb Z$. Use representatives
with \eqref{intp:quadratic} on units above some
$\theta<g/2$ satisfying \eqref{intp:theta}.
The correction preceding Lemma~\ref{intp:odd}
gives these choices, including at an attained half.
We may increase $\theta$ while keeping $\theta<g/2$.

\begin{definition}[Bounded digits]
As in Lemma~\ref{intp:digits} take a residue parameter
$z$ over arbitrarily large unramified extensions of
degree prime to $p$, keeping ramification grids fixed
before increasing their residue dimension. In discussing
primary values take finite order normalizations.
By bounded digits of a presentation we mean
bounded-degree digits over $\mathbb F_p$ of its monic
to any required fixed precision, and of the exponents
of its field character on lifted residue bases of
positive unit grades. On a fixed reduced expression
for a prime take the ratio to the value at zero,
required to be primary with bounded digits. Require
the character on residue lifts to be fixed. All bounds
are independent of the residue dimension. By division
in the fixed graded field and Lemma~\ref{intp:digits}
these bounds apply also on moving arguments of bounded
digits with fixed valuation and fixed initial, again
dividing by the value at zero. We use the same convention
for ratios of central values. Constants on the residue
field may depend on the starting entries and on the
fixed tests.
\end{definition}

\begin{lemma}[Recovering a presentation]\label{pp:read}
For actual entries in this primitive family use the preceding
test and the interior tests of degree $l$
immediately below $g$, including the two variations of
Lemma~\ref{intp:odd}, on the required tame grids. Assume
the exponents and central values known. Suppose the arguments
of tame variation and the center on residue lifts are constant
in $z$. Require the central ratios to zero, including the center
ratios on ground primes, to be primary with uniformly bounded
digits. Then the presentations
can be chosen with fixed primitive initial and bounded
digits, retaining the given calibrated presentation
at zero.

If the monics already have bounded digits and fixed
initial, only the comparisons against the preceding
test and the unvaried interior columns are needed to
read the actual field characters.
\end{lemma}
\begin{proof}
In particular a change of monic of order strictly below the
critical half, retaining the entry and having bounded digits,
preserves these bounds on the character.
The comparison with the preceding test fixes the
primitive initial. Indeed $P(\Gamma)$ for a monic
$P$ of the family has precisely its constant block
as initial, of weight $q(W-g)$, and taking the
oriented norm reads its residue to the $l$-th power
times a fixed nonzero factor. Frobenius is bijective.

Choose $g/2<\beta_0<\beta<B/2$, with
$g-\beta$ satisfying \eqref{intp:theta} and the
calibration threshold strictly below $g-\beta$.
A threshold for all starting monics can be chosen
by the correction of \S\ref{intp:spec}. Choose the
test order $j<g$ with \eqref{intp:denom} in the
available interval. The variation reads
$P_z(M)/P_0(M)$ on the test field of coefficient
$M$, by \eqref{intp:oddformula} with either
orientation, using the functional equation for the
opposite order. The quotient is principal by the
initial just determined. Undo the square on the
primary group. The decoding after \eqref{intp:denom}
with a single field and no spread gives bounded
digits of $P_z-P_0$ through every gain $<\beta_0$.
In fact the terms with different exponents of $f$
are read in different cosets, with loss at most
$(q-1)(g-j)$. Complete the remaining digits by
those at zero. This last edit has order at most
$g-\beta_0<g/2$ in the present units. It preserves
the entry and the prescription with any intermediate
threshold sufficiently near $g/2$ by the correction
before Lemma~\ref{intp:odd}.

We explain a recovery using only interior tests for
the characters. Write $C_z$ for the resulting
companion and $\lambda_z$ for its actual scalar.
In an interior comparison the moving argument is
$(f-\delta)(C_z)$ for the scalar changes of
Lemma~\ref{intp:generators}. This is a valid
degree-$l$ monic on the indicated further grid
since $\delta$ is a ground scalar with weight just
above $W-g$. Take an extension of its divided
prescription. In \eqref{pair:central} the fixed
field character is evaluated on a principal ratio
of values of $P_z$ and $P_0$, of bounded digits.
The additive terms have the same bound and the
Gaussian is fixed. Hence we have bounded digits
for the ratios of $\lambda_z$ at these arguments
and likewise at $f(C_z)$. Signed products of the
comparisons give this assertion on the norms of
the quotients
\[
          (f-\delta)(C_z)/f(C_z)
\]
from the auxiliary tame fields by
Corollary~\ref{split:fieldnorm}.
Here $f(C_z)$ has integral field valuation
$-q(A_0+g)$ prime to $p$. Thus
Lemma~\ref{intp:generators} applies. Its choices of
coefficients and separating grades can be the same
for the entire family, since on each graded piece
only the fixed primitive initial occurs. Successive
division by these principal generators up to a
common conductor bound reads the character on all
positive units by Lemma~\ref{intp:digits}. The
characters at zero on the generators are fixed.
A common bound on the required precision follows
already from the strict prescription at $g$ and
the fixed prefix.

A ground prime and $f(C_z)$ have relatively prime
valuations $n$ and $-q(A_0+g)$. On the first use
the center, and on the second the test against
the reference. Fixed residues are ground residues
and the character there is the center. Removing
the remaining principal units and using an integral
linear combination of the two valuations proves
the assertion for a slot prime.

For the final assertion use these same comparisons
on the original presentations. The fixed test sees
the unchanged leading constant and the original
moving field sees an argument of fixed initial,
so the bounds follow from \eqref{pair:central}.
All comparisons remain valid on the edited monics
since the prescription is retained with a possibly
smaller margin below half. Thus the second part
of the proof gives bounded digits there as well.
This determines prime values in the actual extension
without a choice of a root of its central value.
\end{proof}

\begin{lemma}[Variation of two presentations]\label{pp:pair}
Take two such moving presentations of the same
degree $n$ at the same $g$, each with fixed
primitive initial and bounded digits.
An order $c$ for their comparison means Swan
exponent $A+c$. Suppose $0<c<b$ and the order and
the oriented argument of tame variation are fixed
for all nonzero parameters. Then they persist at
zero, and the central ratios to zero are primary
with bounded digits. The last conclusion applies
also if constancy on the whole family is given
in advance.
\end{lemma}
\begin{proof}
By \eqref{pair:in} a difference of primitive initials
would give $c=b$, so the initials coincide. Denote
the two monics by $P,Q$. A first difference of gain
$\alpha$ means
\[
       \operatorname{wt}(Q-P)=q(W-g)+\alpha=w-u,
                       \qquad u=g-\alpha .
\]
If $0<\alpha\le g/2$, the calculation of
\S\ref{ns:edit} on a single primitive field gives
$c=qu$. We recall the precision points of that
calculation. Take $\theta_0$ just below $g/2$
within the prescriptions and $a$ just below $u/2$.
All inequalities in \eqref{ns:margin} with
$s_1=u,\lambda=\alpha$ are strict for suitable
choices, also if $u=g/2$. For instance at the
limit $2(a+\alpha)=g+\alpha>g$ and
$2a+B=u+B>u+g$. The discrepancy of
\eqref{ns:divide} is trivial above $\theta_0$
and is additive on increments of grade at least
$a$ since $2a>\theta_0$. On each grade the
last-coordinate pairing is perfect, with fixed
inverse on homogeneous components. Solve as in
\eqref{ns:solve}, now directly in the primitive
field. The correction of $Q$ has weight at least
$w-\theta_0>w-g/2$ and leaves the first difference
unchanged. The division at $u/2$ in
\S\ref{ns:edit} then gives \eqref{ns:sw} on the
corrected representatives, including equality at
the half. The proof with no preceding nonlinear
step uses the same trace formula with trivial
preceding character and no lower projection errors.

In particular the leading tame argument is read
before that correction. It is the norm of the
unique leading term of $(Q-P)(C_P)$, $C_P$ the
companion of $P$. In the fixed graded field
this is the $n$-th power of its residue coefficient
times a fixed nonzero factor. The exponent is
invertible on residue units. If instead the gain
is strictly greater than $g/2$, including identical
monics, edit $Q$ to $P$. This keeps the entry
by the argument before Lemma~\ref{split:variations}.
Both characters now agree on units of grades at
least $g/2$ by the retained prescription. Hence
their quotient has order $<b/2$ in integral field
units and gives precisely that order for the
pair by Theorem~\ref{proj:main}. The identification
with the actual quotient, including the prime,
is the one at \eqref{proj:tensor} and
\eqref{proj:prime}, as in \S\ref{ns:open}.

Suppose first $c\ge b/2$. For every nonzero parameter
the difference has exactly the gain $g-c/q$, and
its leading coefficient is fixed by the preceding
norm calculation. The vanishing of the earlier
digits and this last nonzero value are identities
of bounded degree. They hold at zero by
Lemma~\ref{intp:digits}. We can now make the
correction of \S\ref{ns:edit} on the entire family.
It has bounded digits. Indeed matched multipliers
and the quotient in \eqref{ns:divide} use polynomial
division in the two monics, inverse at fixed initial,
the fixed strict action on the deep quotient and
the two given characters on principal units. Solving
on successive grades uses only the fixed graded
inverse and additive duality. The number of grades
is bounded on the chosen grid. By Lemma~\ref{pp:read}
the actual scalar on the corrected monic has
bounded digits as well. Thus on both sides of
\eqref{pair:args} we have arguments of fixed initial
and bounded digits. Formula \eqref{pair:central}
gives the asserted ratios.

If $c<b/2$, the vanishing through gain $g/2$
first persists at zero in the same way. Put both
entries on $P$ over the whole family. This change
has bounded digits by Lemma~\ref{pp:read}. The
margin below the half can be chosen within the
distance to the next grade on the fixed grid.
Write $\eta$ for the oriented quotient of the
two characters. Use \eqref{proj:eps} with the
last-coordinate character $\Psi$ of \eqref{proj:add}.
At nonzero parameters $\eta$ has order $c$.
The initial of its linearizer at valuation $-A-c$
is fixed. Indeed the tame argument records its
norm, with fixed scale, and the norm on its residue
coefficient is the $n$-th power. By \eqref{ret:line}
and the graded last-coordinate pairing this fixes
the nonzero functional of $\eta$ at $c$. Test on
a residue basis at this and every higher grade
through the conductor bound. Triviality above $c$
and the given functional at $c$ persist at zero
by Lemma~\ref{intp:digits}.

Finally solve \eqref{ret:line} for $\eta$ with
$\varphi=\Psi$ on increments of integral grade
$\ge\lceil c/2\rceil$. Descend one grade at a
time by the fixed homogeneous pairing, using
the divided square also at an attained half.
This gives a linearizer of bounded digits with
the fixed leading coefficient. The additive
term uses the last coordinate and the character
term uses the bounded prime and positive values.
The Gaussian is unchanged by \eqref{proj:add}.
This proves the desired assertion on the whole
family. In both cases the leading coefficient
has been established before using any division
by the separating argument.
\end{proof}

\subsection{A displacement on the given block}

We return to a base $L$ at which $C$ of degree $r>1$
has scalar primitive disagreement $S$ with $V$ of
degree $D$. For this construction take $r\le m/p$.
In particular the full inverse in degree $r$ is
available. Write $\widehat C$ for the assigned split
entry. The field on which its scalar is evaluated
need have no relation to the field inducing $V$.
At first $V$ need not be presented as an induction.

Suppose $v_C<A<S$. On a sufficiently fine tame grid choose
$v_C<A'<A$ with $r^2A'$ integral and prime to $p$.
Put $h=r^2A'-A_C$.

\begin{lemma}[Changing one or two blocks]\label{pp:family}
There is a degree-$r$ family $C_z$ with $C_0=C$ and sole
scalar disagreement $A'$ with $C$ for $z\ne0$. All members
retain the scalar at and above $A$. The split entries have
bounded digits at an actual smaller primitive test for $C$.

Let $C^*$ of degree $r$ have the same attachment at $S$,
with $v_{C^*}<A'$ and $0<c=S_L(C,C^*)-A_C<h$. Both changes
can be made with the same parameter, preserving $c$ and
the oriented argument of tame variation. The central ratios
to zero are primary with bounded digits. The single change
assertions hold for each entry.
\end{lemma}
\begin{proof}
Take a primitive test $U$ for $C$, of degree $l<r$,
and put $y=d(C,U)$. We claim $y\ge S$. Otherwise
$U$ has the scalar of $C$ at $S$ and above, as
disjointness at $S$ would imply $d(C,U)\ge S$.
Thus $U$ would have sole disagreement $S$ with
$V$, impossible by the denominator $rD$. The
disagreement at $y$ with $U$ is itself scalar
primitive by scalarity of $C$ and the argument
after Lemma~\ref{ram:metric}. If $y=S$ the reduced
denominators give $l=D$, and $V$ itself can then
be used as $U$. In particular the construction when
$r\le D$ always has $y>S$.

Use the preceding coordinates over $L$ with
\begin{equation}\label{pp:units}
 n=r,\qquad q=r/l,\qquad g=l^2y-A_U,\qquad
                b=B_C=r^2y-A_C=qg
\end{equation}
by \eqref{rk:rec}. The common adjoint of entries
with this attachment at $S$ is given by
$r^2S-A_C=rF_V(S)$ by \eqref{rf:prod}. We have
$0<h<b$, using $A'>v_C$ and $S\le y$.
In the case of a mate the inequality $c<h$ gives
agreement at $A'$ and above, since $C$ is scalar
there. Hence $U$ is a primitive test with the same
disagreement for the mate. Use one calibrated
presentation of $\widehat U$ for both, as in
\S\ref{ssep:sec}. Their primitive initials agree.

Write $P$ for the monic of $\widehat C$, in the
indicated basis. Use a single reduced term $E_0$
of degree $<r$ and weight $w-h/q$ in the $l$-units
of that basis. There is such a term since the
weights run through the $q^{-1}\mathbb Z$ grid
and $h$ is an integer. Set
\begin{equation}\label{pp:motion}
                        P_z=P+[z]E_0 .
\end{equation}
Here $[z]$ is a residue lift. Use this as a change
of multiplier one \emph{after} $P$, of depth $h/q$,
even when $h<b/2$. In particular the prescribed
coefficient at zero is available as the identity
choice at every depth greater than $h/q$ after
the primitive step. The monics all have the same
primitive initial since the change gains $g-h/q$.

For the characters use \eqref{split:square} relative
to the original coefficient, including equality at
the new half. At zero this is the original character.
On the moving field it has bounded digits on its
domain. Indeed a multiplier of degree $I\ge h/(2q)$
differs from the old multiplier in matched slots by
degree at least $I+g-h/q>g/2$, with commutator
bound $I-h/q$ against the preceding coefficient
as in \eqref{ns:match}. Thus the old value used
in \eqref{split:square} is the old field value
times its fixed strict action on this deep quotient.
The divided correction is a matrix trace. All
these evaluations have bounded digits by
Lemma~\ref{intp:digits}. Extend by the successive
unit choices following that lemma, anchoring the
values at zero. Fix the residue character and the
value on a prime written in the reduced slots.
The freedom of the actual extension is given by
Lemma~\ref{split:torsor} and tame norm, since the
field is total of $p$-power degree.

The presentation still satisfies the primitive
prescription \eqref{intp:quadratic} above a threshold
strictly below $g/2$. To see this take the threshold
above $h/(2q)$ and above the old prescription threshold,
sufficiently close to $g/2$. Use \eqref{ns:divide}
with $t=g$, $u=h/q$ on such increments. More
explicitly the error between the two increments
has degree at least $I+g-u$, with $2I>u$ and
$2I+B>2g$. The quotient is in the strict part,
its product with one more increment has degree
$>g$, and the difference of the quadratic terms
against the column of order $u$ is invisible.
The two divided prescriptions therefore telescope,
also on the old half. This check concerns only
grades near and above the old half and is valid
for every $0<u<g$. Thus one can use $P_z$ both
after $P$ and as a primitive monic in the preceding
frame.

Take the actual inverse in degree $r$ to obtain
$C_z$. For $z\ne0$, \eqref{pair:in} at the new
change gives $S_L(C_z,C)=A_C+h=r^2A'$. As $C$
is scalar at $A'$, the normalized Swan implies
agreement strictly above $A'$ and disjointness
there. For a member of the group at $A'$, its
commutators with wild inertia lie strictly above
$A'$ and act as on $C$, hence trivially. Schur's
lemma makes the action on $C_z$ scalar at $A'$.
This proves the one-entry assertion.

If $b/2\le c<h$ use the same term in both
monics. Their difference is unchanged and has
gain $g-c/q$ by Lemma~\ref{pp:pair} and its
proof. Thus both order and oriented initial are
unchanged. If $c<b/2$ put the original entries
on the same $P$ with quotient character $\eta$
of order $c$. This is possible by the common
monic argument of that proof. Keep the original
prescriptions with threshold also above $c/q$.
Use the same $P_z$ and relative changes from both
original entries. Here are the compatible choices
of the two extensions. On the prescribed units of
the new change the quotient of the prescriptions
is the quotient of the original strict actions,
since the added column is identical. On $1+x$
with $\nu(x)=I\ge h/(2q)$ it is $\eta(1+y)$
for the matched old field increment $y$.
Indeed the matching error is strictly above $g/2$
and the two original strict actions there coincide.
If $c\ge h/2$, this prescribed quotient already
has order $c$ with the same leading functional,
since matching preserves every graded symbol.
Otherwise it is trivial, and one prescribes the
old nonzero functional at $c$ and triviality
above it. Extend the quotient downwards by
Lemma~\ref{intp:digits}, with its original values
at zero, multiplying the first extension by this
quotient in the indicated orientation. This keeps
all the individual prescriptions. The last-coordinate
pairing on the graded field is unchanged, so the
Tate formula in the proof of Lemma~\ref{pp:pair}
gives the same tame argument. That lemma proves
the assertion on central ratios in both cases.
\end{proof}

We give the precise bound for the changes. In the
case of two entries the following permits a change
also on a side whose first mark already satisfied
the desired bound.

\begin{corollary}[The new permutation break]\label{pp:bound}
Suppose $V$ is induced as in Lemma~\ref{pp:block}.
Put
\[
          d_{\rm in}=r(S-A),\qquad
       H=\max\{\ell,(w+d_{\rm in})/(1-1/r)\}.
\]
Under the hypotheses of Lemma~\ref{pp:family},
if $K_C>H$ one can take $A'$ arbitrarily close
to $A$ from below so that the new first marks,
also on any simultaneous mate, satisfy
\[
       K_{C_z}\le\max\{\ell,(w+d_{\rm in})/(1-1/r)
                               +\varepsilon\}\qquad(z\ne0)
\]
for prescribed $\varepsilon>0$. The same bound holds
for every first direction of the new entries. On
a side with old first mark $>H$ and new first mark
$>\ell$, the new entry is induced from a line with
sole permutation break $(w+r(S-A'))/(1-1/r)$.
\end{corollary}
\begin{proof}
The open choices for $A'$ can be made on tame
refinements with $p\nmid r^2A'$ in integral units.
Indeed take the grid of $r^2 A'$ on finer and finer
bases of ramification index prime to $p$, omitting
the multiples of $p$. Retain $h>c$ when a mate
is used. Avoid also the finitely many coincidences
of $r^2(A'-v_Q)$ with a self twist break of either
old entry $Q$ at its own $v_Q$. The breaks here
are wild and fixed in the original units.

For each old mark $j>H$ take $d'=r(S-A')$ with
$(w+d')/(1-1/r)<\min(j,(w+d_{\rm in})/(1-1/r)+\varepsilon)$.
When the new mark exceeds $\ell$, apply
Proposition~\ref{pp:single}. Suppose instead that an
old mark $j$ is at most $H$ and the new mark $i$
exceeds $H$.
If the new projective break exceeds the old one,
the least break of the tensor with $Q^\vee$ comes
from the new entry alone. It is therefore at least
$i$, but also at most $j$ since every self twist
of $Q$ acts on the tensor. If the two projective
breaks are equal they exceed $\ell$ and
$r(S-v_Q)=i-w>b$ by \eqref{pp:index}.
Lemma~\ref{dir:dual} for $Q$ now gives $j=i$,
again impossible. If the new projective break is
smaller, the least tensor break comes from $Q$
alone. It is $r^2(A'-v_Q)$, excluded by the
choice. Finally a first direction of break
above $\ell$ must have break equal to the first
mark, by \eqref{dir:index} since then $v>\ell$.
\end{proof}

\subsection{Return from the field of the change}

\begin{lemma}[Comparison with a fixed opponent]\label{pp:fixed}
With the choices of Lemma~\ref{pp:family}, let $W'$
be a fixed totally wild opponent of degree $d'\mid m$
over $L$ or over a fixed unramified extension of $L$.
Suppose
\begin{equation}\label{pp:sep}
                r S_L(C,W')/d'-A_C>h
\end{equation}
in the units of the comparison, using restriction of
$C$ on the indicated extension. Then for the
comparison of $C_z$ with $W'$ the spectral exponent
and the argument of tame variation are constant, and
the central ratios to zero are primary of bounded
digits. This holds also on further fixed tame grids
with scaled orders, in either orientation, and with
a fixed change of additive scale. The degree bounds
are uniform for bounded conductors on fixed grids.
\end{lemma}
\begin{proof}
This comparison is available by the rank assumptions,
even if $d'=m$ since $r\le m/p$. Prescribe the entire
path ending at $P$ of \eqref{pp:motion} in
Proposition~\ref{split:list}, with identity steps
thereafter. Take a presentation of the assigned $W'$
in this list. Its first different symbol occurs
strictly before the change of depth $h/q$ in the
$l$-units of \eqref{pp:units}. Indeed a departure
at that depth after $P$ gives normalized Swan
$(A_C+h)/r^2$ by \eqref{pair:in}. A later departure
has strictly smaller normalized Swan by
Corollary~\ref{pair:tree}. This proves the assertion
by \eqref{pp:sep}, also when the opponent has a
different degree and has left at an earlier proper
change.

Keep the very same opposing presentation for each
$P_z$. The entire prefix through the separating
symbol, with its strict and divided actions, is
unchanged on the moving side. Consequently
\eqref{pair:central} applies on these presentations.
For clarity, the quotient of the two monics $P_z/P$
evaluated on the opponent is principal by
\eqref{split:loss}, since the edit has depth strictly
smaller than the separating depth. In the reverse
evaluation the initial of the opposing monic is
the value of its homogeneous polynomial on the
unchanged symbol, to the remaining power in
\eqref{pair:in}. This is invertible, including
when the symbol on the moving side is zero.
In that case the homogeneous constant of the
opponent is nonzero. All these initials are
read in the fixed graded field of $P_z$. The
multiplications and inverses after removing
the initial have bounded digits. This proves
constancy of the oriented argument and the
assertion on ratios by Lemma~\ref{intp:digits}.
In particular a displacement below the primitive
half works against any fixed higher order, even
when that order is itself below half and the
opponent has degree greater than $r$. The use
of the relative step \eqref{pp:motion} makes
the separation common throughout.

On unramified orbit fields use the norm lift of
the scalar by Corollary~\ref{split:fieldnorm}. The orbit sizes
in the applications are bounded by the ranks,
and the same calculation works over these fields.
Changing scale evaluates the determinant on a
fixed argument. This has bounded ratios by the
center on the assigned entry. On residue lifts
the ratios are one. Reversal follows also from
the functional equation. In all these calculations
the number of grades in each division is bounded
by the precision, pole orders and the fixed grid.
The opposing character is fixed during the
calculation, and the bounds in
Lemma~\ref{intp:digits} are uniform in the
character for bounded conductors. This proves
the uniformity assertion.
\end{proof}

Take now a total tower $L/F$ of cyclic steps of
degree $p$, $[L:F]=e>1$, $r=m/e>1$. Write
$\psi_{L/F}$ for the upper change of numbering
of \eqref{ram:psi}, composed along the tower.
Take $T$ of degree $1<D<m$ at $s$ as in
Lemma~\ref{rk:scalar}, $J=F_T(s)$, with
$mDs$ integral prime to $p$. Suppose the step
breaks are strictly below the corresponding
images of $s$. Then $S=\psi_{L/F}(s)$ is in
the last linear range, and
\begin{equation}\label{pp:den}
     (r_0/p)D\big(pS_0-(p-1)j\big)
          =r_0DS_0-(r_0/p)D(p-1)j
\end{equation}
at a step of break $j$ from rank $r_0$ and
index $S_0$. In particular $rDS$ is an integer
prime to $p$, also if the tower continues to a
line. The same calculation holds on the tame
preparations in integral units.

\begin{lemma}[Restriction to the block]
If $X=\Ind_{L/F}C$ is an attachment at $s$ then
$V=T|_{W_L}$ and $C$ have sole scalar disagreement
at $S$.
Conversely a change preserving the scalar at $S$ and above
induces a pure attachment at $s$.
\end{lemma}
\begin{proof}
We have $G_F^s=G_L^S$ in the chosen
embedding and the scalar actions restrict. The
denominator forces purity of the tensor and of
both factors, on every intermediate field. Conversely
a change of $C$ retaining its scalar at $S$ and
above induces a pure attachment at $s$. On this
group every conjugate has the original scalar,
which is invariant, and the tensor with $T^\vee$
has the full denominator. This argument also applies
with fixed tame twists, or with fixed common
normalizing characters restored before induction.
\end{proof}

Let $X=\Ind_{L/F}C$ and $Y$ be scalar attachments of degree
$m$ at $s$ with $0<S_F(X,Y)-A_X\le mJ$. Put
$X_z=\Ind_{L/F}C_z$ using Lemma~\ref{pp:family}.

\begin{theorem}[Specialization of inducing blocks]\label{pp:special}
Assume \eqref{pp:sep} for each totally wild constituent of
$Y|_{W_L}$ on its actual orbit field. Comparison of $X_z,Y$
for $z\ne0$, including tame twists, over arbitrarily large
unramified extensions of degree prime to $p$ implies
comparison of $X,Y$.

If $Y=\Ind_{L/F}C^*$ and $S_F(X,Y)-A_X<mJ$, comparison for
the simultaneous changes $X_z,Y_z$ likewise suffices. In this
case impose \eqref{pp:sep} on the nonidentity part on both
sides, varying the parameters independently only in that
hypothesis.
\end{theorem}
\begin{proof}
For the simultaneous change of Lemma~\ref{pp:family}, we omit the indicated block on
each side when checking \eqref{pp:sep}, for every value of the
opposite parameter. In either case \eqref{pp:sep} follows if the
opposing restriction is disjoint from the original block on a
group of index $\ge A$ over $L$. For tame tests we start with
each test and return from its preparations of degree prime to $p$.
Disjointness at such a group gives normalized Swan
at least $A>A'$, so implies \eqref{pp:sep}.
Work on the fixed grid of the change over the
indicated unramified tests. We first calculate
the arithmetic factors. For a fixed opponent use
the projection formula and induction from $L$,
decomposing the restriction into totally wild
blocks on their orbit fields. Such a decomposition
is obtained by repeated use of Lemma~\ref{ram:blocks}.
One may carry along any previous unramified orbit
extension when taking the next restriction, since
the next total cyclic field is disjoint from it.
If equivalent summands recur, each occurrence
is counted. Indeed the projection formula is an
identity of actual representations, so the factors
multiply with these multiplicities. For a summand
induced over an unramified orbit,
calculate on that field with the moving entry
restricted there. The induction constants and
their multiplicities are fixed. Lemma~\ref{pp:fixed}
gives constant spectral exponent and tame argument,
and bounded primary ratios, on each of these
comparisons. This conclusion passes to the induction
by \eqref{res:ind}. Changes of trace scale have
the same bounds. For later use the center on
$X_z$ has the corresponding bounds on fixed
arguments, with constant residue character.
Indeed its determinant is the restriction of
$\det C_z$ to the ground multiplicative group
times the fixed permutation determinant to
power $r$.

In the simultaneous case the tensor of the two
inductions is the sum over ordered pairs of
embeddings. Its component from equal embeddings
is the induction of the tensor on $L$ itself.
On the common parameter the central ratio of
this component has bounded digits, with constant
order and tame argument, by Lemma~\ref{pp:family}
and the comparison in degree $r$. For the sum
over different embeddings use independent parameters
$z,t$. Holding $t$ fixed, the projection formula
above calculates this sum by deleting the indicated
block from $Y_t|_{W_L}$. Thus it gives bounded
primary ratios in $z$ and fixed tame and spectral
parts. Holding $z$ fixed gives the same conclusions
in $t$ by reversal. No comparison with the deleted
block at independent parameters is required.
The separate bounds are uniform. In fact the
fields in the two inductions are fixed, all
degrees and orbit sizes are bounded, and the
conductors are bounded by the common scalar
actions above $s$ and their restrictions. The
orders entering \eqref{pp:sep} are on fixed
grids of bounded denominators. These are precisely
the uniformities of Lemma~\ref{pp:fixed}.
Divide the product over different embeddings
by its value at $(0,0)$. For either variable,
changing its normalization by the corresponding
axis ratio adds just a constant to primary
exponents with bounded digit carries. Thus the
ratios are primary and have bounded digits jointly
by Lemma~\ref{intp:digits}(iii). Set $t=z$.
This proves the arithmetic assertions in both
cases, including constancy on the entire parameter
space of the oriented tame argument. The argument
is valid with unramified orbits since we have
used induction of the full summands throughout.

Next recover the actual split presentations at
degree $m$. Test $X_z$ against $T$ and all the
interior degree-$D$ tests of Lemma~\ref{pp:read}
at $g=DJ$, including both opposite variations.
These tests are available by the lower inverse.
In the calibrated frame the interior comparison
with $T$ has normalized Swan strictly below $s$.
This remains so after the variations, since their
orders can be taken strictly below the testing
order $j$ and the opposed calculation retains the
symbol at $j$. Equivalently use
Theorem~\ref{proj:main} for their shift of order
$<B_T/2$ from the original test and the
ultrametric. Thus on the arithmetic side all
these opponents have the scalar of $T$ at $s$
and above. This uses only the full comparison
in degree $D$ and scalarity of $T$ there. Over
$L$ they have sole scalar disagreement with $C$
at $S$. The resulting order
\[
                   r^2S-A_C>r^2A'-A_C=h
\]
is strictly separated. The same holds for $T$
itself. In particular if $y=S$ in
\eqref{pp:units}, the comparison is at the
primitive cut, where \eqref{pair:in} uses the
fixed primitive initial. No lifting of a
coefficient for the restriction of $T$ is
required. The tests on the further grids are
fixed independently of the residue parameter.
All tower steps base change there with their
scaled orders, since their wild inertia quotients
are unchanged.

Consequently the preceding arithmetic argument
gives the hypotheses of Lemma~\ref{pp:read} for
the actual upper comparisons by \eqref{inv:test}.
The upper primitive family itself follows from
the prime-to-$p$ exponent against $T$, as in
\S\ref{ssep:sec}. We obtain calibrated monics
with bounded digits including zero, and the
actual full field characters. Use the same argument
for the second family when it moves. When it is
fixed use its chosen presentation throughout.
In particular these bounds have been obtained
without comparing two moving entries in degree
$m$.

By the assumed comparisons away from zero the
upper split pair has the fixed arithmetic order
and oriented initial there. For order $<mJ$
Lemma~\ref{pp:pair} first gives this order and
initial at zero and then bounded primary ratios
of the central values to zero. At order $mJ$
the two primitive initials are distinct by
\eqref{pair:in}. Each is fixed including at zero,
so the separating order and the oriented initial
persist. In \eqref{pair:central} each evaluation
now has fixed nonzero initial after removal of
its valuation, by the two distinct primitive
relations. Its digits are bounded by polynomial
reduction in the two bases. The rule preceding
Lemma~\ref{pp:read} gives bounded primary ratios
for the two character values. The additive factor
has the same property by the trace in the two
bases, and the homogeneous factor is constant.
By Theorem~\ref{ret:primary}
the discrepancy of the two central values at
zero is primary. The equality of factors away
from zero now gives equality at zero by
Lemma~\ref{intp:digits}(iii), allowing the
constant discrepancy in the identity. Indeed
the ratios have bounded exponents and if the
discrepancy equals one of their quotients at a
nonzero point it has the same bound. The Euler
factors are one by the positive order and
Corollary~\ref{inv:L}, and the spectral exponents
have already been verified. The common determinant
convention gives every change of scale.
Return to the original fields by \eqref{ret:actual}
and Lemma~\ref{inv:return}, or its proof for a
single test. The return uses a degree prime to $p$.
The unramified orbit computations within the proof
have required no such return.
\end{proof}

\subsection{The independent disagreement above the old permutation break}

Take $T$ to be the signed induction from $N$,
with $w,\ell,b$ as in Lemma~\ref{pp:block}.
Suppose $m=p^k>D>1$, $k\ge3$, and let $X,Y$
be scalar primitive attachments at $s$ as in
Theorem~\ref{pp:special}. Write
\[
 \begin{gathered}
 J=F_T(s),\quad d=(m^2s-S_F(X,Y))/m,\quad
  \mu_Q=m(s-v_Q),\quad R_Q=J-\mu_Q,\\
       a=s-d/m,\qquad Z=w+d,\qquad V_0=J-d .
 \end{gathered}
\]
Here $V_0$ denotes a height, independent of the
notation $V$ for a restriction of $T$.

\begin{theorem}[Reduction to lines above the last permutation break]\label{pp:limit}
Suppose
\begin{equation}\label{pp:above}
         b<d<\min(\mu_X,\mu_Y),\qquad
                            s-J/m>\ell .
\end{equation}
For comparison it suffices to treat pairs at the
same $s,d$ induced from lines over total fields $M$
of degree $m$ on whose embeddings $G_F^Z$ acts transitively,
with $\ell_M<a$ and the bound \eqref{pp:last} below. If the
actual first steps are retained, one may use \eqref{pp:keep}
instead.
\end{theorem}
\begin{proof}
We prove the following precise bounds, first with a free choice of steps,
then with the first step prescribed. The first bound is
\begin{equation}\label{pp:last}
 \begin{gathered}
       G_F^Z\ \text{transitive on the embeddings of }M,
                 \qquad \ell_M<a,\\
 \ell_M\le Z+\frac Zm
   \left(\frac{\beta p}{1-p/m}
         +\sum_{i=1}^{k-2}\frac{\beta}{1-1/r_i}
             +\frac1{1-1/p}\right)+\varepsilon,\quad
          r_i=m/p^i,\quad \beta=1-1/p .
 \end{gathered}
\end{equation}
The tolerance $\varepsilon>0$ is arbitrary.
Alternatively retain the actual first step on
each side. For $Q=X,Y$ one can then use
\begin{equation}\label{pp:keep}
  \ell_M\le Z+(\mu_Q-d)+\frac Zm
      \left(\sum_{i=1}^{k-2}\frac{\beta}{1-1/r_i}
                   +\frac1{1-1/p}\right)+\varepsilon
\end{equation}
with the same transitivity and $\ell_M<a$. These
two choices give respectively cases 1 and 3 of
\eqref{tb:step} under the normalization and
hypotheses there.
By scalarity and the strict inequalities the two
entries have sole disagreement at $a$, with
distinct scalars there. Every pure attachment
$Q$ retaining its original scalar at $a$ and
above satisfies
\[
             d<\mu_Q<J,\qquad v_Q>s-J/m>\ell .
\]
Indeed $F_Q(s)=J=\mu_Q+F_Q(v_Q)$ and $v_Q>0$.
Lemma~\ref{dir:dual} gives
$K_Q=w+\mu_Q>Z$ and $w=m(s-J)/(m-1)$.
In particular \eqref{pp:above} persists on
both sides whenever we induce a changed block
retaining the indicated scalar.

Start on either side at a least self twist and
take its cyclic field. Continue by least steps
whenever a further step is taken. Write $L$ for
the current base, $e=[L:F]$, $r=m/e$, $C$ for
the restored inducing block, and
\[
  S=\psi_{L/F}(s),\qquad A=\psi_{L/F}(a)=S-d/r,
                              \qquad V=T|_{W_L}.
\]
Each preceding step has break strictly between
$Z$ and its current image of $a$. We verify
inductively the following assertions. The
restriction $V$ is induced from $LN$ with the
old permutation profile through $\ell$ and the
same different $w$ in $L$-units. It has scalar
primitive disagreement with $C$ at $S$. The block
is scalar at $A$ and above. For $r>1$,
\[
                         Z<K_C\le v_C<A .
\]
The assertions concerning the preceding fields
also hold upon inducing a changed block retaining
this scalar.

Indeed at a step $j>Z>\ell$ the permutation
assertion follows from the intersection argument
in Lemma~\ref{pp:block}. Purity at all ranks
follows from \eqref{pp:den}. Above each step
the group at the indicated level is unchanged
with the new numbering, giving the formula for
$A$ and the scalar assertion. All conjugates
of the new block again have the same invariant
scalar there. Its induction to $F$ therefore
has first mark $>Z$ by the initial argument.
For every preceding step the group at $Z$
maps onto the cyclic quotient and has the same
index $Z$ on intersection with the kernel.
Irreducibility on the entire induction at $Z$
forces irreducibility on its inducing block
at $Z$. In fact a proper invariant space in
the latter would give a proper invariant sum
of its translates in the former. Repeating gives
$K_C\ge Z$. To obtain strict inequality take
a level just greater than $Z$ still strictly
less than the finitely many step breaks and
the first mark of the induction. This gives
the claimed assertions, also after a change.
At the last step to a line there is no further
first mark to check.

On a proper block with $r>1$ and
\[
                         K_C>Z/(1-1/r)
\]
make the change of Lemma~\ref{pp:family}. The
opposite source, held fixed, has disjoint scalar
at $A$ after restriction, since the group at $a$
is contained in every step subgroup. Thus
Theorem~\ref{pp:special} applies. The new first
mark is strictly above $Z$ by the preceding
argument. By Corollary~\ref{pp:bound} and
Proposition~\ref{pp:single} the new block
is already induced by a line with sole permutation
break arbitrarily close to $Z/(1-1/r)$ from
above. This induction is available irrespective
of the ordering of $r$ and $D$.

For \eqref{pp:last} first arrange the bound
\[
                         K_Q\le Z/(1-p/m)+\epsilon_1
\]
with arbitrary $\epsilon_1>0$. If it fails, take
the initial cyclic step at $j=K_Q$. Its block
of degree $m/p$ has first mark at least $j$
by the same irreducibility argument through $j$.
Apply the proper change there. Its new first
mark $i$ is below $j$ and within $\epsilon_1$
of $Z/(1-p/m)$. The induced first mark is at
most $i$. In fact at any $i<x<j$ the group
still surjects onto the cyclic quotient, and
the restriction of the changed block to the
intersection is reducible at index $x$. The
induced action is therefore reducible there.
After this preliminary change start afresh at
the first direction of each resulting entry.
For \eqref{pp:keep} omit the preliminary change.

Having taken this initial step, at each proper
block with $r>1$ either take a least step if
$K_C\le Z/(1-1/r)$, or use the proper change
and finish with its line induction. Thus at most
two successive specializations per side are
needed. Use the two sides in succession, holding
the other fixed. Return first from any later
changes on each generic pair, with all its tests,
then by Theorem~\ref{pp:special} from the earlier
change. The grids used to establish the later
comparisons may depend on the generic pair.
Only the grids for the family and its fixed
tests enter the degree bounds of its own
specialization.

The group at $Z$ is transitive on the final
labels by irreducibility. Every step is below
the transported $a$, including a final single
permutation break, so $\ell_M<a$ by the
subgroup rule in each conjugate. If an extension
of last permutation break $u$ follows a cyclic
step of break $j$, the last break in the original
units is at most
\[
               \max\{j,\ \beta j+u/p\}.
\]
Indeed both the initial labels and the labels
over each one are fixed after this bound, by
\eqref{ram:psi}. For \eqref{pp:last} the successive
upper bounds $Z/(1-p/m)$ and $Z/(1-1/r_i)$
for $1\le i<k$ are nondecreasing before the
arbitrarily small tolerances. If a sole jump
ends the list early, appending the remaining
numerical bounds only increases the result.
Inverting each successive linear piece gives
\eqref{pp:last}. For \eqref{pp:keep} use the same
calculation after the first step and add its
full excess $\mu_Q-d$ over $Z$. This dominates
either alternative in the maximum.

Finally the coefficient of $Z/m$ in
\eqref{pp:last} is at most
$p^2/(p+1)+k-2+1.1<p+k-1$, since $k\ge3$ and
$p\ge11$. For the other choice
$\mu_Q-d=V_0-R_Q$. With $t=1$ and $Z<1$, putting
$q_0=mV_0$ and $T_0=m\min(R_X,R_Y)$ gives
\[
               \ell_M-Z\le(q_0-T_0+k-.85)/m
\]
after shrinking the tolerances. This proves both
claimed bounds in \eqref{tb:step}.
\end{proof}

\begin{corollary}[Bounds for the compositum]\label{pp:composite}
For any field $M$ as in Theorem~\ref{pp:limit}
and any old field $N_*$ of degree $D$ with
$\omega_{N_*}=w$, $\ell_{N_*}<Z$, put $W=MN_*$.
In ground grades one has
\[
 \begin{gathered}
      [W:F]=mD,\qquad W/F\ \text{total},\qquad
      \omega_W=\omega_M+w/m,\qquad
         \omega_{W/M}=w/m,\\
      \ell_{W/M}\le\ell_{N_*}/m,\qquad
               \rho_j^{W/N_*}\ge d/m\quad(j\ne1).
 \end{gathered}
\]
In particular the old probes in the large-drop
cases of \eqref{tb:step} have the required field
bounds by Lemma~\ref{pp:der} and the old contact
bounds there.
\end{corollary}
\begin{proof}
The group at $Z$ fixes the old labels and is
transitive on the labels of $M$. Thus wild
inertia acts transitively on the product.
Through $Z$ the orbits on pairs are the products
of the full set of $M$ labels with the old orbits.
Thereafter the old labels are fixed. Hence
$X_W=X_{N_*}/m$ through $Z$ and $X_W'=X_M'$
afterwards. Since $X_{N_*}(Z)=d$, $X_M(Z)=Z/m$,
the final linear pieces give the stated
differents. Over $M$ intersect with its stabilizer
after $\ell_{N_*}$ and use $X_M(\ell_{N_*})
=\ell_{N_*}/m$. Over $N_*$ the action stays
transitive through the relative level $d$ in
ground grades. Thus the first linear segment
of the relative inverse function has slope $1/m$
through $d$, giving the contact assertion by
\S\ref{ct:sec}.
\end{proof}

\section{Successive restrictions on two inducing summands}
\label{sum:sec}

Continue with the hypotheses of \S\ref{tb:sec}, after
the comparisons obtained by the earlier tests there.
We have two entries of degree $m=p^k>D\ge p$, $k\ge3$,
at $s$. Use $v,\mu_i,R_i,u_0,V$ of \S\ref{mid:firstlast}.
We assume $0<v\le J$. The reference $T$ is the calibrated
induction from $N$, and $N_*$ denotes any of its probes,
including $N$ itself. We use the additional freedom for
the arithmetic calculation in Lemma~\ref{dir:exact}.
Every such replacement agrees at and above $s$.
The symbols $w,b,\ell,\zeta$ are for $N$, with stars
for the other fields. All signs in the following changes
of inducing field are retained. A sign can equivalently
be incorporated in the inducing representation by
restriction. We explain first how to keep the reference
on a sequence of fields on either side.

\subsection{The invariant on a sequence of fields}

\begin{definition}[Quantities on an inducing field]
For a total field $L$ reached in the calculation put
\[
 \begin{aligned}
 e&=[L:F],&r&=m/e,&f_L&=\omega_{L/F},&
                S&=\Psi_{L/F}(s)=e(s-f_L),\\
 W&=T|_{W_L},&
 w_L&=e\,\omega_{LN/L},&
 l_L&=e\,\ell_{LN/L},&
 G_L&=f_L+w_L/e-w .
 \end{aligned}
\]
Here $S,w_L,l_L$ are in $L$ units and the relative
different and break on the right are in ground grades.
We use $l_L$ to distinguish the last permutation break
over $L$ from $\ell_{L/F}$. Write $P$ for the current
block of degree $r$, restoring every common line. The
successive cyclic breaks are below the transported $s$.
\end{definition}

\begin{lemma}[Persistence of the disagreement]
At each step the two blocks have scalar disagreement at
$S$ with $rDS$ integral and prime to $p$ in the original units.
The products with $N$ and the old probes are full and total.
\end{lemma}
\begin{proof}
The block has scalar disagreement $S$ with $W$, with
$rDS$ integral prime to $p$ before numerical scaling.
Indeed restriction to the cyclic field of break $j$
changes $S$ to $pS-(p-1)j$ and $r$ to $r/p$.
The lost term $(r/p)D(p-1)j$ is divisible by $p$.
The group at $S$ fixes the labels of the next step.
The disagreement persists on every summand and also
under the changes below this group. The denominator
forces wild irreducibility of the tensor and hence
of its two factors. In particular $LN$ is full and
total by the decomposition of $W$ on wild inertia.
The same proof works for every $N_*$. Induction back
through these fields also preserves purity. Indeed
all conjugate blocks have the prescribed scalar
relative to $T$ at $s$, since on the original group
it is invariant. The same denominator argument applies
to the sum, also at every intermediate field.
\end{proof}

We claim that the following identities persist, writing
$B_L=J-G_L$ and using the corresponding definitions for
each old probe:
\begin{equation}\label{sum:inv}
 \begin{aligned}
 G_L&=\omega_{LN/N}\ge0,&
 F_P(S)=F_W(S)&=S-w_L+e\zeta=eB_L,&
 A_P&=r^2 S-mB_L .
 \end{aligned}
\end{equation}
The first assertion is transitivity of the different.
The other assertions hold at $F$ by \eqref{rf:prod}
and the scalar endpoint. At $r>1$ put
\begin{equation}\label{sum:data}
  \mu_L=r(S-v_P),\quad
  a_L=\mu_L/m,\quad D_L=G_L+\mu_L/e,\quad
  R_L=J-D_L=J_P(v_P)/m.
\end{equation}
Choose a first direction $\chi$ of break $j$ for $P$
with cyclic field $L'$. We call the step low when
$j\le l_L$, high otherwise.

\begin{lemma}[Change at a cyclic step]\label{sum:step}
For a low step $\mu_L\le l_L-w_L$. For a high step
\begin{equation}\label{sum:high}
            j=K_P=w_L+\mu_L,\qquad w_L=m\zeta .
\end{equation}
In both cases \eqref{sum:inv} holds at $L'$ and
\begin{equation}\label{sum:change}
 \begin{aligned}
  w_{L'}&=p w_L-(p-1)j+(p-1)\mu_L,\\
  G_{L'}&=G_L+\beta\mu_L/e,\qquad
  B_{L'}=R_L+\mu_L/(pe),\qquad \beta=1-1/p .
 \end{aligned}
\end{equation}
On a high step $w_{L'}=w_L$, $l_{L'}=l_L$ in the
respective field units. At a terminal field $A$ of
degree $m$,
\begin{equation}\label{sum:end}
     [AN_*:F]=mD,\qquad \omega_{AN_*}=f_A+\zeta_*,
                         \qquad f_A\ge g .
\end{equation}
\end{lemma}
\begin{proof}
Keep as induction hypothesis that the off-diagonal
summands in $\End W$ have slopes strictly above $l_L$.
This holds initially by Lemma~\ref{dir:exact}. If
$j\le l_L$, twisting by $\chi$ does not change those
Swans. The change in the diagonal summand therefore gives
\[
         D\mu_L=d_W(\chi)=\Sw_{LN}(\chi|_{W_{LN}}).
\]
Since the restricted break in $L$ units is at most
$X_{LN/L}(j)$, division by $D$ gives the low bound.
If $j>l_L$, then $v_P\ge j>l_L$, so
Lemma~\ref{dir:dual} gives $j=K_P=w_L+\mu_L$
and $F_W(S)=v_P-w_L+j/r$. Comparison with
\eqref{sum:inv} gives $w_L=m\zeta$. The diagonal
at $v_P+$ is full by the proof of the lemma, hence
the off-diagonal slopes exceed $j$ also in this
case. The same formula for the twist distance follows.

Use transitivity on $L'N$ and the cyclic different
on the two sides of the square to get the first
formula of \eqref{sum:change}. The cyclic adjoint
calculation gives
\[
 F_{W|_{W_{L'}}}(pS-(p-1)j)
                    =pF_W(S)-(p-1)\mu_L .
\]
Indeed the $p-1$ nontrivial powers have the same
twist distance by the conductor on $LN$. Equivalently
subtract the two adjoints after induction of
endomorphisms. Substitution proves the remaining
identities. The off-diagonal slopes are transported
by the final linear part of the subgroup change.
The last permutation break is at most the image of
$l_L$, so the induction hypothesis persists. For a
high step the group at $j$ fixes the labels and maps
onto the cyclic quotient. Intersecting with the
kernel thus preserves all earlier orbits, whence
$l_{L'}=l_L$.

These assertions apply separately to an old probe.
Indeed the choice of direction is made on $P$,
and its twist distance against the restricted probe
is again $D\mu_L$, even if the classification of the
step changes. The formula for $F_P(S)$ is common.
At a terminal line $F_P(S)=S$, hence $w_A=m\zeta$
and likewise for every probe. Transitivity now gives
\eqref{sum:end}, the inequality following from
$f_A+\zeta_*\ge w_*=g+\zeta_*$.
\end{proof}

\subsection{Matching at a cyclic step}

Start with the given pair. As long as we retain a
distinguished pair of summands over the same $L$,
denote them by $P,Q$ and require
\begin{equation}\label{sum:pair}
                  S_L(P,Q)-A_P=mv .
\end{equation}

\begin{lemma}[Separation at a cyclic step]
For $v$ greater than both $R_L$ the pair separates at
\eqref{sum:separate}. Otherwise the blocks have a common
first direction. With $j<v_P$, a distinguished pair persists
for $v<R_L$, and at equality the paths separate at the
threshold \eqref{sum:incoming}.
\end{lemma}
\begin{proof}
Their adjoints coincide. At a vertex with $r>1$
test $v$ against the two $R_L$ of \eqref{sum:data}.
If $v$ exceeds both, the disagreement is the sole
scalar disagreement at
\begin{equation}\label{sum:separate}
              A_*=S-e(B_L-v)/r .
\end{equation}
It is strictly above both projective breaks. Indeed
the deficit against $W$ in the direction calculation
is $De(B_L-v)$. By Lemma~\ref{hp:first} the only
other case is $v\le R_L$ with a common $R_L$ and
the same group of first directions.

In this latter case choose a common nonzero wild
direction fixed on a preparation. Take the actual
cyclic characters given by the two implementing
operators. They agree for $v<R_L$ and differ at most
by an unramified character of order $p$ for $v=R_L$.
First suppose that the fields agree. Write $P',Q'$
for inducing summands on $L'$ and $\sigma$ for a
generator of the cyclic group. For all $i$ prime
to $p$,
\begin{equation}\label{sum:diagonal}
                  S_{L'}(P',P'^{\sigma^i})-A_{P'}=mR_L .
\end{equation}
Indeed the nonidentity orders are equal by conjugation
and the ultrametric, since each nonzero exponent
generates the cyclic group. For their common value
$c$ induction gives
\[
       A_P=p A_{P'}+p(r/p)^2(p-1)j+(p-1)c .
\]
Now use \eqref{sum:inv} and \eqref{sum:change}.
The calculation for $Q'$ is identical. The cross
orders have sum $mv+(p-1)mR_L$ by the same induction.
An order above $mR_L$ would occur at every conjugate
by \eqref{sum:diagonal}, contradicting the sum.
At most one is strictly below $mR_L$, again by
\eqref{sum:diagonal}. Thus for $v<R_L$ there is a
unique choice of $Q'$ for a given $P'$ for which
\eqref{sum:pair} continues. At equality all $p$
orders are $mR_L$. If the cyclic characters differ
by a nontrivial unramified character, perform just
this calculation after unramified extension of degree
$p$. It describes all pairs of embedding labels.
The separate inductions in this last case are kept
over their actual fields.

For the step under consideration we will have
$j<v_P$, by the bounds below. Put
\begin{equation}\label{sum:incoming}
 A=pv_P-(p-1)j,\qquad S'=pS-(p-1)j .
\end{equation}
The conjugate blocks have the same scalar strictly
above $A$, since the original entries agree strictly
above $v_P$ by \eqref{sum:pair} and $v\le R_L$.
For each of the comparisons of order $mR_L$ they
are disjoint on the group at $A$. Indeed
\[
                       (r/p)^2A-A_{P'}=mR_L
\]
by \eqref{sum:change}. A nonzero intertwiner there
would lower the Swan conductor. This includes the
nonidentity self comparisons. For $v<R_L$ retain
the distinguished pair with incoming threshold $A$.
At equality take separate paths from that threshold.
At \eqref{sum:separate} separate without making a
common step. Every subsequent change must preserve
the actions at and above the indicated separation.
The group there remains in the kernel of each
subsequent permutation action, by the strict tests
below. Therefore disjointness persists on all the
resulting summands.
\end{proof}

\subsection{Order of the changes}

At a proper field $L$ of remaining degree $r>1$
write $A$ for the incoming threshold in $L$ units
and $d_{\rm in}=r(S-A)$. For \eqref{sum:incoming}
the values on arrival are
\begin{equation}\label{sum:parent}
    d_{\rm in}=\mu_{\rm par},\qquad
                 G_L+d_{\rm in}/e=D_{\rm par},
\end{equation}
where a subscript $\mathrm{par}$ refers to the
immediately preceding step. At this vertex impose
\begin{equation}\label{sum:bound}
        j\le\max\{l_L,(w_L+d_{\rm in})/(1-1/r)+\epsilon\}
\end{equation}
before charging the step to the permutation bound,
with any sufficiently small $\epsilon>0$.

\begin{lemma}[Imposing the bound before a step]
One may impose \eqref{sum:bound} before testing whether
the new pair is matched. The changes preserve the required
actions at and above the incoming threshold.
\end{lemma}
\begin{proof}
The tolerance is on the second term only. Indeed
if a first direction violates this bound, it has
break above $l_L$ and hence equal to the first
mark, strictly greater than the maximum without
the tolerance. Corollary~\ref{pp:bound} then
gives precisely \eqref{sum:bound}, also on a
simultaneously changed mate, once its hypotheses
are checked. For a pair reached by a strict matching impose this
condition before testing whether the pair is still
matched. At that vertex $v<R_{\rm par}$ and both
last projective breaks are at most $A$. If one
direction violates \eqref{sum:bound}, it is high and
its projective break is strictly below $A$ by
\eqref{sum:high}. The other break is also strictly
below $A$. Indeed if either $R_L$ is at least $v$
then both are equal. Otherwise
$R_L<v<R_{\rm par}$ for both entries, and use
\eqref{sum:parent}.

In the latter changes choose $A'$ arbitrarily close
to $A$ from below with
\[
 \max(v_P,v_Q,S-e(B_L-v)/r)<A'<A,\qquad
                    p\nmid r^2 A'
\]
and $r^2A'$ integral after refining the tame grid.
The third lower bound is strict at $A$ by
\eqref{sum:parent}. For any violating $j$ retain
$j>(w_L+r(S-A'))/(1-1/r)$, with room within the
chosen error. Then
\[
          mv<r^2 A'-A_P<r^2 S-A_P .
\]
The two blocks agree at and above $A$, by scalarity
there and \eqref{sum:pair}, since their mean is
strictly less than $A$. Use Lemma~\ref{pp:family}
and Corollary~\ref{pp:bound} on both, preserving
\eqref{sum:pair}, its initial and the actions at $A$.
Here the individual primitive cut is at least
$r^2S-A_P$ in the situation of the change, as
verified in the construction of that family.
The conclusion includes a block which originally
satisfied \eqref{sum:bound}. After this change test
for separation. In the event of strict separation
\eqref{sum:separate} gives $A_*<A$, and the bound
already imposed suffices for both steps.

On a separate path keep the action at the separation
and above. On arrival after each subsequent step use
as threshold the smaller of its transported separation
and the transported last projective break of the
immediate parent. The latter is at most the former,
since that parent was scalar strictly above its
separation. Thus \eqref{sum:parent} applies here too.
If $v_P=A$ there is no violation by \eqref{sum:high}.
If $v_P<A$ and \eqref{sum:bound} fails, use the
single change at an $A'$ strictly between these
values and sufficiently near $A$. This preserves
the required action.
\end{proof}

\begin{lemma}[The initial step]
A matched start retains its first cyclic step. On the preceding
disk one can impose \eqref{sum:first} at an independent start
while retaining the actions at and above $s-u_0/m$.
\end{lemma}
\begin{proof}
For a matched start the first cyclic step is
unchanged. For an independent start put
$a=s-u_0/m$ and first impose, in the comparisons
on the preceding disk,
\begin{equation}\label{sum:first}
              j\le\max\{\ell,(w+u_0)/(1-p/m)\}+\epsilon .
\end{equation}
If this fails, start with the offending high step.
Here
$j\le v_X<a$. Its block has first mark at least
$j$ by restriction of the irreducible action through
$j$ to the stabilizer of one summand. By
Lemma~\ref{sum:step} the two field invariants remain
$w,\ell$ in the new units. With threshold the image
of $a$ the incoming value is $u_0$. When $v=J$,
one has $a=s$, $u_0=0$. In that case first lower
the transported threshold by an arbitrarily small
positive amount. It still exceeds the block's last
projective break and the change retains the
action at the transported $s$. The increase of the
incoming value can be made smaller than any assigned
tolerance in \eqref{sum:first}. The change now
satisfies the strict upper bound on $A$ in
Lemma~\ref{pp:family}. Use the single
change just described at rank $m/p$ with tolerance
chosen to give a new first mark strictly below $j$
and within \eqref{sum:first}. Indeed the old
projective break is strictly below the threshold.
The induction has first mark at most this new one.
Otherwise at levels just above the new mark and
below $j$ the irreducible action on the induction
would give irreducible action of its intersection
with the cyclic kernel on the block. The subgroup
index there is unchanged, giving a contradiction.
At the ground field, if the new least mark is at
most $\ell$, \eqref{dir:index} bounds every first
direction by $\ell$. If greater, every first
direction has that mark. Restart on this entry
after the one change. Its action at and above $a$
has been preserved. Apply the argument to each side
successively. For the new disk with independent
start use Theorem~\ref{pp:limit} with the choices
specified in \eqref{tb:step}.
\end{proof}

\subsection{Return from each change}

\begin{lemma}[Return from a change of block]
The separation hypotheses of Theorem~\ref{pp:special}
hold at every change. One can therefore specialize back
after the later comparisons have been made.
\end{lemma}
\begin{proof}
Theorem~\ref{pp:special} applies to the inductions
over $F$ at each change. We check the separation
hypothesis in detail. The comparison with the old
reference at $s$ is unchanged. In the case of a
single change, restrict the fixed opponent to the
field of the change, and take any constituent $U$
on a wild preparation. The actions of $P,U$ are
disjoint at the transported separation, a level
$A_1\ge A$. This follows at the initial independent
step from distinct scalars. At any subsequent step
the first divergent summands are disjoint at the
level of \eqref{sum:diagonal} or of
\eqref{sum:separate}. Its group is contained in the
subgroups defining the continuations. The actions
on this group are still disjoint, including if two
successive levels coincide. Hence
\[
     \frac{r}{\dim U}S_L(P,U)-A_P
          \ \ge\ r^2 A_1-A_P\ >\ r^2 A'-A_P .
\]
No condition on the multiplicity of $U$ is needed.

For the simultaneous change exclude the identity
double coset in the two inductions from $L$. On
each other double coset the paths first differ at
one of the preceding cyclic steps. Thus the same
inequality holds, for either moving entry against
any fixed specialization of the other. The
identity coset has fixed order $mv$ and oriented
initial by construction and is a comparison in a
strictly smaller degree on $L$. These are the
simultaneous hypotheses of Theorem~\ref{pp:special}.
This procedure also shows why an unramified discrepancy
at equality creates no special choice of a root of
a local constant. The calculation of disjointness
on the unramified extension is a calculation on wild
groups. Specialization uses the actual fields, one
at a time after separation.

There are at most two initial changes and then at
most one change per proper rank on each path.
For each nonzero specialization first complete all
later comparisons and return from any refinements
used there. The bounded degree assertions for the
present return use only its own grid and its own
order gaps. No uniform choice of all subsequent
refinements is necessary.
\end{proof}

\subsection{The bounds on a partial sequence}

\begin{lemma}[Bounds on a partial sequence]
The step bounds hold at each vertex of a partial sequence.
High steps remain high and their costs satisfy \eqref{sum:cost}.
The separation actions persist under every subsequent change,
and for a terminal field $A_1$ with last parent $L$ on a
matched path we have $f_{A_1}-g=D_L-a_L$ and
$a-f_{A_1}\ge J-D_L$ at each relevant separation $a$.
\end{lemma}
\begin{proof}
We justify the strict inequalities used in these
reductions. At a low step write $t_L=f_L+l_L/e$.
Since $l_{L'}\le p l_L-(p-1)j$,
\[
 t_{L'}\le t_L,\qquad
       D_L\le t_L-w,\qquad f_L+j/e\le t_L .
\]
Thus up to and including the last consecutive low
step, $D_L\le b$, $a_L\le b/r$, $f_L+j/e\le\ell$.
At a high step $f_L+j/e=w+D_L$. There is no return
to low steps. Indeed $w_{L'},l_{L'}$ remain $w_L,l_L$,
and the projective break of the next block is at
most the transported $v_P$. Hence
$\mu_{L'}\ge\mu_L>l_{L'}-w_{L'}$. Our smaller
incoming threshold preserves this inequality.

For any high proper step $j>l_L$. Thus
\eqref{sum:parent}, \eqref{sum:bound} and
\eqref{sum:high} give
\[
 (1-1/r)(w_L+\mu_L)\le w_L+\mu_{\rm par}+\epsilon .
\]
Using $er=m$ and \eqref{sum:change} we obtain
\begin{equation}\label{sum:cost}
 \begin{aligned}
   0\le D_L-D_{\rm par}
       &=(\mu_L-\mu_{\rm par})/e
                          \le a_L+\zeta+o(1),\\
     a_L+\zeta&\le
              (a_{\rm par}+\zeta)/(1-1/r)+o(1).
 \end{aligned}
\end{equation}
Here $o(1)$ is as small as desired on the finite
sequence. The lower bound uses $v_P\le A$ and the
upper uses $j=w_L+\mu_L$, $w_L=m\zeta$.
If this is the first high step, with $r=p^n$,
then $a_{\rm par}\le b/p^{n+1}$ and
\[
             p^n\zeta=w+G_L-f_L<S/e\le1 .
\]
Thus \eqref{mid:prod} follows. In a high initial
direction $a_F+\zeta=j/m<1/m$. In the independent
case \eqref{sum:first} gives
$D_F\le\max(b,u_0)+p/m+o(1)$, since $j<1$.
In the matched case $D_F=u_0$. This proves the
initial bounds and the product estimates used in
\S\ref{tb:old}. In the large-degree bound at
\eqref{mid:many}, on an initially high independent
path with $u_0\le b$ use explicitly
\[
    a_L/C\le (1.112-w)/(mC)
         \le(1.112-Z+C)/(pZ)<.023,
\]
since $w\ge g\ge Z-C$ and $Z>.89$ there.
When the first step is high we choose the earlier
probe fields with the unchanged different by
Lemma~\ref{pp:der}. In doing this take the last
minimizing tolerance before testing the first
direction, smaller than the distance from the least
proper derivative gain to $J+m(s-J)/(m-1)$.
The latter numbers differ by the denominator
calculation of that lemma, regardless of the first
direction.

The permutation break after a step is at most
$\max(\ell_{L/F},f_L+j/e)$. Indeed after the
first break in this maximum the group fixes the
labels of $L$, and the index change is linear.
For the current projective break we have
$f_L+v_P/e=s-a_L$. At a strict separation the
corresponding absolute level is larger than this
for both paths. At an equality or off the distinguished
pair use exactly $s-a_L$. The losses $a_L$ do not
decrease since $\mu_L\ge\mu_{\rm par}$, also when
the step is low. For a terminal field $A_1$ with
last parent $L$ we have
\[
       f_{A_1}-g=G_{A_1}=D_L-a_L,\qquad
                a-f_{A_1}\ge J-D_L
\]
at each relevant separation $a$ on a matched path.
Use \eqref{sum:end}, \eqref{sum:change} and $e=m/p$.
Further, on separation $v\ge J-\max D_L$ for a
previously matched pair. For the initially independent
pair $v=V$ throughout and $s-a=u_0/m$.

Consequently the estimates at \eqref{mid:stationary},
\eqref{mid:two}, \eqref{mid:many} and in
\S\S\ref{tb:old}--\ref{tb:second} apply already on
a partial sequence in their respective ranges.
For the bounds involving the last parent only the
last step is needed. For a current step the bound
on the permutation level plus the loss to the
projective break is strictly below $s$, by the
positive lower bounds on $U$ or their individual
versions there. In particular $j<v_P$. The order
of the calculation matters. To apply the change
before \eqref{sum:bound} one uses $j>l_L$ and
$j\le v_P$ for the offending direction, and the
strict inequality $v_P<A$ already proved from
the violation. No new step is charged until
\eqref{sum:bound} holds. At the initial independent
change the original direction satisfies $j<a$ in
the notation of \eqref{sum:first}, which suffices.
This proves inductively both the validity of the
numbering and the preservation of the disjoint
actions in the preceding subsections.
\end{proof}

\subsection{The terminal actions}

\begin{proposition}[Reduction to inducing lines]\label{sum:terminal}
In the comparisons on the preceding disk and in
the cases of \eqref{tb:cases} it suffices to compare
two actual signed inductions of lines on total
fields of degree $m$. The two fields have the full
products \eqref{sum:end}, the orbit bounds
\eqref{dir:orbit} and the permutation bounds used in
the respective estimates. The inducing lines separate at
$a_{ij}$ above both permutation breaks on every component,
except possibly the identity component of a common field
$A$. In that case their quotient there has Swan conductor
$mv$ in $A$ units, and separation holds also on every
nonidentity component of either self comparison.

In \eqref{tb:cases} both actions are transitive through $Z'$
and the contacts with every old probe satisfy \eqref{sum:contact} below.
\end{proposition}
\begin{proof}
The precise bounds on a terminal field $A$ and an old probe
$N_*$ in \eqref{tb:cases}, in ground grades, are
\begin{equation}\label{sum:contact}
       \ell_{AN_*/A}\le\ell_{N_*}/m<c,\qquad
                    \min\rho^{AN_*/N_*}\ge\delta/m
\end{equation}
with the notation of \eqref{tb:change}.
The calculation for the preceding disk follows by
continuing the restrictions to rank one. On every
pair of labels except the final matched embedding,
use the first step where they diverge. Their actions
are disjoint at that group and agree above it,
as proved using \eqref{sum:diagonal}. For the one
remaining embedding use \eqref{sum:pair} for lines.
The action of a group strictly beyond a permutation
break on lines of a fixed embedding is the restriction
of the inducing character there, so the assertions
also hold on every field of a pair of embeddings.
All the earlier scalar agreements are retained.
Thus Proposition~\ref{dir:field} applies.

For \eqref{tb:cases} the independent cases use
Theorem~\ref{pp:limit}. All levels on those products
are $a=s-\delta/m$. In case 2 use the matched
procedure just proved. The first step is high,
$j=Z'$, $a_F+\zeta=c$. At each remaining degree
$p^i$ the increase in $D_L$ is at most
\[
                     c\prod_{h=i}^{k-1}(1-p^{-h})^{-1}+o(1)
\]
by \eqref{sum:cost}. The sum of excesses of these
products over one is less than $.123$ as calculated
in \S\ref{tb:old}. This gives $\Delta$ in row 2
of \eqref{tb:step}, $a_L\le1.112c-\zeta$ and
$v\ge V-\Delta$ on separation. At each stage
the gap to the current projective level is at least
$V-(k+.236)c>U$, by \eqref{tb:jump}. This proves
the required strict step tests as before. Every
disagreement level on a separated or nonidentity
component is at most $a$ since the first actions
strictly above $a$ were retained.

In case 2 all successive cyclic steps have break
at least $Z'$ in their own integral numbering.
Indeed $w_L=w$, $\mu_L\ge\mu_F$ throughout. Hence
the group at $Z'$ is transitive on the terminal
labels, by induction on the steps. It surjects
onto the first cyclic quotient and its intersection
with that kernel has index $Z'$ in upper numbering
over the next field. The same argument continues
until rank one. For every old probe $\ell_{N_*}<Z'$
and $w_*=w$ by \eqref{tb:contact} and the other
bounds of \S\ref{tb:new}. Thus at $Z'$ this group
fixes the old labels and is transitive on the other
labels. Below $Z'$ the orbits on pairs are products
of the orbits on the old labels with the full set
of new ones. Above $Z'$ only the new orbits enter.
Consequently
\[
 X_{AN_*}(x)=X_{N_*}(x)/m\quad(x\le Z'),\qquad
 X_{AN_*}'(x)=X_A'(x)\quad(x>Z')
\]
off the jumps. At $Z'$ the first value is
$\delta/m$, whereas $X_A(Z')=c$. This gives
\eqref{sum:end} in the independent cases as well.
Relative transitivity through $X_{N_*}(Z')=\delta$
and triviality past $X_A(\ell_{N_*})=\ell_{N_*}/m$
give \eqref{sum:contact}. Finally return the changes
in the order already specified.
\end{proof}

\section{The coefficient of a terminal inducing line}
\label{fc:sec}

We verify the character calculation for the inducing
fields in \S\ref{tb:sec}. We assume the field and
permutation bounds there, including those on the
components, and use the centers and probes of
\S\S\ref{cal:sec}--\ref{opp:sec}, with the modifications
in \S\ref{mid:initial}. The terminal fields need no upper
bound by a minimizing different.

\begin{definition}[Terminal fields and probes]
Use ground grades $\nu$, scaled to $t=1$ in the
estimates. Use the convention of \S\ref{cal:sec} on
tame grids. Write $A$ for a terminal field of degree
$m=p^k$, $f=\omega_A$, and $\eta$ for its line.
Write $N=F[\gamma]$, $Q=\min_F\gamma$ and $\lambda$
for the last center of degree $D$ and its line. Use
a star for an interior probe, including this center.
We have
\begin{equation}\label{fc:fields}
 \begin{gathered}
 g=s-J,\qquad \omega_{N_*}=w_*=g+\zeta_*,
 \qquad W_*=AN_*,\quad [W_*:F]=mD,\\
 \Omega_*=\omega_{W_*}=f+\zeta_*,\qquad
     l_*=s-\Omega_*,\qquad f\ge g .
 \end{gathered}
\end{equation}
The product is total and $mDs$ in the original units
is prime to $p$. Subscripts by an overfield on characters
will mean norm pullback. We suppress the tame permutation
characters of \S\ref{opp:sec} on positive grades, retaining
the full given lines including at a prime. Write
$\psi_B=\psi_F\circ\Tr_{B/F}$ for any field $B$ in use.
\end{definition}

The literal character with coefficient $\alpha$ on $B$
means the formula
\[
      \Psi_B(\alpha,1+Y)=\psi_B(\alpha\mathcal L(Y))
\]
of \eqref{dc:literal} on a specified unit subgroup.
An order of a line in this section is its Swan conductor
in ground grades.

\begin{lemma}[Orders on the components]
The quotient $\eta_{W_*}/(\lambda_*)_{W_*}$ has order $l_*$
on $W_*$ and $a_{ij}-\Omega_{ij}$ on each separated or
nonidentity component of a terminal product.
\end{lemma}
\begin{proof}
On $W_*$ the two permutation actions have stopped before $s$ and their tensor has scalar
disagreement there, so the last linear segment of
the subgroup rule gives this order on each pair
of labels. The same observation on two terminal
fields gives order $a_{ij}-\Omega_{ij}$ on a
separated or nonidentity component of level $a_{ij}$
and different $\Omega_{ij}$. The single aligned
component on a common field uses the actual order
$v$ of the quotient.
\end{proof}

\begin{lemma}[Extension of constants]
Each component of a terminal product has ramification
index a power of $p$. In applying \eqref{dc:norm} on such
a component one may first extend the residue field and
then use the norm on a total extension.
\end{lemma}
\begin{proof}
We record the field convention for the power formulas
on these products. The terminal towers consist of
cyclic steps of degree $p$, also in the two alternatives
of Theorem~\ref{pp:limit}. Their normal closures have
$p$-power degree. Indeed above the normal closure of a
prefix it suffices to compose the conjugate cyclic
extensions. Thus each component $B$ of a terminal
product has ramification index a power of $p$. In
applying \eqref{dc:norm} with an embedding $A\to B$
one can first take the maximal unramified subextension
of $B/A$. On this step the original series are used
over the larger constant field and the residue is
traced back, by \S\ref{cal:sec}. Then use the formula
on the total step. In particular even when the residue
degree is divisible by $p$, the trace pairing on
residues is perfect. To test the last grade one varies
the increment over the whole residue field of $B$.
There is no descent of a character identity by raising
to the residue degree.
\end{proof}

Here and below we take the hypotheses on these
levels from the reductions on the inducing spaces.
All arguments apply to replacement lines on an
unchanged inducing field when they retain those
scalar and component conditions. In particular
one may make the two adjustments for a single
line using its own conjugates.

\subsection{Two adjustments on the same field}

Here is a common argument for recovering the coefficient.

\begin{definition}[The first character]
Omit the star for the center. We shall use two grades
$B_1>I>0$, with $B_1<l$. A first character
$\lambda^0_\alpha$ on $A$ is required from $B_1$ for
all $\alpha\in A$ satisfying
\begin{equation}\label{fc:rough}
                     \nu(\alpha-\gamma)\ge-s-\zeta .
\end{equation}
Suppose on this range its quotient for a change of
coefficient on $A$ is literal with the difference
coefficient, and
\begin{equation}\label{fc:first}
       (\lambda^0_\alpha)_W/\lambda_W
                     =\Psi_W(\alpha-\gamma,\,\cdot\,).
\end{equation}
\end{definition}

We will check
\begin{equation}\label{fc:requirements}
 \begin{gathered}
   X_A(\ell_N)< B_1+\zeta,\qquad
             pB_1>l+2\zeta,\qquad pI>B_1+\zeta .
 \end{gathered}
\end{equation}
For the second character $\lambda^1_\alpha$ from $I$
we require \eqref{fc:first} on the original subgroup
from $B_1$ for the corrected $\alpha=\alpha_1$ and the
literal quotient on $A$ from $I$ under changes of grade
$\ge-s+l-B_1$. It is enough to have this character
only after locating a common disk for the $\alpha_1$.

\begin{lemma}[Two adjustments on a fixed field]\label{fc:adjust}
Under the first character hypotheses there is
$\alpha_1\in A$ with
\[
 \nu(\alpha_1-\gamma)=-s,\quad
     \nu(Q(\alpha_1))=-Ds,\quad F[\alpha_1]=A,
           \quad \eta=\lambda^0_{\alpha_1}
                       \quad\text{from }B_1 .
\]
With the second character hypotheses there is
$\alpha\in A$ with $\nu(\alpha-\alpha_1)\ge-s+l-B_1$
and $\eta=\lambda^1_\alpha$ from $I$. The three field
assertions persist for $\alpha$.
\end{lemma}
\begin{proof}
The trace ideal gives $z\in W$ with
$\Tr_{W/A}z=1$ and $\nu(z)\ge-\zeta$.
Then $\alpha_0=\Tr_{W/A}(z\gamma)$ satisfies
\eqref{fc:rough}, by the internal contacts of $N$.
Extend $\lambda^0_{\alpha_0}$ arbitrarily off the
given units. By \eqref{fc:first} its quotient from
$\eta$ pulls back to order $\le l+\zeta$. The last
permutation break of $W/A$ is $\le X_A(\ell_N)$.
The order of the quotient on $A$ is at most $l+2\zeta$,
since any larger order would on restriction lose
exactly $\zeta$ by the last linear segment.
On the units from $B_1$ the truncated logarithm
identifies the quotient modulo grades $>l+2\zeta$
with the corresponding additive quotient. Indeed
the formal logarithm and inverse through degree
$p-1$ use unit denominators and the remaining terms
cost $pB_1>l+2\zeta$. Trace duality now represents
$\eta/\lambda^0_{\alpha_0}$ by a coefficient of grade
at least $-f-l-2\zeta=-s-\zeta$. Add this coefficient
to $\alpha_0$. The literal quotient on $A$ gives
$\eta=\lambda^0_{\alpha_1}$ on the stated subgroup.
By \eqref{fc:first} the exact order $l>B_1$ forces
$\nu(\alpha_1-\gamma)=-s$ by the same duality.
Full product degree gives equality on every pair
of roots. Taking the product gives the valuation
at $Q$, whose denominator forces generation.
The previous slots retain their weights by the
strictly earlier separations, and the internal
differences on $A$ have grade $\ge-s$.

The quotient $\eta/\lambda^1_{\alpha_1}$ pulls
back to order $\le B_1$. Hence its order on $A$
is $\le B_1+\zeta$ by \eqref{fc:requirements}
and the same last segment. This time the coefficient
from grade $I$ has grade at least
$-f-B_1-\zeta=-s+l-B_1$. Add it and use the second
quotient assertion. As $l>B_1$, the leading
difference from $\gamma$ persists.
\end{proof}

One consequence used at the old probes is
\begin{equation}\label{fc:der}
                       f\ge w_*-o(1) .
\end{equation}
Indeed in the reduced basis of $\alpha_1$ the
logarithmic derivative gains of the earlier
generators have minimum $c^{\rm der}$ as in
\eqref{cal:der}. The new generator $Q$ has
logarithmic derivative gain $w+J$, since its
weight is $-Ds$. Differentiating the full monic
relation, including the top power, gives
$f+J\ge\min(c^{\rm der},w+J)$ by the last
coefficient functional, as in \eqref{ct:sum}.
Use \eqref{cal:probes}, with tolerance as small
as required. This argument uses only the valuation
basis, before making any comparison with the
upper split entry.

\subsection{Using the preceding disk}

Keep $d=p^r,H,Z,C,u,s_o,J,g$ of \eqref{tb:data},
and put $u_o=1-s_o$. The preceding disk refers
to this last equality of degree $d$. Use the
old-field estimates of \S\S\ref{tb:old}--\ref{tb:second}
and \S\ref{mid:initial}, including the case of
\eqref{mid:many}. In particular in that case the
use of this disk can extend past $u_0=J/2$.
For the calculation with successive powers we use
$X_A(Z)\le C$ before a choice of coefficient,
by Proposition~\ref{dir:field}.

\begin{proposition}[Recovery on the preceding disk]\label{fc:old}
There is an $\alpha\in A$ with $F[\alpha]=A$,
$\nu(\alpha-\gamma)=-s$ and $\nu(Q(\alpha))=-Ds$
such that $\eta$ has the prescribed character at $\alpha$
from the grade $I$ specified below. The point lies on the
preceding disk. In the cases using successive powers the
prescription uses the fixed prime monomial of that disk.
\end{proposition}
\begin{proof}
We specify the three calculations and their grade $I$.
\begin{enumerate}
\item For $r=1$ use the ordinary character. In
\eqref{mid:range} take $I$ of \eqref{mid:stationary}.
For $x>4.4$ one has $H=x/p>3/p$ and we take
$I$ of Lemma~\ref{tb:low}. This includes $d=D=p$.
For $r\ge2$ and $H>3/p$ use the same ordinary
calculation, since then $x>3p^{r-1}>A_r$.
\item For $r\ge2$ with $H\le3/p$ and $x>A_r$
use $I$ of Lemma~\ref{tb:low}. Include also
$r\ge3$, $T_r<x\le A_r$ in the range of
\eqref{mid:many}, with $dI$ just above $1+x/p$.
Use the fixed prescription of \eqref{dc:fixed}
with last power $d/p$.
\item For $r=2$, $4.45<x\le22.2$ use a single
power in that prescription. Use $I$ given by
\eqref{mid:table1}--\eqref{mid:table6} and
Lemma~\ref{tb:secondlow} for $u_0\le b$.
In particular take $i=dI\ge .031$ when $D>d$,
also without the differential. This is automatic
in \eqref{mid:range} by $i\ge T$ there.
Include \eqref{corr:def} when $D=d$ and
$x\le5.8$, or $D>d$ and $x\le6.25$.
For $b<u_0\le J/2$ in the remaining range of
\eqref{mid:fixed} or Lemma~\ref{tb:secondhigh}
take their $I$ without the differential.
\end{enumerate}
Here the ranges are after removing those already
compared by the earlier directions. As in \S\ref{in:sec}
use on the old probes the correction when $r=2$
and $dH\le6.25$. In case (iii)
call a terminal calculation using the differential corrected,
and put $\rho=(1-Z)/p$ as in \eqref{mid:eq2}.

In the notation of Lemma~\ref{fc:adjust} take
$B_1=l-\tau$, with $\tau>0$ sufficiently small,
except that we take $\tau=.06/d$ on the corrected
part and in \eqref{mid:table4} on the low branch.
When $D>d$ this fixed displacement satisfies
$d\tau=.06<.062\le 2dI$. For $D=d$ in the corrected
case use $dI=.135x$ instead.
The old bounds give
\[
   l>2I,\quad B_1>I,\quad \tau<2I,\qquad
    pI>J+\zeta,\qquad J-\zeta-\tau>J/2 .
\]
For (i) use \eqref{mid:first} or Lemma~\ref{tb:low}
and its proof. For (ii) use \eqref{tb:list},
\eqref{tb:powers} or \eqref{mid:many} with
$dI>1+x/p$. For (iii) these are \eqref{tb:rough}
and the tests following \eqref{mid:table6} for
the low branch, and the uncorrected tests just
specified for the other branch.
The stronger bound $B_1>2I$ holds on the part
where the preliminary character needs the two
power tests below, taking $\tau$ sufficiently small.
Since
\[
    X_A(\ell_N)\le\max(\ell_N,\ell_A)-f
                           <l+\zeta-2I
\]
by the permutation bounds at $s$, and $l+\zeta\le J$,
we have \eqref{fc:requirements}. On a unit increment
of grade $z$ on $W_*$ the norm to $N_*$ has increment
of grade at least
\begin{equation}\label{fc:norm}
             \min(pz,z+\Omega_*-w_*) .
\end{equation}
Indeed in positive degrees below $p$ use Newton's
identities and the trace ideal on power sums.
In particular from $B_1$ on $W$ the norm reaches
$\min(pB_1,J-\zeta-\tau)>J/2$ and we can use the
given field character of the center.

By the linear generator in \eqref{cal:der} we have
$\zeta\le u+\xi$ with arbitrarily small tolerance
$\xi>0$. Thus for \eqref{fc:rough} one can use pole
bound $1+\xi$. When this is necessary take
$t=1+\xi$ in the digit estimates and use
$1+\xi-s-\zeta\ge0$ in the coefficient gains.
All strict bounds allow that change, suppressed
in writing the inequalities.
In (i) use $\Psi_A$ on both occasions, since
$pI>1-g$. Indeed the multiplicativity errors and
the norm logarithm errors have grade $\ge pI$,
so disappear by the trace ideal since $f,w\ge g$.
Here the norm logarithm comparison means that
the error is taken on the field of the coefficient
before tracing to $F$. The actual formula on $N$
is available on the indicated norms. This proves
\eqref{fc:first} and both change rules.

For (iii) first use the literal character from
$B_1$. We have
\[
       p B_1>1-g,\qquad pJ/2>1-g,\qquad
          \min(pB_1,J-\zeta-\tau)>\rho+C
\]
where the last condition is needed only if the
old line uses the differential. These follow from
\eqref{tb:rough} and the same estimates with
\eqref{mid:eq2}, or the estimates after
\eqref{mid:fixed} and Lemma~\ref{tb:secondhigh}.
The additional factor in \eqref{corr:def} is
invisible on the norm since its multiplier has
grade $\ge-\rho-C$. The one-power formula on $N$
is literal there. In fact truncate the logarithmic
differential in \eqref{dc:lambda} and integrate
by parts. The needed inequality is
$pJ/2>1-Z+C$, which follows
from $dJ/2> d\rho+Z/p$ in
\eqref{mid:table1}--\eqref{mid:table6} or the
high branch bounds. This gives \eqref{fc:first}
by the same trace calculation.

We give the preliminary calculation for (ii).
Write $\Theta$ as in \S\ref{tb:old} or
\eqref{mid:many}. The sum of the largest $j$
nonidentity prime contacts of $A$ is at most
$jC+\Delta_A$ with
\[
       0\le\Delta_A=f-Z+C\le\Theta+1.112C .
\]
Indeed $\mathcal H_A(C)\ge Z$ by hypothesis, and
$f\le g+\Theta$ gives the other bound.
All conjugate differences of $\alpha$ in
\eqref{fc:rough} have grade $\ge-s-\zeta$, by
the full product degree. For $R_j=p^j$, $R_0=1$,
use the bounds
\begin{equation}\label{fc:prelim}
       h_j=Z-R_{j-1}C,\qquad
       n_j=(u-\zeta-R_{j-1}C-\Delta_A)_+ .
\end{equation}
These follow from Lemma~\ref{ct:digits} at the
respective powers on $A$, for the ground prime
and the coefficient. In the latter bound use
the estimate on absolute differences in the
interpolation proof of that lemma, relative to
the allowed weight $-1$. A coefficient of higher
weight only improves the bound from the zero
remainder calculation for the prime. Equivalently
in the second estimate of \eqref{ct:hasse}
replace the two lower bounds by
$-1+f-C_{j-1}$ and $-s-\zeta-C_j$ respectively.
These estimates require no generating property
of the coefficient.

For the old coefficient on $N$ take the same
$h_j$ and decrease $n_j$ on both fields if
necessary to
$(u_o-(R_{j-1}+1)C-\eta_0)_+$, where $\eta_0$
is the small series tolerance in \eqref{dc:diskdata}.
Use that equation and the comparison with the
intrinsic series preceding Proposition~\ref{dc:ref}.
The tests for Proposition~\ref{dc:powers} hold
from $B_1$ with last power $R_{r-1}=d/p$.
In fact for $1\le j<r-1$,
\[
      1-h_{j+1}-n_{j+1}
      \le H+\Theta+.112C+2\zeta+2R_j C+o(1) .
\]
Use $1-Z=u_o+H-C$ and $\Delta_A\le\Theta+1.112C$.
The same estimate with $R_j=1$ holds for the first
test. Now $B_1$ can be taken arbitrarily close to
$l\ge U$ with $U$ of \S\ref{tb:old} or
\eqref{mid:many}. Apply the $pU$ inequality
there and $U>2C$. The last test uses
\[
     dB_1>2+2pH,\qquad
         p(1-h_{r-1})\le 1+pH+1/p .
\]
The absolute tests for the two largest powers are
those of \S\ref{sw:sec}, since $Z\ge1-4/p$ and
$E\ge\beta Z$. On $N$ the intrinsic formula
therefore coincides with the fixed one on the
units being used. The difference $\alpha-\gamma$
has gain at least $n_1$. Proposition~\ref{dc:powers}
on the common field proves \eqref{fc:first}.
It proves also the change rule on $A$ by the
same estimate. This completes the first adjustment
in every case.

The resulting $\alpha_1$ is on the preceding disk
since $\nu(\alpha_1-\gamma)=-s$ and $s\le s_o$.
For the second character in (ii) use
Proposition~\ref{dc:ref}, since $I>C+H/p$
and $dI>1+pH\ge p(1-Z)$, taking the series
tolerance sufficiently small. This supplies
both the comparison on $W$ at $B_1$ and the
literal quotient on $A$ from $I$. For (iii)
outside the corrected part use the one-power
version following Lemma~\ref{tb:secondlow}.
Here $pI>H+2C$ and $I>\rho$, so \eqref{dc:quot}
holds. If the old field used the differential,
$J/2>\rho+C$ in this range, and the norm from
$B_1$ reaches that bound.

On the corrected part use \eqref{corr:def} on
both fields. The tests \eqref{corr:tests} hold
by \eqref{mid:table1} or
\eqref{mid:table3}--\eqref{mid:table6} and
$E\ge\beta Z$. At $B_1>\rho$,
Proposition~\ref{corr:quot} gives \eqref{fc:first}.
For a change within $A$ of grade $\ge-s+\tau$
the two values of the prime monomial have relative
contact at least $C+\tau$. Indeed in the proof
of Lemma~\ref{ct:disk} all positive terms gain
$C$ on the disk. Subtract their values at the
two arguments. Each positive power of the variable
of weight $-s_o$ supplies at least $\tau$ more
since $s\le s_o$. For a monomial with a negative
exponent use its invertible leading term and
the same convergent expansion. This estimate
is needed only below relative precision $E$.
In the last calculation of Proposition~\ref{corr:quot}
the multiplier $C_d(y)V^p$ therefore has grade
at least $-\rho+p\tau$. Its contribution vanishes
by $I+p\tau>\rho$. The other multiplier cancels
by the same calculation there using $I+C>\rho$.
Thus the literal quotient holds on this one
field from $I$ even when the second inequality
of \eqref{corr:extra} is unavailable. The second
adjustment of Lemma~\ref{fc:adjust} now applies.
\end{proof}

\subsection{The norm of an old probe on a long drop}

Now use \eqref{tb:change}--\eqref{tb:jump} and
Proposition~\ref{tb:high}. Thus
\[
 \begin{gathered}
   \delta=u_0\ge J/2,\qquad V=J-\delta,\qquad
                     e=w/m,\qquad w_*=w=g+e,\\
   Z'=w+\delta,\qquad c=Z'/m,\qquad a=s-\delta/m .
 \end{gathered}
\]
Use $\lambda_0=\beta\delta$ for the number
denoted by $\lambda$ in \eqref{tb:oldnorm}, and
$L=I_H+\lambda_0$. In this paragraph let
$W=W_*$ and take the prime expansion of
\S\ref{nc:sec} for $W/N_*$, with $n=m$ and
coefficient $\gamma_*$. In particular $G$ is
the series of the probe prime, $G_0$ its part on
$m$-multiples, $X$ the prime variable of $W$ and
$D_*,\Gamma_*$ the series in \eqref{nc:pot}.
The following calculation concerns that one norm
only, before choosing a generator of $A$.

\begin{lemma}[Norm of an old probe]\label{fc:incoming}
The norm to $N_*$ on increments of grade $\ge I_H$
reaches at least $L>J/2$. If $pI_H>1$ the value
of $\lambda_*$ on this norm is the literal phase
on $W$ with coefficient $\gamma_*$. Otherwise the
same assertion holds with the additional factor
of \eqref{nc:target} in homogeneous degrees at least
$p$ of the increment, exactly as in
Lemma~\ref{nc:ordinary}.
\end{lemma}
\begin{proof}
Use the relative contacts $\ge\delta/m$ on $W/N_*$
in \eqref{nc:gain}, with $mI_H>4$.
This gives the stated norm grade. When $pI_H>1$
the higher terms of both prescriptions and the
norm logarithm errors disappear by weight. A
possible additional differential is invisible
since its order $\le\rho+C$ is $<1/p$ on
$dH\le6.25$, $d=p^2$. Otherwise we have by the
proof of Proposition~\ref{tb:high}
\[
   Z'>1-3.117/p,\qquad E,\ w+\lambda_0>1/2,\qquad
    E\ge\beta Z',\qquad b_*<\lambda_0.
\]
In particular \eqref{nc:ceil} holds and the carried
potential has gain at least $w+\lambda_0$.
We have $w\ge(p-1)u$ since $1-J\ge pu$.
Thus \eqref{nc:gamma} applies with $u_0=u$ in
that formula. It gives
$\nu(\widehat{\gamma_*}-\Gamma_*)\ge-1+u$
in the residue series on $W$, since the substitution
is accurate below relative grade $E$.

When $J>1.5/p$, $pL>1$ and the norm uses the
ordinary formula at the probe even on a fixed
stretch. Use Lemma~\ref{nc:ordinary} with
$h_*=\min(w+\lambda_0,E)$, $\eta_*=u-b_*+\lambda_0$.
Indeed $E+(m/p)I_H>1$ by \eqref{tb:highgrades},
and the other bound is \eqref{tb:der}. In particular
a preceding interval of degree $p$ with a smaller
initial height poses no extra condition here.

For $J\le1.5/p$ use the varying norm calculation
of \S\ref{in:sec} beginning at \eqref{in:prior}.
We verify its inputs at the present grade, since
the field $A$ need not obey \eqref{in:min}.
Here $d\ge p^2$, $H<3/p$, and $Z>.76$ by
$H\le J+1.112C$ and $u_o\le1/p$. Use
$R_j=p^j$, $R_{r-1}=d/p$ and the old $h_j,n_j$
of \eqref{dc:diskdata} for $Z,C,u_o$, with $n_j$
in place of $\nu_j$. The differential is invisible
by Proposition~\ref{tb:high}. The inequalities
\[
  pL>H+2C,\quad R_jL>H+2R_j C\quad(1\le j<r-1),
                    \quad d(L-C)>p(1-Z)
\]
hold by \eqref{tb:oldnorm}, \eqref{tb:carry} and
the bounds following them. Thus the old prescription
uses its intrinsic powers. The comparison of
potential residues in \eqref{in:vary} uses
\[
            pI_H+(w+\lambda_0)+(u-b_*+\lambda_0)>1,
\]
since $pI_H+2\lambda_0>1.81J$ and $b_*<.343J$.
This justifies replacing the varying coefficient
by $\Gamma_*$ in the positive deformation degrees
less than $p$. The constant term starts in unit
degree $m$ in reduction.

For deformation and unit degrees both at least
$p$, the term with the derivative of the old
coefficient is invisible by $pL+h_1+n_1>1$.
In freezing the slices of the coefficient of
exact $p$-part $R_j$ the intermediate inequalities
are
\[
    R_j\lambda_0>H+(R_j+R_{j-1})C,\quad 1\le j<r-1 .
\]
Use $\lambda_0\ge\beta J/2$, $H<1.34J$ and
$C<.131J$ when this range is nonempty.
For the last slice $R_{r-1}\lambda_0>1-h_{r-1}$
follows from
\[
 \beta dJ/2>1+(dJ+1.112)/p+1/p
\]
by $dJ>3.338$, as in the proof after \eqref{in:vary}.
The slice of $p$-part one uses the retained gain
$pL$. After freezing, the change of the denominator
on the slice of index $j$ has power support at
$R_{\max(1,j)}$ and, including the unit degree,
gains at least $Z+R_{\max(1,j)}(L-C)$.
Indeed a term of $p$-part $P$ has excess at least
$(Z-PC)_+$ and gains $P\lambda_0$. The coefficient
gain for $j<r-1$ is $n_{j+1}$. Thus the tests
are exactly $p(L-C)>H+C$, $R_j(L-2C)>H$ on the
intermediate slices and $d(L-C)>p(1-Z)$ on the last.
Finally the carry from \eqref{nc:pot} uses only
indices divisible by $d$ since $E+Z-p^{r-1}C>1$.
Its terms modulo $p^2$ have the joint $d/p$ support
by the multiplicity calculation after \eqref{in:vary}.
The extra gain is $(d/p)(\lambda_0+I_H)$, sufficient
by $dL>p(1-E)$. These are all the replacements in
that norm calculation. The remaining high term is
\eqref{nc:target}. The low terms are the true
traces by the norm determinant through degree $p-1$.
No condition on the derivative of a generator of
$A$ enters these tests.
\end{proof}

\subsection{The two prescriptions after the long drop}

\begin{proposition}[Recovery on the new disk]\label{fc:new}
Under \eqref{tb:change}--\eqref{tb:jump}, the
conclusion of Proposition~\ref{fc:old} holds with
$I$ of Proposition~\ref{tb:high} and the prescription
of the new disk of degree $m$ and height $V$.
All the coefficients belong to one disk of relative
radius $1-a=u+\delta/m$, with the same prime
monomial. Use the ordinary character for $V>3/p$
and the fixed one with last power $m/p$ otherwise.
The comparison with the given old probes holds
from $I_H$, including in case 2.
\end{proposition}
\begin{proof}
Take $B_1=U$ in Lemma~\ref{fc:adjust}. Here
$\zeta=e$, $l\ge U+2\delta/m$, and
$X_A(\ell_N)<c<U$ by transitivity and
$\ell_N<Z'$. Also $pU>l+2e$ since $l+2e\le V+c$,
and $pI>U+e$ by \eqref{tb:fixed}. This proves
\eqref{fc:requirements}.

If $pI_H>1$ use the ordinary first character,
which gives \eqref{fc:first} by weight and
Lemma~\ref{fc:incoming}. Otherwise take for
the first character the intrinsic powers of
Proposition~\ref{dc:powers} at $U$, with
$R_j=p^j$, $R_{k-1}=m/p$,
\[
  h_j=Z'-R_{j-1}c,\qquad
             n_j=(u-e-R_{j-1}c-\Delta)_+ .
\]
Indeed $e<u$. The contacts $\ge c$ on $A$
have total excess $\Lambda\le\Delta$ by
\eqref{tb:jump}. Use Lemma~\ref{ct:digits}
with the sums $ic+\Lambda$ and the spread
$u-e$ in \eqref{fc:rough}, as in \eqref{fc:prelim}.
This gives the prime bounds including $h_k$
and the approximants for every allowed $\alpha$.
The absolute tests use $Z'>1-3.117/p$ and
$E\ge\beta Z'$. For \eqref{dc:joint} use
\[
      1-h_{j+1}-n_{j+1}
          \le V+2R_jc+\Delta,\qquad 0\le j<k-1 ,
\]
and $pU>V+2pc+\Delta$, $U>2c$. For the
last power use $mU>p(1-Z')+1$. This also
supplies the quotient rule on $A$.

For \eqref{fc:first} pull the intrinsic character
to $W$ and use \eqref{dc:multi}. In that formula
we may take all $B_j$ to be $\Gamma_*$ of
\eqref{nc:pot}. It has $m$-multiple support and
approximates $\alpha$ to gain $u-e$. Thus in unit
degrees at least $p$ the multiplier differs from
$D_*\Gamma_*$ by
\[
    D_1(\widehat\alpha-\Gamma_*)+(D_{k-1}-D_*)\Gamma_* .
\]
The first term is invisible by the initial bound
of \eqref{dc:joint}. In the second term the
potential difference is an $R_{k-1}$-th power
through grade one. Indeed use the intrinsic
denominator on $W$ in the comparison following
\eqref{nc:comp}. The common numerator is the
digit series of $\pi$ on $W$, the other denominator
is $f_N(G_0)$ with $f_N$ the ground prime series
on $N$. The latter has integral $m$-multiple
support. The two relative errors have grades
at least $h_{k-1},w+\lambda_0>1/2$, respectively.
Their difference through the carry is the carried
ratio of the denominators. The divisibilities
modulo $p$ and $p^2$ preceding \eqref{dc:fixed}
therefore give precisely this power assertion.
Now \eqref{nc:top} at $U$ follows from
\eqref{tb:highgrades} since $h_{k-1}=Z'-Z'/p^2$.
By Lemma~\ref{fc:incoming} all high terms cancel,
and the remaining traces give \eqref{fc:first}.
This argument does not need a common prime
monomial for the different terminal fields.

Use the first adjustment separately on both fields.
Their provisional coefficients $\alpha_1$ have
internal contacts at least $1-a$. Indeed by
Lemma~\ref{ct:pair} the relative prime contacts
on $W/N$ are $\nu(\alpha_{1,i}-\alpha_1)+s$,
at least $\delta/m$. The two provisional coefficients
on any component of the product differ by grade
at least $-s$ by comparison with $\gamma$, since
the old product has full degree. Thus their
inducing lines have literal quotient on that
component from $U$, by the same intrinsic powers
and norm law or the ordinary trace.
On each separated or nonidentity component the
order $a_{ij}-\Omega_{ij}$ is at least $U$.
We can take $U$ slightly smaller within the
strict margins. The exact grade of the difference
is $-a_{ij}\ge-a$ by trace duality. On a common
aligned field if $v\ge U$ the grade is $-f-v$,
again $\ge-a$ since the lines agree above $a$
in ground numbering and $a>\ell_A$. If $v<U$
the difference has grade $>-a$. Indeed
$f+U<a$ on this branch by the strict allowance
in case 2. A smaller grade than $-f-U$ would
be detected above $U$. This gives a single disk
for all provisional coefficients.

Use the prime monomial in $\pi,Q(\alpha_1)$.
By Lemma~\ref{ct:disk} this is an equality index,
with $\mathcal H_N(\delta)=w+\delta=Z'$ and
monomial gain $c$. To obtain the reference
series for this disk let $P$ be a provisional
monic of degree $m$. Perturb it by a ground
multiple of $Q$ of weight $-ma+\xi$ on a
fine grid, with $\xi>0$ arbitrarily small.
The gain over the defining relation is
$\delta+\xi$, so the valuation basis persists.
Every root of the perturbed monic is on the
same disk. In fact the value of $Q$ there has unchanged
grade $-Ds$, by the two initial relations. If
the root were outside, every factor of $P$ at
that root has weight $<-a$, contrary to the
valuation of the perturbation. The derivative
of the added term has valuation $-ma+\xi+w+J$,
using the unchanged reduced basis. On a grid with
ramification index $a'$ over the present base the
possible weights of these multiples form a translate
of the finer ground grid. We can therefore take $\xi$
arbitrarily small and positive. The valuation of $P'$
at each such root is fixed since its degree is $<m$
and the reduced terms are in distinct valuation classes
also after this tame refinement. Avoid the single
possible tie. The last vector weight is $-ma+V$,
so the resulting different is at most
$w+J-V+\xi=Z'+\xi$. This gives the reference of
\eqref{dc:diskdata}. The common disk assertion
and the construction use a single choice on
any required finite list of testing fields,
taking the refinement first.

For $V>3/p$ we have $pI_H>1$. The ordinary
character from $I$ is available on $A$ and
on products of the new fields by
$pI>1-Z'+c\ge1-f$ and the trace ideal.
Otherwise choose the fixed prescription of
Proposition~\ref{dc:ref}. Indeed $Z'\ge1-4/p$,
$E\ge\beta Z'$ and \eqref{tb:fixed} gives
\eqref{dc:weak}. Both choices have the required
change law from $I$ within this disk.

We check the comparison of the second character
with each old probe from $I_H$ for a point in
this disk on $A$. We have $\nu(\alpha_1-\gamma_*)=-s$.
In fact $Q(\gamma_*)$ has grade $>-Ds$, so at
least one root of $Q$ is strictly closer, and
all distances to $\alpha_1$ from the roots
of $Q$ have the indicated grade. The same holds
on changing $\alpha_1$ in the disk. If $pI_H>1$,
the traces suffice as in Lemma~\ref{fc:incoming}.
Otherwise use \eqref{nc:comp} on $W_*$.
The coefficient agreement with $\Gamma_*$ is
through gains below $u$ and hence suffices
at $n_1$ of the new fixed data
\[
      h_j=Z'-R_{j-1}c,\qquad
      n_j=(u+\delta/m-(R_{j-1}+1)c-\eta_0)_+ .
\]
For \eqref{nc:top} use \eqref{tb:highgrades}
as before. By \eqref{nc:off} the second bound
in the minimum of \eqref{nc:split} is
$h_j^*=Z'-R_j\delta/m$. Both right sides in
\eqref{nc:split} are at most
$V+2R_j c+\eta_0$, since $1-Z'=u+V-e$ and
$c=e+\delta/m$. Use $pI_H>V+2pc$ and
$I_H>2c$ with sufficiently small series
tolerance $\eta_0$. This proves the high-degree
equality with \eqref{nc:target}, and the earlier
norm comparison now gives the literal quotient
from $I_H$. In particular we have the second
version of \eqref{fc:first} at $U$.

Apply the second adjustment. Its coefficient has
grade at least
\[
              -s+l-U\ge-s+2\delta/m>-a .
\]
Thus the actual line is the fixed prescription
from $I$ and every contact and comparison with
the old probes just obtained persists. In this
proof the smaller grade $I$ in case 2 was used
only in the new prescription.
\end{proof}

\subsection{The common half and the component formulas}

\begin{corollary}[Agreement at the common half]
In both propositions we have
\begin{equation}\label{fc:both}
   \eta=\text{the preceding prescription at }\alpha
       \qquad\text{from a grade strictly below }J/2 .
\end{equation}
\end{corollary}
\begin{proof}
For Proposition~\ref{fc:old} this follows from
$4I<J$, including in the uncorrected case with
a preceding differential since then $J/2>\rho+C$
if that correction occurred. In
Proposition~\ref{fc:new} use Theorem~\ref{sw:main}
at the appended equality, with $mV>6.25$ and
the reference just constructed. Its proof uses
the bounds on the reference series, the slot
relations and the internal contacts, all verified
also for these actual terminal points. For the
interval \eqref{mid:range} use the amendments
after \eqref{mid:inside} and \eqref{mid:eq2}.
More explicitly, if the last old degree of
equality is still $p$, the preceding prescription
is literal by \eqref{mid:literal}. At the overlap
the largest potential on the new field is
bounded using $1-h_{k-1}\le V+u+1/p^2$.
This is below $pJ/2$ since $V\le J/2$,
$u\le1/p$ and $pJ>1.58$. Thus the new formula
there is literal as well. For a later equality
of degree $p^2$ using the correction, the
two tests after \eqref{mid:eq2} give the
disappearance of the extra differential at
the change, with $\rho<.252H$. This verifies
the overlap even on the shorter first interval.
\end{proof}

\begin{corollary}[Comparison with an old probe]
For every old probe we have
\begin{equation}\label{fc:probe}
 \nu(\alpha-\gamma_*)=-s,\qquad
  \frac{\eta_{W_*}(1+Y)}{(\lambda_*)_{W_*}(1+Y)}
                =\Psi_{W_*}(\alpha-\gamma_*,1+Y) .
\end{equation}
In Proposition~\ref{fc:new} use $\nu(Y)\ge I_H$.
In Proposition~\ref{fc:old} use $\nu(Y)\ge z\ge I$
whenever the norm bound \eqref{fc:norm} reaches
the prescribed old units, and in the corrected
case require also
\[
                z+\min(E,\Omega_*-f)>\rho
\]
or the same test with $w_*$ in place of $f$.
\end{corollary}
\begin{proof}
The value at $\gamma_*$ follows from
that at $\gamma$ as in the proof of
Proposition~\ref{fc:new}. The first character
calculation in the ordinary case and the fixed
quotient in case (ii) give the formula on this
whole range. For (iii) use the one-power rule
or \eqref{corr:diff} in Proposition~\ref{corr:quot}.
When the terminal calculation omits an earlier
differential require the norm bound also to
exceed $\rho+C$ on that field.

In particular put $2I_*=l_*$. The formula holds
at some $z<I_*$ arbitrarily close to it, allowing
the tolerances in the old tests to be chosen
within their margins. In fact on the preceding
disk $I_*>I$ and
\[
    I_*+\Omega_*-w_*=(J+f-w_*)/2\ge J/2-o(1)
\]
by \eqref{fc:der}. Also $pI>J$, and when corrected
$I_*+\Omega_*-f\ge(s-f)/2>\rho$ by the separate
different tests in \S\ref{tb:second} and
\eqref{mid:table1}--\eqref{mid:table6}.
In the long drop case $I_*>I_H$ and the old
norm reaches $L>.548J$. Choose $3z>2I_*$.
Then the literal phase is the closed square
against $\alpha-\gamma_*$ as in \eqref{opp:phase}.

For clarity, a variation of the old probe by
a character of order $\le J/2+\epsilon$ has
zero effect on these units in the long drop
case. In the other case choose its logarithmic
coefficient $b_y$ on the norm range, of grade
$\ge-w_*-J/2-\epsilon$. This is legitimate
since $pz>J$ and the norm has at least the
original grade. The norm logarithm errors cost
$pz$ so its pulled value is the literal phase
there. Moreover
\[
     \nu(b_y/(\alpha-\gamma_*))
            \ge J/2-\zeta_*-\epsilon
            \ge I_*-\epsilon-o(1).
\]
Choose $z$ also below this bound by first
fixing the strict margins and then the tolerances
and $\epsilon$. Thus only the linear term of the
variation remains. Neither the vanishing on
these units nor this linear formula removes
the value of the character at the norm of the
coefficient difference.
\end{proof}

\begin{corollary}[Comparison on a product]
For any component $B$ of the product
of two terminal fields, use indices $1,2$ for
the points in its two embeddings. We have
\begin{equation}\label{fc:products}
     \frac{(\eta_1)_B(1+Y)}{(\eta_2)_B(1+Y)}
            =\Psi_B(\alpha_1-\alpha_2,1+Y)
                       \qquad(\nu(Y)\ge z)
\end{equation}
for $z\ge I$, with the following qualification
in the corrected calculation. Require
\[
       z+\min(E,\omega_B-f_i)>\rho
\]
for either field of different $f_i$, or, on
the same field, $\nu(\alpha_1-\alpha_2)\ge-s+\tau$.
\end{corollary}
\begin{proof}
The two points have common disk and
monomial. Their characters on a product are
compared by the norm and change rules in
Propositions~\ref{fc:old}, \ref{fc:new}.
The two alternatives in the corrected calculation
are \eqref{corr:diff} and the single-field estimate
in the proof of Proposition~\ref{fc:old}. On
a separated or nonidentity component we can
therefore take $z$ just below $(a_{ij}-\Omega_{ij})/2$.
Use $a_{ij}-\Omega_{ij}>2I$ and, when corrected,
\[
      (a_{ij}-\Omega_{ij})/2+\Omega_{ij}-f_i
                            \ge(a_{ij}-f_i)/2>\rho .
\]
Hence the exact quotient order forces difference
grade $-a_{ij}$ by trace duality, and again the
square suffices at these grades.

On the identity component of a common field
in the corrected range, if $v\le2\rho$ we
necessarily have $\nu(\alpha_1-\alpha_2)\ge-s+\tau$.
Otherwise \eqref{fc:products} above $\max(I,\rho)$
would detect a break $>s-f-\tau>2\rho$, by
\eqref{mid:table1}, \eqref{mid:table4} and the
matched different bounds there. Here if $I>\rho$
we use also $s-f-\tau>I$ by those same tests.
Consequently for $v>2I$ the formula always
holds just below $v/2$, using $z>\rho$ if
$v>2\rho$. For $v\le2I$ it holds from $I$ on
this component, either because $I>\rho$ or by
the single-field estimate. This completes the
assertions about the inducing lines.
\end{proof}

\section{The final comparison on the inducing fields}
\label{fp:terminal}

Retain the hypotheses and the numerical choices of
\S\ref{mid:firstlast} through Corollary~\ref{mid:middle}
and \S\ref{tb:sec} in the ranges using the terminal
characters. Write $g=s-J$, $m=p^k$, $D<m$ for
the degree of the last reference. Here $p\ge11$,
$m\ge p^3$. Heights, orders of characters and
differents in inequalities use ground grades, with
$t=1$ in the numerical estimates only. In valuation
identities, character formulas and Swan conductors
we restore the original units. Use the tame grids
of \S\ref{cal:sec}. We work on the field of an actual
line calculation before specialization.

\begin{definition}[The order of a pair]
Use $A$ for a terminal field of degree $m$ over $F$,
$\eta$ for its inducing character with the convention
$I_A(\eta)$ of \S\ref{opp:sec}, and $f=\omega_A$.
Use $\alpha$ for the coefficient in $A$ and $P$
for its monic. Use subscripts $+,-$ for the two
sources $X_+,X_-$, the second dualized. Put
\[
     v=(S_F(X_+,X_-)-A_{X_+})/m,\qquad
             A_{X_+}=A_{X_-}=m^2s-mJ .
\]
\end{definition}

We consider $0<v\le J$. At $v=J$ the two
scalar characters at $s$ are distinct, so the
outcome is separated, with $a_{ij}=s$ on every
component. Indeed the two scalar actions either
differ on this group, giving $S_F=m^2s$, or agree,
giving $S_F<m^2s$. In the notation of
\S\ref{mid:firstlast}, $v\le V$, with equality
on an independent branch.

\begin{definition}[Separated and aligned components]
The fields satisfy the orbit and order hypotheses of
\S\ref{fc:sec}. In a separated outcome use all
components of the product of the two fields. In an
aligned outcome the fields are a common $A$, and
there is one distinguished component given by
identical embeddings. On it the quotient of the lines
has order $v$. Use $a_{ij}$ for the levels of all
other components and $\Omega_{ij}$ for their
differents. Thus the orders there are
$a_{ij}-\Omega_{ij}$. Use the same bounds on the
nonidentity components of the product of an aligned
field with itself.
\end{definition}

On an old comparison with
$N_*=F[\gamma_*]$, $Q_*=\min_F\gamma_*$, use
$a=s$ and \eqref{fc:fields}. We take the prescriptions,
the full product with each old probe and the literal
quotients of \S\ref{fc:sec}, including their use
with an unchanged inducing field and a line retaining
the required scalar and levels. A literal quotient
on a field $B$ with coefficient difference $D'$
means
\[
              \psi_B(D'\mathcal L(Y)),\qquad
                  \psi_B=\psi_F\circ\Tr_{B/F}
\]
on the indicated increments. We use the entire
trace character, including the trace on constants.

\subsection{The component halves}

We describe exactly the grade bounds needed. On the
preceding disk use the respective $I$ of
\S\ref{mid:firstlast}, \eqref{mid:table1}--\eqref{mid:table6},
\eqref{mid:fixed}, \eqref{mid:many},
Lemma~\ref{tb:low} or \S\ref{tb:second}.

\begin{lemma}[Component bounds on the preceding disk]
In these cases
\begin{equation}\label{fp:margin}
 \begin{gathered}
  4I<J,\qquad pI>J,\qquad
  v>2I\quad\text{on separation},\\
   L_B=a-\Omega>2I,\qquad
        B_A=a-f>3I\quad\text{in the aligned case}.
 \end{gathered}
\end{equation}
Here $B$ is any separated or nonidentity component,
or an old probe product, $\Omega=\omega_B$ and $A$
is the terminal field at that embedding.
\end{lemma}
\begin{proof}
For the
last inequality at an old probe one may use
$s-f\ge J-D_L$ at the last parent of the aligned
field. The other inequalities are
\eqref{mid:stationary}, the two component bounds
following the tables, \eqref{mid:many} and
\eqref{tb:orders}, with the indicated tolerances.
For $pI>J$ at a later equality use $dI>1+dH/p$,
or the first-power test $pI>H+2C$ in degree $p^2$.
\end{proof}

\begin{lemma}[Correction in degree $p^2$]
On the corrected part in degree $d=p^2$, put
$\rho=(1-Z)/p$ and $\tau=.06/d$. We also have
\begin{equation}\label{fp:correct}
 \begin{gathered}
       a-f>2\rho,\qquad
       s-f-\tau>2\rho\quad\text{on an aligned field},\\
       a-f-2I>\max(I,\rho)\quad\text{in the aligned case},
       \qquad I+C>\rho,\quad I+p\tau>\rho .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
For $D=d$ these use the third and fourth lines
of \eqref{mid:table1} and the bound with $b_p Z$
in its second line. For $D>d$ use
\eqref{mid:secondcost}, \eqref{mid:table4} and
\eqref{mid:table5}, with the separated bounds
verified after \eqref{tb:rough}. Thus just below
$L_B/2$ the test of \eqref{corr:extra} with the
monomial on the terminal side holds by
\eqref{corr:diff}, since
\[
          L_B/2+\Omega-f\ge(a-f)/2>\rho.
\]
For a probe one can also use the monomial on
the probe side, with the norm estimate below.
\end{proof}

\begin{lemma}[Component bounds on the new disk]
On the new disk take $V,U,I_H,I$ of
\eqref{tb:change}--\eqref{tb:fixed}. In particular
$V\le J/2$. We have
\begin{equation}\label{fp:new}
 \begin{gathered}
      L_B\ge U>2I,\qquad
      l_*=s-\Omega_*>2I_H,\qquad 4I<J,\\
             v>2I\quad\text{on separation}.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{tb:jump}, decreasing $U$ slightly
where permitted. On independent branches $v=V$
and $I=I_H<U/2$. Here $U<V\le J/2$.
On a matched branch $I=.249U$, and on separation
$v\ge V-\Delta>U$ by \eqref{tb:step}. The
aligned case occurs only on this latter branch.
For comparisons with probes use the higher grade
$I_H$, with \eqref{tb:oldnorm}.
\end{proof}

\begin{lemma}[The component halves]\label{fp:half}
On each separated or nonidentity component the
coefficient difference $D_{ij}=\alpha_{+,i}-\alpha_{-,j}$
has grade $-a_{ij}$. The quotient is literal on
increments from a grade strictly below $L_B/2$.
These statements apply also on a common field for
the identity component when $v>2I$, with $L_B=v$
and $a_{ii}=v+f$.
\end{lemma}
\begin{proof}
Use \eqref{fc:products} and its two applications
under \eqref{fp:margin} or \eqref{fp:new}.
In particular when $2I<v\le2\rho$ on the
corrected identity component the bound on
different in \eqref{fp:correct} forces
$\nu(\alpha_+-\alpha_-)\ge-s+\tau$ by testing
above $\rho$. Thus the single-field clause of
\eqref{fc:products} applies even below $\rho$.

In every case the exact positive order of the line
quotient forces $\nu(D_{ij})=-L_B-\Omega$.
Indeed if the literal order $-\nu(D_{ij})-\Omega$
were greater, trace duality on that grade would
detect the larger order, and if smaller the actual
last grade would be trivial. This uses only the
linear term on the larger of the two grades.
There is no comparison of $v+f$ to the last
permutation break on the identity component.
\end{proof}

\subsection{The lower grade for two moving characters}

\begin{lemma}[Symmetric form of the two lines]
Suppose the fields are aligned and $0<v\le2I$.
Up to separate tame changes the lines have the form
\begin{equation}\label{fp:symmetric}
                  \eta_\pm=\eta x^{\pm1}
\end{equation}
where $x$ has order $v$ and is trivial on a prime and on
residue units. The central line retains the primitive placement.
\end{lemma}
\begin{proof}
Take the unique square root
of the principal part of $\eta_+/\eta_-$, since
$p$ is odd. Every tame character of $A^\times$ is
the norm pullback of one on $F^\times$, by totality
and the $m$-th power on residues. This proves the
asserted freedom. Pullbacks of $x$ have order at
most $v$, since norms preserve the lower bound
on increment grades. By \eqref{fp:margin} or
\eqref{fp:new}, the nonidentity and old levels
are unchanged. The scalar at $s$ and above persists
since $s-f\ge l_*>v$ and the permutation action
has stopped there. In particular $I_A(\eta)$
retains the primitive placement and is totally wild
by the full denominator against the old center.
\end{proof}

The coefficient for the rest of this subsection
is that of this central line.

\begin{lemma}[Opposite variations]\label{fp:opposite}
Let $y$ be a character of $N_*^\times$, trivial on a prime
and on residue units, of order $<J/2+\epsilon_0$ for sufficiently small
$\epsilon_0>0$. Against the probe line
$\lambda_* y^h$ and with $\eta x^j$ in the
first variable, $j,h=0,1,-1$, the ratio to
the unvaried arithmetic central value is
\begin{equation}\label{fp:variation}
 \begin{aligned}
   &x(Q_*(\alpha))^{-j}\,
       y((-1)^mP(\gamma_*))^h\\
   &\hspace{9mm}\cdot\psi_{W_*}\left(
     -\frac{j^2 b_x^2+h^2 b_y^2}{2(\alpha-\gamma_*)}\right).
 \end{aligned}
\end{equation}
Here $b_x,b_y$ are logarithmic representatives on
the required unit subgroups. We may take both zero
on the new disk. For the ordered pair \eqref{fp:symmetric}
the ratio on each nonidentity component of the self product
is given by \eqref{fp:cross} below.
\end{lemma}
\begin{proof}
On a nonidentity component put $D_{ij}=\alpha_i-\alpha_j$.
Let $x_i,x_j$ be the two norm pullbacks and $b_i,b_j$ the
images of the same representative. We shall prove that the
ratio on this component equals
\begin{equation}\label{fp:cross}
  (x_i x_j)(D_{ij})^{-1}\,
              \psi_B\left(-\frac{(b_i+b_j)^2}{2D_{ij}}\right).
\end{equation}
First work on the preceding disk. Put $i_B=L_B/2$
and choose
\[
           z=\min(i_B,B_A-v)-\delta',\qquad
                    z>I,\quad 3z>L_B ,
\]
with $\delta'>0$ small. This is possible since
$B_A-v>I$ and $B_A-v>B_A/3\ge L_B/3$ by
\eqref{fp:margin}. On the corrected disk
$B_A-v>\rho$ as well, so \eqref{corr:extra}
still holds. Indeed if the minimum is $i_B$ use
the strict derivative estimate preceding
Lemma~\ref{fp:half}. Otherwise $z>\rho$ suffices.
All inequalities have slack.

On an old product $B=W_*$ this lower grade still
reaches the required probe prescription. We give
the details since the smaller endpoint of the
minimum may be $s-f-v$. Write $\xi_0$ for a
positive tolerance in \eqref{fc:der}, so
$f\ge w_*-\xi_0$. Then
\begin{equation}\label{fp:norm}
 \begin{aligned}
 z+\Omega_*-w_*
    &=\min((J+f-w_*)/2,J-v)-\delta'\\
    &\ge J/2-\xi_0/2-\delta' .
 \end{aligned}
\end{equation}
The norm of an increment from grade $z$ has
grade at least $\min(pz,z+\Omega_*-w_*)$ by
the trace ideal and Newton's identities through
degree $p-1$. Here $pz>J$. Take $\delta'$ within
the available neighborhood of $J/2$, with
$\epsilon_0+\xi_0/2<\delta'$ and $\epsilon_0<J/2-v$.
One can fix the original neighborhood first and
then the derivative tolerance and the excess of
the character variations. When the terminal prescription
omits an earlier differential, keep the right
side of \eqref{fp:norm} strictly above $\rho+C$.
This is possible by the strict inequality at
$J/2$ in \eqref{fc:both}. For the corrected test
on the probe side use \eqref{fp:norm} and
$J/2>\rho$ by the same tables. Thus the norm
calculations giving \eqref{fc:probe} and
\eqref{fc:products} hold also at this $z$.
In detail they use the unit prescription on the
terminal field from $I$, that on the old field
on the units just checked, and on the composite
the very same literal or fixed formula from
$I$, with the differential test just checked
when needed. In the ordinary formula the omitted
terms on the norms gain $pz$ before the individual
trace. The bound is $pI>1-g$ there. For a
single fixed power the test is $pI>H+2C$ and
either $I>\rho$ or the corrected calculation.
For more powers use $I>C+H/p$ and $dI>p(1-Z)$.
In particular the actual unvaried quotient at $z$
is quadratic, since $3z>L_B$.

Choose representatives for the variations with
\[
       \nu(b_x)\ge-f-v,\qquad
              \nu(b_y)\ge-w_*-J/2-\epsilon_0 .
\]
Use the truncated logarithm on increments above $I$
on the original fields and trace duality. It is
valid since $pI>J$. The norm pullbacks there use
the same representatives on the composite, by
the norm logarithm through degree $p-1$ and the
trace ideal for the omitted terms. At a probe put
$D'=\alpha-\gamma_*$, so $\nu(D')=-s$.
The two displacement grades are bounded below by
\[
   \nu(b_x/D')\ge s-f-v,\qquad
   \nu(b_y/D')\ge J/2-\zeta_*-\epsilon_0
                              \ge i_B-\xi_0/2-\epsilon_0 .
\]
On a nonidentity component both displacements
have grade at least $a_{ij}-f-v$ on using
$D'=D_{ij}$. Hence in each case the shifts belong
to the chosen lattice, and each variation is
linear there since $3z>L_B$. On the probe product
the mixed term is trivial by
\[
        \nu(b_x b_y/D')+\Omega_*
                             \ge J/2-v-\epsilon_0>0 .
\]

On the new disk we are in case 2 of \eqref{tb:cases}.
Use $z$ just below $i_B$, since
$v\le .498U<L_B/2$. In a probe comparison
$i_B>I_H$ and the norm to the probe already
has grade at least $I_H+\beta\delta>.548J$
at $I_H$ by \eqref{tb:oldnorm} and the old
norm calculation of \S\ref{fc:sec}. Thus the
entire probe variation is invisible on this
subgroup for small $\epsilon_0$. The variation
on $A$ too is trivial on the indicated norms.
This gives the assertion with zero linear terms,
using the original probe formula only from $I_H$.
At a nonidentity component only the new
prescription from $I$ is used.

Now apply the stationary sum in the proof of
Proposition~\ref{opp:main}. To recall the argument,
in the variable $D'(1+Y)$ average first on grades
$>L_B-z$. This leaves $\nu(Y)\ge z$ by trace
duality. Indeed every translating coefficient $b$
satisfies $\nu(b/D')\ge z$, so the variation is
trivial above $L_B-z$ and leaves the conductor fixed.
If necessary use a real $z$ off the grid. Varying
the averaging unit ranges over all residue classes
of $B$ with its full trace character.
The phase on this lattice apart from the values
at $D'$ is $D'Y^2/2-bY$, where $b=j b_x-h b_y$
at the probe, $b=b_i+b_j$ at the nonidentity
component. Translation by $b/D'$ is a bijection
of the lattice, with constant term $-b^2/(2D')$.
This uses the whole stationary coset, even at
an attained half. The measure and all induction
constants cancel, and the permutation characters
are constant there. The two norms of
$\alpha-\gamma_*$ are $Q_*(\alpha)$ and
$(-1)^m P(\gamma_*)$. This gives
\eqref{fp:variation} and \eqref{fp:cross}.
\end{proof}

In particular the ratio for opposite signs on
the old probe is the square of its value on
$(-1)^m P(\gamma_*)$, independent of $j$.
For $h=0$ the correction to the argument
$x(Q_*(\alpha))^{-j}$ is identical at both signs.
These are the two arithmetic identities for the
recognition of the aligned variations. The lemma
only used the central coefficient. There was no
need to choose a perturbed coefficient for either
of the two signs.

For later use, the probe formula \eqref{fp:variation}
with $j=0$ holds for \emph{each} terminal line, including
separated lines and aligned lines of order $v>2I$.
In these cases take $L_B=l_*$ and the $z$ given just
after \eqref{fc:probe}, with $3z>l_*$. The unvaried
quotient is quadratic there and $\nu(b_y/D')\ge z$
by the estimate in that paragraph. On the new disk
take $b_y=0$ on these units. The same stationary
sum with $b=-h b_y$ therefore applies without any
bound on the order of the other terminal line.

\subsection{The monic of the last change}

Take now a separated outcome or an aligned one
with $v>2I$. By \eqref{fp:margin} and \eqref{fp:new}
this includes every separated case. Use the actual
two coefficients. For an aligned identity pair
give $a_{ii}$ the meaning in Lemma~\ref{fp:half}.

\begin{lemma}[Sum of component levels]
For any embedding $i$ of the first field,
\begin{equation}\label{fp:sum}
             \sum_{j=1}^m a_{ij}
                 =S_F(X_+,X_-)/m=ms-J+v .
\end{equation}
\end{lemma}
\begin{proof}
An orbit with component field $B$ of
ramification index $e_B$ and residue degree $d_B$
contributes
\[
    d_B\{\Sw_B(\eta_{+,i}/\eta_{-,j})+e_B\Omega\}
                    =[B:F]a_{ij}
\]
by induction of Swan conductors, with norm pullbacks
understood on the left. The tame signs do not
affect this identity. Sum over the orbits and
use transitivity on the first embeddings. This
also proves the formula when some components
require an extension of constants to split.
\end{proof}

\begin{lemma}[Weight of the last change]
The monic difference has weight $-ms+J-v$. At $v=J$
the primitive initials are distinct, and at $v<J$ the
last column has order $v$.
\end{lemma}
\begin{proof}
By Lemma~\ref{fp:half} the valuation of
$P_-(\alpha_+)$ is $-ms+J-v$. Since
$P_-(\alpha_+)=(P_--P_+)(\alpha_+)$, the distinct
valuation classes of the common reduced basis
give the exact weight of the monic difference.
If $v=J$ the difference has the weight of the
primitive relation. The two primitive initials
at $Q$ are then distinct. Retain both relations
over $Q$ in this case. For $v<J$ one may use
$P_-$ as a last proper monic
and then $P_+$ as a single change of multiplicity
one. The old monic weight was $-ms$ and the last
basis weight is $-ms+J$. The additional relation
has weight $-ms+J-v$, its gain over the old weight
being
\[
                              J-v .
\]
Its initial is nonzero. This is the order $v$
in the last-column calculation of
\S\ref{split:prescribed}. In particular $mv$
is integral. We must verify the relative scalar
prescription at this order.
\end{proof}

\begin{lemma}[Relative scalar prescription]\label{fp:det}
Suppose $v<J$ and the two inducing lines have their recovered
prescriptions from $I$ with the proper actions
at the earlier indices, using the same coordinate
and auxiliary series on the last disk. Use the
earlier centers and prescriptions of
\S\ref{cal:sec}, with the indicated changes in
\S\ref{mid:initial}. Then for $i=v/2-\epsilon$
with $\epsilon>0$ sufficiently small one has
\eqref{split:square} on the last change from
grade $i$, with the actual scalars of the two fields.
\end{lemma}
\begin{proof}
Use the two companions in the reduced basis of
the same earlier polynomials, and insert the
last relation as in \eqref{det:slots}. We have
\begin{equation}\label{fp:strict}
    i>I,\qquad 3i>v,\qquad 2i+J>2v,\qquad
                i+B-v>B/2\quad(B\ge J).
\end{equation}
The last estimate supplies the strict earlier
actions. A matched increment at the first
coefficient and the one at the second differ by
grade at least $i+J-v$, since every reduction using
the extra polynomial difference gains $J-v$.
It suffices to check \eqref{det:main}. Indeed the
argument for \eqref{det:actual} then gives
\eqref{cal:edit}, with $P_-$ in the earlier
position, and hence the required prescription.
In that argument the determinant at the last
zero is just the corresponding unit on the first
field. The preceding prescriptions agree at the
original $J/2$ by \eqref{fc:both}. We give the high degree checks for the
identity because $i$ need not reach any of the
original halves.

At every preceding index of height $B\ge J$
the effective grade of the unit in the calculation
is at least $i+B-v$ by the insertion bounds
of \S\ref{det:sec}. In any test retaining positive
multiples of $p$ in all subsequent parameters and
unit degree at least $p$, the gain is at least
$p(i+B-v)$. These estimates include the new
last parameter, whose insertion gains $J-v$.
Thus the tests of Theorem~\ref{sw:main} apply
at each preceding switch. In \eqref{sw:q} use
$i+B-v$ in place of the corresponding $q_0$.
This is at least $B/2-\epsilon$ even if an
endpoint is attained. The same applies to the
two bounds for terminating an earlier differential.
In the smaller first interval use the modifications
following \eqref{mid:inside} and \eqref{mid:eq2}.
In particular at an ordinary prefix of different
$w_B$ on that first interval the error in the
parameter logarithmic derivative has grade at
least $-1+w_B+p(i+B-v)>0$. Here $pB/2>.79$
and $1-w_B\le H+C$ in its notation. In a mixed
list the individual trace coefficients have grade
$>-E$ as in that calculation. At the initial
change to a nonordinary disk all the earlier
retained exponents give the same increased grade,
so that both the short and the long transition
tests there still apply.

We discuss the last disk separately.

\smallskip
\noindent\emph{Ordinary prescription at the end.}
In this case the entire list is ordinary. At the
last zero and on the terminal field the increment
is linear in the unit variable, so that the truncated
logarithm stops in degree $p-1$. At a preceding zero
of height $B$, every term of unit degree $l\ge p$
in the truncated logarithm of \eqref{det:signed}
has the additional gain $B-v$. The traced grade
against its coefficient is therefore at least
\[
          -1+w_B+li+B-v\ge li-v-(1-s)>0 .
\]
Indeed $w_B\ge s_B-B$ by the internal contacts,
where $s_B\ge s$ is the disagreement at that
earlier height. For the last inequality, on the
preceding disk use $pi>1-g=1-s+J$. On the new
disk with $V>3/p$ use \eqref{tb:fixed}, since
\[
            pi>1-Z'+c=1-s+V+\delta/m .
\]
Thus the high degrees vanish individually. No
inequality $pi>1$ is needed at the end. For the
remaining degrees the alternating trace calculation
of Proposition~\ref{det:id} applies, with the total
gain $1-v$ and \eqref{fp:strict}.

\smallskip
\noindent\emph{Keeping the preceding fixed prescription.}
Use the old prime monomial, with its series fixed
throughout the final relation. This uses only the
original disk. In fact with preceding parameters
one, any evaluation of the varying polynomial
satisfies $\nu P_-(S)\ge-ms+J-v$ for a last
parameter of nonnegative grade. Hence some root
of $P_-$ is at distance of valuation at least
$-s+(J-v)/m$, and $S$ lies on the old disk.
For the preceding weighted tests the insertion
loss $J-v$ still leaves the original $-ms$ as
a lower bound. Consequently the specialization
proof preceding \eqref{det:der} applies on that
disk in the required weights. We have used only
the old internal contacts of $P_-$.

At the last zero and on the terminal field we
need $pi>1-h_1-\nu_1$ in \eqref{det:first}.
The right side is at most $H+2C+\eta$ by
\eqref{dc:diskdata}, where here $\eta$ denotes
the arbitrarily small tolerance. In degree $p^2$
use the bounds of the tables and \eqref{mid:fixed}
in their respective cases, with the choices in
\S\ref{tb:second}. For degree at least $p^3$ use
$I>C+H/p$. Thus the estimate on the unit
logarithm and its derivative in Proposition~\ref{det:id}
holds. The two retained residues in \eqref{det:switch}
at this last change agree by identical substitution.
The last coordinate remains a monomial of the
earlier slots and the lifted parameter algebra
is the same on both faces.

If the correction \eqref{corr:def} is still used,
keep it in these two characters. In the argument
after \eqref{sw:square}, the initial insertion
gain at its starting index exceeds $\rho+C$
by $p(B_0-H)>1$ in the notation at
\eqref{mid:eq2}, or by the initial gap for a
line predecessor. The positive powers of that
parameter therefore disappear from the correcting
phase. At each first zero the differential trace
gives exactly its determinant correction in
degrees below $p$. All higher degrees in that
determinant have gain at least $pi+B-v$
for the earlier fields, and at least $pi$ at
the last zero. These exceed $\rho+C$ by
\eqref{corr:tests}. The carry errors are invisible
by $E>\rho+C$. Grouping by the first zero thus
gives the determinant identity also for the added
phases. This retains the differential on the last pair
even when invisible at the old probes.
Where the terminal comparison omits a previously
used differential on this disk, the proper
increments at $i+B-v$ kill the correction,
since $J/2>\rho+C$ in
these cases, by \S\S\ref{mid:secondlast}
and \ref{tb:second}.

\smallskip
\noindent\emph{A new fixed prescription.}
Here $V\le3/p$ and we use the common monomial
of the new disk of degree $m$, with its minimizing
series as in \S\ref{fc:sec}. Its height is $V$ and
the internal and cross differences have grades
at least $-s+\delta/m$, $\delta=J-V$. Thus the
same root argument for the deformation works
also with the last parameter of weight $-(V-v)$.
Indeed after spending this gain the product has
grade at least $-ms+\delta$. The coefficient
bounds, substitution and carry tests before
\eqref{det:der} apply with this weight, by taking
the limit from strictly smaller losses. They
also apply with the parameter of weight zero.
For the last character and \eqref{det:vary} use
\[
             pi>V+2c+\eta,\qquad
                         mi>p(1-Z')
\]
by \eqref{tb:fixed} with a small tolerance.
For the first inequality use $pI>V+pc$.
The last power is $m/p$. For the height bound
of \eqref{sw:cut} we have $mV>6.25$ in all
three cases of \eqref{tb:cases}.

Here is the check at the transition to this
disk when $v<V$. In the proof of Theorem~\ref{sw:main}
use $B=J$, new height $V$ and drop $\delta$.
The actual gain per occurrence of the last parameter
is $\delta+(V-v)$. The parameter already given
weight $-(V-v)$ thus has the full insertion gain
$\delta$ of that proof. In each retained exponent
$b$ at this switch restore the extra $b(V-v)$.
For an exponent forced to be a positive multiple
of $R_j$ and unit degree at least $R_j$, the
corresponding lower bound is
\[
          R_j q_0,\qquad q_0=i+V-v\ge V/2-\epsilon .
\]
Use it also for $R_1=p$ on the first product in
\eqref{sw:full}. The second weighting, when used,
subtracts $\delta-C$ further, giving the same
$q=q_0+\delta-C$ there. All powers are joint
powers in the same variables, so these changes
of weights do not change the divisibility of the
retained exponents. In particular the term constant
in the last parameter in the difference of the
potentials still requires positive degree in the
other factors, with the full gain, in
\eqref{sw:old}. The terminal bounds
\eqref{sw:last} and \eqref{sw:old} and all the
intermediate tests follow. For an ending differential
the positive exponents need only be at least one,
which supplies $i+V-v$ in the bounds
\eqref{sw:one} and \eqref{sw:dy}. The same
\eqref{sw:tight} applies with the adjustment
following \eqref{mid:eq2}. If the preceding
prescription is ordinary, the first nonordinary
index instead uses
\[
         p(i+J-v)\ge 3pJ/4-p\epsilon>1 ,
\]
including the smaller first interval by
\eqref{mid:first}. For $v=V$ simply use zero
extra weight in this argument.

This proves \eqref{det:main} in all cases.
Using the genuine earlier height $J$ in
\eqref{fp:strict}, the last strict quotient
has grade at least $i+J-v>J/2$. Hence
\eqref{det:actual} gives the asserted identity
on the whole indicated range, including any
supported half.
\end{proof}

\subsection{The two actual products}

We state the recognition input separately. On a
separated pair and on an aligned pair with $v>2I$
use the two individual identifications with
presentations $(P_\pm,\eta_\pm)$ of the recovered
coefficients and full lines. On an aligned pair
with $0<v\le2I$ use the identification of the
central induction in \eqref{fp:symmetric} with
$(P,\eta)$ and the opposite identifications
\begin{equation}\label{fp:input}
                  (P,\eta x^{\pm1}r_x).
\end{equation}
The proper actions agree through the last proper
half, and the \emph{same} $r_x$ occurs in both
presentations, including at a prime. No determination
of this correction separately is required. These
are the single-entry and two-sign uses of recognition,
with Lemma~\ref{fp:opposite} for the moving characters.

\begin{proposition}[Comparison of the two products]\label{fp:pair}
Under the stated hypotheses, including the recognition
just specified, the full comparison holds on all
the terminal pairs. This includes all tame twists
and the parameter.
\end{proposition}
\begin{proof}
First take the separated pairs and $v>2I$ on
an aligned field. If $v=J$, the two individual
presentations have distinct primitive initials
at $Q$ by \eqref{fp:sum}. Thus they already satisfy
Theorem~\ref{pair:theorem} in this frame, with
their respective half actions. For $v<J$ the
two presentations at the common prefix admit
the last change just proved.
Indeed the presentation for the plus sign may
equally be read as the one change over $P_-$.
The additional depth is below $J$ and preserves
the earlier actions. Explicitly above $J/2$
the strict corrections telescope, and at $J/2$
the square against the additional column is
trivial since $J-v>0$. The extra step has
multiplicity one and zero new symplectic quotient.
Thus the groups and centered actions are the
same by \eqref{split:rec} and
Proposition~\ref{split:centered}, and the
prescribed full field scalar is unchanged.
Lemma~\ref{fp:det} gives the strict action on the
last interval and the centered rule at its half.
The nonzero symbol of the monic difference opposes
the zero symbol, giving the calculation of
Theorem~\ref{pair:theorem} at this separation.

For clarity compute the arithmetic answer in the
same orientation in both cases. After finite order normalization
the primary part on a component $B$ is the primary
part of
\[
       \eta_{+,i}(D_{ij})^{-1}
              \eta_{-,j}(D_{ij})\,\psi_B(D_{ij})
\]
with the two norm pullbacks. Indeed apply
\eqref{ret:line} on the component, scaling the
additive character as there. The literal quotient
holds at its own half by Lemma~\ref{fp:half},
and its higher logarithm terms vanish since their
grades exceed $L_B$. The normalized quadratic
constants have fourth power one. The same holds
for the induction constants, since the permutation
representation is self-dual and the square of its
central value is its determinant at $-1$ by duality.
The two permutation signs have order dividing two.
Multiplying
over the components gives the primary part of
\[
   \eta_+(P_-(\alpha_+))^{-1}
    \eta_-((-1)^mP_+(\alpha_-))\,
     \psi_F\big(m\Tr_{A_+/F}\alpha_+
                       -m\Tr_{A_-/F}\alpha_-\big).
\]
In fact the partial norms are exactly the products
of the differences for a fixed first or a fixed
second embedding, and the trace sum counts every
ordered pair once. This includes the multiplicity
from any unramified orbit. In particular the two
norms to $F$ give the same signed resultant.
For a tame twist of the first source the multiplier
is the inverse of its value at this resultant by
the same stationary sums, since it is constant
on all principal cosets. The valuation is
$-S_F(X_+,X_-)$ by \eqref{fp:sum}. Thus
\eqref{pair:central} gives matching primary values
and the same argument of tame variation. The
centers are correct by transfer for $I_A$. Use
Theorem~\ref{ret:primary} to restore the entire
central values. This avoids any choice of a
separate square root on a product of ramified
components. The parameter follows from the
Swan conductor and the trivial Euler factors.

Now take an aligned pair with $v\le2I$, and
allow an arbitrary additional tame twist $\chi$
on the first entry after \eqref{fp:symmetric}.
Write
\[
    \chi_A=\chi\circ\Nr_{A/F},\quad
        \xi=x^2\chi_A,\qquad
        \Psi=\psi_F\circ\ell_P
                       =\psi_A(P'(\alpha)^{-1}\,\cdot\,).
\]
The last equality is the trace formula for the
coefficient of degree $m-1$, obtained by interpolation
at the distinct roots. In particular the additive
scale here need not be the physical trace scale.

Divide by the diagonal of the central induction
$I_A(\eta)$, using its comparison by
Proposition~\ref{diag:comparison}. On the split
side use Theorem~\ref{proj:main} at the common
monic. The quotient of the two field scalars in
\eqref{fp:input} with the twist is precisely
$\xi$, of order $v<J/2$. The Tate ratio on the
split side is therefore
\begin{equation}\label{fp:tate}
           \frac{\varepsilon_A(z,\xi,\Psi)}
                {\varepsilon_A(z,\mathbf1,\Psi)} .
\end{equation}
Indeed one can project about the minus entry,
whose actual scalar includes $r_x$. In the units of
\S\ref{proj:sec} take $mv<H<mJ/2$ and $R=1$.
By \eqref{proj:tensor} the residual line $\xi$
multiplies the action on $A^\times$ by $\xi$ and
is trivial on $J_*$, since it kills the intersection
at depth $mJ/2$. Thus the projected entry has
exactly the plus scalar with the tame twist, even
on a prime. Use the unchanged diagonal formula
on the same monic.
Its diagonal equals that of the central entry by
the same proper heights and
Lemma~\ref{diag:sign}. Equivalently the common
factor $r_x$ cancels before taking the character
quotient. This calculation uses the actual
multiplicative group including the prime.

On the arithmetic side Mackey gives on the
identity component this same ratio with $\psi_A$
in place of $\Psi$. The other components have
unchanged orders, hence their parameter powers
and induction constants cancel. Use
\eqref{fp:cross} on them, multiplying by the
inverse value of the tame factor on each norm.
The quadratic phases cancel. Indeed reversal
of the ordered pair preserves the numerator
$(b_i+b_j)^2$ and changes the sign of the
denominator. The sum of the traces is zero,
also on an orbit equal to its reverse, by summing
over its individual embeddings. For the two
multiplicative arguments one has
\[
        \prod_{j\ne i}(\alpha_i-\alpha_j)=P'(\alpha_i),
 \qquad
        \prod_{i\ne j}(\alpha_i-\alpha_j)
                         =(-1)^{m-1}P'(\alpha_j)
\]
in the first formula with $i$ fixed, in the
second with $j$ fixed. Since $m$ is odd, the
product of the nonidentity ratios is
$\xi(P'(\alpha))^{-1}$. The tame factor occurs
just once here, on the first argument. By additive
covariance this changes the ratio on the identity
component to \eqref{fp:tate}, with the absolute
value powers cancelling between its numerator and
denominator. The Euler factors agree also, since
only the identity component of the original
diagonal has an invariant line. This proves the
comparison with the actual sign, including the
case where one of the stationary halves is a
grade of its field.

Finally remove any finite order normalization.
An unramified twist shifts the parameter and
the centers give covariance under every change
of additive character. The two separate tame
changes used in \eqref{fp:symmetric} combine
into the one arbitrary $\chi$. If the calculation
was made on a preparation, use the same tests
there and Lemma~\ref{inv:return} for the indicated
prime-to-$p$ return. The assertion thus supplies
the pair comparison for each fixed outcome of
the changes on the inducing spaces, before the
specializations of those changes.
\end{proof}

\section{Identification of the last presentations}
\label{lr:sec}

We now supply the individual identifications used
in Proposition~\ref{fp:pair}. There is a difference
between this application of the two signs and the
one in \S\ref{opp:sec}. The coefficient is determined
by a given character on a field of degree $m$. We
have no comparison between its induction and a
second induction of degree $m$. All the probes used
to determine the actual representation have degree
$D<m$.

\begin{proposition}[Recognition of the last presentations]\label{lr:main}
For the terminal fields in Proposition~\ref{sum:terminal}
with the respective bounds of \S\S\ref{mid:firstlast}--\ref{tb:new},
the actual presentations and, when required, the
two opposite presentations are those specified
at \eqref{fp:input}. In particular these comparisons
give the full pair on returning through the changes
of inducing summands.
\end{proposition}
\begin{proof}
Use Proposition~\ref{fc:old} or \ref{fc:new} and
write $A=F[\alpha]$, $P=\min_F\alpha$, $\eta$ for
the line, using the central line of \eqref{fp:symmetric}
in the small aligned case. The latter still has the
prescribed scalar at and above $s$. Hence
\eqref{fc:fields} and all the order tests for this
one line remain valid on the unchanged field.
In the larger and separated cases take $x=1$ below.
Write $j=0,1,-1$ when $x$ varies and use just $j=0$
otherwise.

The monic $P$ gives a primitive relation at $Q$.
Indeed the difference with every old root has
valuation $-s$, so $Q(\alpha)$ has valuation $-Ds$.
Put $r=m/D$. The weight $-Ds=W_D-J$ has order
$r$ modulo the $D$-grid, since $mDs$ in the
original units is integral prime to $p$. Consequently
the reduced slots in $1,Q,\ldots,Q^{r-1}$ have
distinct valuations modulo the base. There is
exactly one low term tied with $Q^r$, in the slot
of exponent zero. These facts also apply when
$Q$ is the only nonlinear reference. Then
$W_D=-(D-1)t$ and $J=Ds-(D-1)t$ in the original
units.

At $\alpha$ the given line agrees with the preceding
prescription through a grade just below $J/2$ by
\eqref{fc:both}. Apply Theorem~\ref{sw:main} to
the list ending in $P$ over $Q$, using the amendments
of \S\ref{mid:initial} in the smaller first intervals.
Its last proper height is $J$. The previous disks
contain the point by \eqref{fc:probe} and the earlier
separations, and the last field here only uses
the prescription of the preceding disk.
Thus \eqref{det:actual} gives \eqref{intp:quadratic}
with the repeated action of the calibrated $Q$,
including its supported half. The assertion persists
after multiplication by $x^j$, since $v\le2I<J/2$
when that change is made.

Take the actually assigned presentation at the
calibrated $Q$ with monic $P_j$. Indeed the signed
induction from $N$ has the required scalar at and
above $s$ by Theorem~\ref{opp:contact}, with
Corollary~\ref{dir:extend} where necessary.
Its test exponent against each source is therefore
$mDs$. Use the strict row at this induction and
the primitive degree and slot calculation
\eqref{ssep:monic}. Impose \eqref{intp:quadratic}
through $\theta$ slightly below $J/2$ by the
edit preceding Lemma~\ref{intp:odd}. Fix this
presentation before choosing further probe
tolerances.

For the old comparison use the fields $N_*$ with
arbitrarily small positive tolerance $\xi_0$ and
the variations $y^h$, $h=0,1,-1$, of order
$<J/2+\epsilon_0$. The old prescription for the
two signs has common correction of order at most
$\xi_0+2\epsilon_0$ by Proposition~\ref{opp:main}.
Use for $B$ the preceding genuine height, equal
to $t$ for a single nonlinear reference. Since $J<B$
we may fix $\theta$ satisfying \eqref{intp:theta}
with $g=J$ and then choose $\epsilon_0>0$ so that
\[
      J/2+\epsilon_0<J-\theta<B/2,\qquad
                        2\epsilon_0<\theta .
\]
Take $\theta$ in the common open range of
\eqref{cal:edit} and the earlier prescription.
Choose the full $\lambda_*$ extending that prescription
from $\theta$, as permitted by Proposition~\ref{opp:main}.
As in the proof of \eqref{opp:test}, take the
tolerances sufficiently small within these gaps.
In particular the margin for $\epsilon_0$ can be
fixed while $\xi_0$ tends to zero. The bounds on
the only moving probe in \eqref{cal:adj} and
\eqref{fc:der} lose at most $\xi_0$ from their
limits, and the norm and translation tests are
strict there. On the preceding disk choose the
loss $\delta'$ at the stationary half within these
margins, with
\[
    \epsilon_0+\xi_0/2<\delta'<J/2-\theta-\xi_0/2 .
\]
Then \eqref{fp:norm} reaches the prescribed units.
This holds also for $j=0$ alone by the estimate
after \eqref{fc:probe}. On the new disk use
\eqref{tb:oldnorm}. The change to $Q_*$ is of order
$J-\xi_0$, so \eqref{cal:edit} gives the common
action through $\theta$ by taking $\xi_0$ small.
The common correction for $y$ has order below
$\theta$ as well.

Use \eqref{fp:variation}, including its $j=0$
case after Lemma~\ref{fp:opposite}. Thus in all
cases the arithmetic ratio
for the two signs of $y$ is exactly
$y((-1)^mP(\gamma_*))^2$. The even quadratic term
cancels in the quotient. The split ratio with
the same orientation is $y((-1)^mP_j(\gamma_*))^2$
on taking primary parts, by Lemma~\ref{intp:odd}.
Indeed its formula has the probe first, so duality
inverts the primary ratio. The determinant at $-1$
has trivial primary part, and $y$ is primary by
normalization on a prime and the residue units.
Equality by the strict tests gives
\[
                 y(P_j(\gamma_*)/P(\gamma_*))^2=1.
\]
The last part of the monic calculation in
\S\ref{opp:sec} applies with $r=m/D$ and
$\rho_0=-Ds$. In particular a difference of initial
scalars would leave the unique term of gain
$r\xi_0$ and a later first difference of gain $b'$
in slot $i$ would give gain $b'+i\xi_0$. The
characters $y^2$ separate all unit grades strictly
below $J/2+\epsilon_0$, by oddness and unit duality.
Taking $r\xi_0<\epsilon_0$ and decreasing it past
any ties thus excludes every difference through
gain $J/2$. Edit the actual monic to $P$,
preserving the prescribed action through the half.

Let $r_j$ be its assigned scalar divided by
$\eta x^j$. This ratio is trivial on $F^\times$
by the signed determinant and the center. Thus all
its values have $p$-power order, since $A/F$ is
total of degree $m$. Use unramified twists to give
the individual lines finite order, which leaves the
ratios unchanged. With $h=0$ the calculation of
\eqref{opp:scalar} gives
\[
  r_0(Q_*(\alpha))=1,\qquad
  r_1(Q_*(\alpha))=r_{-1}(Q_*(\alpha))
                         \quad\text{when $x$ varies}.
\]
Indeed the unvaried arithmetic primary value on the
full product has the two partial norms of
$\alpha-\gamma_*$ as arguments, with additive phase
$\psi_F(D\Tr_{A/F}\alpha-m\Tr_{N_*/F}\gamma_*)$.
This uses the literal quadratic at the half of $l_*$
by \eqref{fc:probe}. For the change with $h=0$ the
linear value is $x(Q_*(\alpha))^{-j}$ and the
additional phase in \eqref{fp:variation} is even
in $j$. The induction factors and the normalized
quadratic factors have trivial primary part. Thus
the identities are on the full scalar ratios,
also after removing the unramified twists.

For clarity take the field of this test as base,
even if it already includes a residue extension of
degree divisible by $p$. The signed inductions
restrict with norm transport of the inducing lines,
by full product with a tame base and restriction
of the permutation representation. The split field
scalars at the fixed monic are transported by
Corollary~\ref{split:fieldnorm}. Consequently the
Vandermonde argument following \eqref{opp:scalar}
applies to the norm pullbacks of $r_0$ and, in the
moving case, $r_1/r_{-1}$. It kills both characters
on the principal units of the test field's inducing
extension $A$. In fact a highest nontrivial positive
grade persists by the residue trace, and on the
finer grid the argument tests every residue there.
The residue units come from the base by totality.
For the remaining prime value take the auxiliary
refinements of \S\ref{cal:sec} of degree prime to
$p$. On a refinement of degree $a'$ the norm of
$Q_*(\alpha)$ to $A$ has valuation $-a'mDs$ in
$A$ units, prime to $p$. This proves $r_0=1$ and
$r_1=r_{-1}$ on the full multiplicative group in
their respective cases. No return through a
residue degree divisible by $p$ was used. This
verifies precisely \eqref{fp:input}.

Apply Proposition~\ref{fp:pair} and the specialization
in \S\ref{sum:sec}. This gives the asserted comparison
before and after the return.
\end{proof}

\section{The last comparison from two exterior orders}
\label{ir:sec}

Use the bounds of \eqref{mid:inside} and
\eqref{tb:insidebounds}. We include the choice of
coordinates on the two auxiliary fields since neither
mixed characteristic field comes with the full
comparison in degree $m$ as part of the lower-degree
hypothesis.

\begin{definition}[The inducing block]
Use the notation following \eqref{tb:insidebounds}.
Thus $X$ has a high first step $K/F$ of break $j$,
$X=\Ind_{K/F}P$, $n=\dim P=m/p\ge D$. Absorb
any tame signs in the inducing representation.
Write $T$ for the last reference of degree $D>1$,
$W=T|_{W_K}$, $A=w+J=s+w/m$, $A_P^*=pA-(p-1)j$.
\end{definition}

Use the full comparison through degree $n$ and the
strict comparisons through $m$, with their inverses,
centers and tame compatibilities. Suppose we have
the full pair comparison in this family for
$v\ge\theta_0 J$ with the stated tests, where
$(\theta_0,\theta)$ is as in \eqref{tb:returns}
or $(.12,.121)$ in \eqref{mid:inside}, with the
choice $(.124,.125)$ at the indicated second
degree in \S\ref{mid:secondlast}. The letter $A$ denotes
the indicated number. We write $L$ for a field of
the earlier cyclic step. Subscripts on Swan conductors
refer to the actual integral units. Use the
normalization $t=1$ only for the inequalities.

\subsection{The earlier restriction on the two bases}

\begin{lemma}[The two adjoints]
Let $R_0=J-m(s-v_X)$, $R=mR_0$, so that
$j=A-R_0$ by Lemma~\ref{dir:dual}. We have
\begin{equation}\label{ir:pre}
 \begin{gathered}
 v_X=A-j/m,\quad R\ge j,\qquad
       A_X=m(m-1)A,\quad A_P=n(n-1)A_P^*,\\
              S_K(P,P^\sigma)-A_P=R\quad(1\ne\sigma\in\Gal(K/F)).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Use $v_X\ge j$, \eqref{sum:diagonal} and
$F_W(ps-(p-1)j)=pJ-(p-1)(j-w)=A_P^*-w$ from
\eqref{sum:inv}. The formulas for both adjoints
follow from the scalar endpoint. The inducing
block $P$ is irreducible through $j$, by
irreducibility of $X$ on that group and restriction
to the stabilizer of a summand. Also
$v_P\le pv_X-(p-1)j=A_P^*-j/n$. On $T$ the
span strictly above $v_X$ is the full diagonal
by Lemma~\ref{dir:dual}. This group is contained
in the cyclic kernel. Up through $j$ the kernel
preserves the orbits on the old labels, since the
group at $j$ fixes these labels and surjects onto
the quotient. Thus in the two integral numberings
\begin{equation}\label{ir:band}
             F_T(x)=F_W(x)=x-w\qquad(\ell_N\le x\le j).
\end{equation}
\end{proof}

Use the two choices
\[
   (Z,U,r,a,y)=(X,T,m,A,s),\qquad
        (P,W,n,A_P^*,ps-(p-1)j).
\]
Then $y=a-w/r$, $F_Z(y)=F_U(y)=a-w$.
The last cut $B_Z$ is at least $r(a-w)$ since
any smaller test agreeing with $Z$ at $y$ would
violate the full denominator against $U$. Equality
holds for $r>D$ by Lemma~\ref{rk:cut}. Writing
$H=H_{Z\otimes U^\vee}$, we have
\begin{equation}\label{ir:reflect}
        F_U(H(v_Z))=r(y-v_Z)\ge j-w=F_U(j).
\end{equation}

Choose a cyclic step of break $f_0$ as in the
numerical bounds, with $\ell_N<f_0<j$. Choose it
prime to $p$ in integral units after refinement.
On the second base use $KL/K$, of the same break
$f_0$. Denote restriction by a prime, and put
$y'=py-(p-1)f_0$. The prime on an order denotes
this same affine change.

\begin{lemma}[Restriction on the two bases]\label{ir:early}
In each row $Z',U'$ remain totally wild.
A primitive test $C$ of $Z'$ has degree $r/p$
and scalar disagreement $x<y'$ with $Z'$. We have
\begin{equation}\label{ir:cut}
 \begin{aligned}
 A_{Z'}&=pA_Z-(p-1)(r^2-1)f_0,\\
 B_{Z'}&=pL_Z-(p-1)f_0,\qquad L_Z=r(a-f_0)+f_0 .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The two twist distances are $f_0,D(f_0-w)$.
Indeed the adjoints have no jump at $f_0$ by
irreducibility through $j$ for $Z$ and \eqref{ir:band}
for $U$. Thus one uses the full commutant integral
to $f_0$. Both distances are positive, proving the
purity on restriction. By adjoint induction we get
the first formula of \eqref{ir:cut} and
\begin{equation}\label{ir:strict}
 \begin{aligned}
 F_{Z'}(y')&=p(a-w)-(p-1)f_0/r\\
            &>p(a-w)-(p-1)(f_0-w)=F_{U'}(y').
 \end{aligned}
\end{equation}
Here $f_0-w>f_0/D\ge f_0/r$.

We first prove scalarity at the primitive test.
Choose $v_Z<z<y$ sufficiently close to $v_Z$
that $H(z)>f_0$, possible by \eqref{ir:reflect}.
If a smaller member agreed with $Z'$ strictly
above $z'$, its induction would agree in scalar
with $Z$ strictly above $z$, by invariance of
that scalar. Each wild constituent would have
sole disagreement $y$ with $U$, so would have
degree divisible by $r$. Thus the induction is
totally wild of degree $r$, say $Z_1$, and has
the same primitive disagreement with $U$. Since
$Z_1$ is scalar above $z$,
\[
 F_U(H_{Z_1\otimes U^\vee}(z))=r(y-z)=F_U(H(z)).
\]
We recall why the first-direction inequality
holds also when $r=D$. Put $V=Z_1\otimes U^\vee$.
For $u<H_V(v_{Z_1})$ away from the breaks,
$H_V(u)>v_{Z_1}$. Thus by \eqref{rf:dual}
the commutant at $u$ of $V$ is contained in
$1\otimes\End(U^\vee)$. A self intertwiner
for a twist of $Z_1$ with break below $u$ would,
on tensoring with the identity, belong to this
commutant and hence be scalar. Consequently
$K_{Z_1}\ge H_V(v_{Z_1})\ge H(z)>f_0$,
contradicting the inducing twist.
A primitive test at normalized mean at most $z'$
would give just such a smaller member, since $Z'$
is scalar above $z'$. Thus its mean $x$ exceeds
$z'>v_{Z'}$. At the last disagreement above $z'$
its action and that of $Z'$ must both be scalar
by the commutator argument of Lemma~\ref{rk:scalar}.
In particular $x$ is this last disagreement.

If $r>D$, the competitor $U'$ gives $x\le y'$.
If $r=D$ and $x>y'$, then $U'$ has the same
scalar as $Z'$ at $x$ and above. Its comparison
with $C$ at $x$ is primitive too. Thus
$F_{Z'}(x)=F_{U'}(x)$, contradicting \eqref{ir:strict}
since their derivatives are identical above $y'$.

Suppose $x=y'$. The reduced denominator $rD/p$
forces $\dim C=D/p$. If $C$ and $U'$ have distinct
scalars there, their Swan conductor would have
denominator $r/D$ after cancellation. This is
impossible for $r>D$. At equality of degrees the
primitive endpoint would again contradict
\eqref{ir:strict}. If the scalars agree, the proof
of \eqref{path:strict} gives $F_{U'}(y')>F_C(y')$.
Indeed the least continuation just beyond $x$
has degree $\dim C$ by the primitive denominator
and minimality, and immediately before $x$ there
is a continuation along $U'$ of degree $\le D/p$.
But $F_C(x)=F_{Z'}(x)$, another contradiction.

Thus $x<y'$. Now $C,U'$ have sole disagreement
$y'$, forcing $\dim C=r/p$ and a primitive tensor.
Consequently
\[
 F_{Z'}(y')=B_{Z'}/r+r(y'-x),\qquad
 F_{U'}(y')=F_C(y')=B_{Z'}/r+(r/p)(y'-x).
\]
Eliminating $y'-x$ by \eqref{ir:strict} proves
\eqref{ir:cut}.
\end{proof}

\subsection{Coordinates on the auxiliary fields}

Choose more than $4p^2$ cyclic fields $L_i/F$ at
$f_0$ with pairwise independent leading directions
on an enlarged residue field by Lemma~\ref{ram:selection}.
Take a common tame grid. In particular $f_0<j$
is strictly below the cyclic ceiling. Over $K$ the
directions still have break $f_0$, and so do all
products of nonzero powers from two distinct
directions. Indeed the two breaks on $KL_i/F$
are $f_0,j$, and the calculation with any such
product is the same. The break on $KL_i/L_i$
is $j'=pj-(p-1)f_0$.

Use $N_0,H_0,L_X,L_P$ of \S\ref{tb:sec}.

\begin{lemma}[Transported cut bounds]
For each $L_i$ the restricted pair satisfies the cut
inequalities \eqref{ir:ranges}, and the conjugate order at
the restricted inducing block is $R'$.
\end{lemma}
\begin{proof}
By \eqref{ir:pre} and Lemma~\ref{ir:early} all
the cut computations following \eqref{tb:insidebounds}
apply. In particular
\begin{equation}\label{ir:ranges}
 \begin{gathered}
  R\ge j>f_0,\quad N_0>R+j,\quad H_0>R,\\
     2N_0+(p-1)R<L_X<B_X,\quad 2H_0<L_P<B_P,\\
 2H_0'+(p-1)f_0<B_{P'},\qquad
 2N_0'+(p-1)f_0<B_{X'},\\
 2N_0'+(p-1)R'=2pH_0'-(p-1)R'<B_{X'} .
 \end{gathered}
\end{equation}
Here $N_0'=pH_0'-(p-1)R'$. For each choice of
$L_i$, $X'$ denotes the restriction to $L_i$
and $P'$ that of $P$ to $KL_i$. We have
$X'=\Ind_{KL_i/L_i}P'$, with conjugate order $R'$
by subtracting the two adjoints in \eqref{ir:cut}.
\end{proof}

\begin{lemma}[The cyclic fields over the lower projection]
If $I$ is the projection field at $P$, the extensions
$KL_i/K$ give cyclic fields $I_i/I$ of break $f_0$ with
distinct restriction kernels on characters.
\end{lemma}
\begin{proof}
The absolute ramification index of $K$ exceeds
the slope $p(t-\beta j)$ of the restored $P$, by
the choice of $f_0<j$. Hence Theorem~\ref{bc:half}
applies at $P$ through orders $<H_0$, including
relative degree $p$. It also applies at $P'$
through orders $<H_0'$, since its slope is
$p[p(t-\beta j)-\beta f_0]<p^2 v_F(p)$. Thus
Corollary~\ref{cyc:higher} on $KL_i/K$ gives
a cyclic field $I_i/I$ of break $f_0$ and ordinary
restriction on all these projected entries, including
the last restriction in degree $m$ against induced
tests. For that assertion the tests of degree $m$
on $K$ are within the range just established.
Write $E_i$ for the kernel on characters of $I$.
These kernels are distinct since the inverse columns
of the kernels are the twists of $P$ by the respective
cyclic characters, and all nontrivial products from
two different directions have twist distance $f_0$
on $P$.
\end{proof}

\begin{lemma}[Transfer of the columns]
The columns over $L_i$ and $KL_i$ transfer to Laurent
fields preserving the orders, primitive denominators and
cuts, with inverses on the required tame extensions.
\end{lemma}
\begin{proof}
Here is the separate construction for $L_i,KL_i$.
Work with the restored representations. The three
strict inequalities that we need are
\[
  j'<p(t-\beta f_0)<p v_F(p),\qquad
    H_0'/n<j',\qquad
    j'<p[p(t-\beta f_0)-\beta j'] .
\]
They were checked after Lemma~\ref{tb:inside}
with the units restored. Use a triple of length
strictly between the two quantities on the right
of the first chain of inequalities, making the
grid finer beforehand if necessary. There is such
an identification with a Laurent series field,
by lifting residue digits and matching a prime.
The induced length over $KL_i$ is strictly above
$p[p(t-\beta f_0)-\beta j']$, which equals the
restored slope of $P'$. This is \eqref{tr:last}.
Restriction, induction, conjugation and the trace
characters on those intervals correspond by
\S\ref{tr:sec} and Lemma~\ref{tr:eps}.

Consequently we can use Theorem~\ref{et:table} as
coordinates for the arithmetic sets in these two
fields. In detail, their centers and all entries
of orders below $B_{X'},B_{P'}$ in the respective
sets retain the restored slopes. The primitive tests
of Lemma~\ref{ir:early} and their interior variations
do also. Indeed their disagreements are strictly
below $y'$, itself strictly below the restored slope.
The orders and primitive denominators are preserved,
so the tests remain primitive and
Lemma~\ref{rk:cut} preserves the cuts. Conversely
an entry of the required order on the Laurent side
has the same slope for the same reason. This gives
the required inverses, including under tame changes.
The calculation with a trace from $L_i$ may be
made with conductor one on that field, provided the
scale on the second field is changed accordingly.
\end{proof}

\begin{lemma}[Agreement of the line coordinates]
At $P'$ the line labels of order less than $H_0'$ in the
two systems agree after a comparison of shifts, including
the lists of conjugates.
\end{lemma}
\begin{proof}
We make explicit the identification of the two
systems at $P'$. Use its mixed characteristic column
and the Laurent column of its corresponding arithmetic
entry. On both sides a line of order $<H_0'$ is
equivalent to a physical column of degree $n$ in
that interval. Match them by the transfer just
described. This gives a bijection, fixing the
trivial character, preserving every quotient Tate
factor by \eqref{proj:eps} and Lemma~\ref{tr:eps},
and commuting with all tame changes. Characters
of $p$-power order correspond. In fact the ratio of
physical determinants gives restriction of the
line to the base by \eqref{proj:center}, and those
determinants correspond by local reciprocity.
A character with $p$-primary ground restriction is
$p$-primary since the extension is total of degree
$n$ and the group of principal units is pro-$p$.
For the additive characters, write
\[
 \psi_{L_i}\circ\Tr_{KL_i/L_i}
       =(\psi_K\circ\Tr_{KL_i/K})(c\,\cdot\,)
             \qquad(c\in (KL_i)^\times).
\]
Keep the mixed characteristic presentation at $P'$.
By the determinant calculation of \eqref{cyc:scale},
multiply the argument of its projected additive
character by $c^n$. Transport this character to $I_i$
by the shift for $KL_i/K$. It is at this scale that
the quotient Tate factors agree with those for
the trace from the Laurent field corresponding
to $L_i$.
Since $H_0'/n<j'<p^2 v_F(p)$,
Theorem~\ref{isom:fixed}(ii) gives a comparison of
shifts for the two systems. Use it in conjunction
with the ordinary shift to $I_i$. Thus on $I_i$
the two lists of line labels coincide, including
the conjugate lists. This argument requires no
identification of two split representations in
different characteristics.
\end{proof}

\begin{lemma}[The conjugate labels]
The $p$ labels of the conjugates of $P$ form a group
on $I$. Its cyclic field $M_0$ gives the primed fields
$M_i=M_0I_i$, distinct over $M_0$ and of break $f_0$.
\end{lemma}
\begin{proof}
Let $\mathcal D$ be the list of the $p$ labels on
$I$ of the conjugates of $P$, including $1$.
Choose the presentation of the Laurent entry at
$X'$ with the preceding sequence prescribed by
the primitive test of Lemma~\ref{ir:early}. We use
this same presentation for all the variations
in Lemma~\ref{intp:generators}.
Apply Lemma~\ref{hp:reverse} on the Laurent side
of $KL_i/L_i$, at $P',X'$ with orders $H_0',N_0'$.
Its proof applies there verbatim with infinite
absolute ramification indices in \eqref{hp:window}
and Proposition~\ref{rev:shift}. The other hypotheses
are \eqref{ir:ranges}. The kernel in that lemma is
therefore the restriction of $\mathcal D$ to $I_i$.
It is a group of order $p$. Hence $\mathcal D$
itself is a group. Indeed for $x,y\in\mathcal D$
one has $xy/z_i\in E_i$ for some $z_i\in\mathcal D$.
Two indices give the same $z_i$, so $xy=z_i$.
Its field $M_0/I$ has break $R$ by \eqref{ir:pre}.
The cyclic field on the primed labels is identified
with $M_i=M_0 I_i$ through $N_0'$, by extending
the shift of length $\lceil H_0'\rceil$ and using
\eqref{tr:last}, since $H_0'>R'$.
In particular the conjugate order there is $R'$,
and the fields $M_i/M_0$ are distinct of break $f_0$.
\end{proof}

\begin{lemma}[Restriction in the projected coordinates]
For $Z$ of degree $m$ at order $<N_0$ from $X$
write $\tau_Z$ for the projected arithmetic entry
of $Z|_{W_K}$ at $P$, of degree $p$ on $I$.
Include sums and unramified orbits. Its constituents
have slopes $<H_0$ by the mean formula and the
ultrametric against the conjugates of $P$. The
restriction $Z|_{W_{L_i}}$ has order $<N_0'$ by
\eqref{ram:sum}. It is totally wild by the
minimum degree at $X'$ on that interval. Write
$b_i(Z)$ for its line label transported to $M_i$.
Then
\begin{equation}\label{ir:restriction}
          \tau_Z|_{W_{I_i}}=\Ind_{M_i/I_i}b_i(Z).
\end{equation}
\end{lemma}
\begin{proof}
Test the left side by every line on $I_i$
of order $<H_0'$. By the vertical restriction at
$P$ these are the comparisons on $KL_i$ against
the corresponding columns. Transfer to the Laurent
fields and induce each column to the field of $X'$.
For each of these lines $x$, the norm formula
of Lemma~\ref{hp:reverse} gives the first equality
below, and \eqref{ram:adj} gives the second, with
the trace scales just specified.
\[
 \begin{aligned}
 \gamma_{I_i}(\tau_Z|_{W_{I_i}},x)
    &=\gamma_{M_i}(b_i(Z),x\circ\Nr_{M_i/I_i})\\
    &=\gamma_{I_i}(\Ind_{M_i/I_i}b_i(Z),x).
 \end{aligned}
\]
This holds on every tame testing field by
\S\ref{ram:tests}. The slopes on both sides are
strictly below $H_0'$ by the restriction formula
and $N_0'=pH_0'-(p-1)R'$. In the totally wild
case the Euler factors against lines are one.
Recognition in relative degree $p$ by
Theorem~\ref{rec:bounded}, and in the other
cases the orbit argument of Proposition~\ref{ram:order}
on the base and its unramified extension, give
\eqref{ir:restriction}. The additive character
on $M_i$ in this calculation is the trace from
$I_i$ of the character just transported. Since
\eqref{ir:restriction} is an identity of
representations, we may now return to the original
scales. This proves the
required primed identification by comparing only
line coordinates at $P'$.
\end{proof}

\subsection{Return to the last pair}

\begin{proposition}[Return from the exterior orders]\label{ir:return}
The exterior comparison and the bounds of
Lemma~\ref{tb:inside}, or the corresponding bounds
at \eqref{mid:inside}, give the comparison of $X$
with every remaining $Y$ in this case.
\end{proposition}
\begin{proof}
For the projection field $M$ at $X$, use on $M$
and $M_0$ the additive characters belonging to
$\psi_F$ and to the trace from $K$, respectively.
Their last grades are both $-A_X$ by
\[
         A_X=p(A_P+n^2(p-1)j)+(p-1)R .
\]
Write $Q_b=\Ind_{M_0/I}b$. In addition to
\eqref{ir:restriction} we have
\[
        Q_b|_{W_{I_i}}=\Ind_{M_i/I_i}(b|_{W_{M_i}})
\]
with the conjugation action over $I_i$ corresponding
to that over $I$. Each conjugate of a column $P[a]$,
$\Sw a<H_0$, has a label $\tilde a$ of order $<H_0$.
It satisfies $\tilde a/a\in\mathcal D E_i$ for all
$i$. Indeed after restriction, conjugate columns
have the same induction in Lemma~\ref{hp:reverse},
and the kernel on $I_i$ is the restriction of
$\mathcal D$. Since $E_i E_h$ has orders at most
$f_0<R$ for $i\ne h$, this implies
$\tilde a/a\in\mathcal D$. All these statements
remain valid on the tame testing fields.

We verify the product implication \eqref{shell:product}
for the labels $y_Z$ on $M$ and $b_i(Z)$ on $M_i$,
whenever the arithmetic and split orders at $X$
are both $<N_0$. Use the primitive test of $X'$
in Lemma~\ref{ir:early} and the changes of its monic
in Lemma~\ref{intp:generators}. Use the inverse in
the Laurent system and transfer the resulting
degree-$n$ arithmetic tests $C$ back to $L_i$.
All have the same primitive disagreement at $X'$.
By adjunction and \eqref{ir:cut},
\[
      S_F(X,\Ind_{L_i/F}C)-A_X
                      =(B_{X'}+(p-1)f_0)/p=L_X .
\]
This induction is totally wild. In a splitting,
including one after unramified preparation, the
constituents would have the same normalized order,
since they differ by twists of distance $f_0<L_X$
at $X$. The cut at $X$ excludes their degrees.
Thus we have entries at the same primitive
attachment, of exterior order $L_X$ against $X$
and every $Z$ in the assertion. Consequently
their split orders are also $L_X$ by the spectral
exponent.

Divide the comparison at $Z$ by that at $X$.
On $F$ the variation evaluates $y_Z$ on a fixed
argument since $B_X/2<L_X<B_X$ and $2N_0<L_X$.
On $L_i$ use induction of factors and the transfer
of the quotient to the Laurent field. There the
variation evaluates the label at $X'$ on the monic
of $C$ with its scale adjustment since
$2N_0'<B_{X'}$. Thus a product relation on $M$
annihilates these arguments before the transport
to $M_i$. Their ratios generate the principal
units to the required precision by
Lemma~\ref{intp:generators}, including by norms
from finer grids. The ground restriction of the
product is trivial by the determinant ratios,
which commute with both restriction and transfer.
The original argument has valuation prime to $p$
by the primitive Swan and the scale adjustment of
multiplicity $n$. This gives the value at a prime
as well. Transporting this relation gives exactly
\eqref{shell:product}.

Take consecutive integral orders $d,d-1$ with
\[
 \max(\theta_0mJ,R+j)<d-1<d<N_0,\qquad
                p\nmid(d-R)(d-1-R).
\]
The choice was checked above on the fine grids.
All comparisons of either order with $X$ and of
the larger order with $Y$ are exterior. Indeed
an arithmetic entry at either order has the same
primitive attachment, and its order against $Y$
equals its order against $X$ by the ultrametric.

Apply the norm case of the exhaustion argument
of \S\ref{shell:sec}. For clarity, a character $b$
of $M_0$ of either order $c$ has conjugate quotients
of order $c-R>j>f_0$. Hence $Q_b$ and its restrictions
to $I_i$ are totally wild, and its slope
$(c+(p-1)R)/p$ is below $H_0$. Its inverse at $P$
is invariant under conjugation over $F$, since
the conjugate line tests differ by $\mathcal D$
and $Q_b$ has these self twists. Here recognition
uses the comparison on $K$ through the indicated
orders, including the tests over tame extensions.
The $p$ extensions to $F$ have arithmetic order
$c$ at $X$ by adjunction and therefore split
order $c$. They stay distinct after every earlier
restriction since the inverse stays totally wild
on $KL_i$ by vertical restriction. Thus they give
the $p$ conjugates in \eqref{shell:conjugate}.
The count modulo unramified twists in that proof
now exhausts both orders on $M$.

The simultaneous choice and the two Tate inversions
following \eqref{shell:conjugate} give an isomorphism
$y\mapsto b_y$ through $d$ with the prime values
of unramified characters unchanged. They give the
Tate identity \eqref{shell:tate} throughout this
range. For $Y$ the exterior comparison at $d$
puts its split label $y$ in this range by the
ultrametric. Thus $b_i(Y)$ is a conjugate of the
restriction of $b_y$ for every $i$. By
\eqref{ir:restriction} the representations
$\tau_Y,Q_{b_y}$ agree on every $I_i$. Apply
Lemma~\ref{ram:hom} in degree $p$, also for a sum
or an unramified orbit. We obtain $\tau_Y=Q_{b_y}$.
Adjunction with $P$ and \eqref{shell:tate} give
the required factor with its unramified value.
Use Lemma~\ref{inv:return} on the original pair.
\end{proof}

\needspace{11\baselineskip}
\part{Completion of the proof}
\section{Completion of the induction in mixed characteristic}
\label{mix:sec}

The two inductions have different ranges of opponents.
The induction on degree constructs the map by testing
against all smaller degrees. The induction in
\S\ref{ram:decrease-sec} concerns pairs of the current
degree, with one member specified. In particular a
restriction that stays irreducible on wild inertia can
require the second induction although its inducing tests
come from the first one.

\subsection{The smaller tests}

\begin{proposition}[The smaller tests]\label{mix:row}
Suppose the characteristic is zero and $p\ge11$.
Let $m=p^k$, $k\ge2$. Assume the assertions of
\S\ref{sec:intro} in all degrees dividing $m/p$,
simultaneously over all fields of this residue
characteristic and characteristic zero. Then
$\mathcal R_F(X)$ has exactly one member for every
$X\in\Gtw_m(F)$. The resulting maps are bijections
and have all the properties of \S\ref{sec:intro}
except possibly \eqref{intro:eps} for different
wild classes of degree $m$.
\end{proposition}
\begin{proof}
Take a primitive test $T$ for $X$ by
Theorem~\ref{cop:all}. Its existence is independent
of the maps under construction. For a line use
Corollary~\ref{sl:witness}. Otherwise, at the
last disagreement of $X,T$ the normalized
restrictions strictly beyond that disagreement
coincide. In the nonscalar case use the first
assertion of Proposition~\ref{ns:strict}. In the
scalar case take a primitive test $W$ for $T$.
It is a preceding scalar test by \S\ref{rk:sec}.
For $d_W>1$ use Theorem~\ref{ds:strict}, and for
$d_W=1$ use Theorem~\ref{fs:strict}. The test sets
in these constructions include the prescribed
additive scale and every tame extension after the
preparation. Descent in Corollary~\ref{ssep:prepared}
therefore supplies an actual member of
$\mathcal R_F(X)$.

Apply Theorem~\ref{rec:bounded} with a bound
larger than the two slopes in the recognition
question. Together with Theorem~\ref{count:main},
Proposition~\ref{split:count} and
Theorem~\ref{split:lift}, this proves all the
hypotheses of Proposition~\ref{inv:bij}. It gives
the bijections and the compatibilities, including
the lift of the extension. Corollary~\ref{inv:L}
and Proposition~\ref{diag:comparison} give the
Euler factors and the comparison on each wild
class. The two orders of unequal degrees are
equivalent by contragredience and interchange
of factors.
\end{proof}

\subsection{The common scalar comparison}

Keep these assumptions and the resulting assignments.
Fix $i\ge0$. Assume that \eqref{intro:eps} holds in
degree $m$ with any specified $X_0$ satisfying
$i_F(X_0)<i$ against \emph{every} member of
$\Gtw_m(F)$, simultaneously over the same fields.
We impose no condition on the new sequence of
primitive tests in this assumption.

\begin{proposition}[Comparison at a common scalar attachment]\label{mix:common}
Let $X,Y$ have degree $m$, with the same scalar
primitive disagreement $s$ against the same $T$
of degree $D>1$, and $i_F(X)=i$. Then
\eqref{intro:eps} holds for $X,Y$.
\end{proposition}
\begin{proof}
Take the sequence of \S\ref{pf:sec}, ending in
$T_n=T$, common to $X$ and $Y$, after division
by the first line. Thus $t=s_{-1}$ has reduced
denominator $D_0>1$ and is the slope of each
nonlinear entry. It equals both minimized slopes,
also after scaling on tame extensions, since any
twisting line has integral slope. Write
$E=v_F(p)/t$. In particular $E\ne1$. For the
numerical comparisons take $t=1$, so the
orders of the two entries at $T_j$ are both
$D_jH_j$. Indeed at $s_j$ each continues with
the scalar of $T_{j+1}$ if $j<n$, whence
$d(X,T_j)=d(Y,T_j)=s_j$ and the assertion follows
from the formula for $F_j$.

First suppose $D_0=p$ and put $X_0=pH_0$, here
a number. The first break $\kappa$ of $T_0$ in
these units satisfies
\[
    1-X_0/p<\kappa\le p/(p+1),\qquad E\ge\beta\kappa.
\]
Indeed $s_0>v_{T_0}=1-\kappa/p$ and
$X_0=p(1-p(1-s_0))$. If $X_0\le4.4$ and
$X_0<L_p$, Theorem~\ref{rev:small} applies to
the whole set at $T_0$. In particular it applies
to later attachments of arbitrary degrees along
the sequence. At $m=p^2$ there is exactly one
nonlinear reference, of degree $p$. Use
Theorem~\ref{shell:main} for the remaining range.
This proves the assertion at that degree without
using any higher degree.

Henceforth $m\ge p^3$. If degree $p$ is present,
\eqref{mid:init} holds, since $L_p>4.4$ for
$p\ge19$. If any $D_j=p^r$ with $r\ge2$ has
$D_jH_j\le T_r$ in the notation of
\S\ref{mid:tests}, apply Theorem~\ref{mid:trial}(i)
at the first such index. This applies also if
$j=0$. All the entries in question are in its set.
Here and in the later uses of the arithmetic tests,
the ordinary pair is Proposition~\ref{ord:pair}.
For a reversed direction the comparisons on its
auxiliary sets are justified in \S\ref{mid:tests}.
Specifically, for $E<1$ the estimates for these
tests give $E>1/2$, and the restored slope bound
on the auxiliary set is \eqref{ram:bound}. Thus
Proposition~\ref{ram:decrease} permits the induction
hypothesis there even for an entry of degree $m$.
For $E>1$ use Theorem~\ref{bc:half} on the indicated
open interval. In the former case every use of
restriction in the current degree against induced
tests on an earlier field follows the decrease.
Induction tested against smaller degrees uses
Proposition~\ref{mix:row} directly.

We check the hypotheses of Corollary~\ref{tb:all}
for the remaining sequences.
\begin{enumerate}
\item The height hypotheses of \eqref{sw:cut} now
hold at every reference, with the possible exception
of degree $p$ in \eqref{mid:range}. Indeed $T_2=4.45$
and $T_r\ge8.8$ for $r\ge3$. Use
Theorem~\ref{opp:contact} and, in the exception,
Corollary~\ref{dir:extend}. They give the centers
and the old probes up to the last reference.
This induction stops in degree $D\le m/p$.
At a stop the internal contacts are strict, so
Lemma~\ref{dir:dual}, Proposition~\ref{dir:field}
and Lemma~\ref{dir:exact} give the direction,
orbit and twist calculations. In particular the
reflected index is computed before using it to
choose a change on a proper block.
\item Use Proposition~\ref{sum:terminal} with
Theorem~\ref{pp:special}. At each vertex
\eqref{sum:bound} and \eqref{sum:cost} are imposed
before the step. Hence the bounds on a partial
sequence used in the estimates of
\S\ref{mid:initial} and \S\ref{tb:sec} use only
the preceding steps. On the independent branches
of \eqref{tb:cases} one uses Theorem~\ref{pp:limit}
instead. In particular the specialization with
one fixed opponent is legitimate even if its
restriction still has degree $m$, since the changing
block is proper. In the simultaneous specialization
the only comparison on the identical embeddings
has the smaller degree of that block.
\item The two coefficient calculations are
Propositions~\ref{fc:old} and \ref{fc:new}.
At the incoming norm use Lemma~\ref{fc:incoming}
with the bounds on the composite in its proof. The comparisons on components
and the two opposite variations are
Lemmas~\ref{fp:half} and \ref{fp:opposite}.
Proposition~\ref{lr:main} verifies the individual
presentations of Proposition~\ref{fp:pair} using
only the tests in degree $D$. We thus have the
required comparisons in the ranges of the numerical
estimates, including the case of distinct symbols
at $v=J$. When there is only one nonlinear reference,
the first equality is already the last and $M=0$
in \eqref{tb:data}. No second reference or
intervening height is required.
\item This proves the comparisons in the exterior
ranges of Lemma~\ref{tb:inside} and
\eqref{mid:inside} before any use of
Proposition~\ref{ir:return}. Apply that proposition
in the remaining cases. The comparison through the
open half on the inducing field uses
Theorem~\ref{bc:half}. The other identification in
\eqref{ir:restriction} uses the equal characteristic
Theorem~\ref{et:table}, after arithmetic transfer.
In particular this step also works at $i=0$.
\end{enumerate}
Corollary~\ref{tb:all} now gives the assertion.
All field enlargements used only for calculation
are removed as in Lemma~\ref{inv:return}. The
common line cancels between the two factors.
\end{proof}

\subsection{The induction on the specified entry}

\begin{theorem}[Mixed characteristic]\label{mix:table}
For local fields of characteristic zero and residue characteristic
$p\ge11$, the family of bijections in Theorem~\ref{main:tw}
exists and is unique.
\end{theorem}
\begin{proof}
Induct on $k$ in $m=p^k$, simultaneously over the
fields of characteristic zero and fixed residue
characteristic $p$. Use reciprocity and Tate's
functional equation on lines. For $k=1$ apply
Proposition~\ref{pr:row} and Theorem~\ref{pr:comparison}.
Suppose $k\ge2$. First apply Proposition~\ref{mix:row}
over all fields. In particular a restriction of
degree $m$ can now be tested against every smaller
degree. This assertion is independent of any
ramification bound.

For the remaining comparison specify $X$ of degree
$m$ and let $Y$ be arbitrary of that degree.
Induct on $i=i_F(X)$, with the hypothesis preceding
Proposition~\ref{mix:common}. If $X,Y$ have
isomorphic wild restrictions the assertion already
holds. Otherwise choose a primitive test $T$ for
$X$. When it is a line divide both entries by it.
The first now has Swan conductor prime to $p$.
At different slopes apply Theorem~\ref{sl:main} to
the first entry and the dual of the second, using
their character tests. At the same slope apply
Theorem~\ref{lf:complete}. In either case restore
the common twist by Proposition~\ref{mix:row}.

Let $D=\dim T>1$. If the common restriction of
$X,T$ above the last disagreement is nonscalar,
Theorem~\ref{ns:equal} applies, including equality
at half the order. Otherwise Theorem~\ref{ib:reduce}
reduces the pair to comparisons of the kind in
Proposition~\ref{mix:common}. The changes of reference
there preserve the minimized slope in original
units, and the fields on which a current degree
comparison is still required are tame. Thus the
integer for the specified member is unchanged,
and Proposition~\ref{mix:common} applies. This
closes the induction on $i$. At $i=0$ the
smaller-integer hypothesis is empty.

We have obtained the full comparisons in degree
$m$, including on every field needed in the next
step. In particular degree $p^2$ has been completed
before any use of that degree as a lower comparison.
The identity for $\gamma$ follows from those for
$\varepsilon$ and the two Euler factors. At each
degree every possible assignment must give members
of $\mathcal R_F(X)$ with the already determined
smaller assignments. Uniqueness follows at once.
\end{proof}

\section{Application of the bounded reduction}\label{sec:consequence}

\begin{proof}[Proof of Theorem~\ref{main:tw}]
In equal characteristic use Theorem~\ref{et:table}
and in characteristic zero use Theorem~\ref{mix:table}.
Every finite extension has the characteristic of
its base, and a field isomorphism preserves that
characteristic. Thus the two constructions give
the required family. In both cases the uniqueness
assertion concerns the actual representations
by Proposition~\ref{inv:bij}.
\end{proof}

\begin{corollary}[The correspondence in all degrees]\label{consequence:all}
For $p\ge11$ the family of Theorem~\ref{main:tw} extends uniquely
to bijections $\LL_{F,n}\colon\G_n(F)\longrightarrow\A_n(F)$
for every $n\ge1$ taking determinants to central characters,
commuting with twists, contragredients and field isomorphisms,
and preserving the local factors of all pairs. The segment and
quotient rules extend the correspondence to Frobenius-semisimple
Weil--Deligne representations and irreducible admissible
representations, preserving all pair $L$-, $\varepsilon$-
and $\gamma$-factors.
\end{corollary}
\begin{proof}
We use the convention without dualizing the second entry. Thus
for any $\sigma,\tau$ and every nontrivial $\psi$ we must prove
\begin{align*}
 L_F(s,\LL_F(\sigma)\times\LL_F(\tau))
      &=L_F(s,\sigma\otimes\tau),\\
 \varepsilon_F(s,\LL_F(\sigma)\times\LL_F(\tau),\psi)
      &=\varepsilon_F(s,\sigma\otimes\tau,\psi).
\end{align*}
Fix $k\ge0$. Over each finite tame $K/F$, take
the maps of Theorem~\ref{main:tw} for $d=p^a$,
$0\le a\le k$. These have precisely the domain
\textup{(TW)} of \cite[Th.~A]{Red}. We check its
first assertion.
\begin{enumerate}
\item The bijections and their normalization
on lines are \textup{PP1}. The central character
formula and the three compatibilities are
\textup{PP2}.
\item In \eqref{intro:L} and \eqref{intro:eps} over
$K$ replace $Y$ by $Y^\vee$. Compatibility with duals
gives \textup{PP3} in the undualized convention.
This includes both degrees equal to $p^k$. There
is no restriction on the degree of the tensor
product, whose factors are taken on the Weil side.
\item For a finite tame Galois extension $L/K$,
take endo-classes in \eqref{intro:lift}. By
Lemma~\ref{split:fixed} the resulting class is
the unique lift to $L$. This gives \textup{(TL)},
also for the unramified extension of degree $p$.
Transitivity of tameness keeps every such field
in the prescribed system.
\end{enumerate}
Of the local inputs in \cite[\S23.1]{Red}, the sign
of \cite[Lemma~21.6]{Red} in every degree follows
also from the first identity of Lemma~\ref{diag:sign}
since $p$ is odd. Its proof on the Weil side uses
only the character functional equation, duality,
induction in dimension zero and finite groups.
The bounded reduction therefore gives the unique
extension through all $n<p^{k+1}$ with the indicated
pair identities in that range. For larger $k$ the
restriction of this extension satisfies the original
bounded conditions and hence agrees with the earlier
one by uniqueness. Choosing $p^{k+1}$ larger than
both members of an arbitrary pair gives the first
assertion. The last assertion follows from the same
bounded theorem, or directly from the construction
in \cite[\S24]{Red} on a bound containing the
two degrees. The identity for the $\gamma$ factors
uses the functional equation.
\end{proof}

\end{document}